\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\usepackage{bookmark}
\usepackage{etoolbox}
\usepackage{multicol}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\newcommand{\BookAuthor}{Hermann Minkowski}
\newcommand{\DestPrefix}{Minkowski-1907-}
\newcommand{\PdfTitle}{Hermann Minkowski, Diophantische Approximationen, 1907. Original text with an AI translation into English}
\newcommand{\PdfSubject}{Minkowski's introduction to number theory, in German and English. Generated under the coordination of Floris Alderliefste.}
\newcommand{\OrigCode}{de}
\newcommand{\OrigName}{German}
\newcommand{\OrigBabel}{ngerman}

\hypersetup{pdflinkmargin=0pt,pdftitle={\PdfTitle},pdfsubject={\PdfSubject},pdfauthor={\BookAuthor},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\DestPrefix#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\Here}{\OrigCode}\newcommand{\Other}{en}
\newcommand{\HereName}{\OrigName}\newcommand{\OtherName}{English}
\newcommand{\EnterOriginal}{\edef\Here{\OrigCode}\def\Other{en}\let\HereName\OrigName\def\OtherName{English}\expandafter\selectlanguage\expandafter{\OrigBabel}}
\newcommand{\EnterEnglish}{\def\Here{en}\edef\Other{\OrigCode}\def\HereName{English}\let\OtherName\OrigName\selectlanguage{english}}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Code}[1]{\uppercase\expandafter{#1}}
\newcommand{\LangCodes}{\ifnum\pdfstrcmp{\Here}{en}=0 \Go{\OrigCode-\Current}{\Code\OrigCode}\hskip.5em{\bfseries EN}\else{\bfseries\Code\OrigCode}\hskip.5em\Go{en-\Current}{EN}\fi}
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries \BookAuthor}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries \BookAuthor}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-20mm-2\PageCol\relax}}
\newcommand{\PagePair}[1]{\makebox[\PageCol][r]{\sffamily\small\Go{\OrigCode-#1}{\PageFor{\OrigCode-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{en-#1}{\PageFor{en-#1}}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\Code\OrigCode}\makebox[\PageCol][r]{EN}}\par\vskip 6pt\Rule}
\newcommand{\URow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\vskip 1pt\fi{\normalfont\sffamily\footnotesize\color{Ink}\strut#3\par}}%
\parbox[t]{\TitleCol}{\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\newcommand{\SRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ink}\strut\enspace#2\par}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-s-#1}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\Go{en-s-#1}{\itshape\strut#4\strut}}%
\hfil\PagePair{s-#1}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\addvspace{24pt plus 2pt minus 3pt}\Needspace{17\baselineskip}\fi
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newif\ifAfterTitle
\newcommand{\PartTitle}[2]{\par\nobreak\vskip 14pt{\centering\normalfont\large\color{Ink}#1\par}\nobreak
 \if\relax\detokenize{#2}\relax\else\vskip 7pt\nobreak{\centering\LARGE\color{Ink}\interlinepenalty=10000 #2\par}\nobreak\fi\vskip 7pt\nobreak\global\AfterTitletrue}
\newcommand{\Sect}[4]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 11pt\nobreak\else\addvspace{17pt plus 3pt minus 2pt}\needspace{5\baselineskip}\fi
 {\centering\AtKey{\Here-s-#1}\bookmark[dest=\DestPrefix\Here-s-#1,level=2]{#4}\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #2\if\relax\detokenize{#3}\relax\else\par\nobreak\vskip 2pt \normalsize #3\fi\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\SmallHead}[1]{\par\addvspace{11pt plus 2pt}\needspace{4\baselineskip}{\centering\normalfont\bfseries\color{Ink}#1\par}\nobreak\vskip 4pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\HEAD}[1]{\par\addvspace{16pt plus 3pt}\needspace{5\baselineskip}{\centering\normalfont\Large\color{Ink}#1\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\TocLine}[4]{\par{\noindent\hangindent=#1\hangafter=1\rightskip=4.2em plus 1fil\parfillskip=-\rightskip\relax#2#3\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[4em][r]{#4}\par}}

\newcommand{\PlacePrint}[4]{\csgappto{Side@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-p-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname Side@\number\c@page\endcsname}
\newcommand{\Pg}[1]{\AtKey{\Here-p-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X\ignorespaces}
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\small\AtKey{sic-#1}\parbox[t]{.085\linewidth}{\sffamily\Go{\OrigCode-p-#2}{p.~#2}}\parbox[t]{.30\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{.30\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.29\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\MisHead}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.085\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.29\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.056\linewidth][l]{No.}\makebox[.378\linewidth][l]{\OrigName\ term}English\hfill
\makebox[.082\linewidth][r]{\OrigName}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{3.2pt}%
\noindent\AtKey{g-#1}\makebox[.056\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.362\linewidth}{\raggedright\foreignlanguage{\OrigBabel}{\Go{\OrigCode-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.376\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{\OrigCode-example-#1}{\PageFor{\OrigCode-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.056\linewidth\small\color{Ink}\noindent #4\strut\par\endgroup
\vskip 3pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[3]{\par\addvspace{5pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 5pt\Rule\end{minipage}\par}
\newcommand{\Sym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{\OrigCode-p-#1}{\OrigName}\quad\Go{en-p-#1}{English}}\par\smallskip #3\par\vskip 6pt\Rule\end{minipage}\par}

\makeatother
\allowdisplaybreaks
\newunicodechar{–}{--}
\newunicodechar{—}{---}
\providecommand{\Alpha}{\mathrm{A}}
\providecommand{\Beta}{\mathrm{B}}
\providecommand{\Epsilon}{\mathrm{E}}
\providecommand{\Zeta}{\mathrm{Z}}
\providecommand{\Eta}{\mathrm{H}}

\newcommand{\FA}[1]{\AtKey{\Here-f-#1}}
\newcommand{\FR}[2]{\Go{\Here-f-#1}{#2}}
\AtBeginDocument{\setlength{\lineskip}{2.4pt}\setlength{\lineskiplimit}{1.6pt}}
\let\NoteText\footnotetext \renewcommand{\footnotetext}[1]{\NoteText{#1}\ignorespaces}
\makeatletter
\newcommand{\UnitLevelIs}[2]{\@namedef{UL@#1}{#2}}
\UnitLevelIs{1}{1}
\UnitLevelIs{2}{1}
\UnitLevelIs{3}{2}
\UnitLevelIs{4}{2}
\UnitLevelIs{5}{2}
\UnitLevelIs{6}{2}
\UnitLevelIs{7}{2}
\UnitLevelIs{8}{2}
\UnitLevelIs{9}{2}
\UnitLevelIs{10}{2}
\UnitLevelIs{11}{2}
\UnitLevelIs{12}{2}
\UnitLevelIs{13}{2}
\UnitLevelIs{14}{2}
\UnitLevelIs{15}{2}
\UnitLevelIs{16}{2}
\UnitLevelIs{17}{2}
\UnitLevelIs{18}{2}
\UnitLevelIs{19}{2}
\UnitLevelIs{20}{2}
\UnitLevelIs{21}{2}
\UnitLevelIs{22}{2}
\UnitLevelIs{23}{2}
\UnitLevelIs{24}{2}
\UnitLevelIs{25}{2}
\UnitLevelIs{26}{2}
\UnitLevelIs{27}{2}
\UnitLevelIs{28}{2}
\UnitLevelIs{29}{2}
\UnitLevelIs{30}{2}
\UnitLevelIs{31}{2}
\UnitLevelIs{32}{2}
\UnitLevelIs{33}{2}
\UnitLevelIs{34}{2}
\UnitLevelIs{35}{2}
\UnitLevelIs{36}{2}
\UnitLevelIs{37}{2}
\UnitLevelIs{38}{2}
\UnitLevelIs{39}{2}
\UnitLevelIs{40}{2}
\UnitLevelIs{41}{2}
\UnitLevelIs{42}{2}
\UnitLevelIs{43}{2}
\UnitLevelIs{44}{2}
\UnitLevelIs{45}{2}
\UnitLevelIs{46}{2}
\UnitLevelIs{47}{2}
\UnitLevelIs{48}{2}
\UnitLevelIs{49}{2}
\UnitLevelIs{50}{2}
\UnitLevelIs{51}{2}
\UnitLevelIs{52}{2}
\UnitLevelIs{53}{2}
\UnitLevelIs{54}{2}
\UnitLevelIs{55}{2}
\UnitLevelIs{56}{2}
\UnitLevelIs{57}{2}
\UnitLevelIs{58}{2}
\UnitLevelIs{59}{2}
\UnitLevelIs{60}{2}
\UnitLevelIs{61}{2}
\UnitLevelIs{62}{2}
\UnitLevelIs{63}{2}
\UnitLevelIs{64}{2}
\UnitLevelIs{65}{2}
\UnitLevelIs{66}{2}
\UnitLevelIs{67}{2}
\UnitLevelIs{68}{2}
\UnitLevelIs{69}{2}
\UnitLevelIs{70}{2}
\UnitLevelIs{71}{2}
\UnitLevelIs{72}{2}
\UnitLevelIs{73}{2}
\UnitLevelIs{74}{2}
\UnitLevelIs{75}{2}
\UnitLevelIs{76}{2}
\UnitLevelIs{77}{2}
\UnitLevelIs{78}{2}
\UnitLevelIs{79}{2}
\UnitLevelIs{80}{2}
\UnitLevelIs{81}{1}

\newif\ifAfterOpening
\newcommand{\KOpening}[5]{\par\ifAfterOpening\nobreak\vskip 11mm\nobreak\else\clearpage\vspace*{10mm}\fi\Drop{\Here-#1}{#2}{#5}%
 {\centering\color{Ink}\interlinepenalty=10000 {\large #3\par}\nobreak\vskip 9pt\nobreak{\LARGE #4\par}}\nobreak\vskip 9mm\nobreak\global\AfterOpeningtrue\@afterindentfalse\@afterheading}
\renewcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\ifAfterOpening\if@nobreak\else\global\AfterOpeningfalse\fi\fi 
 \ifAfterOpening\nobreak\vskip 4pt\nobreak\else\addvspace{26pt plus 4pt minus 3pt}\Needspace{13\baselineskip}\fi\fi\global\AfterOpeningfalse
 \marks\PaperMarks{#1}\nobreak
 \begingroup\edef\X{\endgroup\noexpand\Drop{\Here-#1}{\@nameuse{UL@#1}}}\X{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newcommand{\SecTitle}[2]{\par\nobreak\vskip 11pt\nobreak{\centering\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #1\enspace#2\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\FrontTitle}[1]{\par\nobreak\vskip 14pt\nobreak{\centering\normalfont\LARGE\color{Ink}\interlinepenalty=10000 #1\par}\nobreak\vskip 11pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\DedicTitle}[1]{\par\nobreak\vskip 12mm\nobreak{\centering\normalfont\large\color{Ink}\interlinepenalty=10000 \linespread{1.35}\selectfont #1\par}\nobreak\vskip 10mm}
\newif\ifRowAfterRow
\newcommand{\ORow}[4]{\par\ifRowAfterRow\nobreak\vskip 7pt\nobreak\else\@ifundefined{JoinRow@#2}{\vskip 0pt plus 1fil\penalty-300\vskip 13pt\Needspace{9\baselineskip}}{\nobreak\vskip 13pt}\fi\global\RowAfterRowtrue\noindent
 \hbox to\linewidth{\parbox[t]{\dimexpr\linewidth-2\PageCol-4mm\relax}{\raggedright\ifnum\pdfstrcmp{#1}{B}=0 \large\bfseries\else\normalsize\bfseries\fi\Go{\OrigCode-#2}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\vskip 1pt\Go{en-#2}{\mdseries\itshape\strut#4\strut}}\hfil\PagePair{#2}}\par\nobreak\vskip 3pt\nobreak\Rule\nobreak}
\renewcommand{\URow}[5]{\global\RowAfterRowfalse\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\fi{\normalfont\sffamily\scriptsize\color{Ink}\strut p.~#3\par}}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\makeatother
\makeatletter
\newcommand{\AltSigns}{\def\frac##1##2{##1/##2}\def\overline##1{##1 \ifnum\pdfstrcmp{\Here}{en}=0 bar\else quer\fi}\let\bar\overline
 \def\mathsf##1{##1}\let\mathfrak\mathsf \let\mathbf\mathsf \let\mathrm\mathsf \let\text\mathsf
 \def\alpha{α}\def\beta{β}\def\gamma{γ}\def\delta{δ}\def\varepsilon{ε}\def\zeta{ζ}\def\eta{η}\def\vartheta{ϑ}\def\varkappa{ϰ}\def\lambda{λ}\def\mu{μ}\def\xi{ξ}\def\varrho{ρ}\def\sigma{σ}\def\tau{τ}\def\varphi{φ}\def\psi{ψ}\def\omega{ω}%
 \def\Alpha{A}\def\Beta{B}\def\Gamma{Γ}\def\Delta{Δ}\def\Epsilon{E}\def\Eta{H}\def\Theta{Θ}\def\Xi{Ξ}\def\Phi{Φ}\def\Psi{Ψ}\def\Omega{Ω}%
 \def\leq{≤}\def\geq{≥}\def\equiv{≡}\def\cdot{·}\def\infty{∞}\def\pm{±}\def\dots{...}\let\ldots\dots \let\cdots\dots}
\newcommand{\Described}[2]{\begingroup\AltSigns\let\HyPsd@Warning\@gobble\pdfstringdef\Alt@{#1}\expandafter\endgroup\expandafter\Described@\expandafter{\Alt@}{#2}}
\newcommand{\Described@}[2]{\leavevmode\pdfliteral page{/Span<</Alt(#1)>>BDC}#2\pdfliteral page{EMC}}
\makeatother
\newcommand{\Figs}[1]{\par\begin{figure}[!htb]\centering#1\end{figure}}
\newcommand{\Fig}[2]{\hskip 5mm plus 1fil\begin{tabular}[b]{@{}c@{}}\AtKey{\Here-fig-#1}\Described{#2}{\includegraphics{MD_\ifnum#1<10 0\fi#1.png}}\\[5pt]\small Fig.~#1\end{tabular}\hskip 5mm plus 1fil\penalty0}

\UnitName{de}{1}{Widmung}
\UnitName{de}{2}{Vorwort}
\UnitName{de}{3}{Erstes Kapitel, §~1}
\UnitName{de}{4}{Erstes Kapitel, §~2}
\UnitName{de}{5}{Erstes Kapitel, §~3}
\UnitName{de}{6}{Erstes Kapitel, §~4}
\UnitName{de}{7}{Erstes Kapitel, §~5}
\UnitName{de}{8}{Erstes Kapitel, §~6}
\UnitName{de}{9}{Erstes Kapitel, §~7}
\UnitName{de}{10}{Erstes Kapitel, §~8}
\UnitName{de}{11}{Erstes Kapitel, §~9}
\UnitName{de}{12}{Erstes Kapitel, §~10}
\UnitName{de}{13}{Zweites Kapitel, §~1}
\UnitName{de}{14}{Zweites Kapitel, §~2}
\UnitName{de}{15}{Zweites Kapitel, §~3}
\UnitName{de}{16}{Zweites Kapitel, §~4}
\UnitName{de}{17}{Zweites Kapitel, §~5}
\UnitName{de}{18}{Zweites Kapitel, §~6}
\UnitName{de}{19}{Zweites Kapitel, §~7}
\UnitName{de}{20}{Zweites Kapitel, §~8}
\UnitName{de}{21}{Zweites Kapitel, §~9}
\UnitName{de}{22}{Zweites Kapitel, §~10}
\UnitName{de}{23}{Zweites Kapitel, §~11}
\UnitName{de}{24}{Zweites Kapitel, §~12}
\UnitName{de}{25}{Zweites Kapitel, §~13}
\UnitName{de}{26}{Zweites Kapitel, §~14}
\UnitName{de}{27}{Drittes Kapitel, §~1}
\UnitName{de}{28}{Drittes Kapitel, §~2}
\UnitName{de}{29}{Drittes Kapitel, §~3}
\UnitName{de}{30}{Drittes Kapitel, §~4}
\UnitName{de}{31}{Drittes Kapitel, §~5}
\UnitName{de}{32}{Drittes Kapitel, §~6}
\UnitName{de}{33}{Drittes Kapitel, §~7}
\UnitName{de}{34}{Drittes Kapitel, §~8}
\UnitName{de}{35}{Drittes Kapitel, §~9}
\UnitName{de}{36}{Drittes Kapitel, §~10}
\UnitName{de}{37}{Drittes Kapitel, §~11}
\UnitName{de}{38}{Drittes Kapitel, §~12}
\UnitName{de}{39}{Drittes Kapitel, §~13}
\UnitName{de}{40}{Drittes Kapitel, §~14}
\UnitName{de}{41}{Drittes Kapitel, §~15}
\UnitName{de}{42}{Drittes Kapitel, §~16}
\UnitName{de}{43}{Drittes Kapitel, §~17}
\UnitName{de}{44}{Drittes Kapitel, §~18}
\UnitName{de}{45}{Drittes Kapitel, §~19}
\UnitName{de}{46}{Drittes Kapitel, §~20}
\UnitName{de}{47}{Viertes Kapitel, §~1}
\UnitName{de}{48}{Viertes Kapitel, §~2}
\UnitName{de}{49}{Viertes Kapitel, §~3}
\UnitName{de}{50}{Viertes Kapitel, §~4}
\UnitName{de}{51}{Viertes Kapitel, §~5}
\UnitName{de}{52}{Viertes Kapitel, §~6}
\UnitName{de}{53}{Viertes Kapitel, §~7}
\UnitName{de}{54}{Viertes Kapitel, §~8}
\UnitName{de}{55}{Viertes Kapitel, §~9}
\UnitName{de}{56}{Fünftes Kapitel, §~1}
\UnitName{de}{57}{Fünftes Kapitel, §~2}
\UnitName{de}{58}{Fünftes Kapitel, §~3}
\UnitName{de}{59}{Fünftes Kapitel, §~4}
\UnitName{de}{60}{Fünftes Kapitel, §~5}
\UnitName{de}{61}{Fünftes Kapitel, §~6}
\UnitName{de}{62}{Fünftes Kapitel, §~7}
\UnitName{de}{63}{Fünftes Kapitel, §~8}
\UnitName{de}{64}{Fünftes Kapitel, §~9}
\UnitName{de}{65}{Fünftes Kapitel, §~10}
\UnitName{de}{66}{Fünftes Kapitel, §~11}
\UnitName{de}{67}{Fünftes Kapitel, §~12}
\UnitName{de}{68}{Fünftes Kapitel, §~13}
\UnitName{de}{69}{Fünftes Kapitel, §~14}
\UnitName{de}{70}{Sechstes Kapitel, §~1}
\UnitName{de}{71}{Sechstes Kapitel, §~2}
\UnitName{de}{72}{Sechstes Kapitel, §~3}
\UnitName{de}{73}{Sechstes Kapitel, §~4}
\UnitName{de}{74}{Sechstes Kapitel, §~5}
\UnitName{de}{75}{Sechstes Kapitel, §~6}
\UnitName{de}{76}{Sechstes Kapitel, §~7}
\UnitName{de}{77}{Sechstes Kapitel, §~8}
\UnitName{de}{78}{Sechstes Kapitel, §~9}
\UnitName{de}{79}{Sechstes Kapitel, §~10}
\UnitName{de}{80}{Sechstes Kapitel, §~11}
\UnitName{de}{81}{Berichtigungen}
\UnitName{en}{1}{Dedication}
\UnitName{en}{2}{Foreword}
\UnitName{en}{3}{Chapter One, §~1}
\UnitName{en}{4}{Chapter One, §~2}
\UnitName{en}{5}{Chapter One, §~3}
\UnitName{en}{6}{Chapter One, §~4}
\UnitName{en}{7}{Chapter One, §~5}
\UnitName{en}{8}{Chapter One, §~6}
\UnitName{en}{9}{Chapter One, §~7}
\UnitName{en}{10}{Chapter One, §~8}
\UnitName{en}{11}{Chapter One, §~9}
\UnitName{en}{12}{Chapter One, §~10}
\UnitName{en}{13}{Chapter Two, §~1}
\UnitName{en}{14}{Chapter Two, §~2}
\UnitName{en}{15}{Chapter Two, §~3}
\UnitName{en}{16}{Chapter Two, §~4}
\UnitName{en}{17}{Chapter Two, §~5}
\UnitName{en}{18}{Chapter Two, §~6}
\UnitName{en}{19}{Chapter Two, §~7}
\UnitName{en}{20}{Chapter Two, §~8}
\UnitName{en}{21}{Chapter Two, §~9}
\UnitName{en}{22}{Chapter Two, §~10}
\UnitName{en}{23}{Chapter Two, §~11}
\UnitName{en}{24}{Chapter Two, §~12}
\UnitName{en}{25}{Chapter Two, §~13}
\UnitName{en}{26}{Chapter Two, §~14}
\UnitName{en}{27}{Chapter Three, §~1}
\UnitName{en}{28}{Chapter Three, §~2}
\UnitName{en}{29}{Chapter Three, §~3}
\UnitName{en}{30}{Chapter Three, §~4}
\UnitName{en}{31}{Chapter Three, §~5}
\UnitName{en}{32}{Chapter Three, §~6}
\UnitName{en}{33}{Chapter Three, §~7}
\UnitName{en}{34}{Chapter Three, §~8}
\UnitName{en}{35}{Chapter Three, §~9}
\UnitName{en}{36}{Chapter Three, §~10}
\UnitName{en}{37}{Chapter Three, §~11}
\UnitName{en}{38}{Chapter Three, §~12}
\UnitName{en}{39}{Chapter Three, §~13}
\UnitName{en}{40}{Chapter Three, §~14}
\UnitName{en}{41}{Chapter Three, §~15}
\UnitName{en}{42}{Chapter Three, §~16}
\UnitName{en}{43}{Chapter Three, §~17}
\UnitName{en}{44}{Chapter Three, §~18}
\UnitName{en}{45}{Chapter Three, §~19}
\UnitName{en}{46}{Chapter Three, §~20}
\UnitName{en}{47}{Chapter Four, §~1}
\UnitName{en}{48}{Chapter Four, §~2}
\UnitName{en}{49}{Chapter Four, §~3}
\UnitName{en}{50}{Chapter Four, §~4}
\UnitName{en}{51}{Chapter Four, §~5}
\UnitName{en}{52}{Chapter Four, §~6}
\UnitName{en}{53}{Chapter Four, §~7}
\UnitName{en}{54}{Chapter Four, §~8}
\UnitName{en}{55}{Chapter Four, §~9}
\UnitName{en}{56}{Chapter Five, §~1}
\UnitName{en}{57}{Chapter Five, §~2}
\UnitName{en}{58}{Chapter Five, §~3}
\UnitName{en}{59}{Chapter Five, §~4}
\UnitName{en}{60}{Chapter Five, §~5}
\UnitName{en}{61}{Chapter Five, §~6}
\UnitName{en}{62}{Chapter Five, §~7}
\UnitName{en}{63}{Chapter Five, §~8}
\UnitName{en}{64}{Chapter Five, §~9}
\UnitName{en}{65}{Chapter Five, §~10}
\UnitName{en}{66}{Chapter Five, §~11}
\UnitName{en}{67}{Chapter Five, §~12}
\UnitName{en}{68}{Chapter Five, §~13}
\UnitName{en}{69}{Chapter Five, §~14}
\UnitName{en}{70}{Chapter Six, §~1}
\UnitName{en}{71}{Chapter Six, §~2}
\UnitName{en}{72}{Chapter Six, §~3}
\UnitName{en}{73}{Chapter Six, §~4}
\UnitName{en}{74}{Chapter Six, §~5}
\UnitName{en}{75}{Chapter Six, §~6}
\UnitName{en}{76}{Chapter Six, §~7}
\UnitName{en}{77}{Chapter Six, §~8}
\UnitName{en}{78}{Chapter Six, §~9}
\UnitName{en}{79}{Chapter Six, §~10}
\UnitName{en}{80}{Chapter Six, §~11}
\UnitName{en}{81}{Corrections}

\begin{document}
\Drop{cover}{0}{Hermann Minkowski}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1907}\par
\vspace*{12mm}
\noindent{\LARGE\color{Ink}Hermann Minkowski}\par
\vskip 6mm
\noindent{\fontsize{26}{31}\selectfont\color{Ink}\raggedright Diophantische Approximationen\\[2mm]{\LARGE Eine Einführung in die Zahlentheorie}\par}
\vskip 5mm
\noindent{\Large\color{Ink}\raggedright Diophantine Approximations: An Introduction to the Theory of Numbers\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large Lectures that Minkowski gave in Göttingen in the winter of 1903/04, kept elementary throughout. The question is how closely given numbers can be approached by fractions. He answers it with lattices of points in the plane and in space and with 82 drawings, comes in this way to the densest packing of equal bodies, and goes on to the theory of algebraic numbers and ideals. Alexander Axer, who had been in the audience, wrote the course up and added the last chapter, on complex numbers, after notes in a manuscript of Minkowski's.\par}
\vskip 10mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 9pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 9pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule
\ReadingChoice{de-1}{Original text}{German, Leipzig 1907}
\ReadingChoice{en-1}{English translation}{AI translation of the whole book}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{The book in German and English}\par\smallskip
\Go{en-37}{The densest packing of bodies}\par\smallskip
\Go{en-56}{The theory of ideals}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German--English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print; each leads to the same page in the other language.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The book in German and English}
\THead
\URow{1}{}{III}{Widmung}{Dedication}
\URow{2}{}{V}{Vorwort}{Foreword}
\ORow{B}{C1}{Erstes Kapitel. Anwendungen eines elementaren Prinzips}{Chapter One. Applications of an elementary principle}
\URow{3}{§~1}{1--2}{Begriff der nächsten ganzen Zahl}{The notion of the nearest integer}
\URow{4}{§~2}{2--3}{Annäherung an eine beliebige reelle Größe}{Approximation to an arbitrary real quantity}
\URow{5}{§~3}{3--4}{Anwendung auf lineare Diophantische Gleichungen}{Application to linear Diophantine equations}
\URow{6}{§~4}{4--6}{Zirkulare Anordnung von Intervallen}{Circular arrangement of intervals}
\URow{7}{§~5}{6--8}{Angenäherte Darstellung zweier Größen}{Approximate representation of two quantities}
\URow{8}{§~6}{9--10}{Satz über drei ternäre lineare Formen}{A theorem on three ternary linear forms}
\URow{9}{§~7}{10--12}{Das Minimum eines Formensystems}{The minimum of a system of forms}
\URow{10}{§~8}{12--15}{Variation und Transformation linearer Formen}{Variation and transformation of linear forms}
\URow{11}{§~9}{16--18}{Ausführung besonderer Variationen}{Working out particular variations}
\URow{12}{§~10}{18--19}{Grenzfälle des Satzes über drei lineare ternäre Formen}{Limiting cases of the theorem on three ternary linear forms}
\ORow{B}{C2}{Zweites Kapitel. Zahlengitter in zwei Dimensionen}{Chapter Two. Number lattices in two dimensions}
\URow{13}{§~1}{20}{Geometrische Darstellung des Zahlengitters}{Geometric representation of the number lattice}
\URow{14}{§~2}{20--23}{Satz über zwei binäre lineare Formen}{A theorem on two binary linear forms}
\URow{15}{§~3}{23--24}{Strenge Begründung der oberen Grenze für das Minimum}{A rigorous justification of the upper bound for the minimum}
\URow{16}{§~4}{24--28}{Grenzfälle des Satzes über zwei binäre lineare Formen}{Limiting cases of the theorem on two binary linear forms}
\URow{17}{§~5}{28--30}{Allgemeiner Satz über konvexe Figuren mit Mittelpunkt}{A general theorem on convex figures with a center}
\URow{18}{§~6}{31--32}{Das Produkt zweier binärer linearer Formen}{The product of two binary linear forms}
\URow{19}{§~7}{32--36}{Verteilung der Gitterpunkte in einem Parallelogramm vom Inhalt 4}{Distribution of lattice points in a parallelogram of area 4}
\URow{20}{§~8}{36--39}{Eigenschaften der Lösungen von $|\xi\eta| < \frac{1}{2}$}{Properties of the solutions of $|\xi\eta| < \frac{1}{2}$}
\URow{21}{§~9}{39--40}{Die Kette der primitiven Lösungen}{The chain of the primitive solutions}
\URow{22}{§~10}{40--42}{Ketten mit Ende}{Chains with an end}
\URow{23}{§~11}{42--45}{Nichthomogene zerlegbare quadratische Ausdrücke}{Inhomogeneous decomposable quadratic expressions}
\URow{24}{§~12}{46--47}{Paare primitiver Lösungen}{Pairs of primitive solutions}
\URow{25}{§~13}{47--50}{Potenzsummen}{Sums of powers}
\URow{26}{§~14}{51--58}{Der Maximalwert für das Minimum von $|\xi|^p + |\eta|^p$}{The greatest value of the minimum of $|\xi|^p + |\eta|^p$}
\ORow{B}{C3}{Drittes Kapitel. Zahlengitter in drei Dimensionen}{Chapter Three. Number lattices in three dimensions}
\URow{27}{§~1}{59}{Definition des Zahlengitters in drei Dimensionen}{Definition of the number lattice in three dimensions}
\URow{28}{§~2}{60--61}{Theorem über konvexe Körper mit Mittelpunkt}{Theorem on convex bodies with a center}
\URow{29}{§~3}{61--63}{Grenzfälle des letzteren Theorems}{Limiting cases of the last theorem}
\URow{30}{§~4}{63--65}{Charakter der Oberfläche bei einem maximalen $M/2$-Körper}{The character of the surface of a maximal $M/2$-body}
\URow{31}{§~5}{65--66}{Die Anzahl der Seitenflächen eines maximalen $M$-Körpers}{The number of faces of a maximal $M$-body}
\URow{32}{§~6}{66--67}{Die Anzahl der Gitterpunkte auf einem $M$-Körper}{The number of lattice points on an $M$-body}
\URow{33}{§~7}{67--75}{Parallelepipede}{Parallelepipeds}
\URow{34}{§~8}{75--77}{Elliptische Zylinder}{Elliptic cylinders}
\URow{35}{§~9}{77--81}{Oktaeder}{Octahedra}
\URow{36}{§~10}{81--82}{Doppelkegel}{Double cones}
\URow{37}{§~11}{82--84}{Dichteste Lagerung kongruenter homologer Körper}{Densest packing of congruent homologous bodies}
\URow{38}{§~12}{84--87}{Analytischer Charakter der konvexen Körper}{Analytic character of convex bodies}
\URow{39}{§~13}{87--90}{Relative Dichte zweier Gitter}{Relative density of two lattices}
\URow{40}{§~14}{90--95}{Adaption eines Zahlengitters in bezug auf ein enthaltenes Gitter}{Adaptation of a number lattice with respect to a lattice contained in it}
\URow{41}{§~15}{95--97}{Dreifache Stufen}{Triple steps}
\URow{42}{§~16}{97--101}{Gitteroktaeder}{Lattice octahedra}
\URow{43}{§~17}{101--104}{Analytische Formulierung der Bedingungen für eine dichteste gitterförmige Lagerung kongruenter Körper im Raume}{Analytic formulation of the conditions for a densest lattice packing of congruent bodies in space}
\URow{44}{§~18}{105--111}{Dichteste Lagerung von Kugeln}{Densest packing of spheres}
\URow{45}{§~19}{111--113}{Arithmetische Folgerungen}{Arithmetic consequences}
\URow{46}{§~20}{113--117}{Anwendungen auf die Äquivalenztheorie der ternären quadratischen Formen}{Applications to the theory of equivalence of ternary quadratic forms}
\ORow{B}{C4}{Viertes Kapitel. Zur Theorie der algebraischen Zahlen}{Chapter Four. On the theory of algebraic numbers}
\URow{47}{§~1}{118--121}{Begriff der ganzen Zahl}{The notion of an integer}
\URow{48}{§~2}{121--125}{Der kubische Körper}{The cubic field}
\URow{49}{§~3}{125--127}{Diskriminante des Körpers}{The discriminant of the field}
\URow{50}{§~4}{127--130}{Eine Eigenschaft der Diskriminanten von Zahlkörpern}{A property of the discriminants of number fields}
\URow{51}{§~5}{130--133}{Endlichkeit der Anzahl der zu gegebener Diskriminante gehörigen Körper}{Finiteness of the number of fields with a given discriminant}
\URow{52}{§~6}{133}{Einheiten}{Units}
\URow{53}{§~7}{134--136}{Einheitswurzeln in einem Zahlkörper}{Roots of unity in a number field}
\URow{54}{§~8}{136--142}{Existenz der von Einheitswurzeln verschiedenen Einheiten in einem Körper}{Existence of units other than roots of unity in a field}
\URow{55}{§~9}{142--148}{Zusammenhang zwischen den Einheiten eines Körpers}{Relations among the units of a field}
\ORow{B}{C5}{Fünftes Kapitel. Zur Theorie der Ideale}{Chapter Five. On the theory of ideals}
\URow{56}{§~1}{149--153}{Teilbarkeit der ganzen Zahlen}{Divisibility of integers}
\URow{57}{§~2}{153--156}{Ideale}{Ideals}
\URow{58}{§~3}{156--158}{Basis eines Ideals}{Basis of an ideal}
\URow{59}{§~4}{158--160}{Norm eines Ideals}{Norm of an ideal}
\URow{60}{§~5}{160--161}{Äquivalente Ideale. Idealklassen}{Equivalent ideals. Ideal classes}
\URow{61}{§~6}{162--164}{Endlichkeit der Anzahl der Idealklassen}{Finiteness of the number of ideal classes}
\URow{62}{§~7}{164--167}{Beispiel}{Example}
\URow{63}{§~8}{167--171}{Multiplikation von Idealen}{Multiplication of ideals}
\URow{64}{§~9}{171--173}{Reziproke Idealklassen}{Reciprocal ideal classes}
\URow{65}{§~10}{173--175}{Teilbarkeit von Idealen}{Divisibility of ideals}
\URow{66}{§~11}{176--177}{Zerlegung von Idealen in Primideale}{Decomposition of ideals into prime ideals}
\URow{67}{§~12}{178--179}{Eindeutigkeit der Zerlegung von Idealen in Primideale}{Uniqueness of the decomposition of ideals into prime ideals}
\URow{68}{§~13}{179--181}{Restensystem nach einem Ideal}{System of residues modulo an ideal}
\URow{69}{§~14}{181--185}{Sätze über Normen von Idealen}{Theorems on norms of ideals}
\ORow{B}{C6}{Sechstes Kapitel. Annäherung komplexer Größen durch Zahlen des Körpers der dritten oder der vierten Einheitswurzeln}{Chapter Six. Approximation to complex quantities by numbers in the field of the third or the fourth roots of unity}
\URow{70}{§~1}{186--188}{Zahlengitter in vier Dimensionen und konvexe Körper in demselben}{The number lattice in four dimensions and convex bodies in it}
\URow{71}{§~2}{188--189}{Einführung des Imaginären}{Introducing imaginary quantities}
\URow{72}{§~3}{189--192}{Gitterpunkte auf einem $M$-Körper}{Lattice points on an $M$-body}
\URow{73}{§~4}{192--200}{Genaue Ermittlung der zulässigen Werte von $E$ im Falle des Zahlkörpers $K(i)$. Charakter vierfacher $M$-Körper}{Finding exactly which values of $E$ are admissible for the number field $K(i)$. Character of fourfold $M$-bodies}
\URow{74}{§~5}{200--202}{Satz über zwei binäre lineare Formen mit komplexen Variabeln für den Zahlkörper $K(i)$}{A theorem on two binary linear forms in complex variables for the number field $K(i)$}
\URow{75}{§~6}{202--216}{Genaue Bestimmung des Minimums von zwei binären linearen Formen mit komplexen Variabeln im Falle von $K(i)$}{Exact determination of the minimum of two binary linear forms in complex variables for $K(i)$}
\URow{76}{§~7}{216--219}{Endgültige Formulierung des Satzes über zwei binäre lineare Formen für $K(i)$}{Final formulation of the theorem on two binary linear forms for $K(i)$}
\URow{77}{§~8}{219--226}{Bestimmung der zulässigen Werte von $E$ im Falle von $K(j)$. Charakter vierfacher $M$-Körper}{Determining the admissible values of $E$ for $K(j)$. Character of fourfold $M$-bodies}
\URow{78}{§~9}{226--227}{Satz über zwei binäre lineare Formen mit komplexen Variabeln für $K(j)$}{Theorem on two binary linear forms in complex variables for $K(j)$}
\URow{79}{§~10}{227--232}{Genaue Bestimmung des Minimums von zwei binären linearen Formen im Falle von $K(j)$}{Exact determination of the minimum of two binary linear forms for $K(j)$}
\URow{80}{§~11}{232--235}{Endgültige Formulierung des Satzes über zwei binäre lineare Formen für $K(j)$}{Final formulation of the theorem on two binary linear forms for $K(j)$}
\URow{81}{}{236}{Berichtigungen}{Corrections}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterOriginal
\bookmark[dest=\DestPrefix\OrigCode-1,level=0]{\OrigName: the original text}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Widmung}
\DedicTitle{\Pg{III}HERRN\\ HEINRICH WEBER\\ PROFESSOR ZU STRASSBURG IM ELSASS\\ IN HERZLICHER VEREHRUNG\\ GEWIDMET}

\setcounter{footnote}{0}\PaperStart{2}{Vorwort}
\FrontTitle{\Pg{V}Vorwort.}

Der Urquell aller Mathematik sind die ganzen Zahlen. Dies verstehe ich nicht bloß in dem althergebrachten Sinne, daß auch der Begriff des Kontinuums sich aus der Betrachtung diskreter Mengen ableitet. Vielmehr denke ich bei diesen Worten an Ergebnisse neueren Datums. Die Beherrschung der Exponentialfunktion von der Kreisteilung aus, die Erfassung der elliptischen Funktionen mittels der Modulargleichungen lassen zuversichtlich glauben, daß die tiefsten Zusammenhänge in der Analysis arithmetischer Natur sind. Diese Zuversicht hat heute schon Erfolge gezeitigt. Nichtsdestoweniger sind die Theorien, die eines Tages solche Ahnungen in Gewißheit umwandeln sollen, noch weit davon entfernt, Gemeingut zu sein. Außerhalb eines engen Kreises deutscher Mathematiker ist die Zahlentheorie in den letzten Dezennien wenig gepflegt, wenig gefördert worden.

Wie mag es zugehen, daß so Viele von den eigenartigen, durch die Zahlentheorie ausgelösten Stimmungen kaum einen Hauch verspüren? Die Schöpfungen eines Gauß und anderer Großen sind zu erhaben. Für diejenigen, die nicht nur erbaut, auch ergötzt sein mögen, liegen zu wenig leicht einschmeichelnde Melodien in dieser gewaltigen Musik. Vielleicht ließen sich da Anhänger für die reinen Lehren der Arithmetik eher nach der Methode der Salutisten werben.

Von solchen Erwägungen her kam ich zu einer Art Metamorphose des klassischen Lehrgangs der Zahlentheorie. In einer durchaus elementar gehaltenen kleineren Vorlesung, die ich im Wintersemester 1903/4 hielt, rückte ich geometrische und analytische Problemstellungen in den Vordergrund und drang dabei doch ziemlich weit in die Theorie der algebraischen \Example{67}Zahlkörper ein. Es war von vornherein meine Absicht gewesen, die Vorlesung, die auch vieles neue brachte, zu veröffentlichen. Die Publikation zog sich wegen anderer Arbeiten hinaus. Herr Dr. A. Axer, einer meiner damaligen Zuhörer, hat seinerzeit mit großer Sorgfalt die Vorlesung ausgearbeitet und noch ein letztes Kapitel nach Aufzeichnungen in einem Manuskript von mir angefügt. Für seine wertvolle und treue Mitarbeit bin ich ihm zu großem Danke verpflichtet.

\KOpening{C1}{1}{\Pg{1}Erstes Kapitel.}{Anwendungen eines elementaren Prinzips.}{Erstes Kapitel. Anwendungen eines elementaren Prinzips}

Die Betrachtungen dieses Kapitels werden sich auf ein einfaches Prinzip stützen, von welchem Dirichlet seinerzeit mehrere tiefliegende Anwendungen gemacht hat; dasselbe lautet:

\emph{Wenn $n+1$ Dinge auf $n$ Fächer irgendwie verteilt werden, so muß es darunter mindestens ein Fach geben, welches mehr als ein Ding aufnimmt.}

\setcounter{footnote}{0}\PaperStart{3}{§ 1. Begriff der nächsten ganzen Zahl}
\SecTitle{§~1.}{Begriff der nächsten ganzen Zahl.}

Wir stellen uns das System der ganzen rationalen Zahlen in der üblichen Weise durch eine Skala äquidistanter Punkte auf einer unbegrenzten Geraden dar (\Go{\Here-fig-1}{Fig. 1}) und wollen festsetzen, daß zu jedem der entstandenen Intervalle von der absoluten Länge 1 etwa bloß der linke Endpunkt gerechnet werde; dann wird jeder Punkt der Geraden in \emph{ein} bestimmtes Intervall hineinversetzt, so daß sich zu jeder beliebig vorgegebenen reellen Größe $a$ zwei aufeinanderfolgende ganze Zahlen $x_0$ und $x_0+1$ derart eindeutig angeben lassen, daß
\FA{1-1}\[x_0 \leq a < x_0+1 \quad \text{oder} \quad 0 \leq a-x_0 < 1 \tag{1}\]
wird. Die Zahl $x$\Sic{1}, \emph{die nach links nächste Zahl von $a$}, heißt die \emph{größte ganze Zahl in $a$} und wird nach Gauß mit $[a]$ bezeichnet.
\Figs{\Fig{1}{Eine waagerechte Gerade mit Teilstrichen bei $-2$, $-1$, $0$, $1$, $2$ und weiter rechts bei $x_0$ und $x_1$; zwischen $x_0$ und $x_1$ ein längerer Strich mit der Bezeichnung $a$.}}

Zählt man dagegen zu jedem Intervalle dessen rechten Endpunkt und den linken nicht, so gehören eindeutig zu jedem beliebigen $a$ zwei ganze Zahlen $x_1-1$ und $x_1$, derart, daß
\FA{1-2}\[x_1-1 < a \leq x_1 \quad \text{oder} \quad 0 \leq x_1-a < 1 \tag{2}\]
ist; $x_1$ ist dann \emph{die \Example{12}nach rechts nächste ganze Zahl von $a$.}

$x_0$ und $x_1$ sind offenbar die Endpunkte \emph{eines} Intervalles, den Fall ausgenommen, wo $a$ eine ganze Zahl ist und sonach $x_0$ und $x_1$ in $a$ zusammenfallen.

\Pg{2}Es ist weiter evident, daß $a$ entweder eine ganze Zahl ist oder von einem und nur einem Endpunkte des Intervalls, in welchem es liegt, um weniger als $\frac{1}{2}$ absolut entfernt ist oder von jedem der Endpunkte um $\frac{1}{2}$ absteht. Sonach existiert zu $a$ immer eine ganze Zahl $x$ derart, daß
\FA{1-3}\[|x-a| \leq \frac{1}{2} \tag{3}\]
wird; sie ist eindeutig bestimmt, bis auf den Fall, wo $a \pm \frac{1}{2}$ ganze Zahlen sind und $x$ also zweier Werte fähig ist; sie möge die absolut nächste oder kurzweg \emph{die \Example{13}nächste ganze Zahl von $a$} heißen.

\setcounter{footnote}{0}\PaperStart{4}{§ 2. Annäherung an eine beliebige reelle Größe}
\SecTitle{§~2.}{\Example{2}Annäherung an eine beliebige reelle Größe.}

Ist $a$ eine beliebig gegebene reelle Größe, $y$ eine positive ganze Zahl, so gehört nach dem zuletzt Gesagten zu $ay$ eine ganze Zahl $x$ (unter Umständen gehören dazu zwei Zahlen $x$) derart, daß
\FA{1-4}\[|x-ay| \leq \frac{1}{2} \quad \text{oder} \quad \left|\frac{x}{y}-a\right| \leq \frac{1}{2y} \tag{4}\]
wird. Die letztere Ungleichung besagt, daß zu $a$ sich eine rationale Zahl mit dem Nenner $y$ derart angeben läßt, daß der Unterschied zwischen letzterer und $a$ dem Betrage nach die Größe $\frac{1}{2y}$ nicht überschreitet. Auf diese Weise kann man der Größe $a$ durch rationale Zahlen beliebig nahe kommen, indem man nur $y$ groß genug wählt.

Zu einer Verstärkung dieser Annäherung führt die folgende Überlegung: Wir teilen das Intervall $\overline{01}$ in $t$ gleiche Teilintervalle ($t \geq 2$), die, wenn wir zu einem jeden dessen linken Endpunkt, nicht aber den rechten zählen, untereinander vollständig getrennt sind und in ihrer Gesamtheit die ganze Strecke $\overline{01}$, zu welcher ebenfalls bloß der linke Endpunkt 0, nicht aber der rechte 1 zu zählen ist, zusammensetzen (\Go{\Here-fig-2}{Fig. 2}). Sonach muß jede in diese Strecke fallende Größe $\xi$ eine und nur eine der folgenden Ungleichungen erfüllen:
\FA{1-5}\[0 \leq \xi < \frac{1}{t}, \quad \frac{1}{t} \leq \xi < \frac{2}{t}, \quad \cdots, \quad \frac{t-1}{t} \leq \xi < 1. \tag{5}\]
Es sei nun $x$ die nach rechts nächste ganze Zahl von $ay$:
\[0 \leq x-ay < 1;\]
dann muß $x-ay$ einer der Ungleichungen \FR{1-5}{(5)} genügen. Wir lassen $y$ die Werte $0, 1, 2, \cdots, t$ durchlaufen; da die so entstandenen $t+1$ Größen $x-ay$ in den $t$ Teilintervallen Unterkunft finden müssen, so \Pg{3}wird es nach dem an die Spitze dieses Kapitels gestellten Prinzip mindestens ein Teilintervall geben, welches mehr als eine dieser Größen aufnimmt. Ein solches sei etwa das $h$-te und $x'-ay'$, $x''-ay''$ seien zwei von den in dasselbe fallenden Größen; dann ist
\[\frac{h-1}{t} \leq x'-ay' < \frac{h}{t}, \quad \frac{h-1}{t} \leq x''-ay'' < \frac{h}{t}.\]
Hierbei sei $y'' > y'$. Aus diesen Ungleichungen folgt durch Subtraktion
\[-\frac{1}{t} < x''-x'-a(y''-y') < \frac{1}{t}.\]
Wird hier
\[x''-x' = x, \quad y''-y' = y\]
gesetzt, wobei $y$ offenbar eine der Zahlen $1, 2, \cdots, t$ ist, so hat man:
\[|x-ay| < \frac{1}{t} \quad \text{oder} \quad \left|\frac{x}{y}-a\right| < \frac{1}{ty},\]
und a fortiori
\FA{1-6}\[\left|\frac{x}{y}-a\right| < \frac{1}{y^2}. \tag{6}\]
Diese Formeln liefern das folgende Theorem:
\Figs{\Fig{2}{Eine waagerechte Strecke von $0$ bis $1$ mit Teilstrichen bei $1/t$, $2/t$, $3/t$, einem unbezeichneten Teilstrich weiter rechts und Teilstrichen bei $\frac{t-2}{t}$ und $\frac{t-1}{t}$.}}

\AtKey{\Here-th-t-I}I. \emph{Zu einer beliebigen Größe $a$ und einer ganzen positiven Zahl $t$ läßt sich mindestens ein Paar von ganzen Zahlen $x$, $y$, deren letztere in den Grenzen 1, $t$ liegt, derart angeben, daß $|x-ay| < 1/t$} wird.

Hiermit ist eine rationale Zahl $x/y$ gewonnen, die der Größe $a$ um weniger als $1/y^2$ absolut nahekommt, welche Annäherung von stärkerer Ordnung ist als die vorherige.

\setcounter{footnote}{0}\PaperStart{5}{§ 3. Anwendung auf lineare Diophantische Gleichungen}
\SecTitle{§~3.}{Anwendung auf lineare \Example{15}Diophantische Gleichungen.}

Es seien $R$, $S$, $r$, $s$ positive ganze Zahlen, $R/S = r/s$ und zwar so, daß mittelst $r$ und $s$ dieses Verhältnis in kleinstmöglichen ganzen Zahlen ausgedrückt ist, alsdann liefert das letzte Theorem einen einfachen Existenzbeweis für die Lösungen der linearen Diophantischen Gleichung
\FA{1-7}\[sX-rY = 1. \tag{7}\]
Für $s = 1$ liegt die Lösung $X = 1$, $Y = 0$ auf der Hand; denken wir uns daher $s > 1$. Auf das erwähnte Theorem bezugnehmend, setzen wir $a = r/s$, $t = s-1$; dann gibt es einen Bruch $x/y$, wobei $1 \leq y \leq s-1$, welcher der folgenden Ungleichung genügt:
\[\left|\frac{x}{y}-\frac{r}{s}\right| < \frac{1}{(s-1)y},\]
oder
\[|sx-ry| < 1+\frac{1}{s-1},\]
\Pg{4}oder auch, da $1/(s-1)$ höchstens den Wert 1 hat, links aber eine ganze Zahl steht:
\[|sx-ry| \leq 1.\]
Die links stehende Größe muß also entweder $= 0$ oder $= 1$ sein; ersteres kann nicht stattfinden, da $r/s$ in kleinsten Zahlen ausgedrückt, hier aber $y \leq s-1$ ist; daher gilt notwendig
\[|sx-ry| = 1,\]
oder, wenn $\varepsilon$ das Vorzeichen der Zahl $sx-ry$ bedeutet:
\[\varepsilon(sx-ry) = 1.\]
Hiermit ist aber eine Lösung der vorgelegten Gleichung gegeben, und zwar:
\FA{1-8}\[X = \varepsilon x, \quad Y = \varepsilon y. \tag{8}\]
Wird nun $R = dr$, $S = ds$ gesetzt und \FR{1-7}{(7)} mit $d$ multipliziert, so zeigt sich, daß $d$ eine ganze Zahl sein muß; $d$ heißt der \emph{größte gemeinsame Teiler} von $R$ und $S$, und $r$ und $s$ heißen \emph{\Example{63}teilerfremd.}

\setcounter{footnote}{0}\PaperStart{6}{§ 4. Zirkulare Anordnung von Intervallen}
\SecTitle{§~4.}{\Example{68}Zirkulare Anordnung von Intervallen.}

Wir zeichnen (\Go{\Here-fig-3}{Fig. 3}) neben der Zahlengeraden einen dieselbe im Nullpunkte berührenden Kreis vom Radius $1/2\pi$ und denken uns beide Äste der Geraden, den positiven und den negativen, in entgegengesetzten Richtungen um den Kreis gewickelt. Sodann bildet sich jeder Punkt $a$ der Geraden in einem Punkte $b$ der Kreisperipherie ab; $b$ ist dann zu gleicher Zeit Abbild aller Zahlen, die sich von $a$ um eine ganze Zahl unterscheiden. So bilden sich die ganzen Zahlen selbst alle im Nullpunkte 0 ab. Der Bogen $0b$ stellt, in positiver Richtung gemessen, die Größe $a-[a]$ dar.

Die durch eine solche Abbildung gewonnene Anordnung des Kontinuums aller reellen Werte längs der Peripherie eines Kreises wollen wir die \emph{zirkulare Anordnung} des Kontinuums nennen.

Es seien $t$ Größen $a_1, a_2, \cdots, a_t$ ($t \geq 2$) durch Punkte auf der Geraden gegeben. Wir bilden dieselben auf den Kreisumfang in der obigen Weise ab und bezeichnen die Abbilder in der Reihenfolge, wie sie entlang der Peripherie vom Nullpunkte ab in positiver Richtung auftreten, mit $b_1, b_2, \cdots, b_t$; eventuell zusammenfallende Punkte sollen in dieser Folge nebeneinander stehen. Sodann wird es unter den Bogenstücken \Pg{5}
\[b_1 b_2,\ b_2 b_3,\ \cdots,\ b_{t-1} b_t,\ b_t b_1,\]
in welche der Kreisumfang zerfällt, mindestens eines geben, das die Länge $1/t$ nicht überschreitet; so sei etwa
\FA{1-9}\[0 \leq \operatorname{arc} b_{h-1} b_h \leq \frac{1}{t}. \tag{9}\]
Für das \emph{kleinste} aller Bogenstücke wird in dieser Ungleichung rechts sicherlich nur das Ungleichheitszeichen gelten, außer, wenn alle Bogenstücke gleich lang sind und sonach für alle das Gleichheitszeichen gilt. In dem ersteren Falle seien $a'$, $a''$ jene von den gegebenen Größen, welche sich in $b_{h-1}$ resp. $b_h$ abbilden; dann ist
\[\operatorname{arc} 0 b_{h-1} = a' - [a'], \quad \operatorname{arc} 0 b_h = a'' - [a''],\]
mithin
\[\operatorname{arc} b_{h-1} b_h = a'' - a' + [a'] - [a''];\]
es existiert somit eine ganze Zahl $x = [a'] - [a'']$, welche der Ungleichung
\FA{1-10}\[0 \leq a'' - a' + x < \frac{1}{t} \tag{10}\]
genügt. Im zweiten Falle haben wir:
\FA{1-11}\[\operatorname{arc} b_{i-1} b_i = \frac{1}{t} \qquad (i = 1, 2, 3, \cdots, t;\ b_0 = b_t), \tag{11}\]
daher für beliebige $i$, $k$:
\[\operatorname{arc} b_i b_k = \frac{k - i}{t},\]
und in der Folge für beliebige zwei $a'$, $a''$ unter den gegebenen Größen $a$:
\FA{1-12}\[a'' - a' = \frac{l}{t}, \tag{12}\]
worin $l$ eine jeweils bestimmte nicht durch $t$ teilbare ganze Zahl bedeutet.
\Figs{\Fig{3}{Eine senkrechte Gerade mit Teilstrichen bei $+1$, $a$, $0$, $a-1$, $-1$ (von oben nach unten) und zwei nach oben gerichteten Pfeilen links daneben; links berührt ein Kreis die Gerade im Punkte $0$, auf ihm ist links oben der Punkt $b$ bezeichnet, und zwei gebogene Pfeile am Kreis zeigen den Umlauf gegen den Uhrzeigersinn an.}}

Diese Betrachtung liefert somit den Satz:

\AtKey{\Here-th-t-II}II. \emph{Unter $t$ beliebig gegebenen reellen Größen $a_1$, $a_2$, $\cdots$, $a_t$ gibt es entweder mindestens ein Paar, $a'$, $a''$, welches bei entsprechend gewähltem ganzzahligem $x$ die Ungleichung}
\[0 \leq a'' - a' + x < \frac{1}{t}\]
\emph{erfüllt, oder es gehört zu jedem $a'$ ein $a''$ derart, daß bei jedesmal geeignet gewähltem ganzzahligem $x$}
\FA{1-13}\[a'' - a' + x = \frac{1}{t} \tag{13}\]
\emph{wird.}

\Pg{6}Nimmt man speziell $a_{y+1} = ay\,(y = 0, 1, 2, \cdots, t - 1)$ an und bezeichnet die dem $a'$ bzw. $a''$ entsprechende Größe mit $ay'$ bzw. $ay''$, so geht die Ungleichung \FR{1-10}{(10)} in die folgende über:
\[0 \leq x - a\,(y' - y'') < \frac{1}{t},\]
oder, wenn
\[y' - y'' = y \qquad (-(t - 1) \leq y \leq t - 1,\ y \neq 0)\]
gesetzt wird:
\FA{1-14}\[0 \leq x - ay < \frac{1}{t}; \tag{14}\]
und wenn man hier, so oft $y$ negativ wird, die Vorzeichen umkehrt, wie folgt:
\FA{1-15}\[0 \geq -x - a\,(-y) > -\frac{1}{t}, \tag{15}\]
hernach $-x$ durch $x$, $-y$ durch $y$ ersetzt, so lassen sich die Ungleichungen \FR{1-14}{(14)}, \FR{1-15}{(15)} in die eine
\FA{1-16}\[|x - ay| < \frac{1}{t} \tag{16}\]
zusammenfassen, wobei $y$ eine positive Zahl $\leq t - 1$ ist.

Der Fall \FR{1-12}{(12)} hingegen erfordert hier, wo unter den gegebenen Zahlen $ay$ jedenfalls die Null vorkommt, daß \emph{alle} $t - 1$ anderen Zahlen $ay$ gebrochene Zahlen sind, aber $at$ ganz ist, woraus folgt, daß $a$ selbst ein nicht reduzierbarer Bruch vom Nenner $t$ ist; und in diesem Falle findet die Gleichung \FR{1-13}{(13)} statt, welche hier die Form
\[x - ay = \frac{1}{t}, \qquad (-(t - 1) \leq y \leq t - 1,\ y \neq 0)\]
oder
\FA{1-17}\[|x - ay| = \frac{1}{t}, \qquad (1 \leq y \leq t - 1) \tag{17}\]
annimmt. Der Satz \Go{\Here-th-t-II}{II} sagt sonach im Falle $a_{y+1} = ay\,(y = 0, 1, 2, \cdots, t - 1)$ im Wesen dasselbe aus, was der Satz \Go{\Here-th-t-I}{I}, nur mit dem Unterschiede, daß die obere Grenze des $y$ dort $t$, hier $t - 1$ ist, ferner, daß andererseits $|x - ay|$ dort immer unterhalb $1/t$ herabgedrückt werden kann, hier aber nur bis auf den bezeichneten Ausnahmefall, in welchem $|x - ay| = 1/t$ ist.

\setcounter{footnote}{0}\PaperStart{7}{§ 5. Angenäherte Darstellung zweier Größen}
\SecTitle{§~5.}{Angenäherte Darstellung zweier Größen.}

Um eine gleichzeitige Annäherung durch Brüche mit gleichem Nenner an zwei gegebene Größen $a$, $b$ anzubahnen, nehmen wir eine ganze Zahl $z$ an, bezeichnen mit $x$ bzw. $y$ die nach rechts nächste ganze Zahl von $az$ bzw. $bz$, so daß also
\[0 \leq x - az = \xi < 1, \quad 0 \leq y - bz = \eta < 1\]
\Pg{7}ist, und teilen die Strecke $\overline{01}$ ebenso, wie im \Go{\Here-4}{§ 2}, in $t$ gleiche Teilintervalle, so daß dann $\xi$ wie $\eta$ für sich je einer der Ungleichungen
\[\begin{gathered} 0 \leq \begin{matrix} \xi \\ \eta \end{matrix} < \frac{1}{t}, \quad \frac{1}{t} \leq \begin{matrix} \xi \\ \eta \end{matrix} < \frac{2}{t}, \quad \cdots, \\ \frac{t - 1}{t} \leq \begin{matrix} \xi \\ \eta \end{matrix} < 1 \end{gathered}\]
genügen. Lassen wir nun $z$ die Werte $0, 1, 2, \cdots, t^2$ durchlaufen, so entspricht jedem $z$ ein bestimmtes Größenpaar $\xi$, $\eta$ und hiermit eine Kombination derjenigen zwei unter den bezeichneten Teilintervallen, in denen die betreffenden $\xi$, $\eta$ bzw. liegen. Da nur $t^2$ verschiedene solche Kombinationen möglich sind, $z$ aber $t^2 + 1$ Werte annimmt, so muß es mindestens eine Kombination geben, welcher zwei Werte von $z$, etwa $z'$, $z''$ entsprechen, so daß die zugehörigen Werte $\xi'$, $\xi''$ einerseits und $\eta'$, $\eta''$ andererseits in je ein und dasselbe Intervall fallen. Es seien dies das $h$-te resp. $k$-te Intervall (\Go{\Here-fig-4}{Fig. 4}); dann haben wir:
\[\begin{gathered} \frac{h - 1}{t} \leq \xi' = x' - az' < \frac{h}{t}, \quad \frac{k - 1}{t} \leq \eta' = y' - bz' < \frac{k}{t}, \\ \frac{h - 1}{t} \leq \xi'' = x'' - az'' < \frac{h}{t}, \quad \frac{k - 1}{t} \leq \eta'' = y'' - bz'' < \frac{k}{t}, \end{gathered}\]
woraus durch Subtraktion
\[-\frac{1}{t} < x'' - x' - a\,(z'' - z') < \frac{1}{t}, \quad -\frac{1}{t} < y'' - y' - b\,(z'' - z') < \frac{1}{t}\]
folgt, oder, wenn
\[x'' - x' = x, \quad y'' - y' = y, \quad z'' - z' = z\]
gesetzt werden:
\FA{1-18}\[|x - az| < \frac{1}{t}, \quad |y - bz| < \frac{1}{t}, \tag{18}\]
wobei
\FA{1-19}\[1 \leq z \leq t^2 \tag{19}\]
ist, --- oder auch
\[\left|\frac{x}{z} - a\right| < \frac{1}{tz}, \quad \left|\frac{y}{z} - b\right| < \frac{1}{tz},\]
und a fortiori
\[\left|\frac{x}{z} - a\right| < \frac{1}{z^{\frac{3}{2}}}, \quad \left|\frac{y}{z} - b\right| < \frac{1}{z^{\frac{3}{2}}}.\]
\Figs{\Fig{4}{Ein quadratisches Schema aus drei Zeilen und drei Spalten, über den Spalten die Bezeichnungen $0 \leq \xi < 1/3$, $1/3 \leq \xi < 2/3$, $2/3 \leq \xi < 1$, links neben den Zeilen $0 \leq \eta < 1/3$, $1/3 \leq \eta < 2/3$, $2/3 \leq \eta < 1$; im mittleren Feld der ersten Zeile steht $\xi, \eta$.}}

Hiermit ist das folgende Theorem gewonnen:

\AtKey{\Here-th-t-III}III. \emph{Zu zwei beliebig vorgegebenen Größen $a$, $b$ und einer ganzen positiven Zahl $t$ kann man immer mindestens eine in den Grenzen $1$,} \Pg{8}\emph{$t^2$ gelegene ganze Zahl $z$ und dazu zwei andere ganze Zahlen $x$, $y$ derart angeben, daß gleichzeitig die Ungleichungen bestehen:}
\[|x - az| < \frac{1}{t}, \quad |y - bz| < \frac{1}{t}.\]

Hierdurch sind also rationale Zahlen $x/z$ und $y/z$ gewonnen, die den Größen $a$ und $b$ bzw. um weniger als $1/z^{\frac{3}{2}}$ absolut nahekommen.

Man sieht ohne weiteres, wie dieser Satz auf beliebig viele gegebene Größen ausgedehnt werden kann. In der allgemeinen Fassung lautet er, wie folgt:

\AtKey{\Here-th-t-IIIp}III$'$. \emph{Zu $n$ gegebenen Größen $a_1$, $a_2$, $\ldots$, $a_n$ und einer positiven ganzen Zahl $t$ kann man immer mindestens eine in den Grenzen $1$, $t^n$ liegende ganze Zahl $z$ und dazu $n$ andere ganze Zahlen $x_1$, $x_2$, $\ldots$, $x_n$ derart angeben, daß}
\FA{1-20}\[\begin{gathered} |x_i - a_i z| < \frac{1}{t} \ \text{\emph{ und a fortiori }} \ \left|\frac{x_i}{z} - a_i\right| < \frac{1}{z^{1 + \frac{1}{n}}} \\ (i = 1, 2, 3, \ldots, n) \end{gathered} \tag{20}\]
\emph{wird.}

Wir wollen die Ungleichungen \FR{1-18}{(18)} unter Hinzufügung des Gleichheitszeichens zum Ungleichheitszeichen folgendermaßen schreiben:
\[|tx - atz| \leq 1, \quad |ty - btz| \leq 1,\]
und gemäß \FR{1-19}{(19)}
\[\left|\frac{z}{t^2}\right| \leq 1\]
als dritte Ungleichung hinzufügen; dann läßt sich das Theorem \Go{\Here-th-t-III}{III} so formulieren:

\AtKey{\Here-th-t-IIIpp}III$''$. \emph{Es gibt mindestens ein System von ganzzahligen Werten $x$, $y$, $z$, die nicht alle gleichzeitig verschwinden und den drei linearen Formen}
\FA{1-21}\[\xi = tx - atz, \quad \eta = ty - btz, \quad \zeta = \frac{1}{t^2}\,z \tag{21}\]
\emph{mit der Determinante}
\[\begin{vmatrix} t, & 0, & -at \\ 0, & t, & -bt \\ 0, & 0, & \frac{1}{t^2} \end{vmatrix} = 1\]
\emph{Werte erteilen, deren Beträge die \Example{22}Einheit nicht übersteigen.}

Dieser Satz ist bloß ein Spezialfall eines viel allgemeineren Satzes, welcher den Gegenstand der nächstfolgenden Paragraphen bilden soll.

\setcounter{footnote}{0}\PaperStart{8}{§ 6. Satz über drei ternäre lineare Formen}
\SecTitle{\Pg{9}§~6.}{Satz über drei ternäre lineare Formen.}

Der allgemeine Satz lautet:

\AtKey{\Here-th-t-IV}IV. \emph{Zu drei reellen linearen Formen dreier Variabeln,}
\FA{1-22}\[\begin{aligned} \xi &= ax + by + cz, \\ \eta &= a'x + b'y + c'z, \\ \zeta &= a''x + b''y + c''z, \end{aligned} \tag{22}\]
\emph{mit der Determinante $1$ lassen sich immer ganzzahlige Werte $x$, $y$, $z$, die nicht sämtlich verschwinden, derart angeben, daß für dieselben}
\FA{1-23}\[|\xi| \leq 1, \quad |\eta| \leq 1, \quad |\zeta| \leq 1 \tag{23}\]
\emph{wird.}

Dieser Satz läßt sich auch auf Formen \FR{1-22}{(22)} mit beliebiger nicht verschwindender Determinante $\Delta$ in der Weise übertragen, daß in \FR{1-23}{(23)} die Einheit durch $\left|\sqrt[3]{\Delta}\right|$ ersetzt wird; denn steht er einmal für Formen mit der Determinante $1$ fest und haben $\xi$, $\eta$, $\zeta$ die Determinante $\Delta \neq 0$, so ist er auf die Formen $\xi/\sqrt[3]{\Delta}$, $\eta/\sqrt[3]{\Delta}$, $\zeta/\sqrt[3]{\Delta}$, deren Determinante offenbar $1$ ist, anwendbar: alsdann existiert ein ganzzahliges, von $(0, 0, 0)$ verschiedenes Wertesystem $(x, y, z)$, für welches
\[\left|\frac{\xi}{\sqrt[3]{\Delta}}\right|, \quad \left|\frac{\eta}{\sqrt[3]{\Delta}}\right|, \quad \left|\frac{\zeta}{\sqrt[3]{\Delta}}\right| \leq 1,\]
also
\[|\xi|, \quad |\eta|, \quad |\zeta| \leq \left|\sqrt[3]{\Delta}\right|\]
wird.

Für den Satz \Go{\Here-th-t-IV}{IV} sind drei \Example{66}wesentlich verschiedene Beweise bekannt geworden. Der eine beruht auf geometrischen Betrachtungen, die mich auf den Satz geführt haben, und ist sehr durchsichtig, setzt aber gewisse geometrische Begriffe voraus, auf die wir erst in den nächstfolgenden Kapiteln eingehen wollen; einen anderen, arithmetischen Beweis hat Hurwitz (Göttinger Nachrichten, Math.-phys. Kl., 1897, p. 139) gegeben; der dritte, der in den folgenden Zeilen entwickelt werden soll, beruht wesentlich auf einer Idee von Hilbert.

Wir beweisen den Satz zunächst für folgende drei spezielle Formen mit der Determinante $1$:
\FA{1-24}\[\xi = \frac{x}{t_1}, \quad \eta = \frac{y}{t_2}, \quad \zeta = Ax + By + t_1 t_2 z, \tag{24}\]
worin $t_1$, $t_2$ ganze positive Zahlen und $A$, $B$ beliebige reelle Größen sind, --- und führen sodann durch gewisse Kontinuitätsbetrachtungen den allgemeinen Fall auf diesen speziellen zurück.

\Pg{10}Um den Satz \Go{\Here-th-t-IV}{IV} für die Formen \FR{1-24}{(24)} zu beweisen, lassen wir $x$ die Werte $0, 1, 2, \ldots, t_1$ und unabhängig davon $y$ die Werte $0, 1, 2, \ldots, t_2$ durchlaufen. Jede der so entstehenden $(t_1 + 1)(t_2 + 1)$ Kombinationen $(x, y)$ erteilt der Größe $-(Ax + By)/t_1 t_2$ einen bestimmten Wert, zu welchem wir die nach rechts benachbarte Zahl $z$ suchen, so daß jedesmal
\[0 \leq z + \frac{Ax + By}{t_1 t_2} < 1,\]
also für jedes so erhaltene Wertesystem $(x, y, z)$
\[0 \leq \zeta < t_1 t_2\]
wird. Da auf diese Weise $(t_1 + 1)(t_2 + 1)$ Werte von $\zeta$ hervorgehen, welche sämtlich in dem Intervall von $0$ bis $t_1 t_2$ liegen, dieses Intervall aber nur $t_1 t_2$ Teilintervalle von der Länge $1$ besitzt, so müssen in mindestens einem der letzteren nicht weniger als zwei Werte von $\zeta$ zu liegen kommen. So sei etwa:
\[\begin{aligned} h &\leq \zeta' = Ax' + By' + t_1 t_2 z' \quad < h + 1, \\ h &\leq \zeta'' = Ax'' + By'' + t_1 t_2 z'' \quad < h + 1. \end{aligned}\]
Hieraus folgt durch Subtraktion:
\FA{1-25}\[|\zeta'' - \zeta'| < 1. \tag{25}\]
Setzen wir nun
\[x'' - x' = x, \quad y'' - y' = y, \quad z'' - z' = z,\]
wobei offenbar
\FA{1-26}\[0 \leq |x| \leq t_1, \quad 0 \leq |y| \leq t_2 \tag{26}\]
ist, so wird:
\FA{1-27}\[|\zeta'' - \zeta'| = |Ax + By + t_1 t_2 z| < 1 \tag{27}\]
und hiermit sind drei ganzzahlige Werte $x$, $y$, $z$ gewonnen, für welche nach \FR{1-26}{(26)}, \FR{1-27}{(27)}, \FR{1-24}{(24)}
\[|\xi| \leq 1, \quad |\eta| \leq 1, \quad |\zeta| < 1\]
wird. Dabei können diese Werte $x$, $y$, $z$ nicht sämtlich verschwinden, denn wären auch nur $x$, $y$ beide gleich $0$, so würde dies bedeuten, daß die beiden Kombinationen $(x', y')$, $(x'', y'')$ miteinander identisch sind, was ausgeschlossen ist.

Demnach ist unser Satz für den Spezialfall \FR{1-24}{(24)} bewiesen.

\setcounter{footnote}{0}\PaperStart{9}{§ 7. Das Minimum eines Formensystems}
\SecTitle{§~7.}{Das Minimum eines Formensystems.}

Der weitere Gang des Beweises erfordert die Entwicklung einer Reihe von vorbereitenden Tatsachen und Begriffen, deren erster das \Pg{11}\emph{Minimum} eines linearen Formensystems für ganzzahlige Werte der Variabeln sein soll.

Es sei das allgemeine Formensystem \FR{1-22}{(22)} mit der Determinante $1$ vorgelegt und $g$ sei der größte unter den Beträgen der Koeffizienten dieses Formensystems:
\FA{1-28}\[|a|, \; |b|, \; \ldots, \; |c''| \leq g. \tag{28}\]
Setzt man beliebige zwei der Variabeln $x$, $y$, $z$ gleich $0$, die dritte gleich $1$, so wird jede der drei Formen sichtlich gleich einem ihrer Koeffizienten, also gleichfalls
\FA{1-29}\[|\xi|, \; |\eta|, \; |\zeta| \leq g. \tag{29}\]
Hiermit ist die Existenz solcher ganzzahliger Werte $x$, $y$, $z$ klar gelegt, die nicht alle Null sind und den drei Formen Werte $\xi$, $\eta$, $\zeta$ erteilen, welche dem absoluten Betrage nach die Größe $g$ nicht übersteigen; diese letzteren Werte können auch nicht alle drei zugleich verschwinden, denn solches tritt wegen Nichtverschwindens der Determinante von \FR{1-22}{(22)} nur für $x = 0$, $y = 0$, $z = 0$ ein, das letztere Wertesystem kommt aber hier nicht in Betracht.

Um nun Schranken zu finden, innerhalb deren die Größen $x$, $y$, $z$ überhaupt liegen müssen, wenn irgendwie die Ungleichungen \FR{1-29}{(29)} bestehen sollen, lösen wir die Formen \FR{1-22}{(22)} nach $x$, $y$, $z$ auf:
\FA{1-30}\[\begin{aligned} x &= \alpha\xi + \alpha'\eta + \alpha''\zeta, \\ y &= \beta\xi + \beta'\eta + \beta''\zeta, \\ z &= \gamma\xi + \gamma'\eta + \gamma''\zeta, \end{aligned} \tag{30}\]
worin $\alpha$, $\beta$, $\ldots$, $\gamma''$ \Example{65}Unterdeterminanten von
\[\Delta = \begin{vmatrix} a, & b, & c \\ a', & b', & c' \\ a'', & b'', & c'' \end{vmatrix}\]
sind. Da wegen \FR{1-28}{(28)} jede solche Unterdeterminante absolut genommen $\leq 2g^2$ sein muß, so haben die Gleichungen \FR{1-30}{(30)} und die Ungleichungen \FR{1-29}{(29)} notwendig zur Folge:
\FA{1-31}\[|x|, \; |y|, \; |z| \leq 6g^3. \tag{31}\]
Hiermit sind in $-6g^3$, $6g^3$ Schranken der verlangten Art gefunden. Es gibt sonach bloß eine endliche Anzahl von solchen ganzzahligen Wertesystemen $(x, y, z)$, welche die Ungleichungen \FR{1-29}{(29)} bewirken, und wir denken uns diese Wertesysteme aus der Gesamtheit der zwischen den besagten Schranken liegenden ganzzahligen Werte $x$, $y$, $z$ herausgesucht, doch unter Ausschluß des Wertesystems $(0, 0, 0)$.

\Pg{12}Es möge nun $\varphi(x, y, z)$ den größten, resp. einen der größten unter den drei einem vorgegebenen Wertesystem $(x, y, z)$ entspringenden Beträgen $|\xi|$, $|\eta|$, $|\zeta|$ bedeuten. Dann wird für die soeben ausgeschiedenen ganzzahligen Wertesysteme $(x, y, z)$ und nur für diese,
\[0 < \varphi(x, y, z) \leq g\]
sein. Unter diesen zugehörigen $\varphi$, deren es eine endliche Anzahl, und zwar mindestens eins gibt, muß es einen kleinsten Wert geben, der sicher von $0$ verschieden ist und eventuell auch für mehrere der Systeme $(x, y, z)$ herauskommen kann; dieses kleinste $\varphi$ wollen wir das \emph{\Example{43}Minimum des Formensystems} $\xi$, $\eta$, $\zeta$ (scil. für ganzzahlige Werte der Variabeln) nennen. Die Existenz desselben ist durch die vorstehende Betrachtung dargetan; zugleich ist festgestellt worden, daß es $\leq g$ ist und bei Werten $x$, $y$, $z$ eintritt, die jedenfalls in den Schranken $-6g^3$, $6g^3$ liegen.

Der Beweis des Satzes \Go{\Here-th-t-IV}{IV} wird nunmehr darauf hinauslaufen, zu zeigen, daß das Minimum des Formensystems \FR{1-22}{(22)} den Wert $1$ nicht überschreiten kann; für das spezielle System \FR{1-24}{(24)} ist dies bereits bewiesen.

\setcounter{footnote}{0}\PaperStart{10}{§ 8. Variation und Transformation linearer Formen}
\SecTitle{§~8.}{Variation und Transformation linearer Formen.}

Wir zeigen zunächst, daß das \emph{Minimum sich kontinuierlich ändert, wenn man die Koeffizienten der drei Formen kontinuierlichen Änderungen unterwirft.} Wir variieren die Koeffizienten $a$, $b$, $\ldots$, $c''$ bzw. um Größen $\delta a$, $\delta b$, $\ldots$, $\delta c''$, deren Beträge unterhalb einer positiven Grenze $\varepsilon$ liegen mögen:
\FA{1-32}\[|\delta a|, \; |\delta b|, \; \ldots, \; |\delta c''| < \varepsilon; \tag{32}\]
wir bezeichnen dies als eine \emph{Variation $< \varepsilon$ der Formen} $\xi$, $\eta$, $\zeta$. Es sei nebenbei bemerkt, daß, wenn wir eine willkürliche erste Variation $< \varepsilon$ vorgenommen haben und dabei $\varepsilon_0$ der größte unter den Beträgen $|\delta a|$, $|\delta b|$, $\ldots$, $|\delta c''|$ ist, wir an dem so gewonnenen neuen Formensystem alsdann noch eine ganz beliebige Variation $< \varepsilon - \varepsilon_0$ vornehmen können und dabei das Resultat gleichbedeutend mit einer Variation $< \varepsilon$ von $\xi$, $\eta$, $\zeta$ sein wird. Haben wir nun eine Variation $< \varepsilon$ an $\xi$, $\eta$, $\zeta$ ausgeführt und bezeichnen mit $\xi^*$, $\eta^*$, $\zeta^*$ die dadurch aus $\xi$, $\eta$, $\zeta$ hervorgegangenen Formen, mit $\delta\xi$, $\delta\eta$, $\delta\zeta$ dagegen die Änderungen, welche die gegebenen Formen dabei erfahren haben, so ist
\FA{1-33}\[\begin{aligned} \xi^* &= \xi + \delta\xi = (a + \delta a)x + (b + \delta b)y + (c + \delta c)z, \\ \eta^* &= \eta + \delta\eta = (a' + \delta a')x + (b' + \delta b')y + (c' + \delta c')z, \\ \zeta^* &= \zeta + \delta\zeta = (a'' + \delta a'')x + (b'' + \delta b'')y + (c'' + \delta c'')z. \end{aligned} \tag{33}\]

\Pg{13}Es sei nun $M$ das Minimum der ursprünglichen, $M^*$ jenes der variierten Formen. Wir wollen unter $x, y, z$ solche ganzzahlige Werte der Variabeln verstehen, für welche das Minimum $M$ eintritt; dann müssen dieselben, sobald die Voraussetzung \FR{1-28}{(28)} getroffen ist, nach \Go{\Here-9}{§ 7} der Ungleichung
\FA{1-34}\[|x|, \; |y|, \; |z| \leq 6g^3 \tag{34}\]
genügen. Mit Rücksicht darauf und auf \FR{1-32}{(32)} folgt aus \FR{1-33}{(33)} für dieses Wertesystem $(x, y, z)$:
\[|\xi^*|, \; |\eta^*|, \; |\zeta^*| < M + 18\varepsilon g^3,\]
umsomehr also
\FA{1-35}\[M^* < M + 18\varepsilon g^3. \tag{35}\]

Analog seien $x^*, y^*, z^*$ gewisse das Minimum $M^*$ bewirkende ganzzahlige Werte der Variabeln. Da aus der Voraussetzung \FR{1-28}{(28)} und aus \FR{1-32}{(32)} eine analoge Voraussetzung für die Koeffizienten der variierten Formen folgt, nämlich
\[|a + \delta a|, \; |b + \delta b|, \; \ldots, \; |c'' + \delta c''| < g + \varepsilon,\]
so müssen $x^*, y^*, z^*$ einer zu \FR{1-34}{(34)} analogen Ungleichung genügen, und zwar
\[|x^*|, \; |y^*|, \; |z^*| < 6(g + \varepsilon)^3,\]
und dementsprechend folgt aus \FR{1-33}{(33)} für dieses Wertesystem $(x^*, y^*, z^*)$:
\[|\xi|, \; |\eta|, \; |\zeta| < M^* + 18\varepsilon(g + \varepsilon)^3,\]
daher auch
\FA{1-36}\[M < M^* + 18\varepsilon(g + \varepsilon)^3. \tag{36}\]
Aus den Ungleichungen \FR{1-35}{(35)}, \FR{1-36}{(36)} entnehmen wir nun:
\[-18\varepsilon(g + \varepsilon)^3 < M^* - M < 18\varepsilon g^3,\]
wodurch der Unterschied beider Minima, $M$ und $M^*$, zwischen zwei Grenzen eingeschlossen erscheint, welche beliebig klein gemacht werden können, sobald nur $\varepsilon$ genügend klein genommen wird, d. h. sobald die Variation der gegebenen Formen einen hinreichend kleinen Spielraum nicht überschreitet. Hiermit ist also dargetan, daß das Minimum von drei linearen Formen eine kontinuierliche Funktion der Koeffizienten ist.

Im folgenden werden wir das Formensystem $\xi, \eta, \zeta$, und zwar immer nur zwei der Formen, so zu variieren haben, daß die Systemdeterminante den Wert 1 beibehält und dabei die Variationen aller Koeffizienten eine Grenze $\varepsilon$ nicht überschreiten. Dies wird in folgender Weise zu erzielen sein: Wir variieren zunächst etwa bloß die Koeffizienten von $\xi$ bzw. um die Größen $\delta a, \delta b, \delta c$, so zwar, daß
\FA{1-37}\[|\delta a|, \; |\delta b|, \; |\delta c| < \vartheta \tag{37}\]
\Pg{14}bleibt, wobei $\vartheta$ noch unbestimmt, jedenfalls aber
\FA{1-38}\[0 < \vartheta < \varepsilon \tag{38}\]
sei, und es sei $1 + \delta\Delta$ die Determinante des variierten Formensystems, wobei also
\[\delta\Delta = \begin{vmatrix} \delta a, & \delta b, & \delta c \\ a', & b', & c' \\ a'', & b'', & c'' \end{vmatrix}\]
ist. Damit aus dieser Determinante wieder eine Determinante vom Werte 1 hervorgeht, multiplizieren wir in ihr eine der unvariierten Zeilen, z. B. die dritte, mit $1/(1 + \delta\Delta)$. Dadurch wird aber zugleich eine Variation der Koeffizienten von $\zeta$ hervorgerufen, und zwar bzw. um die Größen:
\[\delta a'' = \frac{-a''\delta\Delta}{1 + \delta\Delta}, \quad \delta b'' = \frac{-b''\delta\Delta}{1 + \delta\Delta}, \quad \delta c'' = \frac{-c''\delta\Delta}{1 + \delta\Delta},\]
und jetzt handelt es sich darum, daß auch diese Variation den festgesetzten Spielraum nicht überschreite, also
\[|\delta a''|, \; |\delta b''|, \; |\delta c''| < \varepsilon\]
bleiben. Nun ist mit Rücksicht auf \FR{1-28}{(28)}
\[|\delta\Delta| < 6\vartheta g^2\]
und daher, wenn noch
\FA{1-39}\[6\vartheta g^2 < 1 \tag{39}\]
vorausgesetzt wird,
\[\left|\frac{\delta\Delta}{1 + \delta\Delta}\right| < \frac{6\vartheta g^2}{1 - 6\vartheta g^2};\]
mithin werden $|\delta a''|, |\delta b''|, |\delta c''|$ sicher sämtlich $< \varepsilon$ ausfallen, wenn nur
\FA{1-40}\[\frac{6\vartheta g^3}{1 - 6\vartheta g^2} < \varepsilon \tag{40}\]
ist. Man braucht also, um das Gewünschte zu erreichen, nur $\vartheta$ so zu wählen, daß es die Ungleichungen \FR{1-38}{(38)}, \FR{1-39}{(39)}, \FR{1-40}{(40)} gleichzeitig erfüllt.

Dem Beweise des Satzes \Go{\Here-th-t-IV}{IV} muß noch die folgende Betrachtung vorausgeschickt werden:

Wir üben an den Formen $\xi, \eta, \zeta$ eine durch die Gleichungen
\FA{1-41}\[\begin{aligned} x &= pX + p'Y + p''Z, \\ y &= qX + q'Y + q''Z, \\ z &= rX + r'Y + r''Z \end{aligned} \tag{41}\]
\Pg{15}gegebene lineare Transformation aus, wobei $p, p', \ldots, r''$ ganze Zahlen sein mögen und die Transformationsdeterminante
\[T = \begin{vmatrix} p, & p', & p'' \\ q, & q', & q'' \\ r, & r', & r'' \end{vmatrix}\]
den Wert 1 haben soll. Dann gehen die drei Formen in drei neue mit den Variabeln $X, Y, Z$ über:
\FA{1-42}\[\begin{aligned} \Xi &= AX + BY + CZ, \\ \Eta &= A'X + B'Y + C'Z, \\ \Zeta &= A''X + B''Y + C''Z, \end{aligned} \tag{42}\]
wobei der Zusammenhang zwischen den transformierten Koeffizienten $A, B, \ldots, C''$ und den ursprünglichen $a, b, \ldots, c''$ durch eine Beziehung zwischen den zugehörigen Matrizen und der Matrix $T$, und zwar
\FA{1-43}\[\begin{vmatrix} A, & B, & C \\ A', & B', & C' \\ A'', & B'', & C'' \end{vmatrix} = \begin{vmatrix} a, & b, & c \\ a', & b', & c' \\ a'', & b'', & c'' \end{vmatrix} \cdot T \tag{43}\]
zum Ausdruck gebracht werden kann. Dieser Beziehung zufolge stimmt nach dem Multiplikationssatze der Determinanten die Determinante der transformierten Formen $\Xi, \Eta, \Zeta$ mit derjenigen von $\xi, \eta, \zeta$ im Werte überein, ist also wieder $= 1$.

Für je zwei durch die Gleichungen \FR{1-41}{(41)} verbundene Wertesysteme $(x, y, z)$ und $(X, Y, Z)$ gilt:
\[\begin{gathered} \xi(x, y, z) = \Xi(X, Y, Z), \quad \eta(x, y, z) = \Eta(X, Y, Z), \\ \zeta(x, y, z) = \Zeta(X, Y, Z); \end{gathered}\]
dabei entspricht jedem ganzzahligen Wertesystem $(X, Y, Z)$ ein ganzzahliges Wertesystem $(x, y, z)$, und --- weil $T = 1$ ist --- auch umgekehrt; speziell für $X = 0$, $Y = 0$, $Z = 0$ gehen $x, y, z$ ebenfalls in das Wertesystem $(0, 0, 0)$ über, und setzt man umgekehrt in \FR{1-41}{(41)} $x = 0$, $y = 0$, $z = 0$ ein, so folgt wegen Nichtverschwindens der Determinante als einzige Lösung: $X = 0$, $Y = 0$, $Z = 0$.

Aus dieser Sachlage folgt ohne weiteres, daß das Minimum des Formensystems $\Xi, \Eta, \Zeta$ dasselbe sein muß, wie jenes von $\xi, \eta, \zeta$. \emph{Durch eine lineare Transformation mit der Determinante $1$ (unimodulare Substitution) ändert sich also das Minimum von drei ternären linearen Formen nicht.}

\setcounter{footnote}{0}\PaperStart{11}{§ 9. Ausführung besonderer Variationen}
\SecTitle{\Pg{16}§~9.}{Ausführung besonderer Variationen.}

Nun läßt sich der Beweis des Satzes \Go{\Here-th-t-IV}{IV} in wenigen Zügen erledigen. Angenommen, der Satz wäre nicht richtig, also das Minimum der Formen $\xi, \eta, \zeta$ größer als 1. Dann kann man nach \Go{\Here-10}{§ 8} ein $\varepsilon > 0$ derart angeben, daß für alle Variationen $< \varepsilon$ dieser Formen das Minimum sich so wenig ändert, daß es immer noch die Einheit übersteigt. Eine solche Variation führen wir aus, indem wir zunächst zu $\varepsilon$ ein positives $\vartheta$ derart bestimmen, daß gleichzeitig
\FA{1-44}\[\vartheta < \varepsilon, \quad 6\vartheta g^2 < 1, \quad \frac{6\vartheta g^3}{1 - 6\vartheta g^2} < \varepsilon \tag{44}\]
wird, sodann eine positive ganze Zahl $s$ derart festlegen, daß
\FA{1-45}\[\frac{1}{s} < \vartheta \tag{45}\]
wird, hierauf rationale Zahlen $p/s$, $q/s$, $r/s$ suchen, so daß
\FA{1-46}\[\left|\frac{p}{s} - a\right| \leq \frac{1}{s}, \quad \left|\frac{q}{s} - b\right| \leq \frac{1}{s}, \quad \left|\frac{r}{s} - c\right| \leq \frac{1}{s} \tag{46}\]
wird (s. \Go{\Here-3}{§ 1}), und in der Form $\xi$ $c$ durch $r/s$ ersetzen, weiter $b$ durch $q/s$, wobei wir $q \neq 0$ annehmen können, da wir für dasselbe sicher die Wahl zwischen zwei benachbarten ganzen Zahlen haben, schließlich $a$ durch $\frac{p}{s} + \frac{1}{qst}$, wobei $t$ eine so gewählte ganze Zahl bedeute, daß
\FA{1-47}\[qst > 0 \quad \text{und zugleich} \quad \frac{1}{s} + \frac{1}{qst} < \vartheta \tag{47}\]
wird. Hierdurch werden die Koeffizienten von $\xi$ um Größen variiert, die wegen \FR{1-45}{(45)} und \FR{1-47}{(47)} dem Betrage nach unterhalb $\vartheta$ liegen. Um noch die gleichzeitig erfolgte Variation $\delta\Delta$ der Determinante des Formensystems zu beheben, multiplizieren wir die Koeffizienten in $\zeta$ mit $1/(1 + \delta\Delta)$ und erhalten so das variierte Formensystem
\FA{1-48}\[\begin{aligned} \xi^* &= \frac{pqt + 1}{qst}x + \frac{q}{s}y + \frac{r}{s}z, \\ \eta^* &= \eta, \\ \zeta^* &= \frac{\zeta}{1 + \delta\Delta}, \end{aligned} \tag{48}\]
welches aus dem ursprünglichen wegen \FR{1-44}{(44)} (s. \Go{\Here-10}{§ 8}) durch eine Variation $< \varepsilon$ hervorgeht und darum ein Minimum hat, das sicher noch $> 1$ ist.

Nun erfüllen die ganzen Zahlen $u = -p^2t$, $v = -pqt + 1$ die Relation
\[(pqt + 1)v - q^2tu = 1,\]
\Pg{17}und wir führen an dem System \FR{1-48}{(48)} die durch die Gleichungen
\[\begin{array}{llll} x' = & (pqt+1)x & +\, q^2ty & +\, qrtz, \\ y' = & ux & +\, vy, & \\ z' = & & & z \end{array}\]
gegebene Transformation mit der Determinante
\[\begin{vmatrix} pqt+1, & q^2t, & qrt \\ u, & v, & 0 \\ 0, & 0, & 1 \end{vmatrix} = 1\]
aus. Die transformierten Formen, welche $\xi', \eta', \zeta'$ heißen mögen (wobei $\xi'$ schon die für den Spezialfall \FR{1-24}{(24)} charakteristische Gestalt
\[\xi' = \frac{x'}{qst}\]
hat), und welche nach \Go{\Here-10}{§ 8} dasselbe Minimum $> 1$ haben, wie die Formen \FR{1-48}{(48)}, variieren wir nun in ähnlicher Weise, wie dies mit den ursprünglich gegebenen geschehen ist. Wir bestimmen $\varepsilon', \vartheta'$ ähnlich, wie vorhin $\varepsilon, \vartheta$ bestimmt wurden, legen sodann eine positive ganze Zahl $s'$ derart fest, daß
\FA{1-49}\[\frac{1}{s'} < \vartheta' \tag{49}\]
wird, finden weiter zu den Koeffizienten von $\eta'$ nach Analogie von \FR{1-46}{(46)} rationale Näherungszahlen $p'/s'$, $q'/s'$, $r'/s'$, wobei wir $r' \neq 0$ einrichten, und substituieren in $\eta'$ $p'/s'$ für den Koeffizienten von $x'$, $r'/s'$ für jenen von $z'$ und $\frac{q'}{s'} + \frac{1}{r's't'}$ für jenen von $y'$, wobei $t'$ als ganze Zahl so gewählt sei, daß
\FA{1-50}\[r's't' > 0 \quad \text{und zugleich} \quad \frac{1}{s'} + \frac{1}{r's't'} < \vartheta' \tag{50}\]
wird; gleichzeitig multiplizieren wir $\zeta'$ mit dem aus der soeben erfolgten Variation $\delta'\Delta$ der Determinante sich ergebenden Faktor $1/(1+\delta'\Delta)$ und erhalten so das folgende variierte Formensystem von der Determinante 1:
\FA{1-51}\[\begin{aligned} \xi^{**} &= \frac{x'}{qst}, \\ \eta^{**} &= \frac{p'}{s'}x' + \frac{q'r't'+1}{r's't'}y' + \frac{r'}{s'}z', \\ \zeta^{**} &= \frac{\zeta'}{1+\delta'\Delta}, \end{aligned} \tag{51}\]
dessen Minimum immer noch $> 1$ sein wird. An diesem Formensystem üben wir die Transformation \Pg{18}
\[\begin{array}{lll} x'' = & x', & \\ y'' = & p'r't'x' + (q'r't'+1)y' & +\, r'^2t'z', \\ z'' = & \hfill v'y' & +\, w'z' \end{array}\]
aus, wobei wir mit $v' = -q'^2t'$, $w' = -q'r't'+1$ der Gleichung
\[(q'r't'+1)w' - r'^2t'v' = 1\]
Genüge leisten, so daß die Transformationsdeterminante
\[\begin{vmatrix} 1, & 0, & 0 \\ p'r't', & q'r't'+1, & r'^2t' \\ 0, & v', & w' \end{vmatrix} = 1\]
wird. Hierdurch geht das Formensystem \FR{1-51}{(51)}, wenn zur Abkürzung
\[qst = t_1, \quad r's't' = t_2\]
gesetzt wird, in das folgende über:
\FA{1-52}\[\begin{array}{lll} \xi'' = & \dfrac{x''}{t_1}, & \\ \eta'' = & & \dfrac{y''}{t_2}, \\ \zeta'' = & Ax'' \, + & By'' + t_1t_2z''. \end{array} \tag{52}\]
(Der dritte Koeffizient in $\zeta''$ muß $= t_1t_2$ sein, weil die Determinante des Formensystems $= 1$ ist; die übrigen zwei Koeffizienten bezeichnen wir kurz mit $A, B$.) Dieses Formensystem hat dasselbe Minimum wie jenes \FR{1-51}{(51)}, also ein Minimum $> 1$; dies steht aber im Widerspruch mit dem Satze \Go{\Here-th-t-IV}{IV}., insofern dieser für den Spezialfall \FR{1-52}{(52)} bereits bewiesen ist. Hiermit ist die Unzulässigkeit der Annahme, daß das Minimum von $\xi, \eta, \zeta$ die Einheit übersteige, dargetan, woraus a contrario die Richtigkeit des Satzes \Go{\Here-th-t-IV}{IV}. für beliebige drei ternäre lineare Formen mit der Determinante 1 folgt.

\setcounter{footnote}{0}\PaperStart{12}{§ 10. Grenzfälle des Satzes über drei lineare ternäre Formen}
\SecTitle{§~10.}{Grenzfälle des Satzes über drei lineare ternäre Formen.}

Für die Anwendungen werden von besonderer Wichtigkeit die Grenzfälle sein, in denen das Minimum der Formen \FR{1-22}{(22)} genau gleich 1 und nicht kleiner ist. Im allgemeinen werden auch solche ganzzahlige Werte der Variabeln existieren, die nicht alle verschwinden und für welche \emph{die Beträge aller drei Formen} $< 1$ werden; ist dies aber nicht der Fall, wofür wir später die vollständigen Bedingungen ableiten werden, so muß, wie sich zeigen wird, namentlich mindestens eine der Formen ganzzahlige Koeffizienten haben.

Ein dem Satze \Go{\Here-th-t-IV}{IV}. ganz entsprechender allgemeiner Satz für $n$ lineare Formen mit $n$ Variabeln läßt sich ähnlich, wie der Satz \Go{\Here-th-t-IV}{IV}., beweisen; doch bietet der weitere Ausbau der soeben erwähnten, auf \Pg{19}den Grenzfall des Satzes \Go{\Here-th-t-IV}{IV}. bezüglichen Kriterien für mehr als drei Formen erhebliche Schwierigkeiten dar, die sich mit der Anzahl der Formen steigern.

Dagegen läßt sich eine andere Tatsache sehr leicht für $n$ lineare Formen mit $n$ Variabeln beweisen, sobald einmal der zu \Go{\Here-th-t-IV}{IV}. analoge allgemeine Satz feststeht, --- diese nämlich, daß \emph{es stets ganzzahlige Werte der Variabeln gibt, die nicht alle verschwinden und für welche alle $n$ Formen bis auf eine, von vorn herein beliebig ausgewählte, dem Betrage nach $< 1$ werden, diese eine dagegen $\leq 1$ wird.}

Denn bilden wir, um bei drei Formen zu bleiben, aus den Formen $\xi, \eta, \zeta$ mit der Determinante 1 die drei neuen Formen $(1+\vartheta)\xi$, $(1+\vartheta)\eta$, $\zeta/(1+\vartheta)^2$, wobei $\vartheta$ eine willkürliche positive Größe bedeute, so haben die letzteren Formen ebenfalls die Determinante 1, und es gibt darum ganzzahlige, von $(0, 0, 0)$ verschiedene Wertesysteme $(x, y, z)$, für welche
\[(1+\vartheta)|\xi| \leq 1, \quad (1+\vartheta)|\eta| \leq 1, \quad \frac{|\zeta|}{(1+\vartheta)^2} \leq 1\]
und also
\FA{1-53}\[|\xi| < 1, \quad |\eta| < 1, \quad |\zeta| \leq (1+\vartheta)^2 \tag{53}\]
wird. Unter den sämtlichen, sicher nur in endlicher Anzahl vorhandenen Wertesystemen\Sic{2}, die überhaupt den Ungleichungen \FR{1-53}{(53)} genügen, greifen wir nun ein solches heraus, welches dem $|\zeta|$ den kleinstmöglichen Wert erteilt; das so bestimmte Minimum für $|\zeta|$ kann sich offenbar bei einem Übergang zu größerem $\vartheta$ nicht ändern, hat somit den gleichen Wert für irgend zwei $\vartheta$, d. h. es ist von $\vartheta$ ganz unabhängig; da es nun stets $\leq (1+\vartheta)^2$ ist, $\vartheta$ aber beliebig klein angenommen werden kann, so muß es notwendig $\leq 1$ sein. Sonach gibt es in der Tat mindestens ein von $(0, 0, 0)$ verschiedenes Wertesystem $(x, y, z)$, für welches
\[|\xi| < 1, \quad |\eta| < 1, \quad |\zeta| \leq 1\]
wird, q. d. e.

\KOpening{C2}{1}{\Pg{20}Zweites Kapitel.}{Zahlengitter in zwei Dimensionen.}{Zweites Kapitel. Zahlengitter in zwei Dimensionen}

\setcounter{footnote}{0}\PaperStart{13}{§ 1. Geometrische Darstellung des Zahlengitters}
\SecTitle{§~1.}{Geometrische Darstellung des Zahlengitters.}

Die Gesamtheit aller ganzzahligen Wertesysteme zweier Variabeln $x, y$ wollen wir das \emph{Zahlengitter in zwei Dimensionen} nennen. Dasselbe kann durch ein Parallelkoordinatensystem geometrisch dargestellt werden, indem jedem ganzzahligen Wertepaare $(x, y)$ ein \Example{28}Gitterpunkt mit den Koordinaten $x, y$ zugeordnet wird (\Go{\Here-fig-5}{Fig. 5}). Das Koordinatensystem kann recht- oder schiefwinklig angenommen werden, auch können für die Zeichnung der Koordinaten parallel den zwei Achsen zwei verschiedene und ganz beliebige Maßstäbe angewandt werden: für die Darstellung des Zahlengitters ist dies irrelevant.
\Figs{\Fig{5}{Ein quadratisches Gitter von 7 mal 7 Punkten mit einer waagerechten Achse $x$ und einer senkrechten Achse $y$, die sich im mittleren Gitterpunkt, dem Nullpunkt $O$, schneiden.}}

Ist in der Koordinatenebene der $x, y$ eine begrenzte Figur gegeben, so wollen wir unter dem \emph{Inhalt} derselben in diesen Koordinaten das auf die Fläche der Figur bezogene Doppelintegral
\[J = \iint dx\,dy\]
verstehen, wobei das Element des Integrals stets als wesentlich positive Größe zu denken ist.

\setcounter{footnote}{0}\PaperStart{14}{§ 2. Satz über zwei binäre lineare Formen}
\SecTitle{§~2.}{Satz über zwei binäre lineare Formen.}

Es seien zwei lineare Formen zweier Variabeln mit beliebigen reellen Koeffizienten und mit nicht verschwindender Determinante gegeben:
\FA{2-1}\[\xi = \alpha x + \beta y, \quad \eta = \gamma x + \delta y; \tag{1}\]
\FA{2-2}\[\Delta = \alpha\delta - \beta\gamma \neq 0. \tag{2}\]
\Pg{21}Wir bilden in der Ebene des Zahlengitters der $x, y$ das von den Geraden
\[\xi = 1, \quad \xi = -1, \quad \eta = 1, \quad \eta = -1\]
begrenzte, den Nullpunkt zum Mittelpunkt habende Parallelogramm (\Go{\Here-fig-6}{Fig. 6}), dessen Inhalt
\FA{2-3}\[J = \iint dx\,dy = \left|\frac{d(x, y)}{d(\xi, \eta)}\right| \iint d\xi\,d\eta = \frac{1}{|\Delta|} \int\limits_{-1}^{1} d\xi \int\limits_{-1}^{1} d\eta = \frac{4}{|\Delta|} \tag{3}\]
beträgt, und denken uns dasselbe vom Nullpunkte aus nach allen Richtungen in irgend einem Verhältnis $t/1$ dilatiert; das neu entstandene, von den Geraden
\[\xi = t, \quad \xi = -t, \quad \eta = t, \quad \eta = -t\]
begrenzte Parallelogramm hat dann den Inhalt
\[t^2 J = \frac{4t^2}{|\Delta|}.\]
Jedem Werte des positiven Parameters $t$ ist ein solches Parallelogramm zugeordnet.
\Figs{\Fig{6}{Ein Punktgitter mit vier homothetischen Parallelogrammen um den Nullpunkt $O$; das zweitkleinste geht durch den Gitterpunkt $P$, die Seiten des nächstgrößeren sind mit $\xi=1$, $\xi=-1$, $\eta=1$, $\eta=-1$, die des größten mit $\xi=t$, $\xi=-t$, $\eta=t$, $\eta=-t$ bezeichnet.}}

Wird nun der größere von den beiden Beträgen $|\xi|$, $|\eta|$, welche einem beliebig vorgegebenen Wertepaare $(x, y)$ entspringen, bzw. ihr gemeinsamer Wert (analog, wie in \Go{\Here-9}{Kap. I § 7}) mit $\varphi(x, y)$ bezeichnet, so ist es einleuchtend, daß, je nachdem der Punkt $(x, y)$ innerhalb, auf der Begrenzung oder außerhalb des Parallelogramms \Example{24}vom Parameterwerte $t$ liegt,
\[\varphi(x, y) < t, \quad \text{resp.} = t, \quad \text{resp.} > t\]
sein wird.

Die ursprüngliche, zum Parameter 1 gehörige Figur bezeichnen wir als \emph{Eichfigur}.

Wir denken uns nun die Eichfigur zuerst durch Verkleinerung des $t$ so stark zusammengezogen, daß die resultierende neue Figur außer dem Nullpunkte keinen weiteren Gitterpunkt enthält, und dilatieren sodann diese letztere durch kontinuierliche Vergrößerung des $t$ so lange, bis sie mit ihrer Begrenzung zum ersten Mal an einen Gitterpunkt, etwa $P$, stößt (\Go{\Here-fig-6}{Fig. 6}); es soll dieses für den Parameterwert $t = M$ geschehen, so daß der Inhalt der zugehörigen Figur $M^2 J$ beträgt. Dann ist es klar, daß $\varphi(x, y)$ im Punkte $P$ den Wert $M$ hat und daß dies der kleinste Wert ist, den $\varphi(x, y)$ für ganzzahlige Werte $x, y$, ausgenommen für das System $(0, 0)$, anzunehmen vermag. Für den Punkt $P$ ist also
\[|\xi| \leq M, \quad |\eta| \leq M,\]
\Pg{22}wobei in mindestens einer dieser Ungleichungen sicher das Gleichheitszeichen gilt. Somit ist $M$ nichts anderes, als das Minimum der Formen $\xi$, $\eta$ für ganzzahlige von $0, 0$ verschiedene Werte der Variabeln (vgl. \Go{\Here-9}{Kap. I § 7}). An diese Erkenntnis läßt sich ein neuer Beweis des im vorigen Kapitel bewiesenen Satzes für lineare Formen --- hier wäre es für zwei Formen --- anknüpfen; ein solcher wird nämlich erbracht sein, sobald gezeigt wird, daß
\[M \leq \sqrt{|\Delta|}\]
ist, und dies werden wir durch eine einfache geometrische Überlegung erschließen.

Der größeren Anschaulichkeit halber empfiehlt es sich für diese Überlegung die Koordinatenachsen und die Maßstäbe auf den Achsen so zu wählen, daß die betrachtete Eichfigur in ein Quadrat übergeht (\Go{\Here-fig-7}{Fig. 7}). Wir ziehen das dem Parameter $M$ entsprechende, der Eichfigur homothetische Quadrat $ABCD$, auf dessen Rande der Gitterpunkt $P$ liegt, im Verhältnis $1 : 2$ zusammen und denken uns das neu entstandene Quadrat, dessen Inhalt $= \left(\frac{M}{2}\right)^2 J$ ist, vom Nullpunkte aus zu jedem anderen Gitterpunkt als Mittelpunkt parallel mit sich selbst verschoben. Es ordnen sich dann lauter solche Quadrate zunächst längs der beiderseits ins Unbegrenzte verlängerten Geraden $OP$ an, so zwar, daß je zwei benachbarte an den einander zugekehrten Seiten zusammenstoßen; und ähnliche Züge von Quadraten erhalten wir längs weiterer, zu $OP$ paralleler Reihen von Gitterpunkten. Die einzelnen Züge sind untereinander getrennt; denn würde etwa das Quadrat um $R$ in jenes um $O$ hineingreifen, so müßte der Punkt $R$, wie eine einfache Überlegung zeigt, im \emph{Inneren} der Figur $ABCD$ liegen, was ausgeschlossen ist. Im allgemeinen werden sich beide genannten Quadrate, um $R$ und um $O$, nicht einmal berühren; eine Berührung wird nur dann eintreten, wenn der Gitterpunkt $R$ auf der Begrenzung der Figur $ABCD$ liegt. So wird also die ganze Ebene von den besagten Quadraten vom Parameter $M/2$ jedenfalls nirgends mehrfach überdeckt sein; sie kann dabei unter Umständen von diesen Quadraten lückenlos ausgefüllt sein, im allgemeinen aber werden zwischen den einzelnen Zügen unbedeckte Zwischenräume bleiben.
\Figs{\Fig{7}{Gleich große Quadrate um die Gitterpunkte als Mittelpunkte, die treppenförmig aneinanderstoßen und zwischen den Treppen schmale Lücken lassen; dazu das doppelt so breite gestrichelte Quadrat $ABCD$ um $O$ ($A$ links unten, $B$ rechts unten, $C$ rechts oben, $D$ links oben). Eine stark gezogene Gerade geht durch $O$, durch den Gitterpunkt $P$ auf der Seite $DC$ und durch einen unbezeichneten Gitterpunkt auf der Seite $AB$; der Gitterpunkt $R$ liegt rechts, dicht außerhalb von $ABCD$.}}

Konstruieren wir nun andererseits um jeden Gitterpunkt als \Pg{23}Mittelpunkt das Parallelogramm, dessen Seiten Strecken von den Längen 1 parallel zu den Koordinatenachsen vorstellen (\Go{\Here-fig-8}{Fig. 8}). Da diese Parallelogramme die ganze Ebene \Example{21}einfach und lückenlos überdecken, so kann man schon daraus den Schluß ziehen, daß der \Example{36}Flächeninhalt $\left(\frac{M}{2}\right)^2 J$ eines jeden der vorhin um die Gitterpunkte konstruierten Quadrate vom Parameter $M/2$ kleiner, und nur im Grenzfalle der lückenlosen Erfüllung der ganzen Ebene auch durch jene Quadrate gleich ist dem Flächeninhalt 1 eines jeden der auf \Go{\Here-fig-8}{Fig. 8} gezeichneten Parallelogramme; aus
\FA{2-4}\[\left(\frac{M}{2}\right)^2 J < 1 \quad \text{bzw.} \quad \left(\frac{M}{2}\right)^2 J = 1 \tag{4}\]
folgt aber wegen \FR{2-3}{(3)}:
\[\frac{M^2}{|\Delta|} < 1 \quad \text{bzw.} \quad \frac{M^2}{|\Delta|} = 1\]
oder
\[M < \sqrt{|\Delta|} \quad \text{bzw.} \quad M = \sqrt{|\Delta|},\]
und hiermit erscheint der dem Satze \Go{\Here-th-t-IV}{IV}. entsprechende Satz für zwei binäre lineare Formen mit beliebiger nicht verschwindender Determinante bewiesen.
\Figs{\Fig{8}{Zwei Scharen paralleler Geraden teilen die Ebene in Parallelogramme, in deren Mittelpunkten die Gitterpunkte liegen, darunter der Nullpunkt $O$.}%
\Fig{9}{Ein quadratisches Stück des Punktgitters mit den Ecken $(-\Omega, \Omega)$, $(\Omega, \Omega)$, $(-\Omega, -\Omega)$, $(\Omega, -\Omega)$ in einem größeren Quadrat; um den Nullpunkt $O$ und um einige Gitterpunkte am oberen und rechten Rand ist je ein Parallelogramm mit einem umschließenden Quadrat gezeichnet.}}

\setcounter{footnote}{0}\PaperStart{15}{§ 3. Strenge Begründung der oberen Grenze für das Minimum}
\SecTitle{§~3.}{Strenge Begründung der oberen Grenze für das Minimum.}

Um noch dieser Schlußweise einwandfreie Strenge zu verleihen, wollen wir jetzt $x, y$ als gewöhnliche rechtwinklige Koordinaten annehmen und denken uns zunächst ein endliches Stück aus dem Gitter herausgeschnitten, nämlich das um den Nullpunkt symmetrisch liegende Quadrat mit den Eckpunkten $(\Omega, \Omega)$, $(-\Omega, \Omega)$, $(\Omega, -\Omega)$, $(-\Omega, -\Omega)$ (\Go{\Here-fig-9}{Fig. 9}), wobei $\Omega$ eine ganze Zahl bedeute, über deren Größe noch verfügt werden soll, --- und konstruieren um die $(2\Omega + 1)^2$ innerhalb \Pg{24}und auf der Begrenzung dieses Quadrates liegenden Gitterpunkte als Mittelpunkte unsere der Eichfigur homothetischen Parallelogramme vom Parameter $M/2$. Die letzteren kommen ins Innere des Quadrates mit den Ecken $(\pm\Omega, \pm\Omega)$ zu liegen, mit Ausnahme gewisser, welche über die Begrenzung dieses Quadrates hinausragen. Jedes dieser Parallelogramme läßt sich nun in ein Quadrat mit demselben Mittelpunkte einschließen, dessen Seiten bzw. zu den Koordinatenachsen parallel und von der Länge $Mh$ sind, wobei $h$ den größten unter jenen Werten bedeutet, welche von den Größen $|x|$, $|y|$ innerhalb und auf der Begrenzung der Eichfigur angenommen werden. Die Gesamtheit dieser Quadrate fällt nun vollständig in ein Quadrat, welches über die Berandung des Quadrates mit den Ecken $(\pm\Omega, \pm\Omega)$ an jeder Seite um die Breite $\frac{M}{2}h$ hinausragt und sonach den Flächeninhalt $(2\Omega + Mh)^2$ hat. In dieses letztere Quadrat fällt also auch die durch Konstruktion der Parallelogramme um die Gitterpunkte entstandene Figur vollständig hinein und, da die letztere den Flächeninhalt $(2\Omega + 1)^2 \left(\frac{M}{2}\right)^2 J$ hat, so haben wir:
\[(2\Omega + 1)^2 \left(\frac{M}{2}\right)^2 J \leq (2\Omega + Mh)^2,\]
oder:
\FA{2-5}\[\left(\frac{M}{2}\right)^2 J \leq \frac{\left(1 + \frac{Mh}{2\Omega}\right)^2}{\left(1 + \frac{1}{2\Omega}\right)^2}. \tag{5}\]
Da $\left(\frac{M}{2}\right)^2 J$ eine bestimmte endliche Größe ist, der rechts stehende Ausdruck dagegen für genügend großes $\Omega$ der Einheit beliebig nahe kommt, so folgt aus \FR{2-5}{(5)} notwendig:
\FA{2-6}\[\left(\frac{M}{2}\right)^2 J \leq 1, \tag{6}\]
was zu beweisen war.

\setcounter{footnote}{0}\PaperStart{16}{§ 4. Grenzfälle des Satzes über zwei binäre lineare Formen}
\SecTitle{§~4.}{Grenzfälle des Satzes über zwei binäre lineare Formen.}

Konstruiert man um den Nullpunkt als Mittelpunkt das der Eichfigur homothetische Parallelogramm mit dem Parameter $M$, also dem Inhalt $M^2 J$, sodann ein dazu homothetisches Parallelogramm vom Flächeninhalt 4, so sagt die zuletzt gewonnene Ungleichung, wenn man sie in der Form
\[M^2 J \leq 4\]
schreibt, aus, daß das erstere Parallelogramm ganz im Inneren des letzteren liegt oder im äußersten Falle mit ihm zusammenfällt. Da \Pg{25}nun das erstere Parallelogramm in seinem Inneren außer dem Nullpunkte keinen weiteren Gitterpunkt enthält, wohl aber auf seiner Begrenzung Gitterpunkte aufweisen muß, so können wir das vorhin gewonnene Resultat \FR{2-6}{(6)} auch folgendermaßen aussprechen:

\AtKey{\Here-th-t-V}V. \emph{Ein um den Nullpunkt als Mittelpunkt konstruiertes Parallelogramm vom Flächeninhalt $4$ enthält immer außer dem Mittelpunkte noch weitere Gitterpunkte.}

Im allgemeinen werden bereits im Inneren des Parallelogramms vom Flächeninhalt $4$ außer dem Mittelpunkte noch weitere Gitterpunkte liegen; nur in dem Grenzfalle, wo $\left(\frac{M}{2}\right)^2 J$ genau gleich $1$ ist (und also die beiden linearen Formen \FR{2-1}{(1)} nicht gleichzeitig durch ganzzahlige Werte $\neq 0,0$ der Variabeln dem Betrage nach $< \sqrt{|\Delta|}$ gemacht werden können), liegen diese weiteren Gitterpunkte nicht im Inneren, sondern auf der Begrenzung des Parallelogramms. Die Art und Weise, wie sie sich dabei auf die Begrenzung verteilen, läßt sich unschwer erkennen. Zunächst muß jede Seite in ihrem Inneren mindestens einen Gitterpunkt enthalten, denn wäre dies z. B. für die Seite $AB$ (\Go{\Here-fig-10}{Fig. 10}), also auch für die gegenüberliegende $CD$, nicht der Fall, so könnten wir diese beiden Seiten in entsprechender Weise parallel zu sich selbst aus dem Parallelogramm herausschieben, so daß dabei keine neuen Gitterpunkte ins Parallelogramm hereintreten; hierdurch wäre aber ein Parallelogramm mit einem Flächeninhalt $> 4$ gewonnen, in dessen Innerem sich kein Gitterpunkt außer dem Mittelpunkte befände, was zu einem Widerspruch mit \Go{\Here-th-t-V}{V}. führt. Liegt ferner im Inneren einer Seite ein einziger Gitterpunkt, so muß er in der Mitte der Seite liegen; denn wäre dies nicht der Fall, so könnten wir durch entsprechende Drehung dieser Seite um den Gitterpunkt (\Go{\Here-fig-11}{Fig. 11}) und der gegenüberliegenden Seite um den auf ihr befindlichen, zum ersteren symmetrisch bezüglich $O$ gelegenen Gitterpunkt wiederum ein Parallelogramm von einem Flächeninhalt $> 4$ gewinnen, welches im Inneren immer noch keinen Gitterpunkt außer dem Mittelpunkte enthalten würde. Hieraus folgt, daß in unserem Parallelogramm $ABCD$ entweder
\Figs{\Fig{10}{Ein Parallelogramm mit den Ecken $A$, $B$, $C$, $D$ und dem Mittelpunkt $O$; gestrichelt sind die parallel zu $AB$ und $CD$ nach außen verschobenen Seiten mit den Verlängerungen der beiden anderen Seiten gezeichnet.}%
\Fig{11}{Ein Parallelogramm mit den Ecken $A$, $B$, $C$, $D$ und dem Mittelpunkt $O$, dem Punkt $L$ auf der Seite $CB$ und dem Punkt $N$ auf der Seite $DA$; gestrichelt sind die um $L$ und $N$ gedrehten Seiten mit den Verlängerungen der Seiten $AB$ und $CD$ gezeichnet.}}

\Pg{26}a) jede Seite nur einen Gitterpunkt in ihrem Inneren, und zwar genau in der Mitte, enthält, oder

b) zwei gegenüberliegende Seiten je einen Gitterpunkt in der Mitte, die übrigen zwei dagegen je zwei Gitterpunkte enthalten.

Weitere Eventualitäten, daß etwa im Inneren einer \emph{jeden} Seite zwei Gitterpunkte lägen oder gar irgend welche Seite mehr als zwei Gitterpunkte enthielte, schließen sich von selbst aus, denn aus diesen Gitterpunkten würde sich durch Parallelogrammkonstruktion (\Go{\Here-fig-12}{Fig. 12}, \Go{\Here-fig-13}{13}) jedesmal ein solcher neuer Gitterpunkt ableiten lassen, der im Inneren des Parallelogramms läge und mit dem Mittelpunkte nicht zusammenfiele, entgegen unseren Voraussetzungen.
\Figs{\Fig{12}{Ein Parallelogramm mit den Ecken $A$, $B$, $C$, $D$ und dem Mittelpunkt $O$, mit je zwei Gitterpunkten auf den Seiten $CB$ (oben) und $CD$ (links) und einem weiteren Gitterpunkt im Inneren. Vom oberen Gitterpunkt auf $CD$ geht eine gestrichelte Strecke zum linken Gitterpunkt auf $CB$ und eine zweite, zu $CB$ parallele, zum Gitterpunkt im Inneren; eine dritte verbindet diesen mit dem rechten Gitterpunkt auf $CB$.}%
\Fig{13}{Ein Parallelogramm mit den Ecken $A$, $B$, $C$, $D$ und dem Mittelpunkt $O$, mit drei Gitterpunkten auf der oberen Seite $CB$ und einem auf der linken Seite $CD$. Von diesem geht eine gestrichelte Strecke parallel zu $CB$ durch einen Gitterpunkt und durch $O$ zu einem weiteren Gitterpunkt im Inneren; drei gestrichelte Strecken parallel zu $CD$ verbinden die drei Gitterpunkte auf $CB$ mit den drei Punkten im Inneren.}}

Im Falle a) ist es nun klar, daß hier auch die Eckpunkte des Parallelogramms Gitterpunkte sind, also im ganzen acht Gitterpunkte auf der Begrenzung desselben liegen (\Go{\Here-fig-14}{Fig. 14}). Im Falle b) dagegen gibt es sechs solcher Gitterpunkte (\Go{\Here-fig-15}{Fig. 15}); dabei müssen die Gitterpunkte $P$, $Q$ (resp. $R$, $S$) auf einer Seite so liegen, daß sich aus ihnen und dem Gitterpunkte $L$ oder $N$ auf der anstoßenden Seite durch geeignete Parallelogrammkonstruktion gerade der Mittelpunkt $O$ ergibt; denn wäre nicht der Punkt $O$ auf diese Weise herzustellen, so würde wiederum neben dem Mittelpunkte noch ein anderer Gitterpunkt im Inneren des Parallelogramms vorhanden sein. Man sieht auch, daß unser Parallelogramm dann dem Inhalt nach ein Vierfaches vom Parallelogramm $OLPQ$ ist; wenn also $p, q$ bzw. $r, s$ die (jedenfalls ganzzahligen) Koordinaten der Punkte $L$ bzw. $Q$ bedeuten, so muß der Flächeninhalt von $OLPQ$
\FA{2-7}\[ps - qr = 1 \tag{7}\]
sein. Ganz entsprechend ist es auch im Falle a) (\Go{\Here-fig-14}{Fig. 14}). Die \Pg{27}Relation \FR{2-7}{(7)} muß also bestehen, wenn das zur Eichfigur homothetische, zum Parameter $M$ gehörige Parallelogramm genau den Inhalt $4$ haben soll; und umgekehrt: besteht diese Relation, so ist der besagte Inhalt tatsächlich $= 4$. Ist dies nun der Fall, so läßt sich das Zahlengitter in $x, y$ durch die Substitution
\FA{2-8}\[\begin{aligned} x &= pX + rY, \\ y &= qX + sY, \end{aligned} \tag{8}\]
welche wegen \FR{2-7}{(7)}
\FA{2-9}\[\begin{aligned} X &= sx - ry, \\ Y &= -qx + py \end{aligned} \tag{9}\]
liefert, in ein Zahlengitter in $X$, $Y$ überführen, in dem dann die Punkte $(p, q)$, $(r, s)$ die Koordinaten $X = 1$, $Y = 0$ bzw. $X = 0$, $Y = 1$ erhalten. Sind ferner
\FA{2-10}\[\xi = \alpha x + \beta y, \quad \eta = \gamma x + \delta y \tag{10}\]
gerade die Formen, welche $= 1$ resp. $-1$ gesetzt die vier Seiten des Parallelogramms $ABCD$ darstellen, wobei wir uns der Einfachheit wegen $M = 1$, also
\[\alpha\delta - \beta\gamma = \pm 1\]
denken, so finden wir leicht die Formen $\Xi, \Eta$, in welche diese gegebenen \FR{2-10}{(10)} infolge der Transformation \FR{2-8}{(8)} übergehen, indem wir bloß berücksichtigen, daß die Gleichung der Seite $ALB$ (wir setzen diese Zeichen auf $\xi = 1$ oder $\eta = 1$) und die Gleichung der Mittellinie $NL$ ($\eta = 0$ bzw. $\xi = 0$) beide von dem Punkte ($X = 1$, $Y = 0$) befriedigt werden müssen. Es ergibt sich:
\FA{2-11}\[\Xi = X - aY, \quad \Eta = \pm Y, \tag{11}\]
bzw.
\FA{2-12}\[\Xi = \mp Y, \quad \Eta = X - aY, \tag{12}\]
worin $a$ eine durch die Substitutionskoeffizienten und die Koeffizienten der Formen \FR{2-10}{(10)} bestimmte Konstante bedeutet.
\Figs{\Fig{14}{Ein Parallelogramm mit den Ecken $A$, $B$, $C$, $D$ als Gitterpunkten, den Seitenmitten $L$ auf $AB$, $Q$ auf $BC$, $N$ auf $CD$, $R$ auf $DA$ und dem Mittelpunkt $O$; die Mittellinien $NL$ und $QR$ sind gestrichelt.}%
\Fig{15}{Ein Parallelogramm mit den Ecken $A$, $B$, $C$, $D$ und dem Mittelpunkt $O$, den Gitterpunkten $Q$ und $P$ auf $CB$, $S$ und $R$ auf $DA$, $N$ auf $CD$ und $L$ auf $AB$; gestrichelt sind $NL$, $QR$ und die Geraden durch $N$, $S$ und durch $P$, $L$ bis zu den Verlängerungen der Seiten $CB$ und $DA$.}}

Hiermit zeigt es sich, daß \emph{so oft einer von den besprochenen Grenzfällen eintritt, notwendig eine ganzzahlige unimodulare Substitution existieren muß, welche die gegebenen Formen \FR{2-10}{(10)} in solche \FR{2-11}{(11)} oder \FR{2-12}{(12)} überführt. Diese notwendige Bedingung der Grenzfälle ist aber auch hinreichend:} denn da die Ungleichungen
\[|X - aY| < 1, \quad |Y| < 1\]
außer $X = 0$, $Y = 0$ keine weitere ganzzahlige Lösung besitzen, so kann infolgedessen dann das gegebene Parallelogramm vom Inhalt $4$ außer dem Nullpunkte keinen weiteren Gitterpunkt in seinem Inneren enthalten, und es tritt sonach einer der beiden Grenzfälle ein. Zugleich hat man dann wegen \FR{2-9}{(9)} und \FR{2-11}{(11)} bzw. \FR{2-12}{(12)} \Pg{28}
\[\pm\eta \quad \text{bzw.} \quad \mp\xi = -qx + py\]
und wenn man berücksichtigt, daß $p$, $q$ zwei ganze teilerfremde Zahlen sind, andererseits die arithmetische Bedeutung der Grenzfälle beachtet, --- diese nämlich, daß dann die Beträge der Formen $\xi, \eta$ nicht beide zugleich durch ganzzahlige Werte $(x, y)$, außer durch $(0, 0)$, kleiner als $1$ gemacht werden können ---, so erhellt die folgende Tatsache, eine Ergänzung des Satzes über zwei lineare Formen:

\AtKey{\Here-th-t-VI}VI. \emph{Zwei lineare Formen mit zwei Variabeln von der Determinante $1$ können durch ganzzahlige, von $(0, 0)$ verschiedene Wertesysteme der Variabeln dann und nur dann nicht beide zugleich dem Betrage nach $< 1$ gemacht werden, wenn mindestens eine der Formen ganzzahlige teilerfremde Koeffizienten hat.} --- Daraus ergibt sich ohne weiteres die Bedingung für den analogen Grenzfall bei \emph{beliebiger} von $0$ verschiedener Determinante $\Delta$ der Formen; diese Bedingung lautet, daß die Koeffizienten mindestens einer der Formen die Gestalt $-q\sqrt{|\Delta|}$, $p\sqrt{|\Delta|}$ mit ganzzahligen teilerfremden $p, q$ haben müssen.

Die bisherigen Betrachtungen des zweiten Kapitels lassen sich ohne weiteres auf den $n$-dimensionalen Raum übertragen und führen dann zu einer Verallgemeinerung des hier für zwei lineare Formen bewiesenen Satzes. Nur bietet die Ausdehnung des für die Grenzfälle zuletzt gewonnenen Kriteriums auf beliebig viele Formen erhebliche Schwierigkeiten dar. $n$ lineare Formen mit $n$ Variabeln und von einer Determinante $= \pm 1$ können durch ganzzahlige Werte der Variabeln, die nicht alle verschwinden, dem Betrage nach sämtlich $\leq 1$ gemacht werden; soll nun das Minimum des Formensystems genau $= 1$ sein, so vermute ich wohl und ich möchte es als Aufgabe stellen, diesen Umstand allgemein zu erweisen, daß dann mindestens eine der Formen notwendig ganzzahlige Koeffizienten haben muß; aus dieser einen Bedingung würden sich hernach die vollständigen Bedingungen dieses Grenzfalles leicht durch einen Schluß von $n - 1$ auf $n$ ergeben.

\setcounter{footnote}{0}\PaperStart{17}{§ 5. Allgemeiner Satz über konvexe Figuren mit Mittelpunkt}
\SecTitle{§~5.}{Allgemeiner Satz über konvexe Figuren mit Mittelpunkt.}

Unter einer \emph{konvexen Figur} wollen wir eine von einem geschlossenen, sich nirgends durchsetzenden Kurvenzug begrenzte Figur verstehen, die so beschaffen ist, daß durch jeden Punkt ihrer Begrenzung mindestens eine Gerade sich ziehen läßt, welche die Figur ganz auf einer Seite läßt. Solche Geraden sollen \emph{\Example{60}Stützgeraden} der Figur heißen; im allgemeinen werden es Tangenten der Begrenzungskurve sein; liegt der betreffende Punkt etwa in einem geradlinigen Stück der Begrenzungskurve, so bestimmt das letztere zugleich die \Pg{29}Stützgerade für diesen Punkt; bildet die Kurve in dem Punkte eine Spitze, so gehen durch ihn unendlich viele Stützgeraden (\Go{\Here-fig-16}{Fig. 16}).

Falls die konvexe Figur einen Punkt besitzt, welcher jede durch ihn gehende Sehne halbiert, so heißt derselbe \emph{Mittelpunkt} der Figur.
\Figs{\Fig{16}{Eine geschlossene konvexe Kurve mit einer Stützgeraden längs ihrer geraden linken Seite, einer Tangente oben und einer Spitze rechts, durch welche mehrere Stützgeraden gehen; ohne Buchstaben.}%
\Fig{17}{Zwei kongruente, parallel verschobene konvexe Figuren mit den Mittelpunkten $O$ und $O'$, deren Verbindungslinie im Punkte $A$ halbiert wird; durch $A$ gehen mehrere Geraden, die entsprechende Punkte beider Figuren verbinden.}}

Verschiebt man eine konvexe Figur mit Mittelpunkt irgendwie parallel zu sich selbst (\Go{\Here-fig-17}{Fig. 17}), so leuchtet es ein, daß das von der ursprünglichen und der verschobenen Figur dargestellte Gebilde symmetrisch ist in bezug auf den die Verbindungslinie beider Mittelpunkte halbierenden Punkt.

Wir werden den folgenden Satz beweisen, eine Verallgemeinerung des Satzes \Go{\Here-th-t-V}{V}:

\AtKey{\Here-th-t-VII}VII. \emph{Jede konvexe Figur mit einem Gitterpunkt als Mittelpunkt, vom Flächeninhalt} 4, \emph{enthält außer dem Mittelpunkte stets noch weitere Gitterpunkte.}

Der Beweis läßt sich ganz analog führen, wie im Falle des Parallelogramms (\Go{\Here-14}{§ 2}, § \Go{\Here-15}{3}), welch letzteres ja nur eine spezielle konvexe Figur mit Mittelpunkt ist. Wir denken uns die gegebene Figur vom Flächeninhalt 4, deren Mittelpunkt im Nullpunkt $O$ liegen mag (\Go{\Here-fig-18}{Fig. 18}), zunächst in einem Verhältnis $t:1$ derart zu einer \emph{Figur vom Parameter $t$}, wie wir dafür sagen wollen, zusammengezogen, daß diese letztere außer dem Mittelpunkte keinen weiteren Gitterpunkt enthält, und dilatieren hernach diese letztere, indem wir $t$ wachsen lassen, so lange, bis sie etwa für $t = M$ zum erstenmal mit ihrer Begrenzung an einen Gitterpunkt, etwa $P$, stößt. (Selbstverständlich stößt sie dann gleichzeitig an einen zweiten, zu $P$ bezüglich $O$ symmetrischen Punkt $P'$.) Die so gewonnene Figur vom \Pg{30}Flächeninhalt $4M^2$ ziehen wir im Verhältnis $2:1$ zusammen, erhalten auf diese Weise eine zu ihr homothetische Figur vom Parameter $M/2$ und dem Flächeninhalt $M^2$ und verschieben nun die letztere parallel mit sich selbst vom Nullpunkt aus zu jedem anderen Gitterpunkt als Mittelpunkt. Wir betrachten die gegenseitige Lage irgend zweier beliebiger unter den Figuren, die wir so erhalten: die eine sei die Figur um $O$ als Mittelpunkt; bei der anderen werden wir zu unterscheiden haben, ob ihr Mittelpunkt, etwa wie $P$, sich auf der Figur vom Parameter $M$ um den Nullpunkt findet, oder ob er, wie z. B. $R$, außerhalb der letzteren Figur fällt. Im ersteren Falle müssen offenbar beide zuvor genannten Figuren den Punkt $Q$, welcher die Verbindungslinie $OP$ ihrer Mittelpunkte halbiert, gemein haben; da sie nun nach einer früheren Bemerkung um den Punkt $Q$ zueinander symmetrisch liegen, so leuchtet es ein, daß sie durch eine diesem Punkte zugehörige Stützgerade der ersten Figur, die dann auch Stützgerade der zweiten Figur ist, vollständig getrennt werden, also sicher nicht ineinanderdringen. Im anderen Falle seien $H, K$ die Schnittpunkte der Begrenzungskurven beider Figuren mit der Verbindungslinie $OR$ der Mittelpunkte; dann ist
\[OH = KR < \frac{OR}{2},\]
und es zeigt folglich die Betrachtung paralleler Stützgeraden beider Figuren in den Punkten $H, K$, daß die Figuren vollständig auseinanderliegen. Somit wird durch die Gesamtheit der gezeichneten Figuren je von einem Flächeninhalt $M^2$ jedenfalls kein Stück der Ebene mehrfach überdeckt, im allgemeinen nicht einmal die ganze Ebene lückenlos erfüllt. Konstruiert man nun andererseits um jeden Gitterpunkt als Mittelpunkt ein Parallelogramm, dessen Seiten je die Länge 1 haben und zu den Koordinatenachsen parallel sind, wie z. B. das Parallelogramm
\[-\frac{1}{2} \leq x \leq \frac{1}{2}, \quad -\frac{1}{2} \leq y \leq \frac{1}{2}\]
(\Go{\Here-fig-8}{Fig. 8}), so wird die ganze Ebene von der Gesamtheit dieser Parallelogramme vom Inhalt 1 einfach und lückenlos überdeckt. Hieraus folgert man:
\FA{2-13}\[M^2 \leq 1, \tag{13}\]
und dieser Schluß läßt sich in genau derselben Weise streng begründen, wie dies in \Go{\Here-15}{§ 4}\Sic{3} für den Fall eines Parallelogramms geschehen ist. Aus der Ungleichung \FR{2-13}{(13)} folgt nun, daß die Figur vom Parameter $M$ höchstens den Flächeninhalt 4 hat, also innerhalb der gegebenen Figur vom Flächeninhalt 4 liegen muß oder äußerstenfalls mit ihr zusammenfällt, woraus dann unmittelbar die Richtigkeit des Satzes \Go{\Here-th-t-VII}{VII} einleuchtet.
\Figs{\Fig{18}{Um den Nullpunkt $O$ vier homothetische ovale Figuren, die größte gestrichelt, die zweitgrößte durch die Gitterpunkte $P$ und $P'$ gehend, dazu Ovale, die der zweitkleinsten kongruent sind, um die acht benachbarten Gitterpunkte, darunter $P$ oben, $P'$ unten und $R$ rechts. Auf $OP$ liegt der Punkt $Q$ mit einer Stützgeraden, auf $OR$ liegen die Punkte $H$ und $K$ mit parallelen Stützgeraden.}}

\setcounter{footnote}{0}\PaperStart{18}{§ 6. Das Produkt zweier binärer linearer Formen}
\SecTitle{\Pg{31}§~6.}{Das Produkt zweier binärer linearer Formen.}

Indem wir zu den Anwendungen der gewonnenen Sätze übergehen, betrachten wir ein Produkt von zwei binären linearen Formen:
\FA{2-14}\[\xi\eta = (\alpha x + \beta y)(\gamma x + \delta y), \tag{14}\]
wobei wir
\FA{2-15}\[\alpha\delta - \beta\gamma = 1 \tag{15}\]
annehmen. Ein solches Produkt stellt eine binäre indefinite \Example{51}quadratische Form in den Variabeln $x, y$ mit der Determinante $-\frac{1}{4}$ dar. Da nämlich $\xi\eta$ und $(\alpha x + \beta y)(\gamma x + \delta y)$ wegen \FR{2-15}{(15)} algebraisch-äquivalente Formen sind, so ist die Determinante von $(\alpha x + \beta y)(\gamma x + \delta y)$ gleich jener von $\xi\eta$, also $= -\frac{1}{4}$.

Setzen wir
\FA{2-16}\[\xi\eta = c, \quad \xi\eta = -c, \tag{16}\]
worin $c$ eine Konstante bedeutet, über die noch verfügt werden soll, so stellen diese Gleichungen im Koordinatensystem $(\xi, \eta)$, welches wir der Anschaulichkeit halber als rechtwinklig annehmen können\footnote{Indem wir über die Achsen des Koordinatensystems $(x, y)$ und über die Maßstäbe auf den Achsen entsprechend verfügen.} (\Go{\Here-fig-19}{Fig. 19}), zwei gleichseitige Hyperbeln dar, welche die Koordinatenachsen zu Asymptoten haben und eine kreuzförmige, bezüglich jeder der Achsen symmetrische Figur einschließen. Legt man in einem beliebigen Punkte $P = (\xi_0, \eta_0)$ eines der vier Hyperbeläste eine Tangente $APB$ an den Ast und symmetrisch dazu Tangenten an die drei übrigen Äste, so schließen die vier Tangenten ein Parallelogramm ein, welches für die gegebenen Hyperbeln einen bestimmten, bei der Variation der Tangenten konstant bleibenden Inhalt hat. Wir wollen nun die Konstante $c$ so bestimmen, daß dieser Flächeninhalt $= 4$ wird. Da für den letzteren wegen \FR{2-15}{(15)}
\[\iint dx\,dy = \iint d\xi\,d\eta\]
\Pg{32}gilt, so kann derselbe $= 2\overline{OA} \cdot \overline{OB}$ gesetzt werden; nun ist
\[\overline{AP} = \overline{PB}\]
folglich
\[\overline{OA} = 2\xi_0, \quad \overline{OB} = 2\eta_0;\]
daher ist der gesuchte Inhalt mit Rücksicht auf \FR{2-16}{(16)} gleich $8c$ und es ist also
\[c = \frac{1}{2}\]
zu nehmen.
\Figs{\Fig{19}{Vier Hyperbeläste mit den Achsen $\xi$ und $\eta$ als Asymptoten und dem Nullpunkt $O$, das aus vier Tangenten gebildete Parallelogramm mit den Ecken $A$ und $B$ auf den Achsen, der Berührungspunkt $P$ mit den Koordinaten $\xi_0$ und $\eta_0$, und ein gestrichelter Strahl von $O$ durch die Punkte $(p, q)$, $(2p, 2q)$ und $(x, y)$.}}

Wir werden im folgenden jene Gitterpunkte in Betracht ziehen, welche für $c = \frac{1}{2}$ innerhalb der von den vier Hyperbelästen begrenzten Figur liegen, deren Koordinaten also alle ganzzahligen Lösungen der Ungleichung
\FA{2-17}\[|(\alpha x + \beta y)(\gamma x + \delta y)| < \frac{1}{2} \tag{17}\]
darstellen. Zieht man durch einen Gitterpunkt $(x, y)$, der vom Nullpunkte verschieden sein soll, vom letzteren aus einen Strahl, so wird dieser Strahl möglicherweise noch andere, innerhalb der besagten Figur gelegene Gitterpunkte enthalten; jedenfalls wird es darunter einen dem Nullpunkte nächsten geben, etwa $(p, q)$, und es ist klar, daß die Koordinaten desselben zueinander teilerfremde Zahlen sein werden und durch Verdoppelung, Verdreifachung usf. derselben sich die Koordinaten der weiteren, auf dem nämlichen Strahle befindlichen Gitterpunkte ergeben: $(2p, 2q)$, $(3p, 3q)$, usf. bis zu $(x, y)$. Gitterpunkte $(p, q)$ mit teilerfremden Koordinaten, welche die Ungleichung \FR{2-17}{(17)} befriedigen, wollen wir \emph{\Example{50}primitive Lösungen} dieser Ungleichung nennen. So werden sich alle Gitterpunkte der genannten Figur auf Strahlen, die durch den Nullpunkt gehen, anordnen lassen, und unsere Betrachtung wird sich dann bloß auf die primitiven Lösungen von \FR{2-17}{(17)} beschränken können. Die letzteren werden in einer bestimmten, geometrisch sehr anschaulichen Weise zu ermitteln sein, nämlich mit Hilfe einer Tangente, welche längs eines Hyperbelastes gleitend, nach und nach alle primitiven Lösungen hervortreten läßt.

Um dies einzusehen, müssen wir zuerst die Verteilung der Gitterpunkte in einem Parallelogramm vom Flächeninhalt 4 studieren.

\setcounter{footnote}{0}\PaperStart{19}{§ 7. Verteilung der Gitterpunkte in einem Parallelogramm vom Inhalt 4}
\SecTitle{§~7.}{Verteilung der Gitterpunkte in einem Parallelogramm vom Inhalt 4.}

Es sei ein solches Parallelogramm um den Nullpunkt $O$ als Mittelpunkt gegeben. Es kann zunächst vorkommen, daß dasselbe nur Gitterpunkte enthält, die auf einer einzigen durch den Nullpunkt gehenden Geraden liegen, daher in beliebiger Anzahl vorhanden sein \Pg{33}können (z. B., wenn das Parallelogramm genügend lang in der Richtung einer der Achsen ist, \Go{\Here-fig-20}{Fig. 20}). Gibt es zweitens im Parallelogramm Gitterpunkte, die auf zwei verschiedenen Strahlen vom Nullpunkt aus liegen, so sei $A = (p, q)$ ein solcher Gitterpunkt auf dem einen, $B = (r, s)$ ein solcher auf dem anderen Strahl, wobei die Bezeichnungen so gewählt werden können, daß
\[ps - qr > 0\]
ausfällt. Dann ist es klar, daß das von diesen Punkten und den dazu bezüglich $O$ symmetrischen, $C = (-p, -q)$, $D = (-r, -s)$, als Ecken gebildete Parallelogramm ganz in dem gegebenen liegen muß, und da es den Inhalt $2(ps - qr)$ hat, so folgt hieraus notwendig:
\[ps - qr \leq 2.\]
Diese Ungleichung kann, da $ps - qr$ eine ganze Zahl ist, nur so bestehen, daß
\FA{2-18}\[\text{\emph{entweder}} \quad ps - qr = 2 \quad \text{\emph{oder}} \quad ps - qr = 1 \tag{18}\]
ist, und diese zwei Fälle werden nun zu unterscheiden sein.
\Figs{\Fig{20}{Ein langes, schmales, schräg liegendes Parallelogramm in einem Gitter von Punkten, mit dem Gitterpunkt $O$ als Mittelpunkt und weiteren Gitterpunkten in seinem Inneren.}%
\Fig{21}{Ein Parallelogramm mit den Ecken $A \equiv (p, q)$ rechts, $B \equiv (r, s)$ oben, $C$ links und $D$ unten, dem Mittelpunkt $O$, den Diagonalen $AC$ und $BD$ und den Seitenmitten $E$, $F$, $G$, $H$, die zu einem Rechteck verbunden sind.}}

Im ersteren Falle hat das von den vier bezeichneten Punkten gebildete Parallelogramm genau den Inhalt 4; dies ist nur so möglich, daß diese Punkte mit den Ecken des gegebenen Parallelogramms bzw. zusammenfallen. Gibt es nun im Inneren des letzteren keine Gitterpunkte außer dem Nullpunkte, dann liegt offenbar der erste von den im \Go{\Here-16}{§ 4} besprochenen Grenzfällen vor, und es werden sonach neben den Ecken des Parallelogramms auch die Mittelpunkte seiner Seiten (\Go{\Here-fig-21}{Fig. 21}), $E, F, G, H$, Gitterpunkte sein.

Um diese Umstände weiter arithmetisch auszulegen, identifizieren wir $OAB$ mit dem gleichbezeichneten Dreieck vom Inhalt 1 in der \Go{\Here-fig-19}{Figur 19} und transformieren das Koordinatensystem der $x, y$ durch eine ganzzahlige lineare Substitution von der Determinante 1 derart, daß die Mittelpunkte zweier anstoßender Seiten des Parallelogramms, etwa $E, F$, im neuen System $X, Y$ die Koordinaten $1, 0$ resp. $0, 1$ \Pg{34}erhalten. Dann müssen die Gleichungen der Diagonalen in die folgenden übergehen:
\[X - Y = 0, \quad X + Y = 0,\]
und es sind sonach
\[\xi = \varrho(X - Y), \quad \eta = \sigma(X + Y)\]
die transformierten Ausdrücke von $\xi, \eta$, wobei $\varrho, \sigma$ positiv sind und zum Produkt $\frac{1}{2}$ ergeben müssen, weil der Wert 1 der Determinante der Formen $\xi, \eta$ durch unsere Substitution nicht geändert wird; im übrigen bleibt etwa $\varrho$ beliebig. Die Form $\xi\eta$ geht dann in die Form $\frac{1}{2}(X^2 - Y^2)$ über. Läßt sich umgekehrt $\xi\eta$ durch eine ganzzahlige Substitution von der Determinante 1 in $\frac{1}{2}(X^2 - Y^2)$ transformieren, --- wir bezeichnen dieses Verhalten als arithmetische Äquivalenz der beiden Formen ---, so entsprechen ganzzahligen Lösungen der Ungleichung
\[|\xi\eta| \leq \frac{1}{2}\]
ganzzahlige Lösungen der folgenden:
\[\frac{1}{2}|(X - Y)(X + Y)| \leq \frac{1}{2};\]
die letztere hat aber außer $(0, 0)$ nur noch die folgenden acht primitiven ganzzahligen Lösungen:
\[(\pm 1, 0), \quad (0, \pm 1), \quad (\pm 1, \pm 1).\]
In diesem Fall enthält also der von den vier Hyperbelästen eingeschlossene Bereich auf den beiden Achsen unendlich viele Gitterpunkte, außerhalb derselben dagegen nur vier Gitterpunkte, die auf den Hyperbelästen symmetrisch liegen und für welche $|\xi\eta|$ genau $= \frac{1}{2}$ wird.

Nehmen wir jetzt an, es sei zwar $ps - qr = 2$, es liege aber noch im Inneren des Parallelogramms $ABCD$ ein vom Nullpunkte verschiedener Gitterpunkt $(r', s')$ und zwar etwa im Quadranten $AOB$ und nicht auf der Strecke $OA$, dann zeigt es sich ebenso, wie vorhin entsprechend für die Punkte $(p, q)$, $(r, s)$, daß $ps' - qr' = 1$ sein muß\footnote{Die Eventualität $ps' - qr' = 2$ ist von vornherein ausgeschlossen, da der Punkt $(r', s')$ im Inneren des gegebenen Parallelogramms liegen soll.}, also das von den Punkten
\[(p, q), \quad (r', s'), \quad (-p, -q), \quad (-r', -s')\]
gebildete Parallelogramm dem Inhalte nach die Hälfte des gegebenen beträgt, und hieraus geht auf Grund einer einfachen geometrischen Überlegung hervor, daß der Punkt $(r', s')$ notwendig auf der Geraden $EF$ liegt; würde nun $(r', s')$ nicht auf $OB$ fallen, so würde analog einzusehen sein, daß dieser Punkt auf der Geraden $HE$ liegen, somit in $E$ fallen müßte, was ein Widerspruch gegen die Voraussetzung be\Pg{35}treffs $(r', s')$ wäre. Also kann nur $r = 2r'$, $s = 2s'$ sein. Alsdann geht $\xi\eta$ durch die unimodulare ganzzahlige Substitution
\[x = pX + r'Y, \quad y = qX + s'Y\]
in $XY$ über, und die Ungleichung $|\xi\eta| \leq \frac{1}{2}$ hat nur die vier primitiven ganzzahligen Lösungen $(X, Y) = (\pm 1, 0)$, $(0, \pm 1)$.

Nehmen wir andererseits an, daß \emph{nicht alle vier Ecken des gegebenen Parallelogramms vom Inhalt 4 Gitterpunkte} sind, so haben wir notwendig
\FA{2-19}\[ps - qr = 1. \tag{19}\]
Wir wenden alsdann auf das Zahlengitter der $x, y$ die Substitution
\[x = pX + rY, \quad y = qX + sY\]
an, wodurch die Punkte $(x, y) = (p, q)$, $(r, s)$ bzw. in die Punkte $(X, Y) = (1, 0)$, $(0, 1)$ übergehen. Sollten dann außer den fünf Gitterpunkten $(X, Y) = (0, 0)$, $(\pm 1, 0)$, $(0, \pm 1)$ noch weitere zwei, etwa $(P, Q)$, $(-P, -Q)$ im Parallelogramm liegen, so kann hierbei jede der Determinanten
\[\begin{vmatrix} P, & 1 \\ Q, & 0 \end{vmatrix} = -Q, \quad \begin{vmatrix} P, & 0 \\ Q, & 1 \end{vmatrix} = P\]
jedenfalls nur einen von den Werten $0$, $+1$, $-1$ haben; da jedoch die Kombinationen $(P = \pm 1, Q = 0)$ und $(P = 0, Q = \pm 1)$ bereits vertreten sind, so kommen nur die vier $(P = \pm 1, Q = \pm 1)$ in Betracht; nehmen wir nun an, es liege von den letzteren etwa der Punkt $(-1, 1)$ und hiermit auch $(1, -1)$ im Parallelogramm, so können dann die Punkte $(1, 1)$, $(-1, -1)$ nicht mehr im Parallelogramm liegen, weil sonst aus den zwei Punkten $(1, -1)$, $(1, 1)$ die Determinante $\begin{vmatrix} 1 & 1 \\ -1 & 1 \end{vmatrix} = 2$ hervorginge, was unseren Voraussetzungen nicht entspricht.

Somit liegen im gegebenen Parallelogramm, in dem jetzt untersuchten Falle, außer dem Mittelpunkt entweder 4 oder 6 Gitterpunkte; weitere Eventualitäten gibt es nicht.

Um noch bei Eintritt der zweiten Eventualität die Lage des Parallelogramms zu den 6 Gitterpunkten zu erkennen, fragen wir nach den an Flächeninhalt kleinsten Parallelogrammen unter allen, die das Sechseck jener Gitterpunkte in sich schließen. Man erkennt zunächst, daß, wenn in einem solchen kleinsten Parallelogramm irgend eine Seite nur einen einzigen Eckpunkt vom ganzen Sechseck enthalten soll, dieser notwendig in der Mitte der Seite liegen muß; denn sonst könnte durch Drehung dieser Seite um den bezeichneten Punkt und der gegenüberliegenden Seite um den zu jenem bezüglich $O$ symmetrischen Punkt der Inhalt des Parallelogramms verkleinert werden (\Go{\Here-fig-22}{Fig. 22}). Es erhellt sodann, daß die Verbindungslinie der beiden \Pg{36}besagten Punkte Mittellinie des Parallelogramms sein wird, und hieraus folgt, daß des letzteren übrige zwei Seiten mit zwei Seiten des Sechsecks zusammenfallen müssen (\Go{\Here-fig-23}{Fig. 23}). Daneben bleibt nur noch die Möglichkeit bestehen, daß alle vier Seiten des Parallelogramms mit vier Seiten des Sechsecks bzw. zusammenfallen, was nur in der auf \Go{\Here-fig-24}{Fig. 24} dargestellten Weise geschehen kann. Dies sind die einzigen Fälle, in denen der Inhalt unseres Parallelogramms einen minimalen Wert haben kann, und da derselbe in diesen Fällen offenbar 4 beträgt, so sind hiermit überhaupt diejenigen Parallelogramme vom Inhalt 4 gefunden, welche ein Sechseck von Gitterpunkten enthalten. Da nun das zweite, der \Go{\Here-fig-24}{Fig. 24} entsprechende Parallelogramm offenbar auch seine übrigen zwei Ecken zu Gitterpunkten hat, also zu dem schon früher abgehandelten Falle gehört, so bleibt die auf \Go{\Here-fig-23}{Fig. 23} dargestellte Lage als die hier einzig mögliche bestehen.
\Figs{\Fig{22}{Ein Sechseck mit Mittelpunkt in einem umschriebenen Parallelogramm, dessen linke und rechte Seite je eine Ecke des Sechsecks enthalten und gestrichelt in einer um diese Ecken gedrehten Lage gezeichnet sind; ohne Buchstaben.}%
\Fig{23}{Ein Sechseck mit Mittelpunkt in einem Parallelogramm, dessen obere und untere Seite je eine Sechseckseite enthalten und dessen beide anderen Seiten je durch eine Ecke des Sechsecks gehen, mit drei gestrichelten Strecken vom Mittelpunkt zu Ecken des Sechsecks; ohne Buchstaben.}%
\Fig{24}{Ein Parallelogramm, dessen vier Seiten je eine Seite des einbeschriebenen Sechsecks enthalten; die beiden übrigen Sechseckseiten verbinden Seitenmitten und schneiden die Ecken links oben und rechts unten ab. Punkte stehen in den Ecken, den Seitenmitten und dem Mittelpunkt des Parallelogramms, und zwei gestrichelte Linien verbinden gegenüberliegende Seitenmitten; ohne Buchstaben.}}

\setcounter{footnote}{0}\PaperStart{20}{§ 8. Eigenschaften der Lösungen von |ξη| < 1/2}
\SecTitle{§~8.}{Eigenschaften der Lösungen von $|\xi\eta| < \frac{1}{2}$.}

Wir kehren nun zur Betrachtung sämtlicher Parallelogramme vom Flächeninhalt 4 zurück, die den Nullpunkt zum Mittelpunkt und die zwei Geraden
\FA{2-20}\[\xi = \alpha x + \beta y = 0, \quad \eta = \gamma x + \delta y = 0 \qquad (\alpha\delta - \beta\gamma = 1) \tag{20}\]
zu Diagonalen haben, also von den zwei Hyperbeln
\[\xi\eta = \pm \frac{1}{2}\]
eingeschlossen werden. Dabei schließen wir die schon vorher erledigten Fälle aus, daß die Form $\xi\eta$ in den Variabeln $x, y$ sei es mit der Form $XY$, sei es mit der Form $\frac{1}{2}(X^2 - Y^2)$ arithmetisch äquivalent ist.

Sind $2\varrho$, $2\sigma$ die Längen der auf der $\xi$- bzw. $\eta$-Achse gelegenen halben Diagonalen eines solchen Parallelogramms, wobei $\varrho\sigma = \frac{1}{2}$ ist, so sind
\[\frac{\xi}{2\varrho} + \frac{\eta}{2\sigma} = \pm 1, \quad \frac{\xi}{2\varrho} - \frac{\eta}{2\sigma} = \pm 1\]
die Gleichungen der vier Seiten dieses Parallelogramms, und mit Rück\Pg{37}sicht darauf kann man das Innere und die Begrenzung dieses letzteren durch die Ungleichung
\FA{2-21}\[\left|\frac{\xi}{2\varrho}\right|+\left|\frac{\eta}{2\sigma}\right|\leq 1 \tag{21}\]
definieren.

Den Ergebnissen des \Go{\Here-19}{§ 7} zufolge wird ein jedes der in Rede stehenden Parallelogramme im allgemeinen entweder nur \emph{ein} Paar entgegengesetzter primitiver Lösungen der Ungleichung
\FA{2-22}\[|\xi\eta|<\frac{1}{2} \tag{22}\]
und dann beliebig viele äquidistante Gitterpunkte auf einer Geraden durch den Nullpunkt oder \emph{zwei} Paare entgegengesetzter primitiver Lösungen und dann ausschließlich diese vier Gitterpunkte (außer $O$) enthalten; endlich kann noch der besondere Fall eintreten, daß sechs Gitterpunkte (außer $O$) im Parallelogramm liegen, und zwar alle auf der Begrenzung desselben; da aber im letzteren Falle zwei von den Gitterpunkten in den Mitten zweier gegenüberliegender Seiten des Parallelogramms, also auf zwei Hyperbelästen liegen und daher die \emph{Gleichung}
\FA{2-23}\[|\xi\eta|=\frac{1}{2} \tag{23}\]
erfüllen, die übrigen vier dagegen sicherlich \emph{im Inneren} der von den vier Hyperbelästen begrenzten Figur enthalten sind, also der \emph{Ungleichung} \FR{2-22}{(22)} genügen, so gibt es im Parallelogramm auch in diesem Falle bloß zwei primitive Lösungspaare von \FR{2-22}{(22)}.

Wir zeigen nun andererseits, daß \emph{zu jeder primitiven Lösung $(p, q)$ von \FR{2-22}{(22)} sich ein Parallelogramm \FR{2-21}{(21)} konstruieren läßt, welches außer dem Nullpunkte nur die zwei Gitterpunkte $(p, q)$, $(-p, -q)$ und keine weiteren enthält.} Wir legen zu diesem Behufe durch den Punkt $(p, q)=A$, welcher etwa im positiven $\xi, \eta$-Quadranten und, wie wir der Einfachheit wegen annehmen wollen, weder auf der $\xi$- noch auf der $\eta$-Achse liege, eine Tangente an den in demselben Quadranten befindlichen Hyperbelast, und zwar etwa jene von den beiden möglichen Tangenten, deren Berührungspunkt die kleinere Abszisse hat. Durch die Spiegelungen der konstruierten Tangente an den Achsen geht ein Parallelogramm vom Inhalt 4 hervor, welches außer $(p, q)$ und $(-p, -q)$ sicherlich noch weitere vom Nullpunkte verschiedene Gitterpunkte enthalten wird. Liegen dieselben alle auf der Begrenzung des Parallelogramms, so tritt, weil die Äquivalenz der Form $\xi\eta$ in $x, y$ mit $\frac{1}{2}(X^2-Y^2)$ ausgeschlossen wurde, notwendig der zu Ende des \Go{\Here-19}{§ 7} besprochene Fall von sechs Gitterpunkten ein, welche alsdann die auf \Go{\Here-fig-25}{Fig. 25} dargestellte Lage haben und wobei die durch $A$ laufende Seite noch einen zweiten Gitterpunkt, $B$, enthält. Liegt dagegen ein von $A$ verschiedener Gitterpunkt, etwa $(r, s)=B$, \emph{im Inneren} des Parallelogramms, so enthält dieses letztere außer dem Nullpunkte not\Pg{38}wendig nur die vier Gitterpunkte: $(p, q)$, $(-p, -q)$, $(r, s)$, $(-r, -s)$ und keine weiteren (\Go{\Here-fig-26}{Fig. 26}). Zerfällt man dann das Parallelogramm durch Konstruktion der zu den Seiten parallelen Mittellinien in vier Quadranten, so sieht man leicht ein, daß $A$ und $B$ nicht in einem und demselben Quadranten liegen können (und eo ipso auch nicht in zwei gegenüberliegenden Quadranten): denn es würde sonst auch der Punkt $(p-r, q-s)$ in das Parallelogramm fallen, dieses also mehr als vier Gitterpunkte (außer $O$) enthalten, die nicht alle auf seiner Begrenzung lägen, was ausgeschlossen ist. Daher wird jedenfalls der Quotient $\left|\frac{\xi}{\eta}\right|$ für $B$ kleiner als für $A$ ausfallen:
\FA{2-24}\[\left|\frac{\xi}{\eta}\right|_{B}<\left|\frac{\xi}{\eta}\right|_{A}. \tag{24}\]
\Figs{\Fig{25}{Achsenkreuz mit den Achsen $\xi$ und $\eta$, vier Hyperbeläste und ein Tangentenparallelogramm mit den Ecken auf den Achsen; der Nullpunkt und sechs Gitterpunkte auf der Begrenzung sind als Punkte gezeichnet, einer davon mit $A$ bezeichnet, zwei Berührungspunkte sind durch kleine Querstriche markiert.}%
\Fig{26}{Achsenkreuz mit den Achsen $\xi$ und $\eta$ und dem Nullpunkt $O$, vier Hyperbeläste und zwei Tangentenparallelogramme durch $A$ mit den Ecken $\Eta$, $\Xi$ und $\Eta'$, $\Xi'$ auf den Achsen, dazu gestrichelte Mittellinien durch $O$, die Gitterpunkte $A$, $B$, $B'$ und ihre unbezeichneten Gegenpunkte sowie der als kleiner Kreis gezeichnete Punkt $(B)$.}}

Zieht man nun durch $A$ die andere Tangente an den nämlichen Hyperbelast, so erhellt aus denselben Gründen, wie vorhin, daß das zugehörige \Example{62}Tangentenparallelogramm außer $(p, q)$ noch eine Lösung von \FR{2-22}{(22)}, etwa $(r', s')=B'$, enthalten wird, welche sodann von $(p, q)$ wiederum durch eine Mittellinie des neuen Parallelogramms getrennt sein wird, so daß sicher
\FA{2-25}\[\left|\frac{\xi}{\eta}\right|_{A}<\left|\frac{\xi}{\eta}\right|_{B'} \tag{25}\]
ist.

Wir lassen nun die eine der durch $A$ gezogenen Tangenten, $A\Eta$, gegen die andere, $A\Xi'$, hin an der Hyperbel kontinuierlich gleiten, bis sie mit $A\Xi'$ zusammenfällt. Der Punkt $A$ bleibt dann fort\Pg{39}während im Inneren des Dreiecks liegen, welches von den Achsen und der beweglichen Tangente gebildet wird; folglich kann dabei gleichzeitig mit $B$ weder $B'$ noch sonst ein anderer Gitterpunkt, der vom Nullpunkte $O$ und den zu $A, B$ bezüglich $O$ symmetrischen Punkten verschieden wäre, sich im Parallelogramm vorfinden, und es ist somit klar, daß in einem bestimmten Momente der Punkt $B$ aus dem Parallelogramm heraustreten und nachher noch eine Zeitlang weder $B$ noch ein sonstiger neuer Gitterpunkt sich im Parallelogramm befinden wird. Die besagte Tangente wird somit während ihrer Bewegung sicherlich auch in solche Lagen kommen, bei denen das zugehörige Parallelogramm außer $(0, 0)$, $(p, q)$, $(-p, -q)$ keine weiteren Gitterpunkte enthält, was zu beweisen war.

\setcounter{footnote}{0}\PaperStart{21}{§ 9. Die Kette der primitiven Lösungen}
\SecTitle{§~9.}{Die \Example{38}Kette der primitiven Lösungen.}

Es ist nun leicht zu zeigen, daß es keine primitive Lösung der Ungleichung \FR{2-22}{(22)} geben kann, deren zugehöriger Betrag von $\xi/\eta$ der Größe nach zwischen den Beträgen $\left|\frac{\xi}{\eta}\right|_{A}$ und $\left|\frac{\xi}{\eta}\right|_{B}$ läge.

Denn angenommen, $C=(x, y)$ wäre eine solche Lösung, so seien $(B)$ und $(C)$ diejenigen Punkte im positiven $\xi, \eta$-Quadranten, welche mit $B$ bzw. $C$ in den Beträgen $|\xi|$, $|\eta|$ übereinstimmen, also $B$ bzw. $C$ selbst oder Spiegelbilder davon an den Achsen oder dem Punkte $O$ vorstellen; die Annahme bedeutet, daß $(C)$ im Winkelraume $AO(B)$ der von $O$ durch $A$ und $(B)$ gezogenen Strahlen liege. Dann ließe sich dem soeben Bewiesenen zufolge eine Tangente an den Hyperbelast im ersten Quadranten konstruieren, welche den Punkt $(C)$ auf der Seite des Nullpunktes, dagegen $A$ und $(B)$ auf der anderen Seite liegen läßt, --- und dies würde jedenfalls erfordern, daß $(C)$ innerhalb des Dreiecks $OA(B)$ sich befinde. Alsdann aber würde eines der beiden Tangentenparallelogramme, welche aus den zwei Tangenten durch $A$ bzw. hervorgehen, alle drei Punkte $A, B, C$ und die dazu bezüglich $O$ symmetrischen enthalten, und zwar nicht alle auf der Begrenzung, was ausgeschlossen ist.
\Figs{\Fig{27}{Achsen $\xi$ und $\eta$ mit dem Nullpunkt $O$ und ein Hyperbelast im ersten Quadranten mit vier Tangenten, von denen zwei durch $A$, eine durch $(B)$ und eine durch $B'$ geht. Gestrichelt sind zwei Strahlen von $O$ durch $(B)$ und durch $A$ und die Strecke von $(B)$ nach $A$. Die Punkte $A$, $B$ (links von der $\eta$-Achse) und $B'$ (rechts unten) sind schwarz, die Punkte $(B)$ und $(C)$ als kleine Kreise gezeichnet.}}

Hiermit ist in der beweglichen Tangente am Hyperbelaste $\xi\eta=\frac{1}{2}$, $\xi>0$, ein Mittel gewonnen, alle primitiven Lösungen $(x, y)$ der Ungleichung \FR{2-22}{(22)}, für die $\eta\geq 0$ ist, durch aufeinanderfolgende Absonderung \Pg{40}je einer von ihnen in ganz bestimmter Anordnung hervortreten zu lassen. Man läßt die Tangente, von einer bestimmten Lage derselben ausgehend, einmal in der einen, ein anderes Mal in der anderen Richtung an dem Hyperbelaste ins Unendliche fortgleiten, konstruiert beständig das Spiegelbild der Tangente an der $\eta$-Achse und gewinnt eine Kette der über der $\xi$-Achse gelegenen primitiven Lösungen $A_{\varkappa}$ von \FR{2-22}{(22)}, ausgehend von einer beliebigen solchen Lösung $A_0$, wobei die Reihenfolge der Lösungen durch eine der Ungleichungen
\FA{2-26}\[\left|\frac{\xi}{\eta}\right|_{A_{\varkappa}}>\left|\frac{\xi}{\eta}\right|_{A_{\varkappa+1}},\quad\text{bzw.}\quad\left|\frac{\eta}{\xi}\right|_{A_{\varkappa}}>\left|\frac{\eta}{\xi}\right|_{A_{\varkappa-1}} \tag{26}\]
gekennzeichnet wird, je nachdem die Kette in der einen oder anderen Richtung durchlaufen wird, unter $A_{\varkappa}, A_{\varkappa+1}$ bzw. $A_{\varkappa}, A_{\varkappa-1}$ zwei benachbarte Glieder der Kette verstanden. Dieses Gesetz der Anordnung läßt sich noch schärfer fassen: legt man nämlich durch den Punkt $A_{\varkappa}$ jene von den zwei in Betracht kommenden Tangenten, deren zugehöriges Parallelogramm den folgenden Punkt $A_{\varkappa+1}$ enthält, so müssen $A_{\varkappa}$ und $A_{\varkappa+1}$, wie wir gesehen haben, in zwei anstoßenden von den vier Quadranten, in welche das genannte Parallelogramm durch Konstruktion der Mittellinien zerfällt, zu liegen kommen (\Go{\Here-fig-28}{Fig. 28}), woraus dann notwendig
\FA{2-27}\[|\xi|_{A_{\varkappa}}>|\xi|_{A_{\varkappa+1}} \tag{27}\]
folgt, und in ganz entsprechender Weise ergibt sich, wenn man hier die Rollen von $A_{\varkappa}$ und $A_{\varkappa+1}$ vertauscht:
\FA{2-28}\[|\eta|_{A_{\varkappa}}<|\eta|_{A_{\varkappa+1}}. \tag{28}\]

\emph{Es ordnen sich somit die primitiven Lösungen von \FR{2-22}{(22)} durch unser Verfahren in der Weise an, daß $|\xi|$ fortwährend abnimmt und $|\eta|$ fortwährend wächst, oder umgekehrt, und zwar je nach dem Bewegungssinne der Tangente. Für zwei aufeinanderfolgende primitive Lösungen $A_{\varkappa}$, $A_{\varkappa+1}$ hat dabei das Dreieck $OA_{\varkappa}A_{\varkappa+1}$ jedesmal, sei es mit positivem, sei es mit negativem Umlaufssinne, den Flächeninhalt $\frac{1}{2}$.}

\setcounter{footnote}{0}\PaperStart{22}{§ 10. Ketten mit Ende}
\SecTitle{§~10.}{Ketten mit Ende.}

Wofern keine der Achsen vom Nullpunkte verschiedene Gitterpunkte enthält, wird die Kette der primitiven Lösungen von \FR{2-22}{(22)} sich nach beiden Richtungen ins Unendliche erstrecken. Anders ist es, wenn auch auf einer oder auf beiden Achsen sich Gitterpunkte befinden, und diese Grenzfälle wollen wir jetzt betrachten.

Es mögen etwa auf der $\xi$-Achse Gitterpunkte vorhanden sein und $A_0$ sei der nach der positiven Seite dem Nullpunkte nächste unter ihnen. Wir können unter Zulassung einer entsprechenden ganzzahligen unimodularen Transformation der Variabeln annehmen, daß $A_0$ die \Pg{41}Koordinaten $1, 0$ hat. Dann ergibt sich, da $A_0$ auf der Geraden $\eta = 0$ liegt (vgl. \FR{2-20}{(20)}):
\[\gamma = 0\]
und in der Folge
\[\alpha = \frac{1}{\delta},\]
woraus
\[\xi = \frac{1}{\delta}(x + \beta\delta y), \quad \eta = \delta y\]
hervorgeht, und da es hier bloß auf die Werte von $|\xi\eta|$ ankommt, so können wir $\delta = 1$ annehmen, worauf sich die beiden Formen, wenn wir noch $-a$ für $\beta\delta$ setzen, in der Gestalt
\FA{2-29}\[\xi = x - ay, \; \eta = y \tag{29}\]
schreiben. Der Grenzfall, den wir hier betrachten, läuft also wesentlich darauf hinaus, daß in der ursprünglich gegebenen Form $\eta$ die Koeffizienten ein rationales Verhältnis haben.
\Figs{\Fig{28}{Vier Hyperbeläste um das Achsenkreuz mit dem Mittelpunkt $O$, zwei Tangentenparallelogramme mit Ecken auf den Achsen, gestrichelte Parallelen zu den Achsen und gestrichelte Strecken von $O$ zu den Berührungspunkten, dazu Gitterpunkte, von denen $A_{\varkappa+1}$ und $A_\varkappa$ bezeichnet sind, und ein kleiner Kreis mit der Bezeichnung $(A_{\varkappa+1})$.}%
\Fig{29}{Achsen $\xi$ und $\eta$ mit dem Nullpunkt $O$, ein Hyperbelast und zwei Tangenten an ihn, von denen die eine durch den Punkt $A_0$ auf der $\xi$-Achse, die andere durch den Punkt $A_1$ geht.}}

Legen wir nun durch den Punkt $A_0$ jene Tangente an die Hyperbel $\xi\eta = \frac{1}{2}$, deren Berührungspunkt im Endlichen liegt (\Go{\Here-fig-29}{Fig. 29}), so enthält das zugehörige Tangentenparallelogramm vom Inhalt 4 eine weitere primitive Lösung $A_1$ oberhalb der $\xi$-Achse und es gibt dann keinen Gitterpunkt\Sic{4} $C$, wofür
\FA{2-30}\[0 < \left|\frac{\eta}{\xi}\right|_C < \left|\frac{\eta}{\xi}\right|_{A_1} \tag{30}\]
wäre, was genau in der Art von \Go{\Here-21}{§ 9} zu beweisen ist. Ziehen wir hernach durch $(A_1)$ diejenige Tangente an $\xi\eta = \frac{1}{2}$, welche einen Berührungspunkt mit größerem $|\xi|$ aufweist, so enthält das zugehörige Tangentenparallelogramm den Punkt $A_0$, und wenn wir dann die letztgenannte Tangente entlang der Hyperbel in der Richtung der wach\Pg{42}senden $|\xi|$ gleiten lassen, so wird im gleichzeitig variierten Parallelogramm fortan nur noch die einzige primitive Lösung $A_0$ enthalten sein, denn eine weitere $C$ müßte jedenfalls der Ungleichung \FR{2-30}{(30)} genügen, was nicht möglich ist.

\emph{Somit erscheint im vorliegenden Grenzfalle die Kette der primitiven Lösungen von \FR{2-22}{(22)} nach der Richtung der wachsenden $|\xi|$ im Punkte $A_0$ abgebrochen und wir haben in $A_0$ eine erste Lösung, von welcher die Kette angeht.}

Von da aus kann sich die Kette in der Richtung der abnehmenden $|\xi|$ ins Unendliche erstrecken oder aber auch nach dieser Richtung abbrechen. Letzteres wird nämlich dann und nur dann der Fall sein, wenn auch die $\eta$-Achse Gitterpunkte enthält, also die Gleichung $\xi = x - ay = 0$ vom Nullpunkte verschiedene ganzzahlige Lösungen besitzt, wozu es sichtlich notwendig und hinreichend ist, daß $a$ eine rationale Größe ist. Ist dagegen $a$ irrational, so ist die Kette nach der besagten Richtung endlos.

Dieser Fall $\eta = y$ bietet ein besonderes arithmetisches Interesse dar. Man erkennt nämlich, daß die sich in diesem Falle ergebende Kette der primitiven Lösungen $(x, y)$ von $|\xi\eta| = |(x - ay)y| < \frac{1}{2}$ in den Größen $x/y$ die fortlaufenden Näherungsbrüche eines Kettenbruchs für $a$ liefert, welcher unter den sämtlichen möglichen Kettenbrüchen für $a$ am schnellsten konvergiert.\footnote{Darüber vgl. Minkowski, Über die Annäherung an eine reelle Größe durch rationale Zahlen. Math. Ann. Bd. LIV S. 91 ff.}

\setcounter{footnote}{0}\PaperStart{23}{§ 11. Nichthomogene zerlegbare quadratische Ausdrücke}
\SecTitle{§~11.}{Nichthomogene zerlegbare quadratische Ausdrücke.}

Wir wollen jetzt nichthomogene zerlegbare quadratische Ausdrücke von der Gestalt
\FA{2-31}\[(\xi - \xi_0)(\eta - \eta_0) = (\alpha x + \beta y - \xi_0)(\gamma x + \delta y - \eta_0) \tag{31}\]
betrachten, wozu wesentlich andere Überlegungen als bei den homogenen Ausdrücken erforderlich sind. Die wichtigste Anwendung der Untersuchung, die sich an solche Formen knüpfen wird, bezieht sich auf die Frage nach der Annäherung eines Ausdrucks $x - ay - b$, worin $a$, $b$ beliebige reelle Größen bedeuten, mittels rationaler ganzer $x$, $y$ an die Null. Die ersten diesen Gegenstand betreffenden Sätze stellte Tschebyschew auf\footnote{Ob odnom arifmetičeskom woprosje. (Über eine arithmetische Frage.) Denkschr. d. Petersb. Akad. Bd. X. 1866. (Auch in franz. Übers. in den „Oeuvres de P. L. Tchebychef“, hgg. v. Markow u. Sonin. Bd. 1. S. 637 ff.)}, indem er die Existenz ganzzahliger Lösungen $(x, y)$ der Ungleichung
\[|x - ay - b| < \frac{2}{|y|}\]
\Pg{43}nachwies und solche Lösungen mit Hilfe je zweier sukzessiver Näherungswerte des für $a$ zu bildenden Kettenbruchs aufstellte. Hermite ging auf die Tschebyschewschen Sätze ein\footnote{Sur une extension donnée à la théorie des fractions continues par M. Tchebychef. Crelles Journ. Bd. 88. 1880.} und gab einen zweiten Beweis derselben, welcher sich auf einen Hilfssatz über definite ternäre quadratische Formen stützt und zu einer etwas schärferen Annäherung, als die Tschebyschewsche, führt.

Wir werden im folgenden durch geometrische Behandlung des Problems nicht nur zu einem allgemeineren Resultate, als dem von Tschebyschew angegebenen, gelangen, sondern auch die Annäherung der fraglichen Ausdrücke an Null erheblich verschärfen. Wir ziehen statt der speziellen quadratischen Verbindung $(x - ay - b)y$ die allgemeinere \FR{2-31}{(31)} in Betracht und werden beweisen, daß zu derselben sich immer ganze Zahlen $x$, $y$ derart angeben lassen, daß
\FA{2-32}\[|(\xi - \xi_0)(\eta - \eta_0)| \leq \frac{1}{4} \tag{32}\]
wird; dabei können die betreffenden Zahlen $x$, $y$ unter Umständen auch beide gleich Null sein. Es wird sich ferner zeigen, daß das Gleichheitszeichen hier nur in dem Falle erforderlich ist, wo der Ausdruck $(\xi - \xi_0)(\eta - \eta_0)$ in den Variabeln $x$, $y$ mit dem Ausdrucke $(X - \frac{1}{2})(Y - \frac{1}{2})$ arithmetisch äquivalent ist.

Zunächst soll die Idee der geometrischen Methode, die uns zu dieser Erkenntnis führen wird, auseinandergesetzt werden.

Es sei eine konvexe Eichfigur vom Inhalt $J$ um den Nullpunkt als Mittelpunkt gegeben; sie soll so klein sein, daß, wenn sie von da aus zu jedem anderen Gitterpunkt als Mittelpunkt parallel mit sich selbst verschoben wird, alle so entstehenden Figuren auseinanderliegen (\Go{\Here-fig-30}{Fig. 30}). Diese letzteren dehnen wir in der bereits wiederholt angewandten Weise in einem kontinuierlich wachsenden Dilatationsverhältnis $t$ von ihren Mittelpunkten so lange aus, bis sie zum erstenmal zusammenstoßen; die neu gewonnenen Figuren entsprechen sodann, der im \Go{\Here-14}{§ 2} eingeführten Bezeichnung gemäß, dem Parameter $t = M/2$ und jede von ihnen hat den Flächeninhalt $M^2 J/4$. Dabei werden im allgemeinen zwischen den einzelnen Figuren noch Lücken vorhanden sein. Nun dehnen wir die Figuren weiter aus, bis sie bei einem bestimmten anderen Werte des Parameters, etwa $t = N/2$ (und \Pg{44}also dem Flächeninhalt $N^2 J/4$ jeder einzelnen Figur), keine Lücken mehr lassen, sondern die ganze Ebene vollständig und mindestens einfach überdecken. Dieser Zustand muß sichtlich dann bereits erreicht sein, wenn die Figur um den Nullpunkt den Bereich
\[-\frac{1}{2} \leq x \leq \frac{1}{2}, \quad -\frac{1}{2} \leq y \leq \frac{1}{2}\]
ganz einschließt. Während wir nun für den Flächeninhalt $M^2 J/4$ die Existenz einer oberen Grenze, und zwar der Grenze 1, nachgewiesen hatten, läßt sich für $N^2 J/4$ im allgemeinen keine obere Grenze angeben. (Es genügt z. B. die Eichfigur als eine Ellipse anzunehmen, deren große Achse etwa in der $x$-Achse liegt und die ein entsprechend kleines Verhältnis der kleinen zur großen Achse aufweist, damit der Parameter $N/2$ eine beliebig angebbare Grenze überschreite. \Go{\Here-fig-31}{Fig. 31}). Indessen lassen sich gewisse besondere Figuren angeben, bei denen für $N^2 J/4$ eine obere Grenze existiert; dies ist nämlich immer dann der Fall, wenn die Figur vom Parameter $M$ mehr als zwei Gitterpunkte auf der Begrenzung enthält.
\Figs{\Fig{30}{Neun Gitterpunkte in drei Reihen als Mittelpunkte von neun Quadraten, um jeden Punkt zwei ausgezogene ähnliche konvexe Figuren, von denen die größeren in jeder Spalte oben und unten aneinanderstoßen, und eine noch größere gestrichelte, wobei die gestrichelten einander überdecken; ohne Buchstaben und Zahlen.}}

Wir wollen nun als Eichfigur irgend ein solches Parallelogramm um den Nullpunkt als Mittelpunkt annehmen, dessen Diagonalen auf den durch die Gleichungen
\FA{2-33}\[\begin{gathered} \xi = \alpha x + \beta y = 0, \\ \eta = \gamma x + \delta y = 0 \\ (\alpha\delta - \beta\gamma = 1) \end{gathered} \tag{33}\]
gegebenen Geraden liegen (\Go{\Here-fig-32}{Fig. 32}). Wir verschieben dieses Parallelogramm parallel mit sich selbst zu jedem anderen Gitterpunkt als Mittelpunkt und dehnen die so entstandenen Figuren in der oben beschriebenen Weise so lange aus, bis sie zum erstenmal die ganze Ebene lückenlos überdecken, zu \emph{$N/2$-Parallelogrammen} werden, wie wir kurz sagen wollen. Dies möge eintreten, sobald die halben Diagonalen jedes einzelnen Parallelogramms die Längen $2\varrho$, $2\sigma$, also der Flächeninhalt den Wert $8\varrho\sigma$ erreicht haben. Zu jedem beliebig in der Ebene vorgegebenen Punkte $P_0 = (x_0, y_0)$, dessen $\xi$\nobreakdash-, $\eta$-Koordinaten $\xi_0$, $\eta_0$ seien, läßt sich dann mindestens ein Gitterpunkt $P^* = (x^*, y^*)$, resp. $(\xi^*, \eta^*)$, derart angeben, \Pg{45}daß das um den letzteren als Mittelpunkt befindliche $N/2$-Parallelogramm den erstgenannten Punkt enthält.
\Figs{\Fig{31}{Achsen $x$ und $y$ mit drei Reihen von Gitterpunkten, um den Nullpunkt ein Quadrat und zwei ähnliche langgestreckte Ellipsen mit der großen Achse in der $x$-Achse, von denen die größere das Quadrat einschließt.}%
\Fig{32}{Achsen $\xi$ und $\eta$ in einem schiefen Punktgitter, um den Nullpunkt ein Parallelogramm mit den Ecken auf den Achsen, darin ein kleineres ausgezogenes Parallelogramm und darum ein größeres gestricheltes mit Gitterpunkten auf dem Rande, rechts oben ein verschobenes Parallelogramm um den Gitterpunkt $\xi^*, \eta^*$, in dem der Punkt $\xi_0, \eta_0$ bezeichnet ist.}}

Da nun der Innenraum und die Begrenzung des um den Nullpunkt befindlichen Parallelogramms durch die Ungleichung
\FA{2-34}\[\left|\frac{\xi}{2\varrho}\right| + \left|\frac{\eta}{2\sigma}\right| \leq 1 \tag{34}\]
definiert ist und das Parallelogramm um $(\xi^*, \eta^*)$ aus dem erstgenannten durch Parallelverschiebung um $\xi^*$, $\eta^*$ längs den $\xi$\nobreakdash-, $\eta$-Achsen entsteht, so müssen $\xi_0$, $\eta_0$ der folgenden Ungleichung genügen:
\FA{2-35}\[\frac{|\xi_0 - \xi^*|}{2\varrho} + \frac{|\eta_0 - \eta^*|}{2\sigma} \leq 1, \tag{35}\]
umsomehr also der Ungleichung
\FA{2-36}\[\sqrt{\frac{|\xi_0 - \xi^*|}{\varrho} \cdot \frac{|\eta_0 - \eta^*|}{\sigma}} \leq 1, \tag{36}\]
da das geometrische Mittel zweier (nicht negativer) Größen nicht größer sein kann als das arithmetische Mittel derselben Größen. Die Ungleichung \FR{2-36}{(36)} schreiben wir, wie folgt:
\FA{2-37}\[|(\xi^* - \xi_0)(\eta^* - \eta_0)| \leq \varrho\sigma. \tag{37}\]

Es frägt sich nun, ob sich ein Parallelogramm mit Diagonalen auf den gegebenen Geraden $\xi = 0$, $\eta = 0$ immer so konstruieren läßt, daß für dasselbe die Größe $8\varrho\sigma$, also der Flächeninhalt des zugehörigen $N/2$-Parallelogramms, eine gewisse, von der Wahl der Formen $\xi$, $\eta$ unabhängige, endliche Größe nicht überschreitet. Dies ist tatsächlich der Fall; wir werden nämlich bei beliebig gegebenen Diagonalgeraden \FR{2-33}{(33)} $N/2$-Parallelogramme um den Nullpunkt in solcher Art herstellen können, daß durch Translation des betreffenden $N/2$-Parallelogramms vom Nullpunkte zu jedem Gitterpunkt als Mittelpunkt eine \emph{nirgends öftere, als zweifache}, lückenlose Überdeckung der Ebene erreicht wird. Da bei überall zweifacher Überdeckung der Ebene auf den einzelnen Gitterpunkt genau ein Flächeninhalt $= 2$ kommen würde, so wird alsdann ein derartiges $N/2$-Parallelogramm notwendig einen Flächeninhalt $\leq 2$ haben müssen, also dafür $\varrho\sigma \leq \frac{1}{4}$ sein und dadurch gemäß \FR{2-37}{(37)} ein System von ganzzahligen Lösungen $x$, $y$ der Ungleichung
\FA{2-38}\[|(\xi - \xi_0)(\eta - \eta_0)| \leq \frac{1}{4}, \tag{38}\]
bzw. in dem eingangs dieses Paragraphen erwähnten Spezialfalle, der Ungleichung
\FA{2-39}\[|(x - ay - b)y| \leq \frac{1}{4} \tag{39}\]
gefunden sein.

\setcounter{footnote}{0}\PaperStart{24}{§ 12. Paare primitiver Lösungen}
\SecTitle{\Pg{46}§~12.}{Paare primitiver Lösungen.}

Zu Parallelogrammen, wie die zuletzt erwähnten, wird man durch die Kette der primitiven Lösungen der Ungleichung $|\xi\eta| < \frac{1}{2}$ geführt.

Wir legen durch einen Punkt $A$, welcher einer primitiven Lösung der erwähnten Ungleichung entspricht und etwa im ersten $\xi$\nobreakdash-, $\eta$-Quadranten liege (\Go{\Here-fig-33}{Fig. 33}), eine Tangente an die Hyperbel $\xi\eta = \frac{1}{2}$. Dann enthält das zugehörige Tangentenparallelogramm noch eine zweite primitive Lösung $B$ in demselben oder dem zweiten Quadranten und es bedeute wiederum $(B)$ im ersten Falle $B$ selbst, im zweiten das Spiegelbild von $B$ an der $\eta$-Achse (den Punkt mit gleicher $\eta$\nobreakdash-, entgegengesetzter $\xi$-Koordinate wie $B$). Wir lassen die besagte Tangente (falls sie nicht von vornherein durch $(B)$ geht, vgl. \Go{\Here-fig-25}{Fig. 25}, \Go{\Here-p-38}{S. 38}) an der Hyperbel in der Richtung gegen den Punkt $(B)$ hin so lange gleiten, bis sie den letzteren erreicht; dann wird das Parallelogramm, welches dieser neuen Lage der Tangente entspricht, immer noch den Punkt $A$ enthalten und es leuchtet daher ein, daß die Tangente während ihrer Bewegung einmal parallel zur Verbindungslinie der Punkte $A$, $(B)$ gerichtet sein muß. Das dieser Zwischenlage (bzw. Ausgangslage) entsprechende Tangentenparallelogramm nehmen wir als Eichfigur an; alsdann wird die zugehörige Figur vom Parameter $M$ die Punkte $A$, $B$ beide auf ihrer Begrenzung enthalten und bilden wir nun die homothetische Figur vom Parameter $M/2$ und konstruieren zur letzteren kongruente und ähnlich orientierte Figuren um die einzelnen Gitterpunkte als Mittelpunkte, so stößt die um den Nullpunkt $O$ befindliche Figur an jede der vier um $A$, um $B$ und um deren Gegenpunkte bezüglich $O$ gelegenen Figuren an. Infolgedessen können dann die Lücken zwischen allen den konstruierten Figuren nie mehr ineinander zu unendlichen Gebieten verschmelzen, wie dies unter anderen Umständen (vgl. \Go{\Here-fig-7}{Fig. 7}) möglich wäre, sondern sie werden untereinander völlig getrennt sein und einzeln ebenfalls parallelogrammatische Gestalt haben. Die Gesamtfigur zeigt dann entweder das auf \Go{\Here-fig-34}{Fig. 34} oder das auf \Go{\Here-fig-35}{Fig. 35} \Pg{47}dargestellte Bild\footnote{Dabei ist das Koordinatensystem der $x$, $y$ so gewählt gedacht, daß die Figuren quadratförmig ausfallen.}, und zwar je nachdem jedes einzelne Parallelogramm mit jeder der vier Seiten an je ein benachbartes Parallelogramm sich anlehnt oder bloß mit zwei gegenüberliegenden Seiten an je zwei Parallelogramme stößt, d. h. je nachdem $A$ und $B$ (\Go{\Here-fig-33}{Fig. 33}) in zwei nebeneinanderliegenden oder aber in demselben $\xi$\nobreakdash-, $\eta$-Quadranten sich befinden. Die Lücken kommen ganz zum Fortfall, wenn die Verbindungslinie $A\,(B)$ selbst Tangente der Hyperbel ist, andererseits würden sie von gleicher Größe wie die $M/2$-Parallelogramme (kongruent mit diesen) werden, falls $A$ und $B$ beide auf den Achsen lägen, was die arithmetische Äquivalenz der Form $\xi\eta$ der Variabeln $x$, $y$ mit der Form $XY$ bedeuten würde.
\Figs{\Fig{33}{Achsenkreuz mit dem Nullpunkt $O$, vier Hyperbelästen, einem ausgezogenen Tangentenparallelogramm und einem gestrichelten homothetischen Parallelogramm durch die Punkte $A$, $B$, das Spiegelbild $(B)$ (kleiner Kreis) und die beiden unbezeichneten Gegenpunkte, dazu gestrichelte kleinere Parallelogramme um $O$, $A$, $B$ und die Gegenpunkte.}%
\Fig{34}{Drei Reihen von je vier schräg gestellten ausgezogenen Quadraten mit Mittelpunkten, die mit jeder der vier Seiten an ein benachbartes Quadrat stoßen und kleine Lücken lassen, um jedes ein größeres gestricheltes Quadrat; ohne Buchstaben und Zahlen.}}

Nun braucht man, damit die Lücken verschwinden, die konstruierten Figuren nur soweit homothetisch auszudehnen, daß sie über ihre ursprüngliche Begrenzung um die halbe Länge der kleineren Seite einer Lücke in Richtung dieser Seite hinausragen. Alsdann wird die ganze Ebene von den Figuren lückenlos, und zwar offenbar nirgends mehr als zweifach, überdeckt sein. Daraus folgt, daß der Flächeninhalt jedes einzelnen der so entstandenen Parallelogramme $\leq 2$ ist, welcher Schluß sich ohne Schwierigkeit in der im \Go{\Here-15}{§ 3} angewandten Weise strenge begründen läßt, und hieraus geht ohne weiteres das am Schlusse des \Go{\Here-23}{§ 11} ausgesprochene Resultat hervor.
\Figs{\Fig{35}{Drei gegeneinander verschobene waagerechte Reihen von je vier ausgezogenen Quadraten mit Mittelpunkten, zwischen denen in jeder Reihe schmale rechteckige Lücken liegen, um jedes ein größeres gestricheltes Quadrat; ohne Buchstaben und Zahlen.}}

\setcounter{footnote}{0}\PaperStart{25}{§ 13. Potenzsummen}
\SecTitle{§~13.}{Potenzsummen.}

Wir wollen unsere Sätze über konvexe Figuren noch auf einen ziemlich allgemeinen Fall anwenden.

\Pg{48}Es seien zwei lineare Formen
\FA{2-40}\[\xi = \alpha x + \beta y, \quad \eta = \gamma x + \delta y \tag{40}\]
mit positiver Determinante
\FA{2-41}\[\Delta = \alpha\delta - \beta\gamma > 0 \tag{41}\]
gegeben. Wir betrachten im positiven $\xi$\nobreakdash-, $\eta$-Quadranten die durch die Gleichung
\FA{2-42}\[\xi^p + \eta^p = 1 \tag{42}\]
dargestellte Kurve, indem wir unter $p$ irgend eine reelle Größe $\geq 1$ verstehen; dabei setzen wir das Koordinatensystem in $\xi$, $\eta$ als rechtwinklig voraus, indem wir über das Koordinatensystem in $x$, $y$ entsprechend verfügen (\Go{\Here-fig-36}{Fig. 36}). Die Kurve \FR{2-42}{(42)} im positiven Quadranten erfüllt überall die Bedingung:
\FA{2-43}\[0 \leq \xi \leq 1 \text{ und } 0 \leq \eta \leq 1. \tag{43}\]
Wir spiegeln die Kurve noch an jeder Achse und ferner am Nullpunkte und gewinnen so eine Figur, welche im Nullpunkte einen Mittelpunkt hat und deren Inneres nebst der Begrenzung durch die Ungleichung
\FA{2-44}\[|\xi^p| + |\eta^p| \leq 1 \tag{44}\]
definiert wird. Für $p = 1$ geht dieselbe in ein Quadrat mit den Eckpunkten $(\xi, \eta) = (\pm 1, 0)$, $(0 \pm 1)$\Sic{5} über; wächst $p$ von da an, so ergeben sich aus der Gleichung \FR{2-42}{(42)} zu einem und demselben Werte des $|\xi|$ immer größere Werte des $|\eta|$ und umgekehrt, so daß also die ganze Figur sich allmählich aufbläht und ihre Begrenzung sich immer enger an das von den Seiten $\xi = \pm 1$, $\eta = \pm 1$ begrenzte Quadrat anschmiegt, welches darum als Grenzfall der Figur für $p = \infty$ aufgefaßt werden kann.
\Figs{\Fig{36}{Achsenkreuz mit den Achsen $\xi$ und $\eta$ und dem Nullpunkt $O$, darin das Quadrat mit den Ecken $(1,1)$, $(-1,1)$, $(-1,-1)$, $(1,-1)$, das Quadrat mit den Ecken $(1,0)$, $(0,1)$, $(-1,0)$, $(0,-1)$ und zwischen beiden zwei geschlossene konvexe Kurven durch die letzten vier Punkte.}}

Es ist leicht zu ersehen, daß, so lange $p > 1$ ist, die betrachtete Figur konvex ist. Dazu genügt es zu zeigen, daß $\eta'' = \frac{d^2\eta}{d\xi^2}$ innerhalb des ersten Quadranten beständig negativ ist. In der Tat ergibt sich aus \FR{2-42}{(42)}: \Pg{49}
\FA{2-45}\[\eta' = \frac{d\eta}{d\xi} = -\left(\frac{\xi}{\eta}\right)^{p-1} \tag{45}\]
und hieraus durch logarithmische Differentiation:
\[\frac{\eta''}{\eta'} = (p-1)\left(\frac{1}{\xi} - \frac{\eta'}{\eta}\right),\]
oder mit Rücksicht auf \FR{2-45}{(45)}
\[\eta'' = -(p-1)\left(\frac{\xi}{\eta}\right)^{p-1}\left(\frac{1}{\xi} + \frac{\xi^{p-1}}{\eta^p}\right),\]
oder wegen \FR{2-42}{(42)}
\[\eta'' = -(p-1)\,\frac{\xi^{p-2}}{\eta^{2p-1}};\]
hieraus geht wegen der gleichzeitigen Positivität von $\xi$ und $\eta$ die Richtigkeit unserer Behauptung für $p > 1$ hervor; gleichzeitig sieht man auch, daß die entsprechende Figur für Werte $p < 1$ aufhören würde, konvex zu sein.

Wir fassen nun die Figur \FR{2-44}{(44)} mit $p > 1$ als Eichfigur auf; ihr Inhalt sei $J$. Durch Dilatation aller Durchmesser im Verhältnis $t : 1$ gelangen wir zu einer homothetischen Figur
\FA{2-46}\[\left|\frac{\xi}{t}\right|^p + \left|\frac{\eta}{t}\right|^p \leq 1; \tag{46}\]
erteilen wir dem $t$ einen solchen Wert $M$, daß die zugehörige Figur mit ihrer Begrenzung an Gitterpunkte stößt und im Inneren nur den Nullpunkt als einzigen Gitterpunkt enthält, so muß nach dem Satze \Go{\Here-th-t-VII}{VII} der Flächeninhalt $M^2 J$ dieser Figur $\leq 4$ sein; er kann aber, so lange $p$ endlich und $> 1$ ist, nicht $= 4$ sein, weil dann die Begrenzung der Figur aus lauter krummlinigen Stücken besteht und daher die zugehörigen Figuren vom Parameter $M/2$, um die Gitterpunkte $(x, y)$ in der üblichen Weise konstruiert, sicherlich zwischen einander Lücken in der Ebene lassen; mithin gilt dann notwendig die Ungleichung:
\FA{2-47}\[M^2 J < 4 \quad \text{oder} \quad M < \frac{2}{\sqrt{J}}. \tag{47}\]

Nun ist
\[J = \iint dx\, dy = \frac{1}{\Delta} \iint d\xi\, d\eta,\]
wobei der Integrationsbereich bezüglich $\xi, \eta$ durch die Ungleichung \FR{2-44}{(44)} gegeben ist, oder, wenn wir für $J$ das Vierfache des Inhalts des im ersten Quadranten liegenden Teiles der Figur nehmen,
\FA{2-48}\[J = \frac{4}{\Delta} \iint d\xi\, d\eta, \tag{48}\]
\Pg{50}worin das Integral auf den Bereich
\[\xi^p + \eta^p \leq 1, \quad \xi \geq 0, \quad \eta \geq 0\]
zu beziehen ist. Durch die Substitution
\[\xi^p = \varrho, \quad \eta^p = \sigma\]
in dem Integral geht der Ausdruck \FR{2-48}{(48)} in den folgenden über:
\[J = \frac{4}{p^2 \Delta} \iint \varrho^{\frac{1}{p}-1} \sigma^{\frac{1}{p}-1} d\varrho\, d\sigma,\]
worin das Integral sich auf den Bereich
\[\varrho + \sigma \leq 1, \quad \varrho \geq 0, \quad \sigma \geq 0\]
bezieht, und der letztere Ausdruck kann nach einer bekannten Formel durch Werte der Gammafunktion ausgedrückt werden, wie folgt:
\FA{2-49}\[J = \frac{4}{\Delta}\, \frac{\left(\Gamma\left(1 + \frac{1}{p}\right)\right)^2}{\Gamma\left(1 + \frac{2}{p}\right)}. \tag{49}\]
Wir setzen
\FA{2-50}\[\frac{\left(\Gamma\left(1 + \frac{2}{p}\right)\right)^{\frac{1}{2}}}{\Gamma\left(1 + \frac{1}{p}\right)} = \varkappa_p \tag{50}\]
und haben also
\[J = \frac{4}{\varkappa_p^2 \Delta},\]
folglich nach \FR{2-47}{(47)}:
\FA{2-51}\[M < \varkappa_p \sqrt{\Delta}. \tag{51}\]

Andererseits ist für einen beliebigen Punkt $(x, y)$, welcher auf der Begrenzung der Figur vom Parameter $M$ liegt,
\[|\alpha x + \beta y|^p + |\gamma x + \delta y|^p = M^p;\]
hieraus folgt wegen \FR{2-51}{(51)}:
\FA{2-52}\[|\alpha x + \beta y|^p + |\gamma x + \delta y|^p < \varkappa_p^p \Delta^{\frac{p}{2}}, \tag{52}\]
und die Tatsache, daß auf der Begrenzung dieser Figur sich \emph{Gitterpunkte} befinden, führt uns zu folgendem Satze:

\AtKey{\Here-th-t-VIII}VIII. \emph{Sind $\xi = \alpha x + \beta y$, $\eta = \gamma x + \delta y$ zwei lineare Formen mit positiver Determinante $\Delta$ und ist $p$ eine beliebige reelle Größe $> 1$, so lassen sich immer ganzzahlige Werte der Variabeln $x, y$, die nicht beide verschwinden, derart angeben, daß für dieselben}
\FA{2-53}\[|\xi|^p + |\eta|^p < \varkappa_p^p \Delta^{\frac{p}{2}} \tag{53}\]
\emph{wird, wobei $\varkappa_p$ den Zahlenfaktor \FR{2-50}{(50)} bedeutet.}

\setcounter{footnote}{0}\PaperStart{26}{§ 14. Der Maximalwert für das Minimum von |ξ|ᵖ + |η|ᵖ}
\SecTitle{\Pg{51}§~14.}{Der \Example{42}Maximalwert für das Minimum von $|\xi|^p + |\eta|^p$.}

Das Ungleichheitszeichen in \FR{2-53}{(53)} zeigt an, daß das Minimum des Ausdrucks $|\xi|^p + |\eta|^p$ für ganzzahlige $x, y \neq 0, 0$ wohl immer unterhalb der Größe $\varkappa_p^p \Delta^{p/2}$ liegt, aber dieselbe nie erreicht; folglich muß der \emph{größte} Wert, den die Größe $M/\sqrt{\Delta}$ (vgl. \FR{2-51}{(51)}) für ein bestimmtes $p$ bei beliebig variierenden Koeffizienten $\alpha, \beta, \gamma, \delta$ erreichen kann, --- falls ein solcher überhaupt existiert, was erst zu beweisen ist, --- kleiner als $\varkappa_p$ sein. Über diesen eventuellen Maximalwert von $M/\sqrt{\Delta}$ wollen wir jetzt Aufschluß zu erhalten suchen.

Zunächst sieht man unmittelbar ein, daß der Ausdruck $M/\sqrt{\Delta}$ ungeändert bleibt, wenn die Formen $\xi, \eta$ durch $\tau\xi, \tau\eta$ ersetzt werden, unter $\tau$ eine beliebige positive Konstante verstanden. Nehmen wir nun $\tau$ gleich dem den Formen $\xi, \eta$ zugehörigen Werte von $1/M$ an, so geht der Parameter $M$ für das Formensystem $\xi/M, \eta/M$ in 1 über, und bezeichnen wir die neuen Formen und deren Determinante wiederum bzw. mit $\xi, \eta, \Delta$, so läuft alsdann unsere Aufgabe darauf hinaus, den Maximalwert von $1/\Delta$ oder den Minimalwert von $\Delta$ zu finden, während $\alpha, \beta, \gamma, \delta$ in solcher Weise variieren, daß die zugehörige Eichfigur
\FA{2-54}\[|\xi|^p + |\eta|^p = 1 \tag{54}\]
dabei stets in ihrem Inneren außer dem Nullpunkte keinen weiteren Gitterpunkt, aber Gitterpunkte auf der Begrenzung enthält. Wir bemerken noch, daß das Vorhandensein von Gitterpunkten auf der Begrenzung von \FR{2-54}{(54)} hierbei nicht ausdrücklich verlangt zu werden braucht; denn wofern nur $M \geq 1$ vorgeschrieben wird, bringt ein Minimum von $\Delta = M^2 \cdot (\Delta/M^2)$ von selbst $M = 1$ mit sich.

Die so gefaßte Aufgabe läßt sich in anschaulicher Weise geometrisch deuten. Wir denken uns das Koordinatensystem der $\xi, \eta$ und darin die Figur \FR{2-54}{(54)} festgehalten, dagegen die Koordinaten $x, y$ und damit das parallelogrammatische System des Zahlengitters in $x, y$ entsprechend den Veränderungen von $\alpha, \beta, \gamma, \delta$ variiert. Da der Flächeninhalt des im $x$\nobreakdash-, $y$-Gitter durch
\FA{2-55}\[0 \leq x < 1, \quad 0 \leq y < 1 \tag{55}\]
gegebenen Parallelogramms, welches wir kurzweg das \emph{\Example{31}Grundparallelogramm in $x, y$} nennen wollen, sich in den $\xi$\nobreakdash-, $\eta$-Koordinaten gleich
\[\iint d\xi\, d\eta = \Delta \iint dx\, dy = \Delta\]
berechnet, so können wir infolge der so festgestellten geometrischen Bedeutung von $\Delta$ unsere Aufgabe nunmehr folgendermaßen interpretieren: \emph{Bei gegebener Figur \FR{2-54}{(54)} in einem festen Koordinatensystem} \Pg{52}\emph{der $\xi, \eta$ mit dem Nullpunkte $O$ sind diejenigen Zahlengitter in $x, y$ mit $O$ als Nullpunkt zu suchen, welche außer $O$ keinen weiteren Gitterpunkt ins Innere der Figur \FR{2-54}{(54)} schicken und dabei ein Grundparallelogramm von möglichst kleinem Inhalt haben.}

Diese Stellung der Frage gibt auch die Mittel an die Hand, die vorgelegte Aufgabe in Angriff zu nehmen. Wir wollen dabei $p$ endlich und $> 1$ voraussetzen, so daß die Figur \FR{2-54}{(54)} konvex, aber kein Parallelogramm wird; den Fall eines Parallelogramms hatten wir ja bereits abgehandelt. Wir konstruieren nun zunächst im Koordinatensystem der $\xi, \eta$, das wir als ein gewöhnliches rechtwinkliges annehmen wollen, irgend ein solches Zahlengitter der $x, y$ mit $O$ als Nullpunkt, wobei außer $O$ kein weiterer der Gitterpunkte $(x, y)$ ins Innere oder auf die Begrenzung der Figur \FR{2-54}{(54)} hinkommt. Sodann denken wir uns durch Translation des in diesem Gitter durch \FR{2-55}{(55)} gegebenen Grundparallelogramms $OABC$ von $O$ aus nach jedem der Gitterpunkte $(x, y)$ als Mittelpunkt ein Netz\Sic{6} von Parallelogrammen hergestellt, welche in ihrer Gesamtheit die Ebene einfach und lückenlos überdecken, und verändern dieses Netz in der Weise, daß wir einen $O$ nicht gegenüberliegenden Eckpunkt von $OABC$, etwa $A$, auf dessen Verbindungsgeraden mit $O$ in der Richtung gegen $O$ rücken lassen, dabei den zu $A$ gegenüberliegenden Eckpunkt $C$ festhalten und die übrigen Gitterpunkte $(x, y)$ gleichzeitig so bewegen, daß dieselben fortwährend ein parallelogrammatisches Netz bleiben. Unterdessen verkleinert sich offenbar kontinuierlich und unbegrenzt der Inhalt von $OABC$. Diese unsere Variation des Gitters soll nun soweit vor sich gehen, bis zum erstenmal, außerhalb der festgehaltenen Geraden $OC$, Gitterpunkte auf die Begrenzung der Figur \FR{2-54}{(54)} fallen, was ja einmal geschehen muß, nämlich infolge des Satzes \Go{\Here-th-t-VII}{VII}, bevor noch der Inhalt von $OABC$ zu einem Viertel des Inhalts der Figur \FR{2-54}{(54)} zusammenschrumpft.
\Figs{\Fig{37}{Ein Parallelogrammgitter mit ausgezogenen Linien und schwarzen Gitterpunkten in den rechtwinkligen Achsen $\xi$, $\eta$ und den schiefen Achsen $x$, $y$ durch den Nullpunkt $O$. Auf seinen Geraden parallel zur $x$-Achse liegen, etwas näher an der $y$-Achse, die weißen Punkte eines zweiten Gitters, die durch gestrichelte Parallelen zur $y$-Achse verbunden sind. Um $O$ liegt eine konvexe krummlinige Figur mit vier Ecken auf den Achsen $\xi$, $\eta$; vom Grundparallelogramm mit den Ecken $O$, $A$, $B$, $C$ liegt $C$ auf ihrem Rande und $A$ dicht außerhalb neben einem weißen Punkt auf dem Rande.}}

Es möge nun etwa bloß ein Paar von Gitterpunkten in die Begrenzung der Figur fallen; die Koordinaten eines jeden derselben sind gewiß teilerfremde Zahlen, und wir können daher das Gitter der $x, y$ \Pg{53}durch eine geeignete ganzzahlige Substitution von der Determinante 1 derart in sich transformieren, daß das Grundparallelogramm der neuen Koordinaten, für die wir der Einfachheit halber die Zeichen $x, y$ belassen wollen, die Strecke zwischen $O$ und einem jener zwei auf die Peripherie der Figur getretenen Gitterpunkte zu einer Seite erhält (Siehe hierzu \Go{\Here-fig-37}{Fig. 37}). Zu diesem Parallelogramm, das wiederum mit $OABC$ bezeichnet werde, wobei $C$ den zuletzt genannten Gitterpunkt bedeute, denken wir uns wiederum das zugehörige parallelogrammatische Netz entworfen und verändern dasselbe genau nach dem früheren Prinzipe, indem wir den zu $C$ in $OABC$ gegenüberliegenden Eckpunkt $A$ auf der Geraden $OA$ gegen $O$ hin solange verschieben und damit gleichzeitig den Inhalt von $OABC$ solange verkleinern, bis neue Gitterpunkte in die Begrenzung der Figur \FR{2-54}{(54)} eintreten, was wiederum einmal aus demselben Grunde und vor analogem Termin, wie vorhin, erfolgen muß. Es liegen alsdann mindestens vier Gitterpunkte auf der Peripherie der Figur.

Fallen jetzt auch nicht mehr als vier Gitterpunkte auf die Begrenzung der Figur, so greifen wir irgend welche zwei unter ihnen heraus, die mit dem Nullpunkte nicht in einer Geraden liegen. Die Determinante der Koordinaten dieser Punkte ist dann nach einer früheren Überlegung\footnote{Vgl. \FR{2-18}{(18)} \Go{\Here-p-33}{S. 33}. Es kommt hier offenbar die zweite dort besprochene Möglichkeit $ps - qr = 1$ ausschließlich in Frage.} notwendig $= \pm 1$, und wir können daher wiederum die Koordinaten des Gitters so unimodular transformieren, daß diese zwei Punkte, die jetzt $A, C$ heißen mögen, die neuen Koordinaten $1, 0$ bzw. $0, 1$ erhalten. Wir ergänzen sodann das Dreieck $OAC$ zum Parallelogramm $OABC$ mit $B = (1, 1)$ und verändern wiederum das zu $OABC$ gehörige parallelogrammatische Netz, diesmal in der Weise, daß wir $C$ auf der Begrenzung der Figur gegen die Gerade $OA$ heranrücken lassen, wodurch der Inhalt von $OABC$ abermals beständig abnimmt (\Go{\Here-fig-38}{Fig. 38}). Dies soll wiederum so lange geschehen, bis neue Gitterpunkte in die Peripherie der Figur eintreten.
\Figs{\Fig{38}{Ein ausgezogenes Parallelogrammnetz mit schwarzen Gitterpunkten und ein gestricheltes Netz mit weißen Gitterpunkten, das auf der $x$-Achse mit dem ersten übereinstimmt und oberhalb von ihr etwas nach rechts unten, unterhalb etwas nach links oben verschoben ist; dazu die Achsen $\xi$, $\eta$ und $x$, $y$ durch den Nullpunkt $O$, eine konvexe Kurve um $O$ mit Ecken auf den Achsen $\xi$, $\eta$ und die Punkte $A$, $C$ auf der Kurve sowie $B$ außerhalb.}}

Nun liegen minde\Pg{54}stens drei Paar von Gitterpunkten, $A, A', B, B', C, C'$ (\Go{\Here-fig-39}{Fig. 39}), auf der Begrenzung der Figur \FR{2-54}{(54)}. Irgend zwei unter diesen Gitterpunkten, die nicht in einer Geraden mit dem Nullpunkt liegen, etwa $A, B$, können wir uns mit den Koordinaten $(1, 0)$ bzw. $(0, 1)$ versehen denken; dann haben zwei weitere der sechs Gitterpunkte notwendig Koordinaten $\pm 1, \pm 1$ und indem wir uns eventuell $x, y$ durch $-y, x$ ersetzt denken, und da jene Gitterpunkte sich paarweise um $O$ als Mittelpunkt gruppieren, können wir sonach annehmen, daß die Koordinaten von $A, B, C$ bzw. $1, 0$; $0, 1$; $-1, 1$ sind. Mehr als diese sechs Gitterpunkte können unter den gestellten Bedingungen auf keinerlei Weise auf der Begrenzung der Figur liegen; denn eine solche Lage käme nur noch für die Punkte $(1, 1)$, $(-1, -1)$ in Frage, würde aber, da $(1, 1)$ mit $(-1, 1)$ die Determinante 2 ergibt, einen Widerspruch dagegen involvieren, daß der Inhalt der Figur \FR{2-54}{(54)} hier $< 4$ sein soll.
\Figs{\Fig{39}{Eine konvexe Kurve um den Nullpunkt $O$ mit Ecken auf den Achsen $\xi$, $\eta$, dazu die schiefen Achsen $x$, $y$ und das der Kurve einbeschriebene Sechseck mit den Ecken $A$ $(1,0)$, $B$ $(0,1)$, $C$ $(-1,1)$, $A'$, $B'$, $C'$.}}

Jetzt ist es klar, daß wir solche Wertesysteme $\alpha, \beta, \gamma, \delta$, aus denen das Minimum von $\Delta$ entspringt, nur unter allen denjenigen zu suchen haben, welche der \Go{\Here-fig-39}{Fig. 39} entsprechen, d. h. so beschaffen sind, daß jeder der sechs Punkte $(\pm 1, 0)$, $(0, \pm 1)$, $(-1, 1)$, $(1, -1)$ der Gleichung
\FA{2-56}\[|\alpha x + \beta y|^p + |\gamma x + \delta y|^p = 1 \tag{56}\]
genügt, daß also die drei Gleichungen
\FA{2-57}\[\begin{gathered} |\alpha|^p + |\gamma|^p = 1, \\ |\beta|^p + |\delta|^p = 1, \\ |-\alpha + \beta|^p + |-\gamma + \delta|^p = 1 \end{gathered} \tag{57}\]
bestehen. Mit Hilfe dieser Gleichungen können wir uns die vier Unbekannten $\alpha, \beta, \gamma, \delta$ als Funktionen eines Parameters dargestellt denken, und es würde endlich erübrigen, diesen Parameter so zu bestimmen, daß $|\alpha\delta - \beta\gamma|$ ein Minimum wird.

Für den Spezialfall $p = 2$ läßt sich diese Aufgabe leicht erledigen. Die Potenzsumme $|\xi|^p + |\eta|^p$ stellt in diesem Falle eine positive quadratische Form
\[f(x, y) = (\alpha x + \beta y)^2 + (\gamma x + \delta y)^2 = ax^2 + 2bxy + cy^2\]
mit den Koeffizienten \Pg{55}
\[a = \alpha^2 + \gamma^2, \quad b = \alpha\beta + \gamma\delta, \quad c = \beta^2 + \delta^2\]
und der Determinante
\[D = ac - b^2 = (\alpha\delta - \beta\gamma)^2 = \Delta^2\]
vor. Die Gleichungen \FR{2-57}{(57)} gehen dann in die folgenden über:
\[a = 1, \quad c = 1, \quad a - 2b + c = 1,\]
und daraus ergibt sich unmittelbar
\FA{2-58}\[f_0 = \xi^2 + \eta^2 = x^2 + xy + y^2 \tag{58}\]
als diejenige Form, oder vielmehr als Repräsentant derjenigen Klasse arithmetisch äquivalenter Formen, für welche das Minimum von $\Delta$ eintritt, während $M = 1$ ist; und zwar wird dieser minimale Wert von $\Delta$ hier
\[\Delta_0 = \sqrt{D_0} = \frac{\sqrt{3}}{2}.\]
Mithin ist $1/\Delta_0 = 2/\sqrt{3}$ unseren früheren Ausführungen gemäß der Maximalwert, den das Minimum des Ausdrucks $\frac{ax^2 + 2bxy + cy^2}{\sqrt{ac - b^2}}$ für ganzzahlige, von $(0,0)$ verschiedene Wertesysteme $(x, y)$ im ganzen durch $ac - b^2 > 0$ und $a > 0$ definierten Bereiche reeller Werte $a, b, c$ zu erreichen vermag und auch tatsächlich im Falle \FR{2-58}{(58)} erreicht, und es gilt somit der Satz:

\AtKey{\Here-th-t-IX}IX. \emph{Zu einer binären positiven quadratischen Form $f(x, y)$ mit der Determinante $D$ lassen sich immer für die Variabeln ganzzahlige Werte $x, y$, die nicht beide verschwinden, derart angeben, daß für dieselben}
\[f(x, y) \leq \frac{2}{\sqrt{3}} \sqrt{D}\]
\emph{wird. Hierbei hat das Gleichheitszeichen nur dann statt, wenn\Sic{7} $f(x, y)$ mit der Form $\sqrt{D}\,(x^2 + xy + y^2)$ arithmetisch äquivalent ist.}

Das geometrisch sehr evidente Resultat dieser Betrachtung für den Fall $p = 2$ formulieren wir noch dahin:

Bei der \Example{11}dichtesten Lagerung von Kreisen in der Ebene derart, daß die Mittelpunkte ein Gitter bilden und die Kreise nicht ineinander eindringen, verhält sich der \Pg{56}von den Kreisen bedeckte Flächeninhalt zu dem übrigen freien Flächeninhalt wie
\[\frac{\pi}{4} : \left(\frac{\sqrt{3}}{2} - \frac{\pi}{4}\right) = 9{,}741 \ldots \text{ (vgl. Fig. 40).}\]
\Figs{\Fig{40}{Dreizehn gleich große, einander berührende Kreise, deren Mittelpunkte als Punkte gezeichnet sind, in drei gegeneinander versetzten Reihen von vier, fünf und vier Kreisen; ohne Buchstaben.}}

Ist nun $p > 2$ oder $p < 2$ und $> 1$, so bestimmen die Relationen \FR{2-57}{(57)} den Minimalwert von $\Delta$ noch nicht vollständig. Die Bestimmung desselben hängt dann von einer transzendenten Gleichung ab, über deren Lösung wir wenigstens eine Vermutung formulieren wollen. Es seien $M, M'$ bzw. $N, N'$ die Schnittpunkte der Figur \FR{2-54}{(54)} mit der $\xi$- bzw. $\eta$-Achse, $P, P'$ bzw. $Q, Q'$ die Schnittpunkte derselben mit der Geraden $\xi = \eta$ bzw. $\xi = -\eta$. Unter den Lösungen der Gleichungen \FR{2-57}{(57)}, deren jeder ein bestimmtes Sechseck $ABCA'B'C'$ mit Mittelpunkt und mit Seiten parallel seinen Diagonalen entspricht (\Go{\Here-fig-39}{Fig. 39}), denken wir uns diejenige herausgegriffen, deren zugehöriges Sechseck die Punkte $M, M'$ zu Eckpunkten hat, und konstruieren das letztere, indem wir in der Figur \FR{2-54}{(54)} jene zwei zur $\xi$-Achse parallelen Sehnen errichten, welche je die Länge $OM = \frac{1}{2} M'M$ haben (\Go{\Here-fig-41}{Fig. 41}). Die Eckpunkte dieses bezüglich der $\xi$- und der $\eta$-Achse symmetrischen Sechsecks wollen wir mit je einer Ziffer 1 bezeichnen. In ähnlicher Weise konstruieren wir sodann jenes Sechseck, welches die Punkte $N, N'$ zu Eckpunkten hat und dessen sechs Eckpunkte \Pg{57}einzeln mit der Ziffer 2 bezeichnet werden mögen; dasselbe ist ebenfalls bezüglich jeder der Achsen symmetrisch und dem vorigen kongruent und geht aus dem vorigen durch eine Drehung um $\pi/2$ in beliebigem Sinne hervor. Weiter konstruieren wir noch zwei Sechsecke mit $O$ als Mittelpunkt und Seiten parallel den Diagonalen, welche die Punkte $P$, $P'$ resp. $Q$, $Q'$ unter ihren Eckpunkten haben und deren einzelne Eckpunkte wir mit der Ziffer 3 bzw. 4 versehen; diese zwei Sechsecke liegen symmetrisch bezüglich jeder der Geraden $\xi = \eta$, $\xi = -\eta$, sind einander kongruent und gehen durch eine Drehung um $\pi/2$ auseinander hervor. Wir lassen nun den Punkt $A$ von der Ecke $M(1)$ längs der Begrenzung der Figur gegen den nächstbenachbarten Eckpunkt 4 fortschreiten und denken uns dazu jedesmal das zugehörige aus sechs kongruenten Dreiecken bestehende Sechseck $ABCA'B'C'$ konstruiert; dann ist es leicht zu ersehen, daß gleichzeitig jeder der übrigen Eckpunkte von 1 zum bzw. benachbarten Eckpunkte 4 wandert und dabei die sechs vereinzelt liegenden Bogenstücke, welche von den Eckpunkten des veränderlichen Sechsecks $ABCA'B'C'$ beschrieben werden, durch geeignete Spiegelungen an den Symmetrielinien der Figur in den positiven $\xi$\nobreakdash-, $\eta$-Quadranten hineinversetzt werden können, so daß sie hier den ganzen Quadranten ausmachen. Daher genügt es, mit Rücksicht auf jene Symmetrien, um alle möglichen Formen des Sechsecks $ABCA'B'C'$ in Betracht zu ziehen, den Punkt $A$ bloß von $M$ aus die erste Strecke 14 durchwandern zu lassen. Es liegt nun die Vermutung nahe, daß die Größe $\Delta$, der Flächeninhalt des Grundparallelogramms, sich während dieser Bewegung fortwährend \emph{im gleichen Sinne} ändert und daher das Minimum von $\Delta$ einer der beiden äußersten Lagen von $ABCA'B'C'$ entspricht: entweder dem Sechseck (1) oder jenem (4). Da ferner wenig unterhalb $p = 2$ dieses Minimum, wie man sich leicht überzeugt, wesentlich dem Sechseck (1) entspricht, dagegen wenig oberhalb $p = 2$ dem Sechseck (4), im Falle $p = 2$ aber (wie auch in den Grenzfällen $p = 1$ und $p = \infty$ selbst) von allen möglichen in Betracht kommenden Sechsecken derselbe Wert von $\Delta$ geliefert wird, so liegt es weiter nahe zu vermuten --- wofür der Beweis aber noch zu erbringen wäre ---, daß für $p < 2$ immer das Sechseck (1), für $p > 2$ immer das Sechseck (4) dem Minimum von $\Delta$ entspricht. Im ersteren Falle würde dann, weil die Punkte $x = 1$, $y = 0$ und $\xi = 1$, $\eta = 0$ zusammenfallen, aus
\[\xi = \alpha x + \beta y = 1, \quad \eta = \gamma x + \delta y = 0\]
sich
\[\alpha = 1, \quad \gamma = 0\]
ergeben, was in die Gleichungen \FR{2-57}{(57)} eingesetzt: \Pg{58}
\[\beta = \frac{1}{2}, \quad \delta = (1 - 2^{-p})^{\frac{1}{p}}\]
liefert; sonach würde für das Minimum von $\Delta$ in diesem Falle
\[\Delta_0 = (1 - 2^{-p})^{\frac{1}{p}}\]
folgen. Im anderen Falle dagegen, wo der Gitterpunkt $(1 < p < 2)$ $(-1, 1)$\Sic{8} auf der Geraden $\xi = -\eta$ und ähnlich der Gitterpunkt $(1, 1)$ auf der Geraden $\xi = \eta$ liegt, haben wir infolgedessen:
\[-\alpha + \beta = \gamma - \delta, \quad \alpha + \beta = \gamma + \delta,\]
also
\[\alpha = \delta, \quad \beta = \gamma,\]
und dies ergibt, in die Gleichungen \FR{2-57}{(57)} eingesetzt,
\[\alpha^p + \beta^p = 1, \quad 2(\alpha - \beta)^p = 1,\]
oder
\[\begin{gathered} \alpha = 2^{-1+\frac{1}{p}} \Delta + 2^{-1-\frac{1}{p}}, \quad \beta = 2^{-1+\frac{1}{p}} \Delta - 2^{-1-\frac{1}{p}}, \\ \left(2^{\frac{2}{p}} \Delta + 1\right)^p + \left(2^{\frac{2}{p}} \Delta - 1\right)^p = 2^{p+1} \; (p > 2); \end{gathered}\]
doch läßt sich die Auflösung der letzteren Gleichung für $\Delta$ nicht in geschlossener Form bewerkstelligen.\footnote{Die Ausführungen hier übertragen sich zu großem Teile auf ein jedes konvexe Oval, das die vier Geraden $\xi = 0$, $\eta = 0$, $\xi = \pm \eta$ zu Symmetrielinien hat und in der Tat ist in den \Go{\Here-fig-37}{Figuren 37} (\Go{\Here-p-52}{p. 52}), \Go{\Here-fig-38}{38} (\Go{\Here-p-53}{p. 53}), \Go{\Here-fig-39}{39} (\Go{\Here-p-54}{p. 54}), \Go{\Here-fig-41}{41} (\Go{\Here-p-56}{p. 56}), wie schon aus dem Vorhandensein von Ecken ersichtlich, nicht speziell ein Oval $|\xi^p| + |\eta^p| = 1$ $(p > 1)$ gezeichnet.}
\Figs{\Fig{41}{Eine konvexe Kurve um den Mittelpunkt $O$ mit vier Geraden durch $O$: $\eta=0$ schneidet sie rechts in $M$ und links in $M'$, $\xi=0$ oben in $N$ und unten in $N'$, $\xi=\eta$ rechts oben in $P$ und links unten in $P'$, $\xi=-\eta$ links oben in $Q$ und rechts unten in $Q'$. Auf der Kurve sind die Ecken von vier Sechsecken durch kleine Striche und je eine der Ziffern $1$, $2$, $3$, $4$ bezeichnet, jede Ziffer sechsmal. Sechs Kurvenstücke zwischen je einem Punkte $1$ und einem Punkte $4$ sind verstärkt; auf ihnen liegen die Ecken $A$, $B$, $C$, $A'$, $B'$, $C'$ eines gestrichelten Sechsecks.}}

\KOpening{C3}{1}{\Pg{59}Drittes Kapitel.}{Zahlengitter in drei Dimensionen.}{Drittes Kapitel. Zahlengitter in drei Dimensionen}

\setcounter{footnote}{0}\PaperStart{27}{§ 1. Definition des Zahlengitters in drei Dimensionen}
\SecTitle{§~1.}{Definition des Zahlengitters in drei Dimensionen.}

Unter dem \emph{Zahlengitter in drei Dimensionen} wollen wir die Gesamtheit aller ganzzahligen Wertesysteme dreier Variabeln $x$, $y$, $z$ verstehen. Dieses Zahlengitter kann man geometrisch mittelst eines räumlichen Parallelkoordinaten-Systems darstellen, indem man drei sich in einem Punkte treffende und nicht in einer Ebene gelegene Geraden beliebig im Raume als Koordinatenachsen annimmt, die Maßstäbe auf denselben beliebig festlegt und einem jeden ganzzahligen Wertesystem $(p, q, r)$ den Punkt mit den Koordinaten $x = p$, $y = q$, $z = r$ zuordnet. Dieses räumliche Gitter kann auch durch beliebige Festlegung der vier Punkte
\[(0, 0, 0), \quad (1, 0, 0), \quad (0, 1, 0), \quad (0, 0, 1),\]
doch so, daß nicht alle vier in einer Ebene liegen, vollständig bestimmt werden (\Go{\Here-fig-42}{Fig. 42}); das durch diese vier Punkte als Ecken gebildete Tetraeder bezeichnen wir dann als das \emph{Fundamentaltetraeder} des betreffenden Gitters.
\Figs{\Fig{42}{Ein räumliches Punktgitter, dessen Punkte durch dünne Linien zu aneinanderstoßenden Parallelepipeden verbunden sind, mit drei stärker gezeichneten schiefwinkligen Achsen $x$, $y$, $z$ vom Punkte $(0,0,0)$ aus, auf denen die Gitterpunkte $(1,0,0)$, $(0,1,0)$ und $(0,0,1)$ bezeichnet sind.}}

Ist im Koordinatenraume ein irgendwie begrenzter \Example{64}Körper gegeben, so wollen wir unter dem Volumen desselben das auf den Bereich des Körpers bezogene \Example{18}dreifache Integral
\FA{3-1}\[J = \iiint dx\, dy\, dz \tag{1}\]
verstehen, wobei das Element des Integrals stets als wesentlich positive Größe zu denken ist.

\setcounter{footnote}{0}\PaperStart{28}{§ 2. Theorem über konvexe Körper mit Mittelpunkt}
\SecTitle{\Pg{60}§~2.}{Theorem über konvexe Körper mit Mittelpunkt.}

Da wir uns im Laufe der weiteren Untersuchungen hauptsächlich auf die Betrachtung einfacher, nur von Ebenen oder Flächen zweiter Ordnung begrenzter Körper beschränken werden, so können wir hier von der Aufstellung einer strengen Definition für die \Example{39}konvexen Körper absehen und uns nur mit der Feststellung der wesentlichsten Eigenschaften derselben begnügen. Wir stellen uns unter einem konvexen Körper eine \emph{abgeschlossene} Punktmenge vor, die \emph{vollständig im Endlichen} liegt, d. h. in eine um den Nullpunkt mit angebbarem endlichem Radius beschriebene Kugel vollständig eingeschlossen werden kann; sie soll ferner \emph{nicht} vollständig \emph{in einer Ebene} liegen und durch jeden Punkt ihrer Begrenzung soll wenigstens eine \emph{\Example{59}Stützebene} gelegt werden können, d. h. eine Ebene, auf deren einer Seite kein Punkt der Punktmenge liegt.

Falls ein konvexer Körper einen Punkt aufweist, der alle durch ihn gehenden Sehnen des Körpers halbiert, so heißt dieser Punkt \emph{Mittelpunkt} des Körpers.

Für die konvexen Körper mit Mittelpunkt gilt im Raume ein ganz analoges Theorem, wie in der Ebene für die konvexen Figuren mit Mittelpunkt; dasselbe lautet:

\AtKey{\Here-th-t-X}X. \emph{Ein konvexer Körper mit einem Gitterpunkt als Mittelpunkt, vom Volumen $8$, enthält stets außer dem Mittelpunkt noch wenigstens einen weiteren Gitterpunkt.}

Auch der Beweis dieses Satzes gestaltet sich ähnlich wie im Falle der ebenen konvexen Figuren.

Es sei um den Nullpunkt als Mittelpunkt ein konvexer Körper vom Volumen $J$ gegeben. Dilatieren wir alle seine Radien im Verhältnis $t : 1$, so wollen wir den so hervorgehenden neuen Körper vom Volumen $t^3 J$ als den \emph{zum Parameter $t$ gehörigen Körper} oder kurz als den \emph{$t$\Example{44}-Körper} bezeichnen. Der ursprünglich gegebene, dem Parameterwerte $t = 1$ entsprechende Körper soll der \emph{\Example{20}Eichkörper} heißen.

Wir ziehen den Eichkörper zunächst derart zusammen, daß der neu entstandene Körper außer dem Mittelpunkt keinen weiteren Gitterpunkt enthält, und treiben dann den letzteren Körper so lange auf, bis er etwa für den Parameterwert $t = M$ mit seiner Begrenzung zum erstenmal an einen Gitterpunkt stößt.\footnote{Schematisch kann man sich diese Verhältnisse an der \Go{\Here-fig-18}{Fig. 18}, \Go{\Here-p-29}{S. 29} veranschaulicht denken.} Diesen $M$-Körper ziehen wir hierauf im Verhältnis $2 : 1$ zusammen und denken uns den so gewonnenen $M/2$-Körper vom Nullpunkt aus zu jedem anderen Gitterpunkt als Mittelpunkt parallel mit sich selbst verschoben. So \Pg{61}entsteht ein System von Körpern, deren jeder an mindestens zwei benachbarte stößt und in keinen anderen der Körper eindringt, so daß keine Stelle des Raumes mehr als einfach von dem System ausgefüllt wird, während zwischen den einzelnen Körpern im allgemeinen noch Lücken vorhanden sein werden. Denken wir uns nun andererseits um den Nullpunkt als Mittelpunkt das von den sechs Ebenen $x = \pm \frac{1}{2}$, $y = \pm \frac{1}{2}$, $z = \pm \frac{1}{2}$ begrenzte Parallelepiped konstruiert und sodann dasselbe von da aus zu jedem anderen Gitterpunkt als Mittelpunkt parallel mit sich selbst verschoben, so erscheint der ganze Raum von diesen Parallelepipeden, deren jedes das Volumen 1 hat, \emph{einfach und lückenlos} erfüllt. Hieraus erhellt, daß das Volumen eines $M/2$-Körpers nur kleiner oder höchstens gleich 1 sein kann:
\FA{3-2}\[\left(\frac{M}{2}\right)^3 J \leq 1, \tag{2}\]
und daher folgt für das Volumen des $M$-Körpers:
\FA{3-3}\[M^3 J \leq 8. \tag{3}\]

Um einen zum Eichkörper homothetischen Körper genau vom Volumen 8 zu erhalten, muß man sonach den $M$-Körper im allgemeinen noch ein wenig ausdehnen und nur im Grenzfalle fallen die zwei genannten Körper zusammen. Es enthält also der Körper vom Volumen 8 den $M$-Körper und damit außer dem Mittelpunkte notwendig noch weitere (mindestens zwei) Gitterpunkte, und zwar im allgemeinen in seinem Inneren, im Grenzfalle nur auf der Begrenzung.

\setcounter{footnote}{0}\PaperStart{29}{§ 3. Grenzfälle des letzteren Theorems}
\SecTitle{§~3.}{Grenzfälle des letzteren Theorems.}

Es soll zunächst ein strenger Beweis der schon an sich plausiblen Tatsache gegeben werden, daß das Volumen eines $M/2$-Körpers $< 1$ oder $= 1$ ist, je nachdem die um die einzelnen Gitterpunkte konstruierten $M/2$-Körper Lücken zwischen einander lassen oder den ganzen Raum lückenlos ausfüllen.

Wir nehmen zunächst an, daß derartige Lücken vorhanden sind. Sind $x_0$, $y_0$, $z_0$ die Koordinaten irgend eines im Inneren einer Lücke gelegenen Punktes, so leuchtet es ein, daß auch alle Punkte $(x_0 + p,\ y_0 + q,\ z_0 + r)$, wobei $p$, $q$, $r$ unabhängig voneinander sämtliche ganze Zahlen durchlaufen, im Inneren von Lücken liegen werden; die Gesamtheit dieser Punkte, die wir als ein System von \emph{\Example{33}homologen} Punkten bezeichnen, geht aus dem gegebenen Zahlengitter einfach durch eine derartige Translation desselben hervor, bei welcher irgend ein Gitterpunkt in den Punkt $(x_0, y_0, z_0)$ übergeht. Um jeden der Punkte $(x_0 + p,\ y_0 + q,\ z_0 + r)$ als Mittelpunkt denken wir uns einen zum Eichkörper ähnlichen und ähnlich gestellten Körper konstruiert, \Pg{62}von solcher, etwa dem Parameterwerte $T/2$ entsprechender Größe, daß weder irgend zwei von diesen $T/2$-Körpern ineinander eindringen noch irgend ein $T/2$-Körper in einen der um die einzelnen Gitterpunkte konstruierten $M/2$-Körper eindringt. Zwischen den so errichteten $T/2$-Körpern und den vorhin konstruierten $M/2$-Körpern kann eine eineindeutige Zuordnung festgelegt werden, indem etwa dem $M/2$-Körper um $(p, q, r)$ der $T/2$-Körper um $(x_0 + p,\ y_0 + q,\ z_0 + r)$ als \emph{Trabant,} wie wir sagen wollen, zugeordnet wird. Nun konstruieren wir um jeden Gitterpunkt als Mittelpunkt einen Würfel mit Seitenflächen parallel den Koordinatenebenen und einer solchen festen Kantenlänge $2d$, daß der Würfel den um den Gitterpunkt befindlichen $M/2$-Körper und jetzt auch den Trabanten des letzteren vollständig in sich einschließt, --- endlich um den Nullpunkt einen Würfel mit Seitenflächen parallel den Koordinatenebenen und einer Kante $2\Omega$, wobei $\Omega$ eine positive ganze Zahl bedeute, über deren Größe wir noch verfügen wollen (\Go{\Here-fig-43}{Fig. 43}). Die Gesamtheit derjenigen unter den erstgenannten Würfeln, deren Mittelpunkte im Inneren und auf der Begrenzung des großen Würfels von der Kante $2\Omega$ liegen, ragt über des letzteren Begrenzung überall höchstens so weit heraus, daß, wenn der Würfel von der Kante $2\Omega$ zu einem homothetischen von der Kante $2\Omega + 2d$ ausgedehnt wird, dieser neue vergrößerte Würfel sicherlich alle vorhin genannten Würfel von der Kantenlänge $2d$ und damit auch alle die von diesen Würfeln bzw. eingeschlossenen Paare von je einem $M/2$-Körper und dem zugehörigen Trabanten vollständig in sich schließt. Da nun $(2\Omega + 1)^3$ solche getrennt liegende Körperpaare hier in Betracht kommen, so hat man hiernach:
\[(2\Omega + 2d)^3 \geq (2\Omega + 1)^3 \left\{\left(\frac{M}{2}\right)^3 + \left(\frac{T}{2}\right)^3\right\} J,\]
woraus, wenn man beiderseits durch $(2\Omega + 1)^3$ dividiert und zur Grenze für $\Omega = \infty$ übergeht,
\[\left\{\left(\frac{M}{2}\right)^3 + \left(\frac{T}{2}\right)^3\right\} J \leq 1,\]
folglich
\FA{3-4}\[\left(\frac{M}{2}\right)^3 J < 1 \tag{4}\]
hervorgeht, was zu beweisen war.
\Figs{\Fig{43}{Ein großer Würfel mit der Kantenbezeichnung $2\Omega$ enthält einen kleinen Würfel mit der Kantenbezeichnung $2d$, in dem ein größeres Oval mit der Bezeichnung $O$ in der Mitte und rechts unten ein kleineres Oval ohne Bezeichnung liegen.}}

\Pg{63}Im Falle \emph{lückenloser} Ausfüllung des Raumes durch die $M/2$-Körper fassen wir zunächst die \emph{außerhalb} des Würfels von der Kante $2\Omega$ gelegenen Gitterpunkte ins Auge. Jeder der um diese Punkte befindlichen Würfel von der Kantenlänge $2d$ liegt entweder ganz außerhalb dieses erstgenannten Würfels oder dringt zum Teil in ihn ein, und zwar höchstens bis zur Tiefe $d$, in Richtungen \Example{46}normal zu den entsprechenden Koordinatenebenen gemessen. Wir nehmen nun $\Omega > d$ an und konstruieren um den Nullpunkt einen zum erstgenannten homothetischen kleineren Würfel von der Kante $2\Omega - 2d$; in diesen letzteren dringt dann keiner der besagten Würfel von der Kantenlänge $2d$ mehr ein, folglich muß sein Inneres ganz in solche der $M/2$-Körper aufgehen, deren Mittelpunkte im Würfel von der Kante $2\Omega$ gelegen sind. Der von der Gesamtheit der hiermit bezeichneten $M/2$-Körper ausgefüllte Raum kann daher nicht kleiner sein, als das Volumen des Würfels von der Kante $2\Omega - 2d$ und es gilt demnach die Ungleichung:
\[(2\Omega - 2d)^3 \leq (2\Omega + 1)^3 \left(\frac{M}{2}\right)^3 J.\]
Aus dieser schließen wir, indem wir $\Omega$ wiederum über jede Grenze hinaus wachsen lassen:
\[\left(\frac{M}{2}\right)^3 J \geq 1,\]
und dies ist wegen \FR{3-2}{(2)} nur so möglich, daß
\FA{3-5}\[\left(\frac{M}{2}\right)^3 J = 1 \tag{5}\]
ist, was zu beweisen war.

Durch Parallelverschiebungen auseinander hervorgehende konvexe Körper, die um Gitterpunkte als Mittelpunkte konstruiert sind und, wie die $M/2$-Körper, teilweise aneinander stoßen, ohne je ineinander einzudringen, wollen wir \emph{\Example{58}Stufen im Zahlengitter} nennen. Wir wollen nun die Gestalt der Stufen im Falle des maximalen Volumens 1 derselben, also bei lückenloser Erfüllung des ganzen Raumes durch die Stufen, eingehender studieren.

\setcounter{footnote}{0}\PaperStart{30}{§ 4. Charakter der Oberfläche bei einem maximalen M/2-Körper}
\SecTitle{§~4.}{Charakter der Oberfläche bei einem maximalen $M/2$-Körper.}

Zunächst erkennen wir, daß jeder Punkt der Oberfläche einer Stufe vom Volumen 1, kurz: einer \emph{maximalen Stufe,} zugleich der Oberfläche wenigstens einer von den homologen Stufen um die anderen Gitterpunkte angehören muß. Würde nämlich ein Punkt $P$ der Begrenzung einer maximalen Stufe, deren Mittelpunkt wir etwa im Nullpunkte $O$ annehmen wollen, keiner anderen Stufe angehören, so müßten wir, auf dem Radius $OP$ über $P$ hinaus fortschreitend, auf \Pg{64}Punkte kommen, welche überhaupt keiner Stufe angehören, was wegen der lückenlosen Ausfüllung des Raumes durch die Stufen ausgeschlossen ist.

Es sei nun $A = (p, q, r)$ der Mittelpunkt einer unter denjenigen maximalen Stufen, welche mit der um $O$ befindlichen Stufe, die kurz die \emph{\Example{48}Nullpunktstufe} heiße, zusammenstoßen (\Go{\Here-fig-44}{Fig. 44}). Die Stufe um $A$ und die Nullpunktstufe sind dann offenbar beide in bezug auf den Halbierungspunkt $E$ der Strecke $OA$ zueinander symmetrisch. Der Punkt $E$ ist beiden Stufen gemein und es geht durch ihn eine gemeinsame Stützebene der beiden Stufen. In dieser Stützebene haben beide Stufen entweder bloß den Punkt $E$ oder geradlinige Strecken oder aber konvexe ebene Partien liegen. Da nun die Stufe um $O$, als Stufe überhaupt, wie leicht einzusehen, nur mit einer \emph{endlichen} Anzahl anderer Stufen zusammenstoßen kann und dabei, als maximale Stufe, mit ihrer \emph{ganzen} Begrenzung an andere Stufen stoßen muß, so ist es klar, daß ihre Oberfläche \emph{ganz} in einer \emph{endlichen} Anzahl ihrer Stützebenen liegen muß. \emph{Die maximalen Stufen sind somit Polyeder.} Zugleich erkennen wir, daß es unter den der Nullpunktstufe benachbarten Stufen gewisse gibt, welche mit der Nullpunktstufe ebene Partien (nicht bloß Kanten oder Ecken) gemein haben und daß die ganze Begrenzung der Nullpunktstufe aus den Partien solcher Art besteht.
\Figs{\Fig{44}{Zwei kongruente, teils krummlinig begrenzte Körper mit den Mittelpunkten $O$ und $A$ stoßen an einer als Parallelogramm gezeichneten Ebene zusammen, in der der Halbierungspunkt $E$ der punktierten Strecke von $O$ nach $A$ liegt; verdeckte Linien sind punktiert.}}

Umgekehrt leuchtet jetzt ein, daß, wenn jede Stufe ihre ganze Oberfläche mit anderen Stufen teilt, die Stufen tatsächlich den Raum lückenlos ausfüllen, also je das Volumen 1 haben müssen. Denn angenommen, es existierten dabei noch Lücken und es wäre $Q$ ein Punkt in einer Lücke, so könnten wir eine Strecke von $Q$ aus nach dem Inneren irgend einer Stufe derart legen, daß diese Strecke in ihrem Verlaufe keiner einzigen Stufe in einer Kante oder einer Ecke begegnet; und wäre dann $P$, von $Q$ aus gerechnet, der erste Punkt der Strecke, der auf der Oberfläche einer Stufe zu liegen kommt, so könnte $P$ offenbar nur dieser einen Stufe und keiner weiteren unter den Stufen angehören, was unserer Voraussetzung widerspräche.

Liegt eine beliebige konvexe Figur $\Phi$ vor (\Go{\Here-fig-45}{Fig. 45}), so wollen wir jenen Teil von $\Phi$, welchen diese Figur mit einer Figur $\Phi^*$ gemein hat, die durch Spiegelung von $\Phi$ an einem inneren Punkte $E$ \Pg{65}von $\Phi$ entsteht, die \emph{\Example{8}Deckung der Figur $\Phi$ in bezug auf den Punkt $E$} nennen.

Haben nun die Nullpunktstufe und die dieser benachbarte Stufe um $A$ in der den beiden gemeinsamen Stützebene Seitenflächen (und nicht bloß Kanten oder Ecken) liegen und ist $\Phi$ die Seitenfläche der Nullpunktstufe und $E$ der Halbierungspunkt von $OA$, so ist die den zwei Stufen gemeinsame Partie offenbar mit der Deckung von $\Phi$ in bezug auf $E$ identisch. Beachten wir noch, daß der Punkt $E$ kein Gitterpunkt sein kann, also die Koordinaten $p/2$, $q/2$, $r/2$ von $E$ Hälften von ganzen Zahlen, aber nicht sämtlich ganzzahlig sind, so läßt sich das Ergebnis unserer Betrachtung folgendermaßen zusammenfassen:
\Figs{\Fig{45}{Zwei zueinander in bezug auf den Punkt $E$ symmetrische konvexe Figuren $\Phi$ und $\Phi^*$, deren gemeinsamer Teil um $E$ schraffiert ist.}}

\AtKey{\Here-th-t-XI}XI. \emph{Eine maximale Stufe ist von lauter ebenen Seitenflächen begrenzt; dabei enthält jede Seitenfläche wenigstens einen Punkt, dessen Koordinaten Hälften von ganzen Zahlen, aber nicht sämtlich ganzzahlig sind, und es besteht jede Seitenfläche genau aus ihren Deckungen in bezug auf die verschiedenen derartigen in ihr enthaltenen Punkte.}

Wir können diese Eigenschaften der maximalen $M/2$-Körper ohne weiteres auf die \emph{maximalen $M$-Körper}, d. h. $M$-Körper vom Volumen 8 in folgender Weise übertragen:

\emph{Ein maximaler $M$-Körper ist ein Polyeder, dessen jede Seitenfläche mindestens einen Gitterpunkt mit nicht sämtlich durch zwei teilbaren Koordinaten enthält und regelmäßig genau aus ihren Deckungen in bezug auf die verschiedenen in ihr befindlichen Gitterpunkte besteht.}

\setcounter{footnote}{0}\PaperStart{31}{§ 5. Die Anzahl der Seitenflächen eines maximalen M-Körpers}
\SecTitle{§~5.}{Die Anzahl der Seitenflächen eines maximalen $M$-Körpers.}

Dieses Ergebnis gestattet uns, die größtmögliche Anzahl der Seitenflächen eines maximalen $M$-Körpers sowie in der Folge die genaue Gestalt eines solchen Körpers zu ermitteln.

Es sei ein maximaler $M$-Körper um den Nullpunkt $O$ als Mittelpunkt gegeben. Seine Seitenflächen werden paarweise parallel und zueinander in bezug auf $O$ symmetrisch sein. Es sei $A_0 = (p_0, q_0, r_0)$ ein Gitterpunkt auf der Begrenzung des Körpers, und zwar liege derselbe im \emph{Inneren} einer Seitenfläche des Körpers; derartige Punkte muß ja nach \Pg{66}\Go{\Here-30}{§ 4} jede Seitenfläche des Körpers aufweisen (\Go{\Here-fig-46}{Fig. 46}). Dann liegt auch der Gitterpunkt $A_0' = (-p_0, -q_0, -r_0)$ auf der Begrenzung des Körpers, und zwar im Inneren derjenigen Seitenfläche, welche zur erstgenannten bezüglich $O$ symmetrisch ist. Ist weiter $A = (p, q, r)$ ein Gitterpunkt im Inneren einer weiteren, von den zwei vorigen verschiedenen Seitenfläche des Körpers, so liegt der Punkt
\[B = \left(\tfrac{1}{2}(p - p_0),\quad \tfrac{1}{2}(q - q_0),\quad \tfrac{1}{2}(r - r_0)\right),\]
welcher die Strecke $AA_0'$ halbiert, notwendig im Inneren des Körpers, ist aber vom Nullpunkte verschieden; infolgedessen können die Koordinaten von $B$ nicht sämtlich ganze Zahlen sein, also nicht die Kongruenzen
\[p \equiv p_0,\quad q \equiv q_0,\quad r \equiv r_0 \pmod{2}\]
sämtlich gleichzeitig bestehen. Fassen wir nun für jede einzelne Seitenfläche einen der in ihrem Inneren gelegenen Gitterpunkte ins Auge und bilden wir die echten Reste der Koordinaten dieses Punktes modulo 2, so müssen die so erhaltenen Restetripel für irgend zwei Seitenflächen, die nicht speziell als Spiegelbilder in bezug auf den Nullpunkt zusammengehören, stets untereinander verschieden ausfallen. Solcher Tripel gibt es aber überhaupt $2^3 = 8$, indem jeder Rest nur die Werte $0, 1$ annehmen kann; dabei wird das Tripel $(0, 0, 0)$ jedenfalls nicht vorkommen, da die Begrenzung des $M$-Körpers keinen Gitterpunkt mit lauter geradzahligen Koordinaten enthält; somit leuchtet der folgende Satz ein:
\Figs{\Fig{46}{Ein konvexes Vieleck mit dem Mittelpunkt $O$, auf dessen Seiten die Punkte $A_0$, $A$ und $A_0'$ liegen; die gestrichelte Strecke von $A$ nach $A_0'$ hat den Halbierungspunkt $B$.}}

\AtKey{\Here-th-t-XII}XII. \emph{Die Anzahl der Seitenflächen eines maximalen $M$-Körpers (und ebenso einer maximalen Stufe) kann höchstens $2(2^3 - 1) = 14$ betragen.}

Solche maximale $M$-Polyeder kann man auch nach Methoden, die wir in der Folge kennen lernen werden, ermitteln. Es sind dies 14-Flächner (resp. Ausartungen derselben), die aus Oktaedern durch Stutzung der Ecken mittels entsprechend geführter ebener Schnitte entstehen (\Go{\Here-fig-47}{Fig. 47}).

Die hier abgeleiteten Sätze lassen sich auf Räume von beliebig vielen Dimensionen übertragen. Es zeigt sich, daß im Raume von $n$ Dimensionen die maximalen $M$-Körper Polyeder sind, deren Seitenanzahl höchstens $2(2^n - 1)$ betragen kann.
\Figs{\Fig{47}{Ein 14-Flächner, der aus einem Oktaeder durch Abschneiden der Ecken entsteht; die Kanten des Körpers sind stark, die abgeschnittenen Ecken des Oktaeders dünn gezeichnet, ohne Buchstaben.}}

\setcounter{footnote}{0}\PaperStart{32}{§ 6. Die Anzahl der Gitterpunkte auf einem M-Körper}
\SecTitle{§~6.}{Die Anzahl der Gitterpunkte auf einem $M$-Körper.}

Wir fragen ferner nach der Anzahl der Gitterpunkte, die auf der Oberfläche eines $M$-Körpers liegen können.

\Pg{67}Es sei um den Nullpunkt $O$ (\Go{\Here-fig-48}{Fig. 48}) ein beliebiger $M$-Körper gegeben und $A_0 = (p_0, q_0, r_0)$, $A = (p, q, r)$ seien irgend zwei verschiedene Gitterpunkte auf der Oberfläche desselben. Wir betrachten das von den Punkten
\[O,\ A_0' = (-p_0, -q_0, -r_0),\ A\]
gebildete Dreieck. Der Schwerpunkt desselben,
\[B = \left(\tfrac{1}{3}(p - p_0),\ \tfrac{1}{3}(q - q_0),\ \tfrac{1}{3}(r - r_0)\right),\]
liegt unter allen Umständen im Inneren des gegebenen $M$-Körpers und ist jedenfalls von $O$ verschieden; er ist daher sicher kein Gitterpunkt und mit Rücksicht darauf können die Zahlen $p$, $q$, $r$ nicht alle zugleich den Zahlen $p_0$, $q_0$, $r_0$ mod. 3 bzw. kongruent sein.
\Figs{\Fig{48}{Eine konvexe Figur um den Punkt $O$ mit den Punkten $A_0$, $A$ und $A_0'$ auf dem Rande und dem Dreieck $O$, $A$, $A_0'$, dessen gestrichelte Seitenhalbierende sich im Schwerpunkt $B$ schneiden.}}

Wenn wir also nun für jeden auf der Oberfläche des $M$-Körpers gelegenen Gitterpunkt die echten Reste seiner Koordinaten mod. 3 ins Auge fassen, so können unter den so erhaltenen Restetripeln keine zwei gleichen vorkommen; da es aber überhaupt nur $3^3 = 27$ solche Restetripel gibt und das Restetripel $(0, 0, 0)$ hier jedenfalls ausgeschlossen erscheint, so folgt, daß

\AtKey{\Here-th-t-XIII}XIII. \emph{die Oberfläche eines $M$-Körpers nicht mehr als $3^3 - 1 = 26$ Gitterpunkte enthalten kann.}

Es gibt auch in der Tat $M$-Körper mit 26 Gitterpunkten auf der Begrenzung; ein solcher Körper ist z. B. der durch die Ungleichungen
\[\begin{aligned} -1 &\leq x \leq 1, \\ -1 &\leq y \leq 1, \\ -1 &\leq z \leq 1 \end{aligned}\]
definierte Würfel; die Koordinaten der auf dessen Oberfläche gelegenen Gitterpunkte ergeben sich durch Bildung sämtlicher Kombinationen aus je einem Werte jeder der drei Wertereihen
\[\begin{aligned} x &= -1,\quad 0,\quad +1, \\ y &= -1,\quad 0,\quad +1, \\ z &= -1,\quad 0,\quad +1, \end{aligned}\]
mit Ausschluß der Kombination $x = 0$, $y = 0$, $z = 0$.

\setcounter{footnote}{0}\PaperStart{33}{§ 7. Parallelepipede}
\SecTitle{§~7.}{Parallelepipede.}

Wir wollen nun die gewonnenen Sätze auf spezielle konvexe Körper, zunächst auf Parallelepipede, anwenden.

\Pg{68}Es seien drei lineare Formen dreier Variabeln $x$, $y$, $z$ mit beliebigen reellen Koeffizienten und nicht verschwindender Determinante $\Delta$ gegeben:
\FA{3-6}\[\begin{aligned} \xi &= \lambda x + \lambda' y + \lambda'' z, \\ \eta &= \mu x + \mu' y + \mu'' z, \\ \zeta &= \nu x + \nu' y + \nu'' z, \end{aligned} \quad \Delta = \begin{vmatrix} \lambda, & \lambda', & \lambda'' \\ \mu, & \mu', & \mu'' \\ \nu, & \nu', & \nu'' \end{vmatrix} \neq 0. \tag{6}\]
Wir betrachten als Eichkörper das von den sechs Ebenen
\FA{3-7}\[\xi = 1,\quad \xi = -1,\quad \eta = 1,\quad \eta = -1,\quad \zeta = 1,\quad \zeta = -1 \tag{7}\]
begrenzte Parallelepiped und wenden auf dasselbe das Theorem \FR{3-3}{(3)} (\Go{\Here-p-61}{S. 61}) an. Danach gilt, wenn $J$ das Volumen des bezeichneten Eichkörpers in den Koordinaten $x$, $y$, $z$ bedeutet, für das Volumen $M^3J$ des zugehörigen $M$-Körpers die Ungleichung:
\FA{3-8}\[M^3J \leq 8. \tag{8}\]
Nun ist
\[J = \iiint dx\, dy\, dz = \frac{1}{|\Delta|} \iiint d\xi\, d\eta\, d\zeta,\]
wobei das letztere dreifache Integral auf den Bereich
\[-1 \leq \xi \leq 1,\quad -1 \leq \eta \leq 1,\quad -1 \leq \zeta \leq 1\]
zu erstrecken ist, also
\[J = \frac{8}{|\Delta|},\]
und dies ergibt, in \FR{3-8}{(8)} eingesetzt, für $M$ die folgende Ungleichung:
\FA{3-9}\[M \leq \sqrt[3]{|\Delta|}. \tag{9}\]

Da die Oberfläche des vorliegenden $M$-Körpers aus allen jenen Punkten $(x, y, z)$ besteht, für welche
\[\max(|\xi|, |\eta|, |\zeta|) = M\]
ist, und unter diesen Punkten der Bedeutung von $M$ zufolge sich notwendig auch Gitterpunkte befinden müssen, so folgt aus \FR{3-9}{(9)} weiter, \emph{daß es ganzzahlige Werte $x$, $y$, $z$ geben muß, die nicht sämtlich verschwinden und für welche}
\[\max(|\xi|, |\eta|, |\zeta|) \leq \sqrt[3]{|\Delta|},\]
\emph{also}
\FA{3-10}\[|\xi| \leq \sqrt[3]{|\Delta|},\quad |\eta| \leq \sqrt[3]{|\Delta|},\quad |\zeta| \leq \sqrt[3]{|\Delta|} \tag{10}\]
\emph{wird.} Hiermit erscheint derselbe Satz \Go{\Here-th-t-IV}{IV} (\Go{\Here-p-9}{S. 9}) bewiesen, welcher den Hauptgegenstand des ersten Kapitels bildete und dort durch rein arithmetische Betrachtungen abgeleitet wurde. Während aber dort die Frage nach den Grenzfällen, in denen das Minimum $M$ der drei \Pg{69}Formen genau den Wert $\sqrt[3]{|\Delta|}$ hat, offen blieb, werden wir jetzt diese Frage durch eine geometrische Überlegung vollständig beantworten.

Soll $M = \sqrt[3]{|\Delta|}$ sein, dann hat das $M$-Parallelepiped genau den Inhalt 8, ist also ein maximaler $M$-Körper. Daher muß dann eine jede Seitenfläche desselben, den Ergebnissen des \Go{\Here-30}{§ 4} gemäß, in ihrem Inneren wenigstens einen Gitterpunkt enthalten und genau aus den einzelnen, untereinander getrennten Deckungen ihrer selbst in bezug auf die sämtlichen in ihr enthaltenen Gitterpunkte bestehen. Da nun die Seitenflächen im vorliegenden Falle Parallelogramme sind, so werden auch ihre Deckungen, wie man leicht sieht, parallelogrammatische Form haben; dabei wird eine jede dieser Deckungen notwendig mindestens einen der Eckpunkte der betreffenden Seitenfläche mitnehmen (\Go{\Here-fig-49}{Fig. 49}).
\Figs{\Fig{49}{Zwei gleiche, parallel gestellte Parallelogramme überdecken sich in einem kleineren, schraffierten Parallelogramm, in dessen Mitte ein Punkt liegt; ohne Buchstaben und Zahlen.}}

Wir fassen nun irgend eine Seitenfläche $ABCD$ des maximalen $M$-Parallelepipeds und einen darin enthaltenen Gitterpunkt $P$ ins Auge und bilden die Deckung von $ABCD$ in bezug auf $P$, welche etwa jedenfalls den Eckpunkt $A$ mitnehmen möge. Um zu erkennen, wie sich $ABCD$ weiter aus Deckungen aufbaut, werden wir zunächst zu unterscheiden haben, ob die erstgenannte Deckung nur die eine Ecke $A$ oder noch eine andere oder alle vier Ecken der Seitenfläche mitnimmt [\Go{\Here-fig-50}{Fig. 50}, $\Alpha$), $\Beta$), $\Gamma$)]; nur diese drei Eventualitäten sind offenbar möglich.
\Figs{\Fig{50}{Drei untereinander stehende Rechtecke mit den Ecken $A$, $B$, $C$, $D$ ($A$ links unten, $B$ rechts unten, $C$ rechts oben, $D$ links oben), links mit $\Alpha$, $\Beta$, $\Gamma$ bezeichnet, mit je einer schraffierten Deckung um den Punkt $P$: bei $\Alpha$ ein Rechteck an der Ecke $A$, bei $\Beta$ ein Streifen längs der ganzen Seite $AB$, bei $\Gamma$ das ganze Rechteck.}}

Im Falle $\Alpha$) muß die Seitenfläche außer $P$ noch wenigstens zwei weitere Gitterpunkte enthalten. Es sei $Q$ derjenige von den letzteren, dessen zugehörige Deckung die Ecke $D$ fortnimmt; dann ist es klar, daß die Deckungen um $P$ und $Q$ aneinander stoßen müssen: denn sonst müßte es weitere Deckungen geben, welche gar keine Ecken von $ABCD$ in sich enthalten, was ausgeschlossen ist. Sind nun die Seiten, mit denen die beiden genannten Deckungen, um $P$ und um $Q$, aneinander stoßen, von ungleicher Länge, so ist zu unterscheiden, ob die Deckung um $Q$ nur die eine Ecke $D$ oder auch noch die Ecke $C$ fortnimmt; im ersteren Falle muß es im Parallelogramm $ABCD$ notwendig noch \Pg{70}zwei Deckungen geben, deren jede je eine der noch übrigen Ecken $B$, $C$ fortnimmt (\Go{\Here-fig-51}{Fig. 51} \emph{a}); im zweiten Falle dagegen ist nur noch eine, die Ecke $B$ enthaltende Deckung vorhanden (\Go{\Here-fig-51}{Fig. 51} \emph{b}). Fallen aber die beiden bezeichneten Seiten der Deckungen um $P$ und $Q$ auch der Länge nach zusammen, dann kann der noch freie Teil des Parallelogramms entweder in zwei weitere Deckungen zerfallen (\Go{\Here-fig-51}{Fig. 51} \emph{c}, \emph{d}) oder selbst eine Deckung sein (\Go{\Here-fig-51}{Fig. 51} \emph{e}).

Im Falle $\Beta$) gibt es nur zwei Möglichkeiten: entweder wird jeder der noch freien Eckpunkte $D$, $C$ durch je eine besondere Deckung mitgenommen (\Go{\Here-fig-51}{Fig. 51} \emph{f}) oder gehören beide Eckpunkte einer einzigen Deckung an (\Go{\Here-fig-51}{Fig. 51} \emph{g}).

Im Falle $\Gamma$) schließlich bildet das Parallelogramm selbst seine eigene Deckung (\Go{\Here-fig-51}{Fig. 51} \emph{h}).
\Figs{\Fig{51}{Acht Rechtecke mit den Ecken $A$, $B$, $C$, $D$, oben mit a., b., c., d., e., f., g., h. bezeichnet (a. bis e. in der ersten Reihe, f. und g. in der zweiten, h. in der dritten), zerlegt in Deckungen mit je einem Punkt in der Mitte: a. vier Deckungen, links $P$ unten und breiter $Q$ oben, rechts zwei unbezeichnete Punkte; b. drei Deckungen, $Q$ oben über die ganze Breite, unten $P$ und ein unbezeichneter Punkt; c. vier Deckungen, links $P$ und $Q$ gleich breit, rechts zwei unbezeichnete Punkte mit tiefer liegender Trennungslinie; d. vier Deckungen mit durchgehenden Trennungslinien, links $P$ und $Q$, rechts zwei unbezeichnete Punkte; e. drei Deckungen, links $P$ und $Q$, rechts ein unbezeichneter Punkt über die ganze Höhe; f. drei Deckungen, unten $P$ über die ganze Breite, oben zwei unbezeichnete Punkte; g. zwei Deckungen, unten $P$, oben ein unbezeichneter Punkt; h. eine einzige Deckung mit $P$.}}

Hiermit wären alle möglichen Fälle erschöpft. Wir sehen zugleich, daß die Fälle \emph{a}), \emph{c}) wesentlich miteinander identisch sind und \emph{d}) bloß einen gemeinsamen Grenzfall dieser beiden Fälle darstellt, ferner, daß auch \emph{b}), \emph{e}), \emph{f}) im Wesen einen und denselben Fall darstellen. Daher kommen hier bloß die folgenden vier wesentlich untereinander verschiedenen Fälle in Betracht: \emph{a}), \emph{b}), \emph{g}), \emph{h}), und diese werden nun nacheinander zu untersuchen sein.

Wir können dabei der Einfachheit halber $\Delta = \pm 1$, also $M = 1$ annehmen.

Angenommen, es befinde sich unter den Seitenflächen des in Rede stehenden maximalen $M$-Parallelepipeds eine solche, etwa in der Ebene $\zeta = 1$ gelegene, welche dem Falle \emph{a}) entspricht; ihre Seiten sollen in der Reihenfolge, wie sie von den Ebenen $\xi = -1$, $\xi = 1$, $\eta = -1$, $\eta = 1$ ausgeschnitten werden, $AD$, $BC$, $AB$, $DC$ heißen und $P$, $Q$, $R$, $S$ seien die vier Gitterpunkte in den Deckungen dieser \Pg{71}Seitenfläche, in der Reihenfolge, wie diese Deckungen die Ecken $A$, $D$, $B$, $C$ bzw. mitnehmen (\Go{\Here-fig-52}{Fig. 52}). Sind dann $\alpha_1$, $\beta_1$, $1$ die Koordinaten von $P$ im $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-System, wobei offenbar $-1 < \alpha_1 < 0$, $-1 < \beta_1 < 0$ ist, so hat $R$ die Koordinaten $\alpha_1 + 1$, $\beta_1$, $1$, denn es ist $PR = \frac{1}{2}AB$ und $PR \parallel AB$. Mit Rücksicht darauf, daß die Projektion von $PQ$ auf $AD$ gleich $\frac{1}{2}AD$ ist, seien ferner $\alpha_2$, $\beta_1 + 1$, $1$ die Koordinaten von $Q$. Sind nun etwa $a''$, $b''$, $c''$ die Koordinaten von $P$ im $x$\nobreakdash-, $y$\nobreakdash-, $z$-System, $a + a''$, $b + b''$, $c + c''$ jene von $R$ in demselben System, so hat der Punkt $(a, b, c)$, welcher ebenfalls ein Gitterpunkt ist und symbolisch mit $R - P$ bezeichnet werden möge, im $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-System dem oben Gesagten gemäß die Koordinaten $1, 0, 0$. Sonach gibt es im vorliegenden Falle ein System von ganzzahligen Werten der Variabeln $x$, $y$, $z$, und zwar $x = a$, $y = b$, $z = c$, für welches
\FA{3-11}\[\xi = 1, \quad \eta = 0, \quad \zeta = 0 \tag{11}\]
wird. In derselben Weise finden wir durch Betrachtung des Punktes $Q - P$, daß ein anderes ganzzahliges Wertesystem derselben Variabeln, etwa $(a', b', c')$, existiert, für welches
\FA{3-12}\[\xi = \alpha', \quad \eta = 1, \quad \zeta = 0 \tag{12}\]
wird, wobei $\alpha_2 - \alpha_1 = \alpha'$ gesetzt ist. Zu diesen zwei Wertesystemen von $x$, $y$, $z$ wollen wir noch das System $(a'', b'', c'')$ hinzufügen und die aus dem letzteren hervorgehenden Werte von $\xi$, $\eta$, $\zeta$ nunmehr der Analogie halber mit
\FA{3-13}\[\xi = \alpha'', \quad \eta = \beta'', \quad \zeta = 1 \tag{13}\]
bezeichnen. Dabei ist zu beachten, daß
\[|\alpha'|, \quad |\alpha''|, \quad |\beta''| < 1\]
sind.
\Figs{\Fig{52}{Rechteck mit den Ecken $A$, $B$, $C$, $D$, zerlegt in vier Deckungen mit den Punkten $P$ $(\alpha_1, \beta_1, 1)$ links unten, $Q$ $(\alpha_2, \beta_1 + 1, 1)$ links oben, $R$ $(\alpha_1 + 1, \beta_1, 1)$ rechts unten und $S$ rechts oben; gestrichelt sind die Strecken von der Seite $AD$ nach $Q$, von $AD$ über $P$ nach $R$ und von $P$ nach $Q$; an der Seite $AD$ steht $\xi = -1, \zeta = 1$ und $-1 \leq \eta \leq 1$, unter der Seite $AB$ steht $-1 \leq \xi \leq 1$ und $\eta = -1, \zeta = 1$.}}

Die Beziehungen, in welchen die drei den Punkten $R - P$, $Q - P$, $P$ bzw. als Koordinaten entsprechenden Wertesysteme der Variabeln $x$, $y$, $z$ zu den zugehörigen Wertesystemen \FR{3-11}{(11)}, \FR{3-12}{(12)}, \FR{3-13}{(13)} der Formen $\xi$, $\eta$, $\zeta$ stehen, lassen sich in der Matrizen-Relation
\[\begin{vmatrix} 1, & \alpha', & \alpha'' \\ 0, & 1, & \beta'' \\ 0, & 0, & 1 \end{vmatrix} = \begin{vmatrix} \lambda, & \lambda', & \lambda'' \\ \mu, & \mu', & \mu'' \\ \nu, & \nu', & \nu'' \end{vmatrix} \cdot \begin{vmatrix} a, & a', & a'' \\ b, & b', & b'' \\ c, & c', & c'' \end{vmatrix}\]
\Pg{72}zusammenfassen und diese letztere ergibt, da die links stehende Determinante $= 1$ und die erstere der rechts stehenden $= \pm 1$ ist:
\FA{3-14}\[\begin{vmatrix} a, & a', & a'' \\ b, & b', & b'' \\ c, & c', & c'' \end{vmatrix} = \pm 1. \tag{14}\]

Wenden wir nun auf das Zahlengitter in $x$, $y$, $z$ die Transformation
\FA{3-15}\[\begin{aligned} x &= aX + a'Y + a''Z, \\ y &= bX + b'Y + b''Z, \\ z &= cX + c'Y + c''Z \end{aligned} \tag{15}\]
an, so entspricht vermöge derselben jedem ganzzahligen Wertesystem $(X, Y, Z)$ ein ganzzahliges Wertesystem $(x, y, z)$ und wegen \FR{3-14}{(14)} auch umgekehrt. Die Transformation \FR{3-15}{(15)} führt also das Zahlengitter der $x$, $y$, $z$ genau in das Zahlengitter der $X$, $Y$, $Z$ über; dabei erhalten die Punkte $R - P$, $Q - P$, $P$ im neuen Gitter bzw. die Koordinaten $1, 0, 0$; $0, 1, 0$; $0, 0, 1$ und mit Rücksicht darauf und auf \FR{3-11}{(11)}, \FR{3-12}{(12)}, \FR{3-13}{(13)} gehen die gegebenen Formen $\xi$, $\eta$, $\zeta$ durch die besagte Transformation in die folgenden über:
\FA{3-16}\[\begin{aligned} X + \alpha'Y + \alpha''Z&, \\ Y + \beta''Z&, \\ Z&. \end{aligned} \tag{16}\]

\emph{Hiermit ist im vorliegenden Falle die Existenz einer unimodularen ganzzahligen Substitution nachgewiesen, welche das gegebene Formensystem \FR{3-6}{(6)} in ein spezielles Formensystem \FR{3-16}{(16)} überführt.} Dabei ist die Anordnung, in welcher die Formen \FR{3-16}{(16)} aus jenen $\xi$, $\eta$, $\zeta$ entstehen, gleichgültig; sie hängt bloß davon ab, in welcher der Seitenflächen des Parallelepipeds und bei welcher Reihenfolge ihrer Kanten der hier vorausgesetzte Fall \emph{a}) sich darbietet.

Nicht anders, wie im Falle \emph{a}), liegen die Dinge in jedem der drei weiteren Fälle: \emph{b}), \emph{g}), \emph{h}).

Für den Fall \emph{b}) bleibt die soeben durchgeführte Betrachtung ohne weiteres gültig, denn das Vorhandensein eines vierten Gitterpunktes $S$ in der betreffenden Seitenfläche, wodurch sich der Fall \emph{a}) von jenem \emph{b}) unterscheidet, war für die obige Betrachtung völlig belanglos.

Nehmen wir weiter an, es würde für keine der Seitenflächen des Parallelepipeds der Fall \emph{a}) noch der Fall \emph{b}) zutreffen, es gebe aber eine Seitenfläche $ABCD$, in welcher der Fall \emph{g}) statthat, und diese liege etwa in der Ebene $\eta = 1$, wobei die Seiten $AB$, $DC$ bzw. von \Pg{73}den Ebenen $\xi = -1$, $\xi = 1$ ausgeschnitten werden mögen (\Go{\Here-fig-53}{Fig. 53}). Die zwei in dieser Seitenfläche befindlichen Gitterpunkte $P$, $Q$ haben dann $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-Koordinaten $\alpha'$, 1, 0; $\alpha' + 1$, 1, 0; hieraus läßt sich unmittelbar der Gitterpunkt $Q - P$, ($\xi = 1$, $\eta = 0$, $\zeta = 0$), ableiten; nehmen wir nun zu den Gitterpunkten $Q - P$, $P$ noch einen dritten $T$ hinzu, welcher innerhalb der Seitenfläche
\[|\xi| \leq 1, \quad |\eta| \leq 1, \quad \zeta = 1\]
liege und $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-Koordinaten $\alpha''$, $\beta''$, 1 habe, bezeichnen wir ferner die $x$\nobreakdash-, $y$\nobreakdash-, $z$-Koordinaten der drei Gitterpunkte $Q - P$, $P$, $T$ bzw. mit
\[a, \, b, \, c; \quad a', \, b', \, c'; \quad a'', \, b'', \, c''\]
und wenden auf das Formensystem \FR{3-6}{(6)} die Transformation an, die sich hier genau wie \FR{3-15}{(15)} schreibt, so zeigt es sich wiederum, wie in den Fällen \emph{a}), \emph{b}), daß dann das Formensystem \FR{3-6}{(6)} in das spezielle \FR{3-16}{(16)} übergeht.
\Figs{\Fig{53}{Ein Rechteck mit den Ecken $A$ (unten links), $B$ (unten rechts), $C$ (oben rechts), $D$ (oben links), das durch eine waagerechte Linie geteilt ist; darin unten der Punkt $P$ $(\alpha', 1, 0)$ und oben der Punkt $Q$ $(\alpha' + 1, 1, 0)$, durch eine gestrichelte senkrechte Linie verbunden; links an der Seite $AD$ steht $-1 \leq \xi \leq 1$ und $\eta = 1, \zeta = -1$, unter der Seite $AB$ steht $-1 \leq \zeta \leq 1$ und $\xi = -1, \eta = 1$.}}

Nehmen wir schließlich an, daß sich keiner der Fälle \emph{a}), \emph{b}), \emph{g}) auf den Seitenflächen des maximalen $M$-Parallelepipeds vorfindet, also \emph{jede} Seitenfläche desselben gemäß \emph{h}) im Inneren bloß \emph{einen} Gitterpunkt, und zwar in der Mitte, enthält; dann haben die drei Gitterpunkte, welche innerhalb der in den Ebenen
\[\xi = 1, \quad \eta = 1, \quad \zeta = 1\]
bzw. gelegenen Seitenflächen sich befinden, bzw. folgende $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-Koordinaten:
\[1, \, 0, \, 0; \quad 0, \, 1, \, 0; \quad 0, \, 0, \, 1,\]
und die $x$\nobreakdash-, $y$\nobreakdash-, $z$-Koordinaten dieser Punkte liefern sonach wiederum eine unimodulare ganzzahlige Substitution, durch welche das gegebene Formensystem in das folgende übergeht:
\FA{3-17}\[\xi = X, \quad \eta = Y, \quad \zeta = Z, \tag{17}\]
also in den allereinfachsten Spezialfall des Formensystems \FR{3-16}{(16)}.

Wir sehen somit, daß \emph{in allen vier Fällen eine unimodulare ganzzahlige Substitution existiert, welche die gegebenen Formen $\xi$, $\eta$, $\zeta$, abgesehen von der Reihenfolge, in spezielle Formen \FR{3-16}{(16)} überführt.} Es gilt aber auch die Umkehrung hiervon: \emph{wenn die Formen $\xi$, $\eta$, $\zeta$, abgesehen von der Reihenfolge, durch eine unimodulare ganzzahlige Substitution in spezielle Formen \FR{3-16}{(16)} übergeführt werden können, so ist ihr Minimum für ganzzahlige $x$, $y$, $z$ notwendig $= 1$.} Denn dieses Minimum ist dann jeden\Pg{74}falls gleich jenem der transformierten Formen, diese letzteren aber können, wie ersichtlich, durch ganzzahlige Werte der Variabeln nicht sämtlich absolut $< 1$ gemacht werden, es sei denn so, daß zunächst $Z = 0$, sodann $Y = 0$, schließlich $X = 0$ angenommen wird; das letztere Wertesystem schließen wir aber von vornherein aus.

Hiermit haben wir für alle Fälle bewiesen, daß

\AtKey{\Here-th-t-XIV}XIV. \emph{das Minimum von drei linearen Formen $\xi$, $\eta$, $\zeta$ mit einer Determinante $\pm 1$ dann und nur dann genau $= 1$ wird, und also die diesen Formen entsprechenden $M/2$-Parallelepipede dann und nur dann den Raum lückenlos erfüllen, wenn eine ganzzahlige Substitution mit einer Determinante $\pm 1$ existiert, welche die drei Formen, abgesehen von der Reihenfolge, in solche von der speziellen Gestalt \FR{3-16}{(16)} überführt.}

\AtKey{\Here-th-t-XIVp}XIV$'$. \emph{Im besonderen ist es dann immer möglich, zwei von den Formen durch ganzzahlige Werte der Variabeln $= 0$ zu machen, während die dritte $= 1$ wird.} Solches tritt nämlich bei den oben gebrauchten Bezeichnungen für $x = a$, $y = b$, $z = c$ ein, indem hierfür
\[X = 1, \quad Y = 0, \quad Z = 0,\]
und also
\FA{3-18}\[\xi = 1, \quad \eta = 0, \quad \zeta = 0 \tag{18}\]
wird.

Andererseits geht dabei durch die besagte Substitution stets mindestens eine der drei Formen (oben war es immer zumindest die Form $\zeta$) einfach in eine der drei neuen Variabeln $X$, $Y$, $Z$ über; da nun jede dieser letzteren sich durch die früheren Variabeln $x$, $y$, $z$ aus \FR{3-15}{(15)} linear homogen \emph{mit ganzzahligen Koeffizienten ohne einen gemeinsamen Teiler $> 1$} ausdrückt, so erkennen wir weiter als

\AtKey{\Here-th-t-XIVpp}XIV$''$. \emph{eine notwendige Bedingung für das Eintreten des Grenzfalles $M = 1$ dies, daß wenigstens in einer der gegebenen Formen die Koeffizienten ganzzahlig und ohne gemeinsamen Teiler $> 1$ sind.}

Den beiden zuletzt hervorgehobenen Umständen kommt auch eine einfache geometrische Bedeutung zu. Wegen des ersteren Umstandes gibt es an einem maximalen $M$-Parallelepiped mindestens ein Paar von gegenüberliegenden Seitenflächen, die im Innern bloß je einen Gitterpunkt, in der Mitte, enthalten (oben war von dieser Art die Seitenfläche $\xi = 1$ mit dem Punkte $X = 1$, $Y = 0$, $Z = 0$); hieraus folgt, daß \emph{die maximalen $M/2$-Parallelepipede sich im Raume in durchgehende Säulen ordnen}, indem jedes von ihnen mit \Pg{75}einem Paar gegenüberliegender Seitenflächen in deren ganzer Ausdehnung an zwei benachbarte $M/2$-Parallelepipede stößt (\Go{\Here-fig-54}{Fig. 54}). Andererseits geht aus dem zweiten der besagten Umstände hervor, daß \emph{sich die $M/2$-Parallelepipede in Schichten ordnen}, die hier insbesondere von je zwei sukzessiven der Ebenen
\[(\zeta =) \, Z = \ldots, \, -\frac{3}{2}, \, -\frac{1}{2}, \, \frac{1}{2}, \, \frac{3}{2}, \, \ldots\]
begrenzt werden (\Go{\Here-fig-54}{Fig. 54}).
\Figs{\Fig{54}{Schrägbild von neun aneinanderstoßenden, gegeneinander in der Höhe versetzten senkrechten Säulen aus übereinander gestellten Parallelepipeden, in drei Reihen zu je drei Säulen, ohne Buchstaben und Zahlen.}}

\setcounter{footnote}{0}\PaperStart{34}{§ 8. Elliptische Zylinder}
\SecTitle{§~8.}{Elliptische Zylinder.}

Indem wir noch einige weitere konvexe Körper in Betracht ziehen, werden wir zu Sätzen gelangen, welche später auf die Theorie der algebraischen Zahlen Anwendung finden sollen.

Es seien wiederum drei lineare Formen dreier Variabeln mit nicht verschwindender Determinante $\Delta$ gegeben:
\FA{3-19}\[\begin{aligned} \xi &= \lambda x + \lambda' y + \lambda'' z, \\ \eta &= \mu x + \mu' y + \mu'' z, \\ \zeta &= \nu x + \nu' y + \nu'' z. \end{aligned} \tag{19}\]
Diesesmal sollen aber die Koeffizienten von $\xi$, $\eta$ bzw. konjugiert-komplexe Größen sein,
\[\begin{aligned} \lambda &= \frac{\varrho + i\sigma}{\sqrt{2}}, & \lambda' &= \frac{\varrho' + i\sigma'}{\sqrt{2}}, & \lambda'' &= \frac{\varrho'' + i\sigma''}{\sqrt{2}}, \\ \mu &= \frac{\varrho - i\sigma}{\sqrt{2}}, & \mu' &= \frac{\varrho' - i\sigma'}{\sqrt{2}}, & \mu'' &= \frac{\varrho'' - i\sigma''}{\sqrt{2}}, \end{aligned}\]
worin $\varrho$, $\varrho'$, $\varrho''$, $\sigma$, $\sigma'$, $\sigma''$ irgend welche reelle Werte sind; die dritte Form $\zeta$ dagegen habe reelle Koeffizienten. Die Determinante $\Delta$ ist dann eine rein imaginäre Größe, da sie bei der Vertauschung von $i$ mit $-i$ bloß das Vorzeichen ändert. Jede der Formen $\xi$, $\eta$ denken wir uns in ihren reellen und imaginären Bestandteil zerlegt:
\FA{3-20}\[\xi = \frac{\varphi + i\psi}{\sqrt{2}}, \quad \eta = \frac{\varphi - i\psi}{\sqrt{2}}, \tag{20}\]
worin
\FA{3-21}\[\begin{aligned} \varphi &= \varrho x + \varrho' y + \varrho'' z, \\ \psi &= \sigma x + \sigma' y + \sigma'' z \end{aligned} \tag{21}\]
ist.

Wir nehmen als Eichkörper den Körper an, dessen Bereich durch die Ungleichungen
\FA{3-22}\[|\xi| \leq 1, \quad |\eta| \leq 1, \quad |\zeta| \leq 1, \tag{22}\]
oder, was dasselbe ist, durch die Ungleichungen \Pg{76}
\FA{3-23}\[\varphi^2 + \psi^2 \leq 2, \quad -1 \leq \zeta \leq 1 \tag{23}\]
definiert ist. Verfügen wir über das Koordinatensystem $(x, y, z)$ in der Weise, daß das Koordinatensystem $(\varphi, \psi, \zeta)$ sich als ein gewöhnliches rechtwinkliges herausstellt, dann wird jener Eichkörper offenbar ein \emph{gerader Kreiszylinder}, welcher von der Mantelfläche
\[\varphi^2 + \psi^2 = 2\]
und den Grundflächen
\[\zeta = 1, \quad \zeta = -1\]
begrenzt erscheint. (Sonst ist es ein allgemeiner elliptischer Zylinder.)

Auf diesen Körper wenden wir nun das Theorem \FR{3-3}{(3)} an; danach gilt, wenn $J$ das Volumen des Eichkörpers in den Koordinaten $x$, $y$, $z$ bedeutet, für das Volumen $M^3 J$ des zugehörigen $M$-Körpers die Ungleichung:
\[M^3 J \leq 8;\]
da aber das Gleichheitszeichen in \FR{3-3}{(3)} nur bei Polyedern statthaben kann, so gilt im vorliegenden Falle notwendig das Ungleichheitszeichen und wir haben also
\FA{3-24}\[M < \frac{2}{\sqrt[3]{J}}. \tag{24}\]
Nun ist
\[J = \iiint dx \, dy \, dz = \left| \frac{d(x, y, z)}{d(\varphi, \psi, \zeta)} \right| \iiint d\varphi \, d\psi \, d\zeta,\]
wobei das letztere dreifache Integral das Volumen des Kreiszylinders \FR{3-23}{(23)} in den $\varphi$\nobreakdash-, $\psi$\nobreakdash-, $\zeta$-Koordinaten ausdrückt, also den Wert $4\pi$ hat. Ferner ist nach einem bekannten Satze über Funktionaldeterminanten
\[\frac{d(x, y, z)}{d(\varphi, \psi, \zeta)} = \frac{d(x, y, z)}{d(\xi, \eta, \zeta)} \cdot \frac{d(\xi, \eta, \zeta)}{d(\varphi, \psi, \zeta)};\]
da nun
\[\frac{d(x, y, z)}{d(\xi, \eta, \zeta)} = \frac{1}{\Delta},\]
\[\frac{d(\xi, \eta, \zeta)}{d(\varphi, \psi, \zeta)} = \frac{d(\xi, \eta)}{d(\varphi, \psi)} = \begin{vmatrix} \frac{1}{\sqrt{2}}, & \frac{i}{\sqrt{2}} \\ \frac{1}{\sqrt{2}}, & \frac{-i}{\sqrt{2}} \end{vmatrix} = -i\]
ist, so haben wir:
\[\frac{d(x, y, z)}{d(\varphi, \psi, \zeta)} = -\frac{i}{\Delta}.\]
Es folgt somit:
\[J = \frac{4\pi}{|\Delta|}\]
und also wegen \FR{3-24}{(24)}:
\FA{3-25}\[M < \sqrt[3]{\frac{2}{\pi} |\Delta|}. \tag{25}\]

\Pg{77}Der $M$-Körper ist nun im vorliegenden Falle durch die Ungleichungen
\FA{3-26}\[\left(\frac{\varphi}{M}\right)^2 + \left(\frac{\psi}{M}\right)^2 \leq 2, \quad \left|\frac{\zeta}{M}\right| \leq 1 \tag{26}\]
oder auch
\FA{3-27}\[|\xi| \leq M, \quad |\eta| \leq M, \quad |\zeta| \leq M \tag{27}\]
charakterisiert, und da seine Oberfläche notwendig Gitterpunkte enthält, so gibt es sonach ganzzahlige Werte $x, y, z$, die nicht alle verschwinden und, in $\xi$, $\eta$, $\zeta$ eingesetzt, die Ungleichungen
\[|\xi| < \sqrt[3]{\frac{2}{\pi}|\Delta|}, \quad |\eta| < \sqrt[3]{\frac{2}{\pi}|\Delta|}, \quad |\zeta| < \sqrt[3]{\frac{2}{\pi}|\Delta|}\]
bewirken. Hiermit ist der folgende Satz gewonnen:

\AtKey{\Here-th-t-XV}XV. \emph{Sind drei lineare Formen dreier Variabeln mit nicht verschwindender Determinante $\Delta$ gegeben, wobei eine der Formen reell ist und die beiden übrigen in ihren Koeffizienten konjugiert-komplex sind, dann gibt es ganzzahlige Werte der Variabeln, die nicht alle verschwinden und für welche jede der drei Formen dem Betrage nach $< \sqrt[3]{\frac{2}{\pi}|\Delta|}$ wird.}

\setcounter{footnote}{0}\PaperStart{35}{§ 9. Oktaeder}
\SecTitle{§~9.}{Oktaeder.}

Es seien, wie in \Go{\Here-33}{§ 7}, drei lineare Formen $\xi$, $\eta$, $\zeta$ dreier Variabeln $x, y, z$ mit reellen Koeffizienten und nicht verschwindender Determinante $\Delta$ gegeben. Wir fassen im gewöhnlichen rechtwinkligen Koordinatensystem der $\xi$, $\eta$, $\zeta$ das Oktaeder ins Auge, welches die sechs Punkte
\[(\xi, \eta, \zeta) = (\pm 1, 0, 0), \; (0, \pm 1, 0), \; (0, 0, \pm 1)\]
zu Eckpunkten hat (\Go{\Here-fig-55}{Fig. 55}), dessen Bereich also, wie man leicht findet, durch die Ungleichung
\[|\xi| + |\eta| + |\zeta| \leq 1\]
gegeben ist.
\Figs{\Fig{55}{Ein Oktaeder in schräger Ansicht mit dem Mittelpunkt $O$, den Achsen $\xi$, $\eta$, $\zeta$ und den bezeichneten Eckpunkten $(1,0,0)$, $(0,1,0)$, $(0,0,1)$; die Ecken links und unten sind ohne Bezeichnung.}}

Für das Volumen $J$ dieses Oktaeders in den $x$, $y$, $z$-Koordinaten haben wir
\[J = \iiint dx\, dy\, dz = \frac{1}{|\Delta|} \iiint d\xi\, d\eta\, d\zeta\]
und in der Folge, da $\iiint d\xi\, d\eta\, d\zeta$, das Volumen desselben Körpers in den $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-Koordinaten, $= 8 \cdot \frac{1}{6}$ ist, \Pg{78}
\FA{3-28}\[J = \frac{4}{3|\Delta|}.\tag{28}\]
Denken wir uns nun den besagten Körper zu einem homothetischen $M$-Körper dilatiert und wenden auf den letzteren die Formel \FR{3-3}{(3)} an, so ergibt sich für $M$ mit Rücksicht auf \FR{3-28}{(28)} die Ungleichung:
\FA{3-29}\[M \leq \sqrt[3]{6|\Delta|}. \tag{29}\]

Das Gleichheitszeichen wird hier nie statthaben können, da der Raum, wie wir zeigen werden, nicht vollständig von homologen Oktaedern erfüllt werden kann. Zum Beweise dieser letzteren Behauptung brauchen wir den folgenden Hilfssatz:

\AtKey{\Here-th-t-XVI}XVI. \emph{Eine ebene konvexe Figur, welche sich aus einer endlichen Anzahl von lauter Figuren mit Mittelpunkt zusammensetzt, besitzt immer selbst einen Mittelpunkt.}

Für unsere Zwecke genügt es, diesen Satz bloß für Polygone zu beweisen. Es sei ein konvexes Polygon gegeben, welches irgendwie vollständig in eine endliche Anzahl von lauter Polygonen mit Mittelpunkt zerfällt (\Go{\Here-fig-56}{Fig. 56}). Wir greifen von den Seiten desselben irgend eine, $AB$, heraus und denken uns dieselbe etwa horizontal, so zwar, daß die ganze Figur unterhalb $AB$ zu liegen kommt. Nun suchen wir in jedem einzelnen der Teilpolygone, aus denen sich die ganze Figur zusammensetzt, jede existierende horizontale Seite auf und bringen ihre Länge jedesmal mit dem Vorzeichen $+$ oder $-$ in Rechnung, je nachdem das betreffende Teilpolygon unterhalb oder oberhalb an sie angrenzt. Da die Teilpolygone lauter Figuren mit Mittelpunkt sind, erhalten wir dadurch für jedes einzelne und also auch für alle zusammen ein verschwindendes Aggregat von Strecken. In diesem Gesamtaggregat finden wir alle diejenigen horizontalen Strecken, welche Teilpolygone trennen und im Inneren der gegebenen Figur verlaufen, einerseits mit positiver, andererseits mit negativer Gesamtlänge vertreten, sodann die Strecke $AB$ ihrer ganzen Länge nach positiv gerechnet, und müssen daher endlich, weil eine konvexe Figur nicht mehr als zwei horizontale Strecken auf der Begrenzung darbieten kann, notwendig die tiefstgelegenen Punkte des gegebenen Polygons sich zu \emph{einer} horizontalen Seite $B'A'$ desselben von gleicher Länge wie $AB$ vereinigen. Hiermit ist zunächst erwiesen, daß die Begrenzung des Polygons aus \emph{Paaren von parallelen Seiten gleicher Länge} besteht. \Pg{79}Ein Polygon von diesem besonderen Charakter hat aber notwendig einen Mittelpunkt, und zwar ist dies im vorliegenden Falle der Schnittpunkt $O$ der Geraden $AA'$, $BB'$; denn dieser letztere halbiert jede durch ihn gelegte Sehne des Polygons, was man leicht einsieht, wenn man die Begrenzung des Polygons von $BA$ bzw. $B'A'$ aus in gleichem Umlaufssinne fortsetzt.
\Figs{\Fig{56}{Ein konvexes Sechseck mit der oberen horizontalen Seite $AB$ und der unteren horizontalen Seite $B'A'$, in Teilpolygone mit Mittelpunkt zerlegt, deren horizontale Seiten mit $+$ und $-$ bezeichnet sind; die gestrichelten Geraden $AA'$ und $BB'$ schneiden sich im Punkte $O$.}}

Der Satz \Go{\Here-th-t-XVI}{XVI} läßt sich auch auf den Raum übertragen, wo er, wie folgt, lautet:

\AtKey{\Here-th-t-XVIp}XVI$'$. \emph{Wenn ein konvexer Körper sich aus einer endlichen Anzahl von lauter Körpern mit Mittelpunkt zusammensetzt, so hat er stets selbst einen Mittelpunkt.}

Ist dabei der Körper ein Polyeder, so kann man durch eine der obigen analoge Betrachtung zeigen, daß dieses Polyeder von \emph{Paaren paralleler Seitenflächen gleichen Flächeninhalts} begrenzt sein muß; der Nachweis aber, daß ein Polyeder von dieser letzteren Eigenschaft notwendig einen Mittelpunkt hat, gestaltet sich schwierig und erfordert ein tieferes Eindringen in die Theorie der konvexen Körper (vgl. Göttinger Nachrichten, Math.-phys. Kl. 1897, pag. 216).

Kehren wir nun zum vorliegenden Falle des Oktaeders zurück. Angenommen, es läge ein $M$-Oktaeder vom Maximalvolumen 8 vor; dann sollte jede Seitenfläche desselben wenigstens einen Gitterpunkt im Inneren enthalten und genau aus ihren Deckungen in bezug auf die sämtlichen in ihr befindlichen Gitterpunkte bestehen. Da nun die Deckung einer konvexen Figur notwendig eine konvexe Figur mit Mittelpunkt ist, so zerfiele hiernach jede Seitenfläche unseres maximalen $M$-Oktaeders, wie überhaupt eines jeden maximalen $M$-Polyeders, in eine endliche Anzahl konvexer Figuren mit Mittelpunkt, müßte also nach dem soeben für Polygone bewiesenen Hilfssatze \Go{\Here-th-t-XVI}{XVI} stets selbst einen Mittelpunkt haben. Letzteres trifft aber bei Oktaedern nicht zu; hiermit ist die Unmöglichkeit eines $M$-Oktaeders vom Volumen 8 und also der lückenlosen Erfüllung des Raumes durch homologe Oktaeder dargetan und es gilt daher in \FR{3-29}{(29)} notwendig das Ungleichheitszeichen:
\[M < \sqrt[3]{6|\Delta|}.\]
Aus dieser Ungleichung folgern wir durch eine schon wiederholt angewandte Überlegung den Satz:

\AtKey{\Here-th-t-XVII}XVII. \emph{Sind $\xi, \eta, \zeta$ drei lineare reelle Formen dreier Variabeln mit nicht verschwindender Determinante $\Delta$, so gibt es stets ganzzahlige Werte der Variabeln, die nicht sämtlich verschwinden und für welche}
\[|\xi| + |\eta| + |\zeta| < \sqrt[3]{6|\Delta|}\]
\emph{wird.}

\Pg{80}Wegen
\FA{3-30}\[\sqrt[3]{|\xi\eta\zeta|} \leq \frac{|\xi| + |\eta| + |\zeta|}{3} \tag{30}\]
folgt aus diesem Satze weiter insbesondere der nachstehende:

\AtKey{\Here-th-t-XVIIp}XVII$'$. \emph{Es gibt immer ganzzahlige Werte der Variabeln, die nicht sämtlich verschwinden und für welche}
\[|\xi\eta\zeta| < \frac{2}{9}|\Delta|\]
\emph{wird.} Dieser letztere Satz wird in der Theorie des kubischen Zahlkörpers eine wichtige Anwendung finden.

Was die zwischen dem arithmetischen und dem geometrischen Mittel dreier nicht negativer Größen bestehende Ungleichung \FR{3-30}{(30)} betrifft, so bieten sich dafür hier folgende Beweise dar.

Erstens: Wir betrachten den Ausdruck
\FA{3-31}\[\left(\frac{a^\tau + b^\tau + c^\tau}{3}\right)^{\frac{1}{\tau}}, \tag{31}\]
worin $\tau$ einen variablen Parameter und $a, b, c$ irgend welche nicht negative Konstanten bedeuten, welch letztere wir zunächst als nicht sämtlich einander gleich voraussetzen wollen. Für $\tau = 1$ geht dieser Ausdruck in das arithmetische Mittel der drei Größen $a, b, c$ über; dagegen haben wir für $\tau = 0$:
\[\begin{aligned} \lim_{\tau=0} \left(\frac{a^\tau + b^\tau + c^\tau}{3}\right)^{\frac{1}{\tau}} &= \lim_{\tau=0} \left(\frac{e^{\tau \log a} + e^{\tau \log b} + e^{\tau \log c}}{3}\right)^{\frac{1}{\tau}} = \\ &= \lim_{\tau=0} \left(1 + \frac{\tau}{3} \log (abc)\right)^{\frac{1}{\tau}} = e^{\frac{\log (abc)}{3}} = \sqrt[3]{abc}. \end{aligned}\]
Es läßt sich zeigen (vgl. Geom. d. Zahl. p. 118), daß der Ausdruck \FR{3-31}{(31)} stets gleichzeitig mit $\tau$ wächst und abnimmt, und so folgt hieraus:
\[\frac{a + b + c}{3} > \sqrt[3]{abc}.\]
Ist aber $a = b = c$, so haben wir unmittelbar:
\[\frac{a + b + c}{3} = \sqrt[3]{abc}.\]

Ein anderer Beweis ergibt sich bei sämtlich positiven $a, b, c$ aus der Betrachtung der Fläche
\[\xi\eta\zeta = abc\]
im positiven $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-Oktanten. Diese Fläche ist überall konvex und wendet ihre konvexe Seite beständig dem Nullpunkte zu; sie hat die drei Koordinatenebenen zu asymptotischen Tangentialebenen. Wir denken \Pg{81}uns an diese Fläche im Punkte $(\sqrt[3]{abc}, \sqrt[3]{abc}, \sqrt[3]{abc})$ die Tangentialebene gelegt; dieselbe hat die Gleichung:
\FA{3-32}\[\frac{1}{3}(\xi + \eta + \zeta) = \sqrt[3]{abc}. \tag{32}\]
Ein beliebiger Punkt der Fläche liegt dann, wofern er nicht gerade mit dem Berührungspunkte selbst zusammenfällt, immer auf jener Seite der Tangentialebene \FR{3-32}{(32)}, auf welcher sich der Nullpunkt nicht befindet; dies gilt insbesondere auch für den Punkt $(a, b, c)$ und für diesen folgt daher aus \FR{3-32}{(32)} die Ungleichung:
\[\frac{a + b + c}{3} \geq \sqrt[3]{abc}, \quad \text{q. d. e.}\]

\setcounter{footnote}{0}\PaperStart{36}{§ 10. Doppelkegel}
\SecTitle{§~10.}{\Example{17}Doppelkegel.}

Es seien, wie in \Go{\Here-34}{§ 8}, $\xi, \eta$ zwei konjugiert-komplexe und $\zeta$ eine reelle lineare Form der drei Variabeln $x$, $y$, $z$, wobei die Determinante $\Delta$ der Koeffizienten der drei Formen nicht verschwinden soll; ferner sei wiederum
\[\xi = \frac{\varphi + i\psi}{\sqrt{2}}, \quad \eta = \frac{\varphi - i\psi}{\sqrt{2}},\]
worin $\varphi, \psi$ reell sind. Wir fassen die Gesamtheit jener reellen Wertesysteme $(x, y, z)$ ins Auge, für welche
\[|\xi| + |\eta| + |\zeta| \leq 1,\]
oder, was dasselbe ist,
\[\left|\sqrt{2(\varphi^2 + \psi^2)}\right| + |\zeta| \leq 1\]
wird. Der Bereich der Wertesysteme $(\varphi, \psi, \zeta)$, welche der letzteren Ungleichung genügen, bildet, auf ein gewöhnliches rechtwinkliges Koordinatensystem $(\varphi, \psi, \zeta)$ bezogen, einen Doppel-Kreiskegel, dessen Spitzen auf der $\zeta$-Achse in Abständen 1 vom Nullpunkte liegen und dessen Basis von dem in der $\varphi$-$\psi$-Ebene gelegenen Kreise
\[\varphi^2 + \psi^2 = \frac{1}{2}\]
gebildet wird. Das Volumen dieses Körpers in den $\varphi$\nobreakdash-, $\psi$\nobreakdash-, $\zeta$-Koordinaten beträgt $\pi/3$, also das Volumen in den $x$\nobreakdash-, $y$\nobreakdash-, $z$-Koordinaten
\[J = \frac{1}{|\Delta|} \int\int\int d\varphi\, d\psi\, d\zeta = \frac{\pi}{3|\Delta|}.\]
Mithin gilt für den zugehörigen $M$-Körper nach \FR{3-3}{(3)} die Ungleichung:
\[M \leq 2\sqrt[3]{\frac{3|\Delta|}{\pi}},\]
und zwar kann hier, da der Körper kein Polyeder ist, nur das Ungleichheitszeichen statthaben. Wir erhalten somit den Satz:

\AtKey{\Here-th-t-XVIII}\Pg{82}XVIII. \emph{Zu zwei konjugiert-komplexen ternären linearen Formen $\xi, \eta$ und einer dritten reellen Form $\zeta$, wobei die Determinante $\Delta$ der drei Formen nicht verschwindet, lassen sich immer ganzzahlige, nicht insgesamt verschwindende Werte der Variabeln angeben, für welche}
\[|\xi| + |\eta| + |\zeta| < 2\sqrt[3]{\frac{3|\Delta|}{\pi}}\]
\emph{wird.}

Gehen wir wiederum vom arithmetischen zum geometrischen Mittel über, so ist hiermit

\AtKey{\Here-th-t-XVIIIp}XVIII$'$. \emph{unter den gegebenen Voraussetzungen auch die Existenz von ganzzahligen Werten $x$, $y$, $z$ nachgewiesen, die nicht sämtlich verschwinden und für welche}
\[|\xi\eta\zeta| < \frac{8|\Delta|}{9\pi}\]
\emph{wird.}

\setcounter{footnote}{0}\PaperStart{37}{§ 11. Dichteste Lagerung kongruenter homologer Körper}
\SecTitle{§~11.}{Dichteste Lagerung kongruenter homologer Körper.}

Während das Volumen $M^3J$ eines $M$-Parallelepipeds die obere Grenze 8 unter Umständen wirklich erreicht, gilt für die drei weiteren von uns behandelten Körper, und zwar für den Zylinder, das Oktaeder und den Doppelkegel, in der Ungleichung \FR{3-3}{(3)} notwendig nur das Ungleichheitszeichen. Wenn es nun für jeden einzelnen dieser drei Körper bei beliebig variierenden Koeffizienten $\lambda, \lambda', \cdots, \nu''$ in den Formen $\xi, \eta, \zeta$ einen \emph{Maximalwert} von $M^3J$ gibt, --- was wir in der Tat zeigen werden, --- so muß derselbe jedesmal unterhalb 8 liegen. Die Methoden zur Bestimmung dieses Maximalwertes wollen wir jetzt allgemein in Angriff nehmen. Dabei können wir, anstatt das Zahlengitter in $x, y, z$ festzuhalten und das Koordinatensystem der $\xi, \eta, \zeta$ resp. der $\varphi, \psi, \zeta$ und mit diesem zugleich den darin gegebenen $M$-Körper gemäß den Änderungen von $\lambda, \lambda', \cdots, \nu''$ zu variieren, hier mit mehr Vorteil (vgl. \Go{\Here-26}{Kap. II, § 14}) umgekehrt das $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$- resp. $\varphi$\nobreakdash-, $\psi$\nobreakdash-, $\zeta$-System und darin den $M$-Körper festhalten, hingegen das Gitter in $x, y, z$ entsprechend variieren. Dieses letztere Gitter wird dann also derart zu bestimmen sein, daß $M^3J$ dafür ein Maximum wird; da aber
\[M^3J = \frac{M^3}{|\Delta|} \int\int\int d\xi\, d\eta\, d\zeta \quad \text{bzw.} \quad = \frac{M^3}{|\Delta|} \int\int\int d\varphi\, d\psi\, d\zeta\]
ist, wobei das Integral über den betreffenden Eichkörper zu erstrecken ist, und da ferner das Volumen des Eichkörpers in den $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$- bzw. in den $\varphi$\nobreakdash-, $\psi$\nobreakdash-, $\zeta$-Koordinaten während der Variationen, die wir vornehmen wollen, konstant bleibt, so fragt es sich hiernach lediglich um das Maximum von $\frac{M^3}{|\Delta|}$.

\Pg{83}Denken wir uns nun in den Gleichungen \FR{3-6}{(6)} bzw. \FR{3-19}{(19)} alle Größen $\lambda, \lambda', \cdots, \nu''$ mit einer willkürlichen positiven Konstante $\tau$ multipliziert. Dies wird geometrisch unter Festhalten der $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-Koordinaten auf eine Dilatation des $x$\nobreakdash-, $y$\nobreakdash-, $z$-Gitters im Verhältnis $\tau : 1$ hinauslaufen. Der in dem so gewonnenen neuen Gitter zum gegebenen Eichkörper gehörige $M$-Körper wird daher aus dem $M$-Körper des ursprünglichen Gitters ebenfalls durch eine Dilatation im Verhältnis $\tau : 1$ hervorgehen und daher zum Parameter nicht mehr den früheren Wert $M$, sondern $M^* = \tau M$ haben. Andererseits geht dabei gleichzeitig $\Delta$ in $\Delta^* = \tau^3\Delta$ über, so daß
\[\frac{M^{*3}}{|\Delta^*|} = \frac{M^3}{|\Delta|}\]
wird, also der Ausdruck $\frac{M^3}{|\Delta|}$, auf den es uns allein ankommt, dabei seinen Wert nicht ändert. Mit Rücksicht darauf nehmen wir speziell $\tau = 1/M$, also $M^* = 1$ an und unsere Aufgabe läuft dann darauf hinaus, \emph{die Bedingungen und den Wert des Maximums von $\frac{1}{|\Delta^*|}$, oder des Minimums von $|\Delta^*|$, zu suchen.} Wenn wir noch der Einfachheit halber für die Größen $\tau\lambda, \tau\lambda', \cdots, \tau\nu'', \Delta^*$ wieder bzw. die Bezeichnungen $\lambda, \lambda', \cdots, \nu'', \Delta$ einführen und beachten, daß $|\Delta|$ mit dem in den $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$- bzw. $\varphi$\nobreakdash-, $\psi$\nobreakdash-, $\zeta$-Koordinaten berechneten Volumen des Parallelepipeds
\FA{3-33}\[0 \leq x < 1, \quad 0 \leq y < 1, \quad 0 \leq z < 1 \tag{33}\]
identisch ist:
\[\int\int\int d\xi\, d\eta\, d\zeta \;\text{ bzw. } \int\int\int d\varphi\, d\psi\, d\zeta = |\Delta| \int\int\int dx\, dy\, dz = |\Delta|,\]
so können wir nunmehr unsere Aufgabe folgendermaßen aussprechen, wobei wir uns für das Parallelepiped \FR{3-33}{(33)} hier, wie in der Folge, der Bezeichnung \emph{\Example{30}Grundparallelepiped}, scil. in den Koordinaten $x$, $y$, $z$, bedienen wollen:

\emph{In einem festen Koordinatensystem der $\xi, \eta, \zeta$ bzw. $\varphi, \psi, \zeta$ mit dem Nullpunkte $O$ ist ein konvexer Körper $K$ mit Mittelpunkt in $O$ gegeben; es soll ein Zahlengitter in $x, y, z$ mit dem Nullpunkte $O$ gefunden werden, welches außer $O$ keinen weiteren Gitterpunkt in das Innere von $K$ schickt und dabei ein Grundparallelepiped von möglichst kleinem Volumen hat, also, kurz ausgedrückt, möglichst dicht ist.}

An diese Formulierung unserer Aufgabe (vgl. auch \Go{\Here-26}{Kap. II, § 14}) werden wir bei der Lösung derselben anzuknüpfen haben.

Wenn wir uns den um den Nullpunkt als Mittelpunkt gegebenen $M$-Körper im Verhältnis $1 : \frac{1}{2}$ zusammengezogen und dann von da aus parallel mit sich selbst zu jedem Gitterpunkt als Mittelpunkt verschoben denken, so können wir dementsprechend unsere Aufgabe auch noch in der folgenden Variante aussprechen:

\Pg{84}\emph{Unendlich viele gegebene kongruente konvexe Körper mit Mittelpunkt sollen im Raume parallel orientiert und derart angeordnet sein, daß keine zwei dieser Körper ineinander eindringen, während die Mittelpunkte der Körper ein dreidimensionales Punktgitter bilden; wie ist die Anordnung dieser Körper einzurichten, damit der von denselben nicht erfüllte Raum möglichst klein ausfällt?}

Es wird also, kurz ausgedrückt, nach der \emph{\Example{10}dichtesten gitterförmigen Lagerung homologer kongruenter konvexer Körper mit Mittelpunkt} gefragt; dabei sind unter \emph{homolog} (scil. in bezug auf ein Zahlengitter) allgemein solche Gebilde zu verstehen, die durch Translationen um ganzzahlige Werte der Gitterkoordinaten auseinander hervorgehen.

Es leuchtet vor allem ein, daß bei einer solchen dichtesten Lagerung der Körper jeder derselben an gewisse andere anstoßen, also den Charakter eines $M/2$-Körpers (einer \emph{„Stufe“}) haben wird. Wir werden nun zeigen, daß jeder der Körper dabei \emph{in einer ganz bestimmten Weise an eine gewisse Folge der übrigen Körper} anstoßen muß. Zu diesem Zwecke werden wir aber vorerst unserer Aufgabe eine analytische Formulierung geben müssen und hierzu ist vor allem eine \emph{analytische Definition des konvexen Körpers} erforderlich. Der Ableitung dieser letzteren wollen wir uns jetzt zuwenden.

\setcounter{footnote}{0}\PaperStart{38}{§ 12. Analytischer Charakter der konvexen Körper}
\SecTitle{§~12.}{Analytischer Charakter der konvexen Körper.}

Wir denken uns im Raume ein festes Parallel-Koordinatensystem der $\xi$, $\eta$, $\zeta$ und es sei darin ein beliebiger konvexer Körper $K$ gegeben, der keinen Mittelpunkt zu haben braucht, aber den Nullpunkt $O$ des Koordinatensystems im Inneren enthalte. Wir definieren eine Funktion $\varphi(\xi, \eta, \zeta)$ in folgender Weise: Für die Punkte der Begrenzung von $K$ soll
\FA{3-34}\[\varphi(\xi, \eta, \zeta) = 1 \tag{34}\]
sein; bedeutet dagegen $P = (\xi, \eta, \zeta)$ einen Punkt in dem außerhalb oder innerhalb der Begrenzung von $K$ befindlichen Raume, so können wir uns $K$ zu einem dazu bezüglich $O$ homothetischen Körper derart dilatiert denken, daß die Begrenzung des neuenstandenen\Sic{9} \Pg{85}Körpers durch $P$ geht (\Go{\Here-fig-57}{Fig. 57}), und ist $t:1$ das hierzu erforderliche Dilatationsverhältnis ($\gtrless 1$), so setzen wir für die Koordinaten von $P$:
\FA{3-35}\[\varphi(\xi, \eta, \zeta) = t; \tag{35}\]
für den Nullpunkt nehmen wir so insbesondere
\FA{3-36}\[\varphi(0, 0, 0) = 0 \tag{36}\]
an.
\Figs{\Fig{57}{Eine ausgezogene geschlossene konvexe Kurve $\varphi(\xi, \eta, \zeta) = 1$ um den Punkt $O$ und eine dazu homothetische größere gestrichelte Kurve $\varphi(\xi, \eta, \zeta) = t$. Von $O$ gehen drei Strahlen aus: einer durch einen unbezeichneten Punkt der inneren Kurve zum Punkte $P = (\xi, \eta, \zeta)$ auf der gestrichelten Kurve, einer durch $Q_1$ auf der inneren Kurve zu $P_1 = (\xi_1, \eta_1, \zeta_1)$ zwischen beiden Kurven, einer durch $Q_2$ auf der inneren Kurve zu $P_2 = (\xi_2, \eta_2, \zeta_2)$ außerhalb der gestrichelten Kurve. Auf der Sehne $Q_1Q_2$ liegt der Punkt $R$.}}

Es gilt alsdann für nicht negatives $t$ und beliebige $\xi, \eta, \zeta$ stets die Beziehung:
\FA{3-37}\[\varphi(t\xi, t\eta, t\zeta) = t\varphi(\xi, \eta, \zeta); \tag{37}\]
die Funktion $\varphi(\xi, \eta, \zeta)$ ist danach in ihren Variabeln homogen von erster Ordnung.

Den Wert $\varphi(\xi, \eta, \zeta)$ wollen wir als die \emph{\Example{57}Strahldistanz} des Punktes $(\xi, \eta, \zeta)$ vom Nullpunkte und $K$ als den \emph{Eichkörper} dieser Strahldistanzen bezeichnen; der Bereich des Eichkörpers ist durch die Ungleichung
\FA{3-38}\[\varphi(\xi, \eta, \zeta) \leq 1 \tag{38}\]
definiert.

Die Voraussetzung, daß der Eichkörper ein konvexer Körper sei, zieht eine weitere Eigentümlichkeit der Funktion $\varphi(\xi, \eta, \zeta)$ nach sich. Es seien
\[P_1 = (\xi_1, \eta_1, \zeta_1), \quad P_2 = (\xi_2, \eta_2, \zeta_2)\]
zwei beliebige vom Nullpunkte $O$ verschiedene Punkte mit den Strahldistanzen $t_1$ bzw. $t_2$ von $O$ (\Go{\Here-fig-57}{Fig. 57}). Wir denken uns die Schnittpunkte der von $O$ nach $P_1$ bzw. $P_2$ gehenden Strahlen mit der Oberfläche des Eichkörpers, und zwar
\[Q_1 = \left(\frac{\xi_1}{t_1}, \frac{\eta_1}{t_1}, \frac{\zeta_1}{t_1}\right), \quad Q_2 = \left(\frac{\xi_2}{t_2}, \frac{\eta_2}{t_2}, \frac{\zeta_2}{t_2}\right),\]
als Massenpunkte, mit den Massen $t_1$ bzw. $t_2$ behaftet; das System dieser zwei Massenpunkte hat dann den Punkt
\[R = \left(\frac{\xi_1 + \xi_2}{t_1 + t_2}, \frac{\eta_1 + \eta_2}{t_1 + t_2}, \frac{\zeta_1 + \zeta_2}{t_1 + t_2}\right)\]
zum Schwerpunkt und da dieser letztere jedenfalls in der Strecke $Q_1 Q_2$ liegt, diese Strecke aber, sobald der Eichkörper konvex ist, stets vollständig dem Bereiche desselben angehört, so folgt gemäß \FR{3-38}{(38)}:
\[\varphi\left(\frac{\xi_1 + \xi_2}{t_1 + t_2}, \frac{\eta_1 + \eta_2}{t_1 + t_2}, \frac{\zeta_1 + \zeta_2}{t_1 + t_2}\right) \leq 1,\]
oder wegen \FR{3-37}{(37)}:
\[\varphi(\xi_1 + \xi_2, \eta_1 + \eta_2, \zeta_1 + \zeta_2) \leq t_1 + t_2,\]
und sonach, der Bedeutung von $t_1, t_2$ zufolge,
\FA{3-39}\[\varphi(\xi_1 + \xi_2, \eta_1 + \eta_2, \zeta_1 + \zeta_2) \leq \varphi(\xi_1, \eta_1, \zeta_1) + \varphi(\xi_2, \eta_2, \zeta_2). \tag{39}\]
\Pg{86}Diese Beziehung \FR{3-39}{(39)} muß also für beliebige Werte $\xi_1, \eta_1, \zeta_1, \xi_2, \eta_2, \zeta_2$ bestehen, damit der Körper \FR{3-38}{(38)} konvex sei und umgekehrt: besteht diese Beziehung für beliebige $\xi_1, \eta_1, \zeta_1, \xi_2, \eta_2, \zeta_2$, so ist, wie man leicht rückschließend erkennt, der Körper \FR{3-38}{(38)} tatsächlich konvex.

\emph{Die Funktionalungleichung \FR{3-39}{(39)} ist somit für die konvexen Körper charakteristisch. Jede Funktion $\varphi(\xi, \eta, \zeta)$, welche stets, außer für die Argumente $0, 0, 0$, positiv ist, die Gleichung \FR{3-37}{(37)} für alle Werte $t \geq 0$ erfüllt und dabei der Funktionalungleichung \FR{3-39}{(39)} Genüge leistet, definiert, $\leq 1$ gesetzt, einen konvexen Körper, und zwar einen solchen, der den Nullpunkt als inneren Punkt enthält.}

Sind $P, Q$ zwei beliebige Punkte im Koordinatenraume und $R$ derjenige Punkt, für den der Vektor $OR$ gleich dem Vektor $PQ$ ist, so definieren wir die Strahldistanz $PQ$ (von $P$ nach $Q$) als mit der Strahldistanz $OR$ (von $O$ nach $R$) identisch. Dies vorausgeschickt, stellt sich die Funktionalungleichung \FR{3-39}{(39)} als eine Forderung heraus, daß die Summe der Längen zweier Seiten im Dreieck nie kleiner sei, als die Länge der dritten Seite, wenn wir dabei statt gewöhnlicher Längen die hier definierten Strahldistanzen in Betracht ziehen. Denn wird eben $P = (\xi_1, \eta_1, \zeta_1)$, $R = (\xi_2, \eta_2, \zeta_2)$ und in der Folge $Q = (\xi_1 + \xi_2, \eta_1 + \eta_2, \zeta_1 + \zeta_2)$ angenommen, dann bedeutet die Ungleichung \FR{3-39}{(39)} für die Strahldistanzen $OP$, $PQ = OR$, $OQ$ im Dreieck $OPQ$ folgendes:
\[OQ \leq OP + PQ.\]

Soll noch ein konvexer Körper \FR{3-38}{(38)} einen Mittelpunkt im Nullpunkt haben, so muß zu den zwei Bedingungsgleichungen \FR{3-37}{(37)}, \FR{3-39}{(39)} für die Funktion $\varphi(\xi, \eta, \zeta)$ offenbar überdies
\FA{3-40}\[\varphi(-\xi, -\eta, -\zeta) = \varphi(\xi, \eta, \zeta) \tag{40}\]
als dritte Bedingungsgleichung hinzukommen; und es gilt auch die Umkehrung hiervon. Im übrigen läßt sich diese dritte Gleichung mit jener \FR{3-37}{(37)} zu einer einzigen folgenden vereinigen:
\[\varphi(t\xi, ty\Sic{10}, t\zeta) = |t| \varphi(\xi, \eta, \zeta),\]
welche für beliebige reelle $t, \xi, \eta, \zeta$ zu gelten hat.

Es ist noch zu bemerken, daß wenn mit dem Koordinatensystem der $\xi, \eta, \zeta$ ein Zahlengitter in $x, y, z$ durch Transformationsgleichungen \FR{3-6}{(6)} verbunden ist und durch diese letzteren die Funktion $\varphi(\xi, \eta, \zeta)$ etwa in die Funktion $F(x, y, z)$ übergeht, dann die für die Funktion $\varphi(\xi, \eta, \zeta)$ eigentümlichen Beziehungen \FR{3-37}{(37)}, \FR{3-39}{(39)}, \FR{3-40}{(40)}, welche zusammengenommen den Körper \FR{3-38}{(38)} als konvexen Körper mit Mittelpunkt charakterisieren, durch die genannten Transformationsgleichungen wiederum in \emph{ganz analoge Beziehungen für die Funktion $F(x, y, z)$} übergehen, so daß hernach die Ungleichung \Pg{87}
\[F(x, y, z) \leq 1\]
denselben konvexen Körper mit Mittelpunkt in demselben analytischen Sinne darstellt, wie die Ungleichung \FR{3-38}{(38)}.

\setcounter{footnote}{0}\PaperStart{39}{§ 13. Relative Dichte zweier Gitter}
\SecTitle{§~13.}{\Example{54}Relative \Example{9}Dichte zweier Gitter.}

Für die Behandlung der in \Go{\Here-37}{§ 11} gestellten Aufgabe werden wir ferner Hilfsbetrachtungen über lineare Substitutionen mit ganzzahligen Koeffizienten brauchen, die wir an dieser Stelle, und zwar ebenfalls in geometrischem Gewande, ausführen wollen.

Wir denken uns ein Zahlengitter in $x, y, z$ gegeben und greifen aus demselben irgend drei Gitterpunkte heraus,
\FA{3-41}\[A = (p_1, q_1, r_1), \quad B = (p_2, q_2, r_2), \quad C = (p_3, q_3, r_3), \tag{41}\]
die vom Nullpunkte $O$ verschieden seien und mit demselben nicht sämtlich in einer Ebene liegen sollen. Es ist dann
\FA{3-42}\[D = \begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix} \neq 0. \tag{42}\]
Wir bauen unter Zugrundelegung des Tetraeders $OABC$ als Fundamentaltetraeders ein neues Koordinatensystem der $X, Y, Z$ auf, welches mit dem gegebenen der $x, y, z$ durch die Transformationsgleichungen
\FA{3-43}\[\begin{aligned} x &= p_1 X + p_2 Y + p_3 Z, \\ y &= q_1 X + q_2 Y + q_3 Z, \\ z &= r_1 X + r_2 Y + r_3 Z \end{aligned} \tag{43}\]
zusammenhängt; d. h. zu jedem Punkte $S = (x, y, z)$ bestimmen wir $X, Y, Z$ so, daß der Vektor $OS$ sich mit den Vektoren $OA$, $OB$, $OC$ durch die Relation
\[OS = X \cdot OA + Y \cdot OB + Z \cdot OC\]
verbunden erweist. Aus den Gleichungen \FR{3-43}{(43)} drücken sich dann $X, Y, Z$ durch $x, y, z$ in Formen
\FA{3-44}\[\begin{aligned} X &= P_1 x + Q_1 y + R_1 z, \\ Y &= P_2 x + Q_2 y + R_2 z, \\ Z &= P_3 x + Q_3 y + R_3 z \end{aligned} \tag{44}\]
aus, wobei
\FA{3-45}\[\begin{vmatrix} P_1, & Q_1, & R_1 \\ P_2, & Q_2, & R_2 \\ P_3, & Q_3, & R_3 \end{vmatrix} = \frac{1}{D} \tag{45}\]
ist.

\Pg{88}Jeder Gitterpunkt in $X, Y, Z$ wird nun zugleich ein Gitterpunkt in $x, y, z$ sein; soll auch umgekehrt jeder Gitterpunkt in $x, y, z$ ganze Zahlen zu $X$\nobreakdash-, $Y$\nobreakdash-, $Z$-Koordinaten erhalten, so müssen insbesondere auch die drei Punkte
\[(x, y, z) = (1, 0, 0), \quad (0, 1, 0), \quad (0, 0, 1)\]
ganzzahlige $X$\nobreakdash-, $Y$\nobreakdash-, $Z$-Koordinaten aufweisen, und da diese letzteren Koordinaten mit den Koeffizienten $P_1, Q_1, \cdots, R_3$ in den Transformationsgleichungen \FR{3-44}{(44)} bzw. identisch sind, so muß hiernach auch die Determinante \FR{3-45}{(45)} eine ganze Zahl sein; letzteres ist aber, da $D$ selbst eine ganze Zahl $\neq 0$ ist, nur so möglich, daß
\[D = \pm 1\]
ist. Hat umgekehrt diese letztere Bedingung statt, dann ergibt sich auch aus \FR{3-43}{(43)} für jedes ganzzahlige Wertesystem $(x, y, z)$ ein ganzzahliges Wertesystem $(X, Y, Z)$ und sind dann also die Gitter in $x, y, z$ und $X, Y, Z$ wirklich miteinander identisch. In diesem Falle kann also das Grundparallelepiped $G$ in $X, Y, Z$, definiert durch
\FA{3-46}\[0 \leq X < 1, \quad 0 \leq Y < 1, \quad 0 \leq Z < 1, \tag{46}\]
zur Konstruktion des Zahlengitters in $x, y, z$ ebensogut dienen, wie das Grundparallelepiped in $x, y, z$
\FA{3-47}\[0 \leq x < 1, \quad 0 \leq y < 1, \quad 0 \leq z < 1, \tag{47}\]
und daher werde es ebenfalls als \emph{ein Grundparallelepiped für das Zahlengitter in $x, y, z$} bezeichnet, während jenes \FR{3-47}{(47)} speziell \emph{das Grundparallelepiped in $x, y, z$} heiße.

Es möge jetzt $D$ einen beliebigen (scil. ganzzahligen, von Null verschiedenen) Wert $\neq \pm 1$ haben. In diesem Falle werden wir zunächst beweisen, daß $|D|$ \emph{mit der Anzahl derjenigen Gitterpunkte $(x, y, z)$ zusammenfällt, welche dem Grundparallelepiped $G$ der $X, Y, Z$ angehören.} (Im Falle $D = \pm 1$ ist ja diese Tatsache evident und trivial.) In der Tat: Zunächst ist $|D|$ mit dem in den $x$\nobreakdash-, $y$\nobreakdash-, $z$-Koordinaten berechneten Volumen des letztgenannten Parallelepipeds $G$ identisch, denn für dieses Volumen ergibt sich:
\[\int\int\int dx\,dy\,dz = \left|\frac{d(x, y, z)}{d(X, Y, Z)}\right| \cdot \int\int\int dX\,dY\,dZ = |D|.\]

Nun denken wir uns im Gitter der $x, y, z$, welches als ein gewöhnliches rechtwinkliges angenommen werde, um den Nullpunkt $O$ als Mittelpunkt einen großen Würfel mit den Ecken $(\pm\Omega, \pm\Omega, \pm\Omega)$ beschrieben, wobei $\Omega$ eine ganze Zahl bedeute, über die noch verfügt werden soll; dann enthält dieser Würfel $(2\Omega + 1)^3$ Gitterpunkte $(x, y, z)$ und hat im Gitter der $x, y, z$ das Volumen $8\Omega^3$. Wir betrachten weiter die in diesem Würfel gelegenen Gitterpunkte in $X, Y, Z$ und \Pg{89}denken uns einem jeden dieser Punkte ein Parallelepiped zugeordnet, welches den betreffenden Punkt zum Mittelpunkte hat\Sic{11} und dem Grundparallelepiped $G$ homolog (vgl. \Go{\Here-p-84}{S. 84}) ist.

Es sei ferner $d$ eine solche ganze Zahl, daß für alle dem Grundparallelepiped $G$ angehörenden Punkte $(x, y, z)$ stets
\[|x| \leq d, \quad |y| \leq d, \quad |z| \leq d\]
bleibt; dann läßt sich $G$ in einen Würfel mit Kanten bzw. parallel den $x$\nobreakdash-, $y$\nobreakdash-, $z$-Achsen, der Kantenlänge $2d$ und dem Mittelpunkt im Nullpunkte vollständig einschließen. Wir nehmen endlich noch $\Omega > d$ an. Alsdann wird der Körper, welcher von den vorhin konstruierten, zu $G$ im $X$\nobreakdash-, $Y$\nobreakdash-, $Z$-Gitter homologen Parallelepipeden gebildet wird, ganz in dem Würfel mit den Ecken $(\pm(\Omega + d), \pm(\Omega + d), \pm(\Omega + d))$ enthalten sein und mindestens ganz den Würfel mit den Ecken $(\pm(\Omega - d), \pm(\Omega - d), \pm(\Omega - d))$ in sich enthalten; somit gilt für das Volumen $V$ dieses Körpers die Ungleichung:
\FA{3-48}\[8(\Omega - d)^3 \leq V \leq 8(\Omega + d)^3. \tag{48}\]

Dieser Körper vom Volumen $V$ besteht, zufolge der Bedeutung von $|D|$, aus genau $V/|D|$ dem Grundparallelepiped $G$ homologen Bereichen. Ist nun $N$ die Anzahl der in $G$, also im Bereiche \FR{3-46}{(46)}, gelegenen Gitterpunkte $(x, y, z)$, so enthält danach der besagte Körper insgesamt $\frac{V}{|D|} N$ Gitterpunkte $(x, y, z)$\footnote{Dabei ist zu beachten, daß von der Begrenzung des in Rede stehenden Körpers vermöge seiner Definition nur gewisse Partien zum Bereiche des Körpers zu zählen sind.} und diese letzteren sind einerseits sämtlich unter den $(2\Omega + 2d + 1)^3$ Gitterpunkten des Würfels mit den Ecken $(\pm(\Omega + d), \pm(\Omega + d), \pm(\Omega + d))$ enthalten, andererseits begreifen sie alle diejenigen Gitterpunkte in sich, welche im Würfel mit den Ecken $(\pm(\Omega - d), \pm(\Omega - d), \pm(\Omega - d))$, und zwar in der Anzahl $(2\Omega - 2d + 1)^3$, vorhanden sind. Es ist daher
\FA{3-49}\[(2\Omega - 2d + 1)^3 \leq \frac{V}{|D|} N \leq (2\Omega + 2d + 1)^3. \tag{49}\]
Aus \FR{3-48}{(48)} und \FR{3-49}{(49)} folgt nunmehr durch Division:
\[\left(\frac{2\Omega - 2d + 1}{2(\Omega + d)}\right)^3 \leq \frac{N}{|D|} \leq \left(\frac{2\Omega + 2d + 1}{2(\Omega - d)}\right)^3\]
oder
\[\left(\frac{1 - \frac{d - \frac{1}{2}}{\Omega}}{1 + \frac{d}{\Omega}}\right)^3 \leq \frac{N}{|D|} \leq \left(\frac{1 + \frac{d + \frac{1}{2}}{\Omega}}{1 - \frac{d}{\Omega}}\right)^3,\]
und da diese Beziehung für ein beliebig großes $\Omega$ gilt, die beiden \Pg{90}äußeren Ausdrücke darin aber sich für unbegrenzt wachsendes $\Omega$ der Grenze 1 nähern, so muß notwendig
\[\frac{N}{|D|} = 1\]
oder
\[N = |D|\]
sein, was zu beweisen war.

Den Quotienten $1/N = 1/|D|$ wollen wir als die \emph{relative Dichte} des enthaltenen Zahlengitters der $X$, $Y$, $Z$ zu dem enthaltenden Zahlengitter der $x, y, z$ bezeichnen.

\setcounter{footnote}{0}\PaperStart{40}{§ 14. Adaption eines Zahlengitters in bezug auf ein enthaltenes Gitter}
\SecTitle{§~14.}{\Example{1}Adaption eines Zahlengitters in bezug auf ein enthaltenes Gitter.}

Wir werden nun für den Fall, daß $|D| > 1$ ist, also beide Zahlengitter, das in $x, y, z$ und jenes in $X$, $Y$, $Z$, miteinander nicht übereinstimmen, unter allen möglichen Grundparallelepipeden für das Gitter in $x, y, z$ ein spezielles in eindeutiger Weise mit Rücksicht auf das Grundparallelepiped $G$ in $X$, $Y$, $Z$ heraussuchen.

Wir wollen aber zuerst die analoge Aufgabe für zweidimensionale Gitter behandeln.

Wir greifen da in einem zweidimensionalen Gitter der $x, y$ zwei vom Nullpunkte $O$ verschiedene und mit demselben nicht in einer Geraden liegende Gitterpunkte
\[A = (p_1, q_1), \quad B = (p_2, q_2)\]
heraus, wobei also
\FA{3-50}\[\begin{vmatrix} p_1, & p_2 \\ q_1, & q_2 \end{vmatrix} \neq 0 \tag{50}\]
ist (\Go{\Here-fig-58}{Fig. 58}). Wir ergänzen das Dreieck $OAB$ zu einem Parallelogramm $OAEB$ mit $AB$ als Diagonale und nehmen an, daß der Inhalt des letzteren $|p_1 q_2 - q_1 p_2| > 1$ ist; dann folgt aus einer Überlegung, welche der soeben für den Raum angestellten ganz analog ist, daß das genannte Parallelogramm außer seinen Eckpunkten notwendig noch weitere Gitterpunkte enthalten muß. Um nun daraus ein anderes Parallelogramm abzuleiten, welches zu Eckpunkten ebenfalls Gitterpunkte haben, aber keine weiteren Gitterpunkte enthalten soll, fixieren wir zunächst \Pg{91}auf der Strecke $OA$ denjenigen von $O$ verschiedenen Gitterpunkt $\Alpha$, welcher am nächsten an $O$ liegt. (Möglicherweise kann auch $\Alpha$ mit $A$ identisch sein.) Durch fortgesetztes Abtragen der Strecke $O\Alpha$ von $O$ aus auf der nach beiden Seiten verlängerten Geraden $O\Alpha$ erhalten wir weitere Gitterpunkte auf der letzteren und in dieser Weise werden \emph{sämtliche} auf dieser Geraden gelegenen Gitterpunkte hervorgehen; denn läge auf der Geraden \emph{zwischen} irgend zwei benachbarten der so erhaltenen Gitterpunkte irgend ein sonstiger Gitterpunkt, so würde sich aus ihm durch diejenige Translation des Koordinatensystems, welche jene zwei benachbarten Gitterpunkte bzw. in $O$, $\Alpha$ überführt, ein Gitterpunkt auf der Strecke zwischen $O$ und $\Alpha$ ergeben, was der über $\Alpha$ gemachten Voraussetzung widerspräche.
\Figs{\Fig{58}{Ein ebenes Punktgitter, in dem einige Punkte mit einem Kreis umgeben sind, mit dem Parallelogramm $OAEB$ ($O$ links unten, $A$ rechts unten, $E$ rechts oben, $B$ links oben). Vom Nullpunkt $O$ gehen fünf Achsen aus: nach rechts durch $\Alpha$ und $A$ die mit $X$ und $\xi$ bezeichnete, steiler nach rechts oben $x$, nach oben durch $B$ die Achse $Y$, nach links oben $y$ und nach links durch $\Beta$ die Achse $\eta$. Dicht über der ersten Achse läuft parallel zu ihr eine Gerade durch $\Beta$, $\overline{B}$ auf der $Y$-Achse, $\Epsilon$ und $\Beta^*$; eine Strecke verbindet $\Epsilon$ mit $\Alpha$.}}

Wir suchen nun unter den außerhalb $OA$ noch in $OAEB$ vorhandenen Gitterpunkten einen solchen $\Beta^*$ aus, welcher möglichst nahe an $OA$ liegt, und ziehen durch ihn eine Gerade parallel zu $OA$; diese wird dann in ganz analoger Weise, wie $OA$, mit äquidistanten Gitterpunkten behaftet sein, was wir erkennen, wenn wir das Gitter so parallel zu sich verschieben, daß $O$ auf $\Beta^*$ fällt. Es gehe bei dieser Verschiebung $\Alpha$ etwa in $\Epsilon^*$ (in der Figur nicht gezeichnet) über; ferner sei $\Beta$ der der Strecke $OB$ nächstliegende unter denjenigen Gitterpunkten, welche auf der Geraden $\Beta^*\Epsilon^*$, doch nicht im Inneren von $OAEB$ liegen (eventuell fällt $\Beta$ auf $OB$ selbst), und $\Epsilon$ sei hernach der auf $\Beta$ in der Richtung von $O$ nach $A$ (also nach dem Parallelogramm $OAEB$ zu) unmittelbar folgende Gitterpunkt. Sodann ist $O\Alpha\Epsilon\Beta$ ein Parallelogramm von der hier verlangten Art: dasselbe kann nämlich außer den Ecken, welche Gitterpunkte sind, keine weiteren Gitterpunkte enthalten, denn eine gegenteilige Annahme würde, wie leicht zu sehen, den über $\Alpha$ und $\Beta$ gemachten Voraussetzungen widersprechen.

Wir denken uns nun aus den Punkten $O$, $\Alpha$, $\Beta$ ein neues Gitter in Koordinaten $\xi, \eta$ abgeleitet, indem wir darin für diese Punkte bzw. die Koordinaten $\xi, \eta = 0, 0;\ 1, 0;\ 0, 1$ festsetzen; das Zahlengitter in $\xi, \eta$ stimmt dann mit jenem in $x, y$ völlig überein, und sind $a_1$, $b_1$ bzw. $a_2, b_2$ die $x, y$-Koordinaten der Punkte $\Alpha$, $\Beta$, dann sind beide Gitter durch die Transformationsgleichungen
\FA{3-51}\[\begin{aligned} x &= a_1 \xi + a_2 \eta, \\ y &= b_1 \xi + b_2 \eta \end{aligned} \tag{51}\]
miteinander verbunden und es ist dabei
\[\begin{vmatrix} a_1, & a_2 \\ b_1, & b_2 \end{vmatrix} = \pm 1.\]
Denken wir uns andererseits aus den zuerst betrachteten Gitterpunkten \Pg{92}$O$, $A$, $B$ ein Zahlengitter in $X$, $Y$ abgeleitet, indem wir darin für diese Punkte bzw. die Koordinaten $X, Y = 0, 0;\ 1, 0;\ 0, 1$ annehmen, so hängt dieses Gitter mit jenem der $\xi, \eta$ mittels der Gleichungen
\FA{3-52}\[\begin{aligned} \xi &= l_1 X + l_2 Y, \\ \eta &= m_1 X + m_2 Y \end{aligned} \tag{52}\]
zusammen, worin $l_1$, $m_1$ bzw. $l_2$, $m_2$ die $\xi$\nobreakdash-, $\eta$-Koordinaten für $A$ bzw. $B$, also jedenfalls ganze Zahlen sind; dabei haben wir für den Punkt $A$ offenbar $l_1 > 0$, $m_1 = 0$, ferner für den Punkt $\bar{B}$, in welchem $OB$ die Strecke $\Beta\Epsilon$ trifft, $\xi = l_2/m_2 \geq 0$ und $< 1$, $\eta = 1$, und hieraus erhellt weiter noch: $0 \leq l_2 < m_2$. Der Zusammenhang zwischen den Variabeln $x, y$ einerseits und $X$, $Y$ andererseits wird nun durch die Gleichungen
\[\begin{aligned} x &= p_1 X + p_2 Y, \\ y &= q_1 X + q_2 Y \end{aligned}\]
vermittelt und so haben wir mit Rücksicht auf \FR{3-51}{(51)}, \FR{3-52}{(52)}:
\FA{3-53}\[\begin{vmatrix} p_1, & p_2 \\ q_1, & q_2 \end{vmatrix} = \begin{vmatrix} a_1, & a_2 \\ b_1, & b_2 \end{vmatrix} \cdot \begin{vmatrix} l_1, & l_2 \\ 0, & m_2 \end{vmatrix}, \tag{53}\]
wobei
\FA{3-54}\[0 < l_1, \quad 0 \leq l_2 < m_2 \tag{54}\]
ist.

Den hier beschriebenen Prozeß zur Bestimmung eines Grundparallelogramms $O\Alpha\Epsilon\Beta$ für das Gitter in $x, y$ aus dem Grundparallelogramm $OAEB$ eines im erstgenannten enthaltenen Gitters der $X$, $Y$ wollen wir als die \emph{Adaption} des ersteren Gitters in bezug auf das darin enthaltene Gitter mit $OAEB$ als Grundparallelogramm bezeichnen. Das Ergebnis dieses Prozesses läßt sich auch, des geometrischen Gewandes entkleidet, in dem folgenden Satze aussprechen:

\AtKey{\Here-th-t-XIX}XIX. \emph{Jede ganzzahlige binäre lineare Substitution mit nicht verschwindender Determinante läßt sich aus zwei ebensolchen Substitutionen zusammensetzen, deren erstere eine Determinante $\pm 1$ hat und deren letztere in der Hauptdiagonale lauter positive Koeffizienten, unterhalb derselben die Null, oberhalb eine nicht negative Zahl aufweist, wobei die letztgenannte kleiner ist als die darunter stehende Zahl der Hauptdiagonale.}

Eine ganz analoge Überlegung läßt sich nun auch für dreidimensionale Gitter durchführen.

Wir fassen, zu den in \Go{\Here-39}{§ 13} eingeführten Bezeichnungen zurückkehrend, in dem durch \FR{3-46}{(46)} definierten Grundparallelepiped $G$ mit $OA$, $OB$, $OC$ als Kanten die Seitenebene $OAB$ ins Auge, bestimmen in dieser Ebene die Gitterpunkte $\Alpha$, $\Beta$ und das Parallelogramm $O\Alpha\Epsilon\Beta$ genau nach der soeben für den Fall eines zweidimensionalen Gitters \Pg{93}auseinandergesetzten Methode, stellen sodann in der genannten Ebene unter Zugrundelegung von $O\Alpha\Epsilon\Beta$ als Grundparallelogramm ein Gitter mit den Koordinaten $\xi, \eta$ her, welches genau aus allen der besagten Ebene angehörigen Gitterpunkten $(x, y, z)$ bestehen wird, und teilen dasselbe nach einem Netz von solchen Parallelogrammen ab, die dem Parallelogramm $O\Alpha\Epsilon\Beta$ homolog sind (\Go{\Here-fig-59}{Fig. 59}); dabei rechnen wir das Parallelogramm $O\Alpha\Epsilon\Beta$, gemäß den Ungleichungen $0 \leq \xi < 1$, $0 \leq \eta < 1$, mit Ausschluß der ganzen Seiten $\Alpha\Epsilon$, $\Beta\Epsilon$ und entsprechend auch jedes homologe Parallelogramm. Nun suchen wir im betrachteten Parallelepiped, jetzt unter Einschluß der nach \FR{3-46}{(46)} bisher ausgenommenen Grenzen, einen Gitterpunkt in $x, y, z$, etwa $\Gamma^*$, auf, welcher außerhalb der Ebene $OAB$ und dabei möglichst nahe an derselben liegt, und legen durch ihn eine Ebene parallel zu $OAB$. Durch diejenige Parallelverschiebung der Ebene $OAB$ in die durch $\Gamma^*$ gelegte Ebene, durch welche $O$ in $\Gamma^*$ übergeht, erhalten wir aus dem Netze in der Ebene $OAB$ ein Netz von Parallelogrammen in der durch $\Gamma^*$ gelegten Ebene, welches uns in seinen Kreuzungspunkten alle in dieser Ebene existierenden Gitterpunkte $(x, y, z)$ kenntlich macht.
\Figs{\Fig{59}{Zwei parallele Ebenen mit Parallelogrammnetzen in schräger Ansicht. In der unteren liegen $O$, auf der Achse $X, \xi$ nach rechts die Punkte $\Alpha$ und $A$, auf der Achse $\eta$ der Punkt $\Beta$ und auf der Achse $Y$ die Punkte $\Epsilon$ und $B$. Von $O$ aus steigen die Achse $\zeta$, die die obere Ebene in $\Gamma$ trifft, und die Achse $Z$ mit den Punkten $\bar{C}$ in der oberen Ebene und $C$ weiter oben auf; in der oberen Ebene ist rechts hinten auch $\Gamma^*$ bezeichnet. Drei Strecken parallel zur $\zeta$-Achse führen von $\Alpha$, $\Beta$ und $\Epsilon$ zu Netzpunkten der oberen Ebene.}}

Unter den letztgenannten Parallelogrammen suchen wir nun dasjenige eindeutig bestimmte auf, welches den Schnittpunkt $\bar{C}$ der Ebene dieser Parallelogramme mit der Geraden $OC$ in sich, d. h. in seinen wie oben definierten Bereich aufnimmt. Es sei dann $\Gamma$ die zu $O$ homologe Ecke in diesem Parallelogramm; und nun haben wir in dem Parallelepiped mit den Kanten $O\Alpha$, $O\Beta$, $O\Gamma$ ein Grundparallelepiped für das Gitter in $x, y, z$: denn außer den Ecken, die Gitterpunkte sind, kann dasselbe keinen weiteren Gitterpunkt enthalten, da eine entgegengesetzte Annahme offenbar der Art, in welcher die Wahl der Punkte $\Alpha, \Beta, \Gamma$ getroffen wurde, widersprechen würde.

Nun führen wir neue, dem Fundamentaltetraeder $O\Alpha\Beta\Gamma$ entsprechende Koordinaten $\xi, \eta, \zeta$ ein. Sind $a_1, b_1, c_1$; $a_2, b_2, c_2$; $a_3, b_3, c_3$ bzw. die $x$\nobreakdash-, $y$\nobreakdash-, $z$-Koordinaten der drei Punkte $\Alpha, \Beta, \Gamma$, dann drücken die Gleichungen
\FA{3-55}\[\begin{aligned} x &= a_1 \xi + a_2 \eta + a_3 \zeta, \\ y &= b_1 \xi + b_2 \eta + b_3 \zeta, \\ z &= c_1 \xi + c_2 \eta + c_3 \zeta, \end{aligned} \tag{55}\]
\Pg{94}wobei
\[\begin{vmatrix} a_1, & a_2, & a_3 \\ b_1, & b_2, & b_3 \\ c_1, & c_2, & c_3 \end{vmatrix} = \pm 1\]
ist, den Zusammenhang der Koordinaten $\xi, \eta, \zeta$ mit jenen $x, y, z$ aus. Mit den $X$\nobreakdash-, $Y$\nobreakdash-, $Z$-Koordinaten dagegen, welche durch das Fundamentaltetraeder $OABC$ bestimmt waren, möge das Koordinatensystem $\xi, \eta, \zeta$ durch die Gleichungen
\FA{3-56}\[\begin{aligned} \xi &= l_1 X + l_2 Y + l_3 Z, \\ \eta &= m_1 X + m_2 Y + m_3 Z, \\ \zeta &= n_1 X + n_2 Y + n_3 Z \end{aligned} \tag{56}\]
verbunden sein, wobei $l_1, m_1, \cdots, n_3$ notwendig ganze Zahlen sind. Da hier die Ebene $\zeta = 0$ mit der Ebene $Z = 0$ identisch ist, haben wir
\[n_1 = 0, \quad n_2 = 0;\]
für jeden Punkt dieser Ebene gelten die Gleichungen
\[\begin{aligned} \xi &= l_1 X + l_2 Y, \\ \eta &= m_1 X + m_2 Y \end{aligned}\]
und es ist dabei ganz analog, wie in \FR{3-52}{(52)}:
\[m_1 = 0, \quad 0 < l_1, \quad 0 \leq l_2 < m_2;\]
ferner gilt für $\bar{C}$ wegen $O\bar{C}/OC = 1/n_3$:
\[\xi = \frac{l_3}{n_3}, \quad \eta = \frac{m_3}{n_3}, \quad \zeta = 1,\]
und infolgedessen muß mit Rücksicht auf die Lage von $\bar{C}$ in dem oben besprochenen, zu $O\Alpha\Epsilon\Beta$ homologen Parallelogramm
\[0 \leq l_3 < n_3, \quad 0 \leq m_3 < n_3\]
sein. Nun können wir die Substitution \FR{3-43}{(43)}, welche den Zusammenhang zwischen den Koordinaten $x, y, z$ und $X, Y, Z$ ausdrückt, als aus den Substitutionen \FR{3-55}{(55)} und \FR{3-56}{(56)} zusammengesetzt auffassen und haben demnach:
\FA{3-57}\[\begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix} = \begin{vmatrix} a_1, & a_2, & a_3 \\ b_1, & b_2, & b_3 \\ c_1, & c_2, & c_3 \end{vmatrix} \cdot \begin{vmatrix} l_1, & l_2, & l_3 \\ 0, & m_2, & m_3 \\ 0, & 0, & n_3 \end{vmatrix}, \tag{57}\]
worin also sämtliche Koeffizienten ganze Zahlen sind und dabei
\FA{3-58}\[0 < l_1; \quad 0 \leq l_2 < m_2; \quad 0 \leq l_3 < n_3, \quad 0 \leq m_3 < n_3 \tag{58}\]
ist.

Analog, wie im Falle eines zweidimensionalen Gitters, wollen wir die Einführung der speziellen Gitterkoordinaten $\xi, \eta, \zeta$ für das Gitter \Pg{95}in $x, y, z$ mit Rücksicht auf das darin enthaltene Gitter in $X, Y, Z$ als die \emph{Adaption} des ersteren Gitters in bezug auf dieses darin enthaltene Gitter bezeichnen.

Und wieder läßt sich das Ergebnis unserer Betrachtung nach Abstreifung des geometrischen Gewandes im folgenden, zu jenem \Go{\Here-th-t-XIX}{XIX} ganz analogen Satze aussprechen:

\AtKey{\Here-th-t-XIXp}XIX$'$. \emph{Jede ganzzahlige lineare ternäre Substitution mit nicht verschwindender Determinante läßt sich aus zwei ebensolchen Substitutionen zusammensetzen, deren erstere eine Determinante $\pm 1$ hat und deren letztere in der Hauptdiagonale lauter positive Koeffizienten, unterhalb derselben lauter Nullen, oberhalb lauter nicht negative Zahlen aufweist, wobei jede der letztgenannten kleiner ist als die in der nämlichen Vertikalreihe stehende Zahl der Hauptdiagonale.}

\setcounter{footnote}{0}\PaperStart{41}{§ 15. Dreifache Stufen}
\SecTitle{§~15.}{Dreifache Stufen.}

Indem wir nun zum Problem der dichtesten gitterförmigen Lagerung von vorgegebenen kongruenten konvexen Körpern im Raume zurückkehren, werden wir zunächst beweisen, daß die dichteste Lagerung nur dann eintreten kann, wenn jeder einzelne der Körper, jede \emph{Stufe}, wie wir wieder sagen wollen, nicht bloß an eine, sondern an \emph{drei} verschiedene Stufen anstößt, und zwar derart, daß ihr Mittelpunkt nicht mit den drei Mittelpunkten dieser anstoßenden Stufen zusammen in einer Ebene liegt.

Um dies zu zeigen, denken wir uns im Gitter der $x, y, z$ um den Nullpunkt $O$ als Mittelpunkt einen $M$-Körper gegeben, dessen Begrenzung bloß ein Paar von Gitterpunkten, $A, A'$, enthalte, und greifen von den außerhalb dieses Körpers befindlichen Gitterpunkten beliebige zwei, $B, C$, die mit $OA$ nicht in einer Ebene liegen, heraus. Wir adaptieren sodann das gegebene Gitter in bezug auf das darin enthaltene aus $OABC$ als Fundamentaltetraeder hervorgehende Gitter und gewinnen dadurch ein solches Fundamentaltetraeder $O\Alpha\Beta\Gamma$ für das gegebene Gitter (\Go{\Here-fig-60}{Fig. 60}), wobei offenbar $\Alpha$ mit $A$ zusammenfällt; und nun können wir das Zahlengitter der \Pg{96}$x, y, z$ durch eine geeignete unimodulare Substitution derart transformieren, daß das neue Gitter das Parallelepiped mit den Kanten $O\Alpha$, $O\Beta$, $O\Gamma$ zum Grundparallelepiped erhält. Wir verringern sodann das Volumen dieses letzteren Parallelepipeds kontinuierlich, indem wir $\Beta$ auf $O\Beta$ und $\Gamma$ auf $O\Gamma$ gegen $O$ hin verschieben und dementsprechend das ganze Gitter so stetig verändern, daß es nie aufhört, ein parallelepipedisches System von Gitterpunkten zu bilden. Dies soll solange von statten gehen, bis neue Gitterpunkte in die Begrenzung des $M$-Körpers eingetreten sind, was nach dem Satze \Go{\Here-th-t-X}{X} (\Go{\Here-p-60}{S. 60}) äußerstenfalls in dem Augenblicke erfolgen muß, wo das Volumen des Grundparallelepipeds zu einem Achtel von jenem des $M$-Körpers zusammengeschrumpft ist.
\Figs{\Fig{60}{Ein konvexer Körper mit dem Mittelpunkt $O$, durch den eine punktierte Strecke vom Randpunkt $A'$ links zum Randpunkt $A = \Alpha$ rechts geht. Von $O$ gehen drei Kanten eines Parallelepipeds nach $\Alpha$, $\Beta$ und $\Gamma$ aus; $\Beta$ und $\Gamma$ liegen außerhalb des Körpers, auf dessen Oberfläche drei Bogen die Kanten verbinden. Parallel zu der Seitenfläche durch $\Beta$, die $O$ nicht enthält, ist etwas näher an $O$ ein zweites, teils gestricheltes, teils punktiertes Parallelogramm gezeichnet; verdeckte Linien sind punktiert.}}

Nunmehr befinden sich auf der Begrenzung des $M$-Körpers mindestens zwei mit $O$ nicht in einer Geraden liegende Gitterpunkte, die wir wiederum mit $A, B$ bezeichnen wollen, während die dazu in bezug auf $O$ bzw. symmetrischen Punkte $A', B'$ heißen mögen. Liegen nicht mehr als diese vier Gitterpunkte auf der Oberfläche des $M$-Körpers oder gibt es dort neben diesen bloß noch solche Gitterpunkte, die in der Ebene dieser vier liegen, so nehmen wir irgend einen außerhalb des $M$-Körpers und nicht in der Ebene $OAB$ gelegenen Gitterpunkt hinzu und gewinnen aus dem Tetraeder $OABC$ wieder durch den Prozeß der Adaption ein solches Fundamentaltetraeder $O\Alpha\Beta\Gamma$ für das gegebene Gitter (\Go{\Here-fig-61}{Fig. 61}), wobei die Ebene $O\Alpha\Beta$ sich offenbar mit der Ebene $OAB$ decken wird; hierauf verkleinern wir allmählich das Volumen von $O\Alpha\Beta\Gamma$, indem wir $\Gamma$ auf $O\Gamma$ gegen $O$ fortschreiten lassen unter gleichzeitiger entsprechender stetiger Variierung des Gitters, was wiederum so lange geschehen soll, bis neue Gitterpunkte auf die Begrenzung des $M$-Körpers fallen. Diese neu hinzutretenden Gitterpunkte werden sicher nicht in der Ebene $OAB$ liegen; denn das zweidimensionale Gitter in dieser Ebene, welches mit den Gitterpunkten $O, A, B$ festliegt, hat sich bei der diesmal vorgenommenen Änderung des ganzen dreidimensionalen Gitters offenbar garnicht geändert.
\Figs{\Fig{61}{Ein konvexer Körper mit dem Mittelpunkt $O$ und den Randpunkten $\Alpha$ und $\Beta$, dazu ein Parallelepiped mit den von $O$ ausgehenden Kanten nach $\Alpha$, $\Beta$ und $\Gamma$. $\Gamma$ liegt außerhalb des Körpers, auf dessen Oberfläche drei Bogen die drei Kanten verbinden. Parallel zu der Seitenfläche durch $\Gamma$, die $O$ nicht enthält, ist etwas näher an $O$ ein zweites, teils gestricheltes, teils punktiertes Parallelogramm gezeichnet; verdeckte Linien sind punktiert.}}

Jetzt leuchtet es ein, daß der gegebene $M$-Körper, wenn ihm eine \emph{dichteste} Lagerung der zugehörigen homolog angeordneten $M/2$-Körper entsprechen soll, wenigstens drei Paar gegenüberliegender, nicht insgesamt in einer Ebene gelegener Gitterpunkte enthalten muß: denn sonst könnten wir eben durch eine entsprechende Änderung des Gitters das Volumen des Grundparallelepipeds dieses Gitters verkleinern. \Pg{97}Jeder der $M/2$-Körper stößt alsdann an mindestens drei solche Nachbarstufen, mit deren Mittelpunkten sein eigener Mittelpunkt nicht zusammen in einer Ebene liegt. Stufen von diesem Verhalten wollen wir \emph{dreifache Stufen} nennen; die Untersuchung derselben ist nicht nur für die weitere Behandlung des Problems der dichtesten Lagerung homologer Körper, sondern auch für gewisse Anwendungen auf die Theorie der algebraischen Zahlen von Bedeutung.

\setcounter{footnote}{0}\PaperStart{42}{§ 16. Gitteroktaeder}
\SecTitle{§~16.}{\Example{27}Gitteroktaeder.}

Auf der Begrenzung eines um $O$ als Mittelpunkt gegebenen $M$-Körpers mögen sich nun sechs Gitterpunkte befinden, angeordnet zu je zwei bezüglich $O$ symmetrischen Punkten, $A, A'$; $B, B'$; $C, C'$, und dabei nicht sämtlich in einer Ebene gelegen. Diese sechs Gitterpunkte bestimmen als Ecken ein Oktaeder, welches, da wir den $M$-Körper als konvex voraussetzen, in demselben ganz enthalten sein wird, also, wie dieser, im Inneren außer dem Nullpunkte keinen weiteren Gitterpunkt enthalten wird. Auf der Begrenzung aber kann dieses Oktaeder neben den Ecken möglicherweise noch weitere Gitterpunkte aufweisen. Ist $D$ ein solcher und liegt er z. B. auf der Seitenfläche $ABC$ des Oktaeders, dabei etwa außerhalb der Kante $AB$, so erhalten wir in $AA'BB'DD'$, wobei $D'$ der zu $D$ bezüglich $O$ symmetrische Punkt ist, ein Oktaeder, dessen Ecken ebenfalls Gitterpunkte auf der Begrenzung des $M$-Körpers sind und dessen Volumen kleiner ist als dasjenige von $AA'BB'CC'$ (\Go{\Here-fig-62}{Fig. 62}).
\Figs{\Fig{62}{Ein Oktaeder mit den Ecken $C$ oben, $C'$ unten, $A$ und $B$ vorn, $A'$ und $B'$ hinten und dem Mittelpunkt $O$, durch den die Diagonalen $AA'$, $BB'$ und $CC'$ gehen. Der Punkt $D$ dicht unter $C$ ist gestrichelt mit $A$ und $B$ und punktiert mit $A'$ und $B'$ verbunden, sein Gegenpunkt $D'$ im unteren Teil punktiert mit denselben vier Ecken; der Punkt $E$ unterhalb von $AB$ ist durch ausgezogene Linien mit $A$ und $B$ verbunden. Die sichtbaren Kanten sind ausgezogen.}}

Wenn wir nun unter allen möglichen Oktaedern, die sich aus je drei Paaren diametral gegenüberliegender Gitterpunkte auf der Begrenzung des $M$-Körpers bilden lassen und deren es gewiß nur eine endliche Anzahl gibt, ein solches wählen, welches ein möglichst kleines Volumen hat, so ist hiernach klar, daß die Begrenzung eines solchen Oktaeders außer den Ecken gewiß keine weiteren Gitterpunkte enthalten wird.

Ein Oktaeder, welches den Nullpunkt zum Mittelpunkt und lauter Gitterpunkte zu Ecken hat, außer diesen aber keine weiteren Gitterpunkte enthält, wollen wir ein \emph{Gitteroktaeder} nennen. Es gibt also immer wenigstens \emph{ein} Gitteroktaeder, dessen Ecken auf der Begrenzung des betrachteten $M$-Körpers liegen.

Es sei nun $AA'BB'CC'$ irgend ein Gitteroktaeder im Gitter der \Pg{98}$x, y, z$. Indem wir zu $OABC$ als Fundamentaltetraeder Koordinaten $X, Y, Z$ einführen, so daß in $X, Y, Z$
\FA{3-59}\[A = (1, 0, 0), \quad B = (0, 1, 0), \quad C = (0, 0, 1) \tag{59}\]
wird, können wir den Bereich des besagten Gitteroktaeders durch die Ungleichung
\FA{3-60}\[|X| + |Y| + |Z| \leq 1 \tag{60}\]
definieren. Wir wollen nun nachsehen, wie man von diesem Gitteroktaeder resp. dem Gitter in $X, Y, Z$ ausgehend, das ganze Gitter in $x, y, z$ herstellen kann. Zu dem Behufe leiten wir aus dem Tetraeder $OABC$ auf die in \Go{\Here-40}{§ 14} beschriebene Art ein Fundamentaltetraeder $O\Alpha\Beta\Gamma$ für das Gitter in $x, y, z$ her; dabei haben wir für die Punkte $\Alpha, \Beta$ direkt bzw. $A, B$ zu nehmen, denn das aus den letzteren hervorgehende Parallelogramm $OAEB$ (\Go{\Here-fig-62}{Fig. 62}) kann, da das Dreieck $AEB$ hier im Gitter mit dem Dreieck $B'OA'$ homolog ist, außer seinen Ecken keine weiteren Gitterpunkte aufweisen. Zu dem Fundamentaltetraeder $O\Alpha\Beta\Gamma$ mögen nun die Koordinaten $\xi, \eta, \zeta$ gehören, wobei also das Gitter in $\xi, \eta, \zeta$ mit dem Gitter in $x, y, z$ übereinstimmt; ferner seien $l, m, n$ die $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-Koordinaten des Punktes $C$, also nach \Go{\Here-40}{§ 14} gewisse ganze Zahlen, für die die Ungleichungen
\FA{3-61}\[0 \leq l < n, \quad 0 \leq m < n \tag{61}\]
bestehen; dann haben die Transformationsgleichungen, welche die Koordinatensysteme der $\xi, \eta, \zeta$ und der $X, Y, Z$ miteinander verbinden, die Form:
\FA{3-62}\[\begin{array}{lllr} \xi = & X & & + \; lZ, \\ \eta = & & Y & + \; mZ, \\ \zeta = & & & nZ \phantom{,} \end{array} \tag{62}\]
und ist sonach das Oktaeder $AA'BB'CC'$ in den $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-Koordinaten mit Rücksicht auf \FR{3-60}{(60)} durch die Ungleichung
\FA{3-63}\[\left|\xi - \frac{l}{n}\zeta\right| + \left|\eta - \frac{m}{n}\zeta\right| + \left|\frac{\zeta}{n}\right| \leq 1 \tag{63}\]
gegeben.

Es fragt sich noch, wie die Koeffizienten $l, m, n$ weiter beschaffen sein müssen, damit $AA'BB'CC'$ ein Gitteroktaeder sei, d. h. also die Ungleichung \FR{3-63}{(63)} außer den Lösungen
\FA{3-64}\[(\xi, \eta, \zeta) = (0, 0, 0), \; (\pm 1, 0, 0), \; (0, \pm 1, 0), \; (l, m, n), \; (-l, -m, -n) \tag{64}\]
keine weiteren ganzzahligen Lösungen zulasse.

Es werden hierbei mehrere Fälle zu unterscheiden sein.

Ist zunächst $n = 1$, so haben wir nach \FR{3-61}{(61)}: $l = 0$, $m = 0$, also $\xi = X$, $\eta = Y$, $\zeta = Z$, und es ist offenbar $AA'BB'CC'$ ein Gitteroktaeder.

Ist $n > 1$ und eine ungerade Zahl, etwa $= 2t + 1 \geq 3$, dann muß wegen \FR{3-61}{(61)} jedenfalls \Pg{99}
\[0 \leq l \leq 2t, \quad 0 \leq m \leq 2t\]
sein. Wir setzen in \FR{3-63}{(63)} für $\zeta$ den Wert $1$ ein, ferner für $\xi$ den Wert $0$ oder $1$, je nachdem $l \leq t$ oder $\geq t + 1$ ist, ähnlich für $\eta$ den Wert $0$ oder $1$, je nachdem $m \leq t$ oder $\geq t + 1$ ist; in jedem dieser Fälle wird alsdann
\[\left|\xi - \frac{l}{2t+1}\zeta\right| \leq \frac{t}{2t+1}, \quad \left|\eta - \frac{m}{2t+1}\zeta\right| \leq \frac{t}{2t+1}, \quad \left|\frac{\zeta}{2t+1}\right| = \frac{1}{2t+1}\]
und also die Ungleichung \FR{3-63}{(63)} erfüllt sein. Demnach hätten wir diesmal in unserem Oktaeder einen Gitterpunkt mit den Koordinaten
\[\xi = 0 \text{ oder } 1, \quad \eta = 0 \text{ oder } 1, \quad \zeta = 1,\]
welcher mit keinem der Gitterpunkte \FR{3-64}{(64)} zusammenfällt, --- also wäre $AA'BB'CC'$ kein Gitteroktaeder.

Ist endlich $n$ eine gerade Zahl, $= 2t \geq 2$, so muß jedenfalls
\[0 \leq l \leq 2t - 1, \quad 0 \leq m \leq 2t - 1\]
sein. Wir setzen nun in \FR{3-63}{(63)} $\zeta = 1$, ferner $\xi = 0$ oder $= 1$, je nachdem $l \leq t$ oder $> t$ ist, und $\eta = 0$ oder $= 1$, je nachdem $m \leq t$ oder $> t$ ist. Dann wird in allen diesen Fällen, bloß mit Ausnahme des Falles $l = m = t$,
\[\left|\xi - \frac{l}{2t}\zeta\right| + \left|\eta - \frac{m}{2t}\zeta\right| + \left|\frac{\xi}{2t}\right|\Sic{12} \leq \frac{t-1}{2t} + \frac{t}{2t} + \frac{1}{2t} = 1\]
und also erhalten wir jedesmal in dem entsprechenden der Punkte
\[\xi = 0, 1, \quad \eta = 0, 1, \quad \zeta = 1\]
einen im Oktaeder $AA'BB'CC'$ befindlichen, doch mit keinem der Punkte \FR{3-64}{(64)} identischen Gitterpunkt, woraus wiederum folgen würde, daß $AA'BB'CC'$ kein Gitteroktaeder ist. In dem ausgenommenen Falle $l = m = t$ dagegen nimmt die Ungleichung \FR{3-63}{(63)} die Form
\[\left|\xi - \frac{1}{2}\zeta\right| + \left|\eta - \frac{1}{2}\zeta\right| + \left|\frac{\zeta}{2t}\right| \leq 1\]
an; alsdann liegt in $\xi = 1$, $\eta = 1$, $\zeta = 2$ wieder eine ganzzahlige Lösung derselben vor und ist diese Lösung von den Lösungen \FR{3-64}{(64)} verschieden, es sei denn, daß $t = 1$, also $l = 1$, $m = 1$, $n = 2$ ist, in welch letzterem Falle die Lösungen \FR{3-64}{(64)} die einzigen ganzzahligen Lösungen der Ungleichung \FR{3-63}{(63)} sind.

Wir gelangen somit zu dem Ergebnis, daß der Zusammenhang zwischen dem Gitter in $\xi, \eta, \zeta$ und dem zu dem Gitteroktaeder $AA'BB'CC'$ (d. h. zum Fundamentaltetraeder $OABC$) gehörigen Gitter in $X, Y, Z$ notwendig entweder durch die Gleichungen
\FA{3-65}\[\xi = X, \quad \eta = Y, \quad \zeta = Z, \tag{65}\]
oder durch die Gleichungen \Pg{100}
\FA{3-66}\[\xi = X + Z, \quad \eta = Y + Z, \quad \zeta = 2Z \tag{66}\]
gegeben sein muß. Im ersteren Falle wollen wir das besagte Gitteroktaeder als ein \emph{Gitteroktaeder erster Art}, im anderen Falle als ein solches \emph{zweiter Art} bezeichnen.

Wir sehen, daß im Falle eines Gitteroktaeders erster Art das Gitter in $X, Y, Z$ mit dem Gitter in $\xi, \eta, \zeta$ vollkommen übereinstimmt; aus den Eckpunkten $A, B, C$ des Oktaeders in Verbindung mit dem Nullpunkte $O$ läßt sich dann in der üblichen Weise das vollständige ursprüngliche Gitter ableiten. Im Falle eines Gitteroktaeders zweiter Art aber liegen Gitterpunkte $(\xi, \eta, \zeta)$ nicht nur in den Gitterpunkten $(X, Y, Z)$ vor, sondern, wegen
\[X = \xi - \frac{\zeta}{2}, \quad Y = \eta - \frac{\zeta}{2}, \quad Z = \frac{\zeta}{2},\]
außerdem noch in allen denjenigen Punkten, deren $X$\nobreakdash-, $Y$\nobreakdash-, $Z$-Koordinaten sämtlich ungerade Vielfache von $\frac{1}{2}$ sind; alsdann gibt das zu dem Gitteroktaeder gehörige Gitter $(X, Y, Z)$ nicht das ganze ursprüngliche Gitter wieder, sondern man muß, um dieses ursprüngliche Gitter zu erhalten, zu dem Gitter in $X, Y, Z$ noch dasjenige Gitter hinzunehmen, welches aus diesem durch eine Translation hervorgeht, die den Nullpunkt in den Punkt $(X, Y, Z) = (\frac{1}{2}, \frac{1}{2}, \frac{1}{2})$, d. i. in den Mittelpunkt des Grundparallelepipeds in $X, Y, Z$, überführt.

Sind $x_1, y_1, z_1$; $x_2, y_2, z_2$; $x_3, y_3, z_3$ die Koordinaten von drei mit dem Nullpunkte nicht in einer Ebene gelegenen Eckpunkten eines Gitteroktaeders, welches um den Nullpunkt des $x$\nobreakdash-, $y$\nobreakdash-, $z$-Gitters als Mittelpunkt gegeben ist, so besteht für den Betrag der Determinante
\[\begin{vmatrix} x_1, & x_2, & x_3 \\ y_1, & y_2, & y_3 \\ z_1, & z_2, & z_3 \end{vmatrix},\]
von welchem vier Drittel offenbar das Volumen des Gitteroktaeders bedeuten, auf Grund der oben erzielten Herleitung des $X$\nobreakdash-, $Y$\nobreakdash-, $Z$-Gitters aus dem $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$- und dem $x$\nobreakdash-, $y$\nobreakdash-, $z$-Gitter (vgl. \FR{3-65}{(65)} bzw. \FR{3-66}{(66)}), der Wert $1$ im Falle eines Gitteroktaeders erster Art, dagegen der Wert
\[\begin{vmatrix} 1, & 0, & 1 \\ 0, & 1, & 1 \\ 0, & 0, & 2 \end{vmatrix} = 2\]
im Falle eines Gitteroktaeders zweiter Art, und überdies sind im letzteren Falle die drei Verbindungen
\[x_1 + x_2 + x_3, \quad y_1 + y_2 + y_3, \quad z_1 + z_2 + z_3\]
sämtlich gerade Zahlen. Diese Umstände werden uns in der Folge häufig als Kriterium zur Erkennung der Art eines Gitteroktaeders dienen.

\Pg{101}Die zwei Arten von Gitteroktaedern werden bei der analytischen Behandlung des Problems der dichtesten Lagerung von homologen Körpern im Raume zu unterscheiden sein. Wir sind nun bereits in der Lage, dieses Problem analytisch zu formulieren, und dazu wollen wir jetzt übergehen.

\setcounter{footnote}{0}\PaperStart{43}{§ 17. Analytische Formulierung der Bedingungen für eine dichteste gitterförmige Lagerung kongruenter Körper im Raume}
\SecTitle{§~17.}{Analytische Formulierung der Bedingungen für eine dichteste gitterförmige Lagerung kongruenter Körper im Raume.}

Es seien, wie zu Beginn des \Go{\Here-42}{§ 16}, $A$, $A'$, $B$, $B'$, $C$, $C'$ die Ecken eines in einem gegebenen $M$-Körper $K$ enthaltenen Gitteroktaeders. Wir führen zu $OABC$ als Fundamentaltetraeder die Koordinaten $X$, $Y$, $Z$ ein, so daß in denselben
\[A = (1, 0, 0), \quad B = (0, 1, 0), \quad C = (0, 0, 1)\]
wird, und beziehen auf diese Koordinaten den gegebenen $M$-Körper; der Bereich des letzteren wird dann, nach der Bemerkung am Schlusse von \Go{\Here-38}{§ 12}, durch eine Ungleichung
\FA{3-67}\[F(X, Y, Z) \leq 1 \tag{67}\]
bestimmt sein, worin $F(X, Y, Z)$ eine Funktion von $X$, $Y$, $Z$ ist, welche den Funktionalgleichungen
\FA{3-68}\[F(0, 0, 0) = 0, \quad F(tX, tY, tZ) = tF(X, Y, Z) \quad \text{für} \quad t > 0, \tag{68}\]
\FA{3-69}\[F(-X, -Y, -Z) = F(X, Y, Z) \tag{69}\]
und dazu der Funktionalungleichung
\FA{3-70}\[F(X_1, Y_1, Z_1) + F(X_2, Y_2, Z_2) \geq F(X_1 + X_2, Y_1 + Y_2, Z_1 + Z_2) \tag{70}\]
genügt. Zugleich ist mit Rücksicht darauf, daß $A$, $B$, $C$ auf der Begrenzung von $K$ liegen,
\FA{3-71}\[F(1, 0, 0) = 1, \quad F(0, 1, 0) = 1, \quad F(0, 0, 1) = 1. \tag{71}\]
Der Umstand nun, daß im Inneren von $K$ kein vom Nullpunkte verschiedener Gitterpunkt enthalten sein soll, erfordert für die Funktion $F$ das Bestehen noch folgender weiterer Einschränkungen: falls das eingangs genannte Gitteroktaeder von erster Art ist, muß für jedes ganzzahlige, von $(0, 0, 0)$ verschiedene Wertesystem $(l, m, n)$ die Ungleichung
\FA{3-72}\[F(l, m, n) \geq 1 \tag{72}\]
statthaben; im Falle eines Gitteroktaeders zweiter Art hingegen müssen zunächst wieder diese Ungleichungen \FR{3-72}{(72)} statthaben und muß außerdem noch für jedes \emph{beliebige} ganzzahlige Wertesystem $(l, m, n)$ die Ungleichung
\FA{3-73}\[F(l + \frac{1}{2}, m + \frac{1}{2}, n + \frac{1}{2}) \geq 1 \tag{73}\]
\Pg{102}bestehen. Durch die drei Gleichungen \FR{3-71}{(71)} und die unendlich vielen Ungleichungen \FR{3-72}{(72)} resp. \FR{3-72}{(72)} und \FR{3-73}{(73)} wird die Forderung, daß der Körper \FR{3-67}{(67)} ein $M$-Körper sei, völlig erschöpft.

\emph{Nun lassen sich die unendlich vielen Ungleichungen \FR{3-72}{(72)} resp. \FR{3-72}{(72)} und \FR{3-73}{(73)} mit Rücksicht auf das Bestehen der Gleichungen \FR{3-71}{(71)} auf eine endliche Anzahl gewisser unter ihnen zurückführen.}

\emph{Es \Example{53}reduzieren sich nämlich zunächst im Fall eines Gitteroktaeders erster Art die Ungleichungen \FR{3-72}{(72)} auf die folgenden:}
\FA{3-74}\[F(\pm 1, \pm 1, 0) \geq 1, \quad F(\pm 1, 0, \pm 1) \geq 1, \quad F(0, \pm 1, \pm 1) \geq 1, \tag{74}\]
\FA{3-75}\[F(\pm 1, \pm 1, \pm 1) \geq 1, \tag{75}\]
\FA{3-76}\[F(\pm 1, \pm 1, \pm 2) \geq 1, \quad F(\pm 1, \pm 2, \pm 1) \geq 1, \quad F(\pm 2, \pm 1, \pm 1) \geq 1; \tag{76}\]
\emph{sind diese neben den Gleichungen \FR{3-71}{(71)} erfüllt, dann gilt die Ungleichung \FR{3-72}{(72)} für jedes beliebige ganzzahlige, von $(0, 0, 0)$ verschiedene Wertesystem $(l, m, n)$.}

In der Tat: angenommen, es wäre trotz des Bestehens der Gleichungen \FR{3-71}{(71)} und der Ungleichungen \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} für irgend einen Gitterpunkt $D$, $(X = l, Y = m, Z = n)$, der von den in \FR{3-71}{(71)}, \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} genannten und von dem Nullpunkte $O$ verschieden ist,
\FA{3-77}\[F(l, m, n) < 1; \tag{77}\]
wir können dabei ohne wesentliche Beschränkung
\[0 \leq l \leq m \leq n\]
annehmen und es ist dann jedenfalls $n \geq 2$ und $(l, m, n)$ von $(1, 1, 2)$ verschieden. Wir betrachten nun das Oktaeder $AA'BB'DD'$, wobei $D'$ den zu $D$ bezüglich $O$ symmetrischen Punkt bedeute; der Bereich desselben ist (vgl. \Go{\Here-42}{§ 16}) durch die Ungleichung
\FA{3-78}\[\left| X - \frac{l}{n} Z \right| + \left| Y - \frac{m}{n} Z \right| + \left| \frac{Z}{n} \right| \leq 1 \tag{78}\]
gegeben. Durch dieselben Erwägungen, die oben an \FR{3-63}{(63)} angeknüpft wurden, erkennen wir, nach den hier über $l$, $m$, $n$ gemachten Voraussetzungen, daß die Ungleichung \FR{3-78}{(78)} stets durch wenigstens eines der Wertesysteme
\[(X, Y, Z) = (0, 0, 1), \; (0, 1, 1), \; (1, 1, 1), \; (1, 1, 2)\]
befriedigt wird; der durch dieses betreffende Wertesystem gegebene Gitterpunkt, etwa $E = (X_0, Y_0, Z_0)$, liegt somit im Oktaeder $AA'BB'DD'$, und zwar jedenfalls außerhalb der Ebene $AA'BB'$, denn für diese ist stets $Z = 0$; da nun aber $D$, $D'$ unserer Annahme \FR{3-77}{(77)} nach im Inneren des Körpers $K$ liegen sollen, so würde hieraus offenkundig folgen, daß auch $E$ im Inneren von $K$ enthalten, also
\[F(X_0, Y_0, Z_0) < 1\]
\Pg{103}ist; dies würde aber einer der als feststehend angenommenen Gleichungen resp. Ungleichungen \FR{3-71}{(71)}, \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} widersprechen. Hieraus folgt die Unzulässigkeit unserer Annahme und also die Richtigkeit der auf \Go{\Here-p-102}{S. 102} ausgesprochenen Behauptung.

Fast noch einfacher liegen die Dinge, wenn $AA'BB'CC'$ ein Gitteroktaeder zweiter Art vorstellt. \emph{Hier lassen sich die sämtlichen Ungleichungen \FR{3-72}{(72)}, \FR{3-73}{(73)} mit Rücksicht auf das Bestehen der Gleichungen \FR{3-71}{(71)} auf die einzigen folgenden Ungleichungen zurückführen:}
\FA{3-79}\[F(\pm \frac{1}{2}, \pm \frac{1}{2}, \pm \frac{1}{2}) \geq 1, \tag{79}\]
\emph{oder, was dasselbe ist:}
\FA{3-80}\[F(\pm 1, \pm 1, \pm 1) \geq 2. \tag{80}\]

In der Tat folgen aus den letztgenannten Ungleichungen \FR{3-80}{(80)} zunächst die Ungleichungen \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)}; es folgt nämlich \FR{3-75}{(75)} von selbst, ferner erhalten wir, auf Grund der allgemeinen Regel \FR{3-70}{(70)} und unter Berücksichtigung von \FR{3-80}{(80)} und \FR{3-71}{(71)},
\[F(1, 1, 0) \geq F(1, 1, 1) - F(0, 0, 1) \geq 1\]
und ähnlich die übrigen der Ungleichungen \FR{3-74}{(74)}, sodann
\[F(1, 1, 2) \geq F(1, 1, 1) - F(0, 0, -1) \geq 1\]
und ähnlich die übrigen \FR{3-76}{(76)}. Infolgedessen gehen aus \FR{3-79}{(79)} unter Berücksichtigung von \FR{3-71}{(71)}, auf Grund der im ersteren Falle dargelegten Umstände, weiter die sämtlichen Ungleichungen \FR{3-72}{(72)} hervor.

Was jetzt die Ungleichungen \FR{3-73}{(73)} betrifft, so nehmen wir an, es wäre für irgend ein Wertesystem von drei halben ungeraden Zahlen
\[\frac{1}{2}(2l + 1), \quad \frac{1}{2}(2m + 1), \quad \frac{1}{2}(2n + 1)\]
trotz des Bestehens von \FR{3-71}{(71)} und \FR{3-79}{(79)}:
\FA{3-81}\[F(l + \frac{1}{2}, m + \frac{1}{2}, n + \frac{1}{2}) < 1; \tag{81}\]
wir können dabei ohne wesentliche Beschränkung
\[0 < l + \frac{1}{2} \leq m + \frac{1}{2} \leq n + \frac{1}{2}\]
annehmen, und es ist dann jedenfalls
\[n + \frac{1}{2} \geq \frac{3}{2}.\]
Ist nun $D$ der Gitterpunkt mit $X = l + \frac{1}{2}$, $Y = m + \frac{1}{2}$, $Z = n + \frac{1}{2}$ und $D'$ der dazu bezüglich $O$ symmetrische Punkt, so wird das Oktaeder $AA'BB'DD'$ durch die Ungleichung
\[\left| X - \frac{2l + 1}{2n + 1} Z \right| + \left| Y - \frac{2m + 1}{2n + 1} Z \right| + \left| \frac{2Z}{2n + 1} \right| \leq 1\]
definiert, und da diese letztere insbesondere durch das Wertesystem $(X, Y, Z) = (\frac{1}{2}, \frac{1}{2}, \frac{1}{2})$ befriedigt wird, so würde hiernach der Gitterpunkt $(\frac{1}{2}, \frac{1}{2}, \frac{1}{2}) = E$ im besagten Oktaeder, und zwar jedenfalls nicht \Pg{104}in der Ebene $AA'BB'$ liegen. Da nun andererseits $D$, $D'$ unserer Annahme \FR{3-81}{(81)} gemäß im Inneren des Körpers $K$ sich befinden sollen, so müßte danach auch $E$ im Inneren von $K$ liegen; dies würde aber einer der Ungleichungen \FR{3-79}{(79)} widersprechen. Hieraus folgt, daß tatsächlich auch alle Ungleichungen \FR{3-73}{(73)} eine Folge von \FR{3-71}{(71)} und \FR{3-79}{(79)} sind. ---

Die Aufgabe der dichtesten gitterförmigen Lagerung von Körpern, die dem Körper $K$ kongruent und homolog im Raume angeordnet sind, stellt sich sonach analytisch folgendermaßen dar:

\emph{Auf der Oberfläche des konvexen Körpers $K$ mit Mittelpunkt in $O$, welcher in einem Koordinatensystem der $\xi$, $\eta$, $\zeta$ mit $O$ als Nullpunkt durch eine Ungleichung}
\[\varphi(\xi, \eta, \zeta) \leq 1\]
\emph{gegeben ist, greifen wir drei Punkte,}
\[(\xi, \eta, \zeta) = (\lambda, \mu, \nu), \quad (\lambda', \mu', \nu'), \quad (\lambda'', \mu'', \nu''),\]
\emph{heraus, die mit dem Nullpunkte nicht in einer Ebene liegen, denken uns aus denselben und aus $O$ ein Gitter in $X$, $Y$, $Z$ abgeleitet, welches also mit dem Systeme der $\xi$, $\eta$, $\zeta$ durch die Transformationsgleichungen}
\[\begin{aligned} \xi &= \lambda X + \lambda' Y + \lambda'' Z, \\ \eta &= \mu X + \mu' Y + \mu'' Z, \\ \zeta &= \nu X + \nu' Y + \nu'' Z \end{aligned}\]
\emph{zusammenhängt, und setzen}
\[\varphi(\xi, \eta, \zeta) = F(X, Y, Z);\]
\emph{indem wir nun entweder die Ungleichungen \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} oder die Ungleichungen \FR{3-79}{(79)} als erfüllt annehmen, haben wir im ersteren Falle den Betrag der Determinante}
\FA{3-82}\[\begin{vmatrix} \lambda, & \lambda', & \lambda'' \\ \mu, & \mu', & \mu'' \\ \nu, & \nu', & \nu'' \end{vmatrix}, \tag{82}\]
\emph{im zweiten die Hälfte dieses Betrages zu bilden und diese Funktion des Gitters durch geeignete Wahl der Größen $\lambda$, $\mu$, $\cdots$, $\nu''$ zu einem Minimum zu machen.}

Hiermit ist zur Lösung unseres Problems für jeden speziellen gegebenen Körper $K$ der Weg geebnet. Die weitere Behandlung des Problems wollen wir hier jedoch der Kürze wegen nur für den Spezialfall einer Kugel, den einfachsten, den es diesbezüglich gibt, darlegen.\footnote{Bezüglich der weiteren Behandlung des allgemeinen Problems, wie auch insbesondere der dichtesten Lagerung von Oktaedern, vgl.: \emph{Minkowski}, Dichteste gitterförmige Lagerung kongruenter Körper, Göttinger Nachrichten, Math.-phys. Kl. 1904, p. 311.\par Von den in dieser Arbeit bewiesenen Sätzen sei hier nur der folgende angeführt.\par Ein beliebig vorgegebenes Oktaeder
\[|\xi| + |\eta| + |\zeta| \leq \frac{1}{2}\]
kann auf acht Arten an einer dichtesten gitterförmigen Lagerung von Oktaedern teilnehmen. Jede der betreffenden Lagerungen ist von dem Ausgangs-Oktaeder her abzuleiten, indem man
\[-\xi + \eta + \zeta, \quad \xi - \eta + \zeta, \quad \xi + \eta - \zeta, \quad -\xi - \eta - \zeta\]
in irgend einer Folge gleich
\[X - \frac{2}{3}Y, \quad Y - \frac{2}{3}Z, \quad -\frac{2}{3}X + Z, \quad -\frac{1}{3}X - \frac{1}{3}Y - \frac{1}{3}Z\]
setzt und das Zahlengitter in $X, Y, Z$ als Ort der Mittelpunkte der homologen Oktaeder fixiert.\par Die \Go{\Here-fig-63}{Fig. 63} läßt die gegenseitige Anordnung der Oktaeder im Falle einer solchen dichtesten Lagerung erkennen; sie zeigt das halbe Netz, 4 Seitenflächen, des Oktaeders, in einer Ebene nebeneinander ausgebreitet, und gibt die Deckungen mit Mittelpunkt an, welche die betreffenden Seitenflächen bzw. mit 7 anstoßenden Oktaedern gemein haben. Das Volumen des von den Oktaedern besetzten Raumes verhält sich in diesen extremen Fällen zum Volumen des ganzen unendlichen Raumes wie $18 : 19$, und das Verhältnis $\frac{18}{19}$ ist damit der Maximalwert, den $M^3J/8$ für Oktaeder als Eichkörper anzunehmen vermag. Die Ermittlung dieses Extremums gestattet es, in dem Theoreme \Go{\Here-th-t-XVII}{XVII} (\Go{\Here-p-79}{S. 79}) die obere Schranke $\sqrt[3]{6|\Delta|}$ auf $\sqrt[3]{6 \cdot \frac{18}{19}|\Delta|}$ herunterzudrücken, wobei jedoch die letztere Grenze in jenen extremen Fällen wirklich erreicht wird und daher gleichzeitig in der Fassung des Theorems das Zeichen $\leq$ an die Stelle von $<$ gesetzt werden muß.}
\Figs{\Fig{63}{Ein großes gleichseitiges Dreieck, durch ausgezogene Linien in vier kleinere Dreiecke geteilt (halbes Netz des Oktaeders), mit gestrichelten Linien als Grenzen der Deckungen und sieben durch kleine Kreise bezeichneten Mittelpunkten mit den Beschriftungen $0, 0, \frac{1}{2}$; $0, \frac{1}{2}, \frac{1}{2}$; $\frac{1}{2}, 0, \frac{1}{2}$; $\frac{1}{2}, \frac{1}{2}, \frac{1}{2}$; $0, \frac{1}{2}, 0$; $\frac{1}{2}, 0, 0$; $\frac{1}{2}, \frac{1}{2}, 0$.}}

\setcounter{footnote}{0}\PaperStart{44}{§ 18. Dichteste Lagerung von Kugeln}
\SecTitle{\Pg{105}§~18.}{Dichteste Lagerung von Kugeln.}

Auf der Oberfläche einer Kugel $K$ mit dem Mittelpunkte $O$ greifen wir irgend drei Punkte $A, B, C$ heraus, die mit $O$ nicht in einer Ebene liegen, und führen zu $OABC$ als Fundamentaltetraeder Koordinaten $X, Y, Z$ ein; in denselben wird dann der Bereich von $K$ durch eine Ungleichung
\FA{3-83}\[F^2(X, Y, Z) = X^2 + Y^2 + Z^2 + 2a'YZ + 2b'ZX + 2c'XY \leq 1 \tag{83}\]
gegeben sein.

Es ist nun hier für die Kugel von vornherein der Fall ausgeschlossen, daß das Gitteroktaeder der Punkte $A, B, C$ und der dazu bezüglich $O$ symmetrischen Punkte ein solches von zweiter Art wäre, \Pg{106}mit anderen Worten, daß die Ungleichungen \FR{3-79}{(79)} statthätten. Diese letzteren würden hier nämlich besagen:
\FA{3-84}\[\frac{3 \pm 2a' \pm 2b' \pm 2c'}{4} \geq 1, \tag{84}\]
worin jedesmal die drei Vorzeichen so zu nehmen sind, daß ihr Produkt $+1$ wird; nun können wir zwei dieser Vorzeichen beliebig wählen und also die drei Vorzeichen auch so einrichten, daß von den Ausdrücken $\pm 2a'$, $\pm 2b'$, $\pm 2c'$, wenn sie nach nicht zunehmendem Betrage geordnet werden, die beiden ersten darunter negativ auftreten; für diese Vorzeichenkombination wird dann der links stehende Ausdruck in \FR{3-84}{(84)} sicher $\leq \frac{3}{4}$, im Widerspruch mit einer der Ungleichungen \FR{3-84}{(84)}.

Sonach ist hier das besagte Gitteroktaeder notwendig von der ersten Art und unsere Aufgabe besteht also darin, die Punkte $A, B, C$ so zu wählen, oder, was auf dasselbe hinauskommt, die Koeffizienten $a', b', c'$ in \FR{3-83}{(83)} so zu bestimmen, daß das Volumen des Tetraeders $OABC$ ein Minimum wird, während die sämtlichen Ungleichungen \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} statthaben.

Es zeigt sich zunächst, daß für den Fall des Minimums des besagten Volumens gewisse unter den Ungleichungen \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} notwendig \emph{mit dem Gleichheitszeichen} erfüllt sein müssen. In der Tat, so lange die in endlicher Anzahl vorhandenen Ungleichungen \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} gelten, bleiben überhaupt sämtliche unendlich vielen Ungleichungen \FR{3-72}{(72)} in Kraft. Wenn also bei kontinuierlichen Veränderungen der $a', b', c'$ einmal das System der Ungleichungen \FR{3-72}{(72)} aufhört, voll zu bestehen, so wird gleichzeitig wenigstens eine der Ungleichungen \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} ihre Gültigkeit verlieren müssen. Angenommen nun, es gelte anfänglich in diesen letzteren Ungleichungen durchweg das Zeichen $>$; dann können wir, unter Festhalten der Punkte $A, B$, den Punkt $C$ längs einer Kurve auf der Oberfläche der Kugel $K$ stetig an die Ebene $OAB$ annähern, unter gleichzeitiger entsprechender Variation des Gitters in $X, Y, Z$, so daß es seinen Charakter als Gitter nie verliert; hierdurch bewirken wir eine kontinuierliche Abnahme des Volumens von $OABC$ und wir können diesen Prozeß unter Erhaltung aller Ungleichungen \FR{3-72}{(72)} so lange weiterführen, bis einmal in einer der Ungleichungen \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} das Gleichheitszeichen statthat, d. h. der auf der linken Seite der betreffenden Ungleichung vorkommende Gitterpunkt $P$ auf die Begrenzung von $K$ tritt. Dieser Abschluß des Prozesses muß sich ereignen, bevor noch das Volumen von $OABC$ zu einem Achtel\Sic{13} des Volumens von $K$ zusammengeschrumpft ist. Dabei kann nun der Gitterpunkt $P$ zu keiner der Ungleichungen \FR{3-76}{(76)} gehören, denn gesetzt, es wäre z. B. \Pg{107}
\[F(1, 1, 2) = 1,\]
dann würden die Punkte $(-1, 0, 0)$, $(0, -1, 0)$, $(1, 1, 2)$ mit den dazu bezüglich $O$ symmetrischen Punkten ein in $K$ enthaltenes Gitteroktaeder zweiter Art bilden, was ausgeschlossen ist. Es muß hier also jedenfalls in einer der Ungleichungen \FR{3-74}{(74)} oder \FR{3-75}{(75)} das Gleichheitszeichen eintreten.

Wir wollen nun zuerst den Fall ausschließen, daß jetzt oder bei den weiteren, von uns noch vorzunehmenden Variationen des Gitters irgend eine der Ungleichungen \FR{3-75}{(75)} mit dem Gleichheitszeichen erfüllt werde. Dann haben wir also den Punkt $P$, --- der auch jedenfalls nicht in der Ebene $Z = 0$ liegt, und zwar deshalb, weil das zweidimensionale Gitter in dieser Ebene durch die soeben vorgenommene Variation des gesamten $X$\nobreakdash-, $Y$\nobreakdash-, $Z$-Gitters nicht berührt wurde, --- allein unter den Punkten $(0, \pm 1, \pm 1)$, $(\pm 1, 0, \pm 1)$ zu suchen. Indem wir nun statt $P$ auch den dazu bezüglich $O$ symmetrischen Punkt nehmen können, ferner eventuell die Bezeichnungen $X$ und $Y$ miteinander vertauschen und auch $Y$ durch $-Y$ ersetzen können, dürfen wir für $P$ den Punkt $(0, -1, 1)$ annehmen. Dann haben wir:
\[F^2(0, -1, 1) = 1;\]
andererseits ist
\[F^2(0, -1, 1) = 2 - 2a';\]
hieraus folgt also:
\[2a' = 1.\]
Gleichzeitig erhalten wir:
\[F^2(0, 1, 1) = 2 + 2a' = 3,\]
woraus wir erkennen, daß, wenn $(0, -1, 1)$ auf der Oberfläche von $K$ liegt, der Punkt $(0, 1, 1)$ außerhalb derselben bleibt.

Sind außer $P$ und $P' = (0, 1, -1)$ keine weiteren Gitterpunkte in die Oberfläche von $K$ eingetreten, so bewegen wir behufs weiterer Verringerung des Volumens von $OABC$ die Sehne $PC$, welche parallel und gleich mit $OB$ ist, parallel mit sich derart, daß sie sich der Ebene $OAB$ beständig nähert und dabei ihre beiden Endpunkte auf der Oberfläche der Kugel $K$ verbleiben; gleichzeitig variieren wir in entsprechender Weise das ganze Gitter, und zwar so lange, bis in die Oberfläche von $K$ weitere in \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} vorkommende Gitterpunkte eintreten (\Go{\Here-fig-64}{Fig. 64}). Für diese letzteren kommen dann, --- da die Gitterpunkte in \FR{3-76}{(76)}, ebenso der Punkt $(0, 1, 1)$ sich bereits als erledigt erwiesen haben und diejenigen in \FR{3-75}{(75)} von uns einstweilen ausgeschlossen wurden, --- nur die Punkte $(\pm 1, 0, \pm 1)$ in Betracht, und indem wir eventuell $X$ durch $-X$ uns ersetzt denken, können wir annehmen, daß jetzt die Punkte $Q = (1, 0, -1)$ und $Q' = (-1, 0, 1)$ in die Oberfläche der Kugel eingetreten sind. Dann ist also \Pg{108}
\[F^2(1, 0, -1) = 1\]
und daraus folgt:
\[2b' = 1;\]
gleichzeitig haben wir:
\[F^2(1, 0, 1) = 2 + 2b' = 3,\]
folglich bleibt dabei der Punkt $(1, 0, 1)$ notwendig außerhalb der Kugel.

Nunmehr liegen fünf Paare von Gitterpunkten auf der Oberfläche von $K$. Finden sich keine weiteren darauf, so können wir das Volumen von $OABC$ noch weiter verringern, in der Weise, daß wir die Ebene $OAC$ und darauf die Punkte $A, C, Q$ festhalten und nunmehr die zu $OC$ parallele Sehne $P'B$ sich dieser Ebene, während $B$ und $P'$ auf der Oberfläche von $K$ verbleiben, unter gleichzeitiger entsprechender Variation des gesamten Gitters so lange nähern lassen, bis in die Oberfläche von $K$ wiederum weitere Gitterpunkte aus \FR{3-74}{(74)} eintreten. Für diese letzteren kommen dann nur noch die Punkte $(\pm 1, \pm 1, 0)$ in Frage; da aber der Gitterpunkt $(1, 1, 0)$ hierbei ausgeschlossen ist, weil er mit den Punkten $P = (0, -1, 1)$ und $Q' = (-1, 0, 1)$ drei Ecken eines Gitteroktaeders zweiter Art bildet, \Pg{109}so treten demnach jetzt notwendig die Gitterpunkte $(-1, 1, 0) = R$, $(1, -1, 0) = R'$ in die Oberfläche von $K$ ein und es ist also
\[F^2(-1, 1, 0) = 1,\]
folglich
\[2c' = 1.\]
\Figs{\Fig{64}{Ein Kuboktaeder mit stark ausgezogenen und gestrichelten Kanten, umgeben von dünn gezeichneten Kanten eines umschriebenen Polyeders. Vom Mittelpunkt $O$ $(0,0,0)$ gehen strichpunktierte Linien nach $A$, $B$, $C$; die Ecken sind $A$ $(1,0,0)$, $A'$ $(-1,0,0)$, $B$ $(0,1,0)$, $B'$ $(0,-1,0)$, $C$ $(0,0,1)$, $C'$ $(0,0,-1)$, $P$ $(0,-1,1)$, $P'$ $(0,1,-1)$, $Q$ $(1,0,-1)$, $Q'$ $(-1,0,1)$, $R$ $(-1,1,0)$, $R'$ $(1,-1,0)$. Eine dünne gestrichelte Ellipse geht durch die sechs Ecken $B'$, $R'$, $A$, $B$, $R$, $A'$ in mittlerer Höhe.}}

So sehen wir, daß bei der dichtesten Lagerung von Kugeln, und zwar in dem von uns zunächst betrachteten, durch das Bestehen der sämtlichen Ungleichungen \FR{3-75}{(75)} mit dem Ungleichheitszeichen gekennzeichneten Falle, in drei und nicht mehr Paaren von den Ungleichungen \FR{3-74}{(74)} das Gleichheitszeichen statthaben muß, und wir können als die sechs Paare von Gitterpunkten, welche dann auf der Oberfläche der Kugel um den Nullpunkt $O$ liegen, eben die Punkte $A = (1, 0, 0)$, $B = (0, 1, 0)$, $C = (0, 0, 1)$, $P = (0, -1, 1)$, $Q = (1, 0, -1)$, $R = (-1, 1, 0)$ nebst den dazu bezüglich $O$ symmetrischen Punkten annehmen.

Nebenbei bemerkt, kann das System der besagten sechs Paare von Gitterpunkten nach einem in \Go{\Here-38}{§ 12} erwähnten Prinzip durch ein Vektorentetraeder veranschaulicht werden (\Go{\Here-fig-65}{Fig. 65}).
\Figs{\Fig{65}{Ein Tetraeder, gezeichnet als Dreieck mit einem inneren Punkt, der mit den drei Ecken verbunden ist; an den sechs Kanten stehen Pfeile mit den Bezeichnungen $1,0,0$ (linke Seite, abwärts), $0,1,0$ (rechte Seite, abwärts), $-1,1,0$ (Grundseite, nach rechts), $0,0,1$ (von der Spitze zum inneren Punkt), $1,0,-1$ (vom inneren Punkt zur linken Ecke) und $0,-1,1$ (von der rechten Ecke zum inneren Punkt).}}

Wir haben jetzt noch den Fall in Betracht zu ziehen, daß in die Oberfläche der Kugel $K$ irgend welche von den Gitterpunkten $(\pm 1, \pm 1, \pm 1)$ eintreten. Es zeigt sich zunächst, daß nur ein Paar solcher Punkte auf die Begrenzung von $K$ fallen können; denn befinden sich etwa die Punkte $(1, 1, 1) = T$, $(-1, -1, -1) = T'$ daselbst, --- was wegen der Möglichkeit, die Koordinatenachsen und die Richtungen auf denselben entsprechend zu vertauschen, keine beschränkende Annahme bedeutet, --- ist also
\FA{3-85}\[F^2(1, 1, 1) = F^2(-1, -1, -1) = 1, \tag{85}\]
so müssen die anderen von den Gitterpunkten $(\pm 1, \pm 1, \pm 1)$, die bzw. durch Verlängerung der Strecken $TA$, $TB$, $TC$, $T'A'$, $T'B'$, $T'C'$ über deren Endpunkte um sich selbst erreicht werden, notwendig außerhalb $K$ bleiben und daher alle von \FR{3-85}{(85)} verschiedenen unter den Ungleichungen \FR{3-75}{(75)} mit den Ungleichheitszeichen erfüllt sein. Weiter muß jeder der Punkte $P$, $Q$, $R$ (und $P'$, $Q'$, $R'$) außerhalb $K$ bleiben, weil er mit $T$ und bzw. $A'$, $B'$, $C'$ ein Gitteroktaeder zweiter Art bestimmt.

Liegen nun außer $A$, $B$, $C$, $T$ und den dazu bezüglich $O$ symmetrischen Punkten keine weiteren Gitterpunkte auf der Oberfläche von $K$, dann können wir durch genau dasselbe Verfahren, wie vorhin, \Pg{110}--- indem wir zuerst $CT$ gegen $OAB$, und sodann nötigenfalls $AT$ gegen $OBC$ (bzw. $BT$ gegen $OAC$) möglichst nahe heranrücken lassen, unter gleichzeitiger entsprechender Variation des Gitters, --- bewirken, daß weiter zwei Paare von Gitterpunkten aus \FR{3-74}{(74)} in die Oberfläche von $K$ eintreten; und zwar dürfen wir, da es hier auf eine Permutation von $X$, $Y$, $Z$ nicht ankommt, annehmen, es seien dies die Punkte $(0, 1, 1)$, $(0, -1, -1)$, $(1, 1, 0)$, $(-1, -1, 0)$.

Wir erhalten also wiederum sechs Paare von Gitterpunkten auf der Oberfläche der Kugel, und wir können uns das System dieser Punkte wieder durch ein Vektorentetraeder veranschaulichen (\Go{\Here-fig-66}{Fig. 66}). Der Vergleich von \Go{\Here-fig-66}{Fig. 66} mit \Go{\Here-fig-65}{Fig. 65} zeigt nun unmittelbar, daß der vorhin behandelte Fall sich von dem jetzt behandelten nur unwesentlich unterscheidet; in der Tat verwandeln sich durch die unimodulare Substitution
\[X = Z', \quad Y = Y' - Z', \quad Z = X' - Y'\]
die sechs Gitterpunkte
\[(X', Y', Z') = (1, 1, 1), \; (1, 1, 0), \; (1, 0, 0), \; (0, -1, 0), \; (0, 1, 1), \; (0, 0, -1)\]
des zweiten Falles bzw. in die sechs Gitterpunkte
\[(X, Y, Z) = (1, 0, 0), \; (0, 1, 0), \; (0, 0, 1), \; (0, -1, 1), \; (1, 0, -1), \; (-1, 1, 0)\]
des ersten Falles.
\Figs{\Fig{66}{Ein Tetraeder, gezeichnet als Dreieck mit einem inneren Punkt, der mit den drei Ecken verbunden ist; an den sechs Kanten stehen Pfeile mit den Bezeichnungen $1,1,1$ (linke Seite, abwärts), $1,1,0$ (rechte Seite, abwärts), $0,0,1$ (Grundseite, nach links), $1,0,0$ (von der Spitze zum inneren Punkt), $0,1,1$ (vom inneren Punkt zur linken Ecke) und $0,1,0$ (vom inneren Punkt zur rechten Ecke).}}

Sonach kommt als \emph{dichteste} gitterförmige Lagerung gleicher Kugeln im Raume wesentlich nur \emph{eine} ganz bestimmte Lagerung in Frage, und da jede andere Lagerung in diese, wie wir sahen, unter kontinuierlicher Abnahme des Volumens des Grundparallelepipeds überzuführen ist, so muß diese schließlich allein übrig gebliebene Lagerung in der Tat die dichteste sein.

Dieselbe stellt sich in der Weise dar, daß \emph{jede Kugel in den 12 Ecken eines \Example{41}Kubooktaeders}\footnote{Ein Körper, welcher in der aus \Go{\Here-fig-64}{Fig. 64} ersichtlichen Weise durch gegenseitiges Durchdringen eines Würfels und eines regulären Oktaeders entsteht.} (\Go{\Here-fig-64}{Fig. 64}) \emph{an benachbarte Kugeln anstößt.} Die Kugeln ordnen sich dann in Schichten an, in deren jeder durch Verbindung der Mittelpunkte je zweier anstoßender Kugeln sich ein ebenes Netz von kongruenten gleichseitigen Dreiecken herausstellt; die Schichten ruhen derart aufeinander, daß die Kugeln einer jeden einzelnen Schichte in die Lücken der zwei benachbarten möglichst tief eindringen und daß überdies jede Schichte in \Pg{111}die zwei benachbarten durch zwei einander entgegengesetzte Translationen übergeht (\Go{\Here-fig-67}{Fig. 67}).

\AtKey{\Here-th-t-XX}XX. Aus dieser Tatsache ergibt sich auch alsbald der \emph{Wert des Verhältnisses, in welchem der von den möglichst dicht gitterförmig gelagerten Kugeln eingenommene Raum dem Volumen nach zum gesamten Raume steht. Dieses Verhältnis berechnet sich} (vgl. unten \Go{\Here-45}{§ 19}) \emph{zu $\frac{\pi\sqrt{2}}{6}$.}
\Figs{\Fig{67}{Sechs ausgezogene, im Dreieck angeordnete Kugelumrisse (oben einer, darunter zwei, unten drei) und dahinter weitere, größtenteils gestrichelte Kugelumrisse, mit den als Punkte gezeichneten Mittelpunkten, die durch strichpunktierte Linien zu einem Netz von Dreiecken und Tetraedern verbunden sind; ohne Buchstaben und Zahlen.}}

Die Ausführungen dieses Paragraphen haben Geltung nicht bloß für die dichteste gitterförmige Lagerung von Kugeln, sondern --- mit entsprechenden ganz unwesentlichen Modifikationen --- auch für die \emph{dichteste gitterförmige Lagerung von beliebigen untereinander kongruenten und homolog orientierten Ellipsoiden.} Man braucht nämlich nur an Stelle der Kugel $K$ ein allgemeines Ellipsoid als Eichkörper von Strahldistanzen $F$ zugrundezulegen und überzeugt sich leicht, daß dann die ganze Betrachtung hier fast wörtlich in Kraft bleibt.

\AtKey{\Here-th-t-XXp}XX$'$. So gilt dann ebenfalls die Tatsache, daß \emph{der von homologen Ellipsoiden in dichtester gitterförmiger Lagerung erfüllte Raum sich zum gesamten Raume dem Volumen nach wie $\frac{\pi\sqrt{2}}{6} : 1$ verhält.}

Das Bild, welches dabei die Ellipsoide darstellen, geht aus demjenigen der möglichst dicht gelagerten Kugeln (\Go{\Here-fig-67}{Fig. 67}) durch eine derartige affine Transformation des Raumes hervor, welche eben die Kugel $K$ in das gegebene Ellipsoid überführt.

\setcounter{footnote}{0}\PaperStart{45}{§ 19. Arithmetische Folgerungen}
\SecTitle{§~19.}{Arithmetische Folgerungen.}

Das gefundene Resultat wollen wir nun arithmetisch auslegen.

Es sei eine positiv definite ternäre quadratische Form
\FA{3-86}\[f(x, y, z) = ax^2 + by^2 + cz^2 + 2a'yz + 2b'zx + 2c'xy \tag{86}\]
mit der Determinante
\[D = \begin{vmatrix} a, & c', & b' \\ c', & b, & a' \\ b', & a', & c \end{vmatrix}\]
vorgelegt. Dabei sind $a$, $ab - c'^2$ und $D$ notwendig $> 0$ und diese \Pg{112}Umstände charakterisieren auch $f$ völlig als positive Form. Wir können eine solche Form immer, ohne das reelle Zahlengebiet zu verlassen, auf die Gestalt
\FA{3-87}\[\begin{aligned} f(x, y, z) = {} & \left(\sqrt{a}x + \frac{c'}{\sqrt{a}}y + \frac{b'}{\sqrt{a}}z\right)^2 \\ & + \left(\sqrt{\frac{ab - c'^2}{a}}y + \frac{aa' - b'c'}{\sqrt{a}\sqrt{ab - c'^2}}z\right)^2 + \left(\sqrt{\frac{D}{ab - c'^2}}z\right)^2 \end{aligned} \tag{87}\]
bringen; wir wollen hierfür, indem wir
\FA{3-88}\[\begin{array}{rlll} \xi = & \sqrt{a}x & + \frac{c'}{\sqrt{a}}y & + \frac{b'}{\sqrt{a}}z, \\ \eta = & & \sqrt{\frac{ab - c'^2}{a}}y & + \frac{aa' - b'c'}{\sqrt{a}\sqrt{ab - c'^2}}z, \\ \zeta = & & & \sqrt{\frac{D}{ab - c'^2}}z \end{array} \tag{88}\]
setzen, kurz
\[f(x, y, z) = \xi^2 + \eta^2 + \zeta^2\]
schreiben und zugleich $\xi$, $\eta$, $\zeta$ als gewöhnliche rechtwinklige Koordinaten deuten und betrachten nun in den letzteren die durch die Ungleichung
\[\xi^2 + \eta^2 + \zeta^2 \leq 1\]
dargestellte Kugel mit Mittelpunkt im Nullpunkt. Das Volumen dieser Kugel beträgt in den $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-Koordinaten $4\pi/3$, also in den mit diesen durch das Gleichungssystem \FR{3-88}{(88)} verbundenen $x$\nobreakdash-, $y$\nobreakdash-, $z$-Koordinaten
\[J = \int\int\int dx\,dy\,dz = \frac{d(x, y, z)}{d(\xi, \eta, \zeta)} \int\int\int d\xi\,d\eta\,d\zeta = \frac{4\pi}{3\sqrt{D}}.\]
Die zugehörige $M$-Kugel in bezug auf das Gitter der $x$, $y$, $z$, mit der Ungleichung
\[\xi^2 + \eta^2 + \zeta^2 \leq M^2,\]
hat sonach in den $x$\nobreakdash-, $y$\nobreakdash-, $z$-Koordinaten das Volumen $M^3J = \frac{4\pi M^3}{3\sqrt{D}}$; wenn wir also auf dieselbe die Formel \FR{3-3}{(3)} anwenden und zugleich beachten, daß in dieser Formel im vorliegenden Falle nur das Ungleichheitszeichen statthaben kann, so folgt:
\[M < \sqrt[3]{\frac{6}{\pi}\sqrt{D}}.\]

Da $M^2$ zugleich den kleinsten Wert bedeutet, den $f(x, y, z)$ für ganzzahlige, nicht insgesamt verschwindende Werte der Argumente anzunehmen vermag, so ist hiermit in $\sqrt[3]{\frac{36}{\pi^2}D}$ eine obere Grenze für dieses „Minimum“ der Form $f$ gefunden; doch ist diese Grenze nicht \Pg{113}präzis, es hat der Wert von $\frac{M^2}{\sqrt[3]{D}}$ bei beliebig variierenden solchen Koeffizienten $a, b, \cdots, c'$, wobei die Form $f$ stets eine positive bleibt, ein Maximum, welches unterhalb $\sqrt[3]{\frac{36}{\pi^2}}$ liegt. Nun gestatten uns die Resultate der im \Go{\Here-44}{§ 18} durchgeführten Untersuchung dieses Maximum von $\frac{M^2}{\sqrt[3]{D}}$ zu bestimmen. Es ist nämlich $\sqrt{D}$, wie aus den Gleichungen \FR{3-88}{(88)} erhellt, mit dem Volumen des Grundparallelepipeds für das $x$\nobreakdash-, $y$\nobreakdash-, $z$-Gitter, berechnet in den $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-Koordinaten, identisch; wir fanden aber im \Go{\Here-44}{vorigen Paragraphen}, indem wir $M = 1$ annahmen, daß bei variierendem Gitter der $x, y, z$ das Minimum des besagten Volumens insbesondere dann eintritt, wenn sich die $M$-Kugel in den $x$\nobreakdash-, $y$\nobreakdash-, $z$-Koordinaten durch die Gleichung
\[x^2 + y^2 + z^2 + yz + zx + xy = 1\]
darstellt; das Minimum von $D$ hierbei beträgt somit
\[\begin{vmatrix} 1, & \frac{1}{2}, & \frac{1}{2} \\ \frac{1}{2}, & 1, & \frac{1}{2} \\ \frac{1}{2}, & \frac{1}{2}, & 1 \end{vmatrix} = \frac{1}{2}\]
und es ist also das Maximum von $\frac{M^2}{\sqrt[3]{D}}$ gleich $\sqrt[3]{2}$, folglich stets
\[M^2 \leq \sqrt[3]{2D}.\]
Hiermit ist der folgende Satz gewonnen:

\AtKey{\Here-th-t-XXI}XXI. \emph{Jede positiv definite ternäre quadratische Form von der Determinante $D (> 0)$ läßt sich durch entsprechend gewählte ganzzahlige Werte der Variabeln, die nicht sämtlich verschwinden, dem Werte nach $\leq \sqrt[3]{2D}$ machen. Das Gleichheitszeichen ist dabei noch entbehrlich, außer wenn die Form arithmetisch äquivalent ist mit der Form}
\[\sqrt[3]{2D}(x^2 + y^2 + z^2 + yz + zx + xy).\]

\setcounter{footnote}{0}\PaperStart{46}{§ 20. Anwendungen auf die Äquivalenztheorie der ternären quadratischen Formen}
\SecTitle{§~20.}{Anwendungen auf die Äquivalenztheorie der ternären quadratischen Formen.}

Aus den in den beiden vorhergehenden Paragraphen gefundenen Tatsachen über die dichteste gitterförmige Lagerung von Ellipsoiden läßt sich in wenigen Zügen die ganze Theorie der arithmetischen Äquivalenz positiver ternärer quadratischer Formen ableiten, eine Theorie, die in ihren Hauptsätzen zuerst von Gauß\footnote{Gauß, Gött. gel. Anz. 1831 (wiederabgedruckt in Bd. II der ges. Werke).} und Seeber\footnote{Seeber, Untersuchungen über die Eigenschaften der pos. tern. qu. Formen, Freiburg i. Br. 1891\Sic{14}.} \Pg{114}gegeben, nachher namentlich von Dirichlet\footnote{Dirichlet, Crelles Journ. Bd. 40, p. 209 (auch Werke Bd. II, p. 27).} durch geometrische Überlegungen einfacher dargestellt, bisher jedoch immer noch auf ziemlich umständlichen Wegen entwickelt wurde.

Hier wollen wir nur den folgenden Satz von Gauß aus dieser Theorie beweisen:\footnote{Zur zahlengeometrischen Behandlung der vollständigen Theorie vgl.: Minkowski, Dichteste gitterförmige Lagerung kongruenter Körper, Gött. Nachr., Math.-phys. Kl. 1904, pag. 330. Dort finden sich auch Angaben über die einschlägige Literatur. --- Das Problem der dichtesten gitterförmigen Lagerungen von Kugeln läßt sich auf Räume von beliebig vielen Dimensionen übertragen und nimmt allgemein eine zentrale Stellung in der arithmetischen Theorie der positiven quadratischen Formen ein. Vgl. darüber Minkowski, Diskontinuitätsbereich für arithmetische Äquivalenz, Journ. f. Math. Bd. 129, p. 220.}

\AtKey{\Here-th-t-XXII}XXII. \emph{Zu einer beliebig gegebenen positiv definiten ternären quadratischen Form}
\[f(x, y, z) = ax^2 + by^2 + cz^2 + 2a'yz + 2b'zx + 2c'xy\]
\emph{mit der Determinante $D (> 0)$ läßt sich immer eine arithmetisch äquivalente Form}
\[g(X, Y, Z) = AX^2 + BY^2 + CZ^2 + 2A'YZ + 2B'ZX + 2C'XY\]
\emph{angeben, wobei}
\[ABC \leq 2D\]
\emph{ist.}

Zum Beweise dieses Satzes deuten wir die Variabeln $x, y, z$ der gegebenen Form $f$ als Parallelkoordinaten im Raume; dann stellt die Ungleichung
\FA{3-89}\[f(x, y, z) \leq t^2, \tag{89}\]
unter $t$ einen Parameter $> 0$ verstanden, den Bereich eines Ellipsoids mit dem Mittelpunkt im Nullpunkt $O$ der Koordinaten vor. Wir denken uns zunächst $t$ so klein genommen, daß das Ellipsoid \FR{3-89}{(89)} außer $O$ keinen Gitterpunkt in $x, y, z$ enthält, und dilatieren sodann dieses Ellipsoid durch Vergrößerung des $t$ so lange, bis etwa für $t = M_1$ zum erstenmal ein Gitterpunkt, $P_1 = (l_1, m_1, n_1)$, in die Begrenzung des Ellipsoids eintritt; hierauf dilatieren wir das neue Ellipsoid bis zu einem Parameterwert $t = M_2 \geq M_1$, so daß dafür zum erstenmal ein Gitterpunkt $P_2 = (l_2, m_2, n_2)$ außerhalb der durch $O$ und $P_1$ gezogenen Geraden in die Begrenzung des Ellipsoids fällt; schließlich dilatieren wir das neu gewonnene Ellipsoid weiter bis zu einem Parameterwert $t = M_3 \geq M_2$, so daß dafür zum erstenmal ein außerhalb der Ebene $OP_1P_2$ befindlicher Gitterpunkt $P_3 = (l_3, m_3, n_3)$ in die Begrenzung des Ellipsoids eintritt. Hernach denken wir uns aus \Pg{115}$OP_1P_2P_3$ als Fundamentaltetraeder ein Gitter in $X, Y, Z$ abgeleitet, welches also mit jenem der $x, y, z$ durch die Transformationsgleichungen
\[\begin{aligned} x &= l_1X + l_2Y + l_3Z, \\ y &= m_1X + m_2Y + m_3Z, \\ z &= n_1X + n_2Y + n_3Z \end{aligned}\]
mit der Determinante
\[\begin{vmatrix} l_1, & l_2, & l_3 \\ m_1, & m_2, & m_3 \\ n_1, & n_2, & n_3 \end{vmatrix} = E\]
zusammenhängt; diese Transformationsgleichungen führen zugleich die Form $f(x, y, z)$ in eine Form
\FA{3-90}\[g(X, Y, Z) = AX^2 + BY^2 + CZ^2 + 2A'YZ + 2B'ZX + 2C'XY \tag{90}\]
mit der Determinante $D^* = E^2D$ über, wobei
\[\begin{aligned} A &= g(1, 0, 0) = f(l_1, m_1, n_1) = M_1^2, \\ B &= g(0, 1, 0) = f(l_2, m_2, n_2) = M_2^2, \\ C &= g(0, 0, 1) = f(l_3, m_3, n_3) = M_3^2 \end{aligned}\]
ist, und \emph{diese letztere Form ist eine solche, deren Existenz in dem Satze} \Go{\Here-th-t-XXII}{XXII} \emph{behauptet wird.}

Um dies darzutun, bringen wir $g(X, Y, Z)$ zunächst (nach Analogie von \FR{3-87}{(87)}) auf die Gestalt:
\FA{3-91}\[\begin{aligned} g(X, Y, Z) = {} & \left(\sqrt{A}\,X + \frac{C'}{\sqrt{A}}\,Y + \frac{B'}{\sqrt{A}}\,Z\right)^2 \\ & + \left(\sqrt{\frac{AB - C'^2}{A}}\,Y + \frac{AA' - B'C'}{\sqrt{A}\sqrt{AB - C'^2}}\,Z\right)^2 + \left(\sqrt{\frac{D^*}{AB - C'^2}}\,Z\right)^2, \end{aligned} \tag{91}\]
oder, wenn wir die Klammerausdrücke hier der Reihe nach kurz mit $\Xi, \Eta, \Zeta$ bezeichnen,
\[g(X, Y, Z) = \Xi^2 + \Eta^2 + \Zeta^2,\]
und betrachten nun im Koordinatensystem der $x, y, z$ den durch die folgende Ungleichung gegebenen Bereich:
\FA{3-92}\[h(X, Y, Z) = \frac{\Xi^2}{A} + \frac{\Eta^2}{B} + \frac{\Zeta^2}{C} \leq 1, \tag{92}\]
indem wir uns hierin $X, Y, Z$ durch $x, y, z$ ausgedrückt denken. Dieser Bereich stellt sich als ein Ellipsoid mit dem Mittelpunkte in $O$ und dem Punkte $P_1$ auf der Begrenzung dar; dabei enthält er im Inneren außer $O$ keinen weiteren Gitterpunkt in $x, y, z$, und zwar aus folgenden Gründen: erstens ist für jeden Gitterpunkt $(x, y, z)$, der auf \Pg{116}der Geraden durch $O$ und $P_1$ außerhalb $O$ liegt, also $X \gtrless 0$, $Y = 0$, $Z = 0$ hat, offenbar
\[h(X, Y, Z) \geq 1;\]
ferner ist für jeden Gitterpunkt $(x, y, z)$, der außerhalb der genannten Geraden in der Ebene $OP_1P_2$ liegt, also $Y \gtrless 0$, $Z = 0$ hat,
\[g(X, Y, Z) \geq B\]
und weil $B \geq A$, daher ebenfalls
\[h(X, Y, Z) \geq 1;\]
schließlich ist für jeden Gitterpunkt $(x, y, z)$, der außerhalb der Ebene $OP_1P_2$ liegt, also $Z \gtrless 0$ hat,
\[g(X, Y, Z) \geq C\]
und weil $C \geq B \geq A$ ist, daher wiederum
\[h(X, Y, Z) \geq 1.\]
Mit Rücksicht darauf gilt für das in den $x$\nobreakdash-, $y$\nobreakdash-, $z$-Koordinaten gemessene Volumen $J$ des Ellipsoids \FR{3-92}{(92)} nach dem Satze \Go{\Here-th-t-XXp}{XX$'$} über die dichteste Lagerung von Ellipsoiden notwendig die Ungleichung:
\FA{3-93}\[\frac{J}{8} \leq \frac{\pi\sqrt{2}}{6}. \tag{93}\]
Nun ist
\[J = \left|\frac{d(x, y, z)}{d(\Xi, \Eta, \Zeta)}\right| \iiint d\Xi\, d\Eta\, d\Zeta,\]
wobei das dreifache Integral über den Bereich \FR{3-92}{(92)} zu erstrecken ist, also gleich $\frac{4\pi}{3}\sqrt{ABC}$ kommt; andererseits ist
\[\begin{gathered} \frac{d(x, y, z)}{d(\Xi, \Eta, \Zeta)} = \frac{\frac{d(x, y, z)}{d(X, Y, Z)}}{\frac{d(\Xi, \Eta, \Zeta)}{d(X, Y, Z)}}, \\ \frac{d(x, y, z)}{d(X, Y, Z)} = E, \quad \frac{d(\Xi, \Eta, \Zeta)}{d(X, Y, Z)} = E\sqrt{D}; \end{gathered}\]
hieraus folgt:
\[J = \frac{4\pi}{3}\sqrt{\frac{ABC}{D}}\]
und dies führt, in \FR{3-93}{(93)} eingesetzt, zur folgenden Ungleichung für die Koeffizienten $A, B, C$:
\FA{3-94}\[ABC \leq 2D, \tag{94}\]
wie eine solche in dem Satze \Go{\Here-th-t-XXII}{XXII} verlangt wird. Weiter erkennen wir, wenn wir die Koeffizienten bei $Y^2$ und $Z^2$ in \FR{3-90}{(90)} und \FR{3-91}{(91)} vergleichen, daß jedenfalls \Pg{117}
\[B \geq \frac{AB - C'^2}{A}, \quad C \geq \frac{D^*}{AB - C'^2}\]
sein muß, und hieraus folgt:
\[ABC \geq D^* = E^2 D,\]
was sich mit \FR{3-94}{(94)} nur so vereinbaren läßt, daß die ganze Zahl $E$ gleich $\pm 1$ ist; letzteres ist aber damit gleichbedeutend, daß die Form $g(X, Y, Z)$ mit jener $f(x, y, z)$ arithmetisch äquivalent ist, wodurch für $g(X, Y, Z)$ die zweite im Satze \Go{\Here-th-t-XXII}{XXII} postulierte Eigenschaft hervorgeht und also nunmehr der Satz selbst vollständig bewiesen erscheint.

Wir können uns die zur Form $f(x, y, z)$ vermöge der Transformation \FR{3-88}{(88)} in \Go{\Here-45}{§ 19} gehörenden Variabeln $\xi, \eta, \zeta$ als gewöhnliche rechtwinklige Koordinaten im Raume denken, wobei wegen der Konstanten in dieser Transformation das Grundparallelepiped in $x, y, z$ ein völlig allgemeines Parallelepiped bildet. Alsdann aber stellen $\sqrt{D}$ das Volumen dieses Parallelepipeds und $\sqrt{A}$, $\sqrt{B}$, $\sqrt{C}$ die Längen von $OP_1$, $OP_2$, $OP_3$ im gewöhnlichen Sinne vor und wir können danach dem Theoreme \Go{\Here-th-t-XXII}{XXII} die folgende geometrische Einkleidung geben:

\AtKey{\Here-th-t-XXIIp}XXII$'$. \emph{Ein beliebiges parallelepipedisches Zahlengitter im Raume läßt sich stets nach einem solchen Grundparallelepiped anordnen, in welchem das Produkt aus den Längen der drei Kanten nicht größer ist als das $\sqrt{2}$-fache des Volumens des Grundparallelepipeds.}

\KOpening{C4}{1}{\Pg{118}Viertes Kapitel.}{Zur Theorie der algebraischen Zahlen.}{Viertes Kapitel. Zur Theorie der algebraischen Zahlen}

Wenn auch die in den vorausgehenden Kapiteln angestellten Untersuchungen ein selbständiges Interesse beanspruchen dürfen, so wird ihr Wert jedenfalls durch den Umstand erhöht, daß die dabei gewonnenen Sätze eine Reihe von Anwendungen auf die Theorie der algebraischen Zahlen, der quadratischen Formen, der periodischen Funktionen gestatten. Einige von den Anwendungen auf die Theorie der quadratischen Formen haben wir bereits im Zusammenhang mit den allgemeinen Untersuchungen kennen gelernt; hier im folgenden sollen nun speziell die Anwendungen auf die Theorie der algebraischen Zahlen zur Darstellung gelangen. Es werden sich dabei mehrere Sätze ergeben, die bisher überhaupt nicht anders, als mit den Hilfsmitteln der Geometrie der Zahlen, bewiesen worden sind.

Der größeren Anschaulichkeit wegen wollen wir uns dabei meist auf die Betrachtung der \emph{kubischen} Zahlkörper beschränken; doch lassen sich die Überlegungen, die wir anstellen werden, und die Sätze, zu denen wir gelangen werden, durchweg auf Zahlkörper beliebig hohen Grades übertragen. Vorerst aber müssen wir den Begriff des algebraischen Zahlkörpers selbst in \emph{allgemeiner} Weise einführen. Neben den ganz elementaren Tatsachen der Algebra werden wir dabei nur den Fundamentalsatz der Algebra über die Existenz von $n$ Wurzeln einer algebraischen Gleichung $n$ten Grades und andererseits den Hauptsatz über die symmetrischen Funktionen von $n$ Größen voraussetzen; den letzteren Satz brauchen wir hier in der Fassung, daß jede ganze symmetrische Funktion von $n$ Größen mit lauter ganzzahligen Koeffizienten sich aus den $n$ elementarsymmetrischen Funktionen dieser Größen durch Additionen, Subtraktionen, Multiplikationen aufbauen läßt.

\setcounter{footnote}{0}\PaperStart{47}{§ 1. Begriff der ganzen Zahl}
\SecTitle{§~1.}{Begriff der ganzen Zahl.}

Jede Zahl, welche Wurzel einer algebraischen Gleichung mit rationalen Koeffizienten ist, heißt eine \emph{algebraische Zahl}. Die Koeffizienten der Gleichung können wir dabei immer als ganzzahlig voraus\Pg{119}setzen. Eine algebraische Zahl, welche irgend einer Gleichung mit ganzzahligen Koeffizienten und dem höchsten Koeffizienten 1 genügt, wird eine \emph{\Example{25}ganze algebraische Zahl} genannt.

\AtKey{\Here-th-t-XXIII}XXIII. \emph{Eine rationale Zahl, welche algebraisch ganz ist, ist stets eine ganze rationale Zahl.} Denn genügt eine Zahl $r/s$, wobei $r, s$ rationale ganze Zahlen und teilerfremd sind und $s$ positiv ist, für $x$ gesetzt einer Gleichung
\[x^l + a_1 x^{l-1} + a_2 x^{l-2} + \cdots + a_l = 0,\]
mit ganzen rationalen Koeffizienten $a_1, a_2, \ldots, a_l$, so folgt daraus:
\[\frac{r^l}{s} = - a_1 r^{l-1} - a_2 r^{l-2} s - \cdots - a_l s^{l-1};\]
demnach ist $r^l/s$ eine ganze rationale Zahl. Sind nun $p, q$ zwei ganze rationale Zahlen, die der Gleichung $ps - qr = 1$ genügen (s. \Go{\Here-5}{Kap. I, § 3}), so folgt aus $(ps - 1)^l = (qr)^l$ durch Division mit $s$, daß $1/s$ eine ganze Zahl, mithin notwendig $s = 1$ ist.

Ganze algebraische Zahlen werden wir in der Folge auch schlechthin \emph{ganze Zahlen} nennen.

\AtKey{\Here-th-t-XXIV}XXIV. \emph{Summe, Differenz und Produkt zweier ganzer Zahlen sind ebenfalls ganze Zahlen.} Denn es seien $\alpha_1, \alpha_2, \ldots, \alpha_m$, bzw. $\beta_1, \beta_2, \ldots, \beta_n$ sämtliche Wurzeln von solchen zwei Gleichungen mit ganzzahligen Koeffizienten und dem höchsten Koeffizienten 1, denen die zwei vorgegebenen ganzen Zahlen $\alpha_1$, $\beta_1$ bzw. genügen. Dann sind die Koeffizienten der nach Potenzen von $y$ entwickelten Gleichung
\[\prod\limits_{h}^{1,m} \prod\limits_{k}^{1,n} [y - (\alpha_h + \beta_k)] = 0\]
symmetrisch einerseits in den $\alpha_h$, andererseits in den $\beta_k$, folglich --- wie eine zweimalige Anwendung des Hauptsatzes über symmetrische Funktionen ergibt --- ganze rationale Zahlen; dabei ist der höchste Koeffizient der Gleichung $= 1$; daraus folgt, daß jede Wurzel dieser Gleichung, insbesondere also auch $\alpha_1 + \beta_1$, eine ganze Zahl ist. Entsprechend beweist man den Satz für die Differenz und für das Produkt zweier ganzer Zahlen.

\AtKey{\Here-th-t-XXV}XXV. \emph{Von jeder algebraischen Zahl ist stets ein gewisses Multiplum (in gewöhnlichem Sinne) eine ganze algebraische Zahl.} Denn genügt die Zahl $\alpha$ für $x$ gesetzt der Gleichung
\[a_0 x^l + a_1 x^{l-1} + \cdots + a_l = 0\]
mit ganzen rationalen $a_0, a_1, \ldots, a_l$, so ist $a_0 \alpha$ eine Wurzel $y$ der Gleichung
\[y^l + a_1 y^{l-1} + a_2 a_0 y^{l-2} + \cdots + a_l a_0^{l-1} = 0,\]
\Pg{120}welch letztere aus der vorigen Gleichung durch Multiplikation mit $a_0^{l-1}$ und Substitution von $y$ für $a_0 x$ hervorgeht; folglich ist $a_0 \alpha$ eine ganze algebraische Zahl.

Es zerfalle eine \Example{26}ganze rationale Funktion $F(x)$, welche zu Koeffizienten lauter ganze rationale Zahlen habe und dementsprechend kurz eine \emph{ganze ganzzahlige Funktion} heiße und welche überdies 1 zum höchsten Koeffizienten haben soll, in zwei ganze rationale Funktionen von $x$ mit rationalen Koeffizienten, kurz: in zwei \emph{ganze rationalzahlige} Faktoren:
\[F(x) = f(x) g(x),\]
wobei wir annehmen können, daß die höchsten Koeffizienten in $f(x)$ und in $g(x)$ gleich 1 sind. Da die sämtlichen Nullstellen von $F(x)$ (d. h. die Wurzeln von $F(x) = 0$) ganze Zahlen sind, so sind es auch alle Koeffizienten in $f(x)$ und in $g(x)$, indem dieselben sich jeweils aus gewissen unter den Nullstellen von $F(x)$ durch lauter Additionen und Multiplikationen zusammensetzen; da nun diese selben Koeffizienten zugleich rationale Zahlen sein sollen, so sind sie hiernach (vermöge XXIII) ganze rationale Zahlen.

\AtKey{\Here-th-t-XXVI}XXVI. \emph{Wenn also eine ganze ganzzahlige Funktion mit dem höchsten Koeffizienten 1 in ein Produkt von ganzen rationalzahligen Funktionen zerfällt, so müssen sich die Koeffizienten der letzteren, sobald die höchsten darunter $= 1$ gemacht worden sind, durchweg ebenfalls als ganze rationale Zahlen erweisen.}

Unter einer \emph{\Example{37}irreduziblen Funktion} bzw. \emph{irreduziblen Gleichung} schlechthin wollen wir hier eine solche ganze Funktion $f(x)$ bzw. Gleichung $f(x) = 0$ verstehen, die \emph{im Bereiche der rationalen Zahlen} irreduzibel ist, d. h. wobei $f(x)$ rationalzahlig ist und nicht in zwei ganze rationalzahlige Faktoren mit Graden $\geq 1$ zerlegt werden kann.

\AtKey{\Here-th-t-XXVII}XXVII. \emph{Zu jeder algebraischen Zahl $\alpha$ gehört eine völlig bestimmte irreduzible Gleichung mit dem höchsten Koeffizienten 1, welcher $\alpha$ genügt.} Denn es sei $F(x) = 0$ irgend eine Gleichung mit ganzen rationalen Koeffizienten und dem höchsten Koeffizienten 1, welcher die zunächst als \emph{ganz} vorausgesetzte Zahl $\alpha$ genügt, und es sei $n$ der Grad von $F(x)$. Um vor allem eine irreduzible Gleichung für $\alpha$ nachzuweisen, setzen wir zunächst ganz allgemein
\[F(x) = f(x) g(x)\]
an, wobei $f(x)$, $g(x)$ Funktionen von derselben Beschaffenheit sein sollen wie $F(x)$, $\alpha$ sich unter den Wurzeln von $f(x) = 0$ befinden möge und ausdrücklich auch die Eventualität $f(x) = F(x)$, $g(x) = 1$ zugelassen sei. Es läßt sich leicht aus den Koeffizienten von $F(x)$ eine obere Grenze für die Beträge der sämtlichen Nullstellen von $F(x)$ \Pg{121}erschließen; und weil die Koeffizienten von $f(x)$, bei dem eben gemachten Ansatze, elementarsymmetrische Funktionen gewisser unter den Nullstellen von $F(x)$ sind, so folgen daraus weiter obere Grenzen für die Beträge der Koeffizienten von $f(x)$. Da nun diese letzteren Koeffizienten der Reihe der ganzen rationalen Zahlen angehören sollen, so läßt sich hiernach von vornherein eine endliche Anzahl von ganzen ganzzahligen Funktionen mit Gradzahlen $\leq n$ und dem höchsten Koeffizienten 1 angeben, unter denen sich ein jedes hier in Betracht kommende $f(x)$ notwendig befinden muß. Unter allen diesen Funktionen suchen wir nun eine von möglichst niedrigem Grade auf, welche in $F(x)$ aufgeht und $\alpha$ zu einer Nullstelle hat; diese Funktion ist dann nach der Art, wie sie bestimmt wurde, notwendig irreduzibel. Daß es aber keine von dieser verschiedene irreduzible Funktion mit dem höchsten Koeffizienten 1 geben kann, welche $\alpha$ zu einer Nullstelle hätte, folgt daraus, daß sonst die betreffenden zwei Funktionen einen größten gemeinsamen Teiler von mindestens erstem Grade haben müßten, welcher durch rationale Operationen bestimmbar, also rationalzahlig wäre und sonach einen Divisor von $F(x)$ mit $\alpha$ als Nullstelle von noch niedrigerem Grade, als hier möglich, vorstellen würde.

Der so für ganze Zahlen $\alpha$ bewiesene Satz läßt sich nunmehr durch Vermittlung des Satzes \Go{\Here-th-t-XXV}{XXV} auf beliebige algebraische Zahlen übertragen.

\setcounter{footnote}{0}\PaperStart{48}{§ 2. Der kubische Körper}
\SecTitle{§~2.}{Der \Example{40}kubische Körper.}

Es sei die algebraische Zahl $\theta$ als eine bestimmte Wurzel einer irreduziblen kubischen Gleichung
\FA{4-1}\[f(t) = t^3 + at^2 + bt + c = 0 \tag{1}\]
festgelegt. Die Gesamtheit der Zahlen, welche sich als rationale Funktionen von $\theta$ mit rationalen Koeffizienten darstellen lassen, bildet den \emph{Körper} oder \emph{\Example{52}Rationalitätsbereich von $\theta$}. Wir bezeichnen denselben mit $K(\theta)$. Jede Zahl $\omega$ dieses Körpers erscheint also in der Form $g(\theta)/h(\theta)$, wo $g(\theta)$, $h(\theta)$ ganze rationalzahlige Funktionen des Arguments sind und $h(\theta) \neq 0$ ist. Da die Funktionen $f(t)$ und $h(t)$ wegen der vorausgesetzten Irreduzibilität von $f(t)$ und wegen $h(\theta) \neq 0$ keine ganze Funktion von $t$ von einem Grade $\geq 1$ als gemeinsamen Teiler haben können, so lassen sich nach einem bekannten Satze zwei weitere ganze rationalzahlige Funktionen $F(t)$, $H(t)$ derart ermitteln, daß identisch in $t$
\[F(t)f(t) + H(t)h(t) = 1\]
wird; daraus folgt dann für $t = \theta$: \Pg{122}
\[\frac{1}{h(\theta)} = H(\theta),\]
was in
\[\omega = \frac{g(\theta)}{h(\theta)}\]
eingesetzt,
\[\omega = g(\theta)H(\theta)\]
ergibt. Da ferner eine jede ganze Funktion von $\theta$ sich mittels der Gleichung
\[\theta^3 = -a\theta^2 - b\theta - c\]
auf eine ganze Funktion von niedrigerem als dem dritten Grade reduzieren läßt, so folgt weiter, daß jede Zahl $\omega$ in $K(\theta)$ sich in der Form
\FA{4-2}\[\omega = p + q\theta + r\theta^2 \tag{2}\]
darstellen läßt, wobei $p$, $q$, $r$ rationale Zahlen sind. \emph{Diese Darstellung ist eindeutig;} denn wäre zugleich
\[\omega = p^* + q^*\theta + r^*\theta^2\]
mit ebenfalls rationalen $p^*$, $q^*$, $r^*$, so würde
\[p - p^* + (q - q^*)\theta + (r - r^*)\theta^2 = 0\]
folgen und dies kann wegen der Irreduzibilität von \FR{4-1}{(1)} nur so stattfinden, daß $p^* = p$, $q^* = q$, $r^* = r$ ist. Umgekehrt ist es klar, daß jede Größe \FR{4-2}{(2)} mit rationalen $p$, $q$, $r$ zum Körper $K(\theta)$ gehört. \emph{Mithin bildet der Körper $K(\theta)$ den Inbegriff aller Größen von der Form $p + q\theta + r\theta^2$, wobei $p$, $q$, $r$ beliebige rationale Zahlen sind.} ---

Sind $\theta$, $\theta'$, $\theta''$ die drei Wurzeln von \FR{4-1}{(1)}, die wegen der Irreduzibilität von \FR{4-1}{(1)} gewiß untereinander verschieden sind, so nennen wir die drei Zahlen
\[\omega = p + q\theta + r\theta^2, \quad \omega' = p + q\theta' + r\theta'^2, \quad \omega'' = p + q\theta'' + r\theta''^2\]
untereinander \emph{konjugiert.}

Wegen der Irreduzibilität von $f(t)$ wird jede rationalzahlige Gleichung, welcher $\theta$ genügt, auch durch $\theta'$ und $\theta''$ erfüllt sein. Ist nun $\omega$ in irgend einer von \FR{4-2}{(2)} verschiedenen Weise als rationale Funktion von $\theta$ dargestellt, $\omega = p + q\theta + r\theta^2 = \frac{g(\theta)}{h(\theta)}$, so besteht damit eine rationalzahlige Gleichung für $\theta$ und darf in dieser $\theta$ durch $\theta'$ und durch $\theta''$ ersetzt werden; es folgt daher, daß dann stets auch
\[\frac{g(\theta')}{h(\theta')} = \omega', \quad \frac{g(\theta'')}{h(\theta'')} = \omega''\]
gelten wird. Begegnet man ferner einer rationalzahligen Gleichung für $\omega$, so genügen derselben Gleichung auch $\omega'$ und $\omega''$. Ist $\omega$ selbst \Pg{123}rational, so muß in der Darstellung \FR{4-2}{(2)} wegen ihrer Eindeutigkeit notwendig $\omega = p$, $q = 0$, $r = 0$ sein, und wenn speziell $\omega = 0$ ist, so muß zudem $p = 0$ sein. Drei konjugierte Zahlen sind danach entweder sämtlich $= 0$ oder sämtlich $\neq 0$, und überhaupt, wenn eine von ihnen rational ist, so sind sie sämtlich untereinander gleich.

Aus der Definition der ganzen algebraischen Zahl folgt nun unmittelbar, daß wenn eine Zahl $\omega$ ganz ist, auch die dazu konjugierten Zahlen $\omega'$, $\omega''$ ganz sind.

Das Produkt der drei konjugierten Zahlen $\omega$, $\omega'$, $\omega''$ heißt die \emph{Norm} von $\omega$, in Zeichen: $\operatorname{Nm} \omega$; \emph{dieselbe ist} als symmetrische Funktion von $\theta$, $\theta'$, $\theta''$ \emph{eine rationale Zahl; falls dabei $\omega$ eine ganze Zahl $\neq 0$ ist, muß $\operatorname{Nm} \omega$ eine ganze rationale Zahl $\neq 0$, also insbesondere von Betrage einem $\geq 1$ sein.} ---

Aus irgend einem Vielfachen von $\theta$, aus $2\theta, 3\theta, \ldots$, geht offenbar derselbe Körper, wie aus $\theta$, hervor. Da wir nun nach \Go{\Here-th-t-XXV}{XXV} ein solches Vielfaches von $\theta$ bestimmen können, das eine ganze Zahl ist, so werden wir hier ohne wesentliche Beschränkung annehmen dürfen, daß $\theta$ selbst eine ganze Zahl ist, also $a$, $b$, $c$ in \FR{4-1}{(1)} ganze rationale Zahlen sind. Daß sich unter dieser Voraussetzung aus \FR{4-2}{(2)} mittels ganzer rationaler $p$, $q$, $r$ lauter \emph{ganze} Zahlen $\omega$ des Körpers ergeben, ist klar; es fragt sich nur, ob es in $K(\theta)$ nicht auch andere ganze Zahlen gibt, die aus der Form \FR{4-2}{(2)} mittels \emph{gebrochener} rationaler $p$, $q$, $r$ hervorgehen.

Um diese Frage zu beantworten, bedienen wir uns eines \emph{geometrischen Bildes für die Zahlen in $K(\theta)$}. Wir beziehen diese Zahlen auf Punkte im Raume, indem wir ein räumliches System von Parallelkoordinaten $X$, $Y$, $Z$ zugrundelegen und einem Punkte $(X, Y, Z)$ jeweils die Größe $X + Y\theta + Z\theta^2$ zuordnen. Einem jeden Punkte mit rationalen Koordinaten $X$, $Y$, $Z$ entspricht alsdann eine Zahl in $K(\theta)$ und umgekehrt. Es ist klar, daß hierbei jedem \emph{Gitterpunkte} in $X$, $Y$, $Z$ eine \emph{ganze} Zahl in $K(\theta)$ entsprechen wird; das Umgekehrte läßt sich aber nicht behaupten und wird auch im allgemeinen nicht der Fall sein. Jedenfalls leuchtet es ein, daß wenn ein Punkt $(X, Y, Z)$ einer ganzen Zahl in $K(\theta)$ entspricht, dann auch jeder zu $(X, Y, Z)$ in unserem Gitter homologe Punkt, d. h. (vgl. \Go{\Here-p-84}{S. 84}) jeder Punkt, dessen Koordinaten von den bezüglichen $X$, $Y$, $Z$ um ganze rationale Zahlen differieren, eine ganze Zahl in $K(\theta)$ vorstellen wird. Mit Rücksicht darauf können wir uns gegenwärtig auf die Betrachtung jener ganzen Zahlen in $K(\theta)$ beschränken, deren zugehörige Punkte $(X, Y, Z)$ in dem durch
\FA{4-3}\[0 \leq X < 1, \quad 0 \leq Y < 1, \quad 0 \leq Z < 1 \tag{3}\]
definierten Grundparallelepiped unseres Gitters liegen; aus allen dazu homologen Punkten, und nur aus diesen, ergeben sich dann sämtliche übrige ganze Zahlen in $K(\theta)$.

\Pg{124}Nun ist es zunächst leicht einzusehen, daß im Grundparallelepiped \FR{4-3}{(3)} nur eine endliche Anzahl von Punkten $(X, Y, Z)$ vorhanden sein kann, welche ganzen Zahlen $\omega = X + Y\theta + Z\theta^2$ entsprechen. Bilden wir nämlich für eine in dieser Weise dargestellte ganze Zahl $\omega$ die Gleichung
\FA{4-4}\[\Phi(t) = (t - \omega)(t - \omega')(t - \omega'') = 0, \tag{4}\]
so hat dieselbe zu Koeffizienten Größen, welche als symmetrische Funktionen der Größen $\theta$, $\theta'$, $\theta''$ rationale Zahlen werden; für die Fälle, wo $X$, $Y$, $Z$ dem Bereiche \FR{4-3}{(3)} angehören, können wir ferner, eben mit Rücksicht auf \FR{4-3}{(3)} und mittels einer oberen Grenze für die Beträge von $\theta$, $\theta'$, $\theta''$, ganz bestimmte obere Grenzen für die Beträge der Koeffizienten in $\Phi(t)$ angeben; da nun diese Koeffizienten als rationale und zugleich ganze algebraische Zahlen sich als ganze rationale Zahlen erweisen müssen, so folgt daraus, daß es nur eine endliche Anzahl von solchen Gleichungen \FR{4-4}{(4)} geben kann, welche ganzen Zahlen $\omega$ und dabei Punkten $(X, Y, Z)$ aus dem Bereiche \FR{4-3}{(3)} entsprechen; hieraus geht dann umgekehrt hervor, daß nur eine endliche Anzahl von solchen ganzen Zahlen $\omega$ existieren kann, für welche $X$, $Y$, $Z$ sämtlich $\geq 0$ und $< 1$ sind.

Wir können nun eine Adaption des Systems aller jener Punkte $(X, Y, Z)$, welche den ganzen Zahlen in $K(\theta)$ entsprechen, in bezug auf das Gitter der $X$, $Y$, $Z$ genau nach der in \Go{\Here-40}{Kap. III § 14} dargelegten Methode vornehmen. Wir kommen dann zu dem Ergebnis, daß \emph{die Gesamtheit der ganzen Zahlen in $K(\theta)$ zu ihrem geometrischen Bilde wieder ein parallelepipedisch anzuordnendes Punktsystem, also ein Zahlengitter hat oder, wie wir in solchen Fällen sagen wollen, einen „Modul“ bildet.} Wir können nämlich, wie jetzt einleuchtet, unter allen jenen Punkten, welche ganzen Zahlen in $K(\theta)$ entsprechen, zunächst auf der positiven $X$-Achse einen dem Nullpunkte $O$ am nächsten gelegenen Punkt $\Alpha$ finden, weiter außerhalb der $X$-Achse in der Halbebene $Y > 0$ der $XY$-Ebene einen Punkt $\Beta$ bestimmen, welcher der $X$-Achse möglichst nahe liegt, schließlich außerhalb der $XY$-Ebene im Halbraume $Z > 0$ einen Punkt $\Gamma$ ermitteln, welcher möglichst nahe an der $XY$-Ebene liegt. Wenn wir nunmehr aus dem Tetraeder $O\Alpha\Beta\Gamma$ in der üblichen Weise Koordinaten $x$, $y$, $z$ ableiten, indem wir für einen beliebigen Punkt $S$ des Raumes die vektorielle Beziehung
\[OS = x \cdot O\Alpha + y \cdot O\Beta + z \cdot O\Gamma\]
ansetzen, und wenn wir andererseits mit $\omega_1$, $\omega_2$, $\omega_3$ diejenigen ganzen Zahlen in $K(\theta)$ bezeichnen, welche den Punkten $\Alpha$, $\Beta$, $\Gamma$ in dem festgelegten Sinne bzw. entsprechen, dann stellt jeder Gitterpunkt in $x$, $y$, $z$ offenbar eine \emph{ganze} Zahl, und zwar \Pg{125}
\FA{4-5}\[\omega = x\omega_1 + y\omega_2 + z\omega_3 \tag{5}\]
vor. Aber auch umgekehrt entspricht dann \emph{jeder} ganzen Zahl in $K(\theta)$ ein \emph{Gitterpunkt} in $x$, $y$, $z$; denn würde irgend einer solchen Zahl ein Punkt mit nicht lauter ganzzahligen Koordinaten $x$, $y$, $z$ entsprechen, so würde sich aus demselben durch eine entsprechende Translation ein Punkt im Grundparallelepiped $O\Alpha\Beta\Gamma$ des $x$\nobreakdash-, $y$\nobreakdash-, $z$-Gitters, also mit $0 \leq x < 1$, $0 \leq y < 1$, $0 \leq z < 1$, ergeben, welcher einer ganzen Zahl entspräche und nicht mit dem Punkte $O$ zusammenfiele, was der Art und Weise, wie die Punkte $\Alpha$, $\Beta$, $\Gamma$ bestimmt wurden, widersprechen würde.

\AtKey{\Here-th-t-XXVIII}XXVIII. Wir haben hiermit festgestellt, daß \emph{in einem kubischen Körper sich immer drei ganze Zahlen $\omega_1$, $\omega_2$, $\omega_3$ derart angeben lassen (und zwar offenbar auf unendlich viele Weisen), daß durch dieselben jede ganze Zahl des Körpers sich in der Form \FR{4-5}{(5)} mit ganzen rationalen $x$, $y$, $z$ eindeutig darstellt.} Drei Zahlen im kubischen Körper von dieser Eigenschaft nennt man eine \emph{\Example{4}Basis} im Körper.

Sind dann $\omega_1'$, $\omega_1''$; $\omega_2'$, $\omega_2''$; $\omega_3'$, $\omega_3''$ die zu $\omega_1$, $\omega_2$, $\omega_3$ bzw. konjugierten Zahlen, so ist es einleuchtend, daß auch $\omega_1'$, $\omega_2'$, $\omega_3'$ eine Basis im Körper $K(\theta')$, ebenso $\omega_1''$, $\omega_2''$, $\omega_3''$ eine Basis im Körper $K(\theta'')$ bilden.

Eine der obigen analoge Betrachtung läßt sich für einen Körper beliebig hohen Grades durchführen. Es stellt sich dann allgemein die Tatsache heraus,

\AtKey{\Here-th-t-XXVIIIp}XXVIII$'$. \emph{daß in einem Körper vom Grade $n$, d. h. in einem Rationalitätsbereich, welcher aus einer Wurzel einer irreduziblen Gleichung $n$-ten Grades entspringt, sich eine Basis, bestehend aus $n$ ganzen Zahlen, angeben läßt, derart, daß durch diese $n$ Zahlen jede ganze Zahl des Körpers sich linear homogen mit ganzzahligen rationalen Koeffizienten, und zwar auf eindeutige Weise, darstellen läßt.}

\setcounter{footnote}{0}\PaperStart{49}{§ 3. Diskriminante des Körpers}
\SecTitle{§~3.}{\Example{16}Diskriminante des Körpers.}

Wir suchen nun nach einem einfachen Kriterium dafür, wann drei beliebig gegebene von Null verschiedene ganze Zahlen $\omega_1$, $\omega_2$, $\omega_3$ eines kubischen Körpers $K(\theta)$ eine Basis in diesem bilden. Damit solches der Fall sei, dürfen vor allem die drei Punkte, welche im Koordinatensystem der $X$, $Y$, $Z$ (vgl. \Go{\Here-48}{§ 2}) den drei Zahlen $\omega_1$, $\omega_2$, $\omega_3$ bzw. entsprechen und etwa die Koordinaten $p_1$, $q_1$, $r_1$; $p_2$, $q_2$, $r_2$; $p_3$, $q_3$, $r_3$ haben mögen, mit dem Nullpunkte nicht in einer Ebene liegen; es muß also
\FA{4-6}\[\begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix} \neq 0 \tag{6}\]
\Pg{126}sein. Gehen wir nun von den Zahlen
\[\begin{aligned} \omega_1 &= p_1 + q_1\theta + r_1\theta^2, \\ \omega_2 &= p_2 + q_2\theta + r_2\theta^2, \\ \omega_3 &= p_3 + q_3\theta + r_3\theta^2 \end{aligned}\]
zu den dazu bzw. konjugierten über, und zwar
\[\begin{aligned} \omega_1' &= p_1 + q_1\theta' + r_1\theta'^2, & \omega_1'' &= p_1 + q_1\theta'' + r_1\theta''^2, \\ \omega_2' &= p_2 + q_2\theta' + r_2\theta'^2, & \omega_2'' &= p_2 + q_2\theta'' + r_2\theta''^2, \\ \omega_3' &= p_3 + q_3\theta' + r_3\theta'^2, & \omega_3'' &= p_3 + q_3\theta'' + r_3\theta''^2, \end{aligned}\]
und bilden wir die Determinante
\[\Delta(\omega_1, \omega_2, \omega_3) = \begin{vmatrix} \omega_1, & \omega_2, & \omega_3 \\ \omega_1', & \omega_2', & \omega_3' \\ \omega_1'', & \omega_2'', & \omega_3'' \end{vmatrix} = \begin{vmatrix} 1, & \theta, & \theta^2 \\ 1, & \theta', & \theta'^2 \\ 1, & \theta'', & \theta''^2 \end{vmatrix} \cdot \begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix},\]
so wird, sobald die Bedingung \FR{4-6}{(6)} erfüllt ist, wegen
\[\begin{vmatrix} 1, & \theta, & \theta^2 \\ 1, & \theta', & \theta'^2 \\ 1, & \theta'', & \theta''^2 \end{vmatrix} = -(\theta - \theta')(\theta - \theta'')(\theta' - \theta'') \neq 0\]
auch
\FA{4-7}\[\Delta(\omega_1, \omega_2, \omega_3) \neq 0 \tag{7}\]
sein; umgekehrt hat \FR{4-7}{(7)} notwendig die Ungleichung \FR{4-6}{(6)} zur Folge. Anstatt der Determinante $\Delta$ wollen wir nun das Quadrat hiervon in Betracht ziehen,
\[\Delta^2(\omega_1, \omega_2, \omega_3) = D(\omega_1, \omega_2, \omega_3),\]
welches als ganze algebraische Zahl und zugleich symmetrische Funktion von $\theta$, $\theta'$, $\theta''$ eine \emph{ganze rationale Zahl} ist; diese Zahl soll die \emph{Diskriminante der Zahlen} $\omega_1$, $\omega_2$, $\omega_3$ heißen. Als erste, mit der Ungleichung \FR{4-6}{(6)} gleichbedeutende Bedingung dafür, daß $\omega_1$, $\omega_2$, $\omega_3$ eine Basis bilden, erkennen wir nunmehr den Umstand, daß die \emph{Diskriminante dieser drei Zahlen $\neq 0$ sei.}

Drei Zahlen in $K(\theta)$ von der letztgenannten Eigenschaft werden \emph{voneinander unabhängig} genannt.

Die Diskriminante einer \emph{Basis} besitzt nun noch eine weitere wesentliche Eigenschaft, durch welche sie unter den Diskriminanten von Tripeln unabhängiger ganzer Zahlen überhaupt ausgezeichnet wird. Angenommen nämlich, es stellen die ganzen Zahlen $\omega_1$, $\omega_2$, $\omega_3$ eine Basis in $K(\theta)$ vor und es seien $\Omega_1$, $\Omega_2$, $\Omega_3$ irgend welche drei voneinander unabhängige ganze Zahlen in $K(\theta)$; dann drücken sich die letzteren durch die ersteren in der Form \Pg{127}
\[\begin{aligned} \Omega_1 &= A_1\omega_1 + B_1\omega_2 + C_1\omega_3, \\ \Omega_2 &= A_2\omega_1 + B_2\omega_2 + C_2\omega_3, \\ \Omega_3 &= A_3\omega_1 + B_3\omega_2 + C_3\omega_3 \end{aligned}\]
aus, wobei $A_1$, $B_1$, $\ldots$, $C_3$ ganze rationale Zahlen sind, und gleichzeitig übertragen sich diese drei linearen Beziehungen auch auf die zu $\omega_1$, $\ldots$, $\Omega_3$ konjugierten Werte $\omega_1'$, $\ldots$ $\Omega_3'$ bzw. $\omega_1''$, $\ldots$ $\Omega_3''$; aus dem ganzen System der neun linearen Gleichungen folgt sodann:
\[D(\Omega_1, \Omega_2, \Omega_3) = D(\omega_1, \omega_2, \omega_3) \cdot \begin{vmatrix} A_1, & A_2, & A_3 \\ B_1, & B_2, & B_3 \\ C_1, & C_2, & C_3 \end{vmatrix}^2.\]
Die hier an letzter Stelle stehende Determinante ist eine ganze rationale Zahl und von Null verschieden, da die linke Seite $\neq 0$ ausfallen soll; ist diese Zahl $= \pm 1$, dann lassen sich $\omega_1$, $\omega_2$, $\omega_3$ und hiermit weiter alle ganzen Zahlen in $K(\theta)$ auch durch $\Omega_1$, $\Omega_2$, $\Omega_3$ linear homogen mit rationalen ganzen Koeffizienten darstellen, es bilden dann also auch $\Omega_1$, $\Omega_2$, $\Omega_3$ eine Basis in $K(\theta)$; ist dagegen die besagte Determinante dem Betrage nach $> 1$, dann können die Koeffizienten der linearen Darstellung von $\omega_1$, $\omega_2$, $\omega_3$ durch $\Omega_1$, $\Omega_2$, $\Omega_3$ nicht sämtlich ganzzahlig sein, also stellen $\Omega_1$, $\Omega_2$, $\Omega_3$ in diesem Falle keine Basis vor.

\AtKey{\Here-th-t-XXIX}XXIX. Hieraus folgt unmittelbar, daß \emph{sämtliche Basen eines kubischen Körpers eine und dieselbe Diskriminante haben, welche unter allen Diskriminanten von je drei unabhängigen ganzen Zahlen des Körpers den kleinsten Betrag hat und zugleich gemeinsamer Teiler aller solcher Diskriminanten ist.} Dieselbe wird kurzweg die \emph{Diskriminante des Körpers} genannt.

Ein ganz analoger Satz läßt sich für jeden algebraischen Zahlkörper, von beliebig hohem Grade, beweisen.

Wir werden nunmehr zur Darstellung der Zahlen in einem kubischen Körper $K(\theta)$ ausschließlich die Form
\[\omega = x\omega_1 + y\omega_2 + z\omega_3\]
mittels einer Basis brauchen und mit Rücksicht darauf eine solche Form eine \emph{\Example{6}Basisform für $K(\theta)$} nennen.

\setcounter{footnote}{0}\PaperStart{50}{§ 4. Eine Eigenschaft der Diskriminanten von Zahlkörpern}
\SecTitle{§~4.}{Eine Eigenschaft der Diskriminanten von Zahlkörpern.}

Es gilt der folgende wichtige Satz:

\AtKey{\Here-th-t-XXX}XXX. \emph{Die Diskriminante eines algebraischen Zahlkörpers, ausgenommen den Körper der rationalen Zahlen, ist immer durch wenigstens eine Primzahl teilbar.}

\Pg{128}Um diesen Satz für einen kubischen Körper $K(\theta)$ zu beweisen, unterscheiden wir, ob die drei konjugierten Körper $K(\theta)$, $K(\theta')$, $K(\theta'')$ alle reell sind oder zwei derselben, etwa $K(\theta)$ und $K(\theta')$, konjugiert-komplex und der dritte, $K(\theta'')$, reell ist, mit anderen Worten, ob die Diskriminante $D$ von $K(\theta)$ positiv oder negativ ist.

Im ersteren Falle bilden wir mittels der Basen $\omega_1$, $\omega_2$, $\omega_3$; $\omega_1'$, $\omega_2'$, $\omega_3'$; $\omega_1''$, $\omega_2''$, $\omega_3''$ in den drei konjugierten Körpern $K(\theta)$, $K(\theta')$, $K(\theta'')$ die drei linearen Formen
\FA{4-8}\[\begin{aligned} \xi &= x\omega_1 + y\omega_2 + z\omega_3, \\ \eta &= x\omega_1' + y\omega_2' + z\omega_3', \\ \zeta &= x\omega_1'' + y\omega_2'' + z\omega_3'', \end{aligned} \tag{8}\]
deren Determinante $\pm\sqrt{D}$ ist, und wenden auf dieselben den Satz \Go{\Here-th-t-IV}{IV} aus dem ersten Kapitel an, mit der Verschärfung, die wir diesem Satze in \Go{\Here-36}{§ 10} desselben Kapitels gegeben haben. Darnach gibt es ganze rationale Werte $x$, $y$, $z$, die nicht alle verschwinden und für welche
\FA{4-9}\[|\xi| < \sqrt[6]{D}, \quad |\eta| < \sqrt[6]{D}, \quad |\zeta| \leq \sqrt[6]{D} \tag{9}\]
wird; zugleich wird keiner dieser drei Beträge verschwinden, denn die Null läßt sich durch eine Basis wegen der Eindeutigkeit der Darstellung nur in der Weise mit rationalen Koeffizienten $x$, $y$, $z$ darstellen, daß diese Koeffizienten sämtlich verschwinden, was hier ausgeschlossen ist. Es gibt demnach in $K(\theta)$ eine ganze Zahl $\xi$ von der Eigenschaft, daß
\FA{4-10}\[0 < |\operatorname{Nm} \xi| = |\xi\eta\zeta| < \sqrt{D} \tag{10}\]
ist. Da nun die Norm einer von Null verschiedenen ganzen Zahl eine rationale ganze Zahl $\neq 0$ ist (vgl. \Go{\Here-p-123}{S. 123}), so ist dabei notwendig
\[|\xi\eta\zeta| \geq 1,\]
und daher folgt aus \FR{4-10}{(10)}:
\[D > 1.\]
Mithin muß $D$ mindestens eine Primzahl als Faktor enthalten.

Im zweiten Falle, $D < 0$, zerlegen wir die Formen $\xi$, $\eta$ in ihre reellen und imaginären Bestandteile, wie folgt:
\FA{4-11}\[\xi = \frac{\varphi + i\psi}{\sqrt{2}}, \quad \eta = \frac{\varphi - i\psi}{\sqrt{2}}. \tag{11}\]
Die drei reellen Formen $\varphi$, $\psi$, $\zeta$ haben sodann dem Betrage nach dieselbe Determinante wie die Formen $\xi$, $\eta$, $\zeta$ (vgl. \Go{\Here-34}{Kap. III § 8}), und indem wir auf sie wieder den vorhin herangezogenen Satz anwenden, erkennen wir, daß drei ganze rationale Zahlen $x$, $y$, $z$ existieren müssen, die nicht alle verschwinden und für welche \Pg{129}
\FA{4-12}\[|\varphi| < \sqrt[6]{-D}, \quad |\psi| < \sqrt[6]{-D}, \quad |\zeta| \leq \sqrt[6]{-D} \tag{12}\]
wird. Für drei solche Werte $x$, $y$, $z$ wird somit, mit Rücksicht noch auf
\[|\xi\eta\zeta| = \frac{\varphi^2 + \psi^2}{2} |\zeta|\]
und darauf, daß $\xi$, $\eta$, $\zeta$ für eben diese $x$, $y$, $z$ von Null verschieden ausfallen müssen, die Ungleichung bestehen:
\[0 < |\operatorname{Nm} \xi| = |\xi\eta\zeta| < \sqrt{-D};\]
da nun gleichzeitig
\[1 \leq |\operatorname{Nm} \xi|\]
wird, so folgt hiernach:
\[1 < -D,\]
was zu zeigen war.

Mit Hilfe entsprechender unter den in \Go{\Here-35}{Kap. III §§ 9}, \Go{\Here-36}{10} gewonnenen Sätzen, zu welchen uns die Betrachtung des Oktaeders und des Doppelkegels geführt hat, lassen sich für die Beträge der Diskriminanten kubischer Körper höhere untere Grenzen, als die niemals angenommene Grenze 1, angeben. Im ersteren der beiden unterschiedenen Fälle ($D > 0$) können wir auf die Formen $\xi$, $\eta$, $\zeta$ den Satz \Go{\Here-th-t-XVIIp}{XVII$'$} anwenden; darnach gibt es rationale ganze Zahlen $x$, $y$, $z$, die nicht alle verschwinden und für welche
\[1 \leq |\xi\eta\zeta| < \frac{2}{9} \sqrt{D}\]
wird; hieraus folgt:
\[D > \frac{81}{4},\]
also
\FA{4-13}\[D \geq 21. \tag{13}\]
Im zweiten Falle ($D < 0$) gibt es nach dem Satze \Go{\Here-th-t-XVIIIp}{XVIII$'$} rationale ganze Zahlen $x$, $y$, $z$, die nicht alle verschwinden und für welche
\[1 \leq |\xi\eta\zeta| < \frac{8\sqrt{-D}}{9\pi}\]
wird; daher ist im zweiten Falle
\[-D > \frac{81\pi^2}{64},\]
also
\FA{4-14}\[-D \geq 13.\footnotemark{} \tag{14}\]\footnotetext{Tatsächlich ist nicht 21 resp. $-13$, sondern 49 resp. $-23$ der absolut kleinste Wert, welchen eine positive bzw. negative Diskriminante eines kubischen Körpers annehmen kann.}

Die hier durchgeführte Betrachtung läßt sich auch auf Körper \Pg{130}beliebig hohen Grades in Anwendung bringen. Man findet dann allgemein, daß

\AtKey{\Here-th-t-XXXI}XXXI. \emph{für einen Körper $n$-ten Grades, bei welchem die erzeugende irreduzible Gleichung $n$-ten Grades $2s$ imaginäre und $n - 2s$ reelle Wurzeln hat,}
\FA{4-15}\[\begin{aligned} |D| &> \left[\left(\frac{\pi}{4}\right)^s \frac{n^n}{1 \cdot 2 \cdot 3 \cdots n}\right]^2 \\ &> \left(\frac{\pi}{4}\right)^{2s} \frac{e^{2n - \frac{1}{6n}}}{2\pi n} \end{aligned} \tag{15}\]
\emph{ist.}\footnote{Zur Ableitung dieses Satzes vgl. Minkowski, Geometrie der Zahlen, S. 134.} Diese untere Grenze von $|D|$ ist eine mit der Zahl $n$ über jede Grenze hinaus wachsende Größe, so daß zu jeder noch so großen positiven Zahl $G$ sich eine ganze positive Zahl $n$ derart angeben läßt, daß bei den Körpern höheren als $n$-ten Grades Diskriminanten von einem Betrage $\leq G$ gewiß nicht vorkommen.

\setcounter{footnote}{0}\PaperStart{51}{§ 5. Endlichkeit der Anzahl der zu gegebener Diskriminante gehörigen Körper}
\SecTitle{§~5.}{Endlichkeit der Anzahl der zu gegebener Diskriminante gehörigen Körper.}

\AtKey{\Here-th-t-XXXII}XXXII. \emph{Es gibt nur eine endliche Anzahl von kubischen Körpern, welche eine gegebene Zahl $D$ zur Diskriminante haben.}

Ehe wir diesen Satz beweisen, suchen wir zunächst die folgende Frage zu entscheiden: Wenn $\omega$ irgend eine Zahl im kubischen Körper $K(\theta)$ ist, unter welchen Umständen wird dann der aus $\omega$ hervorgehende Rationalitätsbereich $K(\omega)$ mit dem Körper $K(\theta)$ zusammenfallen?

Wie bei \FR{4-4}{(4)} ausgeführt wurde, genügt jede Zahl aus $K(\theta)$ einer rationalzahligen kubischen Gleichung, die irreduzibel oder reduzibel sein mag, ist also der Körper $K(\omega)$ höchstens vom Grade 3. Wenn nun $K(\omega) = K(\theta)$ sein soll, so müssen insbesondere die Zahlen $1$, $\theta$, $\theta^2$ durch die Zahlen $1$, $\omega$, $\omega^2$ linear homogen mit rationalen Koeffizienten darstellbar sein; hieraus folgern wir leicht durch Heranziehung der zu den in Rede stehenden konjugierten Zahlen, daß dann die Determinante $\Delta(1, \theta, \theta^2)$ (siehe \Go{\Here-p-126}{S. 126}) sich als Produkt der Determinante
\[\Delta(1, \omega, \omega^2) = \begin{vmatrix} 1, & \omega, & \omega^2 \\ 1, & \omega', & \omega'^2 \\ 1, & \omega'', & \omega''^2 \end{vmatrix} = -(\omega - \omega')(\omega - \omega'')(\omega' - \omega'')\]
in eine rationale Zahl darstellen muß. Darnach muß dann die De\Pg{131}terminante $\Delta(1, \omega, \omega^2)$ notwendig $\neq 0$ und also müssen die Zahlen $\omega$, $\omega'$, $\omega''$ untereinander verschieden sein. Ist umgekehrt die letztere Bedingung erfüllt und damit auch $\Delta(1, \omega, \omega^2) \neq 0$, so ist die besagte lineare Darstellung von $1$, $\theta$, $\theta^2$ durch $1$, $\omega$, $\omega^2$ dann immer möglich und daher der Rationalitätsbereich $K(\omega)$ mit dem Körper $K(\theta)$ identisch.

Jetzt sei eine ganze rationale Zahl $D \neq 0$ vorgelegt; wir fragen, ob es kubische Körper mit der Diskriminante $D$ gibt. Nehmen wir an, es sei $K(\theta)$ ein solcher Körper, $\omega_1$, $\omega_2$, $\omega_3$ eine Basis in demselben, $\xi = x\omega_1 + y\omega_2 + z\omega_3$ die zugehörige Basisform; ferner seien $\eta$, $\zeta$ nach \FR{4-8}{(8)} die dem $\xi$ entsprechenden Basisformen in den zu $K(\theta)$ konjugierten Körpern.

Ist $D > 0$, sind also $\xi$, $\eta$, $\zeta$ sämtlich reelle Formen, dann gibt es nach dem Satze auf \Go{\Here-p-19}{Seite 19} rationale ganze Werte $x$, $y$, $z$, die nicht sämtlich verschwinden und für welche
\FA{4-16}\[|\xi| < 1, \quad |\eta| < 1, \quad \frac{|\zeta|}{\sqrt{D}} \leq 1 \tag{16}\]
wird; andererseits muß für diese Werte $x$, $y$, $z$
\FA{4-17}\[|\xi\eta\zeta| \geq 1 \tag{17}\]
sein; daher wird zugleich notwendig
\[|\zeta| > 1\]
und also $\zeta$ sicherlich von $\xi$ und $\eta$ verschieden ausfallen. Infolgedessen\footnote{Von selbst kann nunmehr auch nicht $\xi = \eta$ sein. Denn die Gleichung $(t - \xi)(t - \eta)(t - \zeta) = 0$ ist entweder irreduzibel und sind $\xi$, $\eta$, $\zeta$ durchweg verschieden, oder es ist wenigstens eine Wurzel darunter rational und dann gilt $\xi = \eta = \zeta$.} wird die erhaltene ganze Zahl $\xi$ nach dem kurz vorhin Gesagten in ihrem Rationalitätsbereich $K(\xi)$ den Körper $K(\theta)$ vollständig erzeugen. Nun folgen aus den Ungleichungen \FR{4-16}{(16)} obere Grenzen für die Beträge der rationalen ganzen Koeffizienten in der Gleichung
\[(t - \xi)(t - \eta)(t - \zeta) = 0,\]
hierin unter $\xi$, $\eta$, $\zeta$ die eben ermittelten speziellen Werte verstanden; für diese Gleichung und also auch für den Wert von $\xi$ hierin kommen darnach bei gegebenem $D$ von vornherein nur eine endliche Anzahl von Möglichkeiten in Betracht; daher kann es auch nur eine endliche Anzahl von kubischen Körpern mit der positiven Diskriminante $D$ geben.

Im Falle $D < 0$ seien $\xi = \frac{\varphi + i\psi}{\sqrt{2}}$, $\eta = \frac{\varphi - i\psi}{\sqrt{2}}$ die zwei imaginären und $\zeta$ die reelle der drei konjugierten Basisformen. Wir wen\Pg{132}den den erwähnten Satz von \Go{\Here-p-19}{S. 19} diesmal auf die Formen $\varphi$, $\frac{\psi}{\sqrt{-D}}$, $\zeta$, unter Auszeichnung der zweiten Form, an; darnach gibt es ganze rationale Werte $x$, $y$, $z$, die nicht sämtlich verschwinden und
\FA{4-18}\[|\varphi| < 1, \quad \frac{|\psi|}{\sqrt{-D}} \leq 1, \quad |\zeta| < 1 \tag{18}\]
ergeben. Andererseits wird für diese Werte $x$, $y$, $z$
\[|\xi\eta\zeta| \geq 1\]
sein, und darin haben wir
\[|\xi| = |\eta| = \sqrt{\frac{\varphi^2 + \psi^2}{2}}.\]
Hieraus folgt, mit Rücksicht auf die dritte der Ungleichungen \FR{4-18}{(18)},
\[|\xi| = |\eta| > 1\]
und alsdann, mit Rücksicht auf die erste der Ungleichungen \FR{4-18}{(18)},
\[|\psi| > 1;\]
es sind daher $\xi$ und $\eta$ untereinander verschieden, andererseits beide von $\zeta$ verschieden, so daß die erhaltene Zahl $\xi$ in ihrem Rationalitätsbereiche den Körper $K(\theta)$ vollständig erzeugen wird. Hieraus folgt auf Grund derselben Überlegung, wie vorhin, die Richtigkeit des zu beweisenden Satzes.

Bei Körpern höheren als dritten Grades wird der Beweis des zu \Go{\Here-th-t-XXXII}{XXXII} analogen Satzes denselben Gedankengang befolgen. Nur kommt da, wenn man nach den zur Erzeugung eines Körpers geeigneten Zahlen desselben fragt, deutlicher als schon vorhin noch ein besonderer Umstand in Betracht, der jetzt an dem Beispiel eines Körpers vierten Grades beleuchtet werden möge. Dieser entspringe aus einer Zahl $\theta$ und es seien $\theta'$, $\theta''$, $\theta'''$ die übrigen Wurzeln der irreduziblen Gleichung für $\theta$; $\omega = \chi(\theta)$ sei eine Zahl in $K(\theta)$ und die dazu konjugierten Zahlen seien $\omega' = \chi(\theta')$, $\omega'' = \chi(\theta'')$, $\omega''' = \chi(\theta''')$. Finden sich unter diesen vier Zahlen irgendwie zwei gleiche, so wird die biquadratische rationalzahlige Gleichung, der diese Zahlen genügen,
\[F(t) = (t - \omega)(t - \omega')(t - \omega'')(t - \omega''') = 0\]
reduzibel. Ist nun $g(t)$ irgend ein irreduzibler Faktor der linken Seite und etwa so, daß für ihn
\[g(\omega) = g[\chi(\theta)] = 0\]
ist, so folgt dann, da die Gleichung mit den Wurzeln $\theta$, $\theta'$, $\theta''$, $\theta'''$ irreduzibel ist, auch
\[g[\chi(\theta')] = g(\omega') = 0, \quad g[\chi(\theta'')] = g(\omega'') = 0, \quad g[\chi(\theta''')] = g(\omega''') = 0,\]
\Pg{133}so daß notwendig jeder irreduzible Faktor von $F(t)$ auf $g(t)$ hinauskommt, daher $F(t)$ \emph{als eine Potenz von} $g(t)$ erscheint. Wenn also unter den Werten $\omega$, $\omega'$, $\omega''$, $\omega'''$ sich zwei gleiche finden, so kommt jeder Wert darunter gleich oft vor, also insbesondere $\omega$ selbst notwendig mehr als einmal. Um sicher zu sein, daß $K(\omega)$ mit $K(\theta)$ identisch ist, genügt es danach festzustellen, daß die \emph{eine} Zahl $\omega$ von \emph{jeder} der zu ihr konjugierten verschieden ist.

Diese Überlegung gilt analog für Körper beliebig hohen Grades. Ein Körper von einem Grade $n$ wird durch eine beliebige solche unter seinen Zahlen, die von den sämtlichen $n - 1$, zu ihr bezüglich des Körpers konjugierten Zahlen verschieden ist, vollständig erzeugt.

Um nun den Satz \Go{\Here-th-t-XXXII}{XXXII} für einen Körper beliebigen Grades $n$ zu erzielen, kann man ähnlich, wie bei kubischen Körpern, verfahren, unter Anwendung des Satzes, daß man bei $n$ reellen linearen Formen mit der Determinante $1$ durch gewisse ganzzahlige rationale Werte der Variablen, die nicht alle verschwinden, $n - 1$ Formen dem Betrage nach $< 1$ und die $n$-te noch $\leq 1$ machen kann. Dabei hat man, von den Basisformen der $n$ konjugierten Körper ausgehend, entweder, wie bei kubischen Körpern mit positiver Diskriminante, die Basisform irgend eines reellen Körpers oder, wie bei kubischen Körpern mit negativer Diskriminante, den imaginären Teil der Basisform eines komplexen Körpers mit geeignetem Faktor als die $n$-te Form einzurichten, um dann mit Sicherheit auf eine Zahl des vorgelegten Körpers zu kommen, die von allen zu ihr konjugierten verschieden ist.

\setcounter{footnote}{0}\PaperStart{52}{§ 6. Einheiten}
\SecTitle{§~6.}{Einheiten.}

Unter einer \emph{Einheit} versteht man eine ganze algebraische Zahl, deren reziproker Wert ebenfalls eine ganze Zahl ist.

Es ist einleuchtend, daß ein Produkt beliebig vieler Einheiten, ebenso eine Potenz einer Einheit mit beliebigem rationalem ganzem Exponenten stets ebenfalls eine Einheit ist.

Genügt eine Zahl $\varepsilon$ einer irreduziblen Gleichung
\[a_0 \varepsilon^l + a_1 \varepsilon^{l-1} + \cdots + a_{l-1} \varepsilon + a_l = 0, \qquad (a_0 > 0)\]
deren Koeffizienten ganze rationale Zahlen sind, so ist die daraus folgende Gleichung für $1/\varepsilon$,
\[a_l \left(\frac{1}{\varepsilon}\right)^l + a_{l-1} \left(\frac{1}{\varepsilon}\right)^{l-1} + \cdots + a_1 \varepsilon + a_0 = 0\Sic{15}\]
ebenfalls irreduzibel; wenn nun $\varepsilon$ eine ganze Zahl ist, so haben wir $a_0 = 1$, und wenn $1/\varepsilon$ ebenfalls eine ganze Zahl ist, gleichzeitig $a_l = \pm 1$. Mit $\varepsilon$ zugleich sind dann alle Wurzeln der Gleichung Einheiten.

\setcounter{footnote}{0}\PaperStart{53}{§ 7. Einheitswurzeln in einem Zahlkörper}
\SecTitle{\Pg{134}§~7.}{\Example{23}Einheitswurzeln in einem Zahlkörper.}

Es sei $\varepsilon$ eine Einheit in einem Körper $K(\theta)$, den wir diesmal als biquadratischen Körper annehmen wollen; $\varepsilon'$, $\varepsilon''$, $\varepsilon'''$ seien die zu $\varepsilon$ konjugierten Zahlen bzw. in den zu $K(\theta)$ konjugierten Körpern $K(\theta')$, $K(\theta'')$, $K(\theta''')$; alsdann sind $1/\varepsilon'$, $1/\varepsilon''$, $1/\varepsilon'''$ zu $1/\varepsilon$ konjugiert und daher ebenfalls ganze Zahlen, mithin stellen auch $\varepsilon'$, $\varepsilon''$, $\varepsilon'''$ Einheiten vor. Da nun $\varepsilon\varepsilon'\varepsilon''\varepsilon'''$ und $1/\varepsilon\varepsilon'\varepsilon''\varepsilon'''$ ganze und zugleich rationale, folglich ganze rationale Zahlen sind, so muß notwendig
\FA{4-19}\[\operatorname{Nm} \varepsilon = \varepsilon\varepsilon'\varepsilon''\varepsilon''' = \pm 1 \tag{19}\]
sein. Die letztere Relation ist nun entweder so möglich, daß jede der vier konjugierten Einheiten dem Betrage nach $= 1$ ist, oder so, daß ein Teil darunter dem Betrage nach $> 1$, ein anderer Teil $< 1$ ist.

Wir wollen uns zunächst mit den Einheiten spezieller Art beschäftigen, für welche alle konjugierten Werte Beträge $1$ haben. Ist eine der konjugierten Einheiten dabei reell, so ist sie notwendig $+ 1$ oder $- 1$ und daher sind dann auch die zu ihr konjugierten Einheiten sämtlich $= + 1$ resp. sämtlich $= - 1$. Die zwei Werte $\pm 1$ kommen offenbar unter den Einheiten eines jeden Körpers vor, und wenn der Körper reell ist, so sind dies die einzigen in ihm vorhandenen Einheiten von der speziellen hier betrachteten Art. Dagegen kann es in einem komplexen Körper unter Umständen außer diesen zwei noch weitere, komplexe Einheiten von jener speziellen Art geben.

\AtKey{\Here-th-t-XXXIII}XXXIII. Wir werden nun beweisen, \emph{daß die Anzahl sämtlicher im Körper vorhandener Einheiten von der besonderen Art, daß sie mit allen konjugierten Einheiten Beträge $1$ aufweisen, stets endlich ist, ferner, daß diese besonderen Einheiten lauter Einheitswurzeln sind, d. h. Zahlen, welche zu bestimmten ganzzahligen Exponenten erhoben $1$ ergeben.}

Für den Beweis nehmen wir $K(\theta)$, wie oben, als biquadratischen, und zwar als einen komplexen Körper an; der Beweis wird sich ohne weiteres auf Körper beliebigen Grades übertragen lassen. Denken wir uns in $K(\theta)$ irgend zwei Einheiten $\varepsilon$, $\eta$ derart, daß für sie und die dazu konjugierten Werte
\FA{4-20}\[|\varepsilon| = 1, \; |\varepsilon'| = 1, \; |\varepsilon''| = 1, \; |\varepsilon'''| = 1, \tag{20}\]
\FA{4-21}\[|\eta| = 1, \; |\eta'| = 1, \; |\eta''| = 1, \; |\eta'''| = 1 \tag{21}\]
gelte, und nehmen wir an, es sei $\eta$ nicht nur von $\varepsilon$, sondern auch von $- \varepsilon$ verschieden; dann wird auch $\eta' \neq \pm \varepsilon'$, $\eta'' \neq \pm \varepsilon''$, $\eta''' \neq \pm \varepsilon'''$ sein.\footnote{Hieraus ist evident, daß zugleich mit dem angenommenen komplexen $K(\theta)$ auch alle dazu konjugierten Körper komplex zu denken sind, wofern überhaupt komplexe Einheiten jener besonderen Art in $K(\theta)$ möglich sein sollen; denn wäre z. B. $K(\theta''')$ reell, so wären darin notwendig nur die zwei Einheiten $+ 1$ und $- 1$ vorhanden, es könnte also nicht $\eta''' \neq \pm \varepsilon'''$ sein.} Alsdann ist \Pg{135}
\[0 < \frac{|\eta - \varepsilon|}{2} < \frac{|\eta| + |\varepsilon|}{2} = 1\]
und ebenso sind die Größen $\frac{|\eta' - \varepsilon'|}{2}$, $\frac{|\eta'' - \varepsilon''|}{2}$, $\frac{|\eta''' - \varepsilon'''|}{2}$ sämtlich $> 0$ und $< 1$. Infolgedessen ist weiter
\[0 < \left| \operatorname{Nm} \frac{\eta - \varepsilon}{2} \right| < 1\]
und es kann daher $\frac{1}{2}(\eta - \varepsilon)$ keine ganze Zahl sein. Stellen wir also $\varepsilon$, $\eta$ durch eine Basisform des Körpers dar, etwa
\[\begin{aligned} \varepsilon &= p\omega_1 + q\omega_2 + r\omega_3 + s\omega_4, \\ \eta &= p^*\omega_1 + q^*\omega_2 + r^*\omega_3 + s^*\omega_4, \end{aligned}\]
worin $p, q, \ldots, s^*$ ganze rationale Zahlen sind, so dürfen sich hier die Größen $\frac{p^* - p}{2}$, $\frac{q^* - q}{2}$, $\frac{r^* - r}{2}$, $\frac{s^* - s}{2}$ nicht sämtlich als ganze Zahlen erweisen, und wenn wir sonach die echten Reste der Zahlen $p$, $q$, $r$, $s$, ebenso jene der Zahlen $p^*$, $q^*$, $r^*$, $s^*$ mod. $2$ bilden, dann müssen die beiden so erhaltenen \Example{55}Restequadrupel voneinander verschieden ausfallen. Zu einem vorgegebenen Restequadrupel von vier Zahlen $p$, $q$, $r$, $s$ mod. $2$ kann somit in der soeben gekennzeichneten Weise nur entweder ein Paar von Einheiten der betrachteten Art in $K(\theta)$ gehören, und zwar werden dies dann zwei entgegengesetzte Einheiten sein, oder es gehört zu dem Restequadrupel keine derartige Einheit in $K(\theta)$. Nun gibt es derartiger Restequadrupel im Ganzen $2^4$; dabei erscheint noch das Restequadrupel $(0, 0, 0, 0)$ ausgeschlossen, da sonst die Hälfte der ihm zugehörigen Einheit eine ganze Zahl wäre, was nicht möglich ist, indem die Norm der Hälfte einer Einheit sicher $< 1$ ist. Hieraus folgt als erstes Resultat, daß ein biquadratischer Körper gewiß nicht mehr als $2(2^4 - 1)$ Einheiten $\varepsilon$ von der Eigenschaft \FR{4-20}{(20)}, also jedenfalls nur eine endliche Anzahl solcher Einheiten enthalten kann.

Bilden wir nun aus einer derartigen Einheit $\varepsilon$ die Potenzen $1, \varepsilon, \varepsilon^2, \varepsilon^3, \ldots$, so ist jede derselben wieder eine Einheit von dem gleichen, durch \FR{4-20}{(20)} bezeichneten Charakter; wir müssen daher unter diesen unbegrenzt vielen Potenzen auch gleiche Zahlen vorfinden. Sei also etwa einmal
\[\varepsilon^h = \varepsilon^k, \quad 0 \leq h < k;\]
dann folgt daraus:
\[\varepsilon^{k-h} = 1,\]
d. h. $\varepsilon$ ist eine Einheitswurzel, was zu beweisen war.

\Pg{136}Die hier durchgeführte Abzählung der Einheiten von der Art \FR{4-20}{(20)} in einem biquadratischen Körper ist, geometrisch ausgelegt, im Wesen mit der in \Go{\Here-32}{Kap. III, § 6} vorgenommenen Abzählung der Gitterpunkte auf einem $M$-Körper gleichbedeutend.

\setcounter{footnote}{0}\PaperStart{54}{§ 8. Existenz der von Einheitswurzeln verschiedenen Einheiten in einem Körper}
\SecTitle{§~8.}{Existenz der von Einheitswurzeln verschiedenen Einheiten in einem Körper.}

Wir gehen nun zur Behandlung derjenigen Einheiten über, die keine Einheitswurzeln sind.

\emph{Mit Ausnahme der komplexen quadratischen Körper (und selbstverständlich auch des Körpers der rationalen Zahlen) enthält jeder Körper Einheiten, die nicht Einheitswurzeln sind, und zwar in unendlicher Anzahl; diese Einheiten lassen sich aber immer aus einer endlichen Anzahl gewisser unter ihnen durch bloße Anwendung der Potenzierung und Multiplikation erzeugen.}

Diesen fundamentalen Satz hat zuerst Dirichlet gegeben. Durch Verwendung der geometrischen Hilfsmittel, welche hier im zweiten und dritten Kapitel entwickelt worden sind, wird sich der Beweis des Dirichletschen Theorems sehr durchsichtig gestalten.

Wir nehmen wieder das Beispiel eines kubischen Körpers $K(\theta)$ auf; $K(\theta')$, $K(\theta'')$ seien die dazu konjugierten Körper. Von den drei Körpern ist immer wenigstens einer reell; es sei dies etwa der Körper $K(\theta)$. In $K(\theta)$ gibt es alsdann außer $+ 1$, $- 1$ keine weitere Einheit, die eine Einheitswurzel wäre (vgl. \Go{\Here-53}{§ 7}).

Es sei zunächst $K(\theta)$ ein Körper mit positiver Diskriminante, so daß auch $K(\theta')$ und $K(\theta'')$ reell sind. Wir bilden konjugierte Basisformen in diesen drei Körpern,
\FA{4-22}\[\begin{aligned} \xi &= x\omega_1 + y\omega_2 + z\omega_3, \\ \eta &= x\omega_1' + y\omega_2' + z\omega_3', \\ \zeta &= x\omega_1'' + y\omega_2'' + z\omega_3'', \end{aligned} \tag{22}\]
beziehen mittels derselben die ganzen Zahlen in diesen Körpern in bekannter Weise auf das Gitter in $x$, $y$, $z$ (vgl. \Go{\Here-48}{§ 2}) und betrachten in dem letzteren das von den sechs Ebenen
\FA{4-23}\[\xi = \pm 1, \quad \eta = \pm 1, \quad \zeta = \pm 1 \tag{23}\]
begrenzte Parallelepiped (\Go{\Here-fig-68}{Fig. 68}). Dieses Parallelepiped kann im Inneren außer dem Mittelpunkte keinen weiteren Gitterpunkt enthalten; denn drei ganze konjugierte Zahlen \FR{4-22}{(22)}, wenn sie von Null verschieden sind, können nicht sämtlich dem Betrage nach $< 1$ sein, indem sonst der Betrag ihrer Norm $|\xi\eta\zeta|$, $> 0$ und $< 1$ werden würde, \Pg{137}was ausgeschlossen ist. Auf der Begrenzung unseres Parallelepipeds werden sich in zwei gegenüberliegenden Eckpunkten Gitterpunkte, etwa $(x_0, y_0, z_0)$ und $(-x_0, -y_0, -z_0)$, befinden; diese entsprechen nämlich den zwei einzigen Einheitswurzeln in $K(\theta)$,
\[\pm (x_0\omega_1 + y_0\omega_2 + z_0\omega_3) = \pm 1,\]
resp. diesen selben Einheitswurzeln in $K(\theta')$, $K(\theta'')$. Da ferner jede ganze Zahl in einem Körper nur auf eine Weise durch eine Basisform mit rationalen Argumenten darstellbar ist, so kann auch keine Seitenfläche des Parallelepipeds mehr als nur einen Gitterpunkt enthalten; infolgedessen werden jene zwei Eckpunkte die einzigen Gitterpunkte außer $O$ im Parallelepiped sein.

Um nun zu einer ersten solchen Einheit in $K(\theta)$, welche keine Einheitswurzel ist, zu gelangen, entfernen wir die zwei Seitenflächen $\xi = \pm 1$ des Parallelepipeds parallel mit sich selbst und zueinander symmetrisch in bezug auf $O$ von dem Parallelepiped kontinuierlich fort, und zwar so, daß sie beständig im Inneren der von den Ebenen $\eta = \pm 1$, $\zeta = \pm 1$ begrenzten parallelepipedischen Röhre bleiben, --- so lange bis eine davon, etwa die frühere Seitenfläche $\xi = 1$, innerhalb der Röhre auf einen neuen Gitterpunkt, $(x_1, y_1, z_1)$, stößt, was infolge des Satzes \Go{\Here-th-t-X}{X} (\Go{\Here-p-60}{S. 60}) sich notwendig einmal ereignen muß; der erhaltene Gitterpunkt $(x_1, y_1, z_1)$ liefert eine zugehörige ganze Zahl
\[\xi_1 = x_1\omega_1 + y_1\omega_2 + z_1\omega_3\]
und dazu konjugierte Zahlen $\eta_1$, $\zeta_1$. Gleichzeitig mit diesem Gitterpunkte kann nun kein weiterer in die besagte Seitenfläche hineinfallen, denn sonst wäre dieselbe Zahl $\xi_1$ auf zwei verschiedene Arten durch die Basisform $\xi$ mit rationalen $x, y, z$ dargestellt. Der Gitterpunkt $(x_1, y_1, z_1)$ liegt dabei notwendig im Inneren der Seitenfläche $\xi = \xi_1$, d. h. es ist $|\eta_1| < 1$, $|\zeta_1| < 1$; denn läge er auf dem Rande derselben, wäre also eine der Zahlen $\eta_1$, $\zeta_1$ gleich $1$ oder $-1$, so würde dies zu einer neuen Darstellung von $1$ resp. $-1$ durch eine der Basisformen \FR{4-22}{(22)} mittels rationaler $x, y, z$ führen. Andererseits liegt $(x_1, y_1, z_1)$ in keiner Mittellinie der besagten Seitenfläche, d. h. es ist $\eta_1 \neq 0$, $\zeta_1 \neq 0$; denn drei konjugierte Zahlen sind entweder alle $= 0$ oder alle $\neq 0$. Gleichzeitig haben wir die Seitenfläche $\xi = -1$ entsprechend vom Parallelepiped entfernt, bis sie durch den Gitterpunkt $(-x_1, -y_1, -z_1)$ geht. Wenn wir nunmehr noch die vier Seitenflächen $\eta = \pm 1$, $\zeta = \pm 1$ parallel mit sich gegen das Innere des zuletzt entstandenen Parallelepipeds soweit heranziehen, bis jede derselben durch den ihr näheren der zwei Gitterpunkte $(x_1, y_1, z_1)$, $(-x_1, -y_1, -z_1)$ geht, dann schließen die Ebenen
\FA{4-24}\[\xi = \pm \xi_1, \quad \eta = \pm \eta_1, \quad \zeta = \pm \zeta_1 \tag{24}\]
\Pg{138}wieder ein Parallelepiped ein, welches die bezeichneten zwei Gitterpunkte zu gegenüberliegenden Ecken hat, außer diesen aber und dem Mittelpunkte keine weiteren Gitterpunkte enthält. Infolgedessen ist das in den $x$\nobreakdash-, $y$\nobreakdash-, $z$-Koordinaten berechnete Volumen dieses neuen Parallelepipeds nach dem Satze \Go{\Here-th-t-X}{X} (und XI) im dritten Kapitel $< 8$; dieses Volumen beträgt aber
\[\iiint dx\,dy\,dz = \frac{1}{\sqrt{D}} \iiint d\xi\,d\eta\,d\zeta = \frac{8\,|\xi_1\eta_1\zeta_1|}{\sqrt{D}};\]
sonach ist
\[|\xi_1\eta_1\zeta_1| < \sqrt{D}.\]

Nun entfernen wir weiter die Seitenflächen $\xi = \pm \xi_1$ in ähnlicher Weise wie vorhin vom Parallelepiped \FR{4-24}{(24)} fort, bis die erste davon auf einen neuen Gitterpunkt $(x_2, y_2, z_2)$ stößt. Es treten sodann den vorigen ganz analoge Verhältnisse ein und wir erhalten aus $(x_2, y_2, z_2)$ mittels \FR{4-22}{(22)} drei konjugierte ganze Zahlen $\xi_2$, $\eta_2$, $\zeta_2$ in den drei vorliegenden Körpern von der Eigenschaft, daß
\[|\xi_1| < |\xi_2|, \quad |\eta_1| > |\eta_2|, \quad |\zeta_1| > |\zeta_2|, \quad |\xi_2\eta_2\zeta_2| < \sqrt{D}\]
ist. Diesen Vorgang können wir beliebig oft wiederholen; ein Halt kann ihm nicht geboten werden, da für jeden Gitterpunkt, auf den wir nach und nach kommen, stets $\eta \neq 0$ und $\zeta \neq 0$ wird.
\Figs{\Fig{68}{Ein Parallelepiped um den Mittelpunkt $O$ mit den gegenüberliegenden Ecken $(\xi_0, \eta_0, \zeta_0)$ und $(-\xi_0, -\eta_0, -\zeta_0)$, durchsetzt von einem schmaleren, nach oben und unten herausragenden Parallelepiped mit den gegenüberliegenden Ecken $(\xi_1, \eta_1, \zeta_1)$ und $(-\xi_1, -\eta_1, -\zeta_1)$, dazu die drei teils gestrichelten Achsen $\xi$, $\eta$, $\zeta$ durch $O$.}}

Wir erhalten auf diese Weise eine unendliche Folge von Tripeln konjugierter Zahlen $\xi_h$, $\eta_h$, $\zeta_h$ von der Eigenschaft, daß
\FA{4-25}\[\left.\begin{gathered} |\xi_h| < |\xi_{h+1}|, \\ |\eta_h| > |\eta_{h+1}|, \quad |\zeta_h| > |\zeta_{h+1}|, \end{gathered}\right\} \tag{25}\]
\FA{4-26}\[\begin{gathered} |\xi_h\eta_h\zeta_h| < \sqrt{D} \\ (h = 0, 1, 2, 3, \ldots) \end{gathered} \tag{26}\]
ist. Wegen \FR{4-26}{(26)} müssen sich nun unter diesen Tripeln unendlich viele befinden, welche einen gleichen Zahlenwert, etwa $N$, als Norm haben. Wir betrachten nun in den Darstellungen aller solcher die Norm $N$ aufweisender Zahlen $\xi_h$ durch die Basisform $\xi$ die echten Reste der Koeffizienten $x_h$, $y_h$, $z_h$ modulo $N$; dann ist klar, da die Anzahl der verschiedenen unter den so herauskommenden Restetripeln jedenfalls endlich $(\leq N^3)$ ist, daß wir unter den besagten $\xi_h$ gewiß einmal auch zwei Zahlen \Pg{139}
\[\begin{gathered} \xi_k = x_k\omega_1 + y_k\omega_2 + z_k\omega_3, \\ \xi_l = x_l\omega_1 + y_l\omega_2 + z_l\omega_3 \\ (k < l) \end{gathered}\]
mit genau identischen derartigen Restetripeln antreffen müssen, so daß also die drei Quotienten
\[\frac{x_l - x_k}{N}, \quad \frac{y_l - y_k}{N}, \quad \frac{z_l - z_k}{N}\]
ganze rationale Zahlen sind und infolgedessen die Größe
\[\omega = \frac{\xi_l - \xi_k}{N}\]
eine ganze Zahl ist. Alsdann haben wir:
\[\frac{\xi_l}{\xi_k} = 1 + \frac{N}{\xi_k}\omega = 1 + \eta_k\zeta_k\omega,\]
also ist die Zahl $\varepsilon = \xi_l/\xi_k$ ebenfalls eine ganze Zahl und dabei ist
\[\operatorname{Nm} \varepsilon = \frac{N}{N} = 1;\]
folglich \emph{ist $\varepsilon$ eine Einheit in $K(\theta)$ und $\eta_l/\eta_k = \varepsilon'$, $\zeta_l/\zeta_k = \varepsilon''$ sind die dazu konjugierten Einheiten in $K(\theta')$ resp. $K(\theta'')$.} Dabei gilt wegen \FR{4-25}{(25)}
\FA{4-27}\[|\varepsilon| > 1, \quad |\varepsilon'| < 1, \quad |\varepsilon''| < 1, \tag{27}\]
also ist diese Einheit sicher keine Einheitswurzel.

Die Rolle, welche bei dieser Betrachtung den Seitenflächen $\xi = \pm 1$ des Parallelepipeds \FR{4-23}{(23)} zukam, kann auch den Seitenflächen $\eta = \pm 1$ oder jenen $\zeta = \pm 1$ zugewiesen werden. Anstatt der vorhin erhaltenen Einheit $\varepsilon$, welche den Bedingungen \FR{4-27}{(27)} genügt, gewinnt man bei der ersteren dieser zwei Modifikationen eine solche Einheit $\varepsilon$, welche den Ungleichungen
\FA{4-28}\[|\varepsilon| < 1, \quad |\varepsilon'| > 1, \quad |\varepsilon''| < 1 \tag{28}\]
genügt, bei der anderen eine solche Einheit $\varepsilon$, welche den Ungleichungen
\FA{4-29}\[|\varepsilon| < 1, \quad |\varepsilon'| < 1, \quad |\varepsilon''| > 1 \tag{29}\]
genügt.

Damit ist bewiesen, daß \emph{jeder kubische Körper mit positiver Diskriminante Einheiten besitzt, die keine Einheitswurzeln sind, und daß er speziell auch drei solche Einheiten enthält, die nebst ihren konjugierten bzw. den Ungleichungen \FR{4-27}{(27)}, \FR{4-28}{(28)}, \FR{4-29}{(29)} genügen.}

Ist jetzt $K(\theta)$ ein reeller kubischer Körper mit negativer Diskriminante $D$, so ist von den entsprechenden Basisformen \FR{4-22}{(22)} die Form $\xi$ reell, die Formen $\eta$, $\zeta$ dagegen sind konjugiert-komplex, also stets $|\eta| = |\zeta|$. Die Gleichungen \Pg{140}
\[-1 \leq \xi \leq 1, \quad |\eta| \leq 1\]
stellen dann den Bereich eines elliptischen Zylinders dar (vgl. \Go{\Here-34}{Kap. III, § 8}), und zwar sind die Ebenen der Grundflächen desselben durch
\[\xi = \pm 1,\]
die Mantelfläche durch
\[\eta\zeta = 1\]
gegeben (\Go{\Here-fig-69}{Fig. 69}). Auf den Schnitträndern der Grundflächen und der Mantelfläche liegen zwei Gitterpunkte, $(x_0, y_0, z_0)$, $(-x_0, -y_0, -z_0)$, so daß
\[\pm (x_0\omega_1 + y_0\omega_2 + z_0\omega_3) = \pm 1\]
und das entsprechende für die dazu konjugierten Formen gilt. Außer diesen zwei Gitterpunkten können die Grundflächen des Zylinders keine weiteren Gitterpunkte enthalten, da die Zahl $1$ nur auf eine Weise durch die Basisform $\xi$ mittels rationaler $x, y, z$ darstellbar ist, und auch sonst kann der Zylinder außer dem Nullpunkte keinen weiteren Gitterpunkt enthalten, da für einen solchen $|\xi\eta\zeta| < 1$ wäre, was zu dem schon oben erwähnten Widerspruche führen würde.

Wir entfernen nun die zwei Grundflächen des Zylinders parallel mit sich selbst vom Nullpunkte nach beiden Seiten in symmetrischer Weise kontinuierlich fort, derart, daß sie beständig innerhalb der zylindrischen Röhre $\eta\zeta = 1$ bleiben, --- so lange, bis sie innerhalb der Röhre, also im Gebiete $|\eta| < 1$ auf neue Gitterpunkte $(x_1, y_1, z_1)$, $(-x_1, -y_1, -z_1)$ bzw. stoßen. Sind $\xi_1$, $\eta_1$, $\zeta_1$ resp. $-\xi_1$, $-\eta_1$, $-\zeta_1$ die diesen letzteren entsprechenden, sicher von Null verschiedenen Zahlen in den vorliegenden drei konjugierten Körpern, so erkennen wir, daß
\[1 < |\xi_1|, \quad 1 > |\eta_1| > 0\]
ist. Dabei ist der neu entstandene Zylinder wieder ein $M$-Körper; ziehen wir nun die Mantelfläche desselben zu einer mit ihr homothetischen Fläche soweit zusammen, daß die neue Fläche durch die Punkte $(x_1, y_1, z_1)$, $(-x_1, -y_1, -z_1)$ geht, so wird der zuletzt entstehende Zylinder, gegeben durch die Ungleichungen
\[-\xi_1 \leq \xi \leq \xi_1, \quad |\eta| \leq |\eta_1|,\]
wieder ein $M$-Körper sein und sonach führt die Betrachtung des Volumens dieses Körpers in bekannter Weise zur Ungleichung
\[|\xi_1\eta_1\zeta_1| < \frac{2}{\pi}\sqrt{D}\Sic{16}.\]

Die fortgesetzte Wiederholung des dargestellten Vorgangs liefert alsdann eine unbegrenzte Folge von nie verschwindenden ganzen \Pg{141}Zahlen $\xi_h$, $\eta_h$, $\zeta_h$ in den drei konjugierten Körpern, von der Eigenschaft, daß
\[\begin{gathered} |\xi_h| < |\xi_{h+1}|, \\ |\eta_h| > |\eta_{h+1}|, \\ (|\zeta_h| > |\zeta_{h+1}|,) \\ |\xi_h \eta_h \zeta_h| < \frac{2}{\pi} \sqrt{D}\Sic{17} \\ (h = 0, 1, 2, 3, \ldots) \end{gathered}\]
ist, und aus diesen Zahlen läßt sich in derselben Weise, wie im Falle eines kubischen Körpers mit positiver Diskriminante, ein Tripel derartiger konjugierter Einheiten $\varepsilon$, $\varepsilon'$, $\varepsilon''$ in den Körpern $K(\theta)$, $K(\theta')$, $K(\theta'')$ ableiten, daß
\FA{4-30}\[|\varepsilon| > 1, \quad |\varepsilon'| < 1, \quad |\varepsilon''| < 1 \tag{30}\]
ist.
\Figs{\Fig{69}{Zwei ineinander geschobene Zylinder um die schräg liegende $\xi$-Achse mit dem Mittelpunkt $O$, dazu die Achsen $\xi$, $\eta$, $\zeta$, der weitere, kürzere Zylinder mit den Randpunkten $(\xi_0, \eta_0, \zeta_0)$ und $(-\xi_0, -\eta_0, -\zeta_0)$, der engere, längere mit den Randpunkten $(\xi_1, \eta_1, \zeta_1)$ und $(-\xi_1, -\eta_1, -\zeta_1)$.}}

Verfolgt man nun den beschriebenen Vorgang in umgekehrter Richtung, indem man bei einem vorliegenden Zylinder, der außer $O$ nur auf den Schnitträndern des Mantels mit den Grundflächen Gitterpunkte enthält, zunächst die Mantelfläche solange homothetisch ausdehnt, bis sie zwischen den Grundflächen auf neue Gitterpunkte stößt, sodann die Grundflächen gegen den Nullpunkt heranzieht, bis wieder nur auf den Schnitträndern von Mantel und Grundflächen Gitterpunkte bleiben, und indem man hernach diesen Prozeß entsprechend unbegrenzt fortsetzt, so gelangt man zu einem Tripel solcher Einheiten $\varepsilon$, $\varepsilon'$, $\varepsilon''$, wofür
\FA{4-31}\[|\varepsilon| < 1, \quad |\varepsilon'| > 1, \quad |\varepsilon''| > 1 \tag{31}\]
ist.

So zeigt es sich, daß auch \emph{jeder kubische Körper mit negativer Diskriminante außer Einheitswurzeln (die übrigens diesmal wiederum durch $\pm 1$ schon erschöpft werden) noch andere Einheiten enthält, welche keine Einheitswurzeln sind, und dabei speziell auch zwei solche Einheiten enthält, die nebst ihren konjugierten bzw. den Ungleichungen} \FR{4-30}{(30)}, \FR{4-31}{(31)} \emph{genügen.}

Es sei noch bemerkt, daß aus einer solchen Einheit $\varepsilon$ in einem kubischen Körper, welche nebst ihren konjugierten irgend einem der Ungleichungssysteme \FR{4-27}{(27)}, \FR{4-28}{(28)}, \FR{4-29}{(29)}, bzw. \FR{4-30}{(30)}, \FR{4-31}{(31)} genügt, durch Erhebung in die 2te, 3te, \ldots Potenz lauter verschiedene und dabei lauter derartige Einheiten entstehen, die nebst ihren konjugierten demselben Ungleichungssystem, wie $\varepsilon$ mit den konjugierten, genügen. Daß dem so ist, ist ohne weiteres klar.

\Pg{142}Die hier durchgeführten geometrischen Betrachtungen lassen sich ohne weiteres auf Räume beliebig vieler Dimensionen übertragen und führen zu analogen Resultaten für Zahlkörper beliebigen $n$-ten Grades. Das allgemeine Ergebnis lautet:

\AtKey{\Here-th-t-XXXIV}XXXIV. \emph{In einem algebraischen Zahlkörper $n$-ten Grades gibt es immer außer den in endlicher Anzahl vorhandenen Einheitswurzeln noch andere Einheiten, die keine Einheitswurzeln sind; speziell gibt es im Körper immer eine solche Einheit, welche selbst einen Betrag $> 1$ hat, während die zu ihr konjugierten Zahlen in den konjugierten Körpern, --- abgesehen jedoch von dem konjugiert-komplexen Körper, falls der gegebene Körper komplex ist, --- lauter Beträge $< 1$ haben. Eine Ausnahme von diesem Satze bilden nur die quadratischen Körper mit negativer Diskriminante, sowie der Körper der rationalen Zahlen; diese Körper besitzen außer Einheitswurzeln keine weiteren Einheiten.}

Die aus diesem Satze für den Zusammenhang zwischen den Einheiten eines und desselben Körpers hervorgehenden Konsequenzen werden im nächsten Paragraphen zum Vorschein kommen und entsprechend präzisiert werden.

\setcounter{footnote}{0}\PaperStart{55}{§ 9. Zusammenhang zwischen den Einheiten eines Körpers}
\SecTitle{§~9.}{Zusammenhang zwischen den Einheiten eines Körpers.}

Wir werden nun zeigen, daß \emph{sämtliche Einheiten eines Körpers sich als Produkte von Potenzen einer bestimmten endlichen Anzahl geeignet gewählter unter ihnen mit ganzzahligen Exponenten darstellen lassen.} Auch diese Tatsache läßt sich am einfachsten durch eine geometrische Betrachtung erschließen. Da es aber im vorliegenden Falle eine zu weitgehende Spezialisierung bedeuten würde, wollten wir die Entwicklungen, wie bisher, auf kubische Körper beschränken, --- dadurch würde manches wesentliche Moment verloren gehen, --- so wollen wir diesmal unsere Ausführungen an den Fall eines biquadratischen Körpers knüpfen.

Wir nehmen als Beispiel zuerst einen reellen biquadratischen Körper $K(\theta)$ an, welcher zu konjugierten Körpern ebenfalls lauter reelle Körper $K(\theta')$, $K(\theta'')$, $K(\theta''')$ habe. Mit denselben Mitteln, wie im Falle eines kubischen Körpers mit positiver Diskriminante, können wir in $K(\theta)$ die Existenz von derartigen vier Einheiten $\varepsilon_1$, $\varepsilon_2$, $\varepsilon_3$, $\varepsilon_4$ nachweisen, daß
\[\begin{array}{llll} |\varepsilon_1| > 1, & |\varepsilon_1'| < 1, & |\varepsilon_1''| < 1, & |\varepsilon_1'''| < 1, \\ |\varepsilon_2| < 1, & |\varepsilon_2'| > 1, & |\varepsilon_2''| < 1, & |\varepsilon_2'''| < 1, \\ |\varepsilon_3| < 1, & |\varepsilon_3'| < 1, & |\varepsilon_3''| > 1, & |\varepsilon_3'''| < 1, \\ |\varepsilon_4| < 1, & |\varepsilon_4'| < 1, & |\varepsilon_4''| < 1, & |\varepsilon_4'''| > 1 \end{array}\]
\Pg{143}wird (s. das allgemeine Theorem \Go{\Here-th-t-XXXIV}{XXXIV}). Wir werden nun zeigen, daß \emph{beliebige drei unter solchen vier Einheiten zu einer Darstellung sämtlicher Einheiten in $K(\theta)$ in der oben genannten Weise alsbald hinführen.}

Zu diesem Zwecke bilden wir für irgend drei unter den vier Einheiten, etwa für $\varepsilon_1$, $\varepsilon_2$, $\varepsilon_3$, die natürlichen Logarithmen der Beträge, reell gedacht:
\FA{4-32}\[\begin{array}{llll} \log |\varepsilon_1| = \mathfrak{a}_1, & \log |\varepsilon_1'| = \mathfrak{b}_1, & \log |\varepsilon_1''| = \mathfrak{c}_1, & \log |\varepsilon_1'''| = \mathfrak{d}_1, \\ \log |\varepsilon_2| = \mathfrak{a}_2, & \log |\varepsilon_2'| = \mathfrak{b}_2, & \log |\varepsilon_2''| = \mathfrak{c}_2, & \log |\varepsilon_2'''| = \mathfrak{d}_2, \\ \log |\varepsilon_3| = \mathfrak{a}_3, & \log |\varepsilon_3'| = \mathfrak{b}_3, & \log |\varepsilon_3''| = \mathfrak{c}_3, & \log |\varepsilon_3'''| = \mathfrak{d}_3. \end{array} \tag{32}\]
Von diesen 12 Werten $\mathfrak{a}_1, \mathfrak{b}_1, \ldots \mathfrak{d}_3$ sind dann $\mathfrak{a}_1$, $\mathfrak{b}_2$, $\mathfrak{c}_3$ sämtlich $> 0$, alle übrigen Werte sind $< 0$ und es ist dabei
\FA{4-33}\[\begin{aligned} \mathfrak{a}_1 + \mathfrak{b}_1 + \mathfrak{c}_1 + \mathfrak{d}_1 &= 0, \\ \mathfrak{a}_2 + \mathfrak{b}_2 + \mathfrak{c}_2 + \mathfrak{d}_2 &= 0, \\ \mathfrak{a}_3 + \mathfrak{b}_3 + \mathfrak{c}_3 + \mathfrak{d}_3 &= 0. \end{aligned} \tag{33}\]
Wir werden nun zunächst durch eine einfache geometrische Überlegung feststellen, daß die Determinante
\FA{4-34}\[\begin{vmatrix} \frac{\mathfrak{a}_1}{-\mathfrak{d}_1}, & \frac{\mathfrak{b}_1}{-\mathfrak{d}_1}, & \frac{\mathfrak{c}_1}{-\mathfrak{d}_1} \\ \frac{\mathfrak{a}_2}{-\mathfrak{d}_2}, & \frac{\mathfrak{b}_2}{-\mathfrak{d}_2}, & \frac{\mathfrak{c}_2}{-\mathfrak{d}_2} \\ \frac{\mathfrak{a}_3}{-\mathfrak{d}_3}, & \frac{\mathfrak{b}_3}{-\mathfrak{d}_3}, & \frac{\mathfrak{c}_3}{-\mathfrak{d}_3} \end{vmatrix} \tag{34}\]
von Null verschieden ist.

In der Tat: Diese Determinante hat in der Hauptdiagonale lauter positive Elemente, alle übrigen Elemente sind negativ und es ist dabei in jeder einzelnen Horizontalreihe wegen \FR{4-33}{(33)} die Summe der Elemente $= 1$. Wir denken uns nun in einer Ebene ein gleichseitiges Dreieck von der Höhe 1 gezeichnet und setzen als Koordinaten eines Punktes in der Ebene die Abstände des Punktes von den drei Seiten des besagten Dreiecks fest, wobei wir einen Abstand positiv oder negativ zählen, je nachdem wir, das Dreieck in positiver Richtung umkreisend, den Punkt jeweils links oder rechts von der betreffenden Seite antreffen (\Go{\Here-fig-70}{Fig. 70}). Die Summe der drei Ab\Pg{144}stände ist dann für einen beliebigen Punkt in der Ebene nach einem bekannten Satze gleich der Höhe des Dreiecks, also $= 1$. Alsdann können wir die drei in den Horizontalreihen von \FR{4-34}{(34)} stehenden Wertetripel als Koordinaten von drei Punkten im obigen Sinne auffassen. Die drei Seiten des Dreiecks teilen nun, verlängert, die ganze Ebene in 7 Gebiete ein, deren jedes durch ein besonderes, ihm zukommendes Tripel von Vorzeichen der Koordinaten, wie auf \Go{\Here-fig-70}{Fig. 70} ersichtlich, gekennzeichnet ist. Man sieht hiernach, daß die drei Punkte, die wir aus den drei Zeilen der Determinante \FR{4-34}{(34)}, wie gesagt, ableiten, bzw. in die drei an die Dreiecksecken anstoßenden Scheitelräume zu liegen kommen; infolgedessen können diese drei Punkte offenbar nicht in einer Geraden liegen und daher muß die Determinante \FR{4-34}{(34)} notwendig $\neq 0$ sein.\footnote{Einen arithmetischen Beweis des hier bewiesenen Satzes habe ich in den Göttinger Nachrichten, Math.-phys. Kl. 1900, S. 90 gegeben. Die hier dargelegte geometrische Betrachtungsweise liefert eine ganze Reihe von Sätzen über das Nichtverschwinden von Determinanten infolge linearer Bedingungen für die Koeffizienten.}
\Figs{\Fig{70}{Ein gleichseitiges Dreieck mit verlängerten Seiten $1$ (unten), $2$ (rechts), $3$ (links), jede mit einem Pfeil für den positiven Umlauf, und den Vorzeichen in den sieben Gebieten: innen $+++$, oben $+--$, links $++-$, rechts $+-+$, links unten $-+-$, rechts unten $--+$, unten $-++$.}}

Jetzt erweist sich unmittelbar auch die Determinante
\[\begin{vmatrix} \mathfrak{a}_1, & \mathfrak{b}_1, & \mathfrak{c}_1 \\ \mathfrak{a}_2, & \mathfrak{b}_2, & \mathfrak{c}_2 \\ \mathfrak{a}_3, & \mathfrak{b}_3, & \mathfrak{c}_3 \end{vmatrix}\]
als $\neq 0$ und wenn wir nun in einem räumlichen Parallelkoordinatensystem der $\mathfrak{x}$, $\mathfrak{y}$, $\mathfrak{z}$ mit dem Nullpunkte $\mathfrak{O}$ die drei Punkte $(\mathfrak{a}_1, \mathfrak{b}_1, \mathfrak{c}_1) = \mathfrak{E}_1$, $(\mathfrak{a}_2, \mathfrak{b}_2, \mathfrak{c}_2) = \mathfrak{E}_2$, $(\mathfrak{a}_3, \mathfrak{b}_3, \mathfrak{c}_3) = \mathfrak{E}_3$ fixieren, so werden hiernach die vier Punkte $\mathfrak{O}$, $\mathfrak{E}_1$, $\mathfrak{E}_2$, $\mathfrak{E}_3$ nicht in eine Ebene fallen. Wir leiten dann aus diesen Punkten vermöge der vektoriellen Beziehung
\[\mathfrak{O}\mathfrak{S} = \mathfrak{X} \cdot \mathfrak{O}\mathfrak{E}_1 + \mathfrak{Y} \cdot \mathfrak{O}\mathfrak{E}_2 + \mathfrak{Z} \cdot \mathfrak{O}\mathfrak{E}_3\]
für einen variablen Punkt $\mathfrak{S}$ neue Koordinaten $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ ab, welche mit den Koordinaten $\mathfrak{x}$, $\mathfrak{y}$, $\mathfrak{z}$ durch die Beziehungen
\FA{4-35}\[\begin{aligned} \mathfrak{x} &= \mathfrak{a}_1 \mathfrak{X} + \mathfrak{a}_2 \mathfrak{Y} + \mathfrak{a}_3 \mathfrak{Z}, \\ \mathfrak{y} &= \mathfrak{b}_1 \mathfrak{X} + \mathfrak{b}_2 \mathfrak{Y} + \mathfrak{b}_3 \mathfrak{Z}, \\ \mathfrak{z} &= \mathfrak{c}_1 \mathfrak{X} + \mathfrak{c}_2 \mathfrak{Y} + \mathfrak{c}_3 \mathfrak{Z} \end{aligned} \tag{35}\]
verbunden sind, und gewinnen zugleich ein dreidimensionales Gitter in $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$, indem wir $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ alle ganzen rationalen Zahlen durchlaufen lassen. Jedem Punkte $\mathfrak{S} = (\mathfrak{X}, \mathfrak{Y}, \mathfrak{Z})$ dieses Gitters ordnen wir nun durch die Bildung
\FA{4-36}\[\varepsilon_1^{\mathfrak{X}} \varepsilon_2^{\mathfrak{Y}} \varepsilon_3^{\mathfrak{Z}} = \sigma \tag{36}\]
eine Einheit $\sigma$ in $K(\theta)$ zu; für dieselbe ist dann jedesmal
\[\log |\sigma| = \mathfrak{x}, \quad \log |\sigma'| = \mathfrak{y}, \quad \log |\sigma''| = \mathfrak{z}.\]

\Pg{145}Durch die Form \FR{4-36}{(36)} werden jedoch im allgemeinen noch nicht sämtliche Einheiten in $K(\theta)$ erschöpft sein: bedeutet nämlich $\tau$ eine \emph{beliebige} Einheit in $K(\theta)$, so wird der zur Größe $\tau$ im Koordinatensystem der $\mathfrak{x}$, $\mathfrak{y}$, $\mathfrak{z}$ vermöge
\FA{4-37}\[\log|\tau| = \mathfrak{x}, \quad \log|\tau'| = \mathfrak{y}, \quad \log|\tau''| = \mathfrak{z} \tag{37}\]
zugeordnete Punkt $(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$ nicht notwendig ein Gitterpunkt in $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ sein müssen. Es ist aber leicht festzustellen, daß die gesamte Menge der verschiedenen Punkte $(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$, welche in der hier bezeichneten Weise aus den sämtlichen Einheiten $\tau$ in $K(\theta)$ hervorgehen, ein Gitter für sich bildet.

Sind nämlich $(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$, $(\mathfrak{x}^*, \mathfrak{y}^*, \mathfrak{z}^*)$ zwei Punkte dieser Punktmenge, etwa den Einheiten $\tau$, $\tau^*$ bzw. entsprechend, so gehört der Punkt $(\mathfrak{x}^* - \mathfrak{x}, \mathfrak{y}^* - \mathfrak{y}, \mathfrak{z}^* - \mathfrak{z})$, da die Größe $\tau^*/\tau$ ebenfalls eine Einheit ist und hier auf diesen letzteren Punkt führt, wiederum derselben Menge an; damit besitzt diese Punktmenge die für ein Gitter notwendige parallelogrammatische Grundeigenschaft.\footnote{Darunter verstehen wir zutreffendenfalls die Eigenschaft einer Punktmenge, mit drei Ecken eines Parallelogramms stets zugleich auch die vierte zu enthalten.}

Ferner enthält das Grundparallelepiped in $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$, gegeben durch
\FA{4-38}\[0 \leq \mathfrak{X} < 1, \quad 0 \leq \mathfrak{Y} < 1, \quad 0 \leq \mathfrak{Z} < 1, \tag{38}\]
nur eine \emph{endliche} Anzahl von Punkten, die durch Einheiten $\tau$ gemäß \FR{4-37}{(37)} geliefert werden. Denn liegt für eine Einheit $\tau$ der zugehörige Punkt $(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$ im besagten Grundparallelepiped, so folgen für den Betrag von $\tau$ und für die Beträge der zu $\tau$ bzw. konjugierten Werte $\tau'$, $\tau''$, $\tau'''$ aus den Gleichungen \FR{4-35}{(35)}, \FR{4-37}{(37)}, der Gleichung
\[|\tau\tau'\tau''\tau'''| = 1\]
und den Ungleichungen \FR{4-38}{(38)} bestimmte obere Grenzen; aus den letzteren lassen sich weiter obere Grenzen für die Beträge der (rationalen ganzen) Koeffizienten in einer jeden solchen biquadratischen Gleichung entnehmen, welche ein Quadrupel von Einheiten $\tau$, $\tau'$, $\tau''$, $\tau'''$ von der bezeichneten Art zu Wurzeln hat; aus diesem Umstande folgt aber unmittelbar die Endlichkeit der Anzahl von Quadrupeln der bezeichneten Art, sonach auch die Endlichkeit der Anzahl von Punkten $(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$, welche diesen Quadrupeln entsprechen.

Nachdem hiermit gezeigt ist, daß die den Einheiten in $K(\theta)$ gemäß \FR{4-37}{(37)} entsprechenden Punkte $(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$ die genannten zwei Eigenschaften haben, können wir nunmehr die gesamte Menge dieser Punkte als Gitter mittels der schon so oft verwendeten Methode, durch Adaption an das enthaltene Gitter in $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$, nachweisen. \Pg{146}Wir suchen unter den besagten Punkten drei spezielle, $\mathfrak{T}_1$, $\mathfrak{T}_2$, $\mathfrak{T}_3$, heraus, wobei $\mathfrak{T}_1$ auf der Geraden $\mathfrak{O}\mathfrak{E}_1$ dem Punkt $\mathfrak{O}$ am nächsten liege und von $\mathfrak{O}$ verschieden sei, $\mathfrak{T}_2$ in der Ebene $\mathfrak{O}\mathfrak{E}_1\mathfrak{E}_2$ möglichst nahe an der Geraden $\mathfrak{O}\mathfrak{E}_1$, doch außerhalb derselben liege, $\mathfrak{T}_3$ außerhalb der Ebene $\mathfrak{O}\mathfrak{E}_1\mathfrak{E}_2$, dabei möglichst nahe an derselben liege; dann geht aus dem Tetraeder $\mathfrak{O}\mathfrak{T}_1\mathfrak{T}_2\mathfrak{T}_3$ vermöge der vektoriellen Beziehung
\[\mathfrak{O}\mathfrak{T} = \mathfrak{u} \cdot \mathfrak{O}\mathfrak{T}_1 + \mathfrak{v} \cdot \mathfrak{O}\mathfrak{T}_2 + \mathfrak{w} \cdot \mathfrak{O}\mathfrak{T}_3,\]
worin $\mathfrak{u}$, $\mathfrak{v}$, $\mathfrak{w}$ alle ganzen rationalen Werte durchlaufen, in den Punkten $\mathfrak{T}$ das ganze in Rede stehende System von Punkten und offenbar als ein Gitter hervor.

Sind nun $\tau_1$, $\tau_2$, $\tau_3$ drei Einheiten in $K(\theta)$, die durch ihre Beträge und die Beträge der dazu bzw. konjugierten Einheiten im letzteren Gitter der $\mathfrak{u}$, $\mathfrak{v}$, $\mathfrak{w}$ eben auf die drei Punkte $\mathfrak{T}_1$, $\mathfrak{T}_2$, $\mathfrak{T}_3$ bzw. hinführen, so entspricht einem jeden Gitterpunkte $(\mathfrak{u}, \mathfrak{v}, \mathfrak{w})$ in dem bezeichneten Gitter vermöge
\[\tau_1^{\mathfrak{u}} \tau_2^{\mathfrak{v}} \tau_3^{\mathfrak{w}} = \tau\]
eine Einheit $\tau$ in $K(\theta)$; umgekehrt erscheint einer jeden beliebigen Einheit $\tau$ in $K(\theta)$ ein Gitterpunkt $(\mathfrak{u}, \mathfrak{v}, \mathfrak{w})$ hier eindeutig derart zugeordnet, daß
\[|\tau| = |\tau_1^{\mathfrak{u}} \tau_2^{\mathfrak{v}} \tau_3^{\mathfrak{w}}|\]
oder
\[|\tau \tau_1^{-\mathfrak{u}} \tau_2^{-\mathfrak{v}} \tau_3^{-\mathfrak{w}}| = 1\]
ist und zudem die analogen Gleichungen für die zu $\tau$ konjugierten Einheiten $\tau'$, $\tau''$ und --- wegen $|\tau\tau'\tau''\tau'''| = 1$ --- schließlich auch für $\tau'''$ statthaben. Nun wird $\tau \tau_1^{-\mathfrak{u}} \tau_2^{-\mathfrak{v}} \tau_3^{-\mathfrak{w}}$ ebenfalls eine Einheit und da nach dem soeben Bemerkten der Betrag derselben und jeder der dazu konjugierten Zahlen $= 1$ ist, so ist diese Einheit notwendig eine Einheitswurzel, also hier (in einem reellen Körper) $\pm 1$; wir haben daher:
\[\tau = \vartheta \tau_1^{\mathfrak{u}} \tau_2^{\mathfrak{v}} \tau_3^{\mathfrak{w}}, \quad \vartheta = \pm 1.\]
Hiermit ist der folgende Satz bewiesen:

\AtKey{\Here-th-t-XXXV}XXXV. \emph{In einem biquadratischen Körper, welcher reell ist und lauter reelle konjugierte Körper hat, lassen sich stets drei Einheiten derart angeben, daß eine jede Einheit des Körpers sich in eindeutiger Weise als ein Produkt aus einer Einheitswurzel im Körper und aus Potenzen jener drei Einheiten mit irgendwelchen rationalen ganzzahligen Exponenten darstellt.} ---

Wir betrachten nun als weiteres Beispiel einen solchen biquadratischen Körper $K(\theta)$, welcher selbst reell ist und unter den konjugierten Körpern einen reellen, $K(\theta''')$, und zwei konjugiert-komplexe, \Pg{147}$K(\theta')$, $K(\theta'')$, hat. In diesem Falle kann man nach Satz \Go{\Here-th-t-XXXIV}{XXXIV} in $K(\theta)$ drei Einheiten $\varepsilon_1$, $\varepsilon_2$, $\varepsilon_3$ derart angeben, daß
\[\begin{aligned}{}&|\varepsilon_1| > 1, \quad |\varepsilon_1'| = |\varepsilon_1''| < 1, \quad |\varepsilon_1'''| < 1, \\ &|\varepsilon_2| < 1, \quad |\varepsilon_2'| = |\varepsilon_2''| > 1, \quad |\varepsilon_2'''| < 1, \\ &|\varepsilon_3| < 1, \quad |\varepsilon_3'| = |\varepsilon_3''| < 1, \quad |\varepsilon_3'''| > 1 \end{aligned}\]
ist. Alsdann lassen sich sämtliche Einheiten in $K(\theta)$ durch irgend zwei dieser Einheiten, z. B. $\varepsilon_1$, $\varepsilon_2$, ableiten.

Um dies darzutun, bilden wir die natürlichen Logarithmen
\FA{4-39}\[\begin{aligned}{}&\log|\varepsilon_1| = \mathfrak{a}_1, \quad \log|\varepsilon_1'| = \log|\varepsilon_1''| = \frac{1}{2}\mathfrak{b}_1, \quad \log|\varepsilon_1'''| = \mathfrak{c}_1, \\ &\log|\varepsilon_2| = \mathfrak{a}_2, \quad \log|\varepsilon_2'| = \log|\varepsilon_2''| = \frac{1}{2}\mathfrak{b}_2, \quad \log|\varepsilon_2'''| = \mathfrak{c}_2, \end{aligned} \tag{39}\]
reell genommen, und haben dann:
\FA{4-40}\[\begin{aligned}{}&\mathfrak{a}_1 > 0, \quad \mathfrak{b}_1 < 0, \quad \mathfrak{c}_1 < 0, \\ &\mathfrak{a}_2 < 0, \quad \mathfrak{b}_2 > 0, \quad \mathfrak{c}_2 < 0; \end{aligned} \tag{40}\]
\FA{4-41}\[\begin{aligned}{}&\mathfrak{a}_1 + \mathfrak{b}_1 + \mathfrak{c}_1 = 0, \\ &\mathfrak{a}_2 + \mathfrak{b}_2 + \mathfrak{c}_2 = 0. \end{aligned} \tag{41}\]

Wir ordnen hierauf in einem ebenen Parallelkoordinatensystem der $\mathfrak{x}$, $\mathfrak{y}$ den Einheiten $\varepsilon_1$, $\varepsilon_2$ bzw. die Punkte $\mathfrak{E}_1 = (\mathfrak{a}_1, \mathfrak{b}_1)$, $\mathfrak{E}_2 = (\mathfrak{a}_2, \mathfrak{b}_2)$ zu; dieselben liegen mit dem Nullpunkte $\mathfrak{O}$ nicht in einer Geraden, da wegen \FR{4-40}{(40)}\Sic{18}
\[\begin{vmatrix} \mathfrak{a}_1, & \mathfrak{b}_1 \\ \mathfrak{a}_2, & \mathfrak{b}_2 \end{vmatrix} \neq 0\]
ist; sonach können wir aus diesen zwei Punkten durch den für einen variablen Punkt $\mathfrak{S}$ gemachten Ansatz
\[\mathfrak{O}\mathfrak{S} = \mathfrak{X} \cdot \mathfrak{O}\mathfrak{E}_1 + \mathfrak{Y} \cdot \mathfrak{O}\mathfrak{E}_2\]
ein zweidimensionales Gitter in $\mathfrak{X}$, $\mathfrak{Y}$ ableiten. Ordnen wir nun überhaupt einer jeden Einheit $\tau$ in $K(\theta)$ einen Punkt $(\mathfrak{x}, \mathfrak{y})$ in der Koordinatenebene durch die Gleichungen
\[\mathfrak{x} = \log|\tau|, \quad \mathfrak{y} = 2\log|\tau'|\]
zu, dann wird die Menge der so erhaltenen Punkte im allgemeinen nicht vollständig in dem Gitter der $\mathfrak{X}$, $\mathfrak{Y}$ aufgehen; doch stellt es sich heraus, daß diese Punktmenge, in der jenes Gitter jedenfalls enthalten ist, als Ganzes wieder ein Gitter bildet, und dieses kann dann in der bekannten Weise aus zwei entsprechend gewählten Punkten $\mathfrak{T}_1$, $\mathfrak{T}_2$ in Verbindung mit $\mathfrak{O}$ abgeleitet werden. Sind hernach $\tau_1$, $\tau_2$ zwei den Punkten $\mathfrak{T}_1$, $\mathfrak{T}_2$ bzw. entsprechende Einheiten in $K(\theta)$, so zeigt es sich analog, wie in dem vorhin behandelten Falle,

\AtKey{\Here-th-t-XXXVp}\Pg{148}XXXV$'$. \emph{daß jede Einheit $\tau$ in $K(\theta)$ in der Form}
\[\tau = \vartheta \tau_1^{\mathfrak{u}} \tau_2^{\mathfrak{v}}\]
\emph{darstellbar ist, wobei $\vartheta$ eine Einheitswurzel in $K(\theta)$, also hier wiederum $\pm 1$ ist, und $\mathfrak{u}$, $\mathfrak{v}$ ganze rationale Zahlen sind.} ---

Die hier durchgeführten Betrachtungen lassen sich auf Körper beliebig hohen Grades übertragen. Dabei ist nur zu bemerken, daß in solchen Körpern, welche samt allen ihren konjugierten Körpern komplex sind, sich unter Umständen auch andere Einheitswurzeln als bloß $\pm 1$ vorfinden können. Das allgemeine Resultat, zu dem man gelangt, lautet dann, wie folgt:

\AtKey{\Here-th-t-XXXVI}XXXVI. \emph{Ist $K(\theta)$ ein Körper $n$-ten Grades und befinden sich unter den $n$ konjugierten Körpern, von denen $K(\theta)$ einer ist, insgesamt $r$ reelle Körper und $s$ Paare konjugiert-komplexer Körper, so lassen sich in $K(\theta)$ $r + s - 1$ Einheiten (auf unendlich viele Weisen) derart angeben, daß jede beliebige Einheit in $K(\theta)$ sich als ein Produkt von Potenzen dieser $r + s - 1$ Einheiten, mit jeweils ganz bestimmten ganzzahligen rationalen Exponenten, und aus einem Zusatzfaktor, bestehend in einer Einheitswurzel des Körpers, darstellt.}

Dieser Satz verliert auch für den Körper der rationalen Zahlen und für quadratische Körper mit negativer Diskriminante seine Gültigkeit nicht, indem für diese Körper $r + s - 1 = 0$ ist.

$r + s - 1$ Einheiten in $K(\theta)$ von der bezeichneten Art nennt man ein \emph{\Example{61}System von Fundamentaleinheiten des Körpers.}

\KOpening{C5}{1}{\Pg{149}Fünftes Kapitel.}{Zur Theorie der Ideale.}{Fünftes Kapitel. Zur Theorie der Ideale}

\setcounter{footnote}{0}\PaperStart{56}{§ 1. Teilbarkeit der ganzen Zahlen}
\SecTitle{§~1.}{Teilbarkeit der ganzen Zahlen.}

Wenn zu zwei ganzen Zahlen $\alpha$, $\beta$ eine dritte ganze Zahl $\gamma$ derart existiert, daß $\alpha = \beta\gamma$ ist, so sagen wir, daß $\alpha$ \emph{durch $\beta$ teilbar} ist und nennen dann $\beta$ einen \emph{Teiler} von $\alpha$.

\emph{Durch eine Einheit ist jede ganze Zahl teilbar.} Denn ist $\varepsilon$ eine Einheit und $\alpha$ eine beliebige ganze Zahl, so sind auch $1/\varepsilon$ und $(1/\varepsilon) \cdot \alpha$ ganze Zahlen; wegen
\[\alpha = \varepsilon \cdot \left(\frac{1}{\varepsilon} \cdot \alpha\right)\]
ist dann also $\alpha$ durch $\varepsilon$ teilbar.

Wir werden nun speziell immer die Zahlen in einem vorgegebenen algebraischen Zahlkörper $K(\theta)$ ins Auge fassen.

Aus einer Relation
\[\alpha = \beta\gamma\]
in $K(\theta)$ folgen die analogen Relationen
\[\alpha' = \beta'\gamma', \cdots\]
in den zu $K(\theta)$ konjugierten Körpern $K(\theta')$, $\ldots$, und durch Produktbildung geht daraus jedesmal eine entsprechende Relation zwischen den Normen von $\alpha$, $\beta$, $\gamma$, und zwar
\[\operatorname{Nm} \alpha = \operatorname{Nm} \beta \operatorname{Nm} \gamma,\]
hervor.

Die Zahlen in $K(\theta)$, welche sich aus einer von Null verschiedenen ganzen Zahl in $K(\theta)$ dadurch ergeben, daß man diese Zahl mit den einzelnen Einheiten des Körpers multipliziert, heißen zueinander \emph{assoziiert.} Assoziierte Zahlen haben offenbar stets dieselben Teiler.

Wenn wir im folgenden von \emph{\Example{19}echten Zerlegungen} einer von Null verschiedenen ganzen Zahl $\alpha$ in Faktoren im Körper $K(\theta)$ sprechen werden, so werden wir damit derartige Zerlegungen $\alpha = \beta\gamma$ meinen, wobei $\beta$, $\gamma$ dem Körper angehören und ganze Zahlen, aber keine Ein\Pg{150}heiten sind, also sowohl $|\operatorname{Nm} \beta| > 1$, wie $|\operatorname{Nm} \gamma| > 1$ ist. Jede solche von Null verschiedene ganze Zahl, welche im Körper keine echte Zerlegung besitzt, also nicht anders in ganzzahlige Faktoren zerlegbar ist, als in eine zu ihr assoziierte Zahl und eine Einheit, werden wir kurzweg eine \emph{\Example{45}nicht zerlegbare Zahl} (d. h. in diesem Körper nicht zerlegbare Zahl) nennen.

\AtKey{\Here-th-t-XXXVII}XXXVII. \emph{Eine von Null verschiedene ganze Zahl eines algebraischen Zahlkörpers läßt sich stets in eine endliche Anzahl von nicht zerlegbaren, diesem Körper angehörenden ganzzahligen Faktoren zerlegen.}

Dieser Satz folgt unmittelbar aus der analogen Tatsache für den Körper der rationalen Zahlen. Damit nämlich in $K(\theta)$ für eine ganze Zahl $\alpha \neq 0$ eine Zerlegung $\alpha = \beta\gamma$ statthabe, muß, wie vorhin ausgeführt, vor allem
\[\operatorname{Nm} \alpha = \operatorname{Nm} \beta \cdot \operatorname{Nm} \gamma, \quad |\operatorname{Nm} \alpha| = |\operatorname{Nm} \beta| \cdot |\operatorname{Nm} \gamma|\]
sein; da nun bei fortgesetzter echter Zerlegung von $\alpha$ in ganzzahlige Faktoren in $K(\theta)$ und damit korrespondierend von $|\operatorname{Nm} \alpha|$ in positive rationale ganze Faktoren die letztgenannten beständig abnehmen, nie aber die Einheit erreichen dürfen, so müssen wir schließlich dabei zu einer Zusammensetzung von $\alpha$ aus einer endlichen Anzahl solcher Faktoren kommen, die in $K(\theta)$ nicht weiter zerlegbar sind.

Jede vorgelegte Zerlegung einer ganzen Zahl können wir noch durch Hinzufügen von Einheiten zu den Faktoren und Umstellung der Faktoren modifizieren; die so auseinander abzuleitenden Zerlegungen bezeichnen wir als voneinander \emph{nicht wesentlich verschieden.}

Während nun jede von Null verschiedene ganze rationale Zahl wesentlich nur auf eine Weise in nicht zerlegbare ganze rationale Faktoren, nämlich in ihre natürlichen Primfaktoren zerfällt\footnote{Der Beweis dieses Theorems wird übrigens in den folgenden allgemeinen Ausführungen mit enthalten sein.}, gilt in algebraischen Zahlkörpern das dieser Tatsache unmittelbar Entsprechende im allgemeinen nicht: \emph{in einem algebraischen Körper kann unter Umständen eine gegebene von Null verschiedene Zahl auf mehrere, wesentlich verschiedene Arten in nicht zerlegbare Faktoren zerlegt werden.} Ein einfaches Beispiel eines quadratischen Körpers soll diesen wichtigen Umstand beleuchten.

Eine allgemeine Bemerkung über die ganzen Zahlen in einem quadratischen Körper sei diesem Beispiel vorausgeschickt. Es sei ein quadratischer Körper $K(\theta)$ durch die irreduzible Gleichung
\[\theta^2 + a\theta + b = 0\]
mit ganzen rationalen Koeffizienten $a$, $b$ gegeben. Man kann diesen Körper anstatt aus $\theta = -\frac{1}{2}a + \frac{1}{2}\sqrt{a^2 - 4b}$ auch aus $\sqrt{a^2 - 4b}$ \Pg{151}hervorgehen lassen, oder auch aus $\sqrt{d}$, wobei $d$ die aus $a^2 - 4b$ durch Unterdrückung des größten darin aufgehenden quadratischen Faktors entstehende Zahl bedeute. Jede ganze Zahl in $K(\theta)$ läßt sich sonach in der Form $\frac{u + v\sqrt{d}}{w}$ darstellen, wobei $u$, $v$, $w$ teilerfremde ganze rationale Zahlen sind. Damit umgekehrt eine Zahl $\frac{u + v\sqrt{d}}{w}$ mit ganzen rationalen teilerfremden $u$, $v$, $w$ ganz sei, ist es hinreichend und notwendig, daß die Koeffizienten der Gleichung
\FA{5-1}\[\left(z - \frac{u + v\sqrt{d}}{w}\right)\left(z - \frac{u - v\sqrt{d}}{w}\right) = z^2 - \frac{2u}{w} z + \frac{u^2 - v^2 d}{w^2} = 0 \tag{1}\]
ganze Zahlen sind. Vor allem muß dann also $w$ in $2u$ aufgehen; würde aber $w$ mit $u$ einen Teiler $t > 1$ gemein haben, so müßte weiter $v^2 d$ durch $t^2$ und in der Folge, da $d$ keinen quadratischen Teiler $\neq 1$ enthält, $v$ durch $t$ teilbar sein, also wären $u$, $v$, $w$ nicht teilerfremd; sonach muß $w$ notwendig ein Teiler von 2 sein.\footnote{Die hier behaupteten Umstände lassen sich leicht mit Hilfe des Satzes in \Go{\Here-5}{Kap. I, § 3} einsehen.} Für $w = 1$ stellt die Form $\frac{u + v\sqrt{d}}{w}$ selbstverständlich ganze Zahlen dar. Dagegen wird $\frac{u + v\sqrt{d}}{2}$ nach der Gleichung \FR{5-1}{(1)} dann und nur dann ganz sein, wenn $\frac{u^2 - v^2 d}{4}$ ganz ist; da nun $w$ mit $u$ keinen Teiler $> 1$ gemein haben darf, so muß in diesem Falle $u$ und hernach auch $v$ ungerade sein, und setzen wir $u = 2u^* + 1$, $v = 2v^* + 1$ mit ganzzahligen $u^*$, $v^*$, so zeigt sich, daß endlich
\[\frac{1 - d}{4}\]
eine ganze Zahl sein muß; danach erkennen wir in der Ganzzahligkeit von
\[\frac{d - 1}{4}, \quad \frac{u - 1}{2}, \quad \frac{v - 1}{2}\]
die vollständigen Bedingungen dafür, daß $\frac{u + v\sqrt{d}}{2}$ eine ganze Zahl darstellt.

Auf diese Weise finden wir, daß wenn $\frac{1}{4}(d - 1)$ nicht ganz ist, sämtliche ganze Zahlen des quadratischen Körpers $K(\sqrt{d})$ in der Form $u + v\sqrt{d}$ mit rationalen ganzen $u$, $v$ darstellbar sind und also dann $1$, $\sqrt{d}$ eine Basis in $K(\sqrt{d})$ bilden; ist aber $\frac{1}{4}(d - 1)$ ganz, so sind außer diesen Zahlen $u + v\sqrt{d}$ auch noch alle diejenigen $\frac{u + v\sqrt{d}}{2}$ ganz, \Pg{152}worin $u$, $v$ beide ganz rational und ungerade sind, und es bilden dann die Zahlen $1$, $\frac{1 + \sqrt{d}}{2}$ eine Basis in $K(\sqrt{d})$. ---

Wir betrachten nun beispielsweise den durch die Gleichung
\[\theta^2 + 6 = 0\]
definierten Körper. Hier ist $d = -6$, also die erstere Form $u + v\sqrt{-6}$ für alle ganzen Zahlen des Körpers zutreffend. Die ganze Zahl $\theta^2 = -6$ läßt sich nun in diesem Körper einmal in der Weise $\theta^2 = -2 \cdot 3$, ein anderes Mal in der Weise $\theta^2 = \theta \cdot \theta$ in ganzzahlige Faktoren echt zerlegen und es sind dabei die Faktoren der Zerlegung beidemal im vorliegenden Körper nicht weiter echt zerlegbar. Wäre nämlich etwa $\theta = \sqrt{-6} = \beta\gamma$, so würde daraus $6 = \operatorname{Nm} \beta \cdot \operatorname{Nm} \gamma$ folgen und dies ist, insofern die ganzen Zahlen $\beta$, $\gamma$ nicht Einheiten sein sollen, nur so möglich, daß $\operatorname{Nm} \beta$, $\operatorname{Nm} \gamma$ bzw. mit den Zahlen 2, 3 identisch sind; es gibt aber im vorliegenden Körper keine ganze Zahl von der Norm 2 oder 3, da weder die Gleichung $u^2 + 6v^2 = 2$ noch die Gleichung $u^2 + 6v^2 = 3$ eine Lösung in ganzen rationalen $u$, $v$ zuläßt, und infolgedessen ist $\sqrt{-6}$ in unserem Körper nicht echt zerlegbar. Ähnlich zeigt es sich, daß weder 2 noch 3 im vorliegenden Körper echt zerlegbar sind.

Auch die Zahl $4 - \theta^2 = 10$ läßt sich im Körper $K(\sqrt{-6})$ auf zweierlei Weise, und zwar: $10 = (2 + \sqrt{-6})(2 - \sqrt{-6})$ und $10 = 2 \cdot 5$, in Faktoren zerlegen, die, wie sofort zu sehen ist, nicht weiter echt zerlegbar sind. Derartige Beispiele kann man in beliebiger Menge konstruieren.

\emph{Für einen algebraischen Körper kann solcherweise der Satz von der eindeutigen Zerlegbarkeit der ganzen Zahlen in unzerlegbare ganzzahlige Faktoren fehlen.} Dieser Umstand legt aber nur den Gedanken nahe, daß in einem derartigen Körper \emph{die Zahlen im gewöhnlichen Sinne nicht die einfachsten Elemente sind, mit denen die Theorie der Teilbarkeitsgesetze für diesen Körper aufzubauen ist.} Und in der Tat sind in diese Theorie Zahlen in einem erweiterten Sinne des Wortes, sogenannte \emph{\Example{34}ideale Zahlen}, eingeführt worden, welche wieder eine \emph{eindeutige} multiplikative Zerlegung in unzerlegbare Elemente gestatten und dadurch erst eine natürliche und einfache Ausgestaltung der fraglichen Theorie ermöglichen.\footnote{Kummer hat zuerst Begriff und Namen der idealen Zahlen in der Theorie der aus Einheitswurzeln abgeleiteten Körper geschaffen. (Vgl. Journ. für Math. Bd. 35 (1847), Bd. 40 (1850); (Liouville) Journ. de Math. t. 16 (1851); Abh. der Berliner Akad. 1856.) Hernach haben Kronecker und Dedekind diesen Begriff allgemein für beliebige Zahlkörper gebildet. Dedekind setzte seine Theorie auseinander in dem letzten Supplement zur zweiten und den folgenden Auflagen von Dirichlet's Vorlesungen über Zahlentheorie; vgl. ferner seine Arbeiten in: Bull. des sc. math. et astron. 1. sér. 11, 2. sér. 1 (1877); Abh. der Gött. Ges. d. Wiss. Bd. 23 (1878), Bd. 29 (1882). Kronecker veröffentlichte seine Untersuchungen ausführlich zuerst in der Festschrift zu Kummers 50jähr. Doktor-Jub. Berlin 1882, abgedr. im Journ. für Math. Bd. 92.\par Genauere Literaturnachweise über dieses Gebiet findet man in Weber's Algebra Bd. II S. 494 d. I. Aufl., wie auch in Hilbert's Bericht über die Theorie der algebraischen Zahlkörper im Jahresber. der deutschen Math. Vereinig. Bd. IV (1897). --- Seit die vorliegende Vorlesung gehalten wurde, sind noch Darstellungen der Idealtheorie in den Lehrbüchern von P. Bachmann, Allgemeine Arithmetik der Zahlenkörper (Zahlentheorie, Teil V), bei B. G. Teubner 1905, und von J. Sommer, Vorlesungen über Zahlentheorie, bei B. G. Teubner 1907, gegeben worden.}

\Pg{153}Wir wollen zunächst die Gründe für die Einführung der idealen Zahlen näher auseinandersetzen.

\setcounter{footnote}{0}\PaperStart{57}{§ 2. Ideale}
\SecTitle{§~2.}{Ideale.}

Wenn zwei ganze rationale Zahlen $a$, $b$, die nicht beide Null sind, den größten gemeinsamen Teiler $t$ haben, so ist jede Zahl, welche aus der linearen Form $ax + by$ durch Einsetzung beliebiger rationaler ganzzahliger Werte für $x, y$ hervorgeht, durch $t$ teilbar; und umgekehrt ist dann zunächst $t$ selbst und weiter auch jede durch $t$ teilbare Zahl in der Form $ax + by$ mit ganzzahligen $x, y$ darstellbar. Die Gesamtheit aller dieser $ax + by$ ist somit mit der Gesamtheit aller durch $t$ teilbaren ganzen rationalen Zahlen identisch und kann darum gewissermaßen als ein Bild des Teilers $t$ gelten; wir bezeichnen diese Gesamtheit von Zahlen mit $(a, b)$ und dieses Symbol soll zugleich den größten gemeinsamen Teiler von $a$ und $b$ bedeuten. Sind insbesondere $a$, $b$ teilerfremd, dann bedeutet $(a, b)$ den Inbegriff \emph{sämtlicher} ganzer rationaler Zahlen und stellt andererseits die Einheit vor.

Analog kann man den größten gemeinsamen Teiler beliebig vieler ganzer rationaler Zahlen, die nicht sämtlich verschwinden, charakterisieren.

Sind nun in einem Zahlkörper $K(\theta)$ zwei ganze Zahlen $\alpha$, $\beta$, die nicht beide verschwinden, vorgelegt und ist $\tau$ ein gemeinsamer Teiler derselben, so ist zwar eine jede Zahl von der Form $\alpha\lambda + \beta\mu$, wobei $\lambda$, $\mu$, hier und im folgenden, beliebige ganze Zahlen in $K(\theta)$ bedeuten sollen, durch $\tau$ teilbar; es braucht dann aber nicht immer einen solchen Teiler $\tau$ von $\alpha$ und $\beta$ zu geben, daß auch umgekehrt dieses $\tau$ und damit alle durch $\tau$ teilbaren Zahlen des Körpers in der Form $\alpha\lambda + \beta\mu$ darstellbar wären.

In der Tat, wenn etwa $\alpha, \beta$ durch keine ganze Zahl in $K(\theta)$, abgesehen von den Einheiten, beide gleichzeitig teilbar sind, so kämen für $\tau$ hier eben nur die Einheiten in Betracht und es wäre die Frage, \Pg{154}ob notwendig jede Zahl in $K(\theta)$, insbesondere also die Zahl $1$, sich in der Form $\alpha\lambda + \beta\mu$ darstellen läßt. Nehmen wir nun beispielsweise die Zahlen $5$, $2 + \sqrt{-6}$ in dem vorhin betrachteten Körper $K(\sqrt{-6})$, so würde aus
\FA{5-2}\[(2 + \sqrt{-6})\lambda + 5\mu = 1 \tag{2}\]
durch Multiplikation mit $(2 - \sqrt{-6})/5$
\[2\lambda + (2 - \sqrt{-6})\mu = \frac{2 - \sqrt{-6}}{5}\]
folgen, also müßte die Zahl $(2 - \sqrt{-6})/5$ mit der Norm $\frac{2}{5}$ ganz sein, dies ist aber ausgeschlossen. Die Gleichung \FR{5-2}{(2)} hat somit keine Lösung in ganzen Zahlen $\lambda$, $\mu$, trotzdem $5$ und $2 + \sqrt{-6}$ im vorliegenden Körper keinen von den Einheiten verschiedenen gemeinsamen Teiler haben; der Inbegriff $(\alpha, \beta)$ der Zahlen von der Form $\alpha\lambda + \beta\mu$ ist also im vorliegenden Falle, trotz anscheinend teilerfremder $\alpha$, $\beta$, nicht identisch mit dem Inbegriff der ganzen Zahlen in $K(\theta)$.

Suchen wir die hier angetroffene Abweichung der Umstände in einem algebraischen Körper von denen im Körper der rationalen Zahlen aufzuklären.

Wenn eine ganze rationale Zahl $g$, die $\neq 0$ ist, im Körper der rationalen Zahlen zwei wesentlich verschiedene echte Zerlegungen hat,
\[g = aa^* = bb^*,\]
so schließen wir daraus, daß jeder Faktor in der einen Zerlegung mit mindestens einem Faktor in der anderen Zerlegung einen von $1$ verschiedenen Teiler gemein hat, also gewiß mindestens eine der Ungleichheiten
\[(a, b) \neq (1), \quad (a^*, b) \neq (1)\]
statthat, unter $(1)$ die Gesamtheit der ganzen rationalen Zahlen verstanden. Haben wir es dagegen mit algebraischen Zahlen ($\neq 0$) zu tun, wie in dem Beispiel in $K(\sqrt{-6})$:
\[10 = (2 + \sqrt{-6})(2 - \sqrt{-6}) = 2 \cdot 5,\]
so wäre da der Schluß, daß $2 + \sqrt{-6}$ oder doch $-\sqrt{-6}$\Sic{19} und $5$ einen von den Einheiten verschiedenen Teiler in $K(\sqrt{-6})$ gemein haben, falsch; nichtsdestoweniger ist aber nach dem, was wir soeben ausgeführt haben,
\[(2 + \sqrt{-6}, 5) \neq (1) \text{ und desgleichen } (2 - \sqrt{-6}, 5) \neq (1);\]
dabei soll allgemein unter $(\gamma)$ der Inbegriff aller Zahlen $\nu\gamma$ im Körper mit ganzzahligen $\nu$, also speziell unter $(1)$ der Inbegriff sämtlicher ganzer Zahlen des Körpers verstanden werden.

Dieser Sachverhalt führt unmittelbar dazu, im Körper neben den einfachen Zahlen, wie vorhin $\alpha$, $\beta$, auch die Inbegriffe $(\alpha, \beta)$, die durch \Pg{155}Zusammenfassung aller Zahlen von einer Form $\alpha\lambda + \beta\mu$ entstehen, der Betrachtung zu unterziehen; es zeigt sich dann, daß \emph{für derartige Inbegriffe nach Einführung entsprechender Definitionen die Gesetze der multiplikativen Zahlentheorie wieder mit ihrem ursprünglichen, dem Körper der rationalen Zahlen eigenen Wortlaute gelten.} Solche Inbegriffe sind es, die Dedekind unter dem Namen der \emph{Ideale} in die Zahlentheorie eingeführt hat.

Sind $\alpha_1$, $\alpha_2$, $\ldots$, $\alpha_h$ beliebige ganze Zahlen eines Körpers $K(\theta)$, so verstehen wir unter dem aus diesen Zahlen hervorgehenden \emph{Ideal}, in Zeichen dem Ideal
\[\mathfrak{a} = (\alpha_1, \alpha_2, \ldots, \alpha_h),\]
in $K(\theta)$, den Inbegriff aller derjenigen Zahlen in $K(\theta)$, welche sich irgendwie in der Form
\[\mu_1\alpha_1 + \mu_2\alpha_2 + \cdots + \mu_h\alpha_h\]
darstellen, wobei $\mu_1, \mu_2, \ldots, \mu_h$ irgendwelche ganze Zahlen in $K(\theta)$ sein dürfen. Bei dieser Begriffsbildung des Ideals soll immer stillschweigend angenommen werden, daß die zugrunde liegenden Zahlen $\alpha_1$, $\alpha_2$, $\ldots$, $\alpha_h$ nicht sämtlich Null sind; jedes Ideal soll also stets auch von Null verschiedene Zahlen enthalten.

Wir nennen zwei Ideale
\[\mathfrak{a} = (\alpha_1, \alpha_2, \ldots, \alpha_h), \quad \mathfrak{b} = (\beta_1, \beta_2, \ldots, \beta_k)\]
gleich, wenn sie aus genau derselben Gesamtheit von Zahlen bestehen, wenn also jede Zahl des einen in dem anderen enthalten ist und umgekehrt. Hierfür ist, wie man sofort sieht, erforderlich und hinreichend, daß jede der Zahlen $\beta_1$, $\beta_2$, $\ldots$, $\beta_k$ sich in $\mathfrak{a}$ und jede der Zahlen $\alpha_1$, $\alpha_2$, $\ldots$, $\alpha_h$ sich in $\mathfrak{b}$ vorfinde.

Der einfachste Fall eines Ideals ist die Gesamtheit aller möglichen Produkte $\mu\alpha$ einer einzelnen von Null verschiedenen ganzen Zahl $\alpha$ des Körpers in beliebige ganzzahlige, im Körper enthaltene $\mu$:
\[\mathfrak{a} = (\alpha);\]
ein solches Ideal heißt ein \emph{\Example{32}Hauptideal.}

Das Hauptideal $(1)$ ist mit dem Inbegriff aller ganzen Zahlen des Körpers identisch; wir bezeichnen es auch mit $\mathfrak{o}$.

Sind zwei Hauptideale $(\alpha)$, $(\beta)$ im Körper einander gleich, so muß es hiernach im Körper zwei ganze Zahlen $\lambda$, $\mu$ geben, so daß
\[\beta = \mu\alpha, \quad \alpha = \lambda\beta\]
wird; alsdann ist
\[\alpha = \lambda\mu\alpha\]
oder
\[1 = \lambda\mu,\]
was nur so stattfinden kann, daß $\lambda$, $\mu$ zueinander reziproke Einheiten, \Pg{156}also $\alpha$, $\beta$ zueinander assoziierte Zahlen sind. Gleiche Hauptideale bestimmen somit bis auf eine Einheit als Faktor eine und dieselbe (von Null verschiedene) ganze Zahl.

Auch ein aus beliebig vielen gegebenen ganzen Zahlen des Körpers hervorgehendes Ideal kann ein Hauptideal sein. In diesem Falle definiert es den \emph{größten gemeinsamen Teiler} der gegebenen Zahlen in ganz entsprechender Bedeutung, wie dieser Begriff im Körper der rationalen Zahlen auftritt. Denn ist etwa
\[(\alpha_1, \alpha_2) = (\alpha),\]
so muß es ganze Zahlen $\mu_1$, $\mu_2$, $\lambda_1$, $\lambda_2$ im Körper derart geben, daß
\[\alpha_1 = \mu_1\alpha, \quad \alpha_2 = \mu_2\alpha, \quad \alpha = \lambda_1\alpha_1 + \lambda_2\alpha_2\]
wird; nun folgt aus den zwei ersten dieser Gleichungen, daß $\alpha$ gemeinsamer Teiler von $\alpha_1$, $\alpha_2$ ist, aus der dritten, daß $\alpha$ durch jeden gemeinsamen Teiler von $\alpha_1$, $\alpha_2$ teilbar ist, also aus allen drei Gleichungen zusammen, daß das Ideal $(\alpha_1, \alpha_2)$ genau mit dem Inbegriff aller Vielfachen eines gewissen sogenannten „größten“ gemeinsamen Teilers von $\alpha_1$, $\alpha_2$ identisch ist.

\setcounter{footnote}{0}\PaperStart{58}{§ 3. Basis eines Ideals}
\SecTitle{§~3.}{\Example{5}Basis eines Ideals.}

Wir wollen die weiteren Entwicklungen über Ideale an dem Beispiel eines kubischen Körpers $K(\theta)$ vornehmen.

Im Anschluß an die in \Go{\Here-48}{Kap. IV § 2} für den Inbegriff der ganzen Zahlen in $K(\theta)$ gegebene geometrische Darstellung läßt sich auch für ein beliebiges in $K(\theta)$ gegebenes Ideal $\mathfrak{a} = (\alpha_1, \alpha_2, \ldots, \alpha_h)$ ein geometrisches Bild gewinnen. Es sei
\[\omega = x\omega_1 + y\omega_2 + z\omega_3\]
eine Basisform für den Körper $K(\theta)$. Wir deuten $x$, $y$, $z$ als Parallelkoordinaten im Raume und wollen das Gitter in $x$, $y$, $z$, welches ein geometrisches Bild für die \emph{sämtlichen} ganzen Zahlen in $K(\theta)$ liefert, mit $\mathfrak{G}(\mathfrak{o})$ bezeichnen. Dann bildet die Menge aller jener Punkte in $\mathfrak{G}(\mathfrak{o})$, welche speziell den Zahlen des Ideals $\mathfrak{a}$ entsprechen, ebenfalls ein dreidimensionales Punktgitter, $\mathfrak{G}(\mathfrak{a})$. In der Tat: erstens besitzt diese Punktmenge die parallelogrammatische Grundeigenschaft eines Punktgitters, indem aus beliebigen zwei Zahlen des Ideals,
\[\begin{aligned} \alpha &= \mu_1\alpha_1 + \cdots + \mu_h\alpha_h = p\omega_1 + q\omega_2 + r\omega_3, \\ \alpha^* &= \mu_1^*\alpha_1 + \cdots + \mu_h^*\alpha_h = p^*\omega_1 + q^*\omega_2 + r^*\omega_3, \end{aligned}\]
durch Subtraktion eine Zahl
\[\alpha^* - \alpha = (p^* - p)\omega_1 + (q^* - q)\omega_2 + (r^* - r)\omega_3\]
hervorgeht, die jedesmal wieder dem Ideal angehört; und zweitens \Pg{157}liegen die Punkte von $\mathfrak{G}(\mathfrak{a})$ nicht sämtlich in einer Ebene; denn bedeutet $\alpha$ eine beliebige Zahl $\neq 0$ in $\mathfrak{a}$, so liegen jedenfalls diejenigen drei Punkte von $\mathfrak{G}(\mathfrak{a})$, welche den drei (offenbar dann ebenfalls in $\mathfrak{a}$ enthaltenen) Zahlen $\alpha\omega_1$, $\alpha\omega_2$, $\alpha\omega_3$ bzw. entsprechen, sicher nicht in einer Ebene mit dem Nullpunkte, indem die Diskriminante der genannten drei Zahlen
\[\Delta^2(\alpha\omega_1, \alpha\omega_2, \alpha\omega_3) = (\operatorname{Nm}\alpha)^2 \cdot \Delta^2(\omega_1, \omega_2, \omega_3),\]
also $\neq 0$ ist.

In der wiederholt dargelegten Weise können wir sonach in $\mathfrak{G}(\mathfrak{a})$ auf unendlich viele Arten drei Punkte
\[C_1 = (p_1, q_1, r_1), \quad C_2 = (p_2, q_2, r_2), \quad C_3 = (p_3, q_3, r_3)\]
bestimmen, so daß aus dem Tetraeder $OC_1C_2C_3$ sich das ganze Gitter $\mathfrak{G}(\mathfrak{a})$ ableitet, als die Gesamtheit derjenigen Punkte $S = (X, Y, Z)$ in $\mathfrak{G}(\mathfrak{o})$, für welche die vektorielle Relation
\[OS = X \cdot OC_1 + Y \cdot OC_2 + Z \cdot OC_3\]
mit ganzzahligen rationalen $X$, $Y$, $Z$ besteht. Sind nun $\gamma_1$, $\gamma_2$, $\gamma_3$ diejenigen ganzen Zahlen in $K(\theta)$, welche den Punkten $C_1$, $C_2$, $C_3$ in $\mathfrak{G}(\mathfrak{o})$ bzw. entsprechen, also in $\mathfrak{a}$ enthalten sind und mit den Basiszahlen $\omega_1$, $\omega_2$, $\omega_3$ von $K(\theta)$ mittels der Gleichungen
\FA{5-3}\[\begin{aligned} \gamma_1 &= p_1\omega_1 + q_1\omega_2 + r_1\omega_3, \\ \gamma_2 &= p_2\omega_1 + q_2\omega_2 + r_2\omega_3, \\ \gamma_3 &= p_3\omega_1 + q_3\omega_2 + r_3\omega_3 \end{aligned} \tag{3}\]
zusammenhängen, so entspricht jedem Punkte $(X = P, Y = Q, Z = R)$ des Punktgitters $\mathfrak{G}(\mathfrak{a})$ eine Zahl in $\mathfrak{a}$, nämlich $P\gamma_1 + Q\gamma_2 + R\gamma_3$, und umgekehrt läßt sich jede Zahl des Ideals $\mathfrak{a}$ in der Form
\[P\gamma_1 + Q\gamma_2 + R\gamma_3\]
mit ganzzahligen rationalen, eindeutig bestimmten $P$, $Q$, $R$ darstellen. Daraus folgt der Satz:

\AtKey{\Here-th-t-XXXVIII}XXXVIII. \emph{In einem Ideal eines kubischen Körpers lassen sich stets (auf unendlich viele Weisen) drei Zahlen derart angeben, daß durch dieselben sich jede Zahl des Ideals linear homogen mit ganzzahligen rationalen Koeffizienten, und zwar nur in einer Weise, darstellen läßt.}

Drei Zahlen im Ideal von der bezeichneten Eigenschaft heißen eine \emph{Basis des Ideals.}

Ist das Ideal ein Hauptideal $(\alpha)$, so bilden direkt die drei Produkte $\alpha\omega_1$, $\alpha\omega_2$, $\alpha\omega_3$ eine Basis desselben; denn da jede ganze Zahl $\mu$ des Körpers sich in der Form
\[\mu = p\omega_1 + q\omega_2 + r\omega_3\]
\Pg{158}mit ganzen rationalen $p$, $q$, $r$ darstellt, so folgt hieraus für jede Zahl $\mu\alpha$ in $(\alpha)$ die Darstellung:
\[\mu\alpha = p \cdot \alpha\omega_1 + q \cdot \alpha\omega_2 + r \cdot \alpha\omega_3.\]

Sind $\gamma_1$, $\gamma_2$, $\gamma_3$ beliebige drei ganze Zahlen in $K(\theta)$ mit nicht verschwindender Diskriminante, so führt die Gesamtheit derjenigen ganzen Zahlen in $K(\theta)$, welche sich in der Form $P\gamma_1 + Q\gamma_2 + R\gamma_3$ mit ganzzahligen rationalen $P$, $Q$, $R$ darstellen, --- genannt der \emph{Modul} $[\gamma_1, \gamma_2, \gamma_3]$, --- immer auf ein in $\mathfrak{G}(\mathfrak{o})$ enthaltenes dreidimensionales Gitter; indessen muß eine solche Gesamtheit von Zahlen nicht notwendig ein Ideal vorstellen. Soll sie nämlich ein Ideal sein, so müssen auch sämtliche Zahlen $\mu_1\gamma_1 + \mu_2\gamma_2 + \mu_3\gamma_3$, wobei $\mu_1$, $\mu_2$, $\mu_3$ \emph{beliebige} ganze, nicht bloß rationale, Zahlen in $K(\theta)$ sind, ebenfalls diesem Ideal angehören, also in der Form
\[P\gamma_1 + Q\gamma_2 + R\gamma_3\]
mit ganzen rationalen $P$, $Q$, $R$ darstellbar sein. Vor allem müssen dann somit auch die Zahlen
\FA{5-4}\[\begin{array}{lll} \gamma_1\omega_1, & \gamma_2\omega_1, & \gamma_3\omega_1, \\ \gamma_1\omega_2, & \gamma_2\omega_2, & \gamma_3\omega_2, \\ \gamma_1\omega_3, & \gamma_2\omega_3, & \gamma_3\omega_3 \end{array} \tag{4}\]
in der besagten Form darstellbar sein. Diese letztere Bedingung ist aber auch hinreichend dafür, daß der Modul $[\gamma_1, \gamma_2, \gamma_3]$ ein Ideal vorstellt; denn sobald sie erfüllt ist, läßt sich \emph{jede} Zahl
\[\mu_1\gamma_1 + \mu_2\gamma_2 + \mu_3\gamma_3\]
in der besagten Form darstellen, indem sie sich aus den neun Zahlen \FR{5-4}{(4)} linear homogen mit ganzzahligen rationalen Koeffizienten zusammensetzen läßt.

\setcounter{footnote}{0}\PaperStart{59}{§ 4. Norm eines Ideals}
\SecTitle{§~4.}{\Example{47}Norm eines Ideals.}

Bilden wir für ein gegebenes Ideal $\mathfrak{a}$ die Diskriminante einer in den Ausdrücken \FR{5-3}{(3)} dargestellten Basis $\gamma_1$, $\gamma_2$, $\gamma_3$ desselben, so ergibt sich:
\FA{5-5}\[\Delta^2(\gamma_1, \gamma_2, \gamma_3) = \begin{vmatrix} \gamma_1, & \gamma_2, & \gamma_3 \\ \gamma_1', & \gamma_2', & \gamma_3' \\ \gamma_1'', & \gamma_2'', & \gamma_3'' \end{vmatrix}^2 = \Delta^2(\omega_1, \omega_2, \omega_3) \cdot \begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix}^2; \tag{5}\]
diese Diskriminante wird also gleich dem Produkt aus der Diskriminante des Körpers in das Quadrat der Determinante \Pg{159}
\[\begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix}.\]
Den Betrag dieser letzteren Determinante, welcher, wie sogleich deutlich werden wird, von der Wahl der Basis $\gamma_1$, $\gamma_2$, $\gamma_3$ in $\mathfrak{a}$ unabhängig ist, bezeichnen wir als die \emph{Norm des Ideals} $\mathfrak{a}$, in Zeichen: $\operatorname{Nm}\mathfrak{a}$.

Ist $\mathfrak{a}$ ein Hauptideal, $= (\alpha)$, so kann für dasselbe (vgl. \Go{\Here-58}{§ 3})
\FA{5-6}\[\gamma_1 = \alpha\omega_1, \quad \gamma_2 = \alpha\omega_2, \quad \gamma_3 = \alpha\omega_3 \tag{6}\]
als Basis angenommen werden und es wird dann
\FA{5-7}\[\Delta^2(\gamma_1, \gamma_2, \gamma_3) = \Delta^2(\omega_1, \omega_2, \omega_3) \cdot (\alpha\alpha'\alpha'')^2 = \Delta^2(\omega_1, \omega_2, \omega_3) \cdot (\operatorname{Nm}\alpha)^2; \tag{7}\]
sonach ist die Norm eines Hauptideals $(\alpha)$ bis eventuell auf das Vorzeichen, (das ja bei der Norm eines Ideals stets positiv ist), gleich der Norm der Zahl $\alpha$, aus welcher das Hauptideal hervorgeht. Dadurch erscheint die Verwendung des Wortes „Norm“ auch hier bei den Idealen gerechtfertigt.

Die Norm eines Ideals $\mathfrak{a}$ hat eine einfache geometrische Bedeutung: \emph{sie ist gleich dem Volumen des Grundparallelepipeds im Gitter $\mathfrak{G}(\mathfrak{a})$, welches die Zahlen des Ideals $\mathfrak{a}$ repräsentiert,} --- bezogen auf das Grundparallelepiped des die Gesamtheit der ganzen Zahlen des Körpers darstellenden Gitters $\mathfrak{G}(\mathfrak{o})$ als Volumeneinheit. Denn bezeichnen wir, wie in \Go{\Here-58}{§ 3}, mit $x$, $y$, $z$ die dem Gitter $\mathfrak{G}(\mathfrak{o})$ zugrunde gelegten Koordinaten und mit $X$, $Y$, $Z$ diejenigen für $\mathfrak{G}(\mathfrak{a})$, so ist, bei den von uns in \Go{\Here-58}{§ 3} angewandten weiteren Bezeichnungen
\FA{5-8}\[\begin{aligned} x &= p_1X + p_2Y + p_3Z, \\ y &= q_1X + q_2Y + q_3Z, \\ z &= r_1X + r_2Y + r_3Z \end{aligned} \tag{8}\]
und folglich berechnet sich das Volumen des Grundparallelepipeds von $\mathfrak{G}(\mathfrak{a})$ in den $x$, $y$, $z$-Koordinaten zu
\[\iiint dx\,dy\,dz = \left|\frac{d(x, y, z)}{d(X, Y, Z)}\right| \iiint dX\,dY\,dZ = abs \begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix} = \operatorname{Nm}\mathfrak{a}.\]
Wir können dieser Tatsache, wenn wir eine hierauf passende Bemerkung in \Go{\Here-39}{Kap. III § 13} (\Go{\Here-p-88}{S. 88}) beachten, auch durch die Aussage Ausdruck geben, daß $\operatorname{Nm}\mathfrak{a}$ \emph{der Anzahl derjenigen Gitterpunkte in $\mathfrak{G}(\mathfrak{o})$ gleichkommt, welche dem Bereiche}
\[0 \leq X < 1, \quad 0 \leq Y < 1, \quad 0 \leq Z < 1\]
\emph{des Grundparallelepipeds von $\mathfrak{G}(\mathfrak{a})$ angehören.} Mit Rücksicht darauf \Pg{160}können wir den \emph{reziproken} Wert von $\operatorname{Nm}\mathfrak{a}$ auch als die \emph{Dichte des Ideals} $\mathfrak{a}$ (scil. relativ zum Ideal $\mathfrak{o}$) bezeichnen.

\setcounter{footnote}{0}\PaperStart{60}{§ 5. Äquivalente Ideale. Idealklassen}
\SecTitle{§~5.}{\Example{3}Äquivalente Ideale. \Example{35}Idealklassen.}

Wenn für zwei Ideale $\mathfrak{a}$, $\mathfrak{b}$ in dem vorliegenden kubischen Körper $K(\theta)$ solche Basiszahlen $\alpha_1$, $\alpha_2$, $\alpha_3$ resp. $\beta_1$, $\beta_2$, $\beta_3$ angebbar sind, die einander proportional sind, so daß also
\[\frac{\alpha_1}{\beta_1} = \frac{\alpha_2}{\beta_2} = \frac{\alpha_3}{\beta_3}\]
gilt, so nennt man die Ideale $\mathfrak{a}$, $\mathfrak{b}$ einander \emph{äquivalent} und schreibt dies in Zeichen:
\[\mathfrak{a} \sim \mathfrak{b}.\]
Es läßt sich alsdann zu jeder beliebigen Basis $\alpha_1^*$, $\alpha_2^*$, $\alpha_3^*$ in $\mathfrak{a}$ eine Basis $\beta_1^*$, $\beta_2^*$, $\beta_3^*$ in $\mathfrak{b}$ derart angeben, daß die Elemente der einen proportional sind den Elementen der anderen, --- wodurch erst der Begriff der Äquivalenz unabhängig von der Auswahl eines besonderen Paars entsprechender Basen in den Idealen wird. Denn die Basis $\alpha_1^*$, $\alpha_2^*$, $\alpha_3^*$ geht aus $\alpha_1$, $\alpha_2$, $\alpha_3$ jedenfalls durch eine lineare homogene Substitution mit ganzzahligen rationalen Koeffizienten und mit einer Determinante $\pm 1$ hervor und dieselbe unimodulare Substitution ergibt, auf die Zahlen $\beta_1$, $\beta_2$, $\beta_3$ angewandt, drei Zahlen $\beta_1^*$, $\beta_2^*$, $\beta_3^*$, welche wieder eine Basis von $\mathfrak{b}$ darstellen werden; ist nun dabei, der Voraussetzung gemäß, etwa
\FA{5-9}\[\beta_1 = \chi\alpha_1, \quad \beta_2 = \chi\alpha_2, \quad \beta_3 = \chi\alpha_3, \tag{9}\]
worin $\chi$ eine Zahl $(\neq 0)$ in $K(\theta)$ bedeutet, so folgt daraus sofort im Einklang mit unserer Behauptung:
\[\beta_1^* = \chi\alpha_1^*, \quad \beta_2^* = \chi\alpha_2^*, \quad \beta_3^* = \chi\alpha_3^*.\]

Zwei Hauptideale $(\alpha)$, $(\beta)$ im Körper $K(\theta)$ sind immer äquivalent; denn aus einer Basis $\omega_1$, $\omega_2$, $\omega_3$ des Körpers ergeben sich in der Form $\alpha\omega_1$, $\alpha\omega_2$, $\alpha\omega_3$; $\beta\omega_1$, $\beta\omega_2$, $\beta\omega_3$ Basen der zwei genannten Hauptideale, woraus unmittelbar die Proportionalität dieser letzteren zwei Basen, mit dem Quotienten $\chi = (\beta/\alpha)$, einleuchtet. Sonach \emph{ist ein beliebiges Hauptideal im Körper äquivalent dem Hauptideal} $(1)$.

Die Äquivalenz von Idealen läßt sich noch auf eine andere Weise definieren, wodurch dieser Begriff in ein helleres Licht gerückt wird.

Die Gesamtheit der Zahlen im Ideal $\mathfrak{a}$ bzw. $\mathfrak{b}$ stellt sich mittels einer Basis $\alpha_1$, $\alpha_2$, $\alpha_3$ in $\mathfrak{a}$ bzw. einer Basis $\beta_1$, $\beta_2$, $\beta_3$ in $\mathfrak{b}$ in der Form \Pg{161}
\FA{5-10}\[\left.\begin{aligned}{}& X\alpha_1 + Y\alpha_2 + Z\alpha_3 \\ \text{bzw.}\qquad & \\ & X\beta_1 + Y\beta_2 + Z\beta_3 \end{aligned}\right\} \tag{10}\]
dar, worin $X$, $Y$, $Z$ unabhängig voneinander sämtliche ganzen rationalen Werte durchlaufen. Wenn also beide Ideale $\mathfrak{a}$, $\mathfrak{b}$ äquivalent sind und demgemäß gewisse Basen derselben, etwa eben $\alpha_1$, $\alpha_2$, $\alpha_3$; $\beta_1$, $\beta_2$, $\beta_3$, durch Relationen \FR{5-9}{(9)} miteinander verbunden sind, so erkennen wir aus \FR{5-10}{(10)}, daß zu jeder beliebigen Zahl $\alpha$ in $\mathfrak{a}$ dann eine Zahl $\beta$ in $\mathfrak{b}$ derart gehört, daß $\beta/\alpha$ gleich dem in \FR{5-9}{(9)} bezeichneten Proportionalitätsfaktor $\chi$ wird. Denken wir uns nun $\chi$, welches irgend eine Zahl im Körper sein mag, als Quotienten zweier ganzer Zahlen des Körpers, $= \mu/\nu$, dargestellt, so haben wir:
\[\nu\beta = \mu\alpha,\]
d. h.: \emph{die Gesamtheit der Produkte aller Zahlen des Ideals $\mathfrak{a}$ in die Zahl $\mu$ ist mit der Gesamtheit der Produkte aller Zahlen des Ideals $\mathfrak{b}$ in die Zahl $\nu$ identisch.}

Wir definieren nun als das \emph{Produkt $\mu\mathfrak{a}$ eines Ideals}
\[\mathfrak{a} = (\alpha_1, \alpha_2, \ldots, \alpha_h)\]
\emph{in eine von Null verschiedene ganze Zahl $\mu$ des Körpers} den Inbegriff sämtlicher Produkte von $\mu$ in die Zahlen des Ideals $\mathfrak{a}$. Man sieht leicht, daß dieser Inbegriff ebenfalls ein Ideal im Körper ist, und zwar das aus den Zahlen $\mu\alpha_1$, $\mu\alpha_2$, $\ldots$, $\mu\alpha_h$ hervorgehende Ideal.

Sonach lassen sich zu zwei äquivalenten Idealen $\mathfrak{a}$, $\mathfrak{b}$ immer zwei von Null verschiedene ganze Zahlen $\mu$, $\nu$ derart angeben, daß
\FA{5-11}\[\nu\mathfrak{b} = \mu\mathfrak{a} \tag{11}\]
wird. Umgekehrt sind zwei Ideale $\mathfrak{a}$, $\mathfrak{b}$ von einem derartigen Zusammenhange immer einander äquivalent; denn aus einer beliebigen Basis von $\mathfrak{a}$ folgt dann sofort eine hierzu elementenweise proportionale Basis für $\mathfrak{b}$. \emph{Die Äquivalenz von Idealen kann somit durch diesen Zusammenhang \FR{5-11}{(11)} definiert werden.}

Es ist unmittelbar klar, daß \emph{zwei Ideale, welche demselben dritten äquivalent sind, auch untereinander äquivalent sind.} Dieser Umstand legt die Einteilung aller Ideale eines Körpers in Inbegriffe von untereinander äquivalenten Idealen nahe. Ein solcher Inbegriff heißt eine \emph{Klasse von Idealen.}

\emph{Alle Hauptideale eines Körpers bilden offenbar eine Idealklasse für sich,} --- die sogenannte \emph{Hauptklasse.}

\setcounter{footnote}{0}\PaperStart{61}{§ 6. Endlichkeit der Anzahl der Idealklassen}
\SecTitle{\Pg{162}§~6.}{Endlichkeit der Anzahl der Idealklassen.}

\AtKey{\Here-th-t-XXXIX}XXXIX. \emph{Die Anzahl der sämtlichen in einem algebraischen Zahlkörper vorhandenen Idealklassen ist endlich.}

Den Beweis dieses Satzes werden wir auf Grund bereits in \Go{\Here-C3}{Kap. III} erledigter zahlengeometrischer Überlegungen führen, wobei wir uns, wie bisher, das Beispiel eines kubischen Körpers $K(\theta)$ vor Augen halten.

Es sei $D$ die Diskriminante, $\omega_1$, $\omega_2$, $\omega_3$ eine Basis von $K(\theta)$. Wir denken uns ein beliebiges Ideal $\mathfrak{a}$ in $K(\theta)$ und es sei $\gamma_1$, $\gamma_2$, $\gamma_3$ eine Basis von $\mathfrak{a}$. Alle Zahlen in $\mathfrak{a}$ werden dann durch die Form
\FA{5-12}\[\Xi = \gamma_1 X + \gamma_2 Y + \gamma_3 Z \tag{12}\]
mittels ganzzahliger rationaler $X$, $Y$, $Z$ geliefert und die dazu konjugierten Zahlen werden bzw. durch die Formen
\FA{5-12p}\[\Eta = \gamma_1' X + \gamma_2' Y + \gamma_3' Z, \tag{12$'$}\]
\FA{5-12pp}\[\Zeta = \gamma_1'' X + \gamma_2'' Y + \gamma_3'' Z, \tag{12$''$}\]
jedesmal mittels derselben Werte der Variabeln, dargestellt. Auf die drei Formen \FR{5-12}{(12)}, \FR{5-12p}{(12$'$)}, \FR{5-12pp}{(12$''$)}, welche die Determinante
\[\Delta(\gamma_1, \gamma_2, \gamma_3) = \pm \sqrt{D} \cdot \operatorname{Nm} \mathfrak{a}\]
haben (s. Gleich. \FR{5-5}{(5)}), wenden wir den Satz \Go{\Here-th-t-XVIIp}{XVII$'$} (\Go{\Here-p-80}{S. 80}) oder den Satz \Go{\Here-th-t-XVIIIp}{XVIII$'$} (\Go{\Here-p-82}{S. 82}) an, je nachdem $D$ positiv oder negativ ist; danach läßt sich im Ideal $\mathfrak{a}$ eine solche von Null verschiedene Zahl
\[\gamma = \gamma_1 P + \gamma_2 Q + \gamma_3 R\]
ermitteln, welche nebst ihren konjugierten $\gamma'$, $\gamma''$ der Ungleichung
\FA{5-13}\[|\gamma\gamma'\gamma''| < \varpi \, |\sqrt{D}| \operatorname{Nm} \mathfrak{a} \tag{13}\]
genügt, wobei der Zahlenfaktor $\varpi$ gleich $2/9$ oder $8/9\pi$ zu nehmen ist, je nachdem $D$ positiv oder negativ ist.

Wir stellen nun dem Ideal $\mathfrak{a}$ das aus der Zahl $\gamma$ hervorgehende Hauptideal $(\gamma)$ mit der Basis $\gamma\omega_1$, $\gamma\omega_2$, $\gamma\omega_3$ an die Seite; die sämtlichen Zahlen in $(\gamma)$, sowie die dazu bzw. konjugierten Zahlen sind dann bzw. in den Formen
\FA{5-14}\[\bar{\xi} = \gamma(\omega_1 \bar{x} + \omega_2 \bar{y} + \omega_3 \bar{z}), \tag{14}\]
\FA{5-14p}\[\bar{\eta} = \gamma'(\omega_1' \bar{x} + \omega_2' \bar{y} + \omega_3' \bar{z}), \tag{14$'$}\]
\FA{5-14pp}\[\bar{\zeta} = \gamma''(\omega_1'' \bar{x} + \omega_2'' \bar{y} + \omega_3'' \bar{z}) \tag{14$''$}\]
mit ganzzahligen rationalen $\bar{x}$, $\bar{y}$, $\bar{z}$ enthalten.

\Pg{163}Wir suchen nun in dem Punktgitter $\mathfrak{G}(\mathfrak{o})$ die beiden darin enthaltenen Punktgitter $\mathfrak{G}(\mathfrak{a})$, $\mathfrak{G}(\gamma)$ auf, welche die Ideale $\mathfrak{a}$, $(\gamma)$ bzw. repräsentieren und deren ersteres durch die Gleichungen \FR{5-12}{(12)}, \FR{5-12p}{(12$'$)}, \FR{5-12pp}{(12$''$)} auf ein Grundparallelepiped
\FA{5-15}\[0 \leq X < 1, \quad 0 \leq Y < 1, \quad 0 \leq Z < 1, \tag{15}\]
letzteres durch die Gleichungen \FR{5-14}{(14)}, \FR{5-14p}{(14$'$)}, \FR{5-14pp}{(14$''$)} auf ein Grundparallelepiped
\FA{5-16}\[0 \leq \bar{x} < 1, \quad 0 \leq \bar{y} < 1, \quad 0 \leq \bar{z} < 1 \tag{16}\]
bezogen ist. Da alle Zahlen des Ideals $(\gamma)$ zugleich Zahlen von $\mathfrak{a}$ sind, so ist dabei das Gitter $\mathfrak{G}(\gamma)$ in dem Gitter $\mathfrak{G}(\mathfrak{a})$ enthalten. Es kann sich nun $\mathfrak{G}(\gamma)$ völlig mit $\mathfrak{G}(\mathfrak{a})$ decken und anderenfalls können wir nach der in \Go{\Here-40}{Kap. III § 14} gegebenen Methode das dichtere, mehr Punkte aufweisende Gitter $\mathfrak{G}(\mathfrak{a})$ an das im Raume weniger dicht zerstreute Gitter $\mathfrak{G}(\gamma)$ \emph{adaptieren,} d. h. wir können stets für das \emph{enthaltende} Gitter $\mathfrak{G}(\mathfrak{a})$ an Stelle von $X$, $Y$, $Z$, durch eine lineare homogene Substitution mit rationalen ganzzahligen Koeffizienten und einer Determinante $\pm 1$, solche neue Variable $\bar{X}$, $\bar{Y}$, $\bar{Z}$ auf eindeutig bestimmte Weise einführen, welche mit jenen $\bar{x}$, $\bar{y}$, $\bar{z}$ durch Gleichungen
\FA{5-17}\[\begin{aligned} \bar{X} &= l_1 \bar{x} + {} & l_2 \bar{y} + {} & & l_3 \bar{z}, \\ \bar{Y} &= & m_2 \bar{y} + {} & & m_3 \bar{z}, \\ \bar{Z} &= & & & n_3 \bar{z}\phantom{,} \end{aligned} \tag{17}\]
zusammenhängen, wobei $l_1$, $l_2$, $m_2$, $l_3$, $m_3$, $n_3$ ganze rationale Zahlen sind und überdies die Bedingungen
\FA{5-18}\[l_1 > 0, \quad m_2 > 0, \quad n_3 > 0, \tag{18}\]
\FA{5-19}\[0 \leq \frac{l_2}{m_2} < 1, \quad 0 \leq \frac{l_3}{n_3} < 1, \quad 0 \leq \frac{m_3}{n_3} < 1 \tag{19}\]
erfüllt sind.

Ist nun $\bar{\gamma}_1$, $\bar{\gamma}_2$, $\bar{\gamma}_3$ jene Basis in $\mathfrak{a}$, welche den Gitterkoordinaten $\bar{X}$, $\bar{Y}$, $\bar{Z}$ in bewußter Weise zugrunde liegt, so gilt für je zwei Systeme rationaler Werte $(\bar{X}, \bar{Y}, \bar{Z})$, $(\bar{x}, \bar{y}, \bar{z})$, welche vermittelst der Gleichungen \FR{5-17}{(17)} miteinander zusammenhängen, die Relation
\FA{5-20}\[\bar{\gamma}_1 \bar{X} + \bar{\gamma}_2 \bar{Y} + \bar{\gamma}_3 \bar{Z} = \gamma\omega_1 \bar{x} + \gamma\omega_2 \bar{y} + \gamma\omega_3 \bar{z}; \tag{20}\]
denn es müssen die Koeffizienten von $\bar{x}$, $\bar{y}$, $\bar{z}$ beiderseits übereinstimmen. Aus dieser Gleichung und den zwei zugehörigen, die in den zu $K(\theta)$ konjugierten Körpern statthaben, folgt unter Berücksichtigung von \FR{5-17}{(17)}, nach dem Multiplikationssatze der Determinanten:
\FA{5-21}\[\Delta(\bar{\gamma}_1, \bar{\gamma}_2, \bar{\gamma}_3) \cdot l_1 m_2 n_3 = \Delta(\gamma\omega_1, \gamma\omega_2, \gamma\omega_3). \tag{21}\]
Nun ist \Pg{164}
\[\begin{gathered} \Delta(\bar{\gamma}_1, \bar{\gamma}_2, \bar{\gamma}_3) = \pm \Delta(\gamma_1, \gamma_2, \gamma_3) = \pm \sqrt{D} \cdot \operatorname{Nm} \mathfrak{a}, \\ \Delta(\gamma\omega_1, \gamma\omega_2, \gamma\omega_3) = \pm \gamma\gamma'\gamma'' \cdot \sqrt{D}; \end{gathered}\]
aus \FR{5-21}{(21)} folgt somit:
\[l_1 m_2 n_3 = \pm \frac{\gamma\gamma'\gamma''}{\operatorname{Nm} \mathfrak{a}},\]
und hieraus wegen \FR{5-13}{(13)}:
\[l_1 m_2 n_3 < \varpi \, |\sqrt{D}|.\]
Aus dieser letzteren Ungleichung geht hervor, daß \emph{bei gegebenem $D$ zunächst für die ganzen rationalen positiven Zahlen $l_1$, $m_2$, $n_3$ in \FR{5-17}{(17)} und hernach, wegen \FR{5-19}{(19)}, auch für die übrigen Koeffizienten in den Gleichungen \FR{5-17}{(17)} hier nur eine endliche Anzahl von Wertekombinationen in Frage kommen.} Es kommen sonach überhaupt für die Substitution \FR{5-17}{(17)} bei gegebenem $D$ von vornherein nur eine endliche Anzahl von Möglichkeiten in Frage.

Denken wir uns nun die zu \FR{5-17}{(17)} reziproke Substitution gebildet, welche also die Variabeln $\bar{x}$, $\bar{y}$, $\bar{z}$ durch jene $\bar{X}$, $\bar{Y}$, $\bar{Z}$ darstellt, und sodann durch Einführung dieser Substitution in die Relation \FR{5-20}{(20)} die Größen $\bar{\gamma}_1/\gamma$, $\bar{\gamma}_2/\gamma$, $\bar{\gamma}_3/\gamma$ durch die Größen $\omega_1$, $\omega_2$, $\omega_3$ ausgedrückt, so stellen sich die ersteren durch die letzteren linear homogen dar, mit Koeffizienten, welche aus den Größen $l_1$, $l_2$, $\ldots$, $n_3$ in bestimmter Weise rational zusammengesetzt sind. Daraus folgt, daß \emph{auch für die Größen $\bar{\gamma}_1/\gamma$, $\bar{\gamma}_2/\gamma$, $\bar{\gamma}_3/\gamma$, und in der Folge auch für deren Verhältnisse $\bar{\gamma}_1 : \bar{\gamma}_2 : \bar{\gamma}_3$ in dem Körper $K(\theta)$ hier nur eine endliche Anzahl von Möglichkeiten vorliegen.}

Auf diese Weise stellt es sich heraus, daß \emph{in einem jeden Ideal $\mathfrak{a}$ eines kubischen Körpers $K(\theta)$ eine derartige Basisform $\bar{\gamma}_1 \bar{X} + \bar{\gamma}_2 \bar{Y} + \bar{\gamma}_3 \bar{Z}$ existiert, wobei für die Verhältnisse $\bar{\gamma}_1 : \bar{\gamma}_2 : \bar{\gamma}_3$ von vornherein nur eine endliche, durch den Körper bestimmte Anzahl von Möglichkeiten existiert.} Da nun einem jeden hier von vornherein denkbaren Wertesystem der besagten Verhältnisse wenn überhaupt, dann höchstens nur eine einzige Idealklasse in $K(\theta)$ entspricht, so folgt daraus, daß \emph{die Anzahl der Idealklassen in $K(\theta)$ endlich ist.}

\setcounter{footnote}{0}\PaperStart{62}{§ 7. Beispiel}
\SecTitle{§~7.}{Beispiel.}

Der hier gefundene Beweis des Satzes \Go{\Here-th-t-XXXIX}{XXXIX} gibt zugleich in jedem Einzelfalle die geeigneten Mittel an die Hand, \emph{um alle existierenden Idealklassen eines gegebenen Körpers wirklich aufzustellen.} Wir wollen dies hier an Beispielen von \emph{quadratischen Körpern} erläutern.

Durch die entsprechenden Überlegungen, wie sie in \Go{\Here-61}{§ 6} für einen \Pg{165}kubischen Körper vorgenommen wurden, kann man für einen quadratischen Körper die folgende Tatsache gewinnen: Es sei $D$ die Diskriminante und $\omega_1$, $\omega_2$ eine Basis des Körpers; bedeutet nun $\mathfrak{a}$ irgend ein Ideal in dem Körper, so existiert in $\mathfrak{a}$ immer eine Zahl $\gamma$ und eine Basis $\bar{\gamma}_1$, $\bar{\gamma}_2$, derart, daß identisch in $\bar{x}$, $\bar{y}$
\FA{5-22}\[\bar{\gamma}_1(l_1\bar{x} + l_2\bar{y}) + \bar{\gamma}_2 \cdot m_2\bar{y} = \gamma(\omega_1\bar{x} + \omega_2\bar{y}) \tag{22}\]
ist, während $l_1$, $l_2$, $m_2$ ganze rationale Zahlen sind, die den Ungleichungen
\FA{5-23}\[l_1 > 0, \quad m_2 > 0, \tag{23}\]
\FA{5-24}\[0 \leq l_2 < m_2, \tag{24}\]
\FA{5-25}\[l_1 m_2 < \varpi \left| \sqrt{D} \right| \tag{25}\]
genügen, mit $\varpi = \frac{1}{2}$ oder $= 2/\pi$, je nachdem $D > 0$ oder $< 0$ ist. Aus \FR{5-22}{(22)} folgt alsdann:
\FA{5-26}\[\frac{\bar{\gamma}_2}{\bar{\gamma}_1} = \frac{-l_2\omega_1 + l_1\omega_2}{m_2\omega_1}. \tag{26}\]

Dabei wird, wie noch bemerkt sei, die Ungleichung \FR{5-25}{(25)} durch Vermittlung von Sätzen gewonnen, welche jenen XVII$'$, XVIII$'$ analog sind und lauten:

\AtKey{\Here-th-t-XL}XL. \emph{Zu zwei linearen Formen $\xi$, $\eta$ in zwei Variabeln, mit reellen Koeffizienten und nicht verschwindender Determinante $\Delta$, lassen sich immer ganzzahlige rationale Werte der Variabeln angeben, die nicht beide verschwinden und die Ungleichung $|\xi\eta| < \frac{1}{2}|\Delta|$ bewirken.}

\emph{Zu zwei linearen Formen $\xi$, $\eta$ in zwei Variabeln mit konjugiert-komplexen Koeffizienten und nicht verschwindender Determinante $\Delta$ lassen sich immer ganzzahlige rationale Werte der Variabeln angeben, die nicht beide verschwinden und die Ungleichung $|\xi\eta| < \frac{2}{\pi}|\Delta|$ bewirken.}

(Der erste dieser Sätze wurde in \Go{\Here-18}{Kap. II § 6} u. ff. behandelt; der zweite ergibt sich als Spezialfall des allgemeinen Theorems \Go{\Here-th-t-VII}{VII} in \Go{\Here-C2}{Kap. II} für die Ellipse $|\xi| = |\eta| \leq 1$ als Eichfigur.)

Nun wollen wir speziell den quadratischen Körper $K(i)$ der vierten und den quadratischen Körper $K(j)$ der dritten Einheitswurzeln betrachten; dieselben sind bzw. durch je eine Wurzel der Gleichungen
\[i^2 + 1 = 0, \quad j^2 + j + 1 = 0\]
definiert. Auf diese Körper wenden wir die oben ausgesprochene Tatsache an.

Für den Körper $K(i)$ ist die in \Go{\Here-56}{§ 1} dieses Kapitels mit $d$ bezeichnete Zahl $= -1$, also $\frac{1}{4}(d - 1)$ nicht ganz; daher bilden $1$, $i = \sqrt{-1}$ eine Basis dieses Körpers und also \Pg{166}
\[D = \begin{vmatrix} 1, & i \\ 1, & -i \end{vmatrix}^2 = -4\]
seine Diskriminante. In der Folge wird hier aus \FR{5-25}{(25)}:
\[l_1 m_2 < \frac{4}{\pi} < 2,\]
und also mit Rücksicht auf \FR{5-23}{(23)}, \FR{5-24}{(24)}:
\[l_1 = 1, \quad m_2 = 1, \quad l_2 = 0.\]
\emph{Jedes Ideal in $K(i)$ besitzt demnach eine Basis $\bar{\gamma}_1$, $\bar{\gamma}_2$, für welche} (vgl. 26)
\[\frac{\bar{\gamma}_2}{\bar{\gamma}_1} = \frac{\omega_2}{\omega_1} = i\]
\emph{wird, also welche zur Basis $\omega_1$, $\omega_2$ des Körpers proportional ist; jedes Ideal in $K(i)$ ist somit ein Hauptideal.}

Für den Körper $K(j)$ finden wir $d = -3$, dabei ist $\frac{1}{4}(d - 1)$ ganz; es bilden sonach $1$, $\sqrt{-3}$ noch keine Basis in $K(j)$, wohl aber bilden $1, j = \frac{-1 + \sqrt{-3}}{2}$ eine solche. In der Folge ist für $K(j)$:
\[D = \begin{vmatrix} 1, & j \\ 1, & j^2 \end{vmatrix}^2 = -3\]
und geht sonach \FR{5-25}{(25)} hier in
\[l_1 m_2 < \frac{2\sqrt{3}}{\pi} < 2\]
über, woraus mit Rücksicht auf \FR{5-23}{(23)}, \FR{5-24}{(24)} wieder
\[l_1 = 1, \quad m_2 = 1, \quad l_2 = 0\]
folgt. \emph{Somit besitzt jedes Ideal in $K(j)$ eine Basis $\bar{\gamma}_1$, $\bar{\gamma}_2$ von der Eigenschaft, daß}
\[\frac{\bar{\gamma}_2}{\bar{\gamma}_1} = \frac{\omega_2}{\omega_1} = j\]
\emph{wird, und ist daher immer ein Hauptideal.}

Die Körper $K(i)$, $K(j)$ enthalten also keine anderen Ideale als Hauptideale. \emph{In jedem dieser Körper entsteht daher auch der Begriff des größten gemeinsamen Teilers genau so, wie im Körper der rationalen Zahlen.} Sind nämlich $\alpha_1$, $\alpha_2$ beliebige zwei ganze Zahlen, die nicht beide verschwinden, im Körper $K(i)$ bzw. im Körper $K(j)$, so ist das Ideal $(\alpha_1, \alpha_2)$ des betreffenden Körpers nach dem Gesagten immer ein Hauptideal, etwa $= (\alpha)$; es muß somit im Körper ganze Zahlen $\lambda_1$, $\lambda_2$, $\mu_1$, $\mu_2$ geben, so daß
\[\alpha = \lambda_1\alpha_1 + \lambda_2\alpha_2, \quad \alpha_1 = \mu_1\alpha, \quad \alpha_2 = \mu_2\alpha\]
\Pg{167}wird, und aus diesen Relationen folgt, daß $\alpha$ ein gemeinsamer Teiler von $\alpha_1$ und $\alpha_2$ und daß jeder gemeinsame Teiler von $\alpha_1$, $\alpha_2$ zugleich Teiler von $\alpha$ ist, also daß $\alpha$ der „größte“ gemeinsame Teiler von $\alpha_1$, $\alpha_2$ ist. \emph{Daher gelten auch im Körper $K(i)$ sowohl als im Körper $K(j)$ für die ganzen Zahlen analoge Teilbarkeitsgesetze, wie für die ganzen rationalen Zahlen, und in der Folge auch das Gesetz der eindeutigen multiplikativen Zerlegbarkeit der ganzen Zahlen in unzerlegbare Zahlen.}

\setcounter{footnote}{0}\PaperStart{63}{§ 8. Multiplikation von Idealen}
\SecTitle{§~8.}{Multiplikation von Idealen.}

Wir fahren wieder in der allgemeinen Theorie eines beliebigen Körpers $K(\theta)$ fort.

Unter dem \emph{Produkte $\mathfrak{a}\mathfrak{b}$ der zwei Ideale}
\FA{5-27}\[\mathfrak{a} = (\alpha_1, \alpha_2, \ldots, \alpha_h), \quad \mathfrak{b} = (\beta_1, \beta_2, \ldots, \beta_k) \tag{27}\]
im Körper versteht man das folgende Ideal:
\[\begin{aligned}{}&\mathfrak{a}\mathfrak{b} = \\ &(\alpha_1\beta_1, \alpha_2\beta_1, \ldots, \alpha_h\beta_1, \alpha_1\beta_2, \alpha_2\beta_2, \ldots, \alpha_h\beta_2, \ldots, \alpha_1\beta_k, \alpha_2\beta_k, \ldots, \alpha_h\beta_k), \end{aligned}\]
welches also genau alle Produkte aus einer Zahl in $\mathfrak{a}$ und einer Zahl in $\mathfrak{b}$ und jede Summe aus derartigen Produkten enthalten wird.

Es ist klar, daß das so definierte Ideal $\mathfrak{a}\mathfrak{b}$ unabhängig ist von der Auswahl der Zahlen in $\mathfrak{a}$ bzw. $\mathfrak{b}$, welche zur Festlegung dieser Ideale dienten.

Es liegt auf der Hand, wie diese Definition auf Produkte von beliebig vielen Idealen zu erweitern ist. Es ist ferner klar, was man unter der \emph{Potenz eines Ideals} mit ganzzahligem positivem Exponenten zu verstehen haben wird.

Für die so definierte Multiplikation von Idealen gilt, wie man unmittelbar einsieht, \emph{das assoziative Gesetz} und \emph{das kommutative Gesetz}:
\[\begin{gathered} (\mathfrak{a}\mathfrak{b}) \cdot \mathfrak{c} = \mathfrak{a} \cdot (\mathfrak{b}\mathfrak{c}), \\ \mathfrak{a}\mathfrak{b} = \mathfrak{b}\mathfrak{a}. \end{gathered}\]

Bezugnehmend auf \FR{5-27}{(27)} definiert man ferner $(\mathfrak{a}, \mathfrak{b})$ als das folgende Ideal:
\[(\mathfrak{a}, \mathfrak{b}) = (\alpha_1, \alpha_2, \ldots, \alpha_h, \beta_1, \beta_2, \ldots, \beta_k).\]
Alsdann tritt zu den bezeichneten zwei Gesetzen für die Multiplikation der Ideale noch ein \emph{distributives Gesetz} hinzu, indem
\FA{5-28}\[(\mathfrak{a}, \mathfrak{b}) \cdot \mathfrak{c} = (\mathfrak{a}\mathfrak{c}, \mathfrak{b}\mathfrak{c}) \tag{28}\]
wird.

Es kommt offenbar auf dasselbe hinaus, ob man ein Ideal mit \Pg{168}einer ganzen Zahl $\alpha$ $(\neq 0)$ oder mit dem aus dieser Zahl hervorgehenden Hauptideal $(\alpha)$ multipliziert (vgl. \Go{\Here-60}{§ 5}).

\AtKey{\Here-th-t-XLI}XLI. \emph{Jedes Ideal reproduziert sich selbst, wenn man es mit dem Hauptideal $(1)$ multipliziert.}

Dieser Satz ist von vornherein klar; es gilt aber auch, was sehr wichtig ist, die Umkehrung hiervon, welche lautet:

\AtKey{\Here-th-t-XLIp}XLI$'$. \emph{Aus einer Idealrelation}
\FA{5-29}\[\mathfrak{a}\mathfrak{b} = \mathfrak{a} \tag{29}\]
\emph{folgt notwendig}
\[\mathfrak{b} = (1).\]
(Dabei wird, wie immer [vgl. \Go{\Here-57}{§ 2}], daran festgehalten, daß ein Ideal stets auch von Null verschiedene Zahlen enthält.)

Der Einfachheit halber denken wir uns den vorliegenden Körper wieder als einen kubischen; zudem können wir die Ideale $\mathfrak{a}$ und $\mathfrak{b}$ insbesondere je durch eine Basis $\alpha_1$, $\alpha_2$, $\alpha_3$ bzw. $\beta_1$, $\beta_2$, $\beta_3$ festgelegt annehmen; dann bedeutet \FR{5-29}{(29)}, daß jede Zahl $\alpha$ in $\mathfrak{a}$ sich als lineare Verbindung der neun Zahlen $\alpha_1\beta_1$, $\alpha_2\beta_1$, $\ldots$, $\alpha_3\beta_3$ mit ganzzahligen im Körper liegenden Koeffizienten darstellen läßt; fassen wir nun in dieser Darstellung je die Glieder mit $\alpha_1$, mit $\alpha_2$, mit $\alpha_3$ zusammen, so erhalten wir $\alpha$ in der Form einer linearen Verbindung der Zahlen $\alpha_1$, $\alpha_2$, $\alpha_3$ mit Koeffizienten, welche Zahlen in $\mathfrak{b}$ sind. Es ist also unter anderem
\[\begin{aligned} \alpha_1 &= \beta_{11}\alpha_1 + \beta_{12}\alpha_2 + \beta_{13}\alpha_3, \\ \alpha_2 &= \beta_{21}\alpha_1 + \beta_{22}\alpha_2 + \beta_{23}\alpha_3, \\ \alpha_3 &= \beta_{31}\alpha_1 + \beta_{32}\alpha_2 + \beta_{33}\alpha_3, \end{aligned}\]
worin $\beta_{11}$, $\beta_{12}$, $\ldots$, $\beta_{33}$ gewisse Zahlen in $\mathfrak{b}$ bedeuten. Hieraus folgt mit Notwendigkeit das Verschwinden der Determinante dieser in $\alpha_1$, $\alpha_2$, $\alpha_3$ homogenen Gleichungen:
\[\begin{vmatrix} \beta_{11} - 1, & \beta_{12}, & \beta_{13} \\ \beta_{21}, & \beta_{22} - 1, & \beta_{23} \\ \beta_{31}, & \beta_{32}, & \beta_{33} - 1 \end{vmatrix} = 0.\]
Denken wir uns nun diese Determinante entwickelt und in der erhaltenen Gleichung das Glied $1$ auf die rechte Seite für sich gebracht, so sagt dann die Gleichung aus, daß $1$ eine Zahl in $\mathfrak{b}$ ist. Infolgedessen ist aber auch \emph{jede} ganze Zahl des Körpers, als Produkt ihrer selbst in $1$, eine Zahl in $\mathfrak{b}$, und also
\[\mathfrak{b} = (1).\]

Die Sätze \Go{\Here-th-t-XLI}{XLI}, \Go{\Here-th-t-XLIp}{XLI$'$} lassen sich noch wesentlich verallgemeinern, und zwar zu folgenden:

\AtKey{\Here-th-t-XLII}\Pg{169}XLII. \emph{Ist}
\[\mathfrak{a} = \mathfrak{b}\]
\emph{und $\mathfrak{c}$ ein beliebiges Ideal im Körper, so ist auch}
\[\mathfrak{a}\mathfrak{c} = \mathfrak{b}\mathfrak{c}.\]

Diese Tatsache ist unmittelbar klar. Es läßt sich aber auch die Umkehrung hiervon beweisen:

\AtKey{\Here-th-t-XLIIp}XLII$'$. \emph{Aus}
\FA{5-30}\[\mathfrak{a}\mathfrak{c} = \mathfrak{b}\mathfrak{c} \tag{30}\]
\emph{folgt}
\[\mathfrak{a} = \mathfrak{b}.\]
(Den Idealen $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$ hier entsprechen in \FR{5-29}{(29)} bzw. $\mathfrak{b}$, $(1)$, $\mathfrak{a}$.)

Bei dem Beweise dieses letzteren Satzes werden wir drei Fälle unterscheiden:

1\textsuperscript{0}. \emph{$\mathfrak{c}$ sei ein Hauptideal, $= (\gamma)$.} Dann bedeutet
\[\mathfrak{a}(\gamma) = \mathfrak{b}(\gamma),\]
daß zu einer jeden Zahl $\alpha$ in $\mathfrak{a}$ eine Zahl $\beta$ in $\mathfrak{b}$ und zu einer jeden Zahl $\beta$ in $\mathfrak{b}$ eine Zahl $\alpha$ in $\mathfrak{a}$ derart gehört, daß
\[\alpha\gamma = \beta\gamma,\]
also
\[\alpha = \beta\]
wird; dies heißt aber, daß
\[\mathfrak{a} = \mathfrak{b}\]
ist.

2\textsuperscript{0}. \emph{$\mathfrak{c}$ sei ein beliebiges Ideal; dagegen sei wenigstens eines der Ideale $\mathfrak{a}$, $\mathfrak{b}$ ein Hauptideal, etwa $\mathfrak{b} = (\beta)$.} Indem wir uns der Einfachheit halber den vorliegenden Körper wieder als einen kubischen denken, nehmen wir $\gamma_1$, $\gamma_2$, $\gamma_3$ als eine Basis in $\mathfrak{c}$ an; dann ist offenbar $\beta\gamma_1$, $\beta\gamma_2$, $\beta\gamma_3$ eine Basis in $(\beta)\mathfrak{c}$ und die Voraussetzung
\FA{5-31}\[\mathfrak{a}\mathfrak{c} = (\beta)\mathfrak{c} \tag{31}\]
besagt also, daß eine jede Zahl in $\mathfrak{a}\mathfrak{c}$ als lineare Verbindung der Größen $\beta\gamma_1$, $\beta\gamma_2$, $\beta\gamma_3$ mit ganzzahligen rationalen Koeffizienten dargestellt werden kann, also insbesondere, wenn $\alpha$ eine beliebige Zahl in $\mathfrak{a}$ ist, stets drei Gleichungen
\[\begin{aligned} \alpha\gamma_1 &= p_1\beta\gamma_1 + q_1\beta\gamma_2 + r_1\beta\gamma_3, \\ \alpha\gamma_2 &= p_2\beta\gamma_1 + q_2\beta\gamma_2 + r_2\beta\gamma_3, \\ \alpha\gamma_3 &= p_3\beta\gamma_1 + q_3\beta\gamma_2 + r_3\beta\gamma_3 \end{aligned}\]
mit ganzen rationalen Zahlen $p_1, q_1, \ldots, r_3$ bestehen. Daraus folgt notwendig das Verschwinden der Determinante dieser drei in $\gamma_1, \gamma_2, \gamma_3$ homogenen Relationen: \Pg{170}
\[\begin{vmatrix} p_1 - \frac{\alpha}{\beta}, & q_1, & r_1, \\ p_2, & q_2 - \frac{\alpha}{\beta}, & r_2, \\ p_3, & q_3, & r_3 - \frac{\alpha}{\beta} \end{vmatrix} = 0.\]
Diese letztere Gleichheit besagt nun, nach Entwicklung der Determinante hierin, daß die Zahl $\alpha/\beta$ einer algebraischen Gleichung mit ganzen rationalen Koeffizienten und dem höchsten Koeffizienten 1 genügt; hiernach ist also $\alpha/\beta$ eine ganze Zahl. Jede Zahl in $\mathfrak{a}$ ist somit durch $\beta$ teilbar und es existiert infolgedessen ein Ideal $\mathfrak{e} = (\alpha_1/\beta, \alpha_2/\beta, \ldots, \alpha_h/\beta)$; für dasselbe gilt dann die Relation
\FA{5-32}\[\mathfrak{a} = \mathfrak{e}(\beta). \tag{32}\]
Diese liefert nun, in \FR{5-31}{(31)} berücksichtigt:
\[\mathfrak{e}(\beta)\mathfrak{c} = (\beta)\mathfrak{c},\]
woraus dem unter 1\textsuperscript{0} Bewiesenen gemäß
\[\mathfrak{e}\mathfrak{c} = \mathfrak{c}\]
und also nach dem Satze \Go{\Here-th-t-XLIp}{XLI$'$}
\[\mathfrak{e} = (1)\]
folgt; mit Rücksicht darauf ergibt aber \FR{5-32}{(32)}:
\[\mathfrak{a} = (\beta),\]
was zu beweisen war.

3\textsuperscript{0}. \emph{$\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$ seien beliebige Ideale im Körper.} Den Beweis des Satzes \Go{\Here-th-t-XLIIp}{XLII$'$} gründen wir unter diesen allgemeinsten Umständen auf zwei Hilfssätzen, denen auch an sich eine fundamentale Bedeutung in der Idealtheorie zukommt. Der eine dieser Hilfssätze lautet:

\AtKey{\Here-th-t-XLIII}XLIII. \emph{Zu jedem beliebigen Ideal $\mathfrak{c}$ des Körpers gibt es eine positive ganze rationale Zahl $g$ derart, daß $\mathfrak{c}^g$ ein Hauptideal wird.}

\emph{Beweis}: Ist $\mathfrak{c}$ selbst ein Hauptideal, so versteht sich der Satz von selbst, speziell mit dem Werte $g = 1$. Ist $\mathfrak{c}$ kein Hauptideal, so bilden wir aus $\mathfrak{c}$ durch fortgesetzte Potenzierung die Folge der Ideale $\mathfrak{c}, \mathfrak{c}^2, \mathfrak{c}^3, \ldots$; jedes dieser Ideale repräsentiert irgend eine von den Idealklassen des Körpers, der es selbst angehört; da nun für den Körper, nach Satz \Go{\Here-th-t-XXXIX}{XXXIX}, überhaupt nur eine endliche Anzahl verschiedener Idealklassen existieren, so müssen wir in der obigen Folge von Idealen auch äquivalenten Idealen begegnen. Es sei demgemäß $\mathfrak{c}^{g_1}$ das erste angetroffene Ideal, welches einem bereits vorher vorkommenden, etwa $\mathfrak{c}^{g_0}$, äquivalent ist; dann gibt es im Körper irgend welche von Null verschiedene ganze Zahlen $\mu$, $\nu$, so daß \Pg{171}
\[(\nu)\mathfrak{c}^{g_1} = (\mu)\mathfrak{c}^{g_0}\]
wird. Daraus folgt nach dem schon unter 2\textsuperscript{0} Bewiesenen:
\[(\nu)\mathfrak{c}^{g_1 - g_0} = (\mu);\]
demnach ist die ganze Zahl $\mu$ durch die ganze Zahl $\nu$ teilbar, also etwa $= \gamma\nu$, wobei $\gamma$ eine weitere ganze Zahl $\neq 0$ im Körper bedeutet, und somit haben wir:
\[(\nu)\mathfrak{c}^{g_1 - g_0} = (\gamma)(\nu);\]
hieraus folgt endlich dem unter 1\textsuperscript{0} Bewiesenen gemäß:
\[\mathfrak{c}^{g_1 - g_0} = (\gamma).\]
Danach ist unser Satz mit dem Werte $g = g_1 - g_0$ richtig. Die hier ermittelte Zahl $g_1 - g_0$ ist zugleich der \emph{kleinste} positive Exponent, zu dem $\mathfrak{a}$ erhoben\Sic{20} ein Hauptideal wird, denn eine gegenteilige Annahme würde, wie man sich leicht überzeugt, zu einem Widerspruch gegen die Voraussetzung über die Natur des Exponenten $g_1$ führen.

Der andere von den erforderlichen Hilfssätzen lautet:

\AtKey{\Here-th-t-XLIV}XLIV. \emph{Zu jedem beliebigen Ideal kann man im Körper ein weiteres Ideal derart finden, daß das Produkt beider Ideale ein Hauptideal wird.}

\emph{Beweis}: Ist $\mathfrak{c}$ das gegebene Ideal und $g$ ein solcher ganzer rationaler positiver Exponent, daß $\mathfrak{c}^g$ ein Hauptideal, $= (\gamma)$, wird, so brauchen wir nur $\mathfrak{c}^{g-1}$ für das weitere Ideal, von welchem in dem Satze die Rede ist, zu nehmen und haben damit in der Tat:
\[\mathfrak{c} \cdot \mathfrak{c}^{g-1} = (\gamma).\]
Dabei ist, sollte $g = 1$, also $\mathfrak{c}$ selbst ein Hauptideal sein, unter $\mathfrak{c}^0$ das Hauptideal $(1)$ zu verstehen.

Nun gestaltet sich der Beweis des Satzes \Go{\Here-th-t-XLIIp}{XLII$'$} im allgemeinen Falle 3\textsuperscript{0} sehr einfach. Wir bestimmen zu dem in der Formel \FR{5-30}{(30)} auftretenden Ideal $\mathfrak{c}$ ein Ideal $\mathfrak{c}^*$ im Körper derart, daß $\mathfrak{c}\mathfrak{c}^*$ ein Hauptideal, $= (\gamma)$, wird; multiplizieren wir sodann in \FR{5-30}{(30)} beide Seiten mit $\mathfrak{c}^*$, so ergibt sich:
\[\mathfrak{a}(\gamma) = \mathfrak{b}(\gamma),\]
und hieraus folgt gemäß dem bereits im Falle 1\textsuperscript{0} Bewiesenen:
\[\mathfrak{a} = \mathfrak{b},\]
was zu beweisen war.

\setcounter{footnote}{0}\PaperStart{64}{§ 9. Reziproke Idealklassen}
\SecTitle{§~9.}{\Example{56}Reziproke Idealklassen.}

Den auf \emph{Gleichheiten zwischen Idealen} bezüglichen elementaren Sätzen des \Go{\Here-63}{vorigen Paragraphen} entsprechen ganz analoge Sätze über \emph{Äquivalenzen zwischen Idealen.}

\Pg{172}Es wird hier immer nur von Idealen und ganzen Zahlen in einem bestimmten Körper gesprochen.

So ist aus der Definition der Äquivalenz von Idealen unmittelbar klar,

\AtKey{\Here-th-t-XLV}XLV. \emph{daß wenn $\mathfrak{a}$ ein beliebiges Ideal und $(\beta)$ ein beliebiges Hauptideal im Körper bedeuten, stets}
\[\mathfrak{a}(\beta) \sim \mathfrak{a}\]
\emph{ist.}

Es gilt aber auch die Umkehrung hiervon, lautend:

\AtKey{\Here-th-t-XLVp}XLV$'$. \emph{Wenn}
\[\mathfrak{a}\mathfrak{b} \sim \mathfrak{a}\]
\emph{ist, so ist $\mathfrak{b}$ notwendig ein Hauptideal.} Denn es gibt dann ganze Zahlen $\mu \neq 0$ und $\nu \neq 0$ im Körper, so daß
\[\nu\mathfrak{a}\mathfrak{b} = \mu\mathfrak{a}\]
ist, und hieraus folgt nach dem Satze \Go{\Here-th-t-XLIIp}{XLII$'$}:
\[\nu\mathfrak{b} = (\mu);\]
danach ist $\mu$ durch $\nu$ teilbar und kommt $\mathfrak{b}$ auf das Hauptideal $(\mu/\nu)$ hinaus, also ist
\[\mathfrak{b} \sim (1).\]

\AtKey{\Here-th-t-XLVI}XLVI. \emph{Multipliziert man zwei äquivalente Ideale $\mathfrak{a}$, $\mathfrak{b}$ mit einem und demselben Ideal $\mathfrak{c}$, so sind auch die erhaltenen Produkte äquivalent.} In der Tat: nach Voraussetzung gibt es zwei von Null verschiedene ganze Zahlen $\mu$, $\nu$ im Körper derart, daß
\[\nu\mathfrak{b} = \mu\mathfrak{a}\]
ist; daraus folgt
\[\nu\mathfrak{b}\mathfrak{c} = \mu\mathfrak{a}\mathfrak{c},\]
also
\[\mathfrak{b}\mathfrak{c} \sim \mathfrak{a}\mathfrak{c}.\]

Auch für diesen Satz gilt die genaue Umkehrung, und zwar:

\AtKey{\Here-th-t-XLVIp}XLVI$'$. \emph{Aus}
\[\mathfrak{a}\mathfrak{c} \sim \mathfrak{b}\mathfrak{c}\]
\emph{folgt}
\[\mathfrak{a} \sim \mathfrak{b}.\]
Denn der Voraussetzung gemäß gibt es von Null verschiedene ganze Zahlen $\mu$, $\nu$ im Körper derart, daß
\[\mu\mathfrak{a}\mathfrak{c} = \nu\mathfrak{b}\mathfrak{c}\]
wird; daraus folgt dann nach \Go{\Here-th-t-XLIIp}{XLII$'$}: \Pg{173}
\[\mu\mathfrak{a} = \nu\mathfrak{b},\]
also
\[\mathfrak{a} \sim \mathfrak{b}.\]

Durch Anwendung des Satzes \Go{\Here-th-t-XLVI}{XLVI} bzw. \Go{\Here-th-t-XLVIp}{XLVI$'$} ergeben sich die folgenden Tatsachen:

\AtKey{\Here-th-t-XLVII}XLVII. \emph{Hat man}
\[\mathfrak{a} \sim \mathfrak{a}^*, \quad \mathfrak{b} \sim \mathfrak{b}^*,\]
\emph{so gilt}
\[\mathfrak{a}\mathfrak{b} \sim \mathfrak{a}^*\mathfrak{b} \sim \mathfrak{a}^*\mathfrak{b}^*.\]

\AtKey{\Here-th-t-XLVIIp}XLVII$'$. \emph{Hat man}
\[\mathfrak{a}\mathfrak{b} \sim \mathfrak{a}^*\mathfrak{b}^*, \quad \mathfrak{a} \sim \mathfrak{a}^*,\]
\emph{so folgt hieraus zunächst:}
\[\mathfrak{a}\mathfrak{b} \sim \mathfrak{a}^*\mathfrak{b} \sim \mathfrak{a}^*\mathfrak{b}^*,\]
\emph{und daraus:}
\[\mathfrak{b} \sim \mathfrak{b}^*.\]

Zu einem Ideal $\mathfrak{a}$ kann nach dem Satze \Go{\Here-th-t-XLIV}{XLIV} immer im Körper ein solches Ideal $\mathfrak{b}$ ermittelt werden, daß
\[\mathfrak{a}\mathfrak{b} \sim (1)\]
wird. Hernach wird dann dem Satze \Go{\Here-th-t-XLVII}{XLVII} zufolge auch das Produkt eines \emph{beliebigen} Ideals derjenigen Klasse, welcher $\mathfrak{a}$ angehört, in ein \emph{beliebiges} Ideal der durch $\mathfrak{b}$ bestimmten Klasse $\sim (1)$ sein.

Zwei in derartiger Beziehung zueinander stehende Idealklassen des Körpers, daß ein Produkt aus einem beliebigen Ideal der ersten und einem beliebigen Ideal der zweiten Klasse stets ein Hauptideal liefert, nennt man \emph{zueinander reziprok}.

\emph{Zu jeder Idealklasse gehört im Körper eine einzige reziproke Idealklasse;} hat man nämlich für Ideale $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{b}^*$ des Körpers gleichzeitig
\[\mathfrak{a}\mathfrak{b} \sim (1), \quad \mathfrak{a}\mathfrak{b}^* \sim (1),\]
so kann dies wegen des Satzes \Go{\Here-th-t-XLVIp}{XLVI$'$} nicht anders stattfinden, als daß
\[\mathfrak{b} \sim \mathfrak{b}^*\]
ist, also $\mathfrak{b}$ und $\mathfrak{b}^*$ zu derselben Idealklasse gehören.

\emph{Die Klasse der Hauptideale ist zu sich selbst reziprok}; denn das Produkt von zwei Hauptidealen ist immer wieder ein Hauptideal.

\setcounter{footnote}{0}\PaperStart{65}{§ 10. Teilbarkeit von Idealen}
\SecTitle{§~10.}{Teilbarkeit von Idealen.}

Wenn zu zwei Idealen $\mathfrak{a}$, $\mathfrak{t}$ ein drittes $\mathfrak{m}$ derart gehört, daß $\mathfrak{a} = \mathfrak{m}\mathfrak{t}$ ist, so sagen wir, daß $\mathfrak{a}$ \emph{durch} $\mathfrak{t}$ \emph{teilbar} ist oder daß $\mathfrak{t}$ \emph{ein Teiler von} $\mathfrak{a}$ ist.

\Pg{174}\emph{Jedes Ideal ist durch sich selbst und durch das Hauptideal $(1)$ teilbar.}

\emph{Der Umstand, daß ein Ideal $\mathfrak{a}$ durch ein Hauptideal $(\tau)$ teilbar ist, kommt offenbar darauf hinaus, daß jede Zahl in $\mathfrak{a}$ durch $\tau$ teilbar ist.}

Die Beziehung eines Ideals $\mathfrak{a}$ zu einem Teiler $\mathfrak{t}$ desselben läßt sich noch auf eine andere Weise charakterisieren. Ist $\mathfrak{a} = \mathfrak{m}\mathfrak{t}$, so folgt daraus, daß jede Zahl in $\mathfrak{a}$ sich linear aus Zahlen in $\mathfrak{t}$ zusammensetzen läßt mit Koeffizienten, die Zahlen in $\mathfrak{m}$ sind. Daraus geht dann vor allem hervor, \emph{daß jede Zahl in $\mathfrak{a}$ unter den Zahlen des Ideals $\mathfrak{t}$ vorkommt}, daß also das Punktgitter $\mathfrak{G}(\mathfrak{a})$ ganz im Punktgitter $\mathfrak{G}(\mathfrak{t})$ aufgeht, --- oder, wie wir sagen wollen, um die Ausdrucksweise besser der Vorstellung von $\mathfrak{t}$ als Teil anzupassen, --- daß das Punktgitter $\mathfrak{G}(\mathfrak{a})$ das Punktgitter $\mathfrak{G}(\mathfrak{t})$ \emph{\Example{7}umgibt.}

Wenn umgekehrt es zunächst feststeht, daß das Punktgitter $\mathfrak{G}(\mathfrak{a})$ das Punktgitter $\mathfrak{G}(\mathfrak{t})$ umgibt, d. h. daß eine jede Zahl von $\mathfrak{a}$ unter jenen von $\mathfrak{t}$ vorkommt, so folgt daraus sofort auch mit Notwendigkeit, \emph{daß das Ideal $\mathfrak{a}$ durch das Ideal $\mathfrak{t}$ teilbar ist.} Ist nämlich zunächst $\mathfrak{t}$ ein Hauptideal, so versteht sich die behauptete Tatsache ohne weiteres. Ist ferner $\mathfrak{t}$ kein Hauptideal, so können wir dazu jedenfalls ein Ideal $\mathfrak{t}^*$ derart bestimmen, daß $\mathfrak{t}\mathfrak{t}^*$ ein Hauptideal, $= (\tau)$ wird; da alsdann infolge unserer Voraussetzung, wie man ohne Weiteres erkennt, auch jede Zahl aus $\mathfrak{a}\mathfrak{t}^*$ eine Zahl aus $\mathfrak{t}\mathfrak{t}^*$ sein wird, d. h. alle Zahlen von $\mathfrak{a}\mathfrak{t}^*$ unter jenen von $\mathfrak{t}\mathfrak{t}^*$, also unter den sämtlichen Vielfachen von $\tau$ vorkommen, so ist also nach dem bereits soeben Bemerkten gewiß $\mathfrak{a}\mathfrak{t}^*$ durch $\mathfrak{t}\mathfrak{t}^*$ und in der Folge nun, nach dem Satze \Go{\Here-th-t-XLIIp}{XLII$'$}, $\mathfrak{a}$ durch $\mathfrak{t}$ teilbar.

Auf Grund dieser Tatsachen ergibt sich hiermit die folgende andere Charakterisierung des Begriffs „Teiler eines Ideals“: \emph{Ein Ideal $\mathfrak{t}$ ist ein Teiler des Ideals $\mathfrak{a}$, wenn alle Zahlen von $\mathfrak{a}$ auch in $\mathfrak{t}$ vorkommen.}

Man hat hiernach zu beachten, daß von zwei Idealen, deren eines ein Teiler des anderen ist, der Teiler zumindest dieselben Zahlen umfaßt, wie das andere Ideal, also das an Zahlen reichere Ideal ist, falls nicht beide Ideale identisch sind. Wie denn beispielsweise das Ideal $(1)$, welches Teiler eines jeden Ideals im Körper ist, überhaupt alle ganzen Zahlen des Körpers in sich begreift.

Eine unmittelbare Folgerung aus dieser letzteren Charakterisierung eines Idealteilers ist der folgende Satz:

\AtKey{\Here-th-t-XLVIII}XLVIII. \emph{Bedeutet $\alpha$ eine beliebige Zahl in einem Ideal $\mathfrak{a}$, so ist stets das Hauptideal $(\alpha)$ durch $\mathfrak{a}$ teilbar.} ---

Ist $\mathfrak{t}$ gleichzeitig Teiler eines jeden von zwei Idealen $\mathfrak{a}$, $\mathfrak{b}$, so nennt man es einen \emph{gemeinsamen Teiler} der zwei Ideale.

\Pg{175}\emph{Das aus zwei Idealen $\mathfrak{a}$, $\mathfrak{b}$ abzuleitende Ideal $(\mathfrak{a}, \mathfrak{b})$} (vgl. \Go{\Here-63}{§ 8}) \emph{ist ein gemeinsamer Teiler von $\mathfrak{a}$ und $\mathfrak{b}$;} denn sowohl jede Zahl von $\mathfrak{a}$, als auch jede von $\mathfrak{b}$ ist unter den Zahlen des Ideals $(\mathfrak{a}, \mathfrak{b})$ enthalten. \emph{Zugleich ist jeder gemeinsame Teiler von $\mathfrak{a}$ und $\mathfrak{b}$ auch Teiler von $(\mathfrak{a}, \mathfrak{b})$;} denn aus zwei Gleichungen
\[\mathfrak{a} = \mathfrak{t}\mathfrak{m}, \quad \mathfrak{b} = \mathfrak{t}\mathfrak{n}\]
für Ideale $\mathfrak{t}$, $\mathfrak{m}$, $\mathfrak{n}$ folgt (nach \Go{\Here-63}{§ 8}, Gleich. \FR{5-28}{(28)}):
\[(\mathfrak{a}, \mathfrak{b}) = (\mathfrak{t}\mathfrak{m}, \mathfrak{t}\mathfrak{n}) = \mathfrak{t}(\mathfrak{m}, \mathfrak{n}).\]
Wegen dieser beiden Eigenschaften nennt man das Ideal $(\mathfrak{a}, \mathfrak{b})$ den \emph{größten gemeinsamen Teiler} der Ideale $\mathfrak{a}$, $\mathfrak{b}$.

Ist der größte gemeinsame Teiler zweier Ideale $= (1)$, so nennt man diese Ideale \emph{teilerfremd} oder \emph{relativ prim}.

\AtKey{\Here-th-t-XLIX}XLIX. \emph{Sind die Ideale $\mathfrak{a}$, $\mathfrak{b}$ teilerfremd, so lassen sich in ihnen bzw. zwei Zahlen $\alpha$, $\beta$ derart angeben, daß}
\[\alpha + \beta = 1\]
\emph{wird.} Ist nämlich
\[(\mathfrak{a}, \mathfrak{b}) = (1),\]
dabei (nach den Zahlen, aus denen die Ideale entspringen),
\[\mathfrak{a} = (\alpha_1, \alpha_2, \ldots, \alpha_h), \quad \mathfrak{b} = (\beta_1, \beta_2, \ldots, \beta_k),\]
so muß sich die Zahl $1$, weil sie in $(\mathfrak{a}, \mathfrak{b})$ vorkommen soll, in der Form
\FA{5-33}\[1 = \lambda_1\alpha_1 + \lambda_2\alpha_2 + \cdots + \lambda_h\alpha_h + \mu_1\beta_1 + \mu_2\beta_2 + \cdots + \mu_k\beta_k \tag{33}\]
darstellen lassen, worin
\[\lambda_1, \lambda_2, \ldots, \lambda_h, \quad \mu_1, \mu_2, \ldots, \mu_k\]
irgend welche ganze Zahlen des Körpers sind; nun ist in \FR{5-33}{(33)}
\[\lambda_1\alpha_1 + \lambda_2\alpha_2 + \cdots + \lambda_h\alpha_h\]
eine Zahl in $\mathfrak{a}$,
\[\mu_1\beta_1 + \mu_2\beta_2 + \cdots + \mu_k\beta_k\]
eine Zahl in $\mathfrak{b}$ und daraus folgt unmittelbar die Richtigkeit der Behauptung. ---

Die Begriffe eines gemeinsamen und des größten gemeinsamen Teilers zweier Ideale und die darauf bezüglichen Sätze lassen sich in naheliegender Weise auf gemeinsame Teiler beliebig vieler Ideale erweitern, ganz wie dies mit den analogen Begriffen und Sätzen in der Theorie der rationalen Zahlen zu geschehen pflegt.

\setcounter{footnote}{0}\PaperStart{66}{§ 11. Zerlegung von Idealen in Primideale}
\SecTitle{\Pg{176}§~11.}{Zerlegung von Idealen in \Example{49}Primideale.}

Die Beziehung zwischen einem Ideal $\mathfrak{a}$ und einem Teiler desselben, $\mathfrak{t}$, ließ in \Go{\Here-65}{§ 10} die einfache geometrische Deutung zu: das Punktgitter $\mathfrak{G}(\mathfrak{a})$ \emph{umgibt} das Punktgitter $\mathfrak{G}(\mathfrak{t})$.

Wir können danach alle Teiler $\mathfrak{t}$ eines vorgelegten Ideals $\mathfrak{a}$ in der Weise ermitteln, daß wir zunächst alle im Gesamtgitter $\mathfrak{G}(\mathfrak{o})$ des Körpers irgendwie enthaltenen Gitter suchen, welche vom Gitter $\mathfrak{G}(\mathfrak{a})$ umgeben werden, und von den gefundenen Gittern sodann nur diejenigen beibehalten, welche überhaupt Idealen entsprechen, wofür die am Schlusse von \Go{\Here-58}{§ 3} angegebenen Umstände maßgebend sind.

Zu jedem Teiler $\mathfrak{t}$ von $\mathfrak{a}$, resp. zu dem ihm entsprechenden Gitter $\mathfrak{G}(\mathfrak{t})$ gehört nun, wenn das Gitter $\mathfrak{G}(\mathfrak{a})$ irgendwie auf ein Grundparallelepiped
\[0 \leq X < 1, \quad 0 \leq Y < 1, \quad 0 \leq Z < 1\]
bezogen ist, ein diesem letzteren adaptiertes Grundparallelepiped, (vgl. \Go{\Here-40}{Kap. III § 14}), --- also eine ganz bestimmte Substitution
\FA{5-34}\[\begin{array}{rcrcrcr} \bar{x} & = & l_1 X & + & l_2 Y & + & l_3 Z, \\ \bar{y} & = & & & m_2 Y & + & m_3 Z, \\ \bar{z} & = & & & & & n_3 Z \end{array} \tag{34}\]
mit ganzzahligen rationalen, die Ungleichungen
\FA{5-35}\[\begin{gathered} l_1 > 0, \quad m_2 > 0, \quad n_3 > 0, \\ 0 \leq \frac{l_2}{m_2} < 1, \quad 0 \leq \frac{l_3}{n_3} < 1, \quad 0 \leq \frac{m_3}{n_3} < 1 \end{gathered} \tag{35}\]
befriedigenden Koeffizienten, --- derart, daß $\mathfrak{G}(\mathfrak{t})$ genau durch das Gitter in $\bar{x}$, $\bar{y}$, $\bar{z}$ vorgestellt wird. Zugleich ergibt sich aus dieser Substitution der Zusammenhang zwischen der dem $\bar{x}$\nobreakdash-, $\bar{y}$\nobreakdash-, $\bar{z}$-Gitter zugrunde liegenden Basisform des Ideals $\mathfrak{t}$, etwa $\tau_1\bar{x} + \tau_2\bar{y} + \tau_3\bar{z}$, und der dem $X$, $Y$, $Z$-Gitter zugrunde liegenden Basisform des Ideals $\mathfrak{a}$, etwa $\alpha_1 X + \alpha_2 Y + \alpha_3 Z$, und zwar in den Relationen:
\[\begin{aligned} \alpha_1 &= l_1\tau_1, \\ \alpha_2 &= l_2\tau_1 + m_2\tau_2, \\ \alpha_3 &= l_3\tau_1 + m_3\tau_2 + n_3\tau_3. \end{aligned}\]
Ziehen wir noch die zu diesen letzteren analogen Relationen für die zu $\alpha_1, \ldots \tau_3$ konjugierten Größen $\alpha_1', \ldots \tau_3'$ bzw. $\alpha_1'', \ldots \tau_3''$ heran, so ergibt sich aus allen neun Relationen zunächst die folgende Beziehung zwischen der Diskriminante von $\alpha_1$, $\alpha_2$, $\alpha_3$ und jener von $\tau_1$, $\tau_2$, $\tau_3$:
\FA{5-36}\[\Delta^2(\alpha_1, \alpha_2, \alpha_3) = l_1^2 m_2^2 n_3^2 \cdot \Delta^2(\tau_1, \tau_2, \tau_3). \tag{36}\]
\Pg{177}Da nun (vgl. \Go{\Here-59}{§ 4})
\[\begin{aligned} \Delta^2(\alpha_1, \alpha_2, \alpha_3) &= (\operatorname{Nm} \mathfrak{a})^2 \cdot \Delta^2(\omega_1, \omega_2, \omega_3), \\ \Delta^2(\tau_1, \tau_2, \tau_3) &= (\operatorname{Nm} \mathfrak{t})^2 \cdot \Delta^2(\omega_1, \omega_2, \omega_3) \end{aligned}\]
ist, unter $\omega_1$, $\omega_2$, $\omega_3$ eine Basis im Körper verstanden, so folgt aus \FR{5-36}{(36)} weiter:
\[\operatorname{Nm} \mathfrak{a} = l_1 m_2 n_3 \cdot \operatorname{Nm} \mathfrak{t}.\]
Es ist also $l_1 m_2 n_3$ ein Teiler von $\operatorname{Nm} \mathfrak{a}$ und hieraus folgt, daß, wenn das Ideal $\mathfrak{a}$, oder selbst nur $\operatorname{Nm} \mathfrak{a}$, vorgegeben ist, zunächst \emph{für die ganzen positiven Zahlen $l_1$, $m_2$, $n_3$ und hernach, mit Rücksicht noch auf \FR{5-35}{(35)}, überhaupt für die sämtlichen Koeffizienten in der Substitution \FR{5-34}{(34)} von vornherein nur eine endliche Anzahl von Wertekombinationen zulässig ist.} Namentlich zeigt sich, daß in jedem besonderen Falle entweder $l_1 m_2 n_3 > 1$ und dann $\operatorname{Nm} \mathfrak{t} < \operatorname{Nm} \mathfrak{a}$ ist, oder andernfalls nur $\mathfrak{t} = \mathfrak{a}$ sein kann; d. h. \emph{jeder Teiler von $\mathfrak{a}$, außer $\mathfrak{a}$ selbst, hat eine Norm, die $< \operatorname{Nm} \mathfrak{a}$ ist.} Da überdies zwei verschiedenen Teilern von $\mathfrak{a}$ notwendig zwei verschiedene Substitutionen \FR{5-34}{(34)} entsprechen, so liefert unsere Überlegung den folgenden Satz:

\AtKey{\Here-th-t-L}L. \emph{Ein gegebenes Ideal kann nur eine endliche Anzahl von verschiedenen Teilern haben.}

Ein von $(1)$ verschiedenes Ideal, welches außer sich selbst und dem Hauptideal $(1)$ keine weiteren Teiler besitzt, also nicht anders in zwei Idealfaktoren zerlegbar ist, als in ein Produkt aus sich selbst in das Hauptideal $(1)$, soll ein \emph{Primideal} heißen.

Der Wert $1$ als Norm kommt nur dem Ideale $(1)$ zu. Wir bezeichnen eine Zerlegung $\mathfrak{a} = \mathfrak{m}\mathfrak{t}$ eines von $(1)$ verschiedenen Ideals $\mathfrak{a}$ als eine \emph{echte} Zerlegung, wenn dabei weder $\mathfrak{m} = (1)$, $\mathfrak{t} = \mathfrak{a}$, noch $\mathfrak{m} = \mathfrak{a}$, $\mathfrak{t} = (1)$ ist; bei einer solchen echten Zerlegung muß dem Obigen zufolge $\operatorname{Nm} \mathfrak{t}$ und muß desgleichen $\operatorname{Nm} \mathfrak{m}$ als ganze rationale, $1$ noch überschreitende Zahl $< \operatorname{Nm} \mathfrak{a}$ ausfallen. Auf Grund dieser Tatsache läßt sich unmittelbar der Schluß ziehen, daß \emph{ein beliebig vorgelegtes, von $(1)$ verschiedenes Ideal entweder keine echte Zerlegung zuläßt oder durch fortgesetzte echte Zerlegung in Teiler sich schließlich als Produkt einer endlichen Anzahl von solchen, von $(1)$ verschiedenen Idealen darstellen muß, welche keine echte Zerlegung mehr zulassen.} Wir kommen damit zum folgenden Satze:

\AtKey{\Here-th-t-LI}LI. \emph{Ein gegebenes von $(1)$ verschiedenes Ideal ist entweder ein Primideal oder es läßt sich als Produkt einer endlichen Anzahl von Primidealen darstellen.}

Die hier durchgeführte Betrachtung zeigt auch den Weg, auf welchem die Darstellung eines Ideals als Produkt von Primidealen gewonnen werden kann.

\setcounter{footnote}{0}\PaperStart{67}{§ 12. Eindeutigkeit der Zerlegung von Idealen in Primideale}
\SecTitle{\Pg{178}§~12.}{Eindeutigkeit der Zerlegung von Idealen in Primideale.}

Es fragt sich nun, ob man auf verschiedenen Wegen nicht etwa zu verschiedenen multiplikativen Darstellungen desselben Ideals durch Primideale gelangen kann. Diese Frage ist zu verneinen:

\AtKey{\Here-th-t-LII}LII. \emph{Die multiplikative Zerlegung eines Ideals in Primideale ist immer eindeutig.}

Zum Beweise dieses fundamentalen Satzes brauchen wir den folgenden Hilfssatz:

\AtKey{\Here-th-t-LIII}LIII. \emph{Wenn das Produkt zweier Ideale durch ein Primideal teilbar ist, so muß mindestens einer der beiden Faktoren durch dieses Primideal teilbar sein.}

\emph{Beweis}: Es sei das Primideal $\mathfrak{p}$ ein Teiler des Produkts der Ideale $\mathfrak{a}$, $\mathfrak{b}$. Angenommen, es sei dabei $\mathfrak{a}$ nicht durch $\mathfrak{p}$ teilbar und daher $\mathfrak{a}$ zu $\mathfrak{p}$ teilerfremd, dann ist hier zu zeigen, daß $\mathfrak{p}$ in $\mathfrak{b}$ aufgehen muß. Wir bestimmen nach dem Satze \Go{\Here-th-t-XLIX}{XLIX} (\Go{\Here-p-175}{S. 175}) eine Zahl $\alpha$ in $\mathfrak{a}$ und eine Zahl $\varphi$ in $\mathfrak{p}$ derart, daß
\[\alpha + \varphi = 1\]
wird. Bedeutet nun $\beta$ eine beliebige Zahl in $\mathfrak{b}$, so ist $\alpha\beta$ eine Zahl in $\mathfrak{a}\mathfrak{b}$, also auch in dem Teiler $\mathfrak{p}$ von $\mathfrak{a}\mathfrak{b}$; ferner ist $\beta\varphi$ ebenfalls eine Zahl in $\mathfrak{p}$; in der Folge ist also auch die Summe der beiden Zahlen, $(\alpha + \varphi)\beta = \beta$, unter den Zahlen von $\mathfrak{p}$ enthalten. Sonach ist jede Zahl in $\mathfrak{b}$ zugleich eine Zahl in $\mathfrak{p}$ und also $\mathfrak{p}$ ein Teiler von $\mathfrak{b}$, was zu beweisen war.

Der Hilfssatz \Go{\Here-th-t-LIII}{LIII} überträgt sich sofort, mit entsprechend geändertem Wortlaute, auf ein Produkt von beliebig vielen Idealen.

Angenommen nun, um zum Beweise des Satzes \Go{\Here-th-t-LII}{LII} überzugehen, es lägen für ein Ideal $\mathfrak{a} \neq (1)$ zwei verschiedene Zerlegungen vor:
\[\begin{aligned} \mathfrak{a} &= \mathfrak{p}_1^{s_1} \mathfrak{p}_2^{s_2} \ldots \mathfrak{p}_f^{s_f} \\ &= \mathfrak{q}_1^{t_1} \mathfrak{q}_2^{t_2} \ldots \mathfrak{q}_g^{t_g}, \end{aligned}\]
worin $\mathfrak{p}_1, \mathfrak{p}_2, \ldots, \mathfrak{p}_f$ für sich und $\mathfrak{q}_1, \mathfrak{q}_2, \ldots, \mathfrak{q}_g$ für sich jedesmal untereinander verschiedene Primideale und $s_1, s_2, \ldots, s_f, t_1, t_2, \ldots, t_g$ lauter positive ganze Zahlen bedeuten. Auf Grund des soeben bewiesenen Hilfssatzes erschließt man, daß jedes der Ideale $\mathfrak{p}_1, \mathfrak{p}_2, \ldots, \mathfrak{p}_f$ Teiler von mindestens einem der Ideale $\mathfrak{q}_1, \mathfrak{q}_2, \ldots, \mathfrak{q}_g$ sein muß und umgekehrt. Dies ist aber, da hier lauter Primideale vorliegen, offenbar nur so möglich, daß die einzelnen $\mathfrak{p}$ mit den einzelnen $\mathfrak{q}$ bis auf die Reihenfolge bzw. identisch sind. Wir kämen also bei entsprechender Anordnung der $\mathfrak{q}$ zu zwei Darstellungen folgender Art für $\mathfrak{a}$: \Pg{179}
\FA{5-37}\[\begin{aligned} \mathfrak{a} &= \mathfrak{p}_1^{s_1} \mathfrak{p}_2^{s_2} \ldots \mathfrak{p}_f^{s_f} \\ &= \mathfrak{p}_1^{t_1} \mathfrak{p}_2^{t_2} \ldots \mathfrak{p}_f^{t_f}. \end{aligned} \tag{37}\]
Wäre nun beispielsweise $s_1 < t_1$, so würde aus \FR{5-37}{(37)} folgen:
\[\mathfrak{p}_2^{s_2} \ldots \mathfrak{p}_f^{s_f} = \mathfrak{p}_1^{t_1 - s_1} \mathfrak{p}_2^{t_2} \ldots \mathfrak{p}_f^{t_f},\]
wobei also die rechte Seite, aber kein Faktor der linken Seite durch $\mathfrak{p}_1$ teilbar wäre, was dem besagten Hilfssatze widersprechen würde. Es muß daher notwendig $s_1 = t_1$ und aus analogen Gründen auch weiter $s_2 = t_2, \ldots, s_f = t_f$ sein; hiermit ist aber der Satz \Go{\Here-th-t-LII}{LII} bewiesen.\footnote{Die Idee, zuerst die Endlichkeit der Anzahl der Idealklassen festzustellen und diese Tatsache dann als Grundlage für den Beweis des Satzes von der eindeutigen Zerlegbarkeit der Ideale in Primideale zu nehmen, rührt von Hurwitz (Gött. Nachr. 1895, pag. 324) her. Hurwitz führte diese Idee auf einem Wege durch, der als eine Verallgemeinerung des Euklidischen Divisionsverfahrens zur Bestimmung des größten gemeinsamen Teilers zweier Zahlen angesehen werden kann. Neu ist hier die Verwendung der Sätze über die Adaption eines Zahlengitters an ein enthaltenes Gitter (\Go{\Here-40}{Kap. III § 14}) und der allgemeinen diophantischen Approximationen in bezug auf Parallelepipede bzw. elliptische Zylinder behufs Erreichung des gleichen Zieles.}

\setcounter{footnote}{0}\PaperStart{68}{§ 13. Restensystem nach einem Ideal}
\SecTitle{§~13.}{Restensystem nach einem Ideal.}

Wenn eine Zahl $\alpha$ in einem gegebenen Ideal $\mathfrak{a}$ enthalten ist, so sagen wir, daß $\alpha$ \emph{kongruent $0$ ist nach dem Modul} $\mathfrak{a}$ und schreiben dies, wie folgt:
\[\alpha \equiv 0 \pmod{\mathfrak{a}}.\]
Diese Aussage ist also gleichbedeutend damit, daß das Hauptideal $(\alpha)$ durch $\mathfrak{a}$ teilbar ist.

Wir nennen zwei ganze Zahlen des Körpers, $\omega^*$, $\omega$, \emph{nach einem Ideal $\mathfrak{a}$ des Körpers als Modul einander kongruent,} in Zeichen
\[\omega^* \equiv \omega \pmod{\mathfrak{a}},\]
wenn
\[\omega^* - \omega \equiv 0 \pmod{\mathfrak{a}}\]
ist. Bilden $\alpha_1$, $\alpha_2$, $\alpha_3$ eine Basis des Ideals $\mathfrak{a}$, --- wir nehmen dabei wieder das Beispiel eines kubischen Körpers auf, --- so kommt die eben erwähnte Beziehung zwischen $\omega^*$ und $\omega$ auf das Bestehen einer Gleichung
\[\omega^* = \omega + P\alpha_1 + Q\alpha_2 + R\alpha_3\]
mit rationalen ganzen $P$, $Q$, $R$ hinaus.

\Pg{180}Man beweist mit Leichtigkeit die folgenden Sätze, in denen unter ganzen Zahlen und Idealen stets ganze Zahlen und Ideale des gegebenen Körpers zu verstehen sind und kleine griechische Buchstaben nur solche ganze Zahlen, kleine deutsche Buchstaben nur solche Ideale bezeichnen sollen:

\AtKey{\Here-th-t-LIV}LIV. \emph{Jede ganze Zahl ist sich selbst nach einem beliebigen Ideal als Modul kongruent.}

\AtKey{\Here-th-t-LIVp}LIV$'$. \emph{Wenn zwei ganze Zahlen derselben dritten ganzen Zahl nach einem Ideal $\mathfrak{a}$ als Modul kongruent sind, so sind sie auch untereinander mod $\mathfrak{a}$ kongruent.}

\AtKey{\Here-th-t-LV}LV. \emph{Wenn}
\[\sigma^* \equiv \sigma, \quad \tau^* \equiv \tau \pmod{\mathfrak{a}}\]
\emph{ist, so folgt daraus:}
\[\begin{aligned} \sigma^* \pm \tau^* &\equiv \sigma \pm \tau \pmod{\mathfrak{a}}, \\ \sigma^* \tau^* &\equiv \sigma\tau \pmod{\mathfrak{a}}. \end{aligned}\]

\AtKey{\Here-th-t-LVp}LV$'$. \emph{Wenn}
\[\sigma\omega^* \equiv \sigma\omega \pmod{\mathfrak{a}}\]
\emph{und dabei das Hauptideal $(\sigma)$ zu $\mathfrak{a}$ teilerfremd ist, so ist auch}
\[\omega^* \equiv \omega \pmod{\mathfrak{a}}.\]

\AtKey{\Here-th-t-LVI}LVI. \emph{Wenn}
\[\omega^* \equiv \omega \pmod{\mathfrak{a}}\]
\emph{und $\mathfrak{t}$ ein Teiler von $\mathfrak{a}$ ist, so ist auch}
\[\omega^* \equiv \omega \pmod{\mathfrak{t}}.\]

\AtKey{\Here-th-t-LVIp}LVI$'$. \emph{Wenn}
\[\begin{aligned} \omega^* &\equiv \omega \pmod{\mathfrak{a}}, \\ \omega^* &\equiv \omega \pmod{\mathfrak{b}} \end{aligned}\]
\emph{ist und zugleich $\mathfrak{a}$, $\mathfrak{b}$ teilerfremd sind, so ist auch}
\[\omega^* \equiv \omega \pmod{\mathfrak{a}\mathfrak{b}}.\]

Wir denken uns ein Ideal $\mathfrak{a}$ von der Norm $N(\mathfrak{a}) = N$ in der üblichen Weise durch ein Gitter $\mathfrak{G}(\mathfrak{a})$ dargestellt, welches selbst in dem Gitter $\mathfrak{G}(\mathfrak{o})$ der sämtlichen Zahlen des (hier wieder als kubisch gedachten) Körpers enthalten ist; es sei dabei $\mathfrak{G}(\mathfrak{a})$ auf ein Grundparallelepiped
\FA{5-38}\[0 \leq X < 1, \quad 0 \leq Y < 1, \quad 0 \leq Z < 1 \tag{38}\]
bezogen und $\alpha_1 X + \alpha_2 Y + \alpha_3 Z$ die diesem Gitter $\mathfrak{G}(\mathfrak{a})$ entsprechende Basisform für $\mathfrak{a}$. Sind dann
\FA{5-39}\[\sigma_1, \sigma_2, \ldots, \sigma_N \tag{39}\]
diejenigen, der Anzahl nach $N$, ganzen Zahlen des Körpers, für welche \Pg{181}die zugehörigen Gitterpunkte in $\mathfrak{G}(\mathfrak{o})$ dem Bereiche des Grundparallelepipeds \FR{5-38}{(38)} angehören (vgl. \Go{\Here-59}{§ 4}), so läßt sich zu einer jeden ganzen Zahl $\omega$ des Körpers eine Zahl $\sigma_k$ unter jenen \FR{5-39}{(39)} eindeutig derart angeben, daß
\FA{5-40}\[\omega \equiv \sigma_k \pmod{\mathfrak{a}} \tag{40}\]
wird. Es ist nämlich offenbar dieses $\sigma_k$ genau diejenige eindeutig bestimmte unter den Zahlen \FR{5-39}{(39)}, für welche der zugehörige Gitterpunkt dem der Zahl $\omega$ entsprechenden Gitterpunkte in bezug auf das Gitter $\mathfrak{G}(\mathfrak{a})$ homolog ist, d. h. aus diesem letzteren Gitterpunkte bei einer entsprechenden Translation des Gitters $\mathfrak{G}(\mathfrak{a})$ in sich selbst hervorgeht; sind $X = -P$, $Y = -Q$, $Z = -R$ die (ganzzahligen) Bestimmungsstücke der betreffenden Translation, so haben wir dabei:
\[\sigma_k = \omega - P\alpha_1 - Q\alpha_2 - R\alpha_3,\]
woraus die Beziehung \FR{5-40}{(40)} folgt. Zugleich erhellt, daß es unter den Zahlen \FR{5-39}{(39)} selbst nicht zwei $\mathrm{mod}\;\mathfrak{a}$ einander kongruente geben kann. Wir gewinnen damit folgenden Satz:

\AtKey{\Here-th-t-LVII}LVII. \emph{Zu einem Ideal $\mathfrak{a}$ von der Norm $N$ lassen sich stets $N$ ganze Zahlen im Körper derart angeben, daß jede ganze Zahl des Körpers einer und nur einer dieser $N$ Zahlen $\mathrm{mod}\;\mathfrak{a}$ kongruent ist.}

$N$ Zahlen im Körper von dieser Art nennen wir ein \emph{vollständiges Restensystem modulo $\mathfrak{a}$.}

Aus einem vollständigen Restensystem $\mathrm{mod}\;\mathfrak{a}$ kann man beliebig viele andere solche Systeme ableiten, indem man die einzelnen Elemente des erstgegebenen beliebig durch additive Hinzufügung von irgend welchen Zahlen des Ideals $\mathfrak{a}$ variiert.

Hiermit haben wir für die Norm eines Ideals eine neue Bedeutung gefunden: \emph{die Norm eines Ideals ist mit der Anzahl der Elemente in einem vollständigen Restensystem nach dem Ideal als Modul identisch.}

\setcounter{footnote}{0}\PaperStart{69}{§ 14. Sätze über Normen von Idealen}
\SecTitle{§~14.}{Sätze über Normen von Idealen.}

Auf der zuletzt gewonnenen Bedeutung der Norm eines Ideals wird sich der Beweis des folgenden Satzes wesentlich gründen:

\AtKey{\Here-th-t-LVIII}LVIII. \emph{Die Norm des Produktes zweier Ideale $\mathfrak{a}$, $\mathfrak{b}$ ist gleich dem Produkte der Normen der einzelnen Faktoren:}
\[\operatorname{Nm}(\mathfrak{a}\mathfrak{b}) = \operatorname{Nm}\mathfrak{a} \cdot \operatorname{Nm}\mathfrak{b}.\]

Wir werden beim Beweise dieses Satzes hier nach einander vier Fälle betrachten; den vorliegenden Körper denken wir uns wieder der Einfachheit halber als einen kubischen.

\Pg{182}1\textsuperscript{0}. \emph{Mindestens einer der Faktoren ist ein Hauptideal, etwa $\mathfrak{a} = (\alpha)$.} Ist $\beta_1$, $\beta_2$, $\beta_3$ eine Basis für $\mathfrak{b}$, so ist $\alpha\beta_1$, $\alpha\beta_2$, $\alpha\beta_3$ eine solche für $(\alpha)\mathfrak{b}$ und wir haben sodann nach der ursprünglichen Definition der Norm eines Ideals (s. \Go{\Here-59}{§ 4} Gleich. \FR{5-5}{(5)}):
\[\begin{aligned}{}&\Delta^2(\beta_1, \beta_2, \beta_3) = (\operatorname{Nm}\mathfrak{b})^2 \cdot \Delta^2(\omega_1, \omega_2, \omega_3), \\ &\Delta^2(\alpha\beta_1, \alpha\beta_2, \alpha\beta_3) = (\operatorname{Nm}(\alpha\mathfrak{b}))^2 \cdot \Delta^2(\omega_1, \omega_2, \omega_3), \end{aligned}\]
unter $\omega_1$, $\omega_2$, $\omega_3$ eine Basis des Körpers verstanden. Andererseits finden wir unmittelbar, auf Grund von $\operatorname{Nm}\alpha = \alpha\alpha'\alpha''$:
\[\Delta^2(\alpha\beta_1, \alpha\beta_2, \alpha\beta_3) = (\operatorname{Nm}\alpha)^2 \cdot \Delta^2(\beta_1, \beta_2, \beta_3).\]
Aus den drei Beziehungen zusammen ergibt sich nun, --- wenn wir noch berücksichtigen, daß die Norm eines Ideals als eine wesentlich positive Größe eingeführt ist, --- die Relation:
\[\operatorname{Nm}(\alpha\mathfrak{b}) = \operatorname{Nm}(\alpha) \cdot \operatorname{Nm}\mathfrak{b}.\]

2\textsuperscript{0}. \emph{Die beiden Faktoren $\mathfrak{a}$, $\mathfrak{b}$ sind teilerfremde, sonst beliebige Ideale.} Dann lassen sich eine Zahl $\alpha$ in $\mathfrak{a}$ und eine Zahl $\beta$ in $\mathfrak{b}$ derart angeben, daß
\[\alpha + \beta = 1\]
und also
\FA{5-41}\[\begin{aligned}{}&\alpha \equiv 0, \quad \beta \equiv 1 \pmod{\mathfrak{a}}, \\ &\alpha \equiv 1, \quad \beta \equiv 0 \pmod{\mathfrak{b}} \end{aligned} \tag{41}\]
wird. Durchläuft nun $\sigma$ die $\operatorname{Nm}\mathfrak{a}$ Zahlen eines vollständigen Restensystems $\mathrm{mod}\;\mathfrak{a}$ und $\tau$ die $\operatorname{Nm}\mathfrak{b}$ Zahlen eines vollständigen Restensystems $\mathrm{mod}\;\mathfrak{b}$, so zeigen wir, \emph{daß die $\operatorname{Nm}\mathfrak{a} \cdot \operatorname{Nm}\mathfrak{b}$ Verbindungen $(\sigma, \tau)$ in den Werten}
\FA{5-42}\[\beta\sigma + \alpha\tau \tag{42}\]
\emph{genau ein vollständiges Restensystem $\mathrm{mod}\;\mathfrak{a}\mathfrak{b}$ ergeben.}

In der Tat: Ist $\omega$ eine beliebige ganze Zahl im Körper, so haben wir mit eindeutig bestimmten unter den Zahlen $\sigma$ und $\tau$:
\FA{5-43}\[\omega \equiv \sigma \pmod{\mathfrak{a}}, \quad \omega \equiv \tau \pmod{\mathfrak{b}}; \tag{43}\]
wegen \FR{5-41}{(41)} ist dann, unter Benutzung des Satzes \Go{\Here-th-t-LV}{LV},
\[\omega \equiv \beta\sigma + \alpha\tau \pmod{\mathfrak{a}}, \quad \omega \equiv \beta\sigma + \alpha\tau \pmod{\mathfrak{b}},\]
also, da $\mathfrak{a}$, $\mathfrak{b}$ teilerfremd sind, nach dem Satze \Go{\Here-th-t-LVIp}{LVI$'$},
\[\omega \equiv \beta\sigma + \alpha\tau \pmod{\mathfrak{a}\mathfrak{b}}.\]
Andererseits gibt es unter den sämtlichen $\operatorname{Nm}\mathfrak{a} \cdot \operatorname{Nm}\mathfrak{b}$ entstehenden Zahlen \FR{5-42}{(42)} keine zwei $\mathrm{mod}\;\mathfrak{a}\mathfrak{b}$ einander kongruente; denn die Annahme einer Kongruenz \Pg{183}
\[\beta\sigma^* + \alpha\tau^* \equiv \beta\sigma + \alpha\tau \pmod{\mathfrak{a}\mathfrak{b}}\]
für irgend zwei jener Verbindungen, $(\sigma, \tau)$, $(\sigma^*, \tau^*)$, würde zunächst zu
\[\sigma^* \equiv \sigma \pmod{\mathfrak{a}}, \quad \tau^* \equiv \tau \pmod{\mathfrak{b}}\]
und damit sogleich zu
\[\sigma^* = \sigma, \quad \tau^* = \tau\]
führen, so daß es sich hier garnicht um zwei verschiedene jener Verbindungen handeln könnte.

Es bilden also auf diese Weise die $\operatorname{Nm}\mathfrak{a} \cdot \operatorname{Nm}\mathfrak{b}$ Zahlen \FR{5-42}{(42)} tatsächlich ein vollständiges Restensystem $\mathrm{mod}\;(\mathfrak{a}\mathfrak{b})$ und, da ein solches eben genau aus $\operatorname{Nm}(\mathfrak{a}\mathfrak{b})$ Elementen bestehen soll, so folgt notwendig:
\[\operatorname{Nm}(\mathfrak{a}\mathfrak{b}) = \operatorname{Nm}\mathfrak{a} \cdot \operatorname{Nm}\mathfrak{b}, \quad \text{w. z. b. w.}\]

3\textsuperscript{0}. \emph{$\mathfrak{a}$ ist ein Primideal, $= \mathfrak{p}$, $\mathfrak{b}$ irgend eine Potenz desselben, $= \mathfrak{p}^t$.}

Nach dem Satze \Go{\Here-th-t-XLIII}{XLIII} existiert zu $\mathfrak{p}$ ein ganzzahliger rationaler Exponent $g \geq 1$, so daß
\FA{5-44}\[\mathfrak{p}^g \sim (1) \tag{44}\]
wird. Nun sei $\psi$ eine solche Zahl in $\mathfrak{p}^{g-1}$, welche in $\mathfrak{p}^g$ nicht enthalten ist; solche Zahlen muß es in $\mathfrak{p}^{g-1}$ geben, denn wäre jede Zahl von $\mathfrak{p}^{g-1}$ in $\mathfrak{p}^g$ enthalten, so wäre $\mathfrak{p}^{g-1}$ durch $\mathfrak{p}^g$ teilbar, was durch den Satz \Go{\Here-th-t-LII}{LII} hier ausgeschlossen ist. Für das aus $\psi$ hervorgehende Hauptideal gilt nun:
\[(\psi) = \mathfrak{p}^{g-1}\mathfrak{c},\]
wobei $\mathfrak{c}$ ein bestimmtes zu $\mathfrak{p}$ teilerfremdes Ideal sein wird, und zugleich hat man
\FA{5-45}\[\mathfrak{p}^{g-1}\mathfrak{c} \sim (1). \tag{45}\]
Aus \FR{5-44}{(44)} und \FR{5-45}{(45)} folgt nun nach dem Satze \Go{\Here-th-t-XLVIp}{XLVI$'$} (\Go{\Here-p-172}{S. 172}):
\[\mathfrak{c} \sim \mathfrak{p},\]
und es gibt sonach von Null verschiedene ganze Zahlen $\mu$, $\nu$ im Körper, so daß
\FA{5-46}\[\mu\mathfrak{c} = \nu\mathfrak{p} \tag{46}\]
wird; dann ergibt sich weiter durch Multiplikation mit $\mathfrak{p}^t$:
\[\mu\mathfrak{c}\mathfrak{p}^t = \nu\mathfrak{p}^{t+1}\]
und hieraus folgt unter Berücksichtigung der in den Fällen 1\textsuperscript{0} und 2\textsuperscript{0} bereits bewiesenen Tatsachen insbesondere, da $\mathfrak{c}$ zu $\mathfrak{p}$ prim ist:
\FA{5-47}\[\operatorname{Nm}(\mu) \cdot \operatorname{Nm}\mathfrak{c} \cdot \operatorname{Nm}\mathfrak{p}^t = \operatorname{Nm}(\nu) \cdot \operatorname{Nm}\mathfrak{p}^{t+1}. \tag{47}\]
Andererseits ist wegen \FR{5-46}{(46)}, mit Rücksicht auf den Fall 1\textsuperscript{0}, \Pg{184}
\[\operatorname{Nm}(\mu) \cdot \operatorname{Nm}\mathfrak{c} = \operatorname{Nm}(\nu) \cdot \operatorname{Nm}\mathfrak{p};\]
berücksichtigen wir dies in \FR{5-47}{(47)}, so folgt endlich:
\[\operatorname{Nm}\mathfrak{p}^{t+1} = \operatorname{Nm}\mathfrak{p} \cdot \operatorname{Nm}\mathfrak{p}^t, \quad \text{w. z. b. w.}\]

4\textsuperscript{0}. $\mathfrak{a}$, $\mathfrak{b}$ \emph{sind beliebige Ideale.} Denken wir uns $\mathfrak{a}$ in Primideale zerlegt,
\[\mathfrak{a} = \mathfrak{p}_1^{t_1}\mathfrak{p}_2^{t_2} \ldots \mathfrak{p}_g^{t_g},\]
so folgt unter schrittweiser Anwendung der in den Fällen 2\textsuperscript{0} und 3\textsuperscript{0} bewiesenen Tatsachen:
\[\operatorname{Nm}\mathfrak{a} = (\operatorname{Nm}\mathfrak{p}_1)^{t_1} \cdot (\operatorname{Nm}\mathfrak{p}_2)^{t_2} \ldots (\operatorname{Nm}\mathfrak{p}_g)^{t_g}.\]
Ziehen wir andererseits die entsprechende Darstellung für $\operatorname{Nm}\mathfrak{b}$ und diejenige für $\operatorname{Nm}(\mathfrak{a}\mathfrak{b})$ heran, so ergibt sich aus den drei Darstellungen zusammen unmittelbar:
\[\operatorname{Nm}(\mathfrak{a}\mathfrak{b}) = \operatorname{Nm}\mathfrak{a} \cdot \operatorname{Nm}\mathfrak{b}.\]

Nunmehr ist der Satz \Go{\Here-th-t-LVIII}{LVIII} in voller Allgemeinheit bewiesen. Auf ihn gestützt, werden wir jetzt den folgenden Satz beweisen:

\AtKey{\Here-th-t-LIX}LIX. \emph{In jeder Idealklasse eines kubischen Körpers von der Diskriminante $D$ gibt es immer mindestens ein Ideal, dessen Norm $< \varpi\left|\sqrt{D}\right|$ ausfällt, wobei $\varpi$ die Konstante $2/9$ oder $8/9\pi$ bedeutet, je nachdem die Diskriminante positiv oder negativ ist.}

Es sei nämlich die zu betrachtende, ganz beliebig vorausgesetzte Idealklasse des Körpers durch ein ihr angehöriges Ideal $\mathfrak{a}$ repräsentiert. Wir ziehen dann aus der zu ihr reziproken Idealklasse ein beliebiges Ideal $\mathfrak{c}$ heran und können, wie dementsprechend in \Go{\Here-61}{§ 6} ausgeführt wurde (\Go{\Here-p-162}{S. 162} Formel \FR{5-13}{(13)}), in $\mathfrak{c}$ eine Zahl $\gamma$ derart bestimmen, daß die Ungleichung
\FA{5-48}\[\left|\operatorname{Nm}\gamma\right| < \varpi \operatorname{Nm}\mathfrak{c} \cdot \left|\sqrt{D}\right| \tag{48}\]
sich als erfüllt erweist. Nun ist das Hauptideal $(\gamma)$ durch $\mathfrak{c}$ teilbar (s. \Go{\Here-65}{§ 10}); wir setzen demgemäß
\FA{5-49}\[(\gamma) = \mathfrak{a}_0\mathfrak{c} \tag{49}\]
und daraus folgt unter Anwendung des Satzes \Go{\Here-th-t-LVIII}{LVIII}:
\[\left|\operatorname{Nm}\gamma\right| = \operatorname{Nm}(\gamma) = \operatorname{Nm}\mathfrak{a}_0 \cdot \operatorname{Nm}\mathfrak{c};\]
dies ergibt, in \FR{5-48}{(48)} eingesetzt:
\FA{5-50}\[\operatorname{Nm}\mathfrak{a}_0 < \varpi\left|\sqrt{D}\right|. \tag{50}\]
Nun ist wegen \FR{5-49}{(49)}
\[\mathfrak{a}_0\mathfrak{c} \sim (1),\]
\Pg{185}und andererseits war, wie $\mathfrak{c}$ bestimmt wurde,
\[\mathfrak{a}\mathfrak{c} \sim (1);\]
folglich ist nach dem Satze \Go{\Here-th-t-XLVIp}{XLVI$'$}
\[\mathfrak{a}_0 \sim \mathfrak{a};\]
es gehört sonach $\mathfrak{a}_0$ der gegebenen, durch das Ideal $\mathfrak{a}$ repräsentierten Idealklasse an und erscheint daher durch die Ungleichung \FR{5-50}{(50)} der Satz \Go{\Here-th-t-LIX}{LIX} bewiesen. ---

Alle Methoden und Resultate dieses Kapitels lassen sich, wo wir sie nur auf kubische Körper bezogen haben, unschwer auf Körper beliebigen Grades übertragen. Es lautet dann insbesondere die Verallgemeinerung des zuletzt bewiesenen Satzes \Go{\Here-th-t-LIX}{LIX}, wie folgt:

\AtKey{\Here-th-t-LIXp}LIX$'$. \emph{Hat ein algebraischer Zahlkörper $n$-ten Grades die Diskriminante $D$ und sind unter den $n$ Wurzeln der irreduziblen Gleichung $n$-ten Grades, welcher eine den Körper bestimmende Zahl genügt, im ganzen $s$ Paare konjugiert-komplexer Wurzeln vorhanden, so läßt sich in jeder Idealklasse des Körpers mindestens ein Ideal derart angeben, daß die Norm desselben $< \left(\frac{4}{\pi}\right)^s \cdot \frac{n!}{n^n} \left|\sqrt{D}\right|$ ausfällt.}

Der Beweis dieses Satzes verläuft in allen Einzelheiten durchaus analog dem Beweise jenes \Go{\Here-th-t-LIX}{LIX}.\footnote{In Betreff der allgemeinen diophantischen Approximationen, die beim Beweise des Satzes \Go{\Here-th-t-LIXp}{LIX$'$} heranzuziehen sind, vgl. Geometrie der Zahlen § 40, § 42.}

\KOpening{C6}{1}{\Pg{186}Sechstes Kapitel.}{Annäherung komplexer Größen durch Zahlen des Körpers der dritten oder der vierten Einheitswurzeln.}{Sechstes Kapitel. Annäherung komplexer Größen durch Zahlen des Körpers der dritten oder der vierten Einheitswurzeln}

\setcounter{footnote}{0}\PaperStart{70}{§ 1. Zahlengitter in vier Dimensionen und konvexe Körper in demselben}
\SecTitle{§~1.}{Zahlengitter in vier Dimensionen und konvexe Körper in demselben.}

Durch eine Ausdehnung der von uns für die Ebene und für den Raum im zweiten und dritten Kapitel gebildeten Begriffe auf Mannigfaltigkeiten von vier reellen Variabeln werden wir in diesem Kapitel insbesondere Sätze ableiten über die Annäherung komplexer Größen 1\textsuperscript{0} durch die Zahlen, die im Rationalitätsbereiche der dritten, 2\textsuperscript{0} durch die Zahlen, die im Rationalitätsbereiche der vierten Einheitswurzeln liegen.

Die Gesamtheit aller ganzzahligen Wertesysteme von vier reellen Variabeln $x_1$, $x_2$, $y_1$, $y_2$ nennen wir ein \emph{Zahlengitter in vier Dimensionen} und jedes einzelne Wertesystem daraus einen \emph{Gitterpunkt} in dem Zahlengitter.

Es bedeute $f(x_1, x_2, y_1, y_2)$ irgend eine eindeutige Funktion der vier Argumente hierin, welche die Bedingungen
\FA{6-1}\[f(0, 0, 0, 0) = 0, \tag{1}\]
\FA{6-2}\[f(x_1, x_2, y_1, y_2) > 0 \text{ für } (x_1, x_2, y_1, y_2) \neq (0, 0, 0, 0), \tag{2}\]
ferner allgemein für positives $t$ die Funktionalgleichung
\FA{6-3}\[f(tx_1, tx_2, ty_1, ty_2) = tf(x_1, x_2, y_1, y_2) \tag{3}\]
und allgemein die Funktionalungleichung
\FA{6-4}\[\begin{aligned} f(x_1 + x_1^*, x_2 + x_2^*, y_1 + y_1^*, y_2 + y_2^*) \leq {} & f(x_1, x_2, y_1, y_2) \\ & + f(x_1^*, x_2^*, y_1^*, y_2^*) \end{aligned} \tag{4}\]
erfüllt. Den Bereich $K$ der sämtlichen Wertesysteme oder \emph{Punkte} $(x_1, x_2, y_1, y_2)$, welche die Ungleichung
\FA{6-5}\[f(x_1, x_2, y_1, y_2) \leq 1 \tag{5}\]
\Pg{187}befriedigen, können wir dann als einen \emph{konvexen Körper (in vier Dimensionen)}, und zwar als einen solchen, der den Nullpunkt im Inneren enthält, bezeichnen.

Hat die Funktion $f(x_1, x_2, y_1, y_2)$ noch die weitere Eigenschaft, daß
\FA{6-6}\[f(-x_1, -x_2, -y_1, -y_2) = f(x_1, x_2, y_1, y_2) \tag{6}\]
ist, so besitzt der Körper $K$ im Nullpunkt einen \emph{Mittelpunkt}.

Wir werden im folgenden es nur mit konvexen Körpern mit Mittelpunkt zu tun haben.

Unter dem \emph{Volumen} des Körpers $K$ verstehen wir das über den Bereich des Körpers zu erstreckende vierfache Integral
\[J = \iiiint dx_1\, dx_2\, dy_1\, dy_2.\]

Es gilt der folgende Satz:

\AtKey{\Here-th-t-LX}LX. \emph{Ein konvexer vierdimensionaler Körper mit Mittelpunkt im Nullpunkt, vom Volumen $2^4 = 16$, enthält außer seinem Mittelpunkte immer noch mindestens einen weiteren Gitterpunkt.}

Dieser Satz kann genau nach dem Muster der analogen, auf das zwei- und das dreidimensionale Gitter bezüglichen Sätze bewiesen werden (vgl. \Go{\Here-17}{Kap. II § 5}, \Go{\Here-p-29}{S. 29}, \Go{\Here-28}{Kap. III § 2}, \Go{\Here-p-60}{S. 60}); zwar versagt hier die geometrische Anschauung, nichtsdestoweniger aber können sämtliche Begriffe und Prozesse, auf denen der geometrische Beweis in den zwei genannten Fällen beruhte, auch auf den Raum von vier Dimensionen übertragen werden, da sie alle auch analytisch in ganz bestimmter Weise definiert waren.

Es sei $M$ der kleinste Wert, den die Funktion $f(x_1, x_2, y_1, y_2)$ für ganzzahlige, nicht insgesamt verschwindende Werte der Argumente anzunehmen vermag. Wir nennen den Körper \FR{6-5}{(5)} kurzweg den \emph{Eichkörper} und dann den Körper, welcher durch
\[f(x_1, x_2, y_1, y_2) \leq M\]
definiert ist, den dem Eichkörper \FR{6-5}{(5)} zugehörigen \emph{$M$-Körper}. Dieser $M$-Körper enthält also auf der ihn begrenzenden Oberfläche Gitterpunkte (und zwar offenbar immer in Paaren, die den Nullpunkt als Mittelpunkt haben), im Inneren aber außer dem Nullpunkt keinen weiteren Gitterpunkt. Sein Volumen muß demnach infolge des soeben ausgesprochenen Satzes $\leq 16$ sein und da dasselbe mit Rücksicht auf die Beziehung \FR{6-3}{(3)} sich $= M^4 J$ ergibt, so folgt hiernach für $M$ die Ungleichung:
\FA{6-7}\[M \leq \frac{2}{\sqrt[4]{J}}. \tag{7}\]

Zugleich ist es unschwer zu erkennen, daß \emph{gewiß nur in solchen Fällen das Volumen des $M$-Körpers $= 16$ sein, also in \FR{6-7}{(7)} das Gleichheits\Pg{188}zeichen gelten kann, wo der Körper ein von einer endlichen Anzahl von Ebenen begrenztes Polyeder vorstellt.} Wir überzeugen uns nämlich leicht, analog, wie dies an den entsprechenden Stellen des zweiten und dritten Kapitels für die Ebene resp. den gewöhnlichen Raum geschehen ist, daß \emph{die Gesamtheit von Körpern, welche dem $M$-Körper\footnote{Wir vermeiden noch die Einführung des Begriffs der $M/2$-Körper und sprechen demzufolge in der Aussage oben nur von den Gitterpunkten mit lauter geradzahligen Koordinaten.} homolog und kongruent um die einzelnen Gitterpunkte mit lauter geradzahligen $x_1$, $x_2$, $y_1$, $y_2$ als Mittelpunkte konstruiert werden, den vierdimensionalen Raum nirgends mehr als einfach, aber gewiß nur in solchen Fällen lückenlos zu erfüllen vermag, wenn die Oberfläche des Eichkörpers aus lauter Ebenenstücken in endlicher Anzahl besteht;} hieraus folgt dann leicht die soeben ausgesprochene Behauptung.

\setcounter{footnote}{0}\PaperStart{71}{§ 2. Einführung des Imaginären}
\SecTitle{§~2.}{Einführung des Imaginären.}

Wir werden im folgenden Funktionen $f(x_1, x_2, y_1, y_2)$, resp. solchen zugehörige Eichkörper \FR{6-5}{(5)} von ganz spezieller Art betrachten.

Es bedeute $\vartheta$ eine beliebig angenommene komplexe Größe und setzen wir
\[x_1 + \vartheta x_2 = x, \quad y_1 + \vartheta y_2 = y;\]
dann wird dadurch eine ein-eindeutige Beziehung zwischen dem Quadrupel der reellen Variabeln $x_1$, $x_2$, $y_1$, $y_2$ und dem Paar der komplexen Variabeln $x$, $y$ festgelegt und es kann daher die oben betrachtete Funktion $f$ der Variabeln $x_1$, $x_2$, $y_1$, $y_2$ als eine reellwertige Funktion $\varphi$ der Variabeln $x$, $y$ aufgefaßt werden:
\FA{6-8}\[f(x_1, x_2, y_1, y_2) = \varphi(x, y). \tag{8}\]
Zugleich mit \FR{6-1}{(1)}, \FR{6-2}{(2)}, \FR{6-3}{(3)}, \FR{6-4}{(4)}, \FR{6-6}{(6)} sind dann auch, wie leicht zu sehen, analoge Beziehungen für die Funktion $\varphi(x, y)$ erfüllt, und zwar:
\FA{6-9}\[\varphi(0, 0) = 0; \tag{9}\]
\FA{6-10}\[\varphi(x, y) > 0 \text{ für } (x, y) \neq (0, 0); \tag{10}\]
\FA{6-11}\[\varphi(tx, ty) = t\varphi(x, y) \text{ für (reelles) } t > 0; \tag{11}\]
\FA{6-12}\[\varphi(x + x^*, y + y^*) \leq \varphi(x, y) + \varphi(x^*, y^*); \tag{12}\]
\FA{6-13}\[\varphi(-x, -y) = \varphi(x, y). \tag{13}\]

Die Funktion $\varphi(x, y)$ möge nun weiter noch statt \FR{6-11}{(11)} und \FR{6-13}{(13)} die allgemeinere Eigenschaft haben, daß für jedes beliebige komplexe $\tau = \tau_1 + \vartheta\tau_2$, wobei $\tau_1$, $\tau_2$ reell gedacht sind, \Pg{189}
\FA{6-14}\[\varphi(\tau x, \tau y) = |\tau| \cdot \varphi(x, y) \tag{14}\]
gelte. Dies bedeutet für $f(x_1, x_2, y_1, y_2)$ eine ganz bestimmte, bei gegebenem $\vartheta$ leicht anzugebende Funktionalgleichung; so lautet dieselbe für $\vartheta = i$:
\[\begin{aligned} f(\tau_1 x_1 - \tau_2 x_2, \tau_2 x_1 + \tau_1 x_2, \tau_1 y_1 - \tau_2 y_2, \tau_2 y_1 + \tau_1 y_2) & \\ = \left|\sqrt{\tau_1^2 + \tau_2^2}\right| \cdot f(x_1, x_2, y_1, y_2); & \end{aligned}\]
für $\vartheta = j = \frac{-1 + \sqrt{-3}}{2}$:
\[\begin{aligned} f(\tau_1 x_1 - \tau_2 x_2, \tau_2 x_1 + (\tau_1 - \tau_2) x_2, \tau_1 y_1 - \tau_2 y_2, \tau_2 y_1 + (\tau_1 - \tau_2) y_2) & \\ = \left|\sqrt{\tau_1^2 - \tau_1 \tau_2 + \tau_2^2}\right| \cdot f(x_1, x_2, y_1, y_2). & \end{aligned}\]

Wir werden uns nun im folgenden nur auf die zwei soeben angeführten Fälle $\vartheta = i$ und $\vartheta = j$ beschränken und wollen demgemäß weiterhin unter $\vartheta$ immer einen beliebigen dieser zwei Werte verstehen. Sobald dann $x_1$, $x_2$, $y_1$, $y_2$ ganz rational gedacht werden, stellen uns $x$, $y$ beliebige ganze Zahlen im Körper von $i$ resp. von $j$ vor. Wir werden auch vom Gitter und von Gitterpunkten in $x$, $y$, statt von solchen in $x_1$, $x_2$, $y_1$, $y_2$ in wohlverstandenem Sinne sprechen.

Für das Folgende wird es von Bedeutung sein, daß die genannten zwei Zahlkörper $K(i)$ und $K(j)$ außer $\pm 1$ noch weitere Einheiten enthalten; und zwar enthält der erstere Körper im ganzen die vier Einheiten $\pm 1$, $\pm i$, der letztere im ganzen die sechs Einheiten $\pm 1$, $\pm j$, $\pm j^2$; es sind dies die sämtlichen vierten, resp. die sämtlichen sechsten Einheitswurzeln.

\setcounter{footnote}{0}\PaperStart{72}{§ 3. Gitterpunkte auf einem M-Körper}
\SecTitle{§~3.}{Gitterpunkte auf einem $M$-Körper.}

Es sei ein konvexer $M$-Körper durch eine Ungleichung
\FA{6-15}\[\varphi(x, y) \leq M \tag{15}\]
gegeben, worin die Funktion $\varphi(x, y)$ der komplexen Variabeln $x = x_1 + \vartheta x_2$, $y = y_1 + \vartheta y_2$ die in \Go{\Here-71}{§ 2} angeführten Eigenschaften habe, und $(x = p, y = q)$ sei ein Gitterpunkt auf der Oberfläche dieses $M$-Körpers, also
\FA{6-16}\[\varphi(p, q) = M. \tag{16}\]
$p$, $q$ sind dann notwendig teilerfremde Zahlen in $K(\vartheta)$; denn hätten beide einen von den Einheiten des Körpers verschiedenen (reellen oder komplexen) Teiler $t$ gemein, so wären auch $p/t$, $q/t$ ganze Zahlen in $K(\vartheta)$ und also würde der $M$-Körper wegen
\[f\left(\frac{p}{t}, \frac{q}{t}\right)\Sic{21} = \frac{1}{|t|} M < M\]
\Pg{190}den von $(0, 0)$ verschiedenen Gitterpunkt $(p/t, q/t)$ im Inneren enthalten, was aber der Bedeutung eines solchen Körpers widersprechen würde. Bedeutet nun $\varepsilon$ eine beliebige der vier resp. sechs Einheiten im betreffenden zugrunde gelegten Zahlkörper $K(\vartheta)$ ($\vartheta = i$ bzw. $= j$), so werden zugleich mit $(p, q)$ wegen \FR{6-14}{(14)} auch die übrigen drei bzw. fünf der Gitterpunkte $(\varepsilon p, \varepsilon q)$ auf der Oberfläche des $M$-Körpers \FR{6-15}{(15)} liegen; außer diesen kann kein weiterer Gitterpunkt von der Art $(\tau p, \tau q)$ auf dem $M$-Körper liegen, denn es müßte dann, da $p$, $q$ teilerfremd sind, $\tau$ eine ganze Zahl sein, wegen \FR{6-14}{(14)} und \FR{6-16}{(16)} müßte andererseits $|\tau| = 1$ sein, was zusammen nur so möglich ist, daß eben $\tau$ eine Einheitswurzel ist (vgl. \Go{\Here-53}{Kap. IV § 7}).

Enthält die Oberfläche des $M$-Körpers \FR{6-15}{(15)} außer den bezeichneten vier bzw. sechs noch weitere Gitterpunkte, so wollen wir den $M$-Körper einen \emph{vierfachen} $M$-Körper nennen (nach Analogie der dreifachen Stufen in \Go{\Here-41}{Kap. III § 15}). Es sei dann $(r, s)$ einer von jenen weiteren Gitterpunkten. Alsdann \emph{können wir für den Betrag der Determinante $ps - qr = E$ mit Hilfe des Satzes} \Go{\Here-th-t-LX}{LX} \emph{sofort eine obere Grenze gewinnen}; eine Tatsache, die uns bei einer weiter unten, in \Go{\Here-73}{§ 4} und § \Go{\Here-77}{8}, folgenden Untersuchung nützliche Dienste leisten wird.

Zunächst bestimmen wir nämlich zwei ganze Zahlen $p^*$, $q^*$ in $K(\vartheta)$ derart, daß
\[pq^* - qp^* = 1\]
wird, und transformieren die Mannigfaltigkeit der $x$, $y$ mittels der Gleichungen
\FA{6-17}\[\begin{aligned} x &= pX + p^*Y, \\ y &= qX + q^*Y \end{aligned} \tag{17}\]
in eine Mannigfaltigkeit der $X$, $Y$, wobei
\[X = X_1 + \vartheta X_2, \quad Y = Y_1 + \vartheta Y_2\]
und $X_1$, $X_2$, $Y_1$, $Y_2$ reell seien. Es wird dadurch das Zahlengitter der $x_1$, $x_2$, $y_1$, $y_2$ in das Zahlengitter der $X_1$, $X_2$, $Y_1$, $Y_2$ übergeführt und insbesondere gehen dabei die Punkte $(x, y) = (p, q)$, $(r, s)$ bzw. in die Punkte $(X, Y) = (1, 0)$, $(q^*r - p^*s = R, -qr + ps = S = E)$ über. Zugleich wird aus der Funktion $\varphi(x, y)$ eine Funktion $\Phi(X, Y)$, welche, wie leicht zu sehen, die zu \FR{6-9}{(9)}, \FR{6-10}{(10)}, \FR{6-12}{(12)}, \FR{6-14}{(14)} analogen Eigenschaften vollständig übernimmt.

Wir betrachten nun den durch die Ungleichung
\FA{6-18}\[\Psi(X, Y) = \left|X - \frac{R}{S} Y\right| + \left|\frac{Y}{S}\right| \leq 1 \tag{18}\]
definierten Körper, welcher die Gitterpunkte $(X, Y) = (1, 0)$, $(R, S)$ in seiner Oberfläche enthält. Dieser gleichfalls konvexe Körper ist \Pg{191}in dem gegebenen $M$-Körper \FR{6-15}{(15)} vollständig enthalten; denn führen wir zwei neue komplexe Variable durch
\[X - \frac{R}{S} Y = \Xi, \quad \frac{Y}{S} = \Eta\]
ein, so geht die Bedingung \FR{6-18}{(18)} in
\FA{6-19}\[|\Xi| + |\Eta| \leq 1 \tag{19}\]
über; da nun, mit Rücksicht auf \FR{6-12}{(12)} und \FR{6-14}{(14)}, allgemein
\[\begin{aligned} \Phi(X, Y) &= \Phi(\Xi + R\Eta, S\Eta) \leq \Phi(\Xi, 0) + \Phi(R\Eta, S\Eta) \\ &= |\Xi| \Phi(1, 0) + |\Eta| \Phi(R, S) = (|\Xi| + |\Eta|) M \end{aligned}\]
ist, so gehört hiernach jeder Punkt aus \FR{6-18}{(18)} auch dem $M$-Körper \FR{6-15}{(15)} an. Darnach ist offenbar der Bereich \FR{6-18}{(18)} selbst wieder ein $M$-Körper. Bezeichnen wir nun mit $J_0$ das Volumen dieses letzteren $M$-Körpers, so gilt für dasselbe dem Satze \Go{\Here-th-t-LX}{LX}, sowie der Bemerkung am Schlusse des \Go{\Here-70}{§ 1} zufolge mit Notwendigkeit die Ungleichung:
\[J_0 < 16.\]
Für dieses $J_0$ erhalten wir, unter Einführung neuer reeller Variabeln $\Xi_1$, $\Xi_2$, $\Eta_1$, $\Eta_2$ durch die Gleichungen
\[\begin{aligned} \Xi_1 + \vartheta \Xi_2 &= X - \frac{R}{S} Y = \Xi, \\ \Eta_1 + \vartheta \Eta_2 &= \qquad \frac{Y}{S} \quad = \Eta, \end{aligned}\]
zunächst:
\[J_0 = \left|\frac{d(x_1, x_2, y_1, y_2)}{d(\Xi_1, \Xi_2, \Eta_1, \Eta_2)}\right| \cdot \iiiint d\Xi_1 \, d\Xi_2 \, d\Eta_1 \, d\Eta_2,\]
wobei sich das vierfache Integral über den Bereich \FR{6-19}{(19)} erstreckt Setzen\Sic{22} wir hierin im Falle $\vartheta = i$
\[\begin{aligned} \Xi_1 &= t \cos \omega, & \Xi_2 &= t \sin \omega, \\ \Eta_1 &= t^* \cos \omega^*, & \Eta_2 &= t^* \sin \omega^*, \end{aligned}\]
so ergibt sich:
\[\iiiint d\Xi_1 \, d\Xi_2 \, d\Eta_1 \, d\Eta_2 = 4\pi^2 \iint\limits_{(t \geq 0,\, t^* \geq 0,\, t + t^* \leq 1)} t t^* \, dt \, dt^* = \frac{\pi^2}{6};\]
dagegen wird im Falle $\vartheta = j$, wenn wir
\[\begin{aligned} \Xi_1 - \frac{1}{2} \Xi_2 &= t \cos \omega, & \frac{\sqrt{3}}{2} \Xi_2 &= t \sin \omega, \\ \Eta_1 - \frac{1}{2} \Eta_2 &= t^* \cos \omega^*, & \frac{\sqrt{3}}{2} \Eta_2 &= t^* \sin \omega^* \end{aligned}\]
\Pg{192}setzen:
\[\iiiint d\Xi_1 \, d\Xi_2 \, d\Eta_1 \, d\Eta_2 = \frac{16\pi^2}{3} \iint\limits_{(t \geq 0,\, t^* \geq 0,\, t + t^* \leq 1)} t t^* \, dt \, dt^* = \frac{2\pi^2}{9}.\]
Da sich weiter die Funktionaldeterminante $\frac{d(x_1, x_2, y_1, y_2)}{d(\Xi_1, \Xi_2, \Eta_1, \Eta_2)}$, wie durch Heranziehung der zu $x$, $y$, $\Xi$, $\Eta$ konjugiert-komplexen Größen leicht zu sehen ist, zu
\[\left|\frac{d(x, y)}{d(X, Y)}\right|^2 \cdot \left|\frac{d(X, Y)}{d(\Xi, \Eta)}\right|^2 = |S^2| = |E^2|\]
berechnet, so erhalten wir hiernach schließlich:
\[\begin{aligned} J_0 &= \frac{\pi^2}{6} |E|^2 \text{ im Falle } \vartheta = i, \\ J_0 &= \frac{2\pi^2}{9} |E|^2 \text{ im Falle } \vartheta = j. \end{aligned}\]

Hieraus ergeben sich nun mit Rücksicht auf $J_0 < 16$ die folgenden \emph{Grenzen für} $|E|^2$:
\FA{6-20}\[|E|^2 < \frac{96}{\pi^2} < 10 \text{ im Falle } \vartheta = i, \tag{20}\]
\FA{6-21}\[|E|^2 < \frac{72}{\pi^2} < 8 \text{ im Falle } \vartheta = j. \tag{21}\]

\setcounter{footnote}{0}\PaperStart{73}{§ 4. Genaue Ermittlung der zulässigen Werte von E im Falle des Zahlkörpers K(i). Charakter vierfacher M-Körper}
\SecTitle{§~4.}{Genaue Ermittlung der zulässigen Werte von $E$ im Falle des Zahlkörpers $K(i)$. Charakter vierfacher $M$-Körper.}

Wir wollen nun die möglichen Werte von $E$ genauer bestimmen und dabei jeden der zwei Fälle $\vartheta = i, j$ gesondert betrachten.

Im Falle $\vartheta = i$ sind für die Norm von $E$ nach \FR{6-20}{(20)} vorderhand höchstens nur die Werte $1, 2, 3, \ldots, 9$ zulässig; von diesen sind aber bloß $1, 2, 4, 5, 8, 9$ wirklich Normen gewisser ganzer Zahlen in $K(i)$\footnote{D. h. von der Form $S_1^2 + S_2^2$ mit ganzen rationalen $S_1$, $S_2$.}, und zwar bzw. der Zahlen $\varepsilon$, $\varepsilon(1 + i)$, $2\varepsilon$, $\varepsilon(2 \pm i)$, $2\varepsilon(1 + i)$, $3\varepsilon$, unter $\varepsilon$ hier wieder einen beliebigen der Werte $\pm 1$, $\pm i$ verstanden. Da nun ein der Bedingung \FR{6-14}{(14)} gemäß eingerichteter konvexer Körper mit Mittelpunkt in $O$ zugleich mit einem Punkte $(R, S)$ jedesmal auch alle Punkte $(\varepsilon R, \varepsilon S)$ enthält, andererseits konjugiert-komplexe Zahlensysteme hier zu ganz analogen Schlußfolgerungen Anlaß geben, so genügt es hier allein zu untersuchen, ob und unter welchen Umständen $E = S$ die Werte $1$, $1 + i$, $2$, $2 + i$, $2 + 2i$, $3$ annehmen kann.

Wir verfolgen zunächst die Annahme $E = 3$. Da $R$, $S = E$ \Pg{193}jedenfalls teilerfremd sein sollten, müßte $R$ hier einer der Zahlen $\pm 1$, $\pm i$, $\pm 1 \pm i$ mod. 3 kongruent sein; denn diese acht Zahlen bilden mit 0 zusammen in $K(i)$ ein vollständiges Restensystem mod. 3 und sind sämtlich teilerfremd zu 3, welches in $K(i)$ eine Primzahl ist. Folglich könnte eine ganze Zahl $X$ so gewählt werden, daß
\[\left| X - \frac{R}{S} \right| \leq \left| \frac{1+i}{S} \right| = \frac{\sqrt{2}}{3}\]
und in der Folge
\[\Psi(X, 1) \leq \frac{\sqrt{2}+1}{3} < 1\]
würde. Alsdann aber würde der betreffende Gitterpunkt $(X, 1)$ im Inneren des $M$-Körpers \FR{6-18}{(18)} liegen und zugleich vom Nullpunkte verschieden sein, was nicht möglich ist. Daher erscheint der Fall $E = 3$ hier ausgeschlossen.

Wir wollen zweitens die Fälle $E = 2 + 2i$, $2 + i$ gemeinsam betrachten. $R$ müßte im ersteren dieser Fälle notwendig einer der Zahlen $\pm 1$, $\pm i$ mod. $(2 + 2i)$, im anderen einer derselben Zahlen mod. $(2 + i)$ kongruent sein. Daraus ersehen wir, daß sich in beiden Fällen eine derartige ganze Zahl $X$ angeben ließe, daß
\[\left| X - \frac{R}{S} \right| = \frac{1}{|S|}\]
würde; es würde sodann für dieses $X$
\[\begin{aligned} \Psi(X, 1) = \frac{2}{|S|} &= \frac{1}{\sqrt{2}} \text{ im Falle } S = 2 + 2i, \\ &= \frac{2}{\sqrt{5}} \text{ im Falle } S = 2 + i, \end{aligned}\]
also beidemal
\[\Psi(X, 1) < 1\]
werden, was wiederum einen Widerspruch nach sich zöge. Die Fälle $E = 2 + 2i$, $2 + i$ sind somit hier ebenfalls ausgeschlossen.

Wir können nun ferner den Fall $E = 2$ auf Grund eines Zusammenhanges mit dem Falle $E = 1$ für die späteren Betrachtungen beseitigen. In der Tat: für $S = 2$ haben wir notwendig $R \equiv 1$ oder $\equiv i \pmod{2}$; es kann daher in diesem Falle eine ganze Zahl $X$ derart bestimmt werden, daß
\[\left| X - \frac{R}{S} \right| = \frac{1}{2}\]
und damit
\[\Psi(X, 1) = 1\]
wird; dann liegt also der betreffende Gitterpunkt $(X, 1)$ auf der Oberfläche des Körpers \FR{6-18}{(18)}, gehört somit auch dem $M$-Körper \FR{6-15}{(15)} an \Pg{194}und kann eo ipso ebenfalls nur auf der Oberfläche dieses letzteren liegen, da dieser ja als $M$-Körper im Inneren den Nullpunkt als einzigen Gitterpunkt enthält. Sind nun $r^*$, $s^*$ die $x, y$-Koordinaten des besagten Gitterpunktes $(X, 1)$, und fassen wir an Stelle der Gitterpunkte $(p, q)$ und $(r, s)$ jetzt die Kombination $(p, q)$ und $(r^*, s^*)$ ins Auge, so wird für diese letzteren zwei Gitterpunkte
\FA{6-22}\[E^* = \begin{vmatrix} p, & r^* \\ q, & s^* \end{vmatrix} = \begin{vmatrix} 1, & X \\ 0, & 1 \end{vmatrix} = 1 \tag{22}\]
und demnach läßt sich im Falle $E = ps - qr = 2$ auf der Oberfläche des $M$-Körpers \FR{6-15}{(15)} auch stets ein solcher Gitterpunkt $(r^*, s^*)$ ermitteln, daß die zu $E$ analoge Determinante $E^* = ps^* - qr^* = 1$ ist.

Hiernach genügt es, bloß die Fälle $E = 1$, $1 + i$ weiter zu untersuchen.

Es sei zunächst $E = ps - qr = 1$. Wir transformieren das Zahlengitter der $x$, $y$ jetzt durch die Substitution
\FA{6-23}\[\begin{aligned} x &= pX + rY, \\ y &= qX + sY \end{aligned} \tag{23}\]
in ein Zahlengitter der $X$, $Y$, wobei die Punkte $(x, y) = (p, q)$, $(r, s)$ bzw. in die Punkte $(X, Y) = (1, 0)$, $(0, 1)$ übergehen. Zugleich geht die Funktion $\varphi(x, y)$ in eine Funktion von $X$, $Y$ über, die wir wiederum mit $\Phi(X, Y)$ bezeichnen wollen. Dabei wollen wir den $M$-Körper \FR{6-15}{(15)} der Einfachheit halber als Eichkörper, also $M = 1$ annehmen; dieser Körper ist alsdann im $X$, $Y$-Gitter durch die Ungleichung
\FA{6-24}\[\Phi(X, Y) \leq 1 \tag{24}\]
definiert und es ist dabei zugleich einerseits
\FA{6-25}\[\Phi(1, 0) = 1, \quad \Phi(0, 1) = 1, \tag{25}\]
andererseits für jedes beliebige ganzzahlige, von $(0, 0)$ verschiedene Wertesystem $(G, H)$ stets
\FA{6-26}\[\Phi(G, H) \geq 1. \tag{26}\]

\emph{Die unendlich vielen Ungleichungen \FR{6-26}{(26)} lassen sich nun}, wie wir zeigen werden, \emph{mit Rücksicht auf das Bestehen der zwei Gleichungen \FR{6-25}{(25)} durch eine endliche Anzahl gewisser unter ihnen, und zwar durch diese zwölf:}
\FA{6-27}\[\begin{gathered} \Phi(\varepsilon, 1) \geq 1, \quad \Phi(\varepsilon, 1 + i) \geq 1, \quad \Phi(\varepsilon(1 + i), 1) \geq 1, \\ (\varepsilon = \pm 1, \ \pm i), \end{gathered} \tag{27}\]
\emph{völlig ersetzen, so daß aus \FR{6-25}{(25)} und \FR{6-27}{(27)} bereits alle Ungleichungen \FR{6-26}{(26)} folgen.}

\Pg{195}In der Tat: Durch \FR{6-25}{(25)} und \FR{6-27}{(27)} sind zunächst alle diejenigen der Ungleichungen \FR{6-26}{(26)} gewährleistet, in welchen $G$, $H$ beide dem Betrage nach $< 2$ sind. Angenommen nun, es lägen weiter zwei ganze Zahlen $G$, $H$ $(\neq 0, 0)$ vor, so daß entgegen \FR{6-26}{(26)}
\FA{6-28}\[\Phi(G, H) < 1 \tag{28}\]
wäre; dabei können wir $G$, $H$ als teilerfremd und ohne wesentliche Beschränkung etwa $|H| \geq |G|$ voraussetzen; dann haben wir jedenfalls $|H| \geq 2$ anzunehmen. Wir setzen
\[\frac{G}{H} = T_1 + iT_2,\]
so daß $T_1$, $T_2$ reell sind, und können dann zu $T_1$, $T_2$ zwei ganze rationale Zahlen $X_1$, $X_2$ bestimmen, so daß
\[|X_1 - T_1| \leq \frac{1}{2}, \quad |X_2 - T_2| \leq \frac{1}{2},\]
also für $X = X_1 + iX_2$ sicher
\FA{6-29}\[\left| X - \frac{G}{H} \right| = \left| \sqrt{(X_1 - T_1)^2 + (X_2 - T_2)^2} \right| \leq \frac{1}{\sqrt{2}} \tag{29}\]
wird. Hernach stellen wir für den Funktionswert $\Phi(X, 1)$ die Ungleichung
\[\begin{aligned} \Phi(X, 1) &\leq \Phi\left( X - \frac{G}{H}, 0 \right) + \Phi\left( \frac{G}{H}, 1 \right) \\ &= \left| X - \frac{G}{H} \right| \Phi(1, 0) + \frac{1}{|H|} \Phi(G, H) \end{aligned}\]
auf und aus dieser folgt dann wegen \FR{6-25}{(25)} und \FR{6-28}{(28)} weiter:
\FA{6-30}\[\Phi(X, 1) < \left| X - \frac{G}{H} \right| + \frac{1}{|H|}. \tag{30}\]

Hier wird nun die rechte Seite mit Rücksicht auf \FR{6-29}{(29)} sicher dann $< 1$ sein, sobald
\[\frac{1}{|H|} < 1 - \frac{1}{\sqrt{2}}\]
oder also
\[|H|^2 > \left( 2 + \sqrt{2} \right)^2\]
ausfällt, also gewiß, wenn $|H|^2 \geq 12$ ist, und unter dieser letzteren Annahme folgt also für den bewußten Wert $X$ stets
\[\Phi(X, 1) < 1.\]

Nehmen wir hingegen $|H|^2 \leq 11$ an, so genügt es hier für uns, (indem wir noch $G$, $H$ durch $\varepsilon G$, $\varepsilon H$ mit entsprechend gewählter Einheit $\varepsilon$ ersetzen können), überhaupt nur die folgenden Werte von $H$ in Betracht zu ziehen: \Pg{196}
\[1, \quad 1 + i, \quad 2, \quad 2 \pm i, \quad 2(1 + i), \quad 3, \quad (1 + i)(2 \pm i);\]
$H = 1$ und $H = 1 + i$ sind hier aber durch die Voraussetzung $|H| \geq 2$ ausgeschlossen. Für $H = 2$, $2 \pm i$, $2(1 + i)$, $3$ läßt sich, wie am Anfang dieses Paragraphen gezeigt wurde, jedesmal eine ganze Zahl $X$ derart bestimmen, daß
\[\left| X - \frac{G}{H} \right| + \frac{1}{|H|} \leq 1\]
und in der Folge, nach \FR{6-30}{(30)},
\[\Phi(X, 1) < 1\]
wird. Das Nämliche trifft auch schließlich im Falle $H = (1 + i)(2 \pm i)$ zu, wie eine Überlegung zeigt, die der in den Fällen $H = 2 \pm i$, $2(1 + i)$ angewandten (\Go{\Here-p-193}{S. 193}) vollständig entspricht, indem hier $G$ als teilerfremd zu $H$ nur einer der vier Zahlen $\pm 1$, $\pm i$ mod. $H$ kongruent sein kann.

So werden wir bei jedem der fraglichen Werte des $H$ in \FR{6-28}{(28)} auf eine Ungleichung
\FA{6-31}\[\Phi(X, 1) < 1 \tag{31}\]
geführt, worin $X$ jedesmal eine bestimmte ganze Zahl vorstellt, welche der Ungleichung
\[\left| X - \frac{G}{H} \right| < 1\]
und in der Folge der Ungleichung
\[|X| \leq \left| X - \frac{G}{H} \right| + \left| \frac{G}{H} \right| < 2\]
genügt, also jedenfalls mit einer der Zahlen $0$, $\varepsilon$, $\varepsilon(1 + i)$ zusammenfällt; eo ipso steht aber eine jede solche Ungleichung \FR{6-31}{(31)} im Widerspruch mit einer der als erfüllt angenommenen Beziehungen \FR{6-25}{(25)}, \FR{6-27}{(27)} und hiermit erweist sich die Unzulässigkeit der Annahme \FR{6-28}{(28)}, folgt also die Richtigkeit der auf \Go{\Here-p-194}{S. 194} ausgesprochenen Behauptung. ---

Es sei nun zweitens $E = ps - qr = 1 + i$. Wir bemerken zuvörderst, daß hier für $p$, $q$ und ebenso für $r$, $s$, je als Paare teilerfremder Zahlen, modulo $1 + i$ offenbar nur die Restensysteme 1,0; 0,1; 1,1 in Frage kommen und also mit Rücksicht auf
\[ps - qr \equiv 0 \pmod{1 + i}\]
notwendig
\[p \equiv r, \quad q \equiv s \pmod{1 + i},\]
somit
\[p + r \equiv 0, \quad q + s \equiv 0 \pmod{1 + i}\]
sein muß.

\Pg{197}Wir führen in diesem Falle wiederum neue Variabeln $X$, $Y$ gemäß den Transformationsgleichungen \FR{6-23}{(23)} ein, wobei die Punkte $(x, y) = (p, q)$, $(r, s)$ bzw. in die Punkte $(X, Y) = (1, 0)$, $(0, 1)$ übergehen. Einem Gitterpunkte in $X$, $Y$ entspricht dann stets ein Gitterpunkt in $x$, $y$; doch ist, wegen
\[X = \frac{sx - ry}{1 + i}, \quad y = \frac{-qx + py}{1 + i}\Sic{23},\]
das Umgekehrte hier nicht immer der Fall: \emph{den Gitterpunkten in $x$, $y$ werden diesmal nicht bloß Gitterpunkte in $X$, $Y$, sondern zum Teil auch Punkte $(X, Y)$ mit gebrochenen Koordinaten von der Form $X = U/(1 + i)$, $Y = V/(1 + i)$, worin $U$, $V$ ganze Zahlen sind, entsprechen;} dabei werden $U$, $V$ beide $\equiv 1 \pmod{1 + i}$ sein müssen, denn von den sonstigen Möglichkeiten kommt diejenige $U \equiv 0$, $V \equiv 0 \pmod{1 + i}$ für gebrochene $X$, $Y$ nicht in Betracht und die Eventualitäten $U \equiv 1$, $V \equiv 0 \pmod{1 + i}$ und $U \equiv 0$, $V \equiv 1 \pmod{1 + i}$ sind ebenfalls auszuschließen, da bei der ersteren derselben aus \FR{6-23}{(23)}
\[x \equiv \frac{p}{1 + i}, \quad y \equiv \frac{q}{1 + i} \pmod{1},\]
bei der anderen
\[x \equiv \frac{r}{1 + i}, \quad y \equiv \frac{s}{1 + i} \pmod{1}\]
folgen würde, also im ersteren Falle $p$, $q$, im zweiten $r$, $s$ den gemeinsamen Teiler $1 + i$ haben müßten, was beides sicher nicht der Fall ist. Umgekehrt entspricht jedem Wertepaare $X = U/(1 + i)$, $Y = V/(1 + i)$, worin $U$, $V$ beide ganzzahlig und $\equiv 1 \pmod{1 + i}$ sind, in
\[x = \frac{pU + rV}{1 + i}, \quad y = \frac{qU + sV}{1 + i}\]
ein ganzzahliges Wertepaar $x$, $y$, indem hierbei dem auf der vorigen Seite über $p$, $q$, $r$, $s$ Gesagten zufolge stets
\[\begin{aligned} pU + rV &\equiv p + r \equiv 0 \pmod{1 + i}, \\ qU + sV &\equiv q + s \equiv 0 \pmod{1 + i} \end{aligned}\]
sein wird. So zeigt es sich, daß wir, um das Gitter in $x$, $y$ zu erhalten, zu dem Gitter in $X$, $Y$ noch sämtliche Punkte $\left(X + \frac{1}{1 + i}, \; Y + \frac{1}{1 + i}\right)$ mit beliebigen ganzzahligen $X$, $Y$ hinzunehmen müssen.

Im Falle $E = 1 + i$ ist also, wenn wir den vorliegenden $M$-Körper wieder wie in \FR{6-24}{(24)} darstellen, einerseits
\FA{6-32}\[\Phi(1, 0) = 1, \quad \Phi(0, 1) = 1, \tag{32}\]
andererseits für jedes ganzzahlige, von $(0, 0)$ verschiedene Wertepaar $(G, H)$ \Pg{198}
\FA{6-33}\[\Phi(G, H) \geq 1 \tag{33}\]
und zudem für jedes beliebige ganzzahlige Wertepaar $(G, H)$
\FA{6-34}\[\Phi\left(G + \frac{1}{1 + i}, \quad H + \frac{1}{1 + i}\right) \geq 1. \tag{34}\]

\emph{Es lassen sich nunmehr die unendlich vielen Ungleichungen \FR{6-33}{(33)}, \FR{6-34}{(34)} mit Rücksicht auf das Bestehen der zwei Gleichungen \FR{6-32}{(32)} bereits durch die vier folgenden unter ihnen:}
\[\Phi\left(\frac{\varepsilon}{1 + i}, \quad \frac{1}{1 + i}\right) \geq 1, \qquad (\varepsilon = \pm 1, \; \pm i)\]
\emph{oder, was dasselbe ist, durch die vier Ungleichungen:}
\FA{6-35}\[\Phi(\varepsilon, 1) \geq \sqrt{2} \tag{35}\]
\emph{völlig ersetzen.}

In der Tat: Zunächst folgt aus den Ungleichungen \FR{6-35}{(35)} im Hinblick auf die Regeln \FR{6-12}{(12)} und \FR{6-14}{(14)}:
\[\Phi(\varepsilon(1 + i), 1) + \Phi(0, i) \geq \Phi(\varepsilon(1 + i), 1 + i) = \sqrt{2}\, \Phi(\varepsilon, 1) \geq 2,\]
also mit Rücksicht auf \FR{6-32}{(32)}:
\FA{6-36}\[\Phi(\varepsilon(1 + i), 1) \geq 1; \tag{36}\]
ganz entsprechend stellt sich
\FA{6-37}\[\Phi(\varepsilon, \; 1 + i) \geq 1 \tag{37}\]
heraus; aus den acht Ungleichungen \FR{6-36}{(36)}, \FR{6-37}{(37)}, den vier Ungleichungen \FR{6-35}{(35)} und den zwei Gleichungen \FR{6-32}{(32)} folgt aber zunächst schon, wie bei Untersuchung des Falles $E = 1$ dargetan wurde, die Gesamtheit der Ungleichungen \FR{6-33}{(33)}.

Was sodann noch die Ungleichungen \FR{6-34}{(34)} betrifft, so sei, entgegen unserer Behauptung, während \FR{6-32}{(32)} und \FR{6-35}{(35)} statthaben, für irgend zwei ganze Zahlen $G$, $H$
\FA{6-38}\[\Phi\left(G + \frac{1}{1 + i}, \; H + \frac{1}{1 + i}\right) < 1, \tag{38}\]
oder, indem
\FA{6-39}\[(1 + i)G + 1 = U, \quad (1 + i)H + 1 = V \tag{39}\]
gesetzt wird:
\FA{6-40}\[\Phi(U, V) < \sqrt{2}. \tag{40}\]
Wir können dabei ohne wesentliche Beschränkung $|U| \leq |V|$ annehmen; ferner dürfen wir voraussetzen, daß $U$ mit $V$ weder identisch noch assoziiert ist, indem im Gegenfalle aus \FR{6-40}{(40)} eine Ungleichung
\[\Phi(\varepsilon, 1) < \frac{\sqrt{2}}{|V|},\]
\Pg{199}im Widerspruch mit \FR{6-35}{(35)}, folgen würde. Es ist nunmehr notwendig $|V| \geq \sqrt{2}$ anzunehmen. Wir bestimmen jetzt eine Einheit $\varepsilon$ in $K(i)$ derart, daß in
\[\frac{U}{\varepsilon V} = \left|\frac{U}{\varepsilon V}\right| e^{i\omega}\]
sich
\[-\frac{\pi}{4} \leq \omega < \frac{\pi}{4}\]
erweist; alsdann wird wegen $U \neq 0$ gewiß
\FA{6-41}\[\left|1 - \frac{U}{\varepsilon V}\right| < 1 \tag{41}\]
sein (s. \Go{\Here-fig-72}{Fig. 72} \Go{\Here-p-206}{S. 206}). Hierauf stellen wir für den Funktionswert $\Phi(\varepsilon, 1)$ die Ungleichung
\[\begin{aligned} \Phi(\varepsilon, 1) &\leq \Phi\left(\varepsilon - \frac{U}{V}, \; 0\right) + \Phi\left(\frac{U}{V}, \; 1\right) \\ &= \left|\varepsilon - \frac{U}{V}\right| \Phi(1, 0) + \left|\frac{1}{|V|}\right| \Phi(U, V) \end{aligned}\]
her, woraus dann nach \FR{6-32}{(32)} und \FR{6-40}{(40)} weiter
\[\Phi(\varepsilon, 1) < \sqrt{2}\left(\frac{\left|\varepsilon - \frac{U}{V}\right|}{\sqrt{2}} + \frac{1}{|V|}\right)\]
folgt.

Hier wird nun der Klammerausdruck rechts mit Rücksicht auf \FR{6-41}{(41)} sicher dann $< 1$ sein, wenn $|V|^2 \geq 12$ ist (vgl. oben \FR{6-29}{(29)}, \FR{6-30}{(30)} und den anschließenden Text), und es folgt sodann
\[\Phi(\varepsilon, 1) < \sqrt{2},\]
im Widerspruch mit \FR{6-35}{(35)}. Ist dagegen $|V|^2 \leq 11$, so kann $V$, da es nach \FR{6-39}{(39)} nicht durch $1 + i$ teilbar ist, nur mit einem der Werte $2 \pm i$, $3$ identisch oder assoziiert sein und brauchen wir hiervon nur die Fälle $V = 2 \pm i$ und $V = 3$ selbst zu diskutieren, indem wir uns gegebenenfalls eine Multiplikation der Zahlen $U$, $V$ mit einer und derselben Einheit vorbehalten.

Im Falle $V = 3$ nun müßte $U = \varepsilon$ oder $= \varepsilon(2 \pm i)$ sein; dann wäre also
\[\left|\varepsilon - \frac{U}{V}\right| = \left|1 - \frac{1}{3}\right| = \frac{2}{3}\]
bzw.
\[\left|\varepsilon - \frac{U}{V}\right| = \left|1 - \frac{2 \pm i}{3}\right| = \frac{\sqrt{2}}{3}\]
\Pg{200}und in der Folge würde sich
\[\Phi(\varepsilon, 1) < \frac{2 + \sqrt{2}}{3} < \sqrt{2}\]
herausstellen.

In den Fällen $V = 2 \pm i$ dagegen wäre $U$ wegen $|U| \leq |V|$ notwendig entweder $= \varepsilon$ oder $= \pm \varepsilon i(2 \mp i)$, worin $\varepsilon$ irgend eine Einheit in $K(i)$ bedeutet; bei der ersteren Annahme würde
\[\left|\varepsilon - \frac{U}{V}\right| = \left|1 - \frac{1}{2 \pm i}\right| = \sqrt{\frac{2}{5}},\]
bei der zweiten
\[\left|\varepsilon - \frac{U}{V}\right| = \left|1 - \frac{1 \pm 2i}{2 \pm i}\right| = \sqrt{\frac{2}{5}}\]
und daher beidemal
\[\Phi(\varepsilon, 1) < \frac{2\sqrt{2}}{\sqrt{5}} < \sqrt{2}\]
folgen.

So würde also die Annahme \FR{6-40}{(40)} in jedem Falle zu einer Ungleichung
\[\Phi(\varepsilon, 1) < \sqrt{2}\]
führen; eine solche steht aber im Widerspruch mit der Ungleichung \FR{6-35}{(35)} und hiermit ist die Unzulässigkeit der Annahme \FR{6-40}{(40)}, also die Richtigkeit der auf \Go{\Here-p-198}{S. 198} ausgesprochenen Behauptung bewiesen.

\setcounter{footnote}{0}\PaperStart{74}{§ 5. Satz über zwei binäre lineare Formen mit komplexen Variabeln für den Zahlkörper K(i)}
\SecTitle{§~5.}{Satz über zwei binäre lineare Formen mit komplexen Variabeln für den Zahlkörper $K(i)$.}

Wir wollen nun zunächst die wesentlichste Anwendung der hier für den Fall $\vartheta = i$ gemachten Ausführungen entwickeln und erst in der Folge die abweichenden Umstände für den Fall $\vartheta = j$ in Betracht ziehen.

Es seien
\[\begin{aligned} \xi &= \alpha x + \beta y, \\ \eta &= \beta x + \gamma y\Sic{24} \end{aligned}\]
zwei lineare Formen in den \emph{komplexen} Variabeln $x$, $y$, mit beliebigen komplexen Koeffizienten $\alpha$, $\beta$, $\gamma$, $\delta$ und nicht verschwindender Determinante
\[\Delta = \alpha\delta - \beta\gamma.\]

In ihre reellen und imaginären Bestandteile zerlegt, seien \Pg{201}
\[\begin{aligned} x &= x_1 + ix_2, & y &= y_1 + iy_2, \\ \xi &= \xi_1 + i\xi_2, & \eta &= \eta_1 + i\eta_2. \end{aligned}\]
Wir betrachten den Bereich der sämtlichen Wertesysteme $(x, y)$, welche die beiden Ungleichungen
\FA{6-42}\[|\xi| \leq 1, \quad |\eta| \leq 1 \tag{42}\]
zugleich erfüllen; wir können diese zwei Bedingungen auch in die einzige folgende:
\FA{6-43}\[\varphi(x, y) = \max(|\xi|, |\eta|) \leq 1 \tag{43}\]
zusammenfassen und es ist leicht zu bestätigen, daß die hiermit eingeführte Funktion $\varphi(x, y)$ den Bedingungen \FR{6-9}{(9)}, \FR{6-10}{(10)}, \FR{6-12}{(12)}, \FR{6-14}{(14)} genügt und sonach \FR{6-43}{(43)}, d. i. \FR{6-42}{(42)}, einen konvexen Körper mit Mittelpunkt im Nullpunkt darstellt. Dieser Körper hat das Volumen
\[J = \left|\frac{d(x_1, x_2, y_1, y_2)}{d(\xi_1, \xi_2, \eta_1, \eta_2)}\right| \iiiint d\xi_1\, d\xi_2\, d\eta_1\, d\eta_2,\]
wobei das vierfache Integral über den Bereich
\[\xi_1^2 + \xi_2^2 \leq 1, \quad \eta_1^2 + \eta_2^2 \leq 1\]
zu erstrecken und also gleich $\pi^2$ ist; weiter haben wir, wenn die zu $x, y, \xi, \eta, \Delta$ konjugiert-komplexen Größen bzw. mit $x', y', \xi', \eta', \Delta'$ bezeichnet werden:
\[\frac{d(x_1, x_2, y_1, y_2)}{d(\xi_1, \xi_2, \eta_1, \eta_2)} = \frac{\frac{d(\xi, \eta, \xi', \eta')}{d(\xi_1, \xi_2, \eta_1, \eta_2)}}{\frac{d(x, y, x', y')}{d(x_1, x_2, y_1, y_2)}} \cdot \frac{1}{\frac{d(\xi, \eta, \xi', \eta')}{d(x, y, x', y')}}\]
und hieraus berechnet sich, indem der erste Quotient rechts offenbar $= 1$ ist, unmittelbar
\[\frac{d(x_1, x_2, y_1, y_2)}{d(\xi_1, \xi_2, \eta_1, \eta_2)} = \frac{1}{\Delta\Delta'} = \frac{1}{|\Delta|^2};\]
auf diese Weise ergibt sich
\[J = \frac{\pi^2}{|\Delta|^2}.\]
Denken wir uns nun den $M$-Körper, der durch entsprechende Dilatation des Körpers \FR{6-42}{(42)} vom Nullpunkte aus entsteht, gegeben durch die Ungleichungen
\[|\xi| \leq M, \quad |\eta| \leq M,\]
so ist das Volumen desselben
\FA{6-44}\[M^4 J = \frac{M^4\pi^2}{|\Delta|^2}, \tag{44}\]
\Pg{202}und da nach dem Satze \Go{\Here-th-t-LX}{LX} und dem bei \FR{6-7}{(7)} gemachten Zusatze dieses Volumen im vorliegenden Falle notwendig $< 16$ sein muß, so folgt:
\[\frac{M^4\pi^2}{|\Delta|^2} < 16,\]
also:
\FA{6-45}\[M < \frac{2}{\sqrt{\pi}}\sqrt{|\Delta|}. \tag{45}\]
Beachten wir dabei die Bedeutung von $M$, so ist mit \FR{6-45}{(45)} der folgende Satz gewonnen:

\AtKey{\Here-th-t-LXI}LXI. \emph{Zu zwei linearen Formen $\xi, \eta$ in zwei komplexen Variabeln mit beliebigen komplexen Koeffizienten und nicht verschwindender Determinante $\Delta$ lassen sich für die Variabeln immer zwei ganze Zahlen des Körpers von $i$, die nicht beide verschwinden, derart angeben, daß für diese Zahlen}
\FA{6-46}\[|\xi| < \frac{2}{\sqrt{\pi}}\sqrt{|\Delta|}, \quad |\eta| < \frac{2}{\sqrt{\pi}}\sqrt{|\Delta|} \tag{46}\]
\emph{wird.}

\setcounter{footnote}{0}\PaperStart{75}{§ 6. Genaue Bestimmung des Minimums von zwei binären linearen Formen mit komplexen Variabeln im Falle von K(i)}
\SecTitle{§~6.}{Genaue Bestimmung des Minimums von zwei binären linearen Formen mit komplexen Variabeln im Falle von $K(i)$.}

Die Ungleichheitszeichen in \FR{6-46}{(46)} beweisen, daß der kleinste unter den Werten, welche von der Funktion $\max(|\xi|, |\eta|)$ für ganzzahlige im Körper $K(i)$ gelegene, von $0, 0$ verschiedene $x, y$ angenommen werden, wohl stets $< \frac{2}{\sqrt{\pi}}\sqrt{|\Delta|}$ ist, aber diese obere Schranke niemals erreicht. Wir stellen uns nunmehr die Aufgabe, für dieses Minimum $M$ von $\max(|\xi|, |\eta|)$ die präzise, nur von $\Delta$ abhängige obere Grenze aufzufinden, d. h. den größtmöglichen Wert von $\frac{M}{\sqrt{|\Delta|}}$ bei beliebig variierenden Koeffizienten $\alpha, \beta, \gamma, \delta$ zu ermitteln, natürlich zugleich auch die Existenz eines solchen größten Wertes darzutun.

Multiplizieren wir alle Koeffizienten in $\xi, \eta$ mit einer willkürlichen positiven Konstante $t$, wodurch gleichzeitig $M$ in $M^* = tM$, $\Delta$ in $\Delta^* = t^2\Delta$ übergeht, dann bleibt offenbar $\frac{M^*}{\sqrt{|\Delta^*|}} = \frac{M}{\sqrt{|\Delta|}}$; indem wir nun $t = 1/M$ annehmen und zugleich für $t\alpha, t\beta, t\gamma, t\delta$ wieder bzw. $\alpha, \beta, \gamma, \delta$, für $\Delta^*$ wieder $\Delta$ schreiben, sehen wir, daß unsere Aufgabe darauf zurückgeht, \emph{das Maximum von $1/|\Delta|$ oder das Minimum von $|\Delta|$ bei beliebig variierenden $\alpha, \beta, \gamma, \delta$ zu bestimmen, während gleichzeitig vorgeschrieben wird, daß der Körper \FR{6-42}{(42)} außer dem Nullpunkte keinen weiteren Gitterpunkt in seinem Inneren, wohl aber} \Pg{203}\emph{Gitterpunkte auf der Begrenzung enthält.} Beachten wir noch die Beziehung \FR{6-44}{(44)}, so können wir das nämliche Problem noch dahin formulieren, \emph{unter Festhaltung des Gitters in $x, y$ sei das Volumen des Eichkörpers \FR{6-42}{(42)} zu einem Maximum zu machen, während dieser Körper ein $M$-Körper bleiben soll.}

Es ist nun zunächst leicht einzusehen, daß \emph{die Begrenzung eines derartigen maximalen $M$-Körpers \FR{6-42}{(42)} sowohl Gitterpunkte enthalten muß, bei denen $|\xi| = 1$, $|\eta| < 1$ ist, wie auch solche, bei denen $|\xi| < 1$, $|\eta| = 1$ ist.} Enthielte nämlich die Begrenzung eines solchen Körpers keinen Gitterpunkt, wofür $|\xi| < 1$, $|\eta| = 1$ wäre, befänden sich also alle Gitterpunkte, die auf der Begrenzung des Körpers liegen, speziell auf der Fläche $|\xi| = 1$, so würde der Bereich
\FA{6-47}\[|\xi| \leq 1, \quad |\eta| \leq t \tag{47}\]
auch noch für Werte des $t$, die $> 1$ sind, bis zu einer gewissen Grenze hin einen $M$-Körper vorstellen; das Volumen dieses sich mit $t$ kontinuierlich ändernden $M$-Körpers \FR{6-47}{(47)} würde aber gegenüber dem Volumen des $M$-Körpers \FR{6-42}{(42)} beständig mit $t$ zunehmen und danach der Körper \FR{6-42}{(42)} noch kein maximaler $M$-Körper sein. Ganz entsprechend zeigt man, daß ein maximaler $M$-Körper \FR{6-42}{(42)} auch Gitterpunkte aufweisen muß, für die $|\xi| = 1$, $|\eta| < 1$ ist. Ein maximaler $M$-Körper der gesuchten Art wird darnach jedenfalls ein vierfacher $M$-Körper sein müssen.

Wir setzen nunmehr voraus, daß auf der Oberfläche des $M$-Körpers \FR{6-42}{(42)} zwei Gitterpunkte $(x, y) = (p, q)$, $(r, s)$ vorhanden seien, für deren ersteren
\FA{6-48}\[|\xi| = 1, \quad |\eta| < 1 \tag{48}\]
und für deren letzteren
\FA{6-49}\[|\xi| < 1, \quad |\eta| = 1 \tag{49}\]
ist. Durch die Transformation
\FA{6-50}\[\begin{aligned} x &= pX + rY, \\ y &= qX + sY \end{aligned} \tag{50}\]
mögen die Formen $\xi, \eta$ bzw. in Ausdrücke
\FA{6-51}\[\begin{aligned} \Xi &= \lambda(X + \varrho Y), \\ \Eta &= \mu(\sigma X + Y) \end{aligned} \tag{51}\]
übergehen und wird sodann der Körper \FR{6-42}{(42)} in den Koordinaten $X, Y$ durch die Ungleichungen
\FA{6-52}\[|\Xi| \leq 1, \quad |\Eta| \leq 1 \tag{52}\]
definiert, während die genannten zwei Gitterpunkte auf der Oberfläche desselben die Bestimmungsstücke $X = 1$, $Y = 0$ bzw. $X = 0$, $Y = 1$ \Pg{204}erhalten. Für diese zwei Punkte gelten dann gemäß \FR{6-48}{(48)}, \FR{6-49}{(49)} die Relationen
\[|\Xi| = 1, \quad |\Eta| < 1\]
bzw.
\[|\Xi| < 1, \quad |\Eta| = 1\]
und aus diesen Relationen ergeben sich unmittelbar für die Koeffizienten in \FR{6-51}{(51)} die Bedingungen:
\FA{6-53}\[|\lambda| = 1, \quad |\mu| = 1, \quad |\varrho| < 1, \quad |\sigma| < 1. \tag{53}\]

Die Determinante $ps - qr$ für die besagten zwei Gitterpunkte könnte nun nach \Go{\Here-73}{§ 4} nur einen der Werte $\varepsilon$, $\varepsilon(1 + i)$, $2\varepsilon$ haben, unter $\varepsilon$ eine der Einheiten $\pm 1$, $\pm i$ verstanden. Die Werte $2\varepsilon$ kommen hierbei jedoch nicht in Betracht; denn aus $ps - qr = 2\varepsilon$ würde hier, nach den Ausführungen in \Go{\Here-73}{§ 4} bei Gleich. \FR{6-22}{(22)}, folgen, daß auf der Fläche $|X| + |Y| = 1$ noch ein Gitterpunkt $(x = r^*, y = s^*)$ existiert, welcher mit dem Punkte $(p, q)$ eine Determinante $= \varepsilon$ liefert und für welchen daher $|Y| = \frac{1}{2}$, hernach $|X| = \frac{1}{2}$, also $|\Xi| < 1$, $|\Eta| < 1$ wird, was der Bedeutung von \FR{6-52}{(52)} als $M$-Körper widersprechen würde. Darnach kann gegenwärtig $ps - qr$ nur mit einem der Werte $\varepsilon$, $\varepsilon(1 + i)$ zusammenfallen und wir dürfen, indem wir uns $r, s$ bzw. durch $r/\varepsilon$, $s/\varepsilon$ ersetzt denken, direkt $ps - qr = 1$ bzw. $= 1 + i$ annehmen; diese zwei Fälle werden wir nun nacheinander zu untersuchen haben.

Es sei zunächst $ps - qr = 1$. Durch Bildung der Determinante von \FR{6-51}{(51)} erhalten wir
\[\lambda\mu(1 - \varrho\sigma) = \Delta(ps - qr),\]
also im vorliegenden Falle, unter Berücksichtigung von \FR{6-53}{(53)},
\FA{6-54}\[|\Delta| = |1 - \varrho\sigma|. \tag{54}\]

Unsere Aufgabe läßt sich nunmehr dahin formulieren, \emph{die komplexen Größen $\varrho, \sigma$ mit Beträgen $< 1$ seien so zu bestimmen, daß $|1 - \varrho\sigma|$ zu einem Minimum wird, während gleichzeitig der Körper}
\FA{6-55}\[|X + \varrho Y| \leq 1, \quad |\sigma X + Y| \leq 1 \tag{55}\]
\emph{im Inneren außer dem Nullpunkte keinen weiteren Gitterpunkt enthält.}

Diese letztere Bedingung ist nun nach \Go{\Here-73}{§ 4} (\Go{\Here-p-194}{S. 194}) hier völlig dadurch zu charakterisieren, daß die 12 Ungleichungen
\FA{6-56}\[\max\left(|\varepsilon + \varrho|, \left|\sigma + \frac{1}{\varepsilon}\right|\right) \geq 1, \tag{56}\]
\FA{6-57}\[\max\left(|\varepsilon + \varrho(1 + i)|, \left|\sigma + \frac{1 + i}{\varepsilon}\right|\right) \geq 1, \tag{57}\]
\Pg{205}
\FA{6-58}\[\begin{gathered}\max\left(|\varepsilon(1+i)+\varrho|,\ \left|\sigma(1+i)+\frac{1}{\varepsilon}\right|\right)\geq 1,\\ (\varepsilon=\pm 1,\ \pm i)\end{gathered}\tag{58}\]
erfüllt sind. Hierbei können wir noch, --- indem wir uns nötigenfalls $Y$ und gleichzeitig damit auch $y$ in geeignete der dazu assoziierten Größen verändert denken, --- von vornherein annehmen, daß
\[\varrho=\varrho_1\pm i\varrho_2,\quad \varrho_1\geq\varrho_2\geq 0\]
(mit reellen $\varrho_1$, $\varrho_2$) ist, und da überdies eine eventuelle Vertauschung von $i$ mit $-i$ den Betrag von $1-\varrho\sigma$ und die Gesamtheit der Bedingungsungleichungen \FR{6-56}{(56)}, \FR{6-57}{(57)}, \FR{6-58}{(58)} nicht ändern würde, so können wir weiter noch die Annahme
\[\varrho=\varrho_1-i\varrho_2,\quad \varrho_1\geq\varrho_2\geq 0\]
machen. Schließlich wollen wir noch von dem Werte $\varrho=0$, welcher bei beliebigem $\sigma$ die Ungleichungen \FR{6-56}{(56)}, \FR{6-57}{(57)}, \FR{6-58}{(58)} ohne weiteres immer erfüllt und $|\Delta|=1$ liefert, vorerst absehen, und zwar mit Rücksicht auf den Umstand, den wir schon hier vorweg erwähnen, daß das gesuchte Minimum von $|\Delta|$ sich $<1$ erweisen wird.

Wir haben nun die Aufgabe, die Ungleichungen \FR{6-56}{(56)}, \FR{6-57}{(57)}, \FR{6-58}{(58)} übersichtlich weiter zu verarbeiten; diese Aufgabe ist keineswegs mühelos, läßt sich aber doch in durchaus befriedigender Weise durchführen, indem die bekannte geometrische Darstellung der komplexen Größen in der Ebene herangezogen wird, wobei unter Zugrundelegung rechtwinkliger Koordinaten $a$, $b$ ein Punkt $(a, b)$ als Repräsentant der komplexen Zahl $a+bi$ gilt. Zunächst werden dann die Bedingung $|\varrho|<1$ und die über $\varrho$ gemachte Annahme
\FA{6-59}\[\varrho=\varrho_1-i\varrho_2\neq 0,\quad \varrho_1\geq\varrho_2\geq 0\tag{59}\]
damit gleichbedeutend, daß der der Zahl $\varrho$ entsprechende Punkt oder, wie wir kurz sagen wollen, der Punkt $\varrho$ sich (\Go{\Here-fig-71}{Fig. 71}) nur in dem letzten Oktanten $AOB$ des um den Nullpunkt $O$ als Mittelpunkt mit dem Radius 1 beschriebenen Kreises, und zwar mit Ausschluß des Bogens $BA$ und des Nullpunktes $O$, bewegen kann.
\Figs{\Fig{71}{Ein Kreis um den Nullpunkt $O$ mit waagerechter und senkrechter Achse, dem Punkt $A$ (bezeichnet mit $1$) rechts auf der waagerechten Achse, dem Punkt $B$ rechts unten auf dem Kreis und den stark gezogenen Radien $OA$ und $OB$.}}

Es ist alsdann weiter festzustellen, in welchem Bereiche die Größe $\sigma$ je nach dem Orte des $\varrho$ verweilen darf, damit die Ungleichungen \FR{6-56}{(56)}, \FR{6-57}{(57)}, \FR{6-58}{(58)} sämtlich \Pg{206}erfüllt sind. Diese letzteren Ungleichungen lassen sich nun folgendermaßen aussprechen: so oft für irgend welches der Wertepaare
\[(X, Y)=(\varepsilon, 1),\ (\varepsilon, 1+i),\ (\varepsilon(1+i), 1)\]
sich $|X+\varrho Y|<1$ herausstellt, soll für dieses selbe Wertepaar $(X, Y)$ gleichzeitig $|\sigma X+Y|\geq 1$ gelten. Der Vordersatz in dieser Bedingung kommt also jedesmal auf das Bestehen einer der zwölf Ungleichungen
\FA{6-60}\[|\varepsilon+\varrho|<1,\tag{60}\]
\FA{6-61}\[\left|\frac{\varepsilon}{1+i}+\varrho\right|<\frac{1}{\sqrt{2}},\tag{61}\]
\FA{6-62}\[|\varepsilon(1+i)+\varrho|<1\tag{62}\]
hinaus und bedeutet sonach, daß der Punkt $\varrho$ im Inneren eines der Kreise: um $-\varepsilon$ als Zentrum vom Radius 1, um $-\varepsilon/(1+i)$ als Zentrum vom Radius $1/\sqrt{2}$, um $-\varepsilon(1+i)$ als Zentrum vom Radius 1, sich befindet.

Von den vier unter \FR{6-60}{(60)} fallenden Ungleichungen sind nun diejenigen
\[|1+\varrho|<1,\qquad |-i+\varrho|<1\]
hier von vornherein ausgeschlossen, da sie der Größe $\varrho$ solche Bereiche zuweisen, welche mit dem Bereiche $AOB$, in dem sich $\varrho$ nach der Voraussetzung \FR{6-59}{(59)} befinden soll, keinen Punkt gemein haben (\Go{\Here-fig-72}{Fig. 72}). Was ferner die Ungleichung
\FA{6-63}\[|-1+\varrho|<1\tag{63}\]
betrifft, so läßt dieselbe für $\varrho$ offenbar den Bereich $AOB$ (von $O$ abgesehen) vollständig in Geltung; gleichzeitig mit \FR{6-63}{(63)} soll nun nach \FR{6-56}{(56)}
\FA{6-64}\[|\sigma-1|\geq 1\tag{64}\]
sein, also $\sigma$ außerhalb oder auf der Peripherie des Kreises um 1 vom Radius 1 und folglich in dem nicht innerhalb dieses Kreises befindlichen Teile $NON'PN$ des Einheitskreises, mit Ausschluß des Bogens $N'PN$, liegen (\Go{\Here-fig-72}{Fig. 72}). Endlich ist die Ungleichung
\[|i+\varrho|<1\]
dann erfüllt, wenn $\varrho$ dem Bereiche $OBC$ angehört, den der Kreis um $-i$ vom Radius 1 mit dem Oktanten $AOB$ gemein hat, wobei noch die Bogen $CO$, $BC$ auszuschließen sind; fällt $\varrho$ in diesen Bereich, dann wird gleichzeitig $\sigma$ vermöge
\FA{6-65}\[|\sigma-i|\geq 1\tag{65}\]
\Pg{207}auf denjenigen Teil $TOSRT$ des Einheitskreises, mit Ausschluß des Bogens $SRT$, verwiesen, welcher nicht innerhalb des Kreises um $i$ vom Radius 1 liegt (\Go{\Here-fig-72}{Fig. 72}).
\Figs{\Fig{72}{Der Einheitskreis um $O$ mit den Punkten $1$ ($A$) rechts, dann gegen den Uhrzeigersinn $T$, $N'$, $i$, $S$, $-1$ ($P$), $-i$ ($R$), $N$, $B$ und $C$. Der Oktant $AOB$ und der Bogen $OC$ in ihm sind stark gezogen. Kreisbogen durch $O$ gehen, teils ausgezogen, teils punktiert, zum Rande: $NON'$ und $SO$ sind ausgezogen, $OT$ und drei weitere Bogen punktiert. Der Kreis ist von $N'$ über $i$, $-1$, $-i$ bis $N$ und von $B$ bis $A$ innen schraffiert, ebenso der Bogen $OC$ an seiner unteren Seite; von $A$ über $T$ bis $N'$ und von $N$ bis $B$ ist der Kreis punktiert.}}

Von den vier Ungleichungen \FR{6-61}{(61)} (\Go{\Here-fig-73}{Fig. 73}) können wiederum zwei, nämlich
\[\left|\frac{1-i}{2}+\varrho\right|<\frac{1}{\sqrt{2}},\qquad \left|\frac{1+i}{2}+\varrho\right|<\frac{1}{\sqrt{2}},\]
bei der schon vorausgesetzten Lage des $\varrho$ überhaupt nicht statthaben. Dagegen trifft die Ungleichung
\[\left|\frac{-1+i}{2}+\varrho\right|<\frac{1}{\sqrt{2}}\]
im ganzen Bereiche $AOB$ der Größe $\varrho$ (von $O$ und $A$ abgesehen) zu und muß sich daher $\sigma$ gleichzeitig immer der Bedingung
\FA{6-66}\[|\sigma-(1+i)|\geq 1\tag{66}\]
unterwerfen, also notwendig in demjenigen Teile $AD'QPRBA$ des Einheitskreises, mit Ausschluß des Bogens $QPRBA$, verweilen, welcher nicht innerhalb des Kreises um $1+i$ vom Radius 1 liegt. Im Falle des Bestehens von
\[\left|\frac{-1-i}{2}+\varrho\right|<\frac{1}{\sqrt{2}}\]
schließlich wird $\varrho$ auf das Segment $ODAO$, das dem Einheitskreise und dem Kreise um $\frac{1+i}{2}$ vom Radius $\frac{1}{\sqrt{2}}$ gemeinsam ist, mit Ausschluß des Bogens $ODA$, verwiesen und alsdann muß $\sigma$ wegen
\FA{6-67}\[|\sigma-(1-i)|\geq 1\tag{67}\]
in dem Teile $RDAQPR$ des Einheitskreises, welcher nicht innerhalb des Kreises um $1-i$ vom Radius 1 liegt, mit Ausschluß des Bogens $AQPR$, verweilen.
\Figs{\Fig{73}{Der Einheitskreis um $O$ mit den Punkten $1$ ($A$) rechts, $i$ ($Q$) oben, $-1$ ($P$) links, $-i$ ($R$) unten und $B$ rechts unten; er ist von $A$ bis $Q$ punktiert, sonst innen schraffiert. Der Oktant $AOB$ und in ihm der Bogen $ODA$ sind stark gezogen, der Bogen ist an der oberen Seite schraffiert. Zwei dünne Bogen gehen von $A$ über $D'$ nach $Q$ und von $A$ über $D$ nach $R$, dazu punktierte Kreisbogen durch $O$ nach $A$, $Q$, $P$ und $R$. Kleine Kreuze bezeichnen die Mittelpunkte $\frac{1+i}{2}$, $\frac{-1+i}{2}$, $\frac{-1-i}{2}$, $\frac{1-i}{2}$, kleine Kreise außerhalb die Punkte $1+i$ und $1-i$.}%
\Fig{74}{Der Einheitskreis um $O$ mit den Punkten $1$ ($A$) rechts, $i$ ($Q$) oben, $-1$ ($P$) links, $-i$ ($R$) unten und $B$ rechts unten; er ist von $A$ bis $Q$ punktiert, sonst innen schraffiert. Der Oktant $AOB$ und in ihm der Bogen $ADE$, der auf der Seite $OB$ in $E$ endet, sind stark gezogen, der Bogen ist an der unteren Seite schraffiert. Ein dünner Bogen geht von $A$ über $D$ und $O$ nach $Q$; punktierte Kreisbogen verbinden $A$ mit $Q$, $Q$ mit $P$, $P$ mit $R$ und $R$ mit $E$. Ein kleines Kreuz bezeichnet den Mittelpunkt $\frac{1+i}{2}$, und außerhalb liegen die Punkte $1+i$, $-1+i$, $-1-i$, $1-i$.}}

\Pg{208}Von den vier Ungleichungen \FR{6-62}{(62)} endlich (\Go{\Here-fig-74}{Fig. 74}) können drei, und zwar
\[|-1-i+\varrho|<1,\quad |1-i+\varrho|<1,\quad |1+i+\varrho|<1,\]
bei der für $\varrho$ vorausgesetzten Lage überhaupt nicht statthaben; durch die übrige Ungleichung jedoch,
\[|-1+i+\varrho|<1,\]
wird der Bereich des $\varrho$ auf die Figur $ADEBA$, die dem Oktanten $AOB$ und dem Kreise um $1-i$ vom Radius 1 gemeinsam ist, mit Ausschluß der Bogen $ADE$, $BA$ eingeschränkt, $\sigma$ dagegen gleichzeitig infolge
\FA{6-68}\[|(1+i)\sigma-i|\geq 1\ \text{ oder }\ \left|\sigma-\frac{1+i}{2}\right|\geq\frac{1}{\sqrt{2}}\tag{68}\]
auf denjenigen Teil $ADOQPRBA$ des Einheitskreises verwiesen, der sich nicht innerhalb des Kreises um $\frac{1+i}{2}$ vom Radius $\frac{1}{\sqrt{2}}$ befindet, mit Ausschluß des Bogens $QPRBA$.
\Figs{\Fig{75}{Der Einheitskreis um $O$ mit den Punkten $1$ ($A$) rechts, dann gegen den Uhrzeigersinn $T$, $K$, $i$ ($Q$), $S$, $-1$ ($P$), $-i$ ($R$), $N$, $B$ und $C$. Der stark gezogene Oktant $AOB$ ist durch Bogen, die sich in $F$ und $G$ schneiden, in die Gebiete I, II, III, IV, V geteilt; bei ihm stehen auch die Punkte $D$, $E$ und $\frac{1}{2}$. Links im Kreise liegen, durch dünne Bogen über $V$ und $W$ begrenzt, die Gebiete (I II III) und (III) oben, (I II III IV V) in der Mitte und (I IV) unten. Rechts außerhalb gehen gestrichelte Strahlen mit Pfeilen von $K$ über $1+i$ nach $K_\infty$, von $A$ über $H$ nach $H_\infty$, von $T$ über $H$ und $J$ nach $T_\infty$ und von $A$ nach $A_\infty$; sie begrenzen mit dem Kreis und einem gestrichelten Bogen $AJ$ die Gebiete I*, II*, III*, IV*, V*. Eine senkrechte, meist punktierte Gerade läuft von $Y_\infty$ oben über $W^*$, $\frac{1+i}{2}$ und $V^*$ nach $Y'_\infty$ unten, und ein punktierter Bogen geht von $C$ über $1-i$ und $V^*$ nach $-2i$.}}

Der Oktant $AOB$ erscheint jetzt durch die drei ihn durchsetzenden unter den hier für $\varrho$ in Frage gekommenen Kreisen in sieben \Pg{209}Partien geteilt (\Go{\Here-fig-75}{Fig. 75}), die wir zu fünf Partien in folgender Weise zusammenfassen wollen:
\[\begin{aligned} \text{I: } & AGCA, \\ \text{II: } & AFGA, \\ \text{III: } & AOFA, \\ \text{IV: } & DOED \text{ und } DEBCGD, \\ \text{V: } & DFOD \text{ und } DGFD. \end{aligned}\]

Dabei sind von jedem dieser 5 resp. 7 Bereiche, wie aus der soeben durchgeführten Betrachtung zu entnehmen ist, die jeweils nach dem Bereiche hin konkaven Teile der begrenzenden Kreisbogen, wie auch der zur Begrenzung eventuell gehörende Nullpunkt $O$ auszuschließen, die sonstigen Teile der Begrenzung des Bereiches sind dagegen jedesmal zum Bereiche mitzuzählen. Indem wir uns nun $\varrho$ jeweils in einem der fünf Bereiche bewegt denken, können wir aus der obigen Betrachtung und den zugehörigen \Go{\Here-fig-72}{Figuren 72}, \Go{\Here-fig-73}{73}, \Go{\Here-fig-74}{74} genau entnehmen, in welchem zugehörigen Bereiche sich jedesmal die Größe $\sigma$ gleichzeitig bewegen darf. Wir finden alsdann, daß $\sigma$ \emph{stets} jenseits --- das soll hier heißen: nicht auf der konkaven Seite --- der Kreisbogen $NOV$ und $VQ$ liegen muß und zu gleicher Zeit überdies in den Fällen IV, V des $\varrho$ jenseits des Bogens $OS$, in den Fällen II, III, V des $\varrho$ jenseits des Bogens $RW$, schließlich in den Fällen I, II des $\varrho$ und im Falle einer gewissen besonderen Lage des $\varrho$ in IV oder V jenseits des Bogens $OQ$ liegen muß. Hierbei ist noch zu bemerken, daß die letzte der für $\sigma$ aufgezählten Bedingungen, soweit sie sich auf den Fall jener besonderen Lage des $\varrho$ in IV oder V bezieht, bereits durch die zweite der Bedingungen, (daß nämlich $\sigma$ in den Fällen IV, V des $\varrho$ jenseits $OS$ liege), erledigt ist, indem der Bogen $OS$ jedenfalls jenseits des Bogens $OQ$ liegt. Hiermit erscheint der Gesamtbereich $OVQSPRNWO$, in dem sich $\sigma$ auf diese Weise überhaupt bewegen kann, in vier Partien, und zwar
\FA{6-69}\[OVQO, \quad OQSO, \quad OSPRWO, \quad WRNW \tag{69}\]
zerlegt und es verträgt sich dabei, wie wir sehen, eine Lage des $\sigma$ in der ersten dieser Partien mit dem Bereiche III des $\varrho$, in der zweiten mit den Bereichen I, II, III des $\varrho$, in der dritten mit den Bereichen I, II, III, IV, V des $\varrho$, in der vierten mit den Bereichen I, IV des $\varrho$. Die hier auf $\varrho$ bezüglichen Nummern sind in \Go{\Here-fig-75}{Fig. 75} in die einzelnen Bereiche \FR{6-69}{(69)} des $\sigma$ entsprechend eingetragen.

Um nun jene Wertekombinationen $\varrho$, $\sigma$ zu ermitteln, welche ein Minimum von $|1 - \varrho\sigma|$ unter den hier gegebenen Umständen bewirken, denken wir uns gegenwärtig $\varrho$ mit seinem Werte in einem beliebigen Punkte eines der für diese Größe in Frage kommenden Bereiche festgehalten und suchen $\sigma$ so zu variieren, daß für das \Pg{210}festgehaltene $\varrho$ und das zu findende $\sigma$ der Wert von $|1 - \varrho\sigma|$, also auch derjenige von $\left|\frac{1}{\varrho} - \sigma\right|$, möglichst klein wird. Wir beachten dabei, daß diese letztere Größe die Distanz des Punktes $\sigma$ vom Punkte $1/\varrho$ bedeutet und stellen mit Rücksicht darauf nun auch für die Größe $1/\varrho$ diejenigen Bereiche fest, welche den Bereichen I, II, III, IV, V des $\varrho$ bzw. entsprechen. Dabei können wir von einem Punkte $\varrho$ zum zugehörigen Punkte $1/\varrho$ durch Spiegelung am Einheitskreise und daran anzuschließende Spiegelung an der reellen Achse übergehen; es geht alsdann der Einheitskreis in sich selbst über, der Radius $AO$ in den außerhalb des Einheitskreises gelegenen positiven Teil $AA_\infty$ der Achse der reellen Zahlen, der Radius $BO$ in den außerhalb des Einheitskreises im positiven Quadranten verlaufenden Teil $KK_\infty$ der Halbierungslinie des genannten Quadranten, der im vierten Quadranten befindliche Bogen $AGDO$ des durch die Punkte $i$, $1$, $0$ gelegten Kreises in den im ersten Quadranten verlaufenden Teil $AH_\infty$ der Geraden, welche durch die Punkte $-i$, $1$ geht, der Kreisbogen $CGFO$, der im Nullpunkte die Achse der reellen Zahlen berührt und rückwärts fortgesetzt durch $-2i$ läuft, in den zur Achse der reellen Zahlen parallelen, von $\frac{1}{2}i$ herkommenden Strahl $TT_\infty$, endlich der Kreisbogen $AF$, welcher die Achse der reellen Zahlen in $1$ berührt und fortgesetzt durch $-i$ läuft, in einen Kreisbogen $AJ$, welcher ebenfalls in $1$ die Achse der reellen Zahlen berührt und fortgesetzt durch $i$ läuft, also dem Kreise um $1 + i$ vom Radius $1$ angehört. Auf diese Weise entsprechen den fünf im letzten Oktanten des Einheitskreises gelegenen Bereichen I, II, III, IV, V für $\varrho$ bzw. die fünf außerhalb des Einheitskreises im ersten Oktanten der \Example{29}Größenebene verlaufenden Bereiche $AHTA$, $AJHA$, $T_\infty JAA_\infty$, $K_\infty KTHH_\infty$, $H_\infty HJT_\infty$ für $1/\varrho$, die bzw. mit I*, II*, III*, IV*, V* bezeichnet seien.

Der Wert von $1/\varrho$ werde nun irgendwie in einem der letzteren Bereiche festgehalten; wie wir alsdann auch in dem zugehörigen, damit verträglichen Bereiche für $\sigma$ den Punkt $\sigma$ wählen mögen, immer können wir durch Verschiebung dieses Punktes in der Richtung auf den Punkt $1/\varrho$ zu die Größe $\left|\frac{1}{\varrho} - \sigma\right|$ beständig verkleinern, bis schließlich $\sigma$ auf einen innerhalb des Einheitskreises gelegenen Begrenzungspunkt des betreffenden Bereiches fällt. Es geht dieses daraus hervor, daß die zwei Tangenten am Einheitskreis in $Q$ und $N$ den Bereich I*, jene in $Q$ und $R$ die Bereiche II* und III*, in $S$ und $N$ den Bereich IV*, endlich die Tangenten in $S$ und $R$ den Bereich V* zwischen sich fassen. Wir können uns daher darauf beschränken, $\sigma$ bloß auf den Grenzbogen der jeweils ihm zukommenden Bereiche sich bewegen zu lassen und haben also nur noch auf diesen Bogen \Pg{211}jedesmal Punkte mit einem Minimum des Abstandes vom Punkte $1/\varrho$ zu suchen.

Nehmen wir $\sigma$ zunächst \emph{im Inneren} irgend eines der hierfür nun in Betracht kommenden Kreisbogen
\FA{6-70}\[OV, \; VQ, \; OQ, \; OS, \; WO, \; RW, \; NW \tag{70}\]
beliebig an und es werde der Mittelpunkt des Kreises, dem der betreffende Kreisbogen angehört, durch die Größe $\sigma_0$ repräsentiert; denken wir uns ferner um den Punkt $1/\varrho$ als Mittelpunkt einen Kreis durch den angenommenen Punkt $\sigma$ geschlagen. Die zwei Kreise, um $\sigma_0$ vom Radius $|\sigma - \sigma_0|$ und um $1/\varrho$ vom Radius $\left|\sigma - \frac{1}{\varrho}\right|$, werden sich im Punkte $\sigma$ entweder schneiden oder berühren; darunter kann die Berührung, wie \Go{\Here-fig-75}{Fig. 75} auf den ersten Blick zeigt, nie eine äußere sein. Im Falle des Schneidens kann man nun durch Fortbewegung des $\sigma$ von der für dasselbe angenommenen Stelle aus längs des betreffenden Kreisbogens in einem bestimmten Sinne (\Go{\Here-fig-76}{Fig. 76}a) den Abstand $\left|\frac{1}{\varrho} - \sigma\right|$ stets verringern. Im Falle der Berührung dagegen überzeugt man sich zunächst, daß dabei der Kreis um $\sigma_0$ vom Radius $|\sigma - \sigma_0|$ notwendig im Inneren des Kreises um $1/\varrho$ vom Radius $\left|\sigma - \frac{1}{\varrho}\right|$ liegen muß, und zwar deshalb, weil die zu den Kreisbogen \FR{6-70}{(70)} bzw. gehörigen Kreissektoren mit dem Gesamtbereiche des $1/\varrho$ außer dem Punkte $\frac{1}{\varrho} = 1$, welcher aber für $1/\varrho$ überhaupt nicht in Frage kommt, und dem Punkte $\frac{1}{\varrho} = 1 + i$, welcher jedoch außerhalb III* liegt, keinen sonstigen Punkt gemein haben; daraus folgt, daß in diesem zweiten Falle der Abstand $\left|\frac{1}{\varrho} - \sigma\right|$ durch Fortbewegung von $\sigma$ auf dessen betreffendem Kreisbogen, sowohl im einen, wie im anderen Sinne, jedesmal verkleinert wird (\Go{\Here-fig-76}{Fig. 76}b). Demnach kann ein Minimum von $\left|\frac{1}{\varrho} - \sigma\right|$, also auch von $|1 - \varrho\sigma|$, nicht statthaben, wenn $\sigma$ im Inneren eines der Kreisbogen \FR{6-70}{(70)} liegt, und \emph{kann daher dieses Minimum nur eintreten, während $\sigma$ in einem der Endpunkte $O$, $V$, $W$ liegt, eventuell kann eine untere Grenze der in Frage kommenden Werte von $|1 - \varrho\sigma|$ sich ergeben, wenn $\sigma$ in einen der Punkte $Q$, $S$, $R$, $N$ des Einheitskreises gelangt.}
\Figs{\Fig{76}{Zwei Teilfiguren: a. zwei sich schneidende Kreise um die Mittelpunkte $\sigma_0$ und $\frac{1}{\varrho}$, die durch den Schnittpunkt $\sigma$ gehen, mit den Strecken von $\sigma$ nach $\sigma_0$ und nach $\frac{1}{\varrho}$ und einem Pfeil bei $\sigma$ nach rechts; b. zwei sich in $\sigma$ von innen berührende Kreise um $\sigma_0$ (der kleinere) und $\frac{1}{\varrho}$ (der größere), mit der Strecke von $\sigma$ über $\sigma_0$ nach $\frac{1}{\varrho}$ und zwei Pfeilen bei $\sigma$ nach oben und nach unten.}}

\Pg{212}Was nun zunächst diese letzteren Punkte $Q$, $S$, $R$, $N$ anbetrifft, so zeigt \Go{\Here-fig-75}{Fig. 75}, daß der Punkt $1/\varrho$, wie er auch in den jeweils ihm zukommenden Bereichen liegen mag, jedenfalls vom Punkte $O$ eine geringere oder höchstens die gleiche Entfernung hat, wie von dem gerade betrachteten jener vier Punkte. Daher genügt es, bezüglich des Zustandekommens des Minimums von $|1 - \varrho\sigma|$ bloß die Werte des $\sigma$ in den Punkten $O$, $V$, $W$, die wir mit $\sigma_O$, $\sigma_V$, $\sigma_W$ bezeichnen wollen, zu prüfen.

Zunächst ist $\sigma_O = 0$, also hier $|1 - \varrho\sigma| = 1$. Bezüglich $\sigma_V$, $\sigma_W$ fragen wir mit Rücksicht auf
\[|1 - \varrho\sigma| = |\sigma| \left|\frac{1}{\sigma} - \varrho\right|\]
weiter nach jenen speziellen Lagen des $\varrho$, welche ein Minimum von $\left|\frac{1}{\sigma_V} - \varrho\right|$ resp. $\left|\frac{1}{\sigma_W} - \varrho\right|$ bewirken. Den $\sigma$-Werten auf dem Kreise um $1$ vom Radius $1$, welcher durch den Nullpunkt geht und auf der Achse der reellen Zahlen senkrecht steht, entspricht als Ort der zugehörigen Werte $1/\sigma$ die zur Achse der reellen Zahlen senkrechte Gerade $Y'_\infty NY_\infty$ (\Go{\Here-fig-75}{Fig. 75}), welche durch die Schnittpunkte des genannten Kreises mit dem Einheitskreise läuft. Diese Gerade geht durch die Punkte $\ddot{A}$ ($\varrho = \frac{1}{2}$, in der Figur nur mit $\frac{1}{2}$ bezeichnet) und $F$ und es liegen auf ihr die den Zahlen $1/\sigma_V$, $1/\sigma_W$ bzw. entsprechenden Punkte $V^*$, $W^*$; diese letzteren befinden sich notwendig symmetrisch zueinander bezüglich der Achse der reellen Zahlen. Für $\sigma = \sigma_V$ erscheint nun $\varrho$ auf den Bereich III angewiesen und sonach wird der Abstand $\left|\frac{1}{\sigma_V} - \varrho\right|$, wie aus \Go{\Here-fig-75}{Fig. 75} ersichtlich, dann am kleinsten, wenn $\varrho$ im Punkte $F$ zu liegen kommt; es ist alsdann
\[|1 - \varrho\sigma| = \frac{\left|\frac{1}{\sigma} - \varrho\right|}{\left|\frac{1}{\sigma}\right|} = \frac{V^*F}{OV^*}.\]
Im Falle $\sigma = \sigma_W$ dagegen kann $\varrho$ im ganzen Oktanten $AOB$ variieren und sonach wird $\left|\frac{1}{\sigma_W} - \varrho\right|$ am kleinsten, wenn $\varrho$ im Mittelpunkte $\ddot{A}$ der Strecke $OA$ liegt; dann haben wir:
\[|1 - \varrho\sigma| = \frac{\ddot{A}W^*}{OW^*}.\]
Da nun
\[OW^* = OV^* > \ddot{A}W^* > V^*F\]
ist, so folgt daraus
\[1 > \frac{\ddot{A}W^*}{OW^*} > \frac{V^*F}{OV^*}\]
\Pg{213}und danach \emph{tritt endgültig in dem gegenwärtig betrachteten Falle der kleinstmögliche Wert von $|1-\varrho\sigma|$ ein, wenn $\varrho$ in $F$, $\sigma$ in $V$ liegt.} Man berechnet leicht die bezüglichen Werte von $\varrho$, $\sigma$ zu
\[\begin{aligned} \varrho_F &= \frac{1}{2}-i+i\frac{\sqrt{3}}{2}=-i-j^2=\frac{\sqrt{3}-1}{\sqrt{2}}\,e^{-\frac{2\pi i}{24}}, \\ \sigma_V &= i\varrho_F=1-ij^2=\frac{\sqrt{3}-1}{\sqrt{2}}\,e^{5\frac{2\pi i}{24}}, \end{aligned}\]
wo $j$ die dritte Einheitswurzel $e^{\frac{2\pi i}{3}}=\frac{-1+i\sqrt{3}}{2}$ bezeichnet, und erhält dafür
\FA{6-71}\[1-\varrho_F\sigma_V=\frac{\sqrt{3}}{2}-i\left(\sqrt{3}-\frac{3}{2}\right)=\frac{3-\sqrt{3}}{\sqrt{2}}\,e^{-\frac{2\pi i}{24}}, \tag{71}\]
sonach \emph{für das gesuchte Minimum von $|1-\varrho\sigma|$ den Wert}
\[\frac{3-\sqrt{3}}{\sqrt{2}}=0{,}8965\ldots\]

Wir gehen nunmehr zur Betrachtung des zweiten der beiden Fälle über, die oben auf \Go{\Here-p-204}{Seite 204} zu unterscheiden waren, und machen also die Annahme
\[ps-qr=1+i.\]

Wir transformieren jetzt wiederum, wie auf \Go{\Here-p-203}{S. 203}, die Formen $\xi$, $\eta$ mittels der Gleichungen \FR{6-50}{(50)} bzw. in
\FA{6-72}\[\Xi=\lambda(X+\varrho Y),\quad \Eta=\mu(\sigma X+Y), \tag{72}\]
wobei sich
\[|\lambda|=1,\quad |\mu|=1,\quad |\varrho|<1,\quad |\sigma|<1\]
erweist. Diesesmal wird
\[|1-\varrho\sigma|=|\Delta|\,|ps-qr|=\sqrt{2}\,|\Delta|.\]

Unsere Aufgabe lautet nun, die Größen $\varrho$, $\sigma$ seien so zu bestimmen, daß $|1-\varrho\sigma|$ ein Minimum wird, während der Bereich
\FA{6-73}\[|X+\varrho Y|\leq 1,\quad |\sigma X+Y|\leq 1 \tag{73}\]
im Inneren außer dem Nullpunkt weder einen weiteren Punkt mit ganzzahligen $X$, $Y$, noch auch irgend einen Punkt, für den $(1+i)X$, $(1+i)Y$ beide ganzzahlig und $\equiv 1 \pmod{1+i}$ sind, enthält.

Der hiermit geforderte Charakter des Bereiches \FR{6-73}{(72)}\Sic{25} wird nun nach \Go{\Here-73}{§ 4} (\Go{\Here-p-198}{S. 198}) völlig durch die vier Ungleichungen
\FA{6-74}\[\max\left(|\varepsilon+\varrho|,\quad \left|\sigma+\frac{1}{\varepsilon}\right|\right)\geq\sqrt{2} \qquad (\varepsilon=\pm 1, \pm i) \tag{74}\]
ausgedrückt. Zur bloßen Ermittelung des Minimums von $|1-\varrho\sigma|$ \Pg{214}können wir uns ferner aus analogen Gründen, wie vorhin, auf die Annahme
\[\varrho=\varrho_1-i\varrho_2,\quad \varrho_1\geq\varrho_2\geq 0\]
beschränken; dadurch wird $\varrho$ in der komplexen Größenebene wiederum auf den letzten Oktanten $AOB$ des Einheitskreises mit Ausschluß des Bogens $BA$ verwiesen (\Go{\Here-fig-77}{Fig. 77}).
\Figs{\Fig{77}{Der Einheitskreis um $O$ mit den Punkten $1$ ($A$) rechts, $K$ rechts oben, $i$ ($Q$) oben, $-1$ ($P$) links, $-i$ ($R$) unten und $B$ rechts unten; je zwei punktierte Kreisbogen gehen durch $P$ und $A$ und durch $Q$ und $R$. Stark ausgezogen ist das Dreieck $ALB$ mit dem Bogen $AL$, der geraden Seite $LB$ und dem innen schraffierten Kreisbogen $BA$, dünn ausgezogen das Kreisdreieck $RUP$, dessen Bogen $PR$ innen schraffiert ist. Außerhalb liegt das stark gestrichelte Dreieck $AMK$ mit schraffiertem Bogen $AK$; seine Seite $KM$ liegt auf dem Strahl von $O$ nach $K_\infty$, der in einem Pfeil endet. Der Punkt $Z$ links oben ist durch einen punktierten Bogen mit $P$ und durch eine punktierte Gerade mit $O$ verbunden, und eine weitere punktierte Gerade geht von $O$ über $A$ nach rechts.}}

Die Bedingungsungleichungen \FR{6-74}{(74)} sagen nun aus, daß so oft für ein $\varrho$ und ein $\varepsilon$
\FA{6-75}\[|\varepsilon+\varrho|<\sqrt{2} \tag{75}\]
wird, gleichzeitig $\sigma$ derart beschaffen sein soll, daß
\[\left|\sigma+\frac{1}{\varepsilon}\right|\geq\sqrt{2}\]
wird. Von den vier in Frage kommenden Ungleichungen \FR{6-75}{(75)} treten nun, wie \Go{\Here-fig-77}{Fig. 77} zeigt, die folgenden zwei
\FA{6-76}\[|-1+\varrho|<\sqrt{2},\quad |i+\varrho|<\sqrt{2}, \tag{76}\]
für jedes $\varrho$ des Bereiches $AOB$ (von $A$ abgesehen) ein, indem die Kreise um $1$ und um $-i$ vom Radius $\sqrt{2}$ diesen Bereich ganz in sich einschließen; gleichzeitig muß demnach
\[|\sigma-1|\geq\sqrt{2},\quad |\sigma-i|\geq\sqrt{2}\]
sein, also $\sigma$ in demjenigen Teile des Einheitskreises liegen, welcher nirgends ins Innere der Kreise um $1$ und um $i$ je vom Radius $\sqrt{2}$ eindringt, d. i. $\sigma$ muß im Kreisdreieck $RUP$ liegen, wovon noch der Bogen $PR$ wegen der Bedingung $|\sigma|<1$ auszuschließen ist. Dieses Dreieck $RUP$ fällt andererseits ganz in den Kreis um $-i$ vom Radius $\sqrt{2}$ und ist darin also für jeden Punkt $\sigma$, --- bloß mit Ausnahme des Punktes $P$, der hier aber nicht in Betracht kommt, ---
\[|\sigma+i|<\sqrt{2};\]
folglich darf niemals gleichzeitig
\[|-i+\varrho|<\sqrt{2}\]
sein, d. h. es muß für $\varrho$ hier stets
\[|-i+\varrho|\geq\sqrt{2}\]
\Pg{215}gelten, also $\varrho$ außerhalb oder auf die Peripherie des Kreises um $i$ vom Radius $\sqrt{2}$, d. h. hier notwendig in das Kreisdreieck $ALB$, mit Ausschluß des Bogens $BA$, fallen. Im Bereiche dieses Kreisdreiecks ist nun, wie \Go{\Here-fig-77}{Fig. 77} zeigt, auch niemals
\[|1+\varrho|<\sqrt{2};\]
es erscheinen hier also die zwei weiteren, außer \FR{6-76}{(76)} zu diskutierenden Ungleichungen \FR{6-75}{(75)} ausgeschlossen.

Wir haben demnach das Minimum der Werte von $|1-\varrho\sigma|$ zu suchen, während nunmehr $\varrho$ sich in $ALB$, $\sigma$ in $RUP$, jedesmal mit Ausschluß der Werte auf dem Einheitskreise, bewegen. Aus dem Bereiche für $\varrho$ finden wir zu diesem Zweck zunächst als zugehörigen Bereich für $1/\varrho$ das Kreisdreieck $AMK$, indem der Bogen $AB$ des Einheitskreises im letzten Oktanten in den Bogen $AK$ desselben Kreises im ersten Oktanten übergeht, ferner der den Bogen $AL$ enthaltende Kreis, wie jeder durch die Punkte $1$, $-1$ laufende Kreis, in sich selbst und also sein Bogen $AL$ im letzten Oktanten in seinen Bogen $AM$ im ersten Oktanten übergeht, schließlich die Strecke $BL$ auf der Halbierungslinie des letzten Quadranten in die Strecke $KM$ auf der Halbierungslinie des ersten Quadranten sich verwandelt; wie der Bogen $BA$ vom Bereiche $BAL$, so ist jetzt der Bogen $KA$ vom Bereiche $AMK$ auszuschließen. Halten wir nun vorderhand den Wert von $1/\varrho$ beliebig im Bereiche $AMK$ fest, so handelt es sich dann um das Minimum von $\left|\sigma-\frac{1}{\varrho}\right|$ bei diesem $1/\varrho$. Wir sehen zunächst, --- da die Tangenten in $P$ und $R$ am Einheitskreise das Kreisdreieck $AMK$ zwischen sich schließen, --- daß ein Minimum der fraglichen Größe hier nur eintreten kann, wenn $\sigma$ auf einem der Bogen $RU$, $UP$ liegt, und weiterhin, --- da die Kreissektoren $QPU$, $AUR$ nicht in $AMK$ eintreten, --- nur wenn $\sigma$ in einen der Endpunkte $R$, $U$, $P$ dieser Bogen fällt. Hierbei kommen die Punkte $P$ und $R$ nicht in Frage, da das Kreisdreieck $AMK$ auf derselben Seite der Geraden $PQ$ wie der Bogen $PU$, ferner auf derselben Seite der Geraden $RA$ wie der Bogen $RU$ bleibt.

\emph{Das Minimum von $\left|\frac{1}{\varrho}-\sigma\right|$ tritt also notwendig ein, während $\sigma$ im Punkte $U$ liegt.} Zu dem betreffenden Werte $\sigma=\sigma_U$ suchen wir jetzt weiter das Minimum von $|1-\varrho\sigma_U|=|\sigma_U|\left|\frac{1}{\sigma_U}-\varrho\right|$; die Größe $1/\sigma_U$ wird durch den Schnittpunkt $Z$ der Halbierungslinie des vierten Quadranten mit dem Kreise um $i$ vom Radius $\sqrt{2}$ repräsentiert, indem beim Übergang von den Werten $\sigma$ zu den Werten $1/\sigma$ dieser letztere Kreis in sich übergeht und aus der Halbierungslinie des dritten Quadranten die Halbierungslinie des vierten Quadranten wird. Nun hat \Pg{216}unter allen Punkten $\varrho$ im Bereiche $BAL$ die Ecke $L$ sichtlich den kleinsten Abstand von $Z$; sonach \emph{tritt das Minimum von $|1-\varrho\sigma|$ in dem hier betrachteten Falle endgültig für}
\[\begin{aligned} \varrho=\varrho_L &= (1-i)\,\frac{\sqrt{3}-1}{2}=j^2-ij=\frac{\sqrt{3}-1}{\sqrt{2}}\,e^{-3\frac{2\pi i}{24}}, \\ \sigma=\sigma_U=-i\varrho_L &= (-1-i)\,\frac{\sqrt{3}-1}{2}=-j-ij^2=\frac{\sqrt{3}-1}{\sqrt{2}}\,e^{-9\frac{2\pi i}{24}} \end{aligned}\]
\emph{ein und es beträgt}
\[|1-\varrho_L\sigma_U|=3-\sqrt{3}.\]
\emph{Auf diese Weise erhalten wir hier für das Minimum von $|\Delta|=\frac{1}{\sqrt{2}}|1-\varrho\sigma|$ denselben Wert $\frac{3-\sqrt{3}}{\sqrt{2}}$, wie in dem an erster Stelle behandelten Falle $ps-qr=1$.}

\setcounter{footnote}{0}\PaperStart{76}{§ 7. Endgültige Formulierung des Satzes über zwei binäre lineare Formen für K(i)}
\SecTitle{§~7.}{Endgültige Formulierung des Satzes über zwei binäre lineare Formen für $K(i)$.}

Indem wir nun auf die ursprüngliche Fassung des von uns nunmehr erledigten Problems aus dem Anfang des \Go{\Here-75}{§ 6} zurückgehen, können wir die gewonnenen Resultate in folgender Weise aussprechen:

Sind $\xi$, $\eta$ zwei binäre lineare Formen in den komplexen Variabeln $x=x_1+ix_2$, $y=y_1+iy_2$, mit beliebigen komplexen Koeffizienten und einer Determinante $\Delta\neq 0$, und betrachten wir im vierdimensionalen Gitter der $x_1$, $x_2$, $y_1$, $y_2$ den zum Eichkörper
\[|\xi|\leq 1,\quad |\eta|\leq 1\]
homothetischen $M$-Körper, so gilt für dessen Parameter $M$ stets die Ungleichung
\FA{6-77}\[M\leq\sqrt{\frac{\sqrt{2}}{3-\sqrt{3}}\,|\Delta|}\,. \tag{77}\]

Dabei tritt in dieser Ungleichung unter gewissen Umständen das Gleichheitszeichen ein, und zwar dann und nur dann, wenn der Ausdruck $|1-\varrho\sigma|$, welcher aus den Koeffizienten von $\xi$, $\eta$ in der im \Go{\Here-75}{vorigen Paragraphen} erörterten Weise zu bilden ist, für die vorliegenden $\xi$, $\eta$ gerade sein von uns dort gefundenes Minimum erreicht. Diesbezüglich haben wir noch die zwei im \Go{\Here-75}{vorigen Paragraphen} unterschiedenen Fälle einzeln zu betrachten.

Im ersteren dieser Fälle tritt das Minimum von $|1-\varrho\sigma|$ unter der bezüglich des $\varrho$ gemachten Annahme \FR{6-59}{(59)} für
\[\varrho=-i-j^2,\quad \sigma=1-ij^2\]
\Pg{217}ein (\Go{\Here-p-213}{S. 213}), also allgemein dann, wenn $\varrho$, $\sigma$ mit einem der 4 Wertepaare
\[\varrho = \varepsilon(-i - j^2), \quad \sigma = \frac{1}{\varepsilon}(1 - ij^2) \qquad (\varepsilon = \pm 1, \pm i)\]
oder mit einem der 4 dazu konjugiert-komplexen Wertepaare zusammenfallen. Ist nun dieses der Fall, dann existiert der Bedeutung von $\varrho$, $\sigma$ zufolge (\Go{\Here-p-203}{S. 203}) eine ganzzahlige Substitution von einer Determinante $\pm 1$ oder $\pm i$, welche die Formen $\xi$, $\eta$ bzw. in Ausdrücke
\FA{6-78}\[\begin{aligned} \Xi &= \lambda[X + (-i - j^2)Y], \\ \Eta &= \mu[(1 - ij^2)X + Y] \end{aligned} \tag{78}\]
resp. in dazu konjugierte Ausdrücke überführt, während $\lambda$, $\mu$ irgend welche Größen von Beträgen 1 werden. Beachten wir noch, daß die hier auftretenden Formen
\[X + (-i - j^2)Y, \quad (1 - ij^2)X + Y\]
die bemerkenswerte Eigenschaft haben, durch die Substitution
\[X = X^* + Y^*, \quad Y = -Y^*\]
von der Determinante $-1$ in die Formen
\[X^* + (i - j)Y^*, \quad -ij^2[(1 + ij)X^* + Y^*]\]
überzugehen, deren erstere offenbar zu der ersten in \FR{6-78}{(78)} konjugiert-komplex und deren letztere bis auf den Faktor $-ij^2$ vom Betrage 1 zu der zweiten in \FR{6-78}{(78)} konjugiert-komplex ist, --- so können wir schon erschöpfend sagen, daß die Größe $|1 - \varrho\sigma|$ ihr Minimum im vorliegenden Falle dann und nur dann erreicht, wenn eine ganzzahlige Substitution von einer Determinante $\pm 1$ oder $\pm i$ existiert, welche die Formen $\xi, \eta$ in Ausdrücke \FR{6-78}{(78)} überführt.

Erwähnt sei hier noch eine andere bemerkenswerte Eigenschaft der Formen \FR{6-78}{(78)}, des Inhalts nämlich, daß diese Formen durch die Substitution
\FA{6-79}\[X = (-1 + i)X^* + iY^*, \quad Y = X^* - iY^* \tag{79}\]
von der Determinante 1 in die Formen
\[j(X^* + (-i - j^2)Y^*), \quad j^2((1 - ij^2)X^* + Y^*)\]
übergehen, sich also einfach mit $j$ bzw. $j^2$ multiplizieren. Die dreimalige Ausübung der Substitution \FR{6-79}{(79)} nacheinander muß hiernach, wegen $j^3 = 1$, auf die identische Substitution hinauskommen.

Im zweiten der oben unterschiedenen Fälle tritt das Minimum von $|1 - \varrho\sigma|$ ein, wenn $\varrho$, $\sigma$ eines der 4 Wertepaare
\[\varrho = \varepsilon(j^2 - ij), \quad \sigma = \frac{1}{\varepsilon}(-j - ij^2) \qquad (\varepsilon = \pm 1, \pm i)\]
\Pg{218}oder eines der 4 dazu konjugiert-komplexen Wertepaare vorstellen, wenn also (vgl. \Go{\Here-p-203}{S. 203}) für $\xi, \eta$ eine ganzzahlige Substitution \FR{6-50}{(50)} von einer Determinante $\pm 1 \pm i$ existiert, wodurch $\xi$, $\eta$ in Ausdrücke
\FA{6-80}\[\begin{aligned} \Xi &= \lambda(X + (j^2 - ij)Y), \\ \Eta &= \mu((-j - ij^2)X + Y) \end{aligned} \tag{80}\]
oder in dazu konjugiert-komplexe Ausdrücke transformiert werden, während $\lambda$, $\mu$ irgend welche Größen vom Betrage 1 werden. Nun gehen die Ausdrücke \FR{6-80}{(80)} durch die Substitution
\FA{6-81}\[\begin{aligned} X &= X^* + \frac{1}{1 + i}Y^*, \\ Y &= \phantom{X^*} - \frac{1}{1 + i}Y^* \end{aligned} \tag{81}\]
von der Determinante $-\frac{1}{1 + i}$ in
\[\begin{gathered} \lambda(X^* + (-i - j^2)Y^*), \\ -ij^2\mu((1 - ij^2)X^* + Y^*), \end{gathered}\]
d. h. in Ausdrücke von der Gestalt \FR{6-78}{(78)} über, und Entsprechendes gilt auch für die zu jenen \FR{6-80}{(80)} konjugiert-komplexen Ausdrücke. Mithin folgt durch Komposition der betreffenden Substitution \FR{6-50}{(50)} mit \FR{6-81}{(81)}, (nach der Eigenschaft $p \equiv r$, $q \equiv s \pmod{1 + i}$, die den Koeffizienten $p$, $q$, $r$, $s$ der Substitution \FR{6-50}{(50)} hier zukommen muß, vgl. \Go{\Here-p-196}{S. 196}), auch im gegenwärtigen Falle, wie im vorigen, wieder eine ganzzahlige Substitution von einer Determinante $\pm 1$ oder $\pm i$, welche die Formen $\xi$, $\eta$ in Ausdrücke von der Gestalt \FR{6-78}{(78)} überführt. \emph{Der Grenzfall, in dem \FR{6-77}{(77)} mit dem Gleichheitszeichen erfüllt ist, ist somit unter den gegenwärtigen Umständen nicht verschieden von dem Grenzfalle, der sich unter den vorhin betrachteten Umständen herausstellte.}

Indem wir nun in der Ungleichung \FR{6-77}{(77)} die Bedeutung von $M$ ins Auge fassen und noch die Formel \FR{6-71}{(71)} berücksichtigen, können wir jetzt die erzielten Resultate endgültig in dem folgenden Satze aussprechen:

\AtKey{\Here-th-t-LXII}LXII. \emph{Sind}
\[\begin{aligned} \xi &= \alpha x + \beta y, \\ \eta &= \gamma x + \delta y \end{aligned}\]
\emph{zwei lineare Formen in zwei komplexen Variabeln $x, y$ mit beliebigen komplexen Koeffizienten und einer von Null verschiedenen Determinante $\Delta$, so gibt es stets ganze Zahlen $x$, $y$ im Körper von $i$, die nicht beide verschwinden, so daß für dieselben}
\[|\xi| \leq \left|\sqrt{\frac{\sqrt{2}}{3 - \sqrt{3}}\Delta}\right|, \quad |\eta| \leq \left|\sqrt{\frac{\sqrt{2}}{3 - \sqrt{3}}\Delta}\right|\]
\Pg{219}\emph{wird. Im allgemeinen lassen sich die besagten Zahlen $x$, $y$ sogar derart angeben, daß die Beziehungen hier mit dem Ungleichheitszeichen erfüllt sind; eine Ausnahme bildet nur der Fall, wo $\xi$, $\eta$ so beschaffen sind, daß eine ganzzahlige Substitution von einer Determinante $\varepsilon = \pm 1$ oder $= \pm i$ existiert, welche diese Formen in Formen}
\[\begin{gathered} \sqrt{\frac{\sqrt{2}}{3 - \sqrt{3}}\Delta} \cdot e^{\frac{2\pi i}{48} + \omega i}(X + (-i - j^2)Y), \\ \varepsilon\sqrt{\frac{\sqrt{2}}{3 - \sqrt{3}}\Delta} \cdot e^{\frac{2\pi i}{48} - \omega i}((1 - ij^2)X + Y) \end{gathered}\]
\emph{überführt, worin $j = \frac{-1 + i\sqrt{3}}{2}$ ist und $\omega$ irgend eine reelle Größe bedeutet.}

\setcounter{footnote}{0}\PaperStart{77}{§ 8. Bestimmung der zulässigen Werte von E im Falle von K(j). Charakter vierfacher M-Körper}
\SecTitle{§~8.}{Bestimmung der zulässigen Werte von $E$ im Falle von $K(j)$. Charakter vierfacher $M$-Körper.}

Wir wollen nun für den Zahlkörper der dritten Einheitswurzel $j = \frac{-1 + i\sqrt{3}}{2}$ analoge Untersuchungen durchführen, wie solche in den \Go{\Here-73}{§§ 4}--\Go{\Here-76}{7} für den Körper von $i$ angestellt wurden.

Wir verwenden dabei wieder die in den \Go{\Here-71}{§§ 2}, \Go{\Here-72}{3} gewählten Bezeichnungen, in dem dortigen Sinne, indem wir zugleich unter Gitterpunkten jetzt Punkte $(x, y)$ verstehen, für welche $x$ und $y$ ganze Zahlen im Zahlkörper von $j$ sind, --- und knüpfen unmittelbar an die folgende in \Go{\Here-72}{§ 3} Formel \FR{6-21}{(21)} für den Fall $\vartheta = j$ erschlossene Tatsache an: stellt
\FA{6-82}\[\varphi(x, y) \leq M \tag{82}\]
einen vierfachen $M$-Körper im Gitter der $x, y$ vor, d. h. befinden sich auf der Oberfläche dieses $M$-Körpers solche zwei Gitterpunkte $(p, q)$, $(r, s)$, wobei $ps - qr = E \neq 0$, also nicht gerade $p = \varepsilon r$, $q = \varepsilon s$ ist, unter $\varepsilon$ eine der sechs Einheiten $\pm 1$, $\pm j$, $\pm j^2$ verstanden, dann ist dabei sicherlich $|E|^2 < 8$. Wir wollen nun im folgenden die hier tatsächlich möglichen Werte von $E$ genau ermitteln, um hernach den Charakter des Bereiches \FR{6-82}{(82)} als eines $M$-Körpers in einfacher Weise formulieren zu können.

Die Zahlen $p$, $q$ sind teilerfremd; daher können wir jedenfalls zwei ganze Zahlen in $K(j)$, etwa $p^*$, $q^*$, derart bestimmen, daß
\[pq^* - qp^* = 1\]
wird. Wir führen alsdann das Gitter der $x$, $y$ durch die Substitution \Pg{220}
\[\begin{aligned} x &= pX + p^*Y, \\ y &= qX + q^*Y \end{aligned}\]
in ein Gitter der $X$, $Y$ über; die $X$, $Y$-Koordinaten des Gitterpunktes $(p, q)$ werden dann $1, 0$, jene des Gitterpunktes $(r, s)$ mögen $R$, $S$ heißen, wobei $S = E$ wird, endlich geht die Funktion $\varphi(x, y)$ in eine Funktion $\Phi(X, Y)$ und die den Bereich des $M$-Körpers definierende Ungleichung \FR{6-82}{(82)} in die folgende über:
\FA{6-83}\[\Phi(X, Y) \leq M. \tag{83}\]

Wir können dabei statt $(r, s)$ überhaupt irgend einen Punkt $(\varepsilon r, \varepsilon s)$ unserer Betrachtung zugrundelegen, wobei $\varepsilon$ eine beliebige der sechs oben aufgezählten Einheiten, $= e^{\frac{ki\pi}{3}}$ $(k = 0, 1, 2, 3, 4, 5)$, bedeutet; es tritt alsdann $\varepsilon S$ an Stelle von $S$ und nun denken wir uns $\varepsilon$ unter dessen sechs möglichen Werten speziell so festgesetzt, daß die komplexe Größe $\varepsilon S$ dabei einen Arkus $\geq -\frac{\pi}{6}$ und $< \frac{\pi}{6}$ erhält. Alsdann wird bei dem Ansatz
\[\varepsilon S = S_1 + jS_2,\]
worin $S_1$, $S_2$ reell sind,
\FA{6-84}\[S_1 > 0, \quad -S_1 \leq S_2 < \frac{S_1}{2} \tag{84}\]
sein (vgl. \Go{\Here-fig-82}{Fig. 82}, \Go{\Here-p-232}{S. 232}). Nun denken wir uns an Stelle von $\varepsilon r$, $\varepsilon s$, $\varepsilon S$ wiederum bzw. $r$, $s$, $S$ geschrieben und es gelten jetzt für $S = S_1 + jS_2 = E$ die Bedingungen \FR{6-84}{(84)}. Mit Rücksicht auf diese letzteren und auf die Relation
\FA{6-85}\[4|E|^2 = (2S_1 - S_2)^2 + 3S_2^2 = 3S_1^2 + (S_1 - 2S_2)^2 \tag{85}\]
folgen nunmehr aus der Ungleichung
\[4|E|^2 < 32\]
für $E$ die Werte
\[S_1 + jS_2 = 1, 1 - j, \quad 2, 2 - j, \quad 3 + j = 2 - j^2\]
mit den Normen bzw.
\[1, \quad 3, \qquad 4, \quad 7, \qquad\qquad 7\]
als die einzigen Werte, die hier für $E$ in Betracht kommen können, und diese sind nun einzeln zu untersuchen.

Wir ziehen dabei analog, wie in \Go{\Here-73}{§ 4}, den durch die Ungleichung
\[\Psi(X, Y) = \left|X - \frac{R}{S}Y\right| + \left|\frac{Y}{S}\right| \leq 1\]
definierten Körper zur Betrachtung heran; derselbe ist, wie wir in \Go{\Here-72}{§ 3} gesehen haben, im Körper \FR{6-83}{(83)} vollständig enthalten.

\Pg{221}In den Fällen $S = E = 2 - j$, $2 - j^2$ könnte nun, da $R$, $S$ teilerfremd sein sollen, $R$ nur $\equiv \pm 1$, $\pm j$, $\pm j^2 \pmod{S}$ ausfallen und liesse sich daher $X$ als ganze Zahl hier stets so bestimmen, daß
\[\left| X - \frac{R}{S} \right| = \frac{1}{S}\Sic{26}\]
und in der Folge
\[\Psi(X, 1) = \frac{2}{|S|} = \frac{2}{\sqrt{7}},\]
also
\[\Psi(X, 1) < 1\]
würde. Darnach würde aber der betreffende Gitterpunkt $(X, 1)$ sich im Inneren des Körpers \FR{6-83}{(83)} befinden, was ausgeschlossen ist; es kann daher hier keiner der Fälle $E = 2 - j$, $2 - j^2$ statthaben\Sic{27}

Im Falle $S = E = 2$ muß $R \equiv 1$ oder $j$ oder $j^2 \pmod{2}$ sein und können wir hier sonach $X$ als ganze Zahl so bestimmen, daß
\[\Psi(X, 1) = \frac{2}{|S|} = 1\]
wird. Der zugehörige Gitterpunkt $(X, 1)$ muß hernach dem Körper \FR{6-83}{(83)} angehören und also notwendig auf dessen Begrenzung liegen. Entsprechen diesem Gitterpunkte die Werte $x = r^*$, $y = s^*$, so ist für die Punkte $(x, y) = (p, q)$, $(r^*, s^*)$:
\[E^* = ps^* - qr^* = 1\]
und können wir somit von dem Falle $E = 2$ aus stets auf den Fall $E = 1$ zurückkommen.

Wir brauchen mithin nur noch die zwei Annahmen $E = 1$ und $E = 1 - j$ weiter zu verfolgen.

Es sei zunächst $E = 1$. Durch die Substitution
\FA{6-86}\[\begin{aligned} x &= pX + rY, \\ y &= qX + sY \end{aligned} \tag{86}\]
transformieren wir das $x, y$-Gitter in ein $X, Y$-Gitter, wobei die Punkte $(x, y) = (p, q)$, $(r, s)$ bzw. in die Punkte $(X, Y) = (1, 0)$, $(0, 1)$ übergehen. Zugleich schreiben wir
\[\varphi(x, y) = \Phi(X, Y),\]
nehmen der Einfachheit halber $M = 1$ an und haben sonach
\FA{6-87}\[\Phi(1, 0) = 1, \quad \Phi(0, 1) = 1. \tag{87}\]

Soll nun der Körper
\FA{6-88}\[\Phi(X, Y) \leq 1 \tag{88}\]
einen $M$-Körper vorstellen, so muß für ein beliebiges, von $(0, 0)$ verschiedenes ganzzahliges Wertepaar $(G, H)$ stets \Pg{222}
\FA{6-89}\[\Phi(G, H) \geq 1 \tag{89}\]
sein.

\emph{Diese unendlich vielen Bedingungsungleichungen \FR{6-89}{(89)} sind jedoch mit Rücksicht auf das Bestehen der Gleichungen \FR{6-87}{(87)} bereits eine Folge der nachstehenden 18 speziellen, unter \FR{6-89}{(89)} enthaltenen Ungleichungen:}
\FA{6-90}\[\Phi(\varepsilon, 1) \geq 1, \tag{90}\]
\FA{6-91}\[\Phi(\varepsilon(1 - j), 1) \geq 1, \quad \Phi(\varepsilon, 1 - j) \geq 1, \tag{91}\]
\[(\varepsilon = \pm 1, \pm j, \pm j^2).\]

Um dieses zu beweisen, nehmen wir an, die Gleichungen \FR{6-87}{(87)} und alle Ungleichungen \FR{6-90}{(90)}, \FR{6-91}{(91)} seien erfüllt, es gäbe aber trotzdem ein von $0, 0$ verschiedenes Paar teilerfremder ganzer Zahlen $G$, $H$, wofür
\FA{6-92}\[\Phi(G, H) < 1 \tag{92}\]
wäre. Wir denken uns dabei etwa $|G| \leq |H|$; alsdann muß, da \FR{6-87}{(87)}, \FR{6-90}{(90)}, \FR{6-91}{(91)} bereits vorausgesetzt werden, jedenfalls $|H| > |1 - j| = \sqrt{3}$, mithin $|H| \geq 2$ sein. Wir stellen nun für $\Phi(X, Y)$ die folgende Ungleichung her:
\[\begin{aligned} \Phi(X, Y) &\leq \Phi\left(X - \frac{G}{H} Y, 0\right) + \Phi\left(\frac{G}{H} Y, Y\right) \\ &= \left| X - \frac{G}{H} Y \right| \Phi(1, 0) + \left| \frac{Y}{H} \right| \Phi(G, H); \end{aligned}\]
daraus folgt wegen \FR{6-87}{(87)} und \FR{6-92}{(92)}, $Y \neq 0$ vorausgesetzt,
\FA{6-93}\[\Phi(X, Y) < \left| X - \frac{G}{H} Y \right| + \left| \frac{Y}{H} \right|. \tag{93}\]

Ist $|H| = 2$, so müßte $\frac{G}{H}$ entweder $= \frac{\varepsilon}{2}$ oder $= \frac{\varepsilon(1 - j)}{2}$ sein, worin $\varepsilon$ irgend eine der Einheiten in $K(j)$ bedeutet, und würde dann aus \FR{6-93}{(93)} entweder
\[\Phi(0, 1) < \left| - \frac{\varepsilon}{2} \right| + \frac{1}{2} = 1,\]
oder
\[\Phi(\varepsilon, 1) < \left| \varepsilon - \frac{\varepsilon(1 - j)}{2} \right| + \frac{1}{2} = 1\]
folgen, beidemal im Widerspruch mit einer der Bedingungen \FR{6-87}{(87)}, \FR{6-90}{(90)}.

Ist dagegen $|H| > 2$, also hier auch $\geq \sqrt{7}$, so denken wir uns eine Einheit $\varepsilon$ derart bestimmt, daß der Punkt $\frac{G}{\varepsilon H}$ in der komplexen Größenebene einen Arkus $\geq - \frac{\pi}{6}$ und $< \frac{\pi}{6}$ erhalte; es hätte dann dieser Punkt von mindestens einem der zwei Punkte $0$ und $1$ ($O$ und $A$) einen Abstand $\leq \frac{1}{\sqrt{3}}$ (siehe \Go{\Here-fig-81}{Fig. 81} auf \Go{\Here-p-231}{S. 231}) d. h. es wäre mindestens eine der Ungleichungen \Pg{223}
\[\left| \varepsilon - \frac{G}{H} \right| \leq \frac{1}{\sqrt{3}}, \quad \left| \frac{G}{H} \right| \leq \frac{1}{\sqrt{3}}\]
erfüllt und sonach würde dann mit Rücksicht auf \FR{6-93}{(93)} für mindestens eines der Wertesysteme $(X, Y) = (\varepsilon, 1)$, $(0, 1)$ die Ungleichung
\[\Phi(X, Y) < \frac{1}{\sqrt{3}} + \frac{1}{\sqrt{7}} < 1\]
gelten, wiederum im Widerspruch mit einer der Beziehungen \FR{6-87}{(87)}, \FR{6-90}{(90)}. Hiermit erweisen sich in der Tat die sämtlichen Ungleichungen \FR{6-89}{(89)} als eine Folge der Gleichungen \FR{6-87}{(87)} und der Ungleichungen \FR{6-90}{(90)}, \FR{6-91}{(91)}.

Es sei zweitens $E = ps - qr = 1 - j$. Wir bemerken zuvörderst, daß für $p, q$ und $r, s$ hier mod. $1 - j$ nur die Restensysteme $\pm 1, 0$; $0, \pm 1$; $\pm 1, \pm 1$ in Betracht kommen; mit Rücksicht darauf finden wir leicht, daß wegen
\[ps \equiv qr \pmod{1 - j}\]
hier notwendig entweder
\[p \equiv r, \quad q \equiv s \pmod{1 - j}\]
oder
\[p \equiv - r, \quad q \equiv - s \pmod{1 - j}\]
sein muß. Indem wir nun gegebenenfalls gleichzeitig $y$ durch $- y$, $Y$ durch $- Y$ und damit $p$, $r$, $q$, $s$ durch $p$, $- r$, $- q$, $s$ ersetzen können, dürfen wir ohne wesentliche Beschränkung annehmen, es sei
\FA{6-94}\[p \equiv - r, \quad q \equiv - s \pmod{1 - j}. \tag{94}\]

Die Transformation
\FA{6-95}\[\begin{aligned} x &= pX + rY, \\ y &= qX + sY, \end{aligned} \tag{95}\]
die wir alsdann ausführen, läßt aus jedem Gitterpunkte in $X, Y$ einen Gitterpunkt in $x, y$ hervorgehen; doch sind damit diesesmal noch nicht sämtliche Gitterpunkte in $x, y$ erschöpft: die letzteren erhalten nämlich wegen
\[X = \frac{sx - ry}{1 - j}, \quad Y = \frac{- qx + py}{1 - j}\]
$X, Y$-Koordinaten von der folgenden Gestalt:
\FA{6-96}\[X = \frac{U}{1 - j}, \quad Y = \frac{V}{1 - j}, \tag{96}\]
worin $U$, $V$ ganze Zahlen sind, welche, da wegen \FR{6-94}{(94)}
\[sx - ry \equiv - qx + py \pmod{1 - j}\]
ist, entweder beide $\equiv 0$ oder beide $\equiv 1$ oder beide $\equiv - 1 \pmod{1 - j}$ sind. Umgekehrt entspricht jedem Wertepaar \FR{6-96}{(96)} der $X, Y$ von \Pg{224}dem hier beschriebenen Charakter in der Tat ein ganzzahliges Wertepaar der $x, y$, und zwar
\[x = \frac{pU + rV}{1 - j}, \quad y = \frac{qU + sV}{1 - j},\]
indem wegen \FR{6-94}{(94)}
\[\begin{aligned} pU + rV &\equiv 0 \pmod{1 - j}, \\ qU + sV &\equiv 0 \pmod{1 - j} \end{aligned}\]
wird. Um also das vollständige Gitter in $x, y$ zu erhalten, haben wir zu dem jetzt konstruierten Gitter in $X, Y$ noch alle diejenigen Punkte $(X, Y)$ hinzuzufügen, bei denen
\[X = G + \frac{1}{1 - j}, \quad Y = H + \frac{1}{1 - j}\]
oder
\[X = G - \frac{1}{1 - j}, \quad Y = H - \frac{1}{1 - j}\]
ist, unter $G$, $H$ beliebige ganze Zahlen verstanden.

Wir setzen nun wieder
\[\varphi(x, y) = \Phi(X, Y),\]
denken uns $M = 1$, und haben zunächst, indem die Punkte $(x, y) = (p, q)$, $(r, s)$ vermöge \FR{6-95}{(95)} in die Punkte $(X, Y) = (1, 0)$, $(0, 1)$ bzw. übergehen,
\FA{6-97}\[\Phi(1, 0) = 1, \quad \Phi(0, 1) = 1. \tag{97}\]
Damit
\[\Phi(X, Y) \leq 1\]
einen $M$-Körper vorstelle, muß neben \FR{6-97}{(97)} weiter noch für jedes von $(0, 0)$ verschiedene ganzzahlige Wertepaar $(G, H)$
\FA{6-98}\[\Phi(G, H) \geq 1 \tag{98}\]
gelten und überdies für jedes beliebige ganzzahlige Wertepaar $(G, H)$
\FA{6-99}\[\Phi\left(G \pm \frac{1}{1 - j}, \quad H \pm \frac{1}{1 - j}\right) \geq 1 \tag{99}\]
sein, wobei die Vorzeichen $\pm$ stets an beiden Stellen in gleichem Sinne zu nehmen sind.

\emph{Der Inhalt der unendlich vielen Ungleichungen \FR{6-98}{(98)}, \FR{6-99}{(99)} wird nun mit Rücksicht auf das Bestehen der zwei Gleichungen \FR{6-97}{(97)} bereits durch die folgenden 12 besonderen, unter \FR{6-98}{(98)}, \FR{6-99}{(99)} enthaltenen Ungleichungen erschöpft:}
\FA{6-100}\[\Phi(- \theta, 1) \geq 1, \quad \Phi(\theta, 1) \geq \sqrt{3}, \tag{100}\]
\FA{6-101}\[\Phi(- \theta, 2) \geq \sqrt{3}, \quad \Phi(- 2\theta, 1) \geq \sqrt{3}, \tag{101}\]
\emph{worin $\theta$ jeden der drei Werte $1$, $j$, $j^2$ zu bezeichnen hat.}

\Pg{225}In der Tat: zunächst haben wir, mit Rücksicht auf die Regeln \FR{6-12}{(12)} und \FR{6-14}{(14)},
\[\begin{aligned}{}&\Phi(\theta(1-j), 1) + \Phi(0, -j) \geq \Phi(\theta(1-j), 1-j) = \sqrt{3}\,\Phi(\theta, 1), \\ &\Phi(-\theta(1-j), 1) + \Phi(0, -j^2) \geq \Phi(-\theta(1-j), -j^2(1-j)) = \sqrt{3}\,\Phi(\theta j, 1), \\ &\Phi(\theta, 1-j) + \Phi(-\theta j, 0) \geq \Phi(\theta(1-j), 1-j) = \sqrt{3}\,\Phi(\theta, 1), \\ &\Phi(-\theta, 1-j) + \Phi(\theta j^2, 0) \geq \Phi(\theta j^2(1-j), 1-j) = \sqrt{3}\,\Phi(\theta j^2, 1); \end{aligned}\]
hierin sind die rechten Seiten wegen \FR{6-100}{(100)} jedesmal $\geq 3$ und folgt daher hieraus unter Benutzung von \FR{6-97}{(97)}, für alle sechs Einheiten $\varepsilon = \pm \theta$:
\FA{6-102}\[\Phi(\varepsilon(1-j), 1) \geq 2, \quad \Phi(\varepsilon, 1-j) \geq 2; \tag{102}\]
zudem ist nach \FR{6-100}{(100)} immer
\FA{6-103}\[\Phi(\varepsilon, 1) \geq 1; \tag{103}\]
die Ungleichungen \FR{6-102}{(102)}, \FR{6-103}{(103)} haben aber nach den im Falle $E = 1$ gemachten Ausführungen bereits die Gesamtheit der Ungleichungen \FR{6-98}{(98)} zur Folge.

Was weiter die Ungleichungen \FR{6-99}{(99)} betrifft, die wir,
\[(1-j)G \pm 1 = U, \quad (1-j)H \pm 1 = V\]
gesetzt, in der Form
\[\Phi(U, V) \geq \sqrt{3}\]
schreiben wollen, worin also $U$, $V$ ganze Zahlen bedeuten, die entweder beide $\equiv 1$ oder beide $\equiv -1 \pmod{1-j}$ und sonst beliebig sind, --- so sind diejenigen unter diesen Ungleichungen, worin $U$, $V$ beide absolut $\leq 2$ und teilerfremd sind, selbst in \FR{6-100}{(100)}, \FR{6-101}{(101)} aufgeführt. Wenn wir also jetzt annehmen, daß trotz des Bestehens aller Ungleichungen \FR{6-100}{(100)}, \FR{6-101}{(101)} ein Paar von ganzen Zahlen $U$, $V$, die wir als teilerfremd und etwa mit $|U| \leq |V|$ uns denken können, derart existiert, daß
\[U \equiv V \equiv \pm 1 \pmod{1-j}\]
und zugleich
\FA{6-104}\[\Phi(U, V) < \sqrt{3} \tag{104}\]
ist, so müßte dabei jedenfalls $|V| \geq \sqrt{7}$ sein. Wir setzen nun wiederum die Ungleichung
\[\Phi(X, Y) \leq \left| X - \frac{U}{V} Y \right| \Phi(1, 0) + \left| \frac{Y}{V} \right| \Phi(U, V)\]
an und hieraus würde für die in Rede stehenden Werte $U$, $V$, nach \FR{6-97}{(97)} und der Annahme \FR{6-104}{(104)}, $Y \neq 0$ vorausgesetzt,
\FA{6-105}\[\Phi(X, Y) < \left| X - \frac{U}{V} Y \right| + \left| \frac{Y}{V} \right| \sqrt{3} \tag{105}\]
\Pg{226}folgen. Nun können wir eine Einheit $\theta = 1, j, j^2$ so bestimmen, daß $\frac{U}{\theta V}$ als komplexe Größe einen Arkus $\geq -\frac{\pi}{3}$ und $< \frac{\pi}{3}$ erhält, wobei alsdann der dieser Zahl in der komplexen Größenebene entsprechende Punkt offenbar von dem Punkte 1 einen Abstand $\leq 1$ hat (vgl. \Go{\Here-fig-78}{Fig. 78} auf \Go{\Here-p-228}{S. 228}); es ist dann also für dieses $\theta$
\[\left| 1 - \frac{U}{\theta V} \right| \leq 1\]
und in der Folge würde aus \FR{6-105}{(105)} weiter die Ungleichung
\[\Phi(\theta, 1) < 1 + \frac{\sqrt{3}}{\sqrt{7}} < \sqrt{3}\]
hervorgehen. Diese letztere steht aber im Widerspruch mit einer der Ungleichungen \FR{6-100}{(100)} und hiermit stellt sich die Annahme \FR{6-104}{(104)} als unzulässig heraus, wodurch zugleich die auf \Go{\Here-p-224}{S. 224} ausgesprochene Behauptung vollends bewiesen erscheint.

\setcounter{footnote}{0}\PaperStart{78}{§ 9. Satz über zwei binäre lineare Formen mit komplexen Variabeln für K(j)}
\SecTitle{§~9.}{Satz über zwei binäre lineare Formen mit komplexen Variabeln für $K(j)$.}

Es seien zwei lineare Formen in den komplexen Variabeln $x$, $y$ vorgelegt,
\FA{6-106}\[\begin{aligned} \xi &= \alpha x + \beta y, \\ \eta &= \gamma x + \delta y, \end{aligned} \tag{106}\]
wobei die Koeffizienten $\alpha$, $\beta$, $\gamma$, $\delta$ beliebige komplexe Größen seien und die Determinante $\Delta = \alpha\delta - \beta\gamma$ nicht verschwinde. Wir werden wiederum die Werte der Variabeln $x$, $y$ auf ganze Zahlen des Zahlkörpers von $j$ beschränken und setzen deshalb
\[x = x_1 + jx_2, \quad y = y_1 + jy_2\]
an, wobei $x_1$, $x_2$, $y_1$, $y_2$ reelle Größen bedeuten; entsprechend setzen wir zugleich
\[\xi = \xi_1 + j\xi_2, \quad \eta = \eta_1 + j\eta_2\]
an, worin $\xi_1$, $\xi_2$, $\eta_1$, $\eta_2$ reell sind.

Betrachten wir in der Mannigfaltigkeit der $x_1$, $x_2$, $y_1$, $y_2$ den Körper
\FA{6-107}\[|\xi| \leq 1, \quad |\eta| \leq 1, \tag{107}\]
so ist das Volumen desselben
\[J = \left| \frac{d(x_1, x_2, y_1, y_2)}{d(\xi_1, \xi_2, \eta_1, \eta_2)} \right| \iiiint d\xi_1 d\xi_2 d\eta_1 d\eta_2,\]
wobei das vierfache Integral auf den Bereich
\[\left( \xi_1 - \frac{\xi_2}{2} \right)^2 + \frac{3\xi_2^2}{4} \leq 1, \quad \left( \eta_1 - \frac{\eta_2}{2} \right)^2 + \frac{3\eta_2^2}{4} \leq 1\]
\Pg{227}zu erstrecken, also $= \frac{4}{3}\pi^2$ ist. Die Funktionaldeterminante $\frac{d(x_1, x_2, y_1, y_2)}{d(\xi_1, \xi_2, \eta_1, \eta_2)}$ berechnet sich hier in ganz analoger Weise, wie dies im Falle des Zahlkörpers von $i$ (\Go{\Here-p-201}{S. 201}) geschehen ist, zu $\frac{1}{|\Delta|^2}$. Es wird sonach
\[J = \frac{4\pi^2}{3|\Delta|^2}.\]

Mit Rücksicht darauf liefert uns hier die Formel \FR{6-7}{(7)}, wenn wir gleichzeitig den Zusatz am Schlusse des \Go{\Here-70}{§ 1} beachten, für den Parameter $M$ des zu \FR{6-107}{(107)} gehörigen $M$-Körpers die folgende Ungleichung:
\FA{6-108}\[M < \frac{\sqrt[4]{12}}{\sqrt{\pi}} \sqrt{|\Delta|} \tag{108}\]
und hiermit gewinnen wir den folgenden Satz:

\AtKey{\Here-th-t-LXIII}LXIII. \emph{Zu zwei linearen Formen $\xi$, $\eta$ in zwei Variabeln $x$, $y$ mit beliebigen komplexen Koeffizienten und nicht verschwindender Determinante $\Delta$ lassen sich stets für $x$, $y$ ganze Zahlen im Körper von $j = \frac{-1 + i\sqrt{3}}{2}$, die nicht beide verschwinden, derart angeben, daß für dieselben}
\[|\xi| < \frac{\sqrt[4]{12}}{\sqrt{\pi}} |\sqrt{\Delta}|, \quad |\eta| < \frac{\sqrt[4]{12}}{\sqrt{\pi}} |\sqrt{\Delta}|\]
\emph{wird.}

\setcounter{footnote}{0}\PaperStart{79}{§ 10. Genaue Bestimmung des Minimums von zwei binären linearen Formen im Falle von K(j)}
\SecTitle{§~10.}{Genaue Bestimmung des Minimums von zwei binären linearen Formen im Falle von $K(j)$.}

Um die präzise obere Grenze für den zu zwei Formen \FR{6-106}{(106)} zugehörigen Quotienten $\frac{M}{|\sqrt{\Delta}|}$ zu finden, also eine solche obere Grenze, welche von $\frac{M}{|\sqrt{\Delta}|}$ womöglich bei gewissen Verhältnissen $\alpha : \beta : \gamma : \delta$ wirklich erreicht wird, können wir, wie in \Go{\Here-75}{§ 6}, $M = 1$ annehmen, --- demgemäß unser Augenmerk auf diejenigen Koeffizientensysteme $\alpha$, $\beta$, $\gamma$, $\delta$ richten, bei denen der Körper
\FA{6-109}\[|\xi| \leq 1, \quad |\eta| \leq 1 \tag{109}\]
ein $M$-Körper ist, --- und nun nach dem Minimum des Betrages von $\Delta = \alpha\delta - \beta\gamma$ bei allen so eingeschränkten Koeffizientensystemen fragen. Dieses Minimum kann, wie ähnlich in \Go{\Here-75}{§ 6} (\Go{\Here-p-203}{S. 203}) ausgeführt ist, nur unter den Umständen sich ereignen, daß der $M$-Körper \FR{6-109}{(109)} sowohl Gitterpunkte enthält, bei denen
\[|\xi| = 1, \quad |\eta| < 1\]
ist, als auch solche, bei denen \Pg{228}
\[|\xi| < 1, \quad |\eta| = 1\]
ist. Es sei also $(p, q)$ ein Gitterpunkt der ersteren, $(r, s)$ ein Gitterpunkt der letzteren Art auf der Begrenzung des Körpers \FR{6-109}{(109)}. Wir wenden auf $\xi$, $\eta$ die Transformation
\FA{6-110}\[\begin{aligned} x &= pX + rY, \\ y &= qX + sY \end{aligned} \tag{110}\]
an und dadurch mögen diese Formen bzw. in
\FA{6-111}\[\begin{aligned} \Xi &= \lambda(X + \varrho Y), \\ \Eta &= \mu(\sigma X + Y) \end{aligned} \tag{111}\]
übergehen; hierin ist dann
\FA{6-112}\[|\lambda| = 1, \quad |\mu| = 1, \quad |\varrho| < 1, \quad |\sigma| < 1. \tag{112}\]
Nach den Ausführungen in \Go{\Here-77}{§ 8} dürfen wir dabei $ps - qr = 1$ oder $= 1 - j$ annehmen; eine Bemerkung in \Go{\Here-75}{§ 6}, die dort an die mit \FR{6-112}{(112)} gleichlautenden Ungleichungen \FR{6-53}{(53)} anknüpfte, kann hier genau wiederholt werden und es ist danach hier von vornherein ausgeschlossen, daß $ps - qr$ mit 2 assoziiert wäre.

Es stellt sich nunmehr ferner heraus, daß \emph{der Fall $ps - qr = 1 - j$ bei der gegenwärtigen Aufgabe überhaupt nicht in Frage kommt.} Machen wir nämlich die Annahme $ps - qr = 1 - j$ und setzen zudem noch, was keine eigentliche Beschränkung ist (vgl. \Go{\Here-p-223}{S. 223}),
\[p \equiv -r, \quad q \equiv -s \pmod{1-j}\]
voraus, dann müssen, damit \FR{6-109}{(109)}, oder was dasselbe ist,
\[\max(|X + \varrho Y|, \quad |\sigma X + Y|) \leq 1\]
einen $M$-Körper vorstelle, zufolge \FR{6-100}{(100)} insbesondere auch die drei Ungleichungen
\FA{6-113}\[\max\left( |\theta + \varrho|, \quad \left| \sigma + \frac{1}{\theta} \right| \right) \geq \sqrt{3} \qquad (\theta = 1, j, j^2) \tag{113}\]
erfüllt sein. Indem wir noch eventuell $Y$ durch $jY$ oder $j^2Y$ ersetzen und auch überdies in allen vorliegenden Beziehungen (auch im Werte von $ps - qr$) $i$ mit $-i$ vertauschen können, ohne daß dadurch die hier wesentlichen Umstände eine Änderung erfahren, dürfen wir $\varrho$ in der komplexen Größenebene von vornherein auf den Sektor $AOC$ (das letzte Sechstel) des Einheitskreises (\Go{\Here-fig-78}{Fig. 78}) verweisen, wobei der Bogen $CA$ vom Bereiche des $\varrho$ wegen \FR{6-112}{(112)} auszu\Pg{229}schließen ist. Nun lassen sich die drei Bedingungsungleichungen \FR{6-113}{(113)} folgendermaßen aussprechen: so oft für $\theta = 1, j, j^2$ die Ungleichung
\[|\theta + \varrho| < \sqrt{3}\]
statthat, d. h. $\varrho$ innerhalb des Kreises um $-\theta$ vom Radius $\sqrt{3}$ sich befindet, muß jedesmal gleichzeitig
\[\left|\sigma + \frac{1}{\theta}\right| \geq \sqrt{3}\]
sein, d. h. $\sigma$ außerhalb oder auf der Peripherie des Kreises um $-\frac{1}{\theta}$ vom Radius $\sqrt{3}$ liegen. Nun befindet sich $\varrho$, so lange es sich in dem ihm zugewiesenen Bereiche $AOC$ bewegt, stets im Inneren des Kreises um $-j$ vom Radius $\sqrt{3}$, wie des Kreises um $-j^2$ vom Radius $\sqrt{3}$; also dürfte $\sigma$ insbesondere weder im Inneren des Kreises um $-j^2$ vom Radius $\sqrt{3}$, noch im Inneren des Kreises um $-j$ vom Radius $\sqrt{3}$ liegen; da aber andererseits $\sigma$ nach \FR{6-112}{(112)} auf das Innere des Einheitskreises verwiesen ist und der Einheitskreis von den soeben genannten zwei Kreisen vollständig überdeckt wird, so wäre für $\sigma$ danach im vorliegenden Falle überhaupt kein Wert zulässig. Die Beziehung $ps - qr = 1 - j$ kann folglich unter den gegenwärtig postulierten Umständen gar nicht eintreten.
\Figs{\Fig{78}{Ein punktierter Einheitskreis um den Punkt $O$ mit den als kleine Kreise gezeichneten Punkten $1$ (zugleich $A$), $-j^2$, $j$, $-1$, $j^2$ und $-j$ (zugleich $C$), dem stark ausgezogenen Sektor $AOC$, dessen Bogen $CA$ innen schraffiert ist, der punktierten Strecke von $-1$ nach $O$ und zwei punktierten Bogen von $-1$ nach $-j^2$ und von $-1$ nach $-j$.}}

Wir dürfen nunmehr $ps - qr = 1$ voraussetzen. Indem wir diesmal die Formeln \FR{6-90}{(90)}, \FR{6-91}{(91)} und den Text hierzu heranziehen, stehen wir jetzt vor der Aufgabe, $|\Delta| = |1 - \varrho\sigma|$ derart zu einem Minimum zu machen, daß gleichzeitig die 18 Bedingungsungleichungen
\FA{6-114}\[\max(|X + \varrho Y|, \quad |\sigma X + Y|) \geq 1 \tag{114}\]
für
\[X, Y = \varepsilon, 1;\ \varepsilon(1 - j), 1;\ \varepsilon, 1 - j \qquad (\varepsilon = \pm 1, \pm j, \pm j^2)\]
erfüllt sind. Da wir dabei $\varrho$, $\sigma$ durch ein beliebiges anderes der Größenpaare $\varepsilon\varrho$, $\frac{\sigma}{\varepsilon}$ und ferner $i$ durch $-i$ uns ersetzt denken können, so können wir infolgedessen $\varrho$ mit einem Arkus $\geq -\frac{\pi}{6}$ und $\leq 0$ annehmen, also $\varrho$ auf den Sektor $AOB$ (das letzte Zwölftel) des Einheitskreises, mit Ausschluß des Bogens $BA$, verweisen (\Go{\Here-fig-79}{Fig. 79}).
\Figs{\Fig{79}{Der Einheitskreis um $O$ mit den Punkten $1$ ($A$) rechts, dann gegen den Uhrzeigersinn $-j^2$, $j$ ($K$), $-1$ ($L$), $j^2$ ($M$), $-j$ ($N$) und $B$; er ist längs $KLMN$ und $BA$ innen schraffiert, sonst punktiert. Der stark ausgezogene Sektor $AOB$ wird durch einen oben schraffierten Bogen $OA$ in die Teile I (oben) und II (unten) zerlegt. Dünn ausgezogene Bogen $OK$, $OM$ und $ON$ begrenzen links den Bereich (I II) und unten den Bereich (II); weitere Kreisbogen durch $O$ sind punktiert.}}

Vom Werte $\varrho = 0$, wofür alle Ungleichungen \FR{6-114}{(114)} erfüllt sind und $1 - \varrho\sigma = 1$ ist, mag vorderhand abgesehen werden.

Die Bedingungen \FR{6-114}{(114)} besagen nun: so oft eine der Ungleichungen \Pg{230}
\[|\varepsilon + \varrho| < 1, \quad |\varepsilon(1 - j) + \varrho| < 1, \quad |\varepsilon + \varrho(1 - j)| < 1\]
statthat, soll jedesmal gleichzeitig, mit dem nämlichen Werte des $\varepsilon$, bzw. die Ungleichung
\[|\varepsilon\sigma + 1| \geq 1, \quad |\varepsilon(1 - j)\sigma + 1| \geq 1, \quad |\varepsilon\sigma + 1 - j| \geq 1\]
erfüllt sein, --- mit anderen Worten: so oft $\varrho$ im Inneren eines der Kreise um $-\varepsilon$ vom Radius $1$, um $-\varepsilon(1 - j)$ vom Radius $1$, um $-\frac{\varepsilon(1 - j^2)}{3}$ vom Radius $\frac{1}{\sqrt{3}}$ zu liegen kommt, soll zu gleicher Zeit $\sigma$ außerhalb oder auf der Peripherie des bzw. entsprechenden unter den Kreisen um $-\frac{1}{\varepsilon}$ vom Radius $1$, um $-\frac{1 - j^2}{3\varepsilon}$ vom Radius $\frac{1}{\sqrt{3}}$, um $-\frac{1 - j}{\varepsilon}$ vom Radius $1$ liegen.

Was zunächst die sechs Kreise um die Punkte $-\varepsilon$ vom Radius $1$ betrifft (\Go{\Here-fig-79}{Fig. 79}), so haben diejenigen um $j$, $-1$, $j^2$ überhaupt keinen inneren Punkt mit dem Bereiche $OAB$ der Größe $\varrho$ gemein und geben daher hier zu keiner Beschränkung des $\sigma$ Anlaß. Die Kreise um $1$ und um $-j$ vom Radius $1$ schließen den Bereich des $\varrho$ (von $\varrho = 0$ eben abgesehen) vollständig in sich ein, folglich darf hier $\sigma$ jedenfalls nicht im Inneren der Kreise um $1$ und um $-j^2$ vom Radius $1$ liegen und ist demnach nur auf die Partie $OKLMNO$ des Einheitskreises, mit Ausschluß des Bogens $KLMN$, verwiesen. Der Kreis um $-j^2$ vom Radius $1$ endlich teilt den Bereich des $\varrho$ in zwei Partien, von denen wir die obere $OAO$ kurz mit I, die untere $OBAO$ kurz mit II bezeichnen wollen, wobei wir den Bogen $OA$ der Partie II zuzuzählen haben. Befindet sich alsdann $\varrho$ im Bereiche I, so darf $\sigma$ nicht im Inneren des Kreises um $-j$ vom Radius $1$ liegen, wird also bloß auf das Kreisdreieck $MOK$, mit Ausschluß des Bogens $KM$, verwiesen; liegt dagegen $\varrho$ im Bereiche II, so bleibt für $\sigma$ der volle vorhin angetroffene Bereich $OKLMNO$ in Geltung.
\Figs{\Fig{80}{Der Einheitskreis um $O$ mit den Punkten $1$ ($A$) rechts, dann gegen den Uhrzeigersinn $-j^2$, $j$ ($K$), $-1$ ($L$), $j^2$ ($M$), $-j$ ($N$) und $B$. In den stark ausgezogenen Sektor $AOB$ schneidet von $A$ bis zur Seite $OB$ ein schraffierter Kreisbogen ein; auch der Bogen $AB$ ist innen schraffiert. Strichpunktiert ist der Bereich $OKLMNO$ umrandet; punktiert sind Kreisbogen zwischen den benachbarten der sechs Punkte auf dem Kreis und ein Bogen von $-j^2$ über $O$ nach $A$ um den durch ein Kreuz bezeichneten Punkt $\frac{1-j^2}{3}$. Außerhalb des Kreises liegen die sechs Punkte $j-j^2$ oben, $1-j^2$ und $1-j$ rechts, $j^2-j$ unten, $j^2-1$ und $j-1$ links.}}

\Pg{231}Von den weiteren sechs Kreisen für $\varrho$, d. i. um die Punkte $-\varepsilon(1 - j)$ mit Radien $1$ (\Go{\Here-fig-80}{Fig. 80}), trifft bloß ein einziger, der Kreis um $1 - j$, den Sektor $AOB$; bei einer gewissen Lage von $\varrho$ dürfte also $\sigma$ nicht im Inneren des Kreises um $\frac{1 - j^2}{3}$ vom Radius $\frac{1}{\sqrt{3}}$ liegen; letzteres ist aber bereits von selbst ausgeschlossen, sowie $\sigma$ im Bereiche $OKLMNO$ bleibt.

Von den sechs Kreisen um die Punkte $\frac{-\varepsilon(1 - j^2)}{3}$ mit Radien $\frac{1}{\sqrt{3}}$ endlich (\Go{\Here-fig-81}{Fig. 81}) haben nur diejenigen für $\varepsilon = -j^2, j, -1$, d. h. die Kreise um $\frac{j^2 - j}{3}$, $\frac{1 - j}{3}$, $\frac{1 - j^2}{3}$, innere Punkte mit dem Sektor $AOB$ gemein; der Bereich $OKLMNO$ des $\sigma$ aber tritt von selbst nirgends in das Innere der zugehörigen unter den Kreisen um $\frac{-(1 - j)}{\varepsilon}$, also der Kreise um $j - j^2$, $1 - j^2$, $1 - j$ von Radien $1$, und daher entspringt hierdurch ebenfalls keine neue Bedingung für $\sigma$.
\Figs{\Fig{81}{Der Einheitskreis um $O$ mit den Punkten $1$ ($A$) rechts, dann gegen den Uhrzeigersinn $-j^2$, $j$ ($K$), $-1$ ($L$), $j^2$ ($M$), $-j$ ($N$) und $B$. Im stark ausgezogenen Sektor $AOB$ gehen zwei schraffierte Kreisbogen von $O$ und von $A$ zum Punkte $\frac{1-j}{3}$ auf der Seite $OB$; auch der Bogen $AB$ ist innen schraffiert. Strichpunktiert ist der Bereich $OKLMNO$ umrandet, punktiert sind Kreisbogen durch $O$ um die sechs Punkte $\frac{1-j^2}{3}$, $\frac{j-j^2}{3}$, $\frac{j-1}{3}$, $\frac{j^2-1}{3}$, $\frac{j^2-j}{3}$, $\frac{1-j}{3}$. Außerhalb des Kreises liegen die Punkte $j-j^2$ oben, $1-j^2$ rechts oben und $1-j$ rechts unten.}}

Um jetzt die untere Grenze von $|1 - \varrho\sigma|$ zu ermitteln, denken wir uns zunächst den Wert $\varrho$ in einem Punkte des Sektors $AOB$ festgehalten, wobei wir den Wert $\varrho = 0$, wie schon gesagt, vorderhand ausschließen wollen, und haben dann die Lage von $\sigma$ in dem dieser Größe jeweils zukommenden Bereiche so zu bestimmen, daß der Abstand $\left|\frac{1}{\varrho} - \sigma\right|$ der Punkte $1/\varrho$ und $\sigma$ möglichst klein wird. Aus den Bereichen I, II für $\varrho$ ergeben sich durch Inversion die entsprechenden Bereiche für $1/\varrho$ (\Go{\Here-fig-82}{Fig. 82}); der Radius $AO$ geht dabei in seine Fortsetzung von $A$ nach $\infty$ über, der Strahl $OB$ von $0$ nach $e^{-\frac{i\pi}{6}}$ geht in den Strahl $B'_{\infty}B'$ von $\infty$ nach $e^{\frac{i\pi}{6}}$ über und der Kreisbogen $AO$, welcher in $O$ den Radius $OB$ berührt, verwandelt sich in den zu $B'B'_{\infty}$ parallelen Strahl $AH_{\infty}$. Sonach transformieren sich die Bereiche I, II für $\varrho$ bzw. in die von $H_{\infty}AA_{\infty}$, $B'_{\infty}B'AH_{\infty}$ begrenzten Bereiche für $1/\varrho$, die wir bzw. mit I*, II* bezeichnen wollen; dabei sind die Punkte des Bogens $AB'$ von diesen letzteren Bereichen auszuschließen und die Punkte auf dem Strahl $AH_{\infty}$ nur \Pg{232}dem Bereiche II* zuzuzählen.\footnote{Die Schraffierung neben dem Strahle $AH_{\infty}$ sollte in der Figur nach der Seite von I* hin angebracht sein.} Mit Hilfe analoger Überlegungen, wie wir solche für den Fall des Zahlkörpers von $i$ im \Go{\Here-75}{§ 6} angestellt haben, erkennen wir nun aus \Go{\Here-fig-82}{Fig. 82}, daß wenn $1/\varrho$ irgendwo in I* oder II* festgehalten wird, bei der hier zulässigen Variation von $\sigma$ für ein Minimum bzw. für eine untere Grenze von $|1 - \varrho\sigma| = |\varrho| \left|\frac{1}{\varrho} - \sigma\right|$ erforderlich ist, daß zunächst $\sigma$ auf einen der Bogen $OK$, $OM$, $ON$ rücke, und weiterhin auf $O$ falle, bzw. nach einem der Bogen-Endpunkte $K$, $M$, $N$ hinrücke. Der Punkt $M$ fällt aber dabei außer Betracht, weil der Radius $MN$ den Bereich für $1/\varrho$ auf derselben Seite wie den Bogen $MO$ läßt; ferner steht $K$ von einem beliebigen Punkte in I* oder II* immer weiter als $O$ ab und endlich steht $N$ von einem beliebigen Punkte in II* (der Bereich I* für $1/\varrho$ kommt bei der Annäherung von $\sigma$ an $N$ nicht in Betracht) niemals weniger als $O$ ab. Somit ist $\left|\frac{1}{\varrho} - \sigma\right|$ für alle hier in Frage kommenden $\sigma$ größer, als für $\sigma = 0$. Darnach besitzt also $|1 - \varrho\sigma|$ den Wert $1$ als Minimum und tritt dieser Wert nur ein, wenn $\sigma = 0$ ist, oder aber, da $\varrho$ und $\sigma$ hier gleichberechtigt sind, wenn $\sigma = 0$ oder $\varrho = 0$ ist, welch letzterer, vorhin ausgeschlossener Wert des $\varrho$ hiermit ebenfalls zur Geltung kommt.
\Figs{\Fig{82}{Der Einheitskreis um $O$ mit den Punkten $1$ ($A$) rechts, dann gegen den Uhrzeigersinn $e^{\frac{i\pi}{6}}$ ($B'$), $-j^2$, $j$ ($K$), $-1$ ($L$), $j^2$ ($M$), $-j$ ($N$) und $e^{-\frac{i\pi}{6}}$ ($B$); er ist längs $KLMN$ und $BA$ innen schraffiert. Der stark ausgezogene Sektor $AOB$ wird durch einen Bogen $OA$ in die Teile I (oben) und II (unten) zerlegt, und die dünnen Bogen $OK$, $OM$, $ON$ begrenzen links den Bereich (I II) und unten den Bereich (II). Rechts außerhalb gehen gestrichelte Strahlen mit Pfeilen von $A$ nach $A_{\infty}$, von $A$ nach $H_{\infty}$ und von $B'$ nach $B'_{\infty}$; zwischen den beiden ersten liegt der Bereich I*, zwischen den beiden letzten der Bereich II*, den am Kreise der gestrichelte Bogen $AB'$ begrenzt. Ein punktierter Strahl geht von $B$ nach rechts unten.}}

\setcounter{footnote}{0}\PaperStart{80}{§ 11. Endgültige Formulierung des Satzes über zwei binäre lineare Formen für K(j)}
\SecTitle{§~11.}{Endgültige Formulierung des Satzes über zwei binäre lineare Formen für $K(j)$.}

Indem wir nun zu dem in \Go{\Here-79}{§ 10} aufgeworfenen Problem in dessen ursprünglicher Formulierung zurückkehren, sehen wir, daß wenn $\Delta$ wie vorhin die (nicht verschwindende) Determinante der Formen $\xi, \eta$ in \FR{6-106}{(106)} bedeutet, für den Parameter $M$ des zum Körper
\[|\xi| \leq 1, \quad |\eta| \leq 1\]
gehörigen $M$-Körpers stets \Pg{233}
\[\frac{M}{|\sqrt{\Delta}|} = \frac{1}{|1 - \varrho\sigma|}\Sic{28} \leq 1\]
gilt, wobei das Gleichheitszeichen rechts dann und nur dann eintritt, wenn $\varrho = 0$ oder $\sigma = 0$ oder beides der Fall ist, d. h. der Bedeutung von $\varrho, \sigma$ gemäß (vgl. \Go{\Here-p-228}{S. 228}), wenn eine ganzzahlige Substitution \FR{6-110}{(110)} von der Determinante $1$ existiert, welche $\xi$ in einen Ausdruck $|\sqrt{\Delta}| e^{i\omega} X$ oder $\eta$ in einen Ausdruck $|\sqrt{\Delta}| e^{i\omega} Y$ mit irgend welchem reellen $\omega$ überführt. Mit Rücksicht auf die Bedeutung von $M$ gewinnen wir nunmehr hieraus den folgenden Satz, durch welchen das Ergebnis des \Go{\Here-78}{§ 9} wesentlich vertieft wird:

\AtKey{\Here-th-t-LXIV}LXIV. \emph{Sind}
\[\begin{aligned} \xi &= \alpha x + \beta y, \\ \eta &= \gamma x + \delta y \end{aligned}\]
\emph{zwei lineare Formen in zwei komplexen Variabeln $x, y$ mit beliebigen komplexen Koeffizienten $\alpha, \beta, \gamma, \delta$ und nicht verschwindender Determinante $\Delta = \alpha\delta - \beta\gamma$, so gibt es im Körper von $j = \frac{-1 + \sqrt{-3}}{2}$ stets ganze Zahlen $x, y$, die nicht beide verschwinden und für welche}
\[|\xi| \leq |\sqrt{\Delta}|, \quad |\eta| \leq |\sqrt{\Delta}|\]
\emph{wird. Es lassen sich im allgemeinen sogar ganze Zahlen $x, y$ in diesem Körper finden, die nicht beide verschwinden und}
\[|\xi| < |\sqrt{\Delta}|, \quad |\eta| < |\sqrt{\Delta}|\]
\emph{hervorbringen; eine Ausnahme bilden nur die Fälle, wo wenigstens eine der Formen $\xi, \eta$ von der Gestalt $|\sqrt{\Delta}| e^{i\omega}(-qx + py)$ ist und darin $p, q$ ganze teilerfremde Zahlen im Körper von $j$ sind und $\omega$ irgend eine reelle Größe ist.}

Es fällt hier die merkwürdige Tatsache auf, daß dieser Satz und der darin ausgesprochene Grenzfall einen wesentlich anderen Charakter tragen, als der ihnen in der Theorie des Körpers von $i$ entsprechende Satz und Grenzfall, die in \Go{\Here-76}{§ 7} formuliert worden sind.

Von den Sätzen \Go{\Here-th-t-LXII}{LXII} und \Go{\Here-th-t-LXIV}{LXIV} aus gelangen wir durch die Spezialisierung $\gamma = 0$ zu Aufschlüssen, betreffend die Annäherung an eine beliebige komplexe Größe $-\beta/\alpha$ durch Quotienten $x/y$ von ganzen im Körper von $i$ bzw. im Körper von $j$ gelegenen Zahlen; wir erhalten dadurch Theoreme, die dem Theoreme \Go{\Here-th-t-I}{I} über die Annäherung an eine reelle Größe durch rationale Zahlen an die Seite zu stellen sind.

\Pg{234}Wir sind damit am Schlusse der Vorlesung angelangt; werfen wir noch einen kurzen Rückblick auf das von uns hier Erreichte.

Als Ausgangspunkt nahmen wir in \Go{\Here-C1}{Kap. I} ein elementares Ordnungsprinzip; durch dasselbe wurden wir bereits, allerdings etwas umständlich, zu der Wahrnehmung geführt, daß in bezug auf die Werte linearer Ausdrücke bei ganzzahligen Veränderlichen gewisse allgemeine Schranken sich aufstellen lassen. Gerade die verhältnismäßige Weitläufigkeit der anfangs erforderlichen Hilfsbetrachtungen war danach angetan, die Einfachheit der später zu befolgenden geometrischen Methoden ins rechte Licht zu setzen.

Nunmehr entwarfen wir das geometrische Bild des Zahlengitters. Uns erwuchs als eine Hauptaufgabe, die Verteilung dieses Gitters im Raume schärfer zu erfassen. Dazu bedienten wir uns des Hilfsmittels, daß wir Körper konstruierten, die den einzelnen Gitterpunkten zugeordnet waren und den Raum nirgends mehrfach überdeckten. Betrachtungen dieser Art sind übrigens, wie ich nicht unterlassen möchte zu erwähnen, auch für die physikalischen Theorien über die Struktur der Kristalle von Wert.

Wir variierten die Form der Körper in mannigfacher Weise und gelangten dadurch zu einer Fülle von speziellen Theoremen. Als deren gemeinsamen Charakter können wir es --- in ungefähren Umrissen --- hinstellen, daß sie angenäherte Auflösungen von Gleichungen darbieten, wobei die eingehenden Konstanten irgend welche Größen sein können, die Unbekannten aber ganzzahlig werden sollen. Ich möchte hiernach die ganze Klasse der von uns gewonnenen Ungleichungen mit dem Namen \emph{\Example{14}Diophantische Approximationen} belegen, wie man ja Gleichungen mit zu bestimmenden ganzen oder rationalen Werten für die Unbekannten nach Diophant zu benennen pflegt.

Wir wandten uns weiter dem allgemeinen Begriffe der algebraischen ganzen Zahl zu. Wir erkannten das Zahlengitter als ein die Auffassung äußerst erleichterndes Bild der Gesamtheit der ganzen Zahlen in einem algebraischen Zahlkörper und wir betraten damit das wichtigste Anwendungsgebiet der diophantischen Approximationen.

Mittels gewisser solcher Approximationen gelangen uns anschauliche Beweise für die Existenz der Einheiten, für die Endlichkeit der Anzahl der Idealklassen in einem algebraischen Zahlkörper. Es war nun ein Leichtes, zu dem fundamentalen Satze von der eindeutigen Zerlegbarkeit der Ideale in Primideale vorzudringen.

Alle Theoreme hier wiesen \emph{einen} Ursprung auf, wir schöpften sie aus einer gemeinsamen, sehr durchsichtigen Quelle, die ich als das \emph{Prinzip der zentrierten konvexen Körper im Zahlengitter} bezeichnen möchte.

\Pg{235}Nun sind wir in der Tat eine Strecke Wegs in das Reich der heutigen Zahlentheorie eingedrungen. Wir können daran denken, uns auf diesem Boden zu akklimatisieren. Zunächst würde der Aufbau der Ideale aus Primidealen tiefer zu erforschen sein. Der Zusammenhang der Einheiten und die Einteilung der Ideale in Klassen sind die wertvollsten Geräte für diese weitere Arbeit, in deren Verfolg sich wunderbare Zusammenhänge zwischen der Zahlentheorie und der Theorie der Funktionen offenbaren.

\setcounter{footnote}{0}\PaperStart{81}{Berichtigungen}
\FrontTitle{\Pg{236}Berichtigungen.}

\Go{\Here-p-19}{Seite 19}, Zeile 20 ist vor „Wertesystemen“ einzuschalten „von $(0, 0, 0)$ verschiedenen“.

\Go{\Here-p-52}{Seite 52}, Zeile 22 ist „als Mittelpunkt“ zu streichen.

\Go{\Here-p-55}{Seite 55}, Zeile 12 v. u. ist „hat \ldots{} nur dann statt“ durch „ist \ldots{} noch entbehrlich außer“ zu ersetzen.

\Go{\Here-p-58}{Seite 58} ist von Zeile 4 die Bemerkung „$(1 < p < 2)$“ nach Zeile 3 darüber zu rücken.

\Go{\Here-p-89}{Seite 89}, Zeile 2 lies „als Eckpunkt enthält“ statt „zum Mittelpunkt hat“.

\Go{\Here-p-154}{Seite 154}, Zeile 10 v. u. lies „$2 - \sqrt{-6}$“ statt „$-\sqrt{-6}$“.

\Go{\Here-p-171}{Seite 171}, Zeile 12 lies „$\mathfrak{c}$“ statt „$\mathfrak{a}$“.

\clearpage\endgroup
\begingroup\EnterEnglish
\bookmark[dest=\DestPrefix en-1,level=0]{English: AI translation}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Dedication}
\DedicTitle{\Pg{III}DEDICATED\\ TO MR.\\ HEINRICH WEBER\\ PROFESSOR AT STRASBOURG IN ALSACE\\ WITH HEARTFELT ADMIRATION}

\setcounter{footnote}{0}\PaperStart{2}{Foreword}
\FrontTitle{\Pg{V}Foreword.}

The wellspring of all mathematics is the integers. I do not mean this merely in the traditional sense that the concept of the continuum, too, is derived from the consideration of discrete sets. Rather, in saying this I have in mind results of more recent date. The mastery of the exponential function through cyclotomy and the grasp of elliptic functions by means of modular equations give us confidence that the deepest connections in analysis are arithmetical in nature. This confidence has already borne fruit. Nevertheless the theories that are one day to turn such presentiments into certainty are still far from being common property. Outside a small circle of German mathematicians, number theory has been little cultivated, little advanced, in the last few decades.

How can it be that so many people feel hardly a breath of the peculiar moods that number theory awakens? The creations of a Gauss and of the other great ones are too sublime. For those who would like not only to be edified but to be delighted too, there are too few melodies in this mighty music that steal easily into the ear. Perhaps followers for the pure doctrines of arithmetic could sooner be won by the method of the Salvation Army.

Reflections like these led me to a kind of metamorphosis of the classical course in number theory. In a short lecture course that I gave in the winter semester of 1903/4 and kept thoroughly elementary, I brought geometric and analytic problems to the fore and yet went quite far into the theory of algebraic \Example{67}number fields. I had intended from the outset to publish the lectures, which also contained much that was new. Other work delayed publication. Dr. A. Axer, one of my listeners at the time, took great care in writing up the lectures then and added a final chapter from notes in a manuscript of mine. I owe him a great debt of thanks for his valuable and faithful help.

\KOpening{C1}{1}{\Pg{1}Chapter One.}{Applications of an elementary principle.}{Chapter One. Applications of an elementary principle}

The considerations in this chapter will rest on a simple principle of which Dirichlet in his day made several profound applications. It reads:

\emph{If $n+1$ things are distributed in any way among $n$ compartments, then at least one compartment must receive more than one thing.}

\setcounter{footnote}{0}\PaperStart{3}{§ 1. The notion of the nearest integer}
\SecTitle{§~1.}{The notion of the nearest integer.}

We represent the system of rational integers in the usual way by a scale of equally spaced points on an unbounded line (\Go{\Here-fig-1}{Fig. 1}), and let us agree to include in each of the resulting intervals of absolute length 1 only the left endpoint, say. Then every point of the line falls into \emph{one} definite interval, so that for any given real quantity $a$ there is a unique pair of consecutive integers $x_0$ and $x_0+1$ such that
\FA{1-1}\[x_0 \leq a < x_0+1 \quad \text{or} \quad 0 \leq a-x_0 < 1. \tag{1}\]
The number $x_0$\Sic{1}, \emph{the next integer to the left of $a$}, is called the \emph{greatest integer contained in $a$} and is denoted, following Gauss, by $[a]$.
\Figs{\Fig{1}{A horizontal line with tick marks at $-2$, $-1$, $0$, $1$, $2$ and, farther to the right, at $x_0$ and $x_1$; between $x_0$ and $x_1$ a longer mark labeled $a$.}}

If, on the other hand, we include the right endpoint of each interval and not the left, then to any given $a$ there correspond uniquely two integers $x_1-1$ and $x_1$ such that
\FA{1-2}\[x_1-1 < a \leq x_1 \quad \text{or} \quad 0 \leq x_1-a < 1; \tag{2}\]
$x_1$ is then \emph{the next integer \Example{12}to the right of $a$.}

$x_0$ and $x_1$ are evidently the endpoints of \emph{one} interval, except when $a$ is an integer and $x_0$ and $x_1$ therefore coincide at $a$.

\Pg{2}It is also evident that $a$ is either an integer, or at an absolute distance of less than $\frac{1}{2}$ from one and only one endpoint of the interval in which it lies, or at a distance of $\frac{1}{2}$ from each endpoint. So for every $a$ there is an integer $x$ such that
\FA{1-3}\[|x-a| \leq \frac{1}{2}. \tag{3}\]
It is uniquely determined, except when $a \pm \frac{1}{2}$ are integers and $x$ can therefore take two values. Let us call it the \Example{13}nearest integer in absolute distance, or simply \emph{the nearest integer to $a$}.

\setcounter{footnote}{0}\PaperStart{4}{§ 2. Approximation to an arbitrary real quantity}
\SecTitle{§~2.}{\Example{2}Approximation to an arbitrary real quantity.}

If $a$ is any given real quantity and $y$ a positive integer, then, by what we just said, to $ay$ there corresponds an integer $x$ (in some cases there are two numbers $x$) such that
\FA{1-4}\[|x-ay| \leq \frac{1}{2} \quad \text{or} \quad \left|\frac{x}{y}-a\right| \leq \frac{1}{2y}. \tag{4}\]
The latter inequality says that we can find a rational number with denominator $y$ whose difference from $a$ does not exceed $\frac{1}{2y}$ in absolute value. In this way we can come as close as we please to the quantity $a$ by rational numbers, simply by taking $y$ large enough.

The following reflection leads to a stronger approximation: We divide the interval $\overline{01}$ into $t$ equal subintervals ($t \geq 2$). If we include the left endpoint but not the right in each, they are entirely separate from one another and together make up the whole segment $\overline{01}$, in which too we count only the left endpoint 0, not the right endpoint 1 (\Go{\Here-fig-2}{Fig. 2}). So every quantity $\xi$ lying in this segment must satisfy one and only one of the following inequalities:
\FA{1-5}\[0 \leq \xi < \frac{1}{t}, \quad \frac{1}{t} \leq \xi < \frac{2}{t}, \quad \cdots, \quad \frac{t-1}{t} \leq \xi < 1. \tag{5}\]
Now let $x$ be the next integer to the right of $ay$:
\[0 \leq x-ay < 1;\]
then $x-ay$ must satisfy one of the inequalities \FR{1-5}{(5)}. We let $y$ run through the values $0, 1, 2, \cdots, t$. Since the resulting $t+1$ quantities $x-ay$ have to fit into the $t$ subintervals, by the principle stated \Pg{3}at the head of this chapter there must be at least one subinterval that takes in more than one of these quantities. Let this be, say, the $h$-th subinterval, and let $x'-ay'$, $x''-ay''$ be two of the quantities it contains. Then
\[\frac{h-1}{t} \leq x'-ay' < \frac{h}{t}, \quad \frac{h-1}{t} \leq x''-ay'' < \frac{h}{t}.\]
Here let $y'' > y'$. Subtracting the inequalities, we get
\[-\frac{1}{t} < x''-x'-a(y''-y') < \frac{1}{t}.\]
If we set
\[x''-x' = x, \quad y''-y' = y,\]
where $y$ is evidently one of the numbers $1, 2, \cdots, t$, then we have
\[|x-ay| < \frac{1}{t} \quad \text{or} \quad \left|\frac{x}{y}-a\right| < \frac{1}{ty},\]
and a fortiori
\FA{1-6}\[\left|\frac{x}{y}-a\right| < \frac{1}{y^2}. \tag{6}\]
These formulas give the following theorem:
\Figs{\Fig{2}{A horizontal segment from $0$ to $1$ with tick marks at $1/t$, $2/t$, $3/t$, an unlabeled tick mark farther to the right, and tick marks at $\frac{t-2}{t}$ and $\frac{t-1}{t}$.}}

\AtKey{\Here-th-t-I}I. \emph{For an arbitrary quantity $a$ and a positive integer $t$, we can find at least one pair of integers $x$, $y$, the latter between 1 and $t$ inclusive, such that $|x-ay| < 1/t$.}

We have now found a rational number $x/y$ that comes within less than $1/y^2$ of the quantity $a$ in absolute value, an approximation of higher order than the preceding one.

\setcounter{footnote}{0}\PaperStart{5}{§ 3. Application to linear Diophantine equations}
\SecTitle{§~3.}{Application to linear \Example{15}Diophantine equations.}

Let $R$, $S$, $r$, $s$ be positive integers, with $R/S = r/s$, and suppose that $r$ and $s$ express this ratio in the smallest possible integers. Then the last theorem gives a simple proof of the existence of solutions to the linear Diophantine equation
\FA{1-7}\[sX-rY = 1. \tag{7}\]
For $s = 1$ the solution $X = 1$, $Y = 0$ is plain, so let us suppose $s > 1$. We apply the theorem just mentioned with $a = r/s$, $t = s-1$. Then there is a fraction $x/y$, with $1 \leq y \leq s-1$, that satisfies the following inequality:
\[\left|\frac{x}{y}-\frac{r}{s}\right| < \frac{1}{(s-1)y},\]
or
\[|sx-ry| < 1+\frac{1}{s-1},\]
\Pg{4}or again, since $1/(s-1)$ is at most 1 and the left side is an integer,
\[|sx-ry| \leq 1.\]
The quantity on the left must therefore be either $= 0$ or $= 1$. It cannot be the former, since $r/s$ is expressed in the smallest integers, whereas here $y \leq s-1$. So we must have
\[|sx-ry| = 1,\]
or, if $\varepsilon$ denotes the sign of the number $sx-ry$,
\[\varepsilon(sx-ry) = 1.\]
This gives us a solution to the proposed equation, namely
\FA{1-8}\[X = \varepsilon x, \quad Y = \varepsilon y. \tag{8}\]
Now if we set $R = dr$, $S = ds$ and multiply \FR{1-7}{(7)} by $d$, we see that $d$ must be an integer. We call $d$ the \emph{greatest common divisor} of $R$ and $S$, and $r$ and $s$ are called \emph{\Example{63}coprime}.

\setcounter{footnote}{0}\PaperStart{6}{§ 4. Circular arrangement of intervals}
\SecTitle{§~4.}{\Example{68}Circular arrangement of intervals.}

Beside the number line we draw (\Go{\Here-fig-3}{Fig. 3}) a circle of radius $1/2\pi$ that touches it at the origin, and we imagine the two branches of the line, the positive and the negative, wound around the circle in opposite directions. Every point $a$ on the line then maps to a point $b$ on the circumference. At the same time $b$ is the image of all numbers that differ from $a$ by an integer. Thus the integers themselves all map to the origin 0. The arc $0b$, measured in the positive direction, represents the quantity $a-[a]$.

Such a mapping arranges the continuum of all real values along the circumference of a circle; let us call this the \emph{circular arrangement} of the continuum.

Let $t$ quantities $a_1, a_2, \cdots, a_t$ ($t \geq 2$) be given as points on the line. We map them to the circumference as above and denote their images by $b_1, b_2, \cdots, b_t$, in the order in which they appear as we go along the circumference from the origin in the positive direction. Any coincident points are to stand next to one another in this list. Then among \Pg{5}the arcs
\[b_1 b_2,\ b_2 b_3,\ \cdots,\ b_{t-1} b_t,\ b_t b_1\]
into which the circumference is divided, there will be at least one whose length does not exceed $1/t$; say
\FA{1-9}\[0 \leq \operatorname{arc} b_{h-1} b_h \leq \frac{1}{t}. \tag{9}\]
For the \emph{shortest} of all the arcs, only strict inequality can hold on the right, unless all the arcs are of equal length, in which case equality holds for all of them. In the former case, let $a'$, $a''$ be the given quantities that map to $b_{h-1}$ and $b_h$, respectively. Then
\[\operatorname{arc} 0 b_{h-1} = a' - [a'], \quad \operatorname{arc} 0 b_h = a'' - [a''],\]
hence
\[\operatorname{arc} b_{h-1} b_h = a'' - a' + [a'] - [a''].\]
So there is an integer $x = [a'] - [a'']$ that satisfies the inequality
\FA{1-10}\[0 \leq a'' - a' + x < \frac{1}{t}. \tag{10}\]
In the second case we have
\FA{1-11}\[\operatorname{arc} b_{i-1} b_i = \frac{1}{t} \qquad (i = 1, 2, 3, \cdots, t;\ b_0 = b_t), \tag{11}\]
hence for arbitrary $i$, $k$ we have
\[\operatorname{arc} b_i b_k = \frac{k - i}{t},\]
and consequently, for any two $a'$, $a''$ among the given quantities $a$,
\FA{1-12}\[a'' - a' = \frac{l}{t}, \tag{12}\]
where $l$ is an integer, determined in each case, not divisible by $t$.
\Figs{\Fig{3}{A vertical line with tick marks at $+1$, $a$, $0$, $a-1$, $-1$ (from top to bottom) and two arrows pointing upward just to its left; on the left a circle touches the line at the point $0$, the point $b$ is marked on it at the upper left, and two curved arrows along the circle show that it is traversed counterclockwise.}}

This consideration thus gives the following theorem:

\AtKey{\Here-th-t-II}II. \emph{Among $t$ arbitrarily given real quantities $a_1$, $a_2$, $\cdots$, $a_t$, either there is at least one pair, $a'$, $a''$, that, with a suitable choice of the integer $x$, satisfies the inequality}
\[0 \leq a'' - a' + x < \frac{1}{t},\]
\emph{or for every $a'$ there is an $a''$ such that with a suitable choice of the integer $x$ in each case we have}
\FA{1-13}\[a'' - a' + x = \frac{1}{t}. \tag{13}\]

\Pg{6}If, in particular, we take $a_{y+1} = ay\,(y = 0, 1, 2, \cdots, t - 1)$ and denote the quantities corresponding to $a'$ and $a''$ by $ay'$ and $ay''$, respectively, inequality \FR{1-10}{(10)} becomes
\[0 \leq x - a\,(y' - y'') < \frac{1}{t},\]
or, if we set
\[y' - y'' = y \qquad (-(t - 1) \leq y \leq t - 1,\ y \neq 0),\]
\FA{1-14}\[0 \leq x - ay < \frac{1}{t}. \tag{14}\]
Whenever $y$ is negative we reverse the signs, as follows:
\FA{1-15}\[0 \geq -x - a\,(-y) > -\frac{1}{t}. \tag{15}\]
If we then replace $-x$ by $x$ and $-y$ by $y$, the inequalities \FR{1-14}{(14)} and \FR{1-15}{(15)} can be combined into the single inequality
\FA{1-16}\[|x - ay| < \frac{1}{t}, \tag{16}\]
with $y$ a positive number $\leq t - 1$.

Case \FR{1-12}{(12)}, on the other hand, requires here, since zero is bound to occur among the given numbers $ay$, that \emph{all} the other $t - 1$ numbers $ay$ be fractional numbers but that $at$ be an integer. It follows that $a$ itself is a fraction in lowest terms with denominator $t$, and in this case equation \FR{1-13}{(13)} holds, here taking the form
\[x - ay = \frac{1}{t}, \qquad (-(t - 1) \leq y \leq t - 1,\ y \neq 0),\]
or
\FA{1-17}\[|x - ay| = \frac{1}{t}, \qquad (1 \leq y \leq t - 1). \tag{17}\]
Thus Theorem \Go{\Here-th-t-II}{II}, in the case $a_{y+1} = ay\,(y = 0, 1, 2, \cdots, t - 1)$, says essentially the same thing as Theorem \Go{\Here-th-t-I}{I}. The only differences are that the upper bound for $y$ is $t$ there and $t - 1$ here, and that $|x - ay|$ can always be brought below $1/t$ there, but here only apart from the stated exceptional case, in which $|x - ay| = 1/t$.

\setcounter{footnote}{0}\PaperStart{7}{§ 5. Approximate representation of two quantities}
\SecTitle{§~5.}{Approximate representation of two quantities.}

To set about a simultaneous approximation to two given quantities $a$, $b$ by fractions with the same denominator, we take an integer $z$ and let $x$ and $y$ be the next integers to the right of $az$ and $bz$, respectively, so that
\[0 \leq x - az = \xi < 1, \quad 0 \leq y - bz = \eta < 1.\]
\Pg{7}We divide the segment $\overline{01}$, just as in \Go{\Here-4}{§ 2}, into $t$ equal subintervals, so that each of $\xi$ and $\eta$ satisfies one of the inequalities
\[\begin{gathered} 0 \leq \begin{matrix} \xi \\ \eta \end{matrix} < \frac{1}{t}, \quad \frac{1}{t} \leq \begin{matrix} \xi \\ \eta \end{matrix} < \frac{2}{t}, \quad \cdots, \\ \frac{t - 1}{t} \leq \begin{matrix} \xi \\ \eta \end{matrix} < 1.\end{gathered}\]
Now as we let $z$ run through the values $0, 1, 2, \cdots, t^2$, to each $z$ there corresponds a definite pair of quantities $\xi$, $\eta$, and with it a combination of two of these subintervals, the one containing $\xi$ and the one containing $\eta$. Since there are only $t^2$ different combinations of this kind, but $z$ takes $t^2 + 1$ values, there must be at least one combination to which two values of $z$, say $z'$, $z''$, correspond. The corresponding values $\xi'$, $\xi''$ thus fall in one and the same subinterval, and the values $\eta'$, $\eta''$ in one and the same subinterval. Let these be the $h$-th and the $k$-th subintervals, respectively (\Go{\Here-fig-4}{Fig. 4}). Then we have
\[\begin{gathered} \frac{h - 1}{t} \leq \xi' = x' - az' < \frac{h}{t}, \quad \frac{k - 1}{t} \leq \eta' = y' - bz' < \frac{k}{t}, \\ \frac{h - 1}{t} \leq \xi'' = x'' - az'' < \frac{h}{t}, \quad \frac{k - 1}{t} \leq \eta'' = y'' - bz'' < \frac{k}{t},\end{gathered}\]
from which we get by subtraction
\[-\frac{1}{t} < x'' - x' - a\,(z'' - z') < \frac{1}{t}, \quad -\frac{1}{t} < y'' - y' - b\,(z'' - z') < \frac{1}{t},\]
or, if we set
\[x'' - x' = x, \quad y'' - y' = y, \quad z'' - z' = z,\]
\FA{1-18}\[|x - az| < \frac{1}{t}, \quad |y - bz| < \frac{1}{t}, \tag{18}\]
where
\FA{1-19}\[1 \leq z \leq t^2; \tag{19}\]
or again,
\[\left|\frac{x}{z} - a\right| < \frac{1}{tz}, \quad \left|\frac{y}{z} - b\right| < \frac{1}{tz},\]
and a fortiori
\[\left|\frac{x}{z} - a\right| < \frac{1}{z^{\frac{3}{2}}}, \quad \left|\frac{y}{z} - b\right| < \frac{1}{z^{\frac{3}{2}}}.\]
\Figs{\Fig{4}{A square table of three rows and three columns, with the labels $0 \leq \xi < 1/3$, $1/3 \leq \xi < 2/3$, $2/3 \leq \xi < 1$ above the columns and $0 \leq \eta < 1/3$, $1/3 \leq \eta < 2/3$, $2/3 \leq \eta < 1$ to the left of the rows; the middle cell of the first row contains $\xi, \eta$.}}

This gives the following theorem:

\AtKey{\Here-th-t-III}III. \emph{For two arbitrarily given quantities $a$, $b$ and a positive integer $t$, we can always find at least one integer $z$ from $1$} \Pg{8}\emph{to $t^2$ inclusive, together with two other integers $x$, $y$, such that the following inequalities hold simultaneously:}
\[|x - az| < \frac{1}{t}, \quad |y - bz| < \frac{1}{t}.\]

We have thus found rational numbers $x/z$ and $y/z$ that come within less than $1/z^{\frac{3}{2}}$ of the quantities $a$ and $b$, respectively, in absolute value.

It is clear at once how this theorem can be extended to any number of given quantities. In its general form it reads as follows:

\AtKey{\Here-th-t-IIIp}III$'$. \emph{For $n$ given quantities $a_1$, $a_2$, $\ldots$, $a_n$ and a positive integer $t$, we can always find at least one integer $z$ from $1$ to $t^n$ inclusive, together with $n$ other integers $x_1$, $x_2$, $\ldots$, $x_n$, such that} \emph{we have}
\FA{1-20}\[\begin{gathered} |x_i - a_i z| < \frac{1}{t} \ \text{\emph{ and a fortiori }} \ \left|\frac{x_i}{z} - a_i\right| < \frac{1}{z^{1 + \frac{1}{n}}} \\ (i = 1, 2, 3, \ldots, n).\end{gathered} \tag{20}\]

Let us allow equality as well in the inequalities \FR{1-18}{(18)} and write them as follows:
\[|tx - atz| \leq 1, \quad |ty - btz| \leq 1.\]
Adding
\[\left|\frac{z}{t^2}\right| \leq 1\]
as a third inequality by \FR{1-19}{(19)}, we can then formulate Theorem \Go{\Here-th-t-III}{III} as follows:

\AtKey{\Here-th-t-IIIpp}III$''$. \emph{There is at least one system of integral values $x$, $y$, $z$ that do not all vanish at the same time and give the three linear forms}
\FA{1-21}\[\xi = tx - atz, \quad \eta = ty - btz, \quad \zeta = \frac{1}{t^2}\,z \tag{21}\]
\emph{with determinant}
\[\begin{vmatrix} t, & 0, & -at \\ 0, & t, & -bt \\ 0, & 0, & \frac{1}{t^2} \end{vmatrix} = 1\]
\emph{values whose absolute values do not exceed \Example{22}unity.}

This theorem is only a special case of a much more general theorem, which will be the subject of the next few sections.

\setcounter{footnote}{0}\PaperStart{8}{§ 6. A theorem on three ternary linear forms}
\SecTitle{\Pg{9}§~6.}{A theorem on three ternary linear forms.}

The general theorem reads as follows:

\AtKey{\Here-th-t-IV}IV. \emph{For three real linear forms in three variables,}
\FA{1-22}\[\begin{aligned} \xi &= ax + by + cz, \\ \eta &= a'x + b'y + c'z, \\ \zeta &= a''x + b''y + c''z\end{aligned} \tag{22}\]
\emph{with determinant $1$, we can always find integral values $x$, $y$, $z$ that are not all zero and for which}
\FA{1-23}\[|\xi| \leq 1, \quad |\eta| \leq 1, \quad |\zeta| \leq 1. \tag{23}\]

This theorem extends to forms \FR{1-22}{(22)} with any nonzero determinant $\Delta$ if we replace unity in \FR{1-23}{(23)} by $\left|\sqrt[3]{\Delta}\right|$. For once it is established for forms with determinant $1$, if $\xi$, $\eta$, $\zeta$ have determinant $\Delta \neq 0$, it applies to the forms $\xi/\sqrt[3]{\Delta}$, $\eta/\sqrt[3]{\Delta}$, $\zeta/\sqrt[3]{\Delta}$, whose determinant is evidently $1$. There is then an integral system of values $(x, y, z)$ different from $(0, 0, 0)$ for which
\[\left|\frac{\xi}{\sqrt[3]{\Delta}}\right|, \quad \left|\frac{\eta}{\sqrt[3]{\Delta}}\right|, \quad \left|\frac{\zeta}{\sqrt[3]{\Delta}}\right| \leq 1,\]
and hence
\[|\xi|, \quad |\eta|, \quad |\zeta| \leq \left|\sqrt[3]{\Delta}\right|.\]

Three \Example{66}essentially different proofs of Theorem \Go{\Here-th-t-IV}{IV} have become known. One rests on the geometric considerations that led me to the theorem and is very clear, but it presupposes certain geometric concepts that we will take up only in the coming chapters. Hurwitz gave another proof, an arithmetical one (Göttinger Nachrichten, Math.-phys. Kl., 1897, p. 139). The third, which we will develop in the following lines, rests essentially on an idea of Hilbert's.

We first prove the theorem for the following three special forms with determinant $1$:
\FA{1-24}\[\xi = \frac{x}{t_1}, \quad \eta = \frac{y}{t_2}, \quad \zeta = Ax + By + t_1 t_2 z, \tag{24}\]
where $t_1$, $t_2$ are positive integers and $A$, $B$ arbitrary real quantities, and then, by certain considerations of continuity, reduce the general case to this special one.

\Pg{10}To prove Theorem \Go{\Here-th-t-IV}{IV} for the forms \FR{1-24}{(24)}, we let $x$ run through the values $0, 1, 2, \ldots, t_1$ and, independently, $y$ through the values $0, 1, 2, \ldots, t_2$. Each of the $(t_1 + 1)(t_2 + 1)$ combinations $(x, y)$ we get gives the quantity $-(Ax + By)/t_1 t_2$ a definite value. We find the next integer $z$ to the right of this value, so that in each case
\[0 \leq z + \frac{Ax + By}{t_1 t_2} < 1,\]
and thus for every system of values $(x, y, z)$ found this way,
\[0 \leq \zeta < t_1 t_2.\]
We get $(t_1 + 1)(t_2 + 1)$ values of $\zeta$, all lying in the interval from $0$ to $t_1 t_2$. But the interval has only $t_1 t_2$ subintervals of length $1$, so at least two values of $\zeta$ must lie in at least one of them. Say, for example,
\[\begin{aligned} h &\leq \zeta' = Ax' + By' + t_1 t_2 z' \quad < h + 1, \\ h &\leq \zeta'' = Ax'' + By'' + t_1 t_2 z'' \quad < h + 1.\end{aligned}\]
Subtracting, we find
\FA{1-25}\[|\zeta'' - \zeta'| < 1. \tag{25}\]
If we now set
\[x'' - x' = x, \quad y'' - y' = y, \quad z'' - z' = z,\]
where evidently
\FA{1-26}\[0 \leq |x| \leq t_1, \quad 0 \leq |y| \leq t_2, \tag{26}\]
we get
\FA{1-27}\[|\zeta'' - \zeta'| = |Ax + By + t_1 t_2 z| < 1. \tag{27}\]
We now have three integral values $x$, $y$, $z$ for which, by \FR{1-26}{(26)}, \FR{1-27}{(27)}, and \FR{1-24}{(24)},
\[|\xi| \leq 1, \quad |\eta| \leq 1, \quad |\zeta| < 1.\]
These values $x$, $y$, $z$ cannot all be zero. For $x$ and $y$ both to be $0$ would already mean that the two combinations $(x', y')$, $(x'', y'')$ were identical, which is out of the question.

This proves our theorem for the special case \FR{1-24}{(24)}.

\setcounter{footnote}{0}\PaperStart{9}{§ 7. The minimum of a system of forms}
\SecTitle{§~7.}{The minimum of a system of forms.}

To carry the proof further, we need to develop a number of preliminary facts and concepts, the first of which is \Pg{11}to be the \emph{minimum} of a system of linear forms for integral values of the variables.

Let the general system of forms \FR{1-22}{(22)} with determinant $1$ be given, and let $g$ be the greatest of the absolute values of its coefficients:
\FA{1-28}\[|a|, \; |b|, \; \ldots, \; |c''| \leq g. \tag{28}\]
If we set any two of the variables $x$, $y$, $z$ equal to $0$ and the third equal to $1$, then each of the three forms is clearly equal to one of its coefficients, so we also have
\FA{1-29}\[|\xi|, \; |\eta|, \; |\zeta| \leq g. \tag{29}\]
This makes it clear that there are integral values $x$, $y$, $z$ that are not all zero and give the three forms values $\xi$, $\eta$, $\zeta$ that do not exceed the quantity $g$ in absolute value. These last values cannot all three be zero at once, since the determinant of \FR{1-22}{(22)} is nonzero and this can happen only for $x = 0$, $y = 0$, $z = 0$; but this last system of values is not in question here.

Now to find bounds that the quantities $x$, $y$, $z$ must lie within if the inequalities \FR{1-29}{(29)} are to hold at all, we solve the forms \FR{1-22}{(22)} for $x$, $y$, $z$:
\FA{1-30}\[\begin{aligned} x &= \alpha\xi + \alpha'\eta + \alpha''\zeta, \\ y &= \beta\xi + \beta'\eta + \beta''\zeta, \\ z &= \gamma\xi + \gamma'\eta + \gamma''\zeta,\end{aligned} \tag{30}\]
where $\alpha$, $\beta$, $\ldots$, $\gamma''$ are \Example{65}minors of
\[\Delta = \begin{vmatrix} a, & b, & c \\ a', & b', & c' \\ a'', & b'', & c'' \end{vmatrix}.\]
Since by \FR{1-28}{(28)} every such minor must be $\leq 2g^2$ in absolute value, equations \FR{1-30}{(30)} and inequalities \FR{1-29}{(29)} necessarily give
\FA{1-31}\[|x|, \; |y|, \; |z| \leq 6g^3. \tag{31}\]
So in $-6g^3$, $6g^3$ we have bounds of the required kind. There are therefore only finitely many systems of integral values $(x, y, z)$ that satisfy the inequalities \FR{1-29}{(29)}, and we imagine picking them out from all the integral values $x$, $y$, $z$ between these bounds, leaving out the system of values $(0, 0, 0)$.

\Pg{12}Now let $\varphi(x, y, z)$ denote the greatest, or one of the greatest, of the three absolute values $|\xi|$, $|\eta|$, $|\zeta|$ that result from a given system of values $(x, y, z)$. Then for the integral systems of values $(x, y, z)$ we have just singled out, and only for these, we have
\[0 < \varphi(x, y, z) \leq g.\]
There are finitely many corresponding values $\varphi$, and at least one. Among them there must be a smallest value, which is certainly different from $0$ and may occur for several of the systems $(x, y, z)$. We will call this smallest $\varphi$ the \emph{\Example{43}minimum of the system of forms} $\xi$, $\eta$, $\zeta$ (scil. for integral values of the variables). The preceding consideration proves that it exists and also establishes that it is $\leq g$ and is attained at values $x$, $y$, $z$ that necessarily lie within the bounds $-6g^3$, $6g^3$.

The proof of Theorem \Go{\Here-th-t-IV}{IV} now comes down to showing that the minimum of the system of forms \FR{1-22}{(22)} cannot exceed the value $1$; for the special system \FR{1-24}{(24)} this has already been proved.

\setcounter{footnote}{0}\PaperStart{10}{§ 8. Variation and transformation of linear forms}
\SecTitle{§~8.}{Variation and transformation of linear forms.}

We first show that the \emph{minimum changes continuously when we subject the coefficients of the three forms to continuous changes.} We vary the coefficients $a$, $b$, $\ldots$, $c''$ by the quantities $\delta a$, $\delta b$, $\ldots$, $\delta c''$, respectively, whose absolute values are to lie below a positive bound $\varepsilon$:
\FA{1-32}\[|\delta a|, \; |\delta b|, \; \ldots, \; |\delta c''| < \varepsilon. \tag{32}\]
We call this a \emph{variation $< \varepsilon$ of the forms} $\xi$, $\eta$, $\zeta$. Let us note in passing that if we first make an arbitrary variation $< \varepsilon$ and $\varepsilon_0$ is the greatest of the absolute values $|\delta a|$, $|\delta b|$, $\ldots$, $|\delta c''|$, then we can make any further variation $< \varepsilon - \varepsilon_0$ of the new system of forms, and the result will be equivalent to a variation $< \varepsilon$ of $\xi$, $\eta$, $\zeta$. Now suppose we have made a variation $< \varepsilon$ of $\xi$, $\eta$, $\zeta$. If we denote the resulting forms by $\xi^*$, $\eta^*$, $\zeta^*$, and the changes in the given forms by $\delta\xi$, $\delta\eta$, $\delta\zeta$, then
\FA{1-33}\[\begin{aligned} \xi^* &= \xi + \delta\xi = (a + \delta a)x + (b + \delta b)y + (c + \delta c)z, \\ \eta^* &= \eta + \delta\eta = (a' + \delta a')x + (b' + \delta b')y + (c' + \delta c')z, \\ \zeta^* &= \zeta + \delta\zeta = (a'' + \delta a'')x + (b'' + \delta b'')y + (c'' + \delta c'')z.\end{aligned} \tag{33}\]

\Pg{13}Let $M$ be the minimum of the original forms and $M^*$ that of the varied forms. By $x, y, z$ we will mean integral values of the variables for which the minimum $M$ is attained. Under assumption \FR{1-28}{(28)}, they must then satisfy, by \Go{\Here-9}{§ 7}, the inequality
\FA{1-34}\[|x|, \; |y|, \; |z| \leq 6g^3. \tag{34}\]
Taking this and \FR{1-32}{(32)} into account, we get from \FR{1-33}{(33)} for this system of values $(x, y, z)$:
\[|\xi^*|, \; |\eta^*|, \; |\zeta^*| < M + 18\varepsilon g^3,\]
and hence certainly
\FA{1-35}\[M^* < M + 18\varepsilon g^3. \tag{35}\]

Similarly, let $x^*, y^*, z^*$ be integral values of the variables that give the minimum $M^*$. Since \FR{1-28}{(28)} and \FR{1-32}{(32)} give a corresponding bound for the coefficients of the varied forms, namely
\[|a + \delta a|, \; |b + \delta b|, \; \ldots, \; |c'' + \delta c''| < g + \varepsilon,\]
$x^*, y^*, z^*$ must satisfy an inequality like \FR{1-34}{(34)}, namely
\[|x^*|, \; |y^*|, \; |z^*| < 6(g + \varepsilon)^3.\]
Accordingly, \FR{1-33}{(33)} gives for this system of values $(x^*, y^*, z^*)$:
\[|\xi|, \; |\eta|, \; |\zeta| < M^* + 18\varepsilon(g + \varepsilon)^3,\]
hence also
\FA{1-36}\[M < M^* + 18\varepsilon(g + \varepsilon)^3. \tag{36}\]
From the inequalities \FR{1-35}{(35)} and \FR{1-36}{(36)} we now get
\[-18\varepsilon(g + \varepsilon)^3 < M^* - M < 18\varepsilon g^3.\]
This puts the difference between the two minima, $M$ and $M^*$, between bounds that can be made as small as we please, provided only that $\varepsilon$ is small enough, that is, that the variation of the given forms is kept within a sufficiently narrow range. So we have shown that the minimum of three linear forms is a continuous function of the coefficients.

In what follows we will need to vary the system of forms $\xi, \eta, \zeta$, and always only two of the forms at a time, in such a way that the determinant of the system retains the value 1 and the variations of all the coefficients do not exceed a bound $\varepsilon$. We can do this as follows. To begin with, let us vary only the coefficients of, say, $\xi$ by the quantities $\delta a, \delta b, \delta c$, respectively, so that
\FA{1-37}\[|\delta a|, \; |\delta b|, \; |\delta c| < \vartheta, \tag{37}\]
\Pg{14}where $\vartheta$ is still to be determined but in any case
\FA{1-38}\[0 < \vartheta < \varepsilon. \tag{38}\]
Let $1 + \delta\Delta$ be the determinant of the varied system of forms, so that
\[\delta\Delta = \begin{vmatrix} \delta a, & \delta b, & \delta c \\ a', & b', & c' \\ a'', & b'', & c'' \end{vmatrix}.\]
To bring the determinant back to 1, we multiply one of the unchanged rows, say the third, by $1/(1 + \delta\Delta)$. This also varies the coefficients of $\zeta$ by the respective quantities
\[\delta a'' = \frac{-a''\delta\Delta}{1 + \delta\Delta}, \quad \delta b'' = \frac{-b''\delta\Delta}{1 + \delta\Delta}, \quad \delta c'' = \frac{-c''\delta\Delta}{1 + \delta\Delta},\]
and now we have to see that this variation, too, stays within the prescribed range, so that
\[|\delta a''|, \; |\delta b''|, \; |\delta c''| < \varepsilon.\]
Now, by \FR{1-28}{(28)},
\[|\delta\Delta| < 6\vartheta g^2,\]
and hence, if we also assume
\FA{1-39}\[6\vartheta g^2 < 1, \tag{39}\]
\[\left|\frac{\delta\Delta}{1 + \delta\Delta}\right| < \frac{6\vartheta g^2}{1 - 6\vartheta g^2}.\]
Thus $|\delta a''|, |\delta b''|, |\delta c''|$ will certainly all turn out to be $< \varepsilon$, provided only that
\FA{1-40}\[\frac{6\vartheta g^3}{1 - 6\vartheta g^2} < \varepsilon. \tag{40}\]
So to get what we want, we need only choose $\vartheta$ to satisfy inequalities \FR{1-38}{(38)}, \FR{1-39}{(39)}, and \FR{1-40}{(40)} at the same time.

One more consideration is needed before we prove Theorem \Go{\Here-th-t-IV}{IV}:

We apply to the forms $\xi, \eta, \zeta$ a linear transformation given by the equations
\FA{1-41}\[\begin{aligned} x &= pX + p'Y + p''Z, \\ y &= qX + q'Y + q''Z, \\ z &= rX + r'Y + r''Z,\end{aligned} \tag{41}\]
\Pg{15}taking $p, p', \ldots, r''$ to be integers and requiring the determinant of the transformation
\[T = \begin{vmatrix} p, & p', & p'' \\ q, & q', & q'' \\ r, & r', & r'' \end{vmatrix}\]
to have value 1. The three forms then go over into three new forms in the variables $X, Y, Z$:
\FA{1-42}\[\begin{aligned} \Xi &= AX + BY + CZ, \\ \Eta &= A'X + B'Y + C'Z, \\ \Zeta &= A''X + B''Y + C''Z.\end{aligned} \tag{42}\]
The connection between the transformed coefficients $A, B, \ldots, C''$ and the original coefficients $a, b, \ldots, c''$ can be expressed by a relation between the corresponding matrices and the matrix $T$, namely
\FA{1-43}\[\begin{vmatrix} A, & B, & C \\ A', & B', & C' \\ A'', & B'', & C'' \end{vmatrix} = \begin{vmatrix} a, & b, & c \\ a', & b', & c' \\ a'', & b'', & c'' \end{vmatrix} \cdot T. \tag{43}\]
By this relation and the multiplication theorem for determinants, the determinant of the transformed forms $\Xi, \Eta, \Zeta$ has the same value as that of $\xi, \eta, \zeta$, so it is again $= 1$.

For any two systems of values $(x, y, z)$ and $(X, Y, Z)$ linked by equations \FR{1-41}{(41)}, we have
\[\begin{gathered} \xi(x, y, z) = \Xi(X, Y, Z), \quad \eta(x, y, z) = \Eta(X, Y, Z), \\ \zeta(x, y, z) = \Zeta(X, Y, Z).\end{gathered}\]
To every integral system of values $(X, Y, Z)$ there corresponds an integral system of values $(x, y, z)$ and—because $T = 1$—conversely as well. In particular, for $X = 0$, $Y = 0$, $Z = 0$, the variables $x, y, z$ give the system of values $(0, 0, 0)$; conversely, if we put $x = 0$, $y = 0$, $z = 0$ in \FR{1-41}{(41)}, then because the determinant is nonzero the only solution is $X = 0$, $Y = 0$, $Z = 0$.

It follows at once that the minimum of the system of forms $\Xi, \Eta, \Zeta$ must be the same as that of $\xi, \eta, \zeta$. \emph{A linear transformation with determinant $1$ (unimodular substitution) therefore leaves the minimum of three ternary linear forms unchanged.}

\setcounter{footnote}{0}\PaperStart{11}{§ 9. Working out particular variations}
\SecTitle{\Pg{16}§~9.}{Working out particular variations.}

We can now finish the proof of Theorem \Go{\Here-th-t-IV}{IV} in a few steps. Suppose the theorem were false, so that the minimum of the forms $\xi, \eta, \zeta$ is greater than 1. Then by \Go{\Here-10}{§ 8} we can find an $\varepsilon > 0$ such that for all variations $< \varepsilon$ of these forms the minimum changes so little that it still exceeds unity. We make such a variation by first choosing a positive $\vartheta$ for the given $\varepsilon$ such that all three conditions hold at once:
\FA{1-44}\[\vartheta < \varepsilon, \quad 6\vartheta g^2 < 1, \quad \frac{6\vartheta g^3}{1 - 6\vartheta g^2} < \varepsilon. \tag{44}\]
Next we fix a positive integer $s$ such that
\FA{1-45}\[\frac{1}{s} < \vartheta, \tag{45}\]
and then look for rational numbers $p/s$, $q/s$, $r/s$ such that
\FA{1-46}\[\left|\frac{p}{s} - a\right| \leq \frac{1}{s}, \quad \left|\frac{q}{s} - b\right| \leq \frac{1}{s}, \quad \left|\frac{r}{s} - c\right| \leq \frac{1}{s} \tag{46}\]
(see \Go{\Here-3}{§ 1}). In the form $\xi$ we replace $c$ by $r/s$, then $b$ by $q/s$, where we may assume $q \neq 0$, since we are certain to have a choice between two neighboring integers for it, and finally $a$ by $\frac{p}{s} + \frac{1}{qst}$, where $t$ is an integer chosen so that
\FA{1-47}\[qst > 0 \quad \text{and at the same time} \quad \frac{1}{s} + \frac{1}{qst} < \vartheta. \tag{47}\]
This varies the coefficients of $\xi$ by quantities whose absolute values, by \FR{1-45}{(45)} and \FR{1-47}{(47)}, are below $\vartheta$. To undo the accompanying variation $\delta\Delta$ in the determinant of the system of forms, we multiply the coefficients of $\zeta$ by $1/(1 + \delta\Delta)$ and so get the varied system of forms
\FA{1-48}\[\begin{aligned} \xi^* &= \frac{pqt + 1}{qst}x + \frac{q}{s}y + \frac{r}{s}z, \\ \eta^* &= \eta, \\ \zeta^* &= \frac{\zeta}{1 + \delta\Delta}.\end{aligned} \tag{48}\]
By \FR{1-44}{(44)} (see \Go{\Here-10}{§ 8}), it differs from the original system by a variation $< \varepsilon$, so its minimum is certainly still $> 1$.

Now the integers $u = -p^2t$, $v = -pqt + 1$ satisfy the relation
\[(pqt + 1)v - q^2tu = 1,\]
\Pg{17}and we apply to the system \FR{1-48}{(48)} the transformation given by the equations
\[\begin{array}{llll} x' = & (pqt+1)x & +\, q^2ty & +\, qrtz, \\ y' = & ux & +\, vy, & \\ z' = & & & z,\end{array}\]
with determinant
\[\begin{vmatrix} pqt+1, & q^2t, & qrt \\ u, & v, & 0 \\ 0, & 0, & 1 \end{vmatrix} = 1.\]
Let us call the transformed forms $\xi', \eta', \zeta'$ (with $\xi'$ already having the shape
\[\xi' = \frac{x'}{qst}\]
characteristic of the special case \FR{1-24}{(24)}). By \Go{\Here-10}{§ 8} they have the same minimum $> 1$ as the forms \FR{1-48}{(48)}, and we now vary them much as we varied the original forms. We choose $\varepsilon', \vartheta'$ as we chose $\varepsilon, \vartheta$ before, then fix a positive integer $s'$ so that
\FA{1-49}\[\frac{1}{s'} < \vartheta', \tag{49}\]
and next find rational approximations $p'/s'$, $q'/s'$, $r'/s'$ to the coefficients of $\eta'$ as in \FR{1-46}{(46)}, making sure that $r' \neq 0$. In $\eta'$ we substitute $p'/s'$ for the coefficient of $x'$, $r'/s'$ for that of $z'$, and $\frac{q'}{s'} + \frac{1}{r's't'}$ for that of $y'$, choosing the integer $t'$ so that
\FA{1-50}\[r's't' > 0 \quad \text{and at the same time} \quad \frac{1}{s'} + \frac{1}{r's't'} < \vartheta'. \tag{50}\]
At the same time we multiply $\zeta'$ by the factor $1/(1+\delta'\Delta)$ that comes from the variation $\delta'\Delta$ just made in the determinant. We thus get the following varied system of forms with determinant 1:
\FA{1-51}\[\begin{aligned} \xi^{**} &= \frac{x'}{qst}, \\ \eta^{**} &= \frac{p'}{s'}x' + \frac{q'r't'+1}{r's't'}y' + \frac{r'}{s'}z', \\ \zeta^{**} &= \frac{\zeta'}{1+\delta'\Delta},\end{aligned} \tag{51}\]
whose minimum will still be $> 1$. We apply the transformation
\Pg{18}\[\begin{array}{lll} x'' = & x', & \\ y'' = & p'r't'x' + (q'r't'+1)y' & +\, r'^2t'z', \\ z'' = & \hfill v'y' & +\, w'z'\end{array}\]
to this system of forms, taking $v' = -q'^2t'$, $w' = -q'r't'+1$ to satisfy the equation
\[(q'r't'+1)w' - r'^2t'v' = 1,\]
so that the determinant of the transformation is
\[\begin{vmatrix} 1, & 0, & 0 \\ p'r't', & q'r't'+1, & r'^2t' \\ 0, & v', & w' \end{vmatrix} = 1.\]
If for short we set
\[qst = t_1, \quad r's't' = t_2,\]
this transformation takes the system of forms \FR{1-51}{(51)} into the following one:
\FA{1-52}\[\begin{array}{lll} \xi'' = & \dfrac{x''}{t_1}, & \\ \eta'' = & & \dfrac{y''}{t_2}, \\ \zeta'' = & Ax'' \, + & By'' + t_1t_2z''.\end{array} \tag{52}\]
(The third coefficient in $\zeta''$ must be $= t_1t_2$, since the determinant of the system of forms is $= 1$; let us call the other two coefficients simply $A, B$.) This system of forms has the same minimum as \FR{1-51}{(51)}, and so a minimum $> 1$; but this contradicts Theorem \Go{\Here-th-t-IV}{IV}, which we have already proved for the special case \FR{1-52}{(52)}. Thus the assumption that the minimum of $\xi, \eta, \zeta$ exceeds unity cannot stand, and hence, a contrario, Theorem \Go{\Here-th-t-IV}{IV} holds for any three ternary linear forms with determinant 1.

\setcounter{footnote}{0}\PaperStart{12}{§ 10. Limiting cases of the theorem on three ternary linear forms}
\SecTitle{§~10.}{Limiting cases of the theorem on three ternary linear forms.}

Of particular importance for applications will be the limiting cases in which the minimum of the forms \FR{1-22}{(22)} is exactly 1 and no smaller. In general there will also be integral values of the variables that are not all zero and for which \emph{the absolute values of all three forms} are $< 1$. But if this is not the case—and we will later derive the complete conditions for this—then, as we will see, we must in particular have at least one form with integral coefficients.

A general theorem exactly corresponding to Theorem \Go{\Here-th-t-IV}{IV} for $n$ linear forms in $n$ variables can be proved much as Theorem \Go{\Here-th-t-IV}{IV} was. But developing the criteria just mentioned for \Pg{19}the limiting case of Theorem \Go{\Here-th-t-IV}{IV} further, beyond three forms, presents considerable difficulties, which grow with the number of forms.

Another fact, on the other hand, is very easy to prove for $n$ linear forms in $n$ variables once the general theorem corresponding to Theorem \Go{\Here-th-t-IV}{IV} is established, namely, that \emph{there are always integral values of the variables that are not all zero and for which all $n$ forms except one, chosen arbitrarily in advance, are $< 1$ in absolute value, while this one is $\leq 1$.}

For, to stay with three forms, let us form from $\xi, \eta, \zeta$ with determinant 1 the three new forms $(1+\vartheta)\xi$, $(1+\vartheta)\eta$, $\zeta/(1+\vartheta)^2$, where $\vartheta$ is an arbitrary positive quantity. These forms also have determinant 1, so there are integral systems of values $(x, y, z)$ different from $(0, 0, 0)$ for which
\[(1+\vartheta)|\xi| \leq 1, \quad (1+\vartheta)|\eta| \leq 1, \quad \frac{|\zeta|}{(1+\vartheta)^2} \leq 1,\]
and thus
\FA{1-53}\[|\xi| < 1, \quad |\eta| < 1, \quad |\zeta| \leq (1+\vartheta)^2. \tag{53}\]
From all the systems of values different from $(0, 0, 0)$\Sic{2} satisfying \FR{1-53}{(53)}, which are certainly only finite in number, we now pick out one that gives $|\zeta|$ the smallest possible value. The minimum of $|\zeta|$ determined in this way evidently cannot change as we pass to a larger $\vartheta$, and so has the same value for any two $\vartheta$, that is, it is quite independent of $\vartheta$. Since it is always $\leq (1+\vartheta)^2$, and $\vartheta$ can be chosen as small as we please, it must be $\leq 1$. Thus there is indeed at least one system of values $(x, y, z)$ different from $(0, 0, 0)$ for which
\[|\xi| < 1, \quad |\eta| < 1, \quad |\zeta| \leq 1,\]
q. e. d.

\KOpening{C2}{1}{\Pg{20}Chapter Two.}{Number lattices in two dimensions.}{Chapter Two. Number lattices in two dimensions}

\setcounter{footnote}{0}\PaperStart{13}{§ 1. Geometric representation of the number lattice}
\SecTitle{§~1.}{Geometric representation of the number lattice.}

We will call the set of all integral systems of values of two variables $x, y$ the \emph{number lattice in two dimensions}. We can represent it geometrically by a system of rectilinear coordinates, assigning to each integral pair of values $(x, y)$ a \Example{28}lattice point with coordinates $x, y$ (\Go{\Here-fig-5}{Fig. 5}). The coordinate system may be rectangular or oblique, and we may use two different and quite arbitrary scales to draw the coordinates parallel to the two axes: this makes no difference to the representation of the number lattice.
\Figs{\Fig{5}{A square lattice of 7 by 7 points with a horizontal axis $x$ and a vertical axis $y$, which intersect at the middle lattice point, the origin $O$.}}

If a bounded figure is given in the coordinate plane of $x, y$, by its \emph{area} in these coordinates we mean the double integral taken over the region occupied by the figure,
\[J = \iint dx\,dy,\]
with the element of integration always taken as an inherently positive quantity.

\setcounter{footnote}{0}\PaperStart{14}{§ 2. A theorem on two binary linear forms}
\SecTitle{§~2.}{A theorem on two binary linear forms.}

Let two linear forms in two variables be given, with arbitrary real coefficients and nonzero determinant:
\FA{2-1}\[\xi = \alpha x + \beta y, \quad \eta = \gamma x + \delta y, \tag{1}\]
\FA{2-2}\[\Delta = \alpha\delta - \beta\gamma \neq 0. \tag{2}\]
\Pg{21}In the plane of the number lattice in $x, y$ we draw the parallelogram bounded by the lines
\[\xi = 1, \quad \xi = -1, \quad \eta = 1, \quad \eta = -1,\]
with the origin as its center (\Go{\Here-fig-6}{Fig. 6}). Its area is
\FA{2-3}\[J = \iint dx\,dy = \left|\frac{d(x, y)}{d(\xi, \eta)}\right| \iint d\xi\,d\eta = \frac{1}{|\Delta|} \int\limits_{-1}^{1} d\xi \int\limits_{-1}^{1} d\eta = \frac{4}{|\Delta|}. \tag{3}\]
We imagine dilating it from the origin in all directions in some ratio $t/1$; the resulting parallelogram, bounded by the lines
\[\xi = t, \quad \xi = -t, \quad \eta = t, \quad \eta = -t,\]
then has area
\[t^2 J = \frac{4t^2}{|\Delta|}.\]
Each value of the positive parameter $t$ gives such a parallelogram.
\Figs{\Fig{6}{A point lattice with four homothetic parallelograms around the origin $O$; the second smallest passes through the lattice point $P$, the sides of the next larger one are labeled $\xi=1$, $\xi=-1$, $\eta=1$, $\eta=-1$, and those of the largest $\xi=t$, $\xi=-t$, $\eta=t$, $\eta=-t$.}}

Now denote the greater of the two absolute values $|\xi|$, $|\eta|$ that result from any given pair of values $(x, y)$, or their common value, by $\varphi(x, y)$ (as in \Go{\Here-9}{Chap. I § 7}). It is clear that, according as the point $(x, y)$ lies in the interior, on the boundary, or outside the parallelogram \Example{24}of parameter $t$, we have
\[\varphi(x, y) < t, \quad \text{or} = t, \quad \text{or} > t.\]

We call the original figure, the one of parameter 1, the \emph{gauge figure}.

Now imagine first shrinking the gauge figure by decreasing $t$ until the resulting figure contains no lattice point other than the origin, then dilating it by increasing $t$ continuously until its boundary first strikes a lattice point, say $P$ (\Go{\Here-fig-6}{Fig. 6}). Let this happen at parameter value $t = M$, so that the corresponding figure has area $M^2 J$. It is then clear that $\varphi(x, y)$ has value $M$ at $P$, and that this is the smallest value $\varphi(x, y)$ can take at integral values $x, y$, apart from the system $(0, 0)$. So at $P$ we have
\[|\xi| \leq M, \quad |\eta| \leq M,\]
\Pg{22}and in at least one of these inequalities equality certainly holds. Thus $M$ is nothing other than the minimum of the forms $\xi$, $\eta$ for integral values of the variables other than $0, 0$ (cf. \Go{\Here-9}{Chap. I § 7}). This gives us a way to prove anew the theorem for linear forms proved in the last chapter—here it would be for two forms. We will have that proof as soon as we show that
\[M \leq \sqrt{|\Delta|},\]
and a simple geometric argument will show us this.

To see this more clearly, it helps to choose the coordinate axes and their scales so that the gauge figure becomes a square (\Go{\Here-fig-7}{Fig. 7}). We shrink the square $ABCD$, which corresponds to parameter $M$ and is homothetic to the gauge figure, with the lattice point $P$ on its rim, in the ratio $1 : 2$. We then imagine shifting the resulting square, whose area is $= \left(\frac{M}{2}\right)^2 J$, parallel to itself from the origin to every other lattice point as center. Squares of this kind line up first along the line $OP$ extended indefinitely in both directions, each pair of neighbors meeting at the sides that face each other. We get similar rows of squares along other rows of lattice points parallel to $OP$. The rows are separate from one another. For if, say, the square about $R$ encroached on the one about $O$, then, as a simple reflection shows, the point $R$ would have to lie in the \emph{interior} of the figure $ABCD$, which is ruled out. In general the two squares, about $R$ and about $O$, will not even touch; they touch only when the lattice point $R$ lies on the boundary of the figure $ABCD$. So nowhere is the plane covered more than once by these squares of parameter $M/2$. They may fill it without gaps in some cases, but in general uncovered spaces will remain between the separate rows.
\Figs{\Fig{7}{Squares of equal size centered at the lattice points, which adjoin one another like the steps of stairs and leave narrow gaps between one flight of stairs and the next; in addition the dashed square $ABCD$, twice as wide, around $O$ ($A$ at the lower left, $B$ at the lower right, $C$ at the upper right, $D$ at the upper left). A heavy line passes through $O$, through the lattice point $P$ on the side $DC$ and through an unlabeled lattice point on the side $AB$; the lattice point $R$ lies on the right, just outside $ABCD$.}}

Now, on the other hand, about each lattice point \Pg{23}as center we construct the parallelogram whose sides are segments of length 1 parallel to the coordinate axes (\Go{\Here-fig-8}{Fig. 8}). Since these parallelograms cover the whole plane \Example{21}simply and without gaps, we can already conclude that the \Example{36}area $\left(\frac{M}{2}\right)^2 J$ of each of the squares of parameter $M/2$ that we constructed about the lattice points is less than the area 1 of each of the parallelograms drawn in \Go{\Here-fig-8}{Fig. 8}, and equal to it only in the limiting case when those squares, too, fill the whole plane without gaps. But from
\FA{2-4}\[\left(\frac{M}{2}\right)^2 J < 1 \quad \text{or} \quad \left(\frac{M}{2}\right)^2 J = 1 \tag{4}\]
it follows, by \FR{2-3}{(3)}, that
\[\frac{M^2}{|\Delta|} < 1 \quad \text{or} \quad \frac{M^2}{|\Delta|} = 1,\]
or
\[M < \sqrt{|\Delta|} \quad \text{or} \quad M = \sqrt{|\Delta|},\]
and this proves, for two binary linear forms with arbitrary nonzero determinant, the theorem corresponding to Theorem \Go{\Here-th-t-IV}{IV}.
\Figs{\Fig{8}{Two families of parallel lines divide the plane into parallelograms, at whose centers the lattice points lie, among them the origin $O$.}%
\Fig{9}{A square piece of the point lattice with the vertices $(-\Omega, \Omega)$, $(\Omega, \Omega)$, $(-\Omega, -\Omega)$, $(\Omega, -\Omega)$ inside a larger square; around the origin $O$ and around some lattice points on the upper and right edges a parallelogram with a square enclosing it is drawn in each case.}}

\setcounter{footnote}{0}\PaperStart{15}{§ 3. A rigorous justification of the upper bound for the minimum}
\SecTitle{§~3.}{A rigorous justification of the upper bound for the minimum.}

To put this reasoning on a fully rigorous footing, let us take $x, y$ to be ordinary rectangular coordinates, and imagine first cutting a finite piece out of the lattice, namely the square symmetric about the origin with vertices $(\Omega, \Omega)$, $(-\Omega, \Omega)$, $(\Omega, -\Omega)$, $(-\Omega, -\Omega)$ (\Go{\Here-fig-9}{Fig. 9}), where $\Omega$ is an integer whose size we have yet to choose. Then about the $(2\Omega + 1)^2$ lattice \Pg{24}points in the interior and on the boundary of this square we construct, with these points as centers, our parallelograms of parameter $M/2$ homothetic to the gauge figure. They lie in the interior of the square with vertices $(\pm\Omega, \pm\Omega)$, except for some that project beyond its boundary. We can enclose each of these parallelograms in a square with the same center, whose sides are parallel to the coordinate axes and have length $Mh$, where $h$ is the greatest of the values that $|x|$, $|y|$ take in the interior and on the boundary of the gauge figure. All these squares lie completely inside a square that extends beyond the boundary of the square with vertices $(\pm\Omega, \pm\Omega)$ by a strip of width $\frac{M}{2}h$ on each side and so has area $(2\Omega + Mh)^2$. Thus the figure formed by constructing the parallelograms about the lattice points also lies completely in this last square, and since the figure has area $(2\Omega + 1)^2 \left(\frac{M}{2}\right)^2 J$, we have
\[(2\Omega + 1)^2 \left(\frac{M}{2}\right)^2 J \leq (2\Omega + Mh)^2,\]
or
\FA{2-5}\[\left(\frac{M}{2}\right)^2 J \leq \frac{\left(1 + \frac{Mh}{2\Omega}\right)^2}{\left(1 + \frac{1}{2\Omega}\right)^2}. \tag{5}\]
Since $\left(\frac{M}{2}\right)^2 J$ is a fixed finite quantity, while for large enough $\Omega$ the right side comes as close to unity as we please, \FR{2-5}{(5)} necessarily gives
\FA{2-6}\[\left(\frac{M}{2}\right)^2 J \leq 1, \tag{6}\]
as we wanted to prove.

\setcounter{footnote}{0}\PaperStart{16}{§ 4. Limiting cases of the theorem on two binary linear forms}
\SecTitle{§~4.}{Limiting cases of the theorem on two binary linear forms.}

Construct about the origin as center the parallelogram homothetic to the gauge figure with parameter $M$, and thus with area $M^2 J$, and then a parallelogram homothetic to it with area 4. The inequality we just found, written in the form
\[M^2 J \leq 4,\]
says that the first parallelogram lies wholly in the interior of the second or, in the extreme case, \Pg{25}coincides with it. Now the first parallelogram contains no lattice point in its interior other than the origin, but it must have lattice points on its boundary. So we can also state the result \FR{2-6}{(6)} as follows:

\AtKey{\Here-th-t-V}V. \emph{A parallelogram of area $4$ constructed about the origin as center always contains other lattice points besides its center.}

In general there will already be lattice points other than the center in the interior of the parallelogram of area $4$. Only in the limiting case where $\left(\frac{M}{2}\right)^2 J$ is exactly equal to $1$ (and thus the two linear forms \FR{2-1}{(1)} cannot both be made $< \sqrt{|\Delta|}$ in absolute value at once by integral values $\neq 0,0$ of the variables) do these other lattice points lie not in the interior but on the boundary of the parallelogram. It is not hard to see how they are distributed along the boundary. First, each side must contain at least one lattice point in its interior. For if, for example, this were not so for side $AB$ (\Go{\Here-fig-10}{Fig. 10}), and hence not for the opposite side $CD$ either, we could push these two sides outward a suitable distance, parallel to themselves, so that no new lattice points entered the parallelogram. We would then have a parallelogram of area $> 4$ with no lattice point in its interior other than the center, which contradicts Theorem \Go{\Here-th-t-V}{V}. Further, if there is a single lattice point in the interior of a side, it must lie at the midpoint of the side. For if not, we could rotate this side suitably about the lattice point (\Go{\Here-fig-11}{Fig. 11}) and the opposite side about the lattice point on it that is symmetric to the first with respect to $O$. Once again we would get a parallelogram of area $> 4$ with still no lattice point in its interior other than its center. It follows that in our parallelogram $ABCD$ either
\Figs{\Fig{10}{A parallelogram with the vertices $A$, $B$, $C$, $D$ and the center $O$; the sides $AB$ and $CD$, moved outward parallel to themselves, are drawn dashed, together with the extensions of the two other sides.}%
\Fig{11}{A parallelogram with the vertices $A$, $B$, $C$, $D$ and the center $O$, the point $L$ on the side $CB$ and the point $N$ on the side $DA$; the sides turned about $L$ and $N$ are drawn dashed, together with the extensions of the sides $AB$ and $CD$.}}

\Pg{26}a) each side contains just one lattice point in its interior, exactly at its midpoint, or

b) two opposite sides each contain one lattice point at the midpoint, while the other two each contain two lattice points.

Other possibilities, for instance that there are two lattice points in the interior of \emph{each} side, or even that some side contains more than two, rule themselves out. For in each of these cases we could use these lattice points to construct a parallelogram (\Go{\Here-fig-12}{Figs. 12} and \Go{\Here-fig-13}{13}) and so find a new lattice point in the interior of our parallelogram, one that does not coincide with its center, contrary to our assumptions.
\Figs{\Fig{12}{A parallelogram with the vertices $A$, $B$, $C$, $D$ and the center $O$, with two lattice points on each of the sides $CB$ (top) and $CD$ (left) and one more lattice point in the interior. From the upper lattice point on $CD$ one dashed segment goes to the left lattice point on $CB$ and a second one, parallel to $CB$, to the lattice point in the interior; a third joins the latter to the right lattice point on $CB$.}%
\Fig{13}{A parallelogram with the vertices $A$, $B$, $C$, $D$ and the center $O$, with three lattice points on the upper side $CB$ and one on the left side $CD$. From the latter a dashed segment parallel to $CB$ runs through a lattice point and through $O$ to a further lattice point in the interior; three dashed segments parallel to $CD$ join the three lattice points on $CB$ to the three points in the interior.}}

In case a) it is now clear that the vertices of the parallelogram are lattice points too, so that there are eight lattice points in all on its boundary (\Go{\Here-fig-14}{Fig. 14}). In case b), on the other hand, there are six such points (\Go{\Here-fig-15}{Fig. 15}). The lattice points $P$, $Q$ (or $R$, $S$) on one side must be so placed that from them and the lattice point $L$ or $N$ on the adjoining side we get precisely the center $O$ by a suitable parallelogram construction. For if we did not get $O$ this way, there would again be another lattice point in the interior of the parallelogram besides its center. We also see that our parallelogram has four times the area of the parallelogram $OLPQ$. So if $p, q$ and $r, s$ are the coordinates (integers in any case) of $L$ and $Q$, respectively, then the area of $OLPQ$ must be
\FA{2-7}\[ps - qr = 1. \tag{7}\]
The same holds in case a) (\Go{\Here-fig-14}{Fig. 14}). Relation \FR{2-7}{(7)} must therefore \Pg{27}hold if the parallelogram homothetic to the gauge figure and corresponding to parameter $M$ is to have area exactly $4$; conversely, if this relation holds, then the area in question actually is $= 4$. In this case the number lattice in $x, y$ can be transformed by the substitution
\FA{2-8}\[\begin{aligned} x &= pX + rY, \\ y &= qX + sY,\end{aligned} \tag{8}\]
which by \FR{2-7}{(7)} gives
\FA{2-9}\[\begin{aligned} X &= sx - ry, \\ Y &= -qx + py,\end{aligned} \tag{9}\]
into a number lattice in $X$, $Y$, in which the points $(p, q)$, $(r, s)$ then have coordinates $X = 1$, $Y = 0$ and $X = 0$, $Y = 1$, respectively. If, further,
\FA{2-10}\[\xi = \alpha x + \beta y, \quad \eta = \gamma x + \delta y \tag{10}\]
are precisely the forms that, when set $= 1$ or $-1$, represent the four sides of the parallelogram $ABCD$, and if for simplicity we take $M = 1$, so that
\[\alpha\delta - \beta\gamma = \pm 1,\]
then we can readily find the forms $\Xi, \Eta$ into which the given forms \FR{2-10}{(10)} pass under the transformation \FR{2-8}{(8)} simply by noting that the equation of side $ALB$ (we place these labels on $\xi = 1$ or $\eta = 1$) and the equation of the midline $NL$ ($\eta = 0$ or $\xi = 0$) must both be satisfied by the point ($X = 1$, $Y = 0$). We get
\FA{2-11}\[\Xi = X - aY, \quad \Eta = \pm Y, \tag{11}\]
or
\FA{2-12}\[\Xi = \mp Y, \quad \Eta = X - aY, \tag{12}\]
where $a$ is a constant determined by the coefficients of the substitution and of the forms \FR{2-10}{(10)}.
\Figs{\Fig{14}{A parallelogram with the vertices $A$, $B$, $C$, $D$ as lattice points, the midpoints of the sides $L$ on $AB$, $Q$ on $BC$, $N$ on $CD$, $R$ on $DA$, and the center $O$; the midlines $NL$ and $QR$ are dashed.}%
\Fig{15}{A parallelogram with the vertices $A$, $B$, $C$, $D$ and the center $O$, the lattice points $Q$ and $P$ on $CB$, $S$ and $R$ on $DA$, $N$ on $CD$ and $L$ on $AB$; dashed are $NL$, $QR$ and the lines through $N$, $S$ and through $P$, $L$ as far as the extensions of the sides $CB$ and $DA$.}}

Thus \emph{whenever one of the limiting cases discussed occurs, there must be an integral unimodular substitution carrying the given forms \FR{2-10}{(10)} into forms \FR{2-11}{(11)} or \FR{2-12}{(12)}. But this necessary condition for the limiting cases is also sufficient:} for the inequalities
\[|X - aY| < 1, \quad |Y| < 1\]
have no integral solution other than $X = 0$, $Y = 0$, so the given parallelogram of area $4$ then cannot contain any lattice point in its interior other than the origin, and thus one of the two limiting cases occurs. At the same time, by \FR{2-9}{(9)} and \FR{2-11}{(11)} or \FR{2-12}{(12)}, we \Pg{28}then have
\[\pm\eta \quad \text{or} \quad \mp\xi = -qx + py,\]
and if we note that $p$, $q$ are two coprime integers and bear in mind the arithmetical meaning of the limiting cases—that the absolute values of the forms $\xi, \eta$ cannot then both at once be made less than $1$ by integral values $(x, y)$ except by $(0, 0)$—we see the following fact, a supplement to the theorem on two linear forms:

\AtKey{\Here-th-t-VI}VI. \emph{Two linear forms in two variables with determinant $1$ cannot both be made $< 1$ in absolute value by an integral system of values of the variables different from $(0, 0)$ if and only if at least one of the forms has coprime integral coefficients.} — This at once gives the condition for the analogous limiting case with \emph{any} nonzero determinant $\Delta$ of the forms. The condition is that the coefficients of at least one of the forms must be of the shape $-q\sqrt{|\Delta|}$, $p\sqrt{|\Delta|}$ with coprime integers $p, q$.

The considerations so far in the second chapter carry over at once to $n$-dimensional space and lead to a generalization of the theorem proved here for two linear forms. But extending the criterion we have just found for the limiting cases to arbitrarily many forms presents considerable difficulties. $n$ linear forms in $n$ variables with a determinant $= \pm 1$ can all be made $\leq 1$ in absolute value by integral values of the variables that are not all zero; if the minimum of the system of forms is to be exactly $= 1$, then I do suspect, and I should like to set it as a problem to prove this in general, that at least one of the forms must have integral coefficients. From this one condition it would then be easy to derive the full conditions for this limiting case by passing from $n - 1$ to $n$.

\setcounter{footnote}{0}\PaperStart{17}{§ 5. A general theorem on convex figures with a center}
\SecTitle{§~5.}{A general theorem on convex figures with a center.}

By a \emph{convex figure} we will mean a figure bounded by a closed curve that nowhere crosses itself, with the property that through each point of its boundary we can draw at least one line that leaves the whole figure on one side. We will call such lines \emph{\Example{60}supporting lines} of the figure; in general they will be tangents to the boundary curve. If the point in question lies in a straight part of the boundary curve, that part itself determines \Pg{29}the supporting line for the point. If the curve has a corner there, infinitely many supporting lines pass through it (\Go{\Here-fig-16}{Fig. 16}).

If the convex figure has a point that bisects every chord passing through it, we call that point the \emph{center} of the figure.
\Figs{\Fig{16}{A closed convex curve with a supporting line along its straight left side, a tangent at the top and a pointed corner on the right, through which several supporting lines pass; without letters.}%
\Fig{17}{Two congruent convex figures, one a parallel translate of the other, with the centers $O$ and $O'$, whose connecting line is bisected at the point $A$; several lines pass through $A$ and join corresponding points of the two figures.}}

If we shift a convex figure with a center parallel to itself in any direction (\Go{\Here-fig-17}{Fig. 17}), it is clear that the configuration formed by the original figure and the shifted one is symmetric about the point that bisects the line segment joining their centers.

We will prove the following theorem, a generalization of Theorem \Go{\Here-th-t-V}{V}:

\AtKey{\Here-th-t-VII}VII. \emph{Every convex figure with a lattice point as its center and with area} 4 \emph{always contains other lattice points besides its center.}

The proof can proceed just as in the case of the parallelogram (\Go{\Here-14}{§ 2}, § \Go{\Here-15}{3}), which after all is only a special convex figure with a center. Let the center of the given figure of area 4 lie at the origin $O$ (\Go{\Here-fig-18}{Fig. 18}). We imagine first shrinking it in a ratio $t:1$ to a \emph{figure of parameter $t$}, as we will call it, so that the figure contains no lattice point other than its center, and then dilate it by letting $t$ grow, until, say for $t = M$, its boundary strikes a lattice point for the first time, say $P$. (Of course it then strikes a second point $P'$ at the same time, symmetric to $P$ with respect to $O$.) \Pg{30}We shrink the resulting figure of area $4M^2$ in the ratio 2:1. This gives us a homothetic figure of parameter $M/2$ and area $M^2$, which we now shift parallel to itself from the origin to every other lattice point as center. We consider how any two of the figures so formed lie with respect to one another. Let one of them be the figure about $O$ as center. For the other we distinguish two cases, according as its center lies, like $P$, on the figure of parameter $M$ about the origin, or, like $R$, lies outside that figure. In the first case the two figures just mentioned must evidently have the point $Q$ in common, which bisects the segment $OP$ joining their centers. Since, as we remarked earlier, they are symmetric to each other about $Q$, it is clear that a supporting line of the first figure at this point, which is also a supporting line of the second figure, separates them completely, so that they certainly do not overlap. In the other case, let $H, K$ be the intersections of the boundaries of the two figures with the line segment $OR$ joining their centers. Then
\[OH = KR < \frac{OR}{2},\]
so by looking at parallel supporting lines of the two figures at $H, K$ we see that the figures lie entirely apart. Thus the figures we have drawn, each of area $M^2$, certainly do not cover any part of the plane more than once, and in general do not even fill the whole plane without gaps. On the other hand, if we construct about each lattice point as center a parallelogram whose sides each have length 1 and are parallel to the coordinate axes, for example the parallelogram
\[-\frac{1}{2} \leq x \leq \frac{1}{2}, \quad -\frac{1}{2} \leq y \leq \frac{1}{2}\]
(\Go{\Here-fig-8}{Fig. 8}), then together these parallelograms of area 1 cover the entire plane simply and without gaps. We infer that
\FA{2-13}\[M^2 \leq 1, \tag{13}\]
and this inference can be made rigorous just as in \Go{\Here-15}{§ 3}\Sic{3} for the case of a parallelogram. From inequality \FR{2-13}{(13)} it now follows that the figure of parameter $M$ has area at most 4 and must therefore lie within the given figure of area 4, or coincide with it in the extreme case. This makes Theorem \Go{\Here-th-t-VII}{VII} clear at once.
\Figs{\Fig{18}{Four homothetic oval figures around the origin $O$, the largest dashed, the second largest passing through the lattice points $P$ and $P'$, together with ovals congruent to the second smallest around the eight neighboring lattice points, among them $P$ at the top, $P'$ at the bottom and $R$ on the right. On $OP$ lies the point $Q$ with a supporting line, on $OR$ lie the points $H$ and $K$ with parallel supporting lines.}}

\setcounter{footnote}{0}\PaperStart{18}{§ 6. The product of two binary linear forms}
\SecTitle{\Pg{31}§~6.}{The product of two binary linear forms.}

Turning to applications of the theorems we have proved, we consider a product of two binary linear forms:
\FA{2-14}\[\xi\eta = (\alpha x + \beta y)(\gamma x + \delta y), \tag{14}\]
where we assume
\FA{2-15}\[\alpha\delta - \beta\gamma = 1. \tag{15}\]
Such a product is a binary indefinite \Example{51}quadratic form in the variables $x, y$ with determinant $-\frac{1}{4}$. Since $\xi\eta$ and $(\alpha x + \beta y)(\gamma x + \delta y)$ are algebraically equivalent forms by \FR{2-15}{(15)}, the determinant of $(\alpha x + \beta y)(\gamma x + \delta y)$ is the same as that of $\xi\eta$, and hence $= -\frac{1}{4}$.

If we put
\FA{2-16}\[\xi\eta = c, \quad \xi\eta = -c, \tag{16}\]
where $c$ is a constant we have yet to choose, then in the coordinate system $(\xi, \eta)$, which for a clearer picture we may take to be rectangular\footnote{By making a suitable choice of the axes of the coordinate system $(x, y)$ and of the scales on the axes.} (\Go{\Here-fig-19}{Fig. 19}), these equations represent two rectangular hyperbolas that have the coordinate axes as asymptotes and enclose a cross-shaped figure symmetric about each axis. If we draw a tangent $APB$ at an arbitrary point $P = (\xi_0, \eta_0)$ of one of the four branches of the hyperbolas, and draw tangents to the other three branches symmetric to it, the four tangents enclose a parallelogram whose area is fixed for the given hyperbolas and stays constant as the tangents vary. We now choose the constant $c$ so that this area is $= 4$. Since by \FR{2-15}{(15)} we have for this area
\[\iint dx\,dy = \iint d\xi\,d\eta,\]
\Pg{32}we can write it as $= 2\overline{OA} \cdot \overline{OB}$. Now
\[\overline{AP} = \overline{PB},\]
and consequently
\[\overline{OA} = 2\xi_0, \quad \overline{OB} = 2\eta_0.\]
So by \FR{2-16}{(16)} the area we seek is $8c$, and we must take
\[c = \frac{1}{2}.\]
\Figs{\Fig{19}{Four branches of hyperbolas with the axes $\xi$ and $\eta$ as asymptotes and the origin $O$, the parallelogram formed by four tangents with the vertices $A$ and $B$ on the axes, the point of contact $P$ with the coordinates $\xi_0$ and $\eta_0$, and a dashed ray from $O$ through the points $(p, q)$, $(2p, 2q)$ and $(x, y)$.}}

In what follows we will consider the lattice points that, for $c = \frac{1}{2}$, lie inside the figure bounded by the four branches of the hyperbolas, and whose coordinates therefore give all the integral solutions of the inequality
\FA{2-17}\[|(\alpha x + \beta y)(\gamma x + \delta y)| < \frac{1}{2}. \tag{17}\]
If we draw a ray from the origin through a lattice point $(x, y)$, which is to be different from the origin, this ray may contain other lattice points lying inside that figure. In any case there will be one among them nearest the origin, say $(p, q)$. It is clear that its coordinates will be coprime and that by doubling, tripling, and so on we get the coordinates of the further lattice points on the same ray: $(2p, 2q)$, $(3p, 3q)$, and so on up to $(x, y)$. Let us call lattice points $(p, q)$ with coprime coordinates that satisfy inequality \FR{2-17}{(17)} \emph{\Example{50}primitive solutions} of that inequality. Thus all the lattice points of the figure will fall on rays through the origin, and we can restrict our consideration to the primitive solutions of \FR{2-17}{(17)}. We will be able to find them in a definite way that is very easy to see geometrically: a tangent sliding along a branch of the hyperbola will bring out all the primitive solutions one after another.

To see this, we must first study the distribution of lattice points in a parallelogram of area 4.

\setcounter{footnote}{0}\PaperStart{19}{§ 7. Distribution of lattice points in a parallelogram of area 4}
\SecTitle{§~7.}{Distribution of lattice points in a parallelogram of area 4.}

Let such a parallelogram be given with the origin $O$ as its center. To begin with, it may contain only lattice points that lie on a single line through the origin. There can be any number of them (for example, if \Pg{33}the parallelogram is long enough in the direction of one of the axes, \Go{\Here-fig-20}{Fig. 20}). If, secondly, there are lattice points in the parallelogram on two different rays from the origin, let $A = (p, q)$ be such a lattice point on one ray and $B = (r, s)$ one on the other, choosing the labels so that
\[ps - qr > 0.\]
It is then clear that the parallelogram with these points and their reflections in $O$, $C = (-p, -q)$ and $D = (-r, -s)$, as vertices must lie entirely in the given parallelogram. Since it has area $2(ps - qr)$, it necessarily follows that
\[ps - qr \leq 2.\]
Since $ps - qr$ is an integer, this inequality can hold only if
\FA{2-18}\[\text{\emph{either}} \quad ps - qr = 2 \quad \text{\emph{or}} \quad ps - qr = 1. \tag{18}\]
We now have to distinguish these two cases.
\Figs{\Fig{20}{A long, narrow, slanting parallelogram in a lattice of points, with the lattice point $O$ as its center and further lattice points in its interior.}%
\Fig{21}{A parallelogram with the vertices $A \equiv (p, q)$ on the right, $B \equiv (r, s)$ at the top, $C$ on the left and $D$ at the bottom, the center $O$, the diagonals $AC$ and $BD$, and the midpoints of the sides $E$, $F$, $G$, $H$, which are joined to form a rectangle.}}

In the first case, the parallelogram formed by the four points just named has area exactly 4. This can happen only if these points coincide with the respective vertices of the given parallelogram. If the latter has no lattice point in its interior other than the origin, then evidently the first of the limiting cases discussed in \Go{\Here-16}{§ 4} occurs, so besides the vertices of the parallelogram the midpoints of its sides (\Go{\Here-fig-21}{Fig. 21}), $E, F, G, H$, will also be lattice points.

To express this further in arithmetic terms, we identify $OAB$ with the triangle of area 1 bearing the same labels in \Go{\Here-fig-19}{Fig. 19}, and transform the coordinate system of the $x, y$ by an integral linear substitution with determinant 1 that gives the midpoints of two adjoining sides of the parallelogram, say $E, F$, coordinates $1, 0$ and $0, 1$, \Pg{34}respectively, in the new system $X, Y$. The equations of the diagonals must then become
\[X - Y = 0, \quad X + Y = 0,\]
and thus the transformed expressions for $\xi, \eta$ are
\[\xi = \varrho(X - Y), \quad \eta = \sigma(X + Y),\]
where $\varrho, \sigma$ are positive and must have product $\frac{1}{2}$, since our substitution does not change the value 1 of the determinant of the forms $\xi, \eta$; apart from this, say $\varrho$ is arbitrary. The form $\xi\eta$ then becomes the form $\frac{1}{2}(X^2 - Y^2)$. Conversely, if $\xi\eta$ can be transformed into $\frac{1}{2}(X^2 - Y^2)$ by an integral substitution with determinant 1—we call this arithmetical equivalence of the two forms—then integral solutions of the inequality
\[|\xi\eta| \leq \frac{1}{2}\]
correspond to integral solutions of the following inequality:
\[\frac{1}{2}|(X - Y)(X + Y)| \leq \frac{1}{2}.\]
The latter, however, has only the following eight primitive integral solutions besides $(0, 0)$:
\[(\pm 1, 0), \quad (0, \pm 1), \quad (\pm 1, \pm 1).\]
In this case, then, the region enclosed by the four branches of the hyperbolas contains infinitely many lattice points on the two axes but only four off these axes. They lie symmetrically on the branches of the hyperbolas and have $|\xi\eta|$ exactly $= \frac{1}{2}$.

Now suppose that $ps - qr = 2$ still, but that there is also a lattice point $(r', s')$ different from the origin in the interior of the parallelogram $ABCD$, say in the quadrant $AOB$ and not on the segment $OA$. Then just as before for the points $(p, q)$, $(r, s)$, we see that we must have $ps' - qr' = 1$\footnote{The possibility $ps' - qr' = 2$ is ruled out from the outset, since the point $(r', s')$ is to lie in the interior of the given parallelogram.}, so the parallelogram formed by the points
\[(p, q), \quad (r', s'), \quad (-p, -q), \quad (-r', -s')\]
has half the area of the given one. From this a simple geometric argument shows that the point $(r', s')$ must lie on the line $EF$. Now if $(r', s')$ did not fall on $OB$, we could see in the same way that it must lie on the line $HE$ and thus coincide with $E$, which would contradict our assumption \Pg{35}about $(r', s')$. So we can only have $r = 2r'$, $s = 2s'$. The unimodular integral substitution
\[x = pX + r'Y, \quad y = qX + s'Y\]
then takes $\xi\eta$ into $XY$, and the inequality $|\xi\eta| \leq \frac{1}{2}$ has only the four primitive integral solutions $(X, Y) = (\pm 1, 0)$, $(0, \pm 1)$.

Let us suppose, on the other hand, that \emph{not all four vertices of the given parallelogram of area 4 are lattice points}. Then we must have
\FA{2-19}\[ps - qr = 1. \tag{19}\]
We now apply to the number lattice in $x, y$ the substitution
\[x = pX + rY, \quad y = qX + sY,\]
which takes the points $(x, y) = (p, q)$, $(r, s)$ into the points $(X, Y) = (1, 0)$, $(0, 1)$, respectively. If besides the five lattice points $(X, Y) = (0, 0)$, $(\pm 1, 0)$, $(0, \pm 1)$ there are two further points in the parallelogram, say $(P, Q)$, $(-P, -Q)$, then each of the determinants
\[\begin{vmatrix} P, & 1 \\ Q, & 0 \end{vmatrix} = -Q, \quad \begin{vmatrix} P, & 0 \\ Q, & 1 \end{vmatrix} = P\]
can have only one of the values $0$, $+1$, $-1$. But the combinations $(P = \pm 1, Q = 0)$ and $(P = 0, Q = \pm 1)$ are already represented, so only the four combinations $(P = \pm 1, Q = \pm 1)$ come into consideration. Now let one of these, say the point $(-1, 1)$, and thus also $(1, -1)$, lie in the parallelogram. Then the points $(1, 1)$, $(-1, -1)$ can no longer lie in it, for otherwise from the two points $(1, -1)$, $(1, 1)$ we would get the determinant $\begin{vmatrix} 1 & 1 \\ -1 & 1 \end{vmatrix} = 2$, contrary to our assumptions.

So in the case we are now considering the given parallelogram contains either 4 or 6 lattice points apart from its center; there are no other possibilities.

To see, when the second possibility occurs, how the parallelogram lies with respect to the 6 lattice points, we ask which parallelograms have the least area among all those that contain the hexagon formed by these lattice points. First, we see that if a side of any such smallest parallelogram contains just a single vertex of the whole hexagon, this vertex must lie at the midpoint of the side. Otherwise we could reduce the area of the parallelogram by rotating this side about the vertex and the opposite side about the vertex symmetric to it with respect to $O$ (\Go{\Here-fig-22}{Fig. 22}). We then see that the line joining these two points will be a midline of the parallelogram, from \Pg{36}which it follows that its other two sides must coincide with two sides of the hexagon (\Go{\Here-fig-23}{Fig. 23}). The only other possibility is that all four sides of the parallelogram coincide with four sides of the hexagon, which can happen only as shown in \Go{\Here-fig-24}{Fig. 24}. These are the only cases in which the area of our parallelogram can have a minimum value, and since in these cases its area is evidently 4, we have now found all the parallelograms of area 4 that contain a hexagon of lattice points. But since in the second parallelogram, the one corresponding to \Go{\Here-fig-24}{Fig. 24}, the other two vertices are evidently also lattice points, it belongs to the case we dealt with earlier. Thus the position shown in \Go{\Here-fig-23}{Fig. 23} is the only one possible here.
\Figs{\Fig{22}{A hexagon with its center in a circumscribed parallelogram, whose left and right sides each contain a vertex of the hexagon and are also drawn dashed in a position turned about these vertices; without letters.}%
\Fig{23}{A hexagon with its center in a parallelogram, whose upper and lower sides each contain a side of the hexagon and whose two other sides each pass through a vertex of the hexagon, with three dashed segments from the center to vertices of the hexagon; without letters.}%
\Fig{24}{A parallelogram whose four sides each contain a side of the inscribed hexagon; the two remaining sides of the hexagon join midpoints of sides and cut off the corners at the upper left and the lower right. There are points at the vertices, at the midpoints of the sides and at the center of the parallelogram, and two dashed lines join opposite midpoints; without letters.}}

\setcounter{footnote}{0}\PaperStart{20}{§ 8. Properties of the solutions of |ξη| < 1/2}
\SecTitle{§~8.}{Properties of the solutions of $|\xi\eta| < \frac{1}{2}$.}

We now go back to considering all parallelograms of area 4 that have the origin as their center and the two lines
\FA{2-20}\[\xi = \alpha x + \beta y = 0, \quad \eta = \gamma x + \delta y = 0 \qquad (\alpha\delta - \beta\gamma = 1) \tag{20}\]
as their diagonals, and are thus enclosed by the two hyperbolas
\[\xi\eta = \pm \frac{1}{2}.\]
We exclude the cases already dealt with in which the form $\xi\eta$ in the variables $x, y$ is arithmetically equivalent either to the form $XY$ or to the form $\frac{1}{2}(X^2 - Y^2)$.

If $2\varrho$, $2\sigma$ are the lengths of the half-diagonals of such a parallelogram lying along the $\xi$- and $\eta$-axes, respectively, with $\varrho\sigma = \frac{1}{2}$, then the equations of the four sides of this parallelogram are
\[\frac{\xi}{2\varrho} + \frac{\eta}{2\sigma} = \pm 1, \quad \frac{\xi}{2\varrho} - \frac{\eta}{2\sigma} = \pm 1,\]
and we can accordingly define \Pg{37}its interior and boundary by the inequality
\FA{2-21}\[\left|\frac{\xi}{2\varrho}\right|+\left|\frac{\eta}{2\sigma}\right|\leq 1. \tag{21}\]

By the results of \Go{\Here-19}{§ 7}, each of the parallelograms under consideration will in general contain either just \emph{one} pair of opposite primitive solutions of the inequality
\FA{2-22}\[|\xi\eta|<\frac{1}{2}, \tag{22}\]
and then any number of equally spaced lattice points on a line through the origin, or \emph{two} pairs of opposite primitive solutions, and then these four lattice points alone (apart from $O$). Finally, there is the special case in which six lattice points (apart from $O$) lie in the parallelogram, all on its boundary. But in this last case two of the lattice points lie at the midpoints of two opposite sides of the parallelogram, and so on two branches of the hyperbolas, and therefore satisfy the \emph{equation}
\FA{2-23}\[|\xi\eta|=\frac{1}{2}; \tag{23}\]
the other four, on the other hand, are certainly \emph{in the interior} of the figure bounded by the four branches of the hyperbolas and therefore satisfy \emph{inequality} \FR{2-22}{(22)}. So even in this case the parallelogram contains only two pairs of primitive solutions of \FR{2-22}{(22)}.

We now show, conversely, that \emph{for every primitive solution $(p, q)$ of \FR{2-22}{(22)} we can construct a parallelogram \FR{2-21}{(21)} that contains, besides the origin, only the two lattice points $(p, q)$, $(-p, -q)$ and no others.} For this purpose, through the point $(p, q)=A$, which we take to lie, say, in the positive $\xi, \eta$-quadrant and, for simplicity, on neither the $\xi$-axis nor the $\eta$-axis, we draw a tangent to the branch of the hyperbola in that same quadrant, choosing, say, the one of the two possible tangents whose point of tangency has the smaller abscissa. Reflecting the tangent we have drawn across the axes gives a parallelogram of area 4 that is sure to contain further lattice points other than the origin, besides $(p, q)$ and $(-p, -q)$. If they all lie on the boundary of the parallelogram, then, since we have excluded equivalence of the form $\xi\eta$ in $x, y$ to $\frac{1}{2}(X^2-Y^2)$, we must have the case of six lattice points discussed at the end of \Go{\Here-19}{§ 7}. They then lie as shown in \Go{\Here-fig-25}{Fig. 25}, with the side through $A$ containing a second lattice point, $B$. If, on the other hand, a lattice point different from $A$, say $(r, s)=B$, lies \emph{in the interior} of the parallelogram, then the parallelogram necessarily contains, apart \Pg{38}from the origin, only the four lattice points $(p, q)$, $(-p, -q)$, $(r, s)$, $(-r, -s)$ and no others (\Go{\Here-fig-26}{Fig. 26}). If we now divide the parallelogram into four quadrants by drawing the midlines parallel to its sides, it is easy to see that $A$ and $B$ cannot lie in the same quadrant (and eo ipso cannot lie in opposite quadrants either): for otherwise the point $(p-r, q-s)$ would also fall in the parallelogram, which would then contain more than four lattice points (apart from $O$) not all on its boundary, and that is impossible. So the quotient $\left|\frac{\xi}{\eta}\right|$ will in any case be smaller for $B$ than for $A$:
\FA{2-24}\[\left|\frac{\xi}{\eta}\right|_{B}<\left|\frac{\xi}{\eta}\right|_{A}. \tag{24}\]
\Figs{\Fig{25}{A pair of axes $\xi$ and $\eta$, four branches of hyperbolas and a tangent parallelogram with its vertices on the axes; the origin and six lattice points on the boundary are drawn as dots, one of them labeled $A$, and two points of contact are marked by small cross strokes.}%
\Fig{26}{A pair of axes $\xi$ and $\eta$ with the origin $O$, four branches of hyperbolas and two tangent parallelograms through $A$ with the vertices $\Eta$, $\Xi$ and $\Eta'$, $\Xi'$ on the axes, together with dashed midlines through $O$, the lattice points $A$, $B$, $B'$ and their unlabeled opposite points, and the point $(B)$, drawn as a small circle.}}

If we now draw the other tangent to the same branch of the hyperbola through $A$, it is clear for the same reasons as before that the corresponding \Example{62}tangent parallelogram will contain another solution of \FR{2-22}{(22)} besides $(p, q)$, say $(r', s')=B'$. Again a midline of the new parallelogram will separate this point from $(p, q)$, so we certainly have
\FA{2-25}\[\left|\frac{\xi}{\eta}\right|_{A}<\left|\frac{\xi}{\eta}\right|_{B'}. \tag{25}\]

We now let one of the tangents drawn through $A$, $A\Eta$, slide continuously along the hyperbola toward the other, $A\Xi'$, until it coincides with $A\Xi'$. The point $A$ stays \Pg{39}in the interior of the triangle formed by the axes and the moving tangent throughout. Consequently, while $B$ is in the parallelogram, there can be no $B'$ or any additional lattice point other than the origin $O$ and the points symmetric to $A, B$ about $O$. It is therefore clear that at some moment the point $B$ will leave the parallelogram, and that for a while afterward neither $B$ nor any new lattice point will be in it. The tangent is thus sure to pass through positions where the corresponding parallelogram contains no lattice points other than $(0, 0)$, $(p, q)$, $(-p, -q)$, which is what we had to prove.

\setcounter{footnote}{0}\PaperStart{21}{§ 9. The chain of the primitive solutions}
\SecTitle{§~9.}{The \Example{38}chain of the primitive solutions.}

It is now easy to show that there cannot be a primitive solution of inequality \FR{2-22}{(22)} for which the absolute value of $\xi/\eta$ lies between the absolute values $\left|\frac{\xi}{\eta}\right|_{A}$ and $\left|\frac{\xi}{\eta}\right|_{B}$.

For suppose $C=(x, y)$ were such a solution. Let $(B)$ and $(C)$ be the points in the positive $\xi, \eta$-quadrant that agree with $B$ and $C$, respectively, in the absolute values $|\xi|$, $|\eta|$, so that they are $B$ and $C$ themselves or reflections of them across the axes or through the point $O$. Our assumption means that $(C)$ lies in the angle $AO(B)$ formed by the rays drawn from $O$ through $A$ and $(B)$. By what we have just proved, we could then draw a tangent to the branch of the hyperbola in the first quadrant that leaves the point $(C)$ on the side of the origin, but $A$ and $(B)$ on the other side—and this would in any case require $(C)$ to lie inside the triangle $OA(B)$. But then one of the two tangent parallelograms formed from the two tangents through $A$ would contain all three points $A, B, C$ and the points symmetric to them about $O$, and not all of them would lie on its boundary, which is impossible.
\Figs{\Fig{27}{Axes $\xi$ and $\eta$ with the origin $O$ and a branch of a hyperbola in the first quadrant with four tangents, two of which pass through $A$, one through $(B)$ and one through $B'$. Dashed are two rays from $O$ through $(B)$ and through $A$, and the segment from $(B)$ to $A$. The points $A$, $B$ (to the left of the $\eta$-axis) and $B'$ (at the lower right) are drawn black, the points $(B)$ and $(C)$ as small circles.}}

With this, the moving tangent to the branch of the hyperbola $\xi\eta=\frac{1}{2}$, $\xi>0$, gives us a way to bring out all the primitive solutions $(x, y)$ of inequality \FR{2-22}{(22)} for which $\eta\geq 0$ in a quite definite order, \Pg{40}by singling them out one after another. We start the tangent from a given position and let it slide out to infinity along the branch of the hyperbola, once in one direction and once in the other, continually drawing its reflection across the $\eta$-axis. This gives us a chain of the primitive solutions $A_{\varkappa}$ of \FR{2-22}{(22)} lying above the $\xi$-axis, starting from any such solution $A_0$, with the order of the solutions given by one of the inequalities
\FA{2-26}\[\left|\frac{\xi}{\eta}\right|_{A_{\varkappa}}>\left|\frac{\xi}{\eta}\right|_{A_{\varkappa+1}},\quad\text{or}\quad\left|\frac{\eta}{\xi}\right|_{A_{\varkappa}}>\left|\frac{\eta}{\xi}\right|_{A_{\varkappa-1}}, \tag{26}\]
depending on which way we go along the chain, and with $A_{\varkappa}, A_{\varkappa+1}$ or $A_{\varkappa}, A_{\varkappa-1}$ denoting two neighboring links of the chain. We can state this rule for the order more precisely still. Draw through the point $A_{\varkappa}$ the one of the two tangents in question whose parallelogram contains the next point $A_{\varkappa+1}$. Then, as we have seen, $A_{\varkappa}$ and $A_{\varkappa+1}$ must lie in two adjacent quadrants of the four into which we divide this parallelogram by drawing its midlines (\Go{\Here-fig-28}{Fig. 28}); from this it necessarily follows that
\FA{2-27}\[|\xi|_{A_{\varkappa}}>|\xi|_{A_{\varkappa+1}}, \tag{27}\]
and in just the same way, if we exchange the roles of $A_{\varkappa}$ and $A_{\varkappa+1}$ here, we get
\FA{2-28}\[|\eta|_{A_{\varkappa}}<|\eta|_{A_{\varkappa+1}}. \tag{28}\]

\emph{Our procedure thus puts the primitive solutions of \FR{2-22}{(22)} in an order in which $|\xi|$ keeps decreasing and $|\eta|$ keeps increasing, or the other way around, according to the direction in which the tangent moves. For two successive primitive solutions $A_{\varkappa}$, $A_{\varkappa+1}$, the triangle $OA_{\varkappa}A_{\varkappa+1}$ has in each case the area $\frac{1}{2}$, whether traversed in the positive or the negative sense.}

\setcounter{footnote}{0}\PaperStart{22}{§ 10. Chains with an end}
\SecTitle{§~10.}{Chains with an end.}

Provided neither axis contains a lattice point other than the origin, the chain of the primitive solutions of \FR{2-22}{(22)} will extend to infinity in both directions. It is otherwise if there are lattice points on one or both axes as well, and these are the limiting cases we now want to consider.

Suppose, say, that there are lattice points on the $\xi$-axis, and let $A_0$ be the nearest of them to the origin on the positive side. Allowing an appropriate integral unimodular transformation of the variables, we can assume that $A_0$ has \Pg{41}coordinates $1, 0$. Then, since $A_0$ lies on the line $\eta = 0$ (cf. \FR{2-20}{(20)}), we get
\[\gamma = 0\]
and hence
\[\alpha = \frac{1}{\delta},\]
from which we have
\[\xi = \frac{1}{\delta}(x + \beta\delta y), \quad \eta = \delta y.\]
Since all that matters here are the values of $|\xi\eta|$, we may take $\delta = 1$, and if we now put $-a$ for $\beta\delta$, we can write the two forms as
\FA{2-29}\[\xi = x - ay, \; \eta = y. \tag{29}\]
The limiting case we are considering thus comes down, in essence, to the coefficients of the original form $\eta$ having a rational ratio.
\Figs{\Fig{28}{Four branches of hyperbolas around the pair of axes with the center $O$, two tangent parallelograms with vertices on the axes, dashed parallels to the axes and dashed segments from $O$ to the points of contact, together with lattice points, of which $A_{\varkappa+1}$ and $A_\varkappa$ are labeled, and a small circle labeled $(A_{\varkappa+1})$.}%
\Fig{29}{Axes $\xi$ and $\eta$ with the origin $O$, a branch of a hyperbola and two tangents to it, one of which passes through the point $A_0$ on the $\xi$-axis, the other through the point $A_1$.}}

Now draw through the point $A_0$ the tangent to the hyperbola $\xi\eta = \frac{1}{2}$ whose point of tangency is at a finite distance (\Go{\Here-fig-29}{Fig. 29}). The corresponding tangent parallelogram of area 4 contains a further primitive solution $A_1$ above the $\xi$-axis, and there is then no primitive solution\Sic{4} $C$ that satisfies
\FA{2-30}\[0 < \left|\frac{\eta}{\xi}\right|_C < \left|\frac{\eta}{\xi}\right|_{A_1}, \tag{30}\]
as we can prove in exactly the same way as in \Go{\Here-21}{§ 9}. Next draw through $(A_1)$ the tangent to $\xi\eta = \frac{1}{2}$ whose point of tangency has the larger $|\xi|$. The corresponding tangent parallelogram contains the point $A_0$, and if we then let this last tangent slide along the hyperbola in the direction \Pg{42}of increasing $|\xi|$, from then on the parallelogram, changing with it, will contain only the single primitive solution $A_0$, for any further $C$ would in any case have to satisfy inequality \FR{2-30}{(30)}, which is impossible.

\emph{Thus in this limiting case the chain of the primitive solutions of \FR{2-22}{(22)} breaks off at the point $A_0$ in the direction of increasing $|\xi|$, and in $A_0$ we have a first solution, the one the chain starts from.}

From there the chain may extend to infinity in the direction of decreasing $|\xi|$, or it may break off in that direction too. It breaks off if and only if there are lattice points on the $\eta$-axis as well, that is, if the equation $\xi = x - ay = 0$ has integral solutions other than the origin; for this it is evidently necessary and sufficient that $a$ be rational. If, on the other hand, $a$ is irrational, the chain is endless in that direction.

This case $\eta = y$ is of particular arithmetical interest. We see that the chain of the primitive solutions $(x, y)$ of $|\xi\eta| = |(x - ay)y| < \frac{1}{2}$ that we get in this case gives, in the quantities $x/y$, the successive convergents of a continued fraction for $a$ that converges the fastest of all possible continued fractions for $a$.\footnote{On this, cf. Minkowski, Über die Annäherung an eine reelle Größe durch rationale Zahlen. Math. Ann. vol. LIV, p. 91 ff.}

\setcounter{footnote}{0}\PaperStart{23}{§ 11. Inhomogeneous decomposable quadratic expressions}
\SecTitle{§~11.}{Inhomogeneous decomposable quadratic expressions.}

We now want to consider inhomogeneous decomposable quadratic expressions of the form
\FA{2-31}\[(\xi - \xi_0)(\eta - \eta_0) = (\alpha x + \beta y - \xi_0)(\gamma x + \delta y - \eta_0), \tag{31}\]
which call for considerations substantially different from those for homogeneous expressions. The most important application of the investigation we will make of such forms concerns the question of how to approximate zero by the expression $x - ay - b$, where $a$, $b$ are arbitrary real quantities, using rational integers $x$, $y$. Chebyshev stated the first theorems on this subject\footnote{Ob odnom arifmetičeskom woprosje. (On an Arithmetical Question.) Denkschr. d. Petersb. Akad. vol. X, 1866. (Also in French translation in “Oeuvres de P. L. Tchebychef”, ed. by Markov and Sonin, vol. 1, p. 637 ff.)}, proving the existence of integral solutions $(x, y)$ of the inequality
\[|x - ay - b| < \frac{2}{|y|}\]
\Pg{43}and constructing such solutions with the help of two successive convergents at a time of the continued fraction to be formed for $a$. Hermite took up Chebyshev's theorems\footnote{Sur une extension donnée à la théorie des fractions continues par M. Tchebychef. Crelle's J. vol. 88, 1880.} and gave a second proof, which rests on a lemma about definite ternary quadratic forms and gives a somewhat closer approximation than Chebyshev's.

In what follows we will treat the problem geometrically, and so not only reach a more general result than Chebyshev's but also make the approximation of the expressions in question to zero considerably sharper. In place of the special quadratic expression $(x - ay - b)y$, we consider the more general expression \FR{2-31}{(31)}, and we will prove that integers $x$, $y$ can always be found for it such that
\FA{2-32}\[|(\xi - \xi_0)(\eta - \eta_0)| \leq \frac{1}{4}; \tag{32}\]
in some circumstances the two numbers $x$, $y$ may both be zero. It will also turn out that the equality sign is needed here only when the expression $(\xi - \xi_0)(\eta - \eta_0)$ in the variables $x$, $y$ is arithmetically equivalent to the expression $(X - \frac{1}{2})(Y - \frac{1}{2})$.

First we will set out the idea behind the geometric method that will lead us to this conclusion.

Let a convex gauge figure of area $J$ be given with the origin as its center. It is to be so small that, when we translate it from there to every other lattice point as center, all the resulting figures lie apart (\Go{\Here-fig-30}{Fig. 30}). We dilate these figures, in the way we have already used several times, outward from their centers at a continuously increasing ratio of dilation $t$, until they first touch. In the notation introduced in \Go{\Here-14}{§ 2}, the figures we now have correspond to the parameter $t = M/2$, and each has area $M^2 J/4$. In general there will still be gaps between the figures. Now we dilate them further until, at some other definite value of the parameter, say $t = N/2$ \Pg{44}(and thus with area $N^2 J/4$ for each figure), they leave no more gaps but cover the whole plane completely and at least once. This point must evidently have been reached by the time the figure about the origin completely encloses the region
\[-\frac{1}{2} \leq x \leq \frac{1}{2}, \quad -\frac{1}{2} \leq y \leq \frac{1}{2}.\]
Now while we proved that there is an upper bound for the area $M^2 J/4$, namely the bound 1, no upper bound can in general be given for $N^2 J/4$. (For example, it is enough to take as gauge figure an ellipse whose major axis lies, say, on the $x$-axis and whose ratio of minor to major axis is suitably small, to make the parameter $N/2$ exceed any bound we care to name. \Go{\Here-fig-31}{Fig. 31}.) Nevertheless, there are certain special figures for which an upper bound for $N^2 J/4$ exists: this is always the case when the figure of parameter $M$ contains more than two lattice points on its boundary.
\Figs{\Fig{30}{Nine lattice points in three rows as the centers of nine squares, around each point two similar convex figures in solid lines, of which the larger ones touch one another at the top and bottom in each column, and a still larger dashed one, the dashed ones overlapping one another; without letters or numbers.}}

We now take as our gauge figure any parallelogram centered at the origin whose diagonals lie on the lines given by the equations
\FA{2-33}\[\begin{gathered} \xi = \alpha x + \beta y = 0, \\ \eta = \gamma x + \delta y = 0 \\ (\alpha\delta - \beta\gamma = 1)\end{gathered} \tag{33}\]
(\Go{\Here-fig-32}{Fig. 32}). We translate this parallelogram to every other lattice point as center and dilate the resulting figures in the way just described until they cover the whole plane without gaps for the first time, that is, until they become \emph{$N/2$-parallelograms}, as we will call them for short. Suppose this happens when the half-diagonals of each parallelogram have reached the lengths $2\varrho$, $2\sigma$, and hence its area has reached the value $8\varrho\sigma$. Then for any point $P_0 = (x_0, y_0)$ given in the plane, whose $\xi$- and $\eta$-coordinates are $\xi_0$, $\eta_0$, we can find at least one lattice point $P^* = (x^*, y^*)$, or $(\xi^*, \eta^*)$, \Pg{45}such that the $N/2$-parallelogram centered at that lattice point contains the given point.
\Figs{\Fig{31}{Axes $x$ and $y$ with three rows of lattice points, around the origin a square and two similar elongated ellipses with their major axis along the $x$-axis, of which the larger encloses the square.}%
\Fig{32}{Axes $\xi$ and $\eta$ in an oblique point lattice, around the origin a parallelogram with its vertices on the axes, inside it a smaller parallelogram in solid lines and around it a larger dashed one with lattice points on its boundary, at the upper right a translated parallelogram around the lattice point $\xi^*, \eta^*$, in which the point $\xi_0, \eta_0$ is marked.}}

Now the interior and boundary of the parallelogram centered at the origin are defined by the inequality
\FA{2-34}\[\left|\frac{\xi}{2\varrho}\right| + \left|\frac{\eta}{2\sigma}\right| \leq 1, \tag{34}\]
and the parallelogram about $(\xi^*, \eta^*)$ comes from the first by translation through $\xi^*$, $\eta^*$ along the $\xi$- and $\eta$-axes. So $\xi_0$, $\eta_0$ must satisfy the inequality
\FA{2-35}\[\frac{|\xi_0 - \xi^*|}{2\varrho} + \frac{|\eta_0 - \eta^*|}{2\sigma} \leq 1, \tag{35}\]
and all the more must they satisfy the inequality
\FA{2-36}\[\sqrt{\frac{|\xi_0 - \xi^*|}{\varrho} \cdot \frac{|\eta_0 - \eta^*|}{\sigma}} \leq 1, \tag{36}\]
since the geometric mean of two (nonnegative) quantities cannot be greater than the arithmetic mean of the same quantities. We write inequality \FR{2-36}{(36)} as follows:
\FA{2-37}\[|(\xi^* - \xi_0)(\eta^* - \eta_0)| \leq \varrho\sigma. \tag{37}\]

The question now is whether we can always draw a parallelogram with its diagonals on the given lines $\xi = 0$, $\eta = 0$ for which the quantity $8\varrho\sigma$, that is, the area of the corresponding $N/2$-parallelogram, does not exceed a certain finite quantity independent of the choice of the forms $\xi$, $\eta$. We can indeed: for any given diagonal lines \FR{2-33}{(33)} we will be able to construct $N/2$-parallelograms centered at the origin in such a way that translating the $N/2$-parallelogram in question from the origin to every lattice point as center covers the plane without gaps and \emph{nowhere more than twice}. Since a covering that is twofold everywhere would give each lattice point an area exactly $= 2$, such an $N/2$-parallelogram must then have area $\leq 2$, so for it $\varrho\sigma \leq \frac{1}{4}$, and by \FR{2-37}{(37)} we will thus have found a system of integral solutions $x$, $y$ of the inequality
\FA{2-38}\[|(\xi - \xi_0)(\eta - \eta_0)| \leq \frac{1}{4} \tag{38}\]
or, in the special case mentioned at the beginning of this section, of the inequality
\FA{2-39}\[|(x - ay - b)y| \leq \frac{1}{4}. \tag{39}\]

\setcounter{footnote}{0}\PaperStart{24}{§ 12. Pairs of primitive solutions}
\SecTitle{\Pg{46}§~12.}{Pairs of primitive solutions.}

The chain of the primitive solutions of the inequality $|\xi\eta| < \frac{1}{2}$ leads us to parallelograms of the kind just mentioned.

We draw a tangent to the hyperbola $\xi\eta = \frac{1}{2}$ through a point $A$ corresponding to a primitive solution of this inequality and lying, say, in the first $\xi$\nobreakdash-, $\eta$-quadrant (\Go{\Here-fig-33}{Fig. 33}). The corresponding tangent parallelogram then contains a second primitive solution $B$ in the same quadrant or in the second one; again let $(B)$ denote $B$ itself in the first case and, in the second, the reflection of $B$ across the $\eta$-axis (the point with the same $\eta$-coordinate and the opposite $\xi$-coordinate as $B$). We let the tangent in question (if it does not already pass through $(B)$; cf. \Go{\Here-fig-25}{Fig. 25}, \Go{\Here-p-38}{p. 38}) slide along the hyperbola toward the point $(B)$ until it reaches it. The parallelogram corresponding to this new position of the tangent will still contain the point $A$, so it is clear that at some point in its motion the tangent must be parallel to the line joining the points $A$, $(B)$. We take the tangent parallelogram corresponding to this intermediate (or initial) position as our gauge figure. The corresponding figure of parameter $M$ will then have both points $A$, $B$ on its boundary, and if we now form the homothetic figure of parameter $M/2$ and construct figures congruent to it and similarly oriented with the individual lattice points as centers, the figure about the origin $O$ touches each of the four figures about $A$, about $B$, and about their opposite points with respect to $O$. As a result, the gaps between all the figures we have drawn can no longer merge into unbounded regions, as they could in other circumstances (cf. \Go{\Here-fig-7}{Fig. 7}); instead they will be entirely separate from one another, and each will itself have the shape of a parallelogram. The whole figure then looks either as in \Go{\Here-fig-34}{Fig. 34} or as \Pg{47}in \Go{\Here-fig-35}{Fig. 35}\footnote{Here we imagine the coordinate system of $x$, $y$ chosen so that the figures come out square.}, according as each parallelogram rests against one neighboring parallelogram on each of its four sides or touches two parallelograms on each of just two opposite sides, that is, according as $A$ and $B$ (\Go{\Here-fig-33}{Fig. 33}) lie in two adjacent $\xi$\nobreakdash-, $\eta$-quadrants or in the same one. The gaps disappear entirely if the line $A\,(B)$ is itself a tangent to the hyperbola; on the other hand they would become as large as the $M/2$-parallelograms (congruent to them) if $A$ and $B$ both lay on the axes, which would mean that the form $\xi\eta$ in the variables $x$, $y$ was arithmetically equivalent to the form $XY$.
\Figs{\Fig{33}{A pair of axes with the origin $O$, four branches of hyperbolas, a tangent parallelogram in solid lines and a dashed homothetic parallelogram through the points $A$, $B$, the mirror image $(B)$ (a small circle) and the two unlabeled opposite points, together with smaller dashed parallelograms around $O$, $A$, $B$ and the opposite points.}%
\Fig{34}{Three rows of four tilted squares each, in solid lines and with their centers, which adjoin a neighboring square with each of their four sides and leave small gaps, around each of them a larger dashed square; without letters or numbers.}}

Now to make the gaps disappear we need only dilate the figures homothetically far enough that, in the direction of the shorter side of a gap, they extend beyond their original boundary by half the length of that side. The figures will then cover the whole plane without gaps and evidently nowhere more than twice. It follows that the area of each of the resulting parallelograms is $\leq 2$. This conclusion can be made rigorous without difficulty in the way used in \Go{\Here-15}{§ 3}, and from it the result stated at the end of \Go{\Here-23}{§ 11} follows at once.
\Figs{\Fig{35}{Three horizontal rows, shifted against one another, of four squares each, in solid lines and with their centers, with narrow rectangular gaps between the squares of each row, around each square a larger dashed square; without letters or numbers.}}

\setcounter{footnote}{0}\PaperStart{25}{§ 13. Sums of powers}
\SecTitle{§~13.}{Sums of powers.}

We now want to apply our theorems on convex figures to a fairly general case.

\Pg{48}Let two linear forms
\FA{2-40}\[\xi = \alpha x + \beta y, \quad \eta = \gamma x + \delta y \tag{40}\]
with positive determinant
\FA{2-41}\[\Delta = \alpha\delta - \beta\gamma > 0 \tag{41}\]
be given. In the positive $\xi$\nobreakdash-, $\eta$-quadrant we consider the curve given by the equation
\FA{2-42}\[\xi^p + \eta^p = 1, \tag{42}\]
taking $p$ to be any real quantity $\geq 1$; we assume here that the coordinate system in $\xi$, $\eta$ is rectangular, choosing the coordinate system in $x$, $y$ accordingly (\Go{\Here-fig-36}{Fig. 36}). Everywhere in the positive quadrant the curve \FR{2-42}{(42)} satisfies the condition
\FA{2-43}\[0 \leq \xi \leq 1 \text{ and } 0 \leq \eta \leq 1. \tag{43}\]
We reflect the curve across each axis as well, and through the origin, and so get a figure centered at the origin whose interior together with its boundary is defined by the inequality
\FA{2-44}\[|\xi^p| + |\eta^p| \leq 1. \tag{44}\]
For $p = 1$ it becomes a square with vertices $(\xi, \eta) = (\pm 1, 0)$, $(0, \pm 1)$\Sic{5}; as $p$ increases from there, equation \FR{2-42}{(42)} gives larger and larger values of $|\eta|$ for one and the same value of $|\xi|$, and vice versa. The whole figure thus swells little by little, and its boundary hugs more and more closely the square bounded by the sides $\xi = \pm 1$, $\eta = \pm 1$, which can therefore be taken as the limiting case of the figure for $p = \infty$.
\Figs{\Fig{36}{A pair of axes $\xi$ and $\eta$ with the origin $O$, in it the square with the vertices $(1,1)$, $(-1,1)$, $(-1,-1)$, $(1,-1)$, the square with the vertices $(1,0)$, $(0,1)$, $(-1,0)$, $(0,-1)$ and, between the two, two closed convex curves through the last four points.}}

It is easy to see that the figure under consideration is convex as long as $p > 1$. It is enough to show that $\eta'' = \frac{d^2\eta}{d\xi^2}$ is negative throughout the first quadrant. Indeed, \FR{2-42}{(42)} \Pg{49}gives
\FA{2-45}\[\eta' = \frac{d\eta}{d\xi} = -\left(\frac{\xi}{\eta}\right)^{p-1}, \tag{45}\]
from which, by logarithmic differentiation, we get
\[\frac{\eta''}{\eta'} = (p-1)\left(\frac{1}{\xi} - \frac{\eta'}{\eta}\right),\]
or, using \FR{2-45}{(45)},
\[\eta'' = -(p-1)\left(\frac{\xi}{\eta}\right)^{p-1}\left(\frac{1}{\xi} + \frac{\xi^{p-1}}{\eta^p}\right),\]
or, by \FR{2-42}{(42)},
\[\eta'' = -(p-1)\,\frac{\xi^{p-2}}{\eta^{2p-1}}.\]
Since $\xi$ and $\eta$ are both positive, this shows that our assertion holds for $p > 1$; at the same time we see that the corresponding figure would cease to be convex for values $p < 1$.

We now take the figure \FR{2-44}{(44)}, with $p > 1$, as our gauge figure; let its area be $J$. By dilating all its diameters in the ratio $t : 1$ we arrive at a homothetic figure
\FA{2-46}\[\left|\frac{\xi}{t}\right|^p + \left|\frac{\eta}{t}\right|^p \leq 1. \tag{46}\]
If we give $t$ a value $M$ such that the boundary of the corresponding figure touches lattice points and its interior contains the origin as its only lattice point, then by Theorem \Go{\Here-th-t-VII}{VII} the area $M^2 J$ of this figure must be $\leq 4$. But as long as $p$ is finite and $> 1$, it cannot be $= 4$, because for such $p$ the boundary of the figure is made up entirely of curved pieces, and the corresponding figures of parameter $M/2$, constructed in the usual way about the lattice points $(x, y)$, will certainly leave gaps between them in the plane. Thus the inequality that must hold is
\FA{2-47}\[M^2 J < 4 \quad \text{or} \quad M < \frac{2}{\sqrt{J}}. \tag{47}\]

Now
\[J = \iint dx\, dy = \frac{1}{\Delta} \iint d\xi\, d\eta,\]
where the region of integration in $\xi, \eta$ is given by inequality \FR{2-44}{(44)}; or, taking $J$ to be four times the area of the part of the figure in the first quadrant, we have
\FA{2-48}\[J = \frac{4}{\Delta} \iint d\xi\, d\eta, \tag{48}\]
\Pg{50}with the integral taken over the region
\[\xi^p + \eta^p \leq 1, \quad \xi \geq 0, \quad \eta \geq 0.\]
If we make the substitution
\[\xi^p = \varrho, \quad \eta^p = \sigma\]
in the integral, expression \FR{2-48}{(48)} becomes
\[J = \frac{4}{p^2 \Delta} \iint \varrho^{\frac{1}{p}-1} \sigma^{\frac{1}{p}-1} d\varrho\, d\sigma,\]
where the integral is over the region
\[\varrho + \sigma \leq 1, \quad \varrho \geq 0, \quad \sigma \geq 0.\]
By a known formula we can express this last expression in terms of values of the gamma function as follows:
\FA{2-49}\[J = \frac{4}{\Delta}\, \frac{\left(\Gamma\left(1 + \frac{1}{p}\right)\right)^2}{\Gamma\left(1 + \frac{2}{p}\right)}. \tag{49}\]
We set
\FA{2-50}\[\frac{\left(\Gamma\left(1 + \frac{2}{p}\right)\right)^{\frac{1}{2}}}{\Gamma\left(1 + \frac{1}{p}\right)} = \varkappa_p \tag{50}\]
and so have
\[J = \frac{4}{\varkappa_p^2 \Delta},\]
from which by \FR{2-47}{(47)} we get
\FA{2-51}\[M < \varkappa_p \sqrt{\Delta}. \tag{51}\]

On the other hand, for any point $(x, y)$ on the boundary of the figure of parameter $M$ we have
\[|\alpha x + \beta y|^p + |\gamma x + \delta y|^p = M^p;\]
by \FR{2-51}{(51)} it follows that
\FA{2-52}\[|\alpha x + \beta y|^p + |\gamma x + \delta y|^p < \varkappa_p^p \Delta^{\frac{p}{2}}, \tag{52}\]
and the fact that there are \emph{lattice points} on the boundary of this figure leads us to the following theorem:

\AtKey{\Here-th-t-VIII}VIII. \emph{If $\xi = \alpha x + \beta y$, $\eta = \gamma x + \delta y$ are two linear forms with positive determinant $\Delta$, and $p$ is any real quantity $> 1$, then integral values of the variables $x, y$, not both zero, can always be found such that}
\FA{2-53}\[|\xi|^p + |\eta|^p < \varkappa_p^p \Delta^{\frac{p}{2}}, \tag{53}\]
\emph{where $\varkappa_p$ is the numerical factor \FR{2-50}{(50)}.}

\setcounter{footnote}{0}\PaperStart{26}{§ 14. The greatest value of the minimum of |ξ|ᵖ + |η|ᵖ}
\SecTitle{\Pg{51}§~14.}{The \Example{42}greatest value of the minimum of $|\xi|^p + |\eta|^p$.}

The inequality sign in \FR{2-53}{(53)} shows that the minimum of the expression $|\xi|^p + |\eta|^p$ for integral $x, y \neq 0, 0$ always lies below the quantity $\varkappa_p^p \Delta^{p/2}$ and never reaches it. Consequently, the \emph{greatest} value the quantity $M/\sqrt{\Delta}$ (cf. \FR{2-51}{(51)}) can reach for a given $p$ when we vary the coefficients $\alpha, \beta, \gamma, \delta$ at will—if there is such a value at all, which remains to be proved—must be smaller than $\varkappa_p$. We will now try to learn more about this possible maximum of $M/\sqrt{\Delta}$.

First we see at once that the expression $M/\sqrt{\Delta}$ is unchanged if the forms $\xi, \eta$ are replaced by $\tau\xi, \tau\eta$, where $\tau$ is any positive constant. Now take $\tau$ to be the value of $1/M$ corresponding to the forms $\xi, \eta$. Then the parameter $M$ for the system of forms $\xi/M, \eta/M$ becomes 1; if we again denote the new forms and their determinant by $\xi, \eta, \Delta$, our task comes down to finding the greatest value of $1/\Delta$ or the least value of $\Delta$, as $\alpha, \beta, \gamma, \delta$ vary in such a way that the corresponding gauge figure
\FA{2-54}\[|\xi|^p + |\eta|^p = 1 \tag{54}\]
always has the origin as its only interior lattice point, but has lattice points on its boundary. We add that we need not expressly require lattice points on the boundary of \FR{2-54}{(54)}; for if all we stipulate is $M \geq 1$, a minimum of $\Delta = M^2 \cdot (\Delta/M^2)$ of itself forces $M = 1$.

The problem, put this way, has a clear geometric interpretation. We imagine the coordinate system of $\xi, \eta$ and the figure \FR{2-54}{(54)} in it held fixed, while the coordinates $x, y$, and with them the arrangement of parallelograms in the number lattice in $x, y$, vary with the changes in $\alpha, \beta, \gamma, \delta$. The area of the parallelogram given in the $x$, $y$ lattice by
\FA{2-55}\[0 \leq x < 1, \quad 0 \leq y < 1, \tag{55}\]
which we will simply call the \emph{\Example{31}fundamental parallelogram in $x, y$}, works out in the $\xi$- and $\eta$-coordinates to
\[\iint d\xi\, d\eta = \Delta \iint dx\, dy = \Delta.\]
Now that we have this geometric meaning for $\Delta$, we can put our task as follows: \emph{Given the figure \FR{2-54}{(54)} in a fixed coordinate system} \Pg{52}\emph{of $\xi, \eta$ with origin $O$, we are to find the number lattices in $x, y$ with origin $O$ that send no lattice point other than $O$ into the interior of the figure \FR{2-54}{(54)} and have a fundamental parallelogram of the smallest possible area.}

This way of putting the question also gives us the means to tackle it. We will assume here that $p$ is finite and $> 1$, so that the figure \FR{2-54}{(54)} is convex but is not a parallelogram; after all, we have already dealt with the case of a parallelogram. In the coordinate system of $\xi, \eta$, which we will take to be an ordinary rectangular one, we first construct an arbitrary number lattice in $x, y$ with $O$ as origin such that none of the lattice points $(x, y)$ other than $O$ falls in the interior or on the boundary of the figure \FR{2-54}{(54)}. Then we imagine translating the fundamental parallelogram $OABC$, given in this lattice by \FR{2-55}{(55)}, from $O$ to each of the lattice points $(x, y)$.\Sic{6} This gives a network of parallelograms that together cover the plane simply and without gaps. We vary this network by moving a vertex of $OABC$ not opposite $O$, say $A$, along the line joining it to $O$, toward $O$, while holding fixed the vertex $C$ opposite $A$ and moving the other lattice points $(x, y)$ at the same time so that they always remain a network of parallelograms. Meanwhile, the area of $OABC$ evidently decreases continuously and can be made arbitrarily small. We are to vary the lattice in this way until for the first time lattice points off the fixed line $OC$ fall on the boundary of the figure \FR{2-54}{(54)}. This is bound to happen, by Theorem \Go{\Here-th-t-VII}{VII}, before the area of $OABC$ shrinks to a quarter of the area of the figure \FR{2-54}{(54)}.
\Figs{\Fig{37}{A parallelogram lattice with solid lines and black lattice points, with the rectangular axes $\xi$, $\eta$ and the oblique axes $x$, $y$ through the origin $O$. On its lines parallel to the $x$-axis, somewhat nearer to the $y$-axis, lie the white points of a second lattice, which are joined by dashed parallels to the $y$-axis. Around $O$ lies a convex curvilinear figure with four vertices on the axes $\xi$, $\eta$; of the fundamental parallelogram with the vertices $O$, $A$, $B$, $C$, the point $C$ lies on its boundary and $A$ just outside, next to a white point on the boundary.}}

Suppose now that only one pair of lattice points falls on the boundary of the figure. The coordinates of each are certainly coprime, so we can transform the lattice in $x, y$ \Pg{53}into itself by a suitable integral substitution of determinant 1 such that the fundamental parallelogram of the new coordinates, which for simplicity we will still call $x, y$, has as one side the segment between $O$ and one of the two lattice points that have reached the perimeter of the figure (see \Go{\Here-fig-37}{Fig. 37}). Let this parallelogram again be denoted by $OABC$, with $C$ the lattice point just named. We again imagine drawing the corresponding network of parallelograms and vary it on exactly the same principle as before, moving the vertex $A$ opposite $C$ in $OABC$ along the line $OA$ toward $O$ and at the same time reducing the area of $OABC$, until new lattice points reach the boundary of the figure \FR{2-54}{(54)}. Again, this is bound to happen, for the same reason as before, and no later than the corresponding moment there. At least four lattice points then lie on the perimeter of the figure.

If even now no more than four lattice points fall on the boundary of the figure, we pick any two of them that do not lie on one line with the origin. By an earlier argument\footnote{Cf. \FR{2-18}{(18)}, \Go{\Here-p-33}{p. 33}. Clearly only the second possibility $ps - qr = 1$ discussed there comes into play here.}, the determinant of the coordinates of these points is necessarily $= \pm 1$, so we can again transform the coordinates of the lattice unimodularly in such a way that these two points, which we may now call $A, C$, get the new coordinates $1, 0$ and $0, 1$, respectively. Next we complete the triangle $OAC$ to the parallelogram $OABC$ with $B = (1, 1)$ and again vary the network of parallelograms belonging to $OABC$, this time by moving $C$ along the boundary of the figure toward the line $OA$, so that the area of $OABC$ once more steadily decreases (\Go{\Here-fig-38}{Fig. 38}). We are to do this until new lattice points reach the perimeter of the figure.
\Figs{\Fig{38}{A net of parallelograms in solid lines with black lattice points and a dashed net with white lattice points, which agrees with the first on the $x$-axis and is shifted a little downward to the right above it and a little upward to the left below it; in addition the axes $\xi$, $\eta$ and $x$, $y$ through the origin $O$, a convex curve around $O$ with vertices on the axes $\xi$, $\eta$, and the points $A$, $C$ on the curve and $B$ outside it.}}

At least \Pg{54}three pairs of lattice points, $A, A', B, B', C, C'$ (\Go{\Here-fig-39}{Fig. 39}), now lie on the boundary of the figure \FR{2-54}{(54)}. We can think of any two of these lattice points that do not lie on a line with the origin, say $A, B$, as having coordinates $(1, 0)$ and $(0, 1)$, respectively. Two more of the six lattice points must then have coordinates $\pm 1, \pm 1$, and since these lattice points are arranged in pairs about $O$ as center, we can, if necessary by imagining $x, y$ replaced by $-y, x$, assume that the coordinates of $A, B, C$ are $1, 0$; $0, 1$; $-1, 1$, respectively. Under the given conditions there is no way for more than these six lattice points to lie on the boundary of the figure. The only other points that could lie there are $(1, 1)$, $(-1, -1)$; but since $(1, 1)$ and $(-1, 1)$ give the determinant 2, that would contradict the requirement that the area of the figure \FR{2-54}{(54)} be $< 4$ here.
\Figs{\Fig{39}{A convex curve around the origin $O$ with vertices on the axes $\xi$, $\eta$, together with the oblique axes $x$, $y$ and the hexagon inscribed in the curve with the vertices $A$ $(1,0)$, $B$ $(0,1)$, $C$ $(-1,1)$, $A'$, $B'$, $C'$.}}

It is now clear that we need look for systems of values $\alpha, \beta, \gamma, \delta$ that give the minimum of $\Delta$ only among those corresponding to \Go{\Here-fig-39}{Fig. 39}, that is, those for which each of the six points $(\pm 1, 0)$, $(0, \pm 1)$, $(-1, 1)$, $(1, -1)$ satisfies the equation
\FA{2-56}\[|\alpha x + \beta y|^p + |\gamma x + \delta y|^p = 1, \tag{56}\]
so that the three equations
\FA{2-57}\[\begin{gathered} |\alpha|^p + |\gamma|^p = 1, \\ |\beta|^p + |\delta|^p = 1, \\ |-\alpha + \beta|^p + |-\gamma + \delta|^p = 1\end{gathered} \tag{57}\]
hold. With the help of these equations we can imagine the four unknowns $\alpha, \beta, \gamma, \delta$ expressed as functions of one parameter, and all that would remain would be to choose this parameter so that $|\alpha\delta - \beta\gamma|$ is a minimum.

For the special case $p = 2$ this problem is easy to settle. The sum of powers $|\xi|^p + |\eta|^p$ is in this case a positive quadratic form
\[f(x, y) = (\alpha x + \beta y)^2 + (\gamma x + \delta y)^2 = ax^2 + 2bxy + cy^2\]
with coefficients
\Pg{55}\[a = \alpha^2 + \gamma^2, \quad b = \alpha\beta + \gamma\delta, \quad c = \beta^2 + \delta^2\]
and determinant
\[D = ac - b^2 = (\alpha\delta - \beta\gamma)^2 = \Delta^2.\]
Equations \FR{2-57}{(57)} then become
\[a = 1, \quad c = 1, \quad a - 2b + c = 1,\]
and this gives at once
\FA{2-58}\[f_0 = \xi^2 + \eta^2 = x^2 + xy + y^2 \tag{58}\]
as the form, or rather as a representative of the class of arithmetically equivalent forms, for which $\Delta$ reaches its minimum while $M = 1$. The minimum value of $\Delta$ here is
\[\Delta_0 = \sqrt{D_0} = \frac{\sqrt{3}}{2}.\]
Thus, by what we showed earlier, $1/\Delta_0 = 2/\sqrt{3}$ is the greatest value that the minimum of the expression $\frac{ax^2 + 2bxy + cy^2}{\sqrt{ac - b^2}}$ for integral systems of values $(x, y)$ different from $(0,0)$ can reach over the whole range of real values $a, b, c$ defined by $ac - b^2 > 0$ and $a > 0$, and it actually reaches this value in case \FR{2-58}{(58)}. So we have the theorem:

\AtKey{\Here-th-t-IX}IX. \emph{Given a positive binary quadratic form $f(x, y)$ with determinant $D$, we can always find integral values for the variables $x, y$, not both zero, such that}
\[f(x, y) \leq \frac{2}{\sqrt{3}} \sqrt{D}.\]
\emph{The equality sign can still be dispensed with here except\Sic{7} when $f(x, y)$ is arithmetically equivalent to the form $\sqrt{D}\,(x^2 + xy + y^2)$.}

We can also put the result of this consideration for the case $p = 2$, which is quite evident geometrically, as follows:

In the \Example{11}densest packing of circles in the plane in which the centers form a lattice and the circles do not intrude into one another, \Pg{56}the area covered by the circles is to the remaining uncovered area as
\[\frac{\pi}{4} : \left(\frac{\sqrt{3}}{2} - \frac{\pi}{4}\right) = 9.741 \ldots \text{ (cf. Fig. 40).}\]
\Figs{\Fig{40}{Thirteen circles of equal size, touching one another, whose centers are drawn as dots, in three staggered rows of four, five and four circles; without letters.}}

If now $p > 2$ or $p < 2$ and $> 1$, the relations \FR{2-57}{(57)} do not yet completely determine the least value of $\Delta$. Finding it then depends on a transcendental equation, about whose solution we would at least like to put forward a conjecture. Let $M, M'$ and $N, N'$ be the points where the figure \FR{2-54}{(54)} meets the $\xi$-axis and the $\eta$-axis, respectively, and $P, P'$ and $Q, Q'$ the points where it meets the lines $\xi = \eta$ and $\xi = -\eta$, respectively. Each solution of equations \FR{2-57}{(57)} corresponds to a particular hexagon $ABCA'B'C'$ with a center and with sides parallel to its diagonals (\Go{\Here-fig-39}{Fig. 39}). Let us single out the solution whose hexagon has the points $M, M'$ as vertices, and construct that hexagon by drawing in the figure \FR{2-54}{(54)} the two chords parallel to the $\xi$-axis that each have length $OM = \frac{1}{2} M'M$ (\Go{\Here-fig-41}{Fig. 41}). We will mark each vertex of this hexagon, which is symmetric about the $\xi$-axis and the $\eta$-axis, with the numeral 1. In the same way we next construct the hexagon having the points $N, N'$ as vertices, and mark each of its \Pg{57}six vertices with the numeral 2. It too is symmetric about each axis, is congruent to the preceding hexagon, and comes from it by a rotation through $\pi/2$ in either sense. We then construct two more hexagons with $O$ as center and sides parallel to the diagonals, one with the points $P$, $P'$ among its vertices and the other with $Q$, $Q'$ among its vertices. We mark their individual vertices with the numerals 3 and 4, respectively; these two hexagons are symmetric about each of the lines $\xi = \eta$, $\xi = -\eta$, are congruent to one another, and one comes from the other by a rotation through $\pi/2$. Now we let the point $A$ advance from the vertex $M(1)$ along the boundary of the figure toward the nearest vertex marked 4, imagining the corresponding hexagon $ABCA'B'C'$ of six congruent triangles constructed each time. It is then easy to see that each of the other vertices moves at the same time from 1 to its neighboring vertex 4, and that by suitable reflections across the lines of symmetry of the figure the six separate arcs traced by the vertices of the changing hexagon $ABCA'B'C'$ can be moved into the positive $\xi$\nobreakdash-, $\eta$-quadrant so that together they make up the whole quadrant there. In view of these symmetries, to take all possible shapes of the hexagon $ABCA'B'C'$ into account we need only let the point $A$ run from $M$ along the first stretch 14. The natural conjecture now is that the quantity $\Delta$, the area of the fundamental parallelogram, keeps changing \emph{in the same direction} throughout this motion, and that the minimum of $\Delta$ therefore corresponds to one of the two extreme positions of $ABCA'B'C'$: either to hexagon (1) or to hexagon (4). Moreover, as one can easily see, just below $p = 2$ this minimum corresponds essentially to hexagon (1), but just above $p = 2$ to hexagon (4), whereas for $p = 2$ (as also in the limiting cases $p = 1$ and $p = \infty$ themselves) all the possible hexagons under consideration give the same value of $\Delta$. So it is natural to conjecture further—though a proof still has to be given—that it is always hexagon (1) for $p < 2$ and always hexagon (4) for $p > 2$ that corresponds to the minimum of $\Delta$. In the former case, since the points $x = 1$, $y = 0$ and $\xi = 1$, $\eta = 0$ coincide, from
\[\xi = \alpha x + \beta y = 1, \quad \eta = \gamma x + \delta y = 0\]
we would get
\[\alpha = 1, \quad \gamma = 0,\]
and substituting this into equations \FR{2-57}{(57)} \Pg{58}gives
\[\beta = \frac{1}{2}, \quad \delta = (1 - 2^{-p})^{\frac{1}{p}}.\]
This would give for the minimum of $\Delta$ in this case
\[\Delta_0 = (1 - 2^{-p})^{\frac{1}{p}} \quad (1 < p < 2).\]
In the other case, however, where the lattice point $(-1, 1)$\Sic{8} lies on the line $\xi = -\eta$ and, similarly, the lattice point $(1, 1)$ lies on the line $\xi = \eta$, we accordingly have
\[-\alpha + \beta = \gamma - \delta, \quad \alpha + \beta = \gamma + \delta,\]
hence
\[\alpha = \delta, \quad \beta = \gamma,\]
and substituting this into equations \FR{2-57}{(57)} gives
\[\alpha^p + \beta^p = 1, \quad 2(\alpha - \beta)^p = 1\]
or
\[\begin{gathered} \alpha = 2^{-1+\frac{1}{p}} \Delta + 2^{-1-\frac{1}{p}}, \quad \beta = 2^{-1+\frac{1}{p}} \Delta - 2^{-1-\frac{1}{p}}, \\ \left(2^{\frac{2}{p}} \Delta + 1\right)^p + \left(2^{\frac{2}{p}} \Delta - 1\right)^p = 2^{p+1} \; (p > 2);\end{gathered}\]
but we cannot solve the last equation for $\Delta$ in closed form.\footnote{Much of what we have worked out here carries over to any convex oval that has the four lines $\xi = 0$, $\eta = 0$, $\xi = \pm \eta$ as lines of symmetry. And in fact it is not specifically an oval $|\xi^p| + |\eta^p| = 1$ $(p > 1)$ that is drawn in \Go{\Here-fig-37}{Figs. 37} (\Go{\Here-p-52}{p. 52}), \Go{\Here-fig-38}{38} (\Go{\Here-p-53}{p. 53}), \Go{\Here-fig-39}{39} (\Go{\Here-p-54}{p. 54}), \Go{\Here-fig-41}{41} (\Go{\Here-p-56}{p. 56}), as is clear just from the presence of vertices.}
\Figs{\Fig{41}{A convex curve around the center $O$ with four lines through $O$: $\eta=0$ meets it on the right in $M$ and on the left in $M'$, $\xi=0$ at the top in $N$ and at the bottom in $N'$, $\xi=\eta$ at the upper right in $P$ and at the lower left in $P'$, $\xi=-\eta$ at the upper left in $Q$ and at the lower right in $Q'$. On the curve the vertices of four hexagons are marked by small strokes and by one of the numerals $1$, $2$, $3$, $4$ each, every numeral six times. Six pieces of the curve, each between a point $1$ and a point $4$, are drawn heavier; on them lie the vertices $A$, $B$, $C$, $A'$, $B'$, $C'$ of a dashed hexagon.}}

\KOpening{C3}{1}{\Pg{59}Chapter Three.}{Number lattices in three dimensions.}{Chapter Three. Number lattices in three dimensions}

\setcounter{footnote}{0}\PaperStart{27}{§ 1. Definition of the number lattice in three dimensions}
\SecTitle{§~1.}{Definition of the number lattice in three dimensions.}

By a \emph{number lattice in three dimensions} we will mean the totality of all integral systems of values of three variables $x$, $y$, $z$. This number lattice can be represented geometrically with a system of parallel coordinates in space: we take as coordinate axes any three lines in space that meet at a point and do not lie in a plane, choose any scales on them, and assign to each integral system of values $(p, q, r)$ the point with coordinates $x = p$, $y = q$, $z = r$. We can also specify this spatial lattice completely by choosing the four points
\[(0, 0, 0), \quad (1, 0, 0), \quad (0, 1, 0), \quad (0, 0, 1)\]
arbitrarily, but in such a way that they do not all lie in a plane (\Go{\Here-fig-42}{Fig. 42}); we then call the tetrahedron with these four points as vertices the \emph{fundamental tetrahedron} of the lattice in question.
\Figs{\Fig{42}{A point lattice in space, whose points are joined by thin lines to form adjoining parallelepipeds, with three oblique axes $x$, $y$, $z$ drawn more heavily from the point $(0,0,0)$, on which the lattice points $(1,0,0)$, $(0,1,0)$ and $(0,0,1)$ are labeled.}}

Given a \Example{64}body bounded in any way in coordinate space, we will mean by its volume the \Example{18}triple integral
\FA{3-1}\[J = \iiint dx\, dy\, dz \tag{1}\]
taken over the region of the body, with the element of integration always understood to be an inherently positive quantity.

\setcounter{footnote}{0}\PaperStart{28}{§ 2. Theorem on convex bodies with a center}
\SecTitle{\Pg{60}§~2.}{Theorem on convex bodies with a center.}

Since in what follows we will mainly consider simple bodies bounded only by planes or by surfaces of the second order, we can dispense here with giving a rigorous definition of convex bodies and confine ourselves to setting out their most essential properties. We picture a \Example{39}convex body as a \emph{closed} set of points lying \emph{entirely at a finite distance}, that is, a set that can be completely enclosed in a sphere drawn about the origin with a finite radius we can specify. It must also \emph{not} lie wholly \emph{in a plane}, and through each point of its boundary we must be able to draw at least one \emph{\Example{59}supporting plane}, that is, a plane with no point of the set on one of its sides.

If a convex body has a point that bisects every chord of the body passing through it, this point is called the \emph{center} of the body.

For convex bodies with a center there is a theorem in space exactly analogous to the one in the plane for convex figures with a center. It reads:

\AtKey{\Here-th-t-X}X. \emph{A convex body of volume $8$ with a lattice point as its center always contains at least one more lattice point besides its center.}

The proof of this theorem, too, goes much as it did for convex figures in the plane.

Let a convex \Example{44}body of volume $J$ be given with the origin as center. If we dilate all its radii in the ratio $t : 1$, we will call the resulting body of volume $t^3 J$ the \emph{body of parameter $t$}, or the \emph{$t$-body} for short. The body originally given, which corresponds to the parameter value $t = 1$, will be called the \emph{\Example{20}gauge body}.

First we shrink the gauge body so that the new body contains no other lattice point besides its center, and then we expand that body until, say at the parameter value $t = M$, its boundary strikes a lattice point for the first time.\footnote{We can picture this schematically with \Go{\Here-fig-18}{Fig. 18}, \Go{\Here-p-29}{p. 29}.} We then shrink this $M$-body in the ratio $2 : 1$ and imagine translating the $M/2$-body we get from the origin to every other lattice point as center. This gives a system of bodies, \Pg{61}each touching at least two of its neighbors and not intruding into any of the others, so that no place in space is filled more than once by the system, though in general there will still be gaps between the bodies. If, on the other hand, we imagine constructing, with the origin as center, the parallelepiped bounded by the six planes $x = \pm \frac{1}{2}$, $y = \pm \frac{1}{2}$, $z = \pm \frac{1}{2}$, and then translating it from there to every other lattice point as center, the whole of space is filled \emph{simply and without gaps} by these parallelepipeds, each of volume 1. It is clear from this that the volume of an $M/2$-body can only be less than, or at most equal to, 1:
\FA{3-2}\[\left(\frac{M}{2}\right)^3 J \leq 1. \tag{2}\]
And so for the volume of the $M$-body we get
\FA{3-3}\[M^3 J \leq 8. \tag{3}\]

So to get a body homothetic to the gauge body with a volume of exactly 8, in general we have to dilate the $M$-body a little farther, and only in the limiting case do the two bodies coincide. Thus the body of volume 8 contains the $M$-body and therefore necessarily contains further lattice points (at least two) besides the center, in general in its interior, but in the limiting case only on the boundary.

\setcounter{footnote}{0}\PaperStart{29}{§ 3. Limiting cases of the last theorem}
\SecTitle{§~3.}{Limiting cases of the last theorem.}

First we will give a rigorous proof of the fact, plausible enough in itself, that the volume of an $M/2$-body is $< 1$ or $= 1$ according as the $M/2$-bodies constructed about the individual lattice points leave gaps between them or fill the whole of space without gaps.

First suppose that there are gaps of this kind. If $x_0$, $y_0$, $z_0$ are the coordinates of any point in the interior of a gap, it is clear that all the points $(x_0 + p,\ y_0 + q,\ z_0 + r)$, with $p$, $q$, $r$ each independently running through all integers, will also lie in the interior of gaps. The set of all these points, which we call a system of \emph{\Example{33}homologous} points, comes from the given number lattice simply by translating it so that one of the lattice points goes to the point $(x_0, y_0, z_0)$. With each of the points $(x_0 + p,\ y_0 + q,\ z_0 + r)$ as center, we imagine constructing a body similar to the gauge body and similarly oriented, and of such \Pg{62}a size, corresponding say to the parameter value $T/2$, that no two of these $T/2$-bodies intrude into one another and no $T/2$-body intrudes into any of the $M/2$-bodies constructed about the individual lattice points. We can set up a one-to-one correspondence between the $T/2$-bodies just constructed and the $M/2$-bodies constructed earlier by assigning, say, to the $M/2$-body about $(p, q, r)$ the $T/2$-body about $(x_0 + p,\ y_0 + q,\ z_0 + r)$ as its \emph{satellite,} as we will call it. Now about each lattice point as center we construct a cube with faces parallel to the coordinate planes and a fixed edge length $2d$, chosen so that the cube completely encloses the $M/2$-body about that lattice point and now also its satellite. Finally, about the origin we construct a cube with faces parallel to the coordinate planes and an edge of length $2\Omega$, where $\Omega$ is a positive integer whose size we have still to choose (\Go{\Here-fig-43}{Fig. 43}). Consider all the first cubes whose centers lie in the interior or on the boundary of the large cube of edge length $2\Omega$. They project beyond its boundary only so far that, if we dilate the cube of edge length $2\Omega$ to a homothetic cube of edge length $2\Omega + 2d$, this enlarged cube will certainly enclose all the cubes of edge length $2d$ just mentioned, and with them every pair consisting of an $M/2$-body and its satellite that those cubes respectively enclose. Since there are $(2\Omega + 1)^3$ such separate pairs of bodies to count, we have
\[(2\Omega + 2d)^3 \geq (2\Omega + 1)^3 \left\{\left(\frac{M}{2}\right)^3 + \left(\frac{T}{2}\right)^3\right\} J.\]
If we divide both sides by $(2\Omega + 1)^3$ and pass to the limit at $\Omega = \infty$, we get
\[\left\{\left(\frac{M}{2}\right)^3 + \left(\frac{T}{2}\right)^3\right\} J \leq 1\]
and therefore
\FA{3-4}\[\left(\frac{M}{2}\right)^3 J < 1, \tag{4}\]
as we set out to prove.
\Figs{\Fig{43}{A large cube with an edge labeled $2\Omega$ contains a small cube with an edge labeled $2d$, in which there are a larger oval labeled $O$ in the middle and a smaller oval without a label at the lower right.}}

\Pg{63}When the $M/2$-bodies fill space \emph{without gaps}, we look first at the lattice points \emph{outside} the cube of edge length $2\Omega$. Each cube of edge length $2d$ about one of these points either lies entirely outside this first cube or intrudes partly into it, and then only to a depth of at most $d$, measured in directions \Example{46}normal to the corresponding coordinate planes. We now assume $\Omega > d$ and construct, with the origin as center, a smaller cube homothetic to the first, with edge length $2\Omega - 2d$. None of the cubes of edge length $2d$ just described reaches into this smaller cube, so its interior must be entirely taken up by $M/2$-bodies whose centers lie in the cube of edge length $2\Omega$. The volume filled by all these $M/2$-bodies together cannot therefore be smaller than the volume of the cube of edge length $2\Omega - 2d$, so we have the inequality
\[(2\Omega - 2d)^3 \leq (2\Omega + 1)^3 \left(\frac{M}{2}\right)^3 J.\]
From this, letting $\Omega$ grow beyond all bounds once more, we conclude that
\[\left(\frac{M}{2}\right)^3 J \geq 1,\]
and by \FR{3-2}{(2)} this is possible only if
\FA{3-5}\[\left(\frac{M}{2}\right)^3 J = 1, \tag{5}\]
as we set out to prove.

We will call convex bodies that come from one another by translation, are centered at lattice points, and, like the $M/2$-bodies, touch in places without ever intruding into one another, \emph{\Example{58}steps in the number lattice}. We now want to study the shape of the steps more closely when they have the maximum volume 1, and thus fill the whole of space without gaps.

\setcounter{footnote}{0}\PaperStart{30}{§ 4. The character of the surface of a maximal M/2-body}
\SecTitle{§~4.}{The character of the surface of a maximal $M/2$-body.}

First we see that every point on the surface of a step of volume 1, or a \emph{maximal step,} for short, must also lie on the surface of at least one of the homologous steps about the other lattice points. For if a point $P$ on the boundary of a maximal step, whose center we may take to be the origin $O$, belonged to no other step, then in going along the radius $OP$ beyond $P$ we would have to come \Pg{64}to points that belong to no step at all, which is impossible since the steps fill space without gaps.

Now let $A = (p, q, r)$ be the center of one of the maximal steps that touch the step about $O$, which for short we will call the \emph{\Example{48}step at the origin} (\Go{\Here-fig-44}{Fig. 44}). The step about $A$ and the step at the origin are then evidently symmetric to one another about the midpoint $E$ of the segment $OA$. The point $E$ belongs to both steps, and a common supporting plane of the two steps passes through it. Each step meets this supporting plane either in the point $E$ alone, or in straight line segments, or in convex plane parts. Now the step about $O$, just by being a step, can, as we easily see, touch only a \emph{finite} number of other steps; at the same time, because it is a maximal step, it must touch other steps along its \emph{whole} boundary. So clearly its surface must lie \emph{entirely} in a \emph{finite} number of its supporting planes. \emph{The maximal steps are thus polyhedra.} We see at the same time that some of the steps next to the step at the origin have plane parts in common with it (not just edges or vertices), and that the whole boundary of the step at the origin is made up of parts of this kind.
\Figs{\Fig{44}{Two congruent bodies, bounded in part by curved lines, with the centers $O$ and $A$ meet at a plane drawn as a parallelogram, in which lies the midpoint $E$ of the dotted segment from $O$ to $A$; hidden lines are dotted.}}

Conversely, it is now clear that if every step shares its whole surface with other steps, the steps really do fill space without gaps and must therefore each have volume 1. For suppose gaps still exist and $Q$ is a point in a gap. We could draw a segment from $Q$ into the interior of some step in such a way that along its course it meets no step at an edge or a vertex. If $P$ were then the first point on the segment, starting from $Q$, to lie on the surface of a step, $P$ could evidently belong to that step alone and to no other, contrary to our assumption.

Given any convex figure $\Phi$ (\Go{\Here-fig-45}{Fig. 45}), we will call the part of $\Phi$ that it has in common with the figure $\Phi^*$ formed by reflecting $\Phi$ through an interior point $E$ \Pg{65}of $\Phi$ the \emph{\Example{8}overlap of the figure $\Phi$ with respect to the point $E$}.

Now suppose the step at the origin and its neighbor about $A$ have faces (not just edges or vertices) in their common supporting plane, and let $\Phi$ be the face of the step at the origin and $E$ the midpoint of $OA$. The part common to the two steps is evidently just the overlap of $\Phi$ with respect to $E$. If we also note that the point $E$ cannot be a lattice point, so that the coordinates $p/2$, $q/2$, $r/2$ of $E$ are halves of integers but are not all integral, we can sum up what we have found as follows:
\Figs{\Fig{45}{Two convex figures $\Phi$ and $\Phi^*$, symmetric to each other with respect to the point $E$, whose common part around $E$ is hatched.}}

\AtKey{\Here-th-t-XI}XI. \emph{A maximal step is bounded entirely by plane faces; each face contains at least one point whose coordinates are halves of integers but are not all integral, and each face consists exactly of its overlaps with respect to the various points of this kind that it contains.}

We can transfer these properties of maximal $M/2$-bodies straight to the \emph{maximal $M$-bodies}, that is, the $M$-bodies of volume 8, as follows:

\emph{A maximal $M$-body is a polyhedron each of whose faces contains at least one lattice point whose coordinates are not all divisible by two, and each face invariably consists exactly of its overlaps with respect to the various lattice points it contains.}

\setcounter{footnote}{0}\PaperStart{31}{§ 5. The number of faces of a maximal M-body}
\SecTitle{§~5.}{The number of faces of a maximal $M$-body.}

This result lets us find the greatest possible number of faces of a maximal $M$-body and, later on, the exact shape of such a body.

Let a maximal $M$-body centered at the origin $O$ be given. Its faces will be parallel in pairs and symmetric to one another about $O$. Let $A_0 = (p_0, q_0, r_0)$ be a lattice point on the boundary of the body, lying, more precisely, in the \emph{interior} of one of its faces; after all, \Pg{66}by \Go{\Here-30}{§ 4} every face of the body must have such points (\Go{\Here-fig-46}{Fig. 46}). The lattice point $A_0' = (-p_0, -q_0, -r_0)$ then lies on the boundary of the body too, in the interior of the face symmetric to the first about $O$. If $A = (p, q, r)$ is now a lattice point in the interior of a further face of the body, different from the preceding two, then the point
\[B = \left(\tfrac{1}{2}(p - p_0),\quad \tfrac{1}{2}(q - q_0),\quad \tfrac{1}{2}(r - r_0)\right),\]
which bisects the segment $AA_0'$, necessarily lies in the interior of the body but is not the origin. Its coordinates consequently cannot all be integers, so the congruences
\[p \equiv p_0,\quad q \equiv q_0,\quad r \equiv r_0 \pmod{2}\]
cannot all hold at once. Now pick, for each face, one of the lattice points in its interior and form the least nonnegative residues of this point's coordinates modulo 2. The resulting triples of residues must always be different for any two faces that are not paired as reflections of each other about the origin. There are only $2^3 = 8$ such triples in all, since each residue can take only the values $0, 1$; the triple $(0, 0, 0)$ cannot occur in any case, for the boundary of the $M$-body contains no lattice point all of whose coordinates are even. So the following theorem is clear:
\Figs{\Fig{46}{A convex polygon with the center $O$, on whose sides the points $A_0$, $A$ and $A_0'$ lie; the dashed segment from $A$ to $A_0'$ has the midpoint $B$.}}

\AtKey{\Here-th-t-XII}XII. \emph{The number of faces of a maximal $M$-body (and likewise of a maximal step) can be at most $2(2^3 - 1) = 14$.}

We can also find such maximal $M$-polyhedra by methods we will get to know later. They are polyhedra with 14 faces (or degenerate forms of them), formed from octahedra by truncating their vertices with suitably placed plane cuts (\Go{\Here-fig-47}{Fig. 47}).

The theorems derived here carry over to spaces of arbitrarily many dimensions. It turns out that in a space of $n$ dimensions the maximal $M$-bodies are polyhedra whose number of faces can be at most $2(2^n - 1)$.
\Figs{\Fig{47}{A solid with 14 faces, which arises from an octahedron by cutting off the vertices; the edges of the solid are drawn heavily, the cut-off corners of the octahedron thinly; without letters.}}

\setcounter{footnote}{0}\PaperStart{32}{§ 6. The number of lattice points on an M-body}
\SecTitle{§~6.}{The number of lattice points on an $M$-body.}

Next we ask how many lattice points can lie on the surface of an $M$-body.

\Pg{67}Let an arbitrary $M$-body centered at the origin $O$ (\Go{\Here-fig-48}{Fig. 48}) be given, and let $A_0 = (p_0, q_0, r_0)$, $A = (p, q, r)$ be any two distinct lattice points on its surface. We consider the triangle formed by the points
\[O,\ A_0' = (-p_0, -q_0, -r_0),\ A.\]
Its centroid,
\[B = \left(\tfrac{1}{3}(p - p_0),\ \tfrac{1}{3}(q - q_0),\ \tfrac{1}{3}(r - r_0)\right),\]
lies in all cases in the interior of the given $M$-body and in any case is different from $O$. It is therefore certainly not a lattice point, so the numbers $p$, $q$, $r$ cannot all be congruent at once to the numbers $p_0$, $q_0$, $r_0$, respectively, modulo 3.
\Figs{\Fig{48}{A convex figure around the point $O$ with the points $A_0$, $A$ and $A_0'$ on its boundary and the triangle $O$, $A$, $A_0'$, whose dashed medians intersect at the centroid $B$.}}

If, then, for each lattice point on the surface of the $M$-body we look at the least nonnegative residues of its coordinates modulo 3, no two of the resulting triples of residues can be the same. But there are only $3^3 = 27$ such triples of residues in all, and the triple of residues $(0, 0, 0)$ is in any case ruled out here, so it follows that

\AtKey{\Here-th-t-XIII}XIII. \emph{the surface of an $M$-body cannot contain more than $3^3 - 1 = 26$ lattice points.}

And indeed there are $M$-bodies with 26 lattice points on the boundary. One such body, for example, is the cube defined by the inequalities
\[\begin{aligned} -1 &\leq x \leq 1, \\ -1 &\leq y \leq 1, \\ -1 &\leq z \leq 1;\end{aligned}\]
the coordinates of the lattice points on its surface are found by forming all combinations that take one value from each of the three lists
\[\begin{aligned} x &= -1,\quad 0,\quad +1, \\ y &= -1,\quad 0,\quad +1, \\ z &= -1,\quad 0,\quad +1,\end{aligned}\]
excluding the combination $x = 0$, $y = 0$, $z = 0$.

\setcounter{footnote}{0}\PaperStart{33}{§ 7. Parallelepipeds}
\SecTitle{§~7.}{Parallelepipeds.}

We will now apply the theorems we have established to particular convex bodies, beginning with parallelepipeds.

\Pg{68}Let three linear forms in three variables $x$, $y$, $z$ be given, with arbitrary real coefficients and nonzero determinant $\Delta$:
\FA{3-6}\[\begin{aligned} \xi &= \lambda x + \lambda' y + \lambda'' z, \\ \eta &= \mu x + \mu' y + \mu'' z, \\ \zeta &= \nu x + \nu' y + \nu'' z, \end{aligned} \quad \Delta = \begin{vmatrix} \lambda, & \lambda', & \lambda'' \\ \mu, & \mu', & \mu'' \\ \nu, & \nu', & \nu'' \end{vmatrix} \neq 0. \tag{6}\]
We take as our gauge body the parallelepiped bounded by the six planes
\FA{3-7}\[\xi = 1,\quad \xi = -1,\quad \eta = 1,\quad \eta = -1,\quad \zeta = 1,\quad \zeta = -1 \tag{7}\]
and apply the theorem \FR{3-3}{(3)} (\Go{\Here-p-61}{p. 61}) to it. If $J$ is the volume of this gauge body in the coordinates $x$, $y$, $z$, the theorem gives the following inequality for the volume $M^3J$ of the corresponding $M$-body:
\FA{3-8}\[M^3J \leq 8. \tag{8}\]
Now
\[J = \iiint dx\, dy\, dz = \frac{1}{|\Delta|} \iiint d\xi\, d\eta\, d\zeta,\]
where the latter triple integral is to be taken over the region
\[-1 \leq \xi \leq 1,\quad -1 \leq \eta \leq 1,\quad -1 \leq \zeta \leq 1,\]
so that
\[J = \frac{8}{|\Delta|}.\]
Substituting this into \FR{3-8}{(8)} gives the following inequality for $M$:
\FA{3-9}\[M \leq \sqrt[3]{|\Delta|}. \tag{9}\]

The surface of this $M$-body consists of all the points $(x, y, z)$ for which
\[\max(|\xi|, |\eta|, |\zeta|) = M,\]
and by the very meaning of $M$ there must be lattice points among them. It follows further from \FR{3-9}{(9)} \emph{that there must be integral values $x$, $y$, $z$, not all zero, for which}
\[\max(|\xi|, |\eta|, |\zeta|) \leq \sqrt[3]{|\Delta|},\]
\emph{and hence}
\FA{3-10}\[|\xi| \leq \sqrt[3]{|\Delta|},\quad |\eta| \leq \sqrt[3]{|\Delta|},\quad |\zeta| \leq \sqrt[3]{|\Delta|}. \tag{10}\]
This proves the same Theorem \Go{\Here-th-t-IV}{IV} (\Go{\Here-p-9}{p. 9}) that was the main subject of the first chapter and was derived there by purely arithmetical considerations. But whereas we left open there the question of the limiting cases in which the minimum $M$ of the three \Pg{69}forms has exactly the value $\sqrt[3]{|\Delta|}$, we will now settle it completely by a geometric argument.

If $M = \sqrt[3]{|\Delta|}$, then the $M$-parallelepiped has volume exactly 8 and is thus a maximal $M$-body. By the results of \Go{\Here-30}{§ 4}, each of its faces must then contain at least one lattice point in its interior and must consist exactly of its individual overlaps with respect to all the lattice points it contains, with the overlaps separate from one another. Since the faces in this case are parallelograms, their overlaps, as we readily see, also have the shape of parallelograms; and each of these overlaps must take in at least one vertex of the face in question (\Go{\Here-fig-49}{Fig. 49}).
\Figs{\Fig{49}{Two equal parallelograms in parallel position overlap in a smaller, hatched parallelogram, in the middle of which lies a point; without letters or numbers.}}

We now take any face $ABCD$ of the maximal $M$-parallelepiped and a lattice point $P$ in it, and form the overlap of $ABCD$ with respect to $P$, supposing that it takes in the vertex $A$ at any rate. To see how the rest of $ABCD$ is built up out of overlaps, we must first distinguish whether this first overlap takes in only the one vertex $A$, or one more, or all four vertices of the face [\Go{\Here-fig-50}{Fig. 50}, $\Alpha$), $\Beta$), $\Gamma$)]; evidently these are the only three possibilities.
\Figs{\Fig{50}{Three rectangles, one below the other, with the vertices $A$, $B$, $C$, $D$ ($A$ at the lower left, $B$ at the lower right, $C$ at the upper right, $D$ at the upper left), labeled $\Alpha$, $\Beta$, $\Gamma$ on the left, each with a hatched overlap around the point $P$: in $\Alpha$ a rectangle at the vertex $A$, in $\Beta$ a strip along the whole side $AB$, in $\Gamma$ the whole rectangle.}}

In case $\Alpha$), the face must contain at least two more lattice points besides $P$. Let $Q$ be the one among them whose overlap takes away the vertex $D$; it is then clear that the overlaps around $P$ and $Q$ must touch, for otherwise there would have to be further overlaps that contain no vertices of $ABCD$ at all, which is impossible. Now if the sides along which the two overlaps, around $P$ and around $Q$, touch are of unequal length, we must distinguish whether the overlap around $Q$ takes away only the vertex $D$ or also the vertex $C$. In the first case there must be two more overlaps in the parallelogram $ABCD$, each \Pg{70}taking away one of the remaining vertices $B$, $C$ (\Go{\Here-fig-51}{Fig. 51} \emph{a}); in the second case there is only one more overlap, containing the vertex $B$ (\Go{\Here-fig-51}{Fig. 51} \emph{b}). But if the two sides in question of the overlaps around $P$ and $Q$ agree in length as well, the part of the parallelogram still free can either split into two more overlaps (\Go{\Here-fig-51}{Fig. 51} \emph{c}, \emph{d}) or be an overlap itself (\Go{\Here-fig-51}{Fig. 51} \emph{e}).

In case $\Beta$) there are only two possibilities: either each of the vertices $D$, $C$ still free is taken in by a separate overlap (\Go{\Here-fig-51}{Fig. 51} \emph{f}), or both vertices belong to a single overlap (\Go{\Here-fig-51}{Fig. 51} \emph{g}).

Finally, in case $\Gamma$), the parallelogram is its own overlap (\Go{\Here-fig-51}{Fig. 51} \emph{h}).
\Figs{\Fig{51}{Eight rectangles with the vertices $A$, $B$, $C$, $D$, labeled a., b., c., d., e., f., g., h. at the top (a. to e. in the first row, f. and g. in the second, h. in the third), divided into overlaps with a point in the middle of each: a. four overlaps, on the left $P$ below and, wider, $Q$ above, on the right two unlabeled points; b. three overlaps, $Q$ above across the whole width, below $P$ and an unlabeled point; c. four overlaps, on the left $P$ and $Q$ of equal width, on the right two unlabeled points with a dividing line that lies lower; d. four overlaps with dividing lines that run straight through, on the left $P$ and $Q$, on the right two unlabeled points; e. three overlaps, on the left $P$ and $Q$, on the right an unlabeled point over the whole height; f. three overlaps, below $P$ across the whole width, above two unlabeled points; g. two overlaps, below $P$, above an unlabeled point; h. a single overlap with $P$.}}

This exhausts all the possible cases. We see at the same time that cases \emph{a}), \emph{c}) are essentially identical and that \emph{d}) is merely a limiting case common to them both, and further that \emph{b}), \emph{e}), \emph{f}) likewise represent essentially one and the same case. So the only cases we need consider here are the following four essentially different ones: \emph{a}), \emph{b}), \emph{g}), \emph{h}), and we will now examine them in turn.

For simplicity we can take $\Delta = \pm 1$, and hence $M = 1$.

Suppose that among the faces of the maximal $M$-parallelepiped in question there is one, say in the plane $\zeta = 1$, that corresponds to case \emph{a}); let its sides, in the order in which the planes $\xi = -1$, $\xi = 1$, $\eta = -1$, $\eta = 1$ cut them out, be called $AD$, $BC$, $AB$, $DC$, and let $P$, $Q$, $R$, $S$ be the four lattice points in the overlaps of this \Pg{71}face, in the order in which these overlaps take in the vertices $A$, $D$, $B$, $C$ (\Go{\Here-fig-52}{Fig. 52}). If $\alpha_1$, $\beta_1$, $1$ are the coordinates of $P$ in the $\xi$, $\eta$, $\zeta$ system, with, evidently, $-1 < \alpha_1 < 0$ and $-1 < \beta_1 < 0$, then $R$ has coordinates $\alpha_1 + 1$, $\beta_1$, $1$, since $PR = \frac{1}{2}AB$ and $PR \parallel AB$. Since the projection of $PQ$ onto $AD$ is $\frac{1}{2}AD$, let $\alpha_2$, $\beta_1 + 1$, $1$ be the coordinates of $Q$. Now if, say, $a''$, $b''$, $c''$ are the coordinates of $P$ in the $x$, $y$, $z$ system, and $a + a''$, $b + b''$, $c + c''$ those of $R$ in the same system, then the point $(a, b, c)$, which is also a lattice point and which we may denote symbolically by $R - P$, has, by what we have just said, the coordinates $1, 0, 0$ in the $\xi$, $\eta$, $\zeta$ system. So in this case there is a system of integral values of the variables $x$, $y$, $z$, namely $x = a$, $y = b$, $z = c$, for which
\FA{3-11}\[\xi = 1, \quad \eta = 0, \quad \zeta = 0. \tag{11}\]
Looking in the same way at the point $Q - P$, we find that there is another integral system of values of the same variables, say $(a', b', c')$, for which
\FA{3-12}\[\xi = \alpha', \quad \eta = 1, \quad \zeta = 0, \tag{12}\]
where we have put $\alpha_2 - \alpha_1 = \alpha'$. To these two systems of values of $x$, $y$, $z$ we will add the system $(a'', b'', c'')$, and for the sake of analogy we will now write the values of $\xi$, $\eta$, $\zeta$ that it gives as
\FA{3-13}\[\xi = \alpha'', \quad \eta = \beta'', \quad \zeta = 1. \tag{13}\]
Here we should note that
\[|\alpha'|, \quad |\alpha''|, \quad |\beta''| < 1.\]
\Figs{\Fig{52}{A rectangle with the vertices $A$, $B$, $C$, $D$, divided into four overlaps with the points $P$ $(\alpha_1, \beta_1, 1)$ at the lower left, $Q$ $(\alpha_2, \beta_1 + 1, 1)$ at the upper left, $R$ $(\alpha_1 + 1, \beta_1, 1)$ at the lower right and $S$ at the upper right; dashed are the segments from the side $AD$ to $Q$, from $AD$ through $P$ to $R$, and from $P$ to $Q$; beside the side $AD$ stands $\xi = -1, \zeta = 1$ and $-1 \leq \eta \leq 1$, below the side $AB$ stands $-1 \leq \xi \leq 1$ and $\eta = -1, \zeta = 1$.}}

The relations between the three systems of values of the variables $x$, $y$, $z$ given by the coordinates of the points $R - P$, $Q - P$, $P$, and the corresponding systems of values \FR{3-11}{(11)}, \FR{3-12}{(12)}, \FR{3-13}{(13)} of the forms $\xi$, $\eta$, $\zeta$, can be gathered into the matrix relation
\[\begin{vmatrix} 1, & \alpha', & \alpha'' \\ 0, & 1, & \beta'' \\ 0, & 0, & 1 \end{vmatrix} = \begin{vmatrix} \lambda, & \lambda', & \lambda'' \\ \mu, & \mu', & \mu'' \\ \nu, & \nu', & \nu'' \end{vmatrix} \cdot \begin{vmatrix} a, & a', & a'' \\ b, & b', & b'' \\ c, & c', & c'' \end{vmatrix}.\]
\Pg{72}Since the determinant on the left is $= 1$ and the first on the right is $= \pm 1$, this gives:
\FA{3-14}\[\begin{vmatrix} a, & a', & a'' \\ b, & b', & b'' \\ c, & c', & c'' \end{vmatrix} = \pm 1. \tag{14}\]

If we now apply to the number lattice in $x$, $y$, $z$ the transformation
\FA{3-15}\[\begin{aligned} x &= aX + a'Y + a''Z, \\ y &= bX + b'Y + b''Z, \\ z &= cX + c'Y + c''Z,\end{aligned} \tag{15}\]
then to each integral system of values $(X, Y, Z)$ there corresponds an integral system of values $(x, y, z)$ and, by \FR{3-14}{(14)}, conversely. Thus the transformation \FR{3-15}{(15)} takes the number lattice in $x$, $y$, $z$ exactly onto the number lattice in $X$, $Y$, $Z$; the points $R - P$, $Q - P$, $P$ acquire in the new lattice the coordinates $1, 0, 0$; $0, 1, 0$; $0, 0, 1$, in that order, and in view of this and of \FR{3-11}{(11)}, \FR{3-12}{(12)}, \FR{3-13}{(13)}, the transformation takes the given forms $\xi$, $\eta$, $\zeta$ to the following:
\FA{3-16}\[\begin{aligned} X + \alpha'Y + \alpha''Z&, \\ Y + \beta''Z&, \\ Z&.\end{aligned} \tag{16}\]

\emph{This proves in the present case that there is a unimodular integral substitution that takes the given system of forms \FR{3-6}{(6)} to a special system of forms \FR{3-16}{(16)}.} The order in which the forms \FR{3-16}{(16)} arise from $\xi$, $\eta$, $\zeta$ does not matter; it depends only on which face of the parallelepiped presents the case \emph{a}) we have assumed here, and in what order its edges are taken.

Things are just as they were in case \emph{a}) in each of the three remaining cases: \emph{b}), \emph{g}), \emph{h}).

In case \emph{b}) the reasoning we have just gone through still applies without change, for the presence of a fourth lattice point $S$ in the face in question, which distinguishes case \emph{a}) from \emph{b}), was quite immaterial to the reasoning above.

Suppose next that neither case \emph{a}) nor case \emph{b}) occurs on any face of the parallelepiped, but that there is a face $ABCD$ on which case \emph{g}) occurs. Let it lie, say, in the plane $\eta = 1$, with the sides $AB$, $DC$ cut out \Pg{73}by the planes $\xi = -1$, $\xi = 1$, in that order (\Go{\Here-fig-53}{Fig. 53}). The two lattice points $P$, $Q$ in this face then have $\xi$, $\eta$, $\zeta$ coordinates $\alpha'$, 1, 0; $\alpha' + 1$, 1, 0; from these we can read off the lattice point $Q - P$ ($\xi = 1$, $\eta = 0$, $\zeta = 0$) directly. Now add to the lattice points $Q - P$, $P$ a third, $T$, lying in the interior of the face
\[|\xi| \leq 1, \quad |\eta| \leq 1, \quad \zeta = 1\]
and having $\xi$, $\eta$, $\zeta$ coordinates $\alpha''$, $\beta''$, 1. If we further denote the $x$, $y$, $z$ coordinates of the three lattice points $Q - P$, $P$, $T$, in that order, by
\[a, \, b, \, c; \quad a', \, b', \, c'; \quad a'', \, b'', \, c''\]
and apply to the system of forms \FR{3-6}{(6)} the transformation that is written here exactly as in \FR{3-15}{(15)}, we find once again, as in cases \emph{a}), \emph{b}), that the system of forms \FR{3-6}{(6)} is taken to the special system \FR{3-16}{(16)}.
\Figs{\Fig{53}{A rectangle with the vertices $A$ (lower left), $B$ (lower right), $C$ (upper right), $D$ (upper left), which is divided by a horizontal line; in it, below, the point $P$ $(\alpha', 1, 0)$ and, above, the point $Q$ $(\alpha' + 1, 1, 0)$, joined by a dashed vertical line; on the left beside the side $AD$ stands $-1 \leq \xi \leq 1$ and $\eta = 1, \zeta = -1$, below the side $AB$ stands $-1 \leq \zeta \leq 1$ and $\xi = -1, \eta = 1$.}}

Finally, suppose that none of the cases \emph{a}), \emph{b}), \emph{g}) occurs on the faces of the maximal $M$-parallelepiped, so that, as in \emph{h}), \emph{each} face contains just \emph{one} lattice point in its interior, at its center. Then the three lattice points in the interiors of the faces lying in the planes
\[\xi = 1, \quad \eta = 1, \quad \zeta = 1\]
have the following $\xi$, $\eta$, $\zeta$ coordinates, in that order:
\[1, \, 0, \, 0; \quad 0, \, 1, \, 0; \quad 0, \, 0, \, 1.\]
Thus the $x$, $y$, $z$ coordinates of these points again give a unimodular integral substitution taking the given system of forms to the following:
\FA{3-17}\[\xi = X, \quad \eta = Y, \quad \zeta = Z, \tag{17}\]
the very simplest special case of the system of forms \FR{3-16}{(16)}.

We see, then, that \emph{in all four cases there is a unimodular integral substitution that takes the given forms $\xi$, $\eta$, $\zeta$, apart from their order, to special forms \FR{3-16}{(16)}.} But the converse holds as well: \emph{if the forms $\xi$, $\eta$, $\zeta$, apart from their order, can be taken to special forms \FR{3-16}{(16)} by a unimodular integral substitution, then their minimum for integral $x$, $y$, $z$ is necessarily $= 1$.} For this minimum then \Pg{74}certainly equals that of the transformed forms, and the latter, as we can see, cannot all be made $< 1$ in absolute value by integral values of the variables unless we take first $Z = 0$, then $Y = 0$, and finally $X = 0$; but we exclude this system of values from the outset.

This proves in all cases that

\AtKey{\Here-th-t-XIV}XIV. \emph{the minimum of three linear forms $\xi$, $\eta$, $\zeta$ with determinant $\pm 1$ is exactly $= 1$, and so the $M/2$-parallelepipeds corresponding to these forms fill space without gaps, if and only if there is an integral substitution with determinant $\pm 1$ that takes the three forms, apart from their order, to forms of the special shape \FR{3-16}{(16)}.}

\AtKey{\Here-th-t-XIVp}XIV$'$. \emph{In particular, it is then always possible to make two of the forms $= 0$ by integral values of the variables, while the third becomes $= 1$.} Indeed, in the notation used above this happens for $x = a$, $y = b$, $z = c$, since we then have
\[X = 1, \quad Y = 0, \quad Z = 0,\]
and hence
\FA{3-18}\[\xi = 1, \quad \eta = 0, \quad \zeta = 0. \tag{18}\]

On the other hand, the substitution in this case always takes at least one of the three forms (above it was always at least the form $\zeta$) simply to one of the three new variables $X$, $Y$, $Z$; now since \FR{3-15}{(15)} expresses each of these as a homogeneous linear form in the former variables $x$, $y$, $z$ \emph{with integral coefficients that have no common divisor $> 1$}, we see in addition that

\AtKey{\Here-th-t-XIVpp}XIV$''$. \emph{a necessary condition for the limiting case $M = 1$ to occur is that in at least one of the given forms the coefficients be integral and have no common divisor $> 1$.}

The two facts just singled out also have a simple geometric meaning. By the first, a maximal $M$-parallelepiped has at least one pair of opposite faces, each containing just one lattice point in its interior, at its center (above, the face $\xi = 1$ with the point $X = 1$, $Y = 0$, $Z = 0$ was of this kind); it follows that \emph{the maximal $M/2$-parallelepipeds line up in unbroken columns \Pg{75}in space}, with each of them touching two neighboring $M/2$-parallelepipeds along the whole of each of two opposite faces (\Go{\Here-fig-54}{Fig. 54}). On the other hand, the second of these facts shows that \emph{the $M/2$-parallelepipeds form layers}, each of which here in particular is bounded by two successive planes in the series
\[(\zeta =) \, Z = \ldots, \, -\frac{3}{2}, \, -\frac{1}{2}, \, \frac{1}{2}, \, \frac{3}{2}, \, \ldots\]
(\Go{\Here-fig-54}{Fig. 54}).
\Figs{\Fig{54}{Oblique view of nine adjoining vertical columns, set at different heights, made of parallelepipeds placed one on top of another, in three rows of three columns each; without letters or numbers.}}

\setcounter{footnote}{0}\PaperStart{34}{§ 8. Elliptic cylinders}
\SecTitle{§~8.}{Elliptic cylinders.}

By looking at a few more convex bodies, we will come to theorems that are to be applied later to the theory of algebraic numbers.

Once again let three linear forms in three variables be given, with nonzero determinant $\Delta$:
\FA{3-19}\[\begin{aligned} \xi &= \lambda x + \lambda' y + \lambda'' z, \\ \eta &= \mu x + \mu' y + \mu'' z, \\ \zeta &= \nu x + \nu' y + \nu'' z.\end{aligned} \tag{19}\]
This time, however, the corresponding coefficients of $\xi$, $\eta$ are to be complex conjugates of one another,
\[\begin{aligned} \lambda &= \frac{\varrho + i\sigma}{\sqrt{2}}, & \lambda' &= \frac{\varrho' + i\sigma'}{\sqrt{2}}, & \lambda'' &= \frac{\varrho'' + i\sigma''}{\sqrt{2}}, \\ \mu &= \frac{\varrho - i\sigma}{\sqrt{2}}, & \mu' &= \frac{\varrho' - i\sigma'}{\sqrt{2}}, & \mu'' &= \frac{\varrho'' - i\sigma''}{\sqrt{2}},\end{aligned}\]
where $\varrho$, $\varrho'$, $\varrho''$, $\sigma$, $\sigma'$, $\sigma''$ are arbitrary real values; the third form $\zeta$, on the other hand, is to have real coefficients. The determinant $\Delta$ is then purely imaginary, since exchanging $i$ and $-i$ merely changes its sign. We split each of the forms $\xi$, $\eta$ into its real and imaginary parts:
\FA{3-20}\[\xi = \frac{\varphi + i\psi}{\sqrt{2}}, \quad \eta = \frac{\varphi - i\psi}{\sqrt{2}}, \tag{20}\]
where
\FA{3-21}\[\begin{aligned} \varphi &= \varrho x + \varrho' y + \varrho'' z, \\ \psi &= \sigma x + \sigma' y + \sigma'' z.\end{aligned} \tag{21}\]

We take as our gauge body the body whose region is defined by the inequalities
\FA{3-22}\[|\xi| \leq 1, \quad |\eta| \leq 1, \quad |\zeta| \leq 1 \tag{22}\]
or, what amounts to the same thing, by the inequalities
\Pg{76}\FA{3-23}\[\varphi^2 + \psi^2 \leq 2, \quad -1 \leq \zeta \leq 1. \tag{23}\]
If we arrange the coordinate system $(x, y, z)$ so that the coordinate system $(\varphi, \psi, \zeta)$ is an ordinary rectangular one, then the gauge body is evidently a \emph{right circular cylinder}, bounded by the lateral surface
\[\varphi^2 + \psi^2 = 2\]
and the bases
\[\zeta = 1, \quad \zeta = -1.\]
(Otherwise it is a general elliptic cylinder.)

We now apply the theorem \FR{3-3}{(3)} to this body. If $J$ is the volume of the gauge body in the coordinates $x$, $y$, $z$, then for the volume $M^3 J$ of the corresponding $M$-body the theorem gives the inequality
\[M^3 J \leq 8;\]
but since equality can hold in \FR{3-3}{(3)} only for polyhedra, we must have strict inequality in this case, so that
\FA{3-24}\[M < \frac{2}{\sqrt[3]{J}}. \tag{24}\]
Now
\[J = \iiint dx \, dy \, dz = \left| \frac{d(x, y, z)}{d(\varphi, \psi, \zeta)} \right| \iiint d\varphi \, d\psi \, d\zeta,\]
where the latter triple integral gives the volume of the circular cylinder \FR{3-23}{(23)} in the $\varphi$, $\psi$, $\zeta$ coordinates and so has the value $4\pi$. Further, by a well-known theorem on Jacobians,
\[\frac{d(x, y, z)}{d(\varphi, \psi, \zeta)} = \frac{d(x, y, z)}{d(\xi, \eta, \zeta)} \cdot \frac{d(\xi, \eta, \zeta)}{d(\varphi, \psi, \zeta)}.\]
Since now
\[\frac{d(x, y, z)}{d(\xi, \eta, \zeta)} = \frac{1}{\Delta}\]
and
\[\frac{d(\xi, \eta, \zeta)}{d(\varphi, \psi, \zeta)} = \frac{d(\xi, \eta)}{d(\varphi, \psi)} = \begin{vmatrix} \frac{1}{\sqrt{2}}, & \frac{i}{\sqrt{2}} \\ \frac{1}{\sqrt{2}}, & \frac{-i}{\sqrt{2}} \end{vmatrix} = -i,\]
we have
\[\frac{d(x, y, z)}{d(\varphi, \psi, \zeta)} = -\frac{i}{\Delta}.\]
It follows that
\[J = \frac{4\pi}{|\Delta|},\]
and thus by \FR{3-24}{(24)}:
\FA{3-25}\[M < \sqrt[3]{\frac{2}{\pi} |\Delta|}. \tag{25}\]

\Pg{77}In this case the $M$-body is characterized by the inequalities
\FA{3-26}\[\left(\frac{\varphi}{M}\right)^2 + \left(\frac{\psi}{M}\right)^2 \leq 2, \quad \left|\frac{\zeta}{M}\right| \leq 1 \tag{26}\]
or again by
\FA{3-27}\[|\xi| \leq M, \quad |\eta| \leq M, \quad |\zeta| \leq M, \tag{27}\]
and since its surface must contain lattice points, there are integral values $x, y, z$ that are not all zero and that, when substituted into $\xi$, $\eta$, $\zeta$, give the inequalities
\[|\xi| < \sqrt[3]{\frac{2}{\pi}|\Delta|}, \quad |\eta| < \sqrt[3]{\frac{2}{\pi}|\Delta|}, \quad |\zeta| < \sqrt[3]{\frac{2}{\pi}|\Delta|}.\]
This gives us the following theorem:

\AtKey{\Here-th-t-XV}XV. \emph{If three linear forms in three variables with nonzero determinant $\Delta$ are given, one of them real and the other two having complex conjugate coefficients, then there are integral values of the variables, not all zero, for which each of the three forms is $< \sqrt[3]{\frac{2}{\pi}|\Delta|}$ in absolute value.}

\setcounter{footnote}{0}\PaperStart{35}{§ 9. Octahedra}
\SecTitle{§~9.}{Octahedra.}

As in \Go{\Here-33}{§ 7}, let $\xi$, $\eta$, $\zeta$ be three linear forms in three variables $x, y, z$ with real coefficients and nonzero determinant $\Delta$. In the ordinary rectangular coordinate system of $\xi$, $\eta$, $\zeta$, we take the octahedron with the six points
\[(\xi, \eta, \zeta) = (\pm 1, 0, 0), \; (0, \pm 1, 0), \; (0, 0, \pm 1)\]
as its vertices (\Go{\Here-fig-55}{Fig. 55}), and hence with its region given, as we readily find, by the inequality
\[|\xi| + |\eta| + |\zeta| \leq 1.\]
\Figs{\Fig{55}{An octahedron in oblique view with the center $O$, the axes $\xi$, $\eta$, $\zeta$ and the labeled vertices $(1,0,0)$, $(0,1,0)$, $(0,0,1)$; the vertices on the left and at the bottom have no label.}}

For the volume $J$ of this octahedron in the $x$, $y$, $z$ coordinates we have
\[J = \iiint dx\, dy\, dz = \frac{1}{|\Delta|} \iiint d\xi\, d\eta\, d\zeta,\]
and then, since $\iiint d\xi\, d\eta\, d\zeta$, the volume of the same body in the $\xi$, $\eta$, $\zeta$ coordinates, is $= 8 \cdot \frac{1}{6}$, we \Pg{78}have
\FA{3-28}\[J = \frac{4}{3|\Delta|}\cdot. \tag{28}\]
If we now imagine dilating this body into a homothetic $M$-body and apply formula \FR{3-3}{(3)} to it, then by \FR{3-28}{(28)} we get the following inequality for $M$:
\FA{3-29}\[M \leq \sqrt[3]{6|\Delta|}. \tag{29}\]

Equality can never hold here, since, as we will show, space cannot be filled completely with homologous octahedra. To prove this last assertion we need the following lemma:

\AtKey{\Here-th-t-XVI}XVI. \emph{A plane convex figure made up of a finite number of figures, all with a center, always has a center itself.}

For our purposes it is enough to prove this theorem just for polygons. Let a convex polygon be given that breaks up completely, in some way, into a finite number of polygons, all with a center (\Go{\Here-fig-56}{Fig. 56}). We pick out any one of its sides, $AB$, and imagine it lying, say, horizontally, with the whole figure below $AB$. In each of the component polygons that make up the whole figure we now look for every horizontal side and count its length each time with the sign $+$ or $-$, according as the component polygon adjoins it from below or from above. Since the component polygons all have a center, this gives us for each one, and so for all of them together, a sum of lengths that vanishes. In this total sum we find all the horizontal segments that separate component polygons and run through the interior of the given figure counted with a positive total length on the one hand and a negative total length on the other; we then have the segment $AB$ counted positively along its whole length. So, since a convex figure can have no more than two horizontal segments on its boundary, the lowest points of the given polygon must finally come together to form \emph{one} horizontal side $B'A'$ of the same length as $AB$. This shows first that the boundary of the polygon consists of \emph{pairs of parallel sides of equal \Pg{79}length}. But a polygon of this particular character must have a center, and in this case it is the intersection $O$ of the lines $AA'$, $BB'$; for this point bisects every chord of the polygon drawn through it, as we readily see by following the boundary of the polygon from $BA$ and from $B'A'$ in the same sense around it.
\Figs{\Fig{56}{A convex hexagon with the upper horizontal side $AB$ and the lower horizontal side $B'A'$, divided into partial polygons with a center, whose horizontal sides are marked $+$ and $-$; the dashed lines $AA'$ and $BB'$ intersect at the point $O$.}}

Theorem \Go{\Here-th-t-XVI}{XVI} can also be extended to space, where it reads as follows:

\AtKey{\Here-th-t-XVIp}XVI$'$. \emph{If a convex body is made up of a finite number of bodies, all with a center, then it always has a center itself.}

If the body is a polyhedron, an argument like the one above shows that this polyhedron must be bounded by \emph{pairs of parallel faces of equal area}; but proving that a polyhedron with this latter property must have a center turns out to be difficult and requires going deeper into the theory of convex bodies (cf. Göttinger Nachrichten, Math.-phys. Kl. 1897, p. 216).

Let us return now to the case of the octahedron. Suppose there were an $M$-octahedron of maximum volume 8; then each face would have to contain at least one lattice point in its interior and consist exactly of its overlaps with respect to all the lattice points in it. Now the overlap of a convex figure is necessarily a convex figure with a center, so each face of our maximal $M$-octahedron, and indeed of every maximal $M$-polyhedron, would break up into a finite number of convex figures with a center, and by Lemma \Go{\Here-th-t-XVI}{XVI}, which we have just proved for polygons, would therefore always have to have a center itself. But this is not true of octahedra. This proves that an $M$-octahedron of volume 8 is impossible, and so is filling space without gaps with homologous octahedra; hence in \FR{3-29}{(29)} we must have strict inequality:
\[M < \sqrt[3]{6|\Delta|}.\]
From this inequality we infer, by the reasoning we have used several times already, the theorem:

\AtKey{\Here-th-t-XVII}XVII. \emph{If $\xi, \eta, \zeta$ are three real linear forms in three variables with nonzero determinant $\Delta$, there are always integral values of the variables, not all zero, for which}
\[|\xi| + |\eta| + |\zeta| < \sqrt[3]{6|\Delta|}.\]

\Pg{80}In view of
\FA{3-30}\[\sqrt[3]{|\xi\eta\zeta|} \leq \frac{|\xi| + |\eta| + |\zeta|}{3}, \tag{30}\]
this theorem further gives, in particular, the following:

\AtKey{\Here-th-t-XVIIp}XVII$'$. \emph{There are always integral values of the variables, not all zero, for which}
\[|\xi\eta\zeta| < \frac{2}{9}|\Delta|.\]
This last theorem will have an important application in the theory of the cubic number field.

As for the inequality \FR{3-30}{(30)} between the arithmetic and geometric means of three nonnegative quantities, we can give the following proofs here.

First: We consider the expression
\FA{3-31}\[\left(\frac{a^\tau + b^\tau + c^\tau}{3}\right)^{\frac{1}{\tau}}, \tag{31}\]
where $\tau$ is a variable parameter and $a, b, c$ are arbitrary nonnegative constants, which we will first suppose are not all equal. For $\tau = 1$ this expression becomes the arithmetic mean of the three quantities $a, b, c$; for $\tau = 0$, on the other hand, we have:
\[\begin{aligned} \lim_{\tau=0} \left(\frac{a^\tau + b^\tau + c^\tau}{3}\right)^{\frac{1}{\tau}} &= \lim_{\tau=0} \left(\frac{e^{\tau \log a} + e^{\tau \log b} + e^{\tau \log c}}{3}\right)^{\frac{1}{\tau}} = \\ &= \lim_{\tau=0} \left(1 + \frac{\tau}{3} \log (abc)\right)^{\frac{1}{\tau}} = e^{\frac{\log (abc)}{3}} = \sqrt[3]{abc}.\end{aligned}\]
It can be shown (cf. Geom. d. Zahl. p. 118) that the expression \FR{3-31}{(31)} always rises and falls with $\tau$, and so it follows that
\[\frac{a + b + c}{3} > \sqrt[3]{abc}.\]
But if $a = b = c$, we have at once:
\[\frac{a + b + c}{3} = \sqrt[3]{abc}.\]

Another proof, when $a, b, c$ are all positive, comes from looking at the surface
\[\xi\eta\zeta = abc\]
in the positive octant of the $\xi$, $\eta$, $\zeta$ system. This surface is convex everywhere and always turns its convex side toward the origin; it has the three coordinate planes as asymptotic tangent planes. We imagine drawing the tangent \Pg{81}plane to this surface at the point $(\sqrt[3]{abc}, \sqrt[3]{abc}, \sqrt[3]{abc})$; it has the equation
\FA{3-32}\[\frac{1}{3}(\xi + \eta + \zeta) = \sqrt[3]{abc}. \tag{32}\]
Then any point of the surface, unless it coincides with the point of contact itself, always lies on the side of the tangent plane \FR{3-32}{(32)} that does not contain the origin. This applies in particular to the point $(a, b, c)$, so \FR{3-32}{(32)} gives the inequality for this point:
\[\frac{a + b + c}{3} \geq \sqrt[3]{abc}, \quad \text{q. e. d}.\]

\setcounter{footnote}{0}\PaperStart{36}{§ 10. Double cones}
\SecTitle{§~10.}{\Example{17}Double cones.}

As in \Go{\Here-34}{§ 8}, let $\xi, \eta$ be two complex conjugate linear forms and $\zeta$ a real linear form in the three variables $x$, $y$, $z$, with the determinant $\Delta$ of the coefficients of the three forms nonzero; and again let
\[\xi = \frac{\varphi + i\psi}{\sqrt{2}}, \quad \eta = \frac{\varphi - i\psi}{\sqrt{2}},\]
where $\varphi, \psi$ are real. We consider all the systems of real values $(x, y, z)$ for which
\[|\xi| + |\eta| + |\zeta| \leq 1\]
or, what amounts to the same thing,
\[\left|\sqrt{2(\varphi^2 + \psi^2)}\right| + |\zeta| \leq 1.\]
The region of systems of values $(\varphi, \psi, \zeta)$ satisfying the latter inequality, when referred to an ordinary rectangular coordinate system $(\varphi, \psi, \zeta)$, forms a double circular cone whose tips lie on the $\zeta$-axis at distance 1 from the origin and whose base is formed by the circle in the $\varphi$-$\psi$ plane given by
\[\varphi^2 + \psi^2 = \frac{1}{2}.\]
The volume of this body in the $\varphi$, $\psi$, $\zeta$ coordinates is $\pi/3$, so its volume in the $x$, $y$, $z$ coordinates is
\[J = \frac{1}{|\Delta|} \int\int\int d\varphi\, d\psi\, d\zeta = \frac{\pi}{3|\Delta|}.\]
For the corresponding $M$-body, then, \FR{3-3}{(3)} gives the inequality
\[M \leq 2\sqrt[3]{\frac{3|\Delta|}{\pi}},\]
and since the body is not a polyhedron, only strict inequality can hold here. Thus we get the theorem:

\AtKey{\Here-th-t-XVIII}\Pg{82}XVIII. \emph{Given two complex conjugate ternary linear forms $\xi, \eta$ and a third real form $\zeta$, with the determinant $\Delta$ of the three forms nonzero, we can always give integral values of the variables, not all zero, for which}
\[|\xi| + |\eta| + |\zeta| < 2\sqrt[3]{\frac{3|\Delta|}{\pi}}.\]

If we pass once again from the arithmetic to the geometric mean, this proves

\AtKey{\Here-th-t-XVIIIp}XVIII$'$. \emph{under the given assumptions, that there also exist integral values $x$, $y$, $z$ that are not all zero and for which}
\[|\xi\eta\zeta| < \frac{8|\Delta|}{9\pi}.\]

\setcounter{footnote}{0}\PaperStart{37}{§ 11. Densest packing of congruent homologous bodies}
\SecTitle{§~11.}{Densest packing of congruent homologous bodies.}

While the volume $M^3J$ of an $M$-parallelepiped does in fact reach the upper bound 8 in some circumstances, for the three other bodies we have treated, namely the cylinder, the octahedron, and the double cone, there must be strict inequality in \FR{3-3}{(3)}. Now if, for each of these three bodies, there is a \emph{maximum} of $M^3J$ when the coefficients $\lambda, \lambda', \cdots, \nu''$ in the forms $\xi, \eta, \zeta$ vary arbitrarily—and we will indeed show that there is—then in each case this maximum must be below 8. We will now take up in general the methods for finding this maximum. Instead of keeping the number lattice in $x, y, z$ fixed and varying the coordinate system of $\xi, \eta, \zeta$ or $\varphi, \psi, \zeta$, together with the $M$-body given in it, as $\lambda, \lambda', \cdots, \nu''$ change, we can, to better advantage here (cf. \Go{\Here-26}{Chap. II, § 14}), do the reverse: keep the system of $\xi$, $\eta$, $\zeta$ or $\varphi$, $\psi$, $\zeta$ and the $M$-body in it fixed, and vary the lattice in $x, y, z$ accordingly. So this last lattice must be chosen to make $M^3J$ a maximum. But since
\[M^3J = \frac{M^3}{|\Delta|} \int\int\int d\xi\, d\eta\, d\zeta \quad \text{or} \quad = \frac{M^3}{|\Delta|} \int\int\int d\varphi\, d\psi\, d\zeta,\]
where the integral is taken over the gauge body in question, and since the volume of the gauge body in the $\xi$, $\eta$, $\zeta$ or $\varphi$, $\psi$, $\zeta$ coordinates remains constant during the variations we intend to make, this leaves us with just the question of the maximum of $\frac{M^3}{|\Delta|}$.

\Pg{83}Suppose now that all the quantities $\lambda, \lambda', \cdots, \nu''$ in equations \FR{3-6}{(6)} or \FR{3-19}{(19)} are multiplied by an arbitrary positive constant $\tau$. Geometrically, if we keep the $\xi$, $\eta$, $\zeta$ coordinates fixed, this amounts to dilating the $x$, $y$, $z$ lattice in the ratio $\tau : 1$. The $M$-body for the given gauge body in the new lattice thus comes from the $M$-body of the original lattice by a dilation in the ratio $\tau : 1$, and so its parameter will be not the earlier value $M$, but $M^* = \tau M$. On the other hand, $\Delta$ changes at the same time to $\Delta^* = \tau^3\Delta$, so that
\[\frac{M^{*3}}{|\Delta^*|} = \frac{M^3}{|\Delta|}.\]
Thus the expression $\frac{M^3}{|\Delta|}$, the only one that matters to us, does not change in value. In view of this we take specifically $\tau = 1/M$, so that $M^* = 1$, and our problem then comes down to \emph{finding the conditions for and the value of the maximum of $\frac{1}{|\Delta^*|}$, or of the minimum of $|\Delta^*|$.} If for simplicity we now go back to denoting the quantities $\tau\lambda, \tau\lambda', \cdots, \tau\nu'', \Delta^*$ by $\lambda, \lambda', \cdots, \nu'', \Delta$, in that order, and note that $|\Delta|$ is the volume of the parallelepiped
\FA{3-33}\[0 \leq x < 1, \quad 0 \leq y < 1, \quad 0 \leq z < 1 \tag{33}\]
as computed in the $\xi$, $\eta$, $\zeta$ or $\varphi$, $\psi$, $\zeta$ coordinates:
\[\int\int\int d\xi\, d\eta\, d\zeta \;\text{ or } \int\int\int d\varphi\, d\psi\, d\zeta = |\Delta| \int\int\int dx\, dy\, dz = |\Delta|,\]
we can now state our problem as follows, using the term \emph{\Example{30}fundamental parallelepiped} for the parallelepiped \FR{3-33}{(33)}, here and in what follows, scil. in the coordinates $x$, $y$, $z$:

\emph{In a fixed coordinate system in $\xi, \eta, \zeta$ or $\varphi, \psi, \zeta$ with origin $O$, a convex body $K$ with center at $O$ is given; we are to find a number lattice in $x, y, z$ with origin $O$ that sends no lattice point other than $O$ into the interior of $K$ and has a fundamental parallelepiped of the smallest possible volume, or in short, is as dense as possible.}

It is this formulation of our problem (cf. also \Go{\Here-26}{Chap. II, § 14}) that we will take as our starting point when we come to solve it.

If we imagine shrinking the $M$-body given about the origin as center in the ratio $1 : \frac{1}{2}$ and then shifting it parallel to itself from there to every lattice point as center, we can also state our problem in the following alternative form:

\Pg{84}\emph{Infinitely many given congruent convex bodies with a center are to be oriented parallel to one another in space and arranged so that no two of them penetrate one another, while their centers form a three-dimensional point lattice; how are these bodies to be arranged so that as little space as possible is left unfilled?}

In short, then, we are asking for the \emph{\Example{10}densest lattice packing of homologous congruent convex bodies with a center}; by \emph{homologous} (scil. with respect to a number lattice) we are to understand, in general, figures that arise from one another by translations through integral values of the lattice coordinates.

First of all it is clear that in such a densest packing each body will touch certain others and so have the character of an $M/2$-body (a \emph{“step”}). We will now show that each body must then touch \emph{a certain sequence of the other bodies in a quite definite way}. But to do this we must first put our problem into analytic form, and what we need above all for that is an \emph{analytic definition of the convex body}. This is what we will now set out to derive.

\setcounter{footnote}{0}\PaperStart{38}{§ 12. Analytic character of convex bodies}
\SecTitle{§~12.}{Analytic character of convex bodies.}

We imagine a fixed system of parallel coordinates $\xi$, $\eta$, $\zeta$ in space, and let any convex body $K$ be given in it. It need not have a center, but it must contain the origin $O$ of the coordinate system in its interior. We define a function $\varphi(\xi, \eta, \zeta)$ as follows. At points on the boundary of $K$ we require
\FA{3-34}\[\varphi(\xi, \eta, \zeta) = 1. \tag{34}\]
If instead $P = (\xi, \eta, \zeta)$ is a point in the space outside or inside the boundary of $K$, we can imagine dilating $K$ into a body homothetic to it with respect to $O$, in such a way that the boundary of the newly formed body \Pg{85}passes through $P$ (\Go{\Here-fig-57}{Fig. 57}). If $t:1$ is the ratio of dilation needed for this ($\gtrless 1$), we put, for the coordinates of $P$:
\FA{3-35}\[\varphi(\xi, \eta, \zeta) = t. \tag{35}\]
In particular, for the origin we take
\FA{3-36}\[\varphi(0, 0, 0) = 0. \tag{36}\]
\Figs{\Fig{57}{A closed convex curve $\varphi(\xi, \eta, \zeta) = 1$ in a solid line around the point $O$ and a larger dashed curve $\varphi(\xi, \eta, \zeta) = t$ homothetic to it. Three rays start from $O$: one through an unlabeled point of the inner curve to the point $P = (\xi, \eta, \zeta)$ on the dashed curve, one through $Q_1$ on the inner curve to $P_1 = (\xi_1, \eta_1, \zeta_1)$ between the two curves, one through $Q_2$ on the inner curve to $P_2 = (\xi_2, \eta_2, \zeta_2)$ outside the dashed curve. On the chord $Q_1Q_2$ lies the point $R$.}}

Then for nonnegative $t$ and arbitrary $\xi, \eta, \zeta$ the relation
\FA{3-37}\[\varphi(t\xi, t\eta, t\zeta) = t\varphi(\xi, \eta, \zeta) \tag{37}\]
always holds; the function $\varphi(\xi, \eta, \zeta)$ is thus homogeneous of degree one in its variables.

We will call the value $\varphi(\xi, \eta, \zeta)$ the \emph{\Example{57}radial distance} of the point $(\xi, \eta, \zeta)$ from the origin, and $K$ the \emph{gauge body} for these radial distances; the region of the gauge body is defined by the inequality
\FA{3-38}\[\varphi(\xi, \eta, \zeta) \leq 1. \tag{38}\]

The assumption that the gauge body is convex entails a further property of the function $\varphi(\xi, \eta, \zeta)$. Let
\[P_1 = (\xi_1, \eta_1, \zeta_1), \quad P_2 = (\xi_2, \eta_2, \zeta_2)\]
be any two points distinct from the origin $O$, with radial distances $t_1$ and $t_2$ from $O$, respectively (\Go{\Here-fig-57}{Fig. 57}). We think of the points where the rays from $O$ to $P_1$ and $P_2$ meet the surface of the gauge body, namely
\[Q_1 = \left(\frac{\xi_1}{t_1}, \frac{\eta_1}{t_1}, \frac{\zeta_1}{t_1}\right), \quad Q_2 = \left(\frac{\xi_2}{t_2}, \frac{\eta_2}{t_2}, \frac{\zeta_2}{t_2}\right),\]
as point masses with masses $t_1$ and $t_2$, respectively. The system of these two point masses then has the point
\[R = \left(\frac{\xi_1 + \xi_2}{t_1 + t_2}, \frac{\eta_1 + \eta_2}{t_1 + t_2}, \frac{\zeta_1 + \zeta_2}{t_1 + t_2}\right)\]
as its center of gravity. Since this point certainly lies on the segment $Q_1 Q_2$, and since the segment lies entirely in the region of the gauge body whenever that body is convex, it follows by \FR{3-38}{(38)} that
\[\varphi\left(\frac{\xi_1 + \xi_2}{t_1 + t_2}, \frac{\eta_1 + \eta_2}{t_1 + t_2}, \frac{\zeta_1 + \zeta_2}{t_1 + t_2}\right) \leq 1,\]
or by \FR{3-37}{(37)} that
\[\varphi(\xi_1 + \xi_2, \eta_1 + \eta_2, \zeta_1 + \zeta_2) \leq t_1 + t_2,\]
and hence, by the meaning of $t_1, t_2$, that
\FA{3-39}\[\varphi(\xi_1 + \xi_2, \eta_1 + \eta_2, \zeta_1 + \zeta_2) \leq \varphi(\xi_1, \eta_1, \zeta_1) + \varphi(\xi_2, \eta_2, \zeta_2). \tag{39}\]
\Pg{86}So this relation \FR{3-39}{(39)} must hold for arbitrary values $\xi_1, \eta_1, \zeta_1, \xi_2, \eta_2, \zeta_2$ if the body \FR{3-38}{(38)} is to be convex, and conversely: if the relation holds for arbitrary $\xi_1, \eta_1, \zeta_1, \xi_2, \eta_2, \zeta_2$, then, as we can easily see by reasoning backward, the body \FR{3-38}{(38)} is indeed convex.

\emph{The functional inequality \FR{3-39}{(39)} thus characterizes convex bodies. Any function $\varphi(\xi, \eta, \zeta)$ that is always positive except for the arguments $0, 0, 0$, satisfies equation \FR{3-37}{(37)} for all values $t \geq 0$, and also satisfies the functional inequality \FR{3-39}{(39)}, defines, when required to be $\leq 1$, a convex body, and one that contains the origin as an interior point.}

If $P, Q$ are any two points in the coordinate space and $R$ is the point for which the vector $OR$ equals the vector $PQ$, we define the radial distance $PQ$ (from $P$ to $Q$) to be the same as the radial distance $OR$ (from $O$ to $R$). With this understood, the functional inequality \FR{3-39}{(39)} amounts to the requirement that the sum of the lengths of two sides of a triangle should never be less than the length of the third, if we take the radial distances defined here instead of ordinary lengths. For if we take $P = (\xi_1, \eta_1, \zeta_1)$, $R = (\xi_2, \eta_2, \zeta_2)$, and then $Q = (\xi_1 + \xi_2, \eta_1 + \eta_2, \zeta_1 + \zeta_2)$, then inequality \FR{3-39}{(39)} says for the radial distances $OP$, $PQ = OR$, $OQ$ in the triangle $OPQ$ that
\[OQ \leq OP + PQ.\]

If, in addition, a convex body \FR{3-38}{(38)} is to have a center at the origin, then along with the two equations \FR{3-37}{(37)}, \FR{3-39}{(39)} required of the function $\varphi(\xi, \eta, \zeta)$ we evidently need
\FA{3-40}\[\varphi(-\xi, -\eta, -\zeta) = \varphi(\xi, \eta, \zeta) \tag{40}\]
as a third equation; and the converse holds as well. This third equation can also be combined with \FR{3-37}{(37)} into the single equation
\[\varphi(t\xi, t\eta\Sic{10}, t\zeta) = |t| \varphi(\xi, \eta, \zeta),\]
which must hold for arbitrary real $t, \xi, \eta, \zeta$.

There is one more thing to note. If a number lattice in $x, y, z$ is linked to the coordinate system of $\xi, \eta, \zeta$ by the transformation equations \FR{3-6}{(6)}, and these equations take the function $\varphi(\xi, \eta, \zeta)$ to a function $F(x, y, z)$, say, then the relations \FR{3-37}{(37)}, \FR{3-39}{(39)}, \FR{3-40}{(40)} characteristic of the function $\varphi(\xi, \eta, \zeta)$, which taken together characterize the body \FR{3-38}{(38)} as a convex body with a center, are taken by the same transformation equations to \emph{entirely analogous relations for the function $F(x, y, z)$}, so that the inequality
\Pg{87}\[F(x, y, z) \leq 1\]
then represents the same convex body with a center in the same analytic sense as the inequality \FR{3-38}{(38)}.

\setcounter{footnote}{0}\PaperStart{39}{§ 13. Relative density of two lattices}
\SecTitle{§~13.}{\Example{54}Relative \Example{9}density of two lattices.}

To tackle the problem posed in \Go{\Here-37}{§ 11} we will also need some auxiliary considerations about linear substitutions with integral coefficients, which we will work out here, again in geometric clothing.

We imagine a number lattice in $x, y, z$ and pick out any three lattice points from it,
\FA{3-41}\[A = (p_1, q_1, r_1), \quad B = (p_2, q_2, r_2), \quad C = (p_3, q_3, r_3), \tag{41}\]
which are to be distinct from the origin $O$ and are not all to lie in one plane with it. Then
\FA{3-42}\[D = \begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix} \neq 0. \tag{42}\]
Using the tetrahedron $OABC$ as our fundamental tetrahedron, we build a new coordinate system in $X, Y, Z$, which is linked to the given system in $x, y, z$ by the transformation equations
\FA{3-43}\[\begin{aligned} x &= p_1 X + p_2 Y + p_3 Z, \\ y &= q_1 X + q_2 Y + q_3 Z, \\ z &= r_1 X + r_2 Y + r_3 Z.\end{aligned} \tag{43}\]
That is, for each point $S = (x, y, z)$ we determine $X, Y, Z$ so that the vector $OS$ is related to the vectors $OA$, $OB$, $OC$ by
\[OS = X \cdot OA + Y \cdot OB + Z \cdot OC.\]
Solving equations \FR{3-43}{(43)} gives $X, Y, Z$ in terms of $x, y, z$ in the forms
\FA{3-44}\[\begin{aligned} X &= P_1 x + Q_1 y + R_1 z, \\ Y &= P_2 x + Q_2 y + R_2 z, \\ Z &= P_3 x + Q_3 y + R_3 z,\end{aligned} \tag{44}\]
with
\FA{3-45}\[\begin{vmatrix} P_1, & Q_1, & R_1 \\ P_2, & Q_2, & R_2 \\ P_3, & Q_3, & R_3 \end{vmatrix} = \frac{1}{D}. \tag{45}\]

\Pg{88}Every lattice point in $X, Y, Z$ is at the same time a lattice point in $x, y, z$. If conversely every lattice point in $x, y, z$ is to have integers for its $X$, $Y$, $Z$ coordinates, then in particular the three points
\[(x, y, z) = (1, 0, 0), \quad (0, 1, 0), \quad (0, 0, 1)\]
must have integral $X$, $Y$, $Z$ coordinates. These coordinates are precisely the corresponding coefficients $P_1, Q_1, \cdots, R_3$ in the transformation equations \FR{3-44}{(44)}, so the determinant \FR{3-45}{(45)} must then be an integer too. But since $D$ is itself an integer $\neq 0$, this is possible only if
\[D = \pm 1.\]
Conversely, if this last condition holds, then by \FR{3-43}{(43)} each integral system of values $(x, y, z)$ gives an integral system of values $(X, Y, Z)$, and the lattices in $x, y, z$ and $X, Y, Z$ really are identical. In this case, then, the fundamental parallelepiped $G$ in $X, Y, Z$ defined by
\FA{3-46}\[0 \leq X < 1, \quad 0 \leq Y < 1, \quad 0 \leq Z < 1 \tag{46}\]
can serve just as well to construct the number lattice in $x, y, z$ as the fundamental parallelepiped in $x, y, z$,
\FA{3-47}\[0 \leq x < 1, \quad 0 \leq y < 1, \quad 0 \leq z < 1, \tag{47}\]
and so we will also call it \emph{a fundamental parallelepiped for the number lattice in $x, y, z$}, while \FR{3-47}{(47)} in particular is called \emph{the fundamental parallelepiped in $x, y, z$}.

Now let $D$ have an arbitrary (scil. integral, nonzero) value $\neq \pm 1$. In this case we will first prove that $|D|$ \emph{is equal to the number of lattice points $(x, y, z)$ belonging to the fundamental parallelepiped $G$ in $X, Y, Z$.} (In the case $D = \pm 1$ this fact is of course evident and trivial.) Indeed, first of all, $|D|$ is the volume of this parallelepiped $G$ computed in the $x$, $y$, $z$ coordinates, for its volume is given by
\[\int\int\int dx\,dy\,dz = \left|\frac{d(x, y, z)}{d(X, Y, Z)}\right| \cdot \int\int\int dX\,dY\,dZ = |D|.\]

Now take the lattice in $x, y, z$ to be an ordinary rectangular one and draw about the origin $O$ as center a large cube with vertices $(\pm\Omega, \pm\Omega, \pm\Omega)$, where $\Omega$ is an integer we have yet to choose. This cube then contains $(2\Omega + 1)^3$ lattice points $(x, y, z)$ and has volume $8\Omega^3$ in the lattice in $x, y, z$. Next we look at the lattice points in $X, Y, Z$ lying \Pg{89}in this cube, and assign to each a parallelepiped that contains the point in question as a vertex\Sic{11} and is homologous to the fundamental parallelepiped $G$ (cf. \Go{\Here-p-84}{p. 84}).

Further, let $d$ be an integer such that for every point $(x, y, z)$ belonging to the fundamental parallelepiped $G$ we always have
\[|x| \leq d, \quad |y| \leq d, \quad |z| \leq d.\]
Then $G$ fits entirely inside a cube whose edges are parallel to the $x$, $y$, $z$ axes, with edge length $2d$ and center at the origin. Finally, we take $\Omega > d$. Then the body formed by the parallelepipeds just constructed, homologous to $G$ in the $X$, $Y$, $Z$ lattice, will lie entirely inside the cube with vertices $(\pm(\Omega + d), \pm(\Omega + d), \pm(\Omega + d))$ and will at least contain the whole cube with vertices $(\pm(\Omega - d), \pm(\Omega - d), \pm(\Omega - d))$; thus the volume $V$ of this body satisfies the inequality
\FA{3-48}\[8(\Omega - d)^3 \leq V \leq 8(\Omega + d)^3. \tag{48}\]

By the meaning of $|D|$, this body of volume $V$ consists of exactly $V/|D|$ regions homologous to the fundamental parallelepiped $G$. Now if $N$ is the number of lattice points $(x, y, z)$ lying in $G$, that is, in the region \FR{3-46}{(46)}, then this body contains a total of $\frac{V}{|D|} N$ lattice points $(x, y, z)$\footnote{Note that, by the definition of the body in question, only certain parts of its boundary are to be counted as belonging to its region.}. All these points are among the $(2\Omega + 2d + 1)^3$ lattice points of the cube with vertices $(\pm(\Omega + d), \pm(\Omega + d), \pm(\Omega + d))$, and they include all the lattice points in the cube with vertices $(\pm(\Omega - d), \pm(\Omega - d), \pm(\Omega - d))$, of which there are $(2\Omega - 2d + 1)^3$. Therefore
\FA{3-49}\[(2\Omega - 2d + 1)^3 \leq \frac{V}{|D|} N \leq (2\Omega + 2d + 1)^3. \tag{49}\]
Dividing \FR{3-48}{(48)} and \FR{3-49}{(49)} now gives
\[\left(\frac{2\Omega - 2d + 1}{2(\Omega + d)}\right)^3 \leq \frac{N}{|D|} \leq \left(\frac{2\Omega + 2d + 1}{2(\Omega - d)}\right)^3,\]
or
\[\left(\frac{1 - \frac{d - \frac{1}{2}}{\Omega}}{1 + \frac{d}{\Omega}}\right)^3 \leq \frac{N}{|D|} \leq \left(\frac{1 + \frac{d + \frac{1}{2}}{\Omega}}{1 - \frac{d}{\Omega}}\right)^3.\]
Since this relation holds for arbitrarily large $\Omega$, and its \Pg{90}two outer expressions approach the limit 1 as $\Omega$ grows without bound, we must have
\[\frac{N}{|D|} = 1,\]
or
\[N = |D|,\]
which was to be proved.

We will call the quotient $1/N = 1/|D|$ the \emph{relative density} of the contained number lattice in $X$, $Y$, $Z$ with respect to the containing number lattice in $x, y, z$.

\setcounter{footnote}{0}\PaperStart{40}{§ 14. Adaptation of a number lattice with respect to a lattice contained in it}
\SecTitle{§~14.}{\Example{1}Adaptation of a number lattice with respect to a lattice contained in it.}

We will now take the case $|D| > 1$, so that the two number lattices, the one in $x, y, z$ and the one in $X$, $Y$, $Z$, do not coincide, and single out, from all possible fundamental parallelepipeds for the lattice in $x, y, z$, a particular one uniquely determined with respect to the fundamental parallelepiped $G$ in $X$, $Y$, $Z$.

But first we will treat the analogous problem for two-dimensional lattices.

In a two-dimensional lattice in $x, y$ we pick out two lattice points
\[A = (p_1, q_1), \quad B = (p_2, q_2)\]
that are distinct from the origin $O$ and do not lie on a line with it, so that
\FA{3-50}\[\begin{vmatrix} p_1, & p_2 \\ q_1, & q_2 \end{vmatrix} \neq 0 \tag{50}\]
(\Go{\Here-fig-58}{Fig. 58}). We complete the triangle $OAB$ to a parallelogram $OAEB$ with $AB$ as a diagonal, and assume that its area is $|p_1 q_2 - q_1 p_2| > 1$. Then by reasoning entirely analogous to what we have just done for space, this parallelogram must contain further lattice points besides its vertices. To derive from it another parallelogram whose vertices are again lattice points but which is to contain no further lattice points, we first \Pg{91}mark on the segment $OA$ the lattice point $\Alpha$ distinct from $O$ that lies nearest to $O$. (It is possible that $\Alpha$ coincides with $A$.) By laying off the segment $O\Alpha$ repeatedly from $O$ along the line $O\Alpha$ extended in both directions, we get further lattice points on that line, and in this way we get \emph{all} the lattice points on it. For if there were another lattice point on the line \emph{between} any two neighboring lattice points so found, the translation of the coordinate system that takes those two neighbors to $O$, $\Alpha$, in that order, would give a lattice point on the segment between $O$ and $\Alpha$, contrary to the assumption about $\Alpha$.
\Figs{\Fig{58}{A point lattice in the plane, in which some points are surrounded by a circle, with the parallelogram $OAEB$ ($O$ at the lower left, $A$ at the lower right, $E$ at the upper right, $B$ at the upper left). Five axes start from the origin $O$: to the right, through $\Alpha$ and $A$, the one labeled $X$ and $\xi$, more steeply to the upper right $x$, upward through $B$ the axis $Y$, to the upper left $y$, and to the left through $\Beta$ the axis $\eta$. Just above the first axis a line parallel to it runs through $\Beta$, $\overline{B}$ on the $Y$-axis, $\Epsilon$ and $\Beta^*$; a segment joins $\Epsilon$ to $\Alpha$.}}

Among the lattice points still available in $OAEB$ off $OA$ we now choose one, $\Beta^*$, that lies as close as possible to $OA$, and draw a line through it parallel to $OA$. This line, like $OA$, will carry equally spaced lattice points, as we see by shifting the lattice parallel to itself so that $O$ falls on $\Beta^*$. Let $\Alpha$ go over under this shift to a point $\Epsilon^*$ (not shown in the figure). Further, let $\Beta$ be the lattice point nearest to the segment $OB$ among those lying on the line $\Beta^*\Epsilon^*$ but not in the interior of $OAEB$ (it may happen that $\Beta$ lies on $OB$ itself), and then let $\Epsilon$ be the lattice point immediately after $\Beta$ in the direction from $O$ to $A$ (that is, toward the parallelogram $OAEB$). Then $O\Alpha\Epsilon\Beta$ is a parallelogram of the required kind: it cannot contain any further lattice points besides its vertices, which are lattice points, since the contrary, as we readily see, would contradict the assumptions about $\Alpha$ and $\Beta$.

We now imagine deriving a new lattice in coordinates $\xi, \eta$ from the points $O$, $\Alpha$, $\Beta$ by assigning them, in that order, the coordinates $\xi, \eta = 0, 0;\ 1, 0;\ 0, 1$; the number lattice in $\xi, \eta$ then coincides exactly with the one in $x, y$. If $a_1$, $b_1$ and $a_2, b_2$ are the $x, y$ coordinates of the points $\Alpha$, $\Beta$, respectively, the two lattices are linked by the transformation equations
\FA{3-51}\[\begin{aligned} x &= a_1 \xi + a_2 \eta, \\ y &= b_1 \xi + b_2 \eta,\end{aligned} \tag{51}\]
and we have
\[\begin{vmatrix} a_1, & a_2 \\ b_1, & b_2 \end{vmatrix} = \pm 1.\]
On the other hand, if we imagine deriving a number lattice in $X$, $Y$ from the lattice \Pg{92}points $O$, $A$, $B$ first considered, by taking their coordinates in that order to be $X, Y = 0, 0;\ 1, 0;\ 0, 1$, then this lattice is linked to the one in $\xi, \eta$ by the equations
\FA{3-52}\[\begin{aligned} \xi &= l_1 X + l_2 Y, \\ \eta &= m_1 X + m_2 Y,\end{aligned} \tag{52}\]
where $l_1$, $m_1$ and $l_2$, $m_2$ are the $\xi$, $\eta$ coordinates of $A$ and $B$, respectively, and so are certainly integers. For the point $A$ we evidently have $l_1 > 0$, $m_1 = 0$; further, for the point $\bar{B}$ where $OB$ meets the segment $\Beta\Epsilon$, we have $\xi = l_2/m_2 \geq 0$ and $< 1$, and $\eta = 1$. From this we see further that $0 \leq l_2 < m_2$. The equations
\[\begin{aligned} x &= p_1 X + p_2 Y, \\ y &= q_1 X + q_2 Y\end{aligned}\]
now give the connection between the variables $x, y$ on the one hand and $X$, $Y$ on the other, so by \FR{3-51}{(51)}, \FR{3-52}{(52)} we have
\FA{3-53}\[\begin{vmatrix} p_1, & p_2 \\ q_1, & q_2 \end{vmatrix} = \begin{vmatrix} a_1, & a_2 \\ b_1, & b_2 \end{vmatrix} \cdot \begin{vmatrix} l_1, & l_2 \\ 0, & m_2 \end{vmatrix}, \tag{53}\]
with
\FA{3-54}\[0 < l_1, \quad 0 \leq l_2 < m_2. \tag{54}\]

We will call the process described here, of finding a fundamental parallelogram $O\Alpha\Epsilon\Beta$ for the lattice in $x, y$ from the fundamental parallelogram $OAEB$ of a lattice in $X$, $Y$ contained in it, the \emph{adaptation} of the former lattice with respect to the lattice contained in it with $OAEB$ as its fundamental parallelogram. The result of this process, stripped of its geometric clothing, can also be stated in the following theorem:

\AtKey{\Here-th-t-XIX}XIX. \emph{Every integral binary linear substitution with nonzero determinant can be composed of two such substitutions, the first having determinant $\pm 1$ and the second having only positive coefficients on the principal diagonal, zero below it, and a nonnegative number above it, this last number being smaller than the number on the principal diagonal below it.}

An entirely analogous argument works for three-dimensional lattices as well.

Returning to the notation introduced in \Go{\Here-39}{§ 13}, we look at the plane $OAB$ of a face of the fundamental parallelepiped $G$ defined by \FR{3-46}{(46)}, with edges $OA$, $OB$, $OC$. In this plane we find the lattice points $\Alpha$, $\Beta$ and the parallelogram $O\Alpha\Epsilon\Beta$ exactly by the method just described \Pg{93}for a two-dimensional lattice. Then in that plane we take $O\Alpha\Epsilon\Beta$ as our fundamental parallelogram and set up a lattice with coordinates $\xi, \eta$, which will consist of precisely all the lattice points $(x, y, z)$ in this plane, and divide it up by a net of parallelograms homologous to the parallelogram $O\Alpha\Epsilon\Beta$ (\Go{\Here-fig-59}{Fig. 59}). In counting what belongs to the parallelogram $O\Alpha\Epsilon\Beta$, we leave out the whole sides $\Alpha\Epsilon$, $\Beta\Epsilon$, as prescribed by the inequalities $0 \leq \xi < 1$, $0 \leq \eta < 1$, and do the same for each homologous parallelogram. We now look in the parallelepiped under consideration, this time including the parts of the boundary so far excluded by \FR{3-46}{(46)}, for a lattice point in $x, y, z$, say $\Gamma^*$, that lies off the plane $OAB$ and as close to it as possible, and draw a plane through it parallel to $OAB$. The translation of the plane $OAB$ onto the plane through $\Gamma^*$ that takes $O$ to $\Gamma^*$ takes the net in the plane $OAB$ to a net of parallelograms in the plane through $\Gamma^*$, showing us at its intersections all the lattice points $(x, y, z)$ in that plane.
\Figs{\Fig{59}{Two parallel planes with nets of parallelograms in oblique view. In the lower one lie $O$, on the axis $X, \xi$ to the right the points $\Alpha$ and $A$, on the axis $\eta$ the point $\Beta$, and on the axis $Y$ the points $\Epsilon$ and $B$. From $O$ rise the axis $\zeta$, which meets the upper plane at $\Gamma$, and the axis $Z$ with the points $\bar{C}$ in the upper plane and $C$ farther up; in the upper plane $\Gamma^*$ is also marked, at the back on the right. Three segments parallel to the $\zeta$-axis lead from $\Alpha$, $\Beta$ and $\Epsilon$ to points of the net in the upper plane.}}

Among these last parallelograms we now look for the uniquely determined one that takes in the intersection $\bar{C}$ of the plane of these parallelograms with the line $OC$, that is, the one that contains it in its region as defined above. Let $\Gamma$ be the vertex in this parallelogram homologous to $O$; we now have, in the parallelepiped with edges $O\Alpha$, $O\Beta$, $O\Gamma$, a fundamental parallelepiped for the lattice in $x, y, z$. For it cannot contain any further lattice point besides its vertices, which are lattice points, since the contrary would plainly contradict the way the points $\Alpha, \Beta, \Gamma$ were chosen.

We now introduce new coordinates $\xi, \eta, \zeta$ corresponding to the fundamental tetrahedron $O\Alpha\Beta\Gamma$. If $a_1, b_1, c_1$; $a_2, b_2, c_2$; $a_3, b_3, c_3$ are the $x$, $y$, $z$ coordinates of the three points $\Alpha, \Beta, \Gamma$, respectively, then the equations
\FA{3-55}\[\begin{aligned} x &= a_1 \xi + a_2 \eta + a_3 \zeta, \\ y &= b_1 \xi + b_2 \eta + b_3 \zeta, \\ z &= c_1 \xi + c_2 \eta + c_3 \zeta,\end{aligned} \tag{55}\]
\Pg{94}with
\[\begin{vmatrix} a_1, & a_2, & a_3 \\ b_1, & b_2, & b_3 \\ c_1, & c_2, & c_3 \end{vmatrix} = \pm 1,\]
express the relation between the coordinates $\xi, \eta, \zeta$ and $x, y, z$. On the other hand, let the coordinate system $\xi, \eta, \zeta$ be linked to the $X$, $Y$, $Z$ coordinates, which were fixed by the fundamental tetrahedron $OABC$, by the equations
\FA{3-56}\[\begin{aligned} \xi &= l_1 X + l_2 Y + l_3 Z, \\ \eta &= m_1 X + m_2 Y + m_3 Z, \\ \zeta &= n_1 X + n_2 Y + n_3 Z,\end{aligned} \tag{56}\]
where $l_1, m_1, \cdots, n_3$ are necessarily integers. Since here the plane $\zeta = 0$ is the same as the plane $Z = 0$, we have
\[n_1 = 0, \quad n_2 = 0;\]
at every point of this plane the equations
\[\begin{aligned} \xi &= l_1 X + l_2 Y, \\ \eta &= m_1 X + m_2 Y\end{aligned}\]
hold, and just as in \FR{3-52}{(52)} we have
\[m_1 = 0, \quad 0 < l_1, \quad 0 \leq l_2 < m_2.\]
Further, since $O\bar{C}/OC = 1/n_3$, for $\bar{C}$ we have
\[\xi = \frac{l_3}{n_3}, \quad \eta = \frac{m_3}{n_3}, \quad \zeta = 1,\]
so from the position of $\bar{C}$ in the parallelogram discussed above, homologous to $O\Alpha\Epsilon\Beta$, it follows that
\[0 \leq l_3 < n_3, \quad 0 \leq m_3 < n_3.\]
We can now view the substitution \FR{3-43}{(43)}, which expresses the connection between the coordinates $x, y, z$ and $X, Y, Z$, as the composition of the substitutions \FR{3-55}{(55)} and \FR{3-56}{(56)}, and so we have
\FA{3-57}\[\begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix} = \begin{vmatrix} a_1, & a_2, & a_3 \\ b_1, & b_2, & b_3 \\ c_1, & c_2, & c_3 \end{vmatrix} \cdot \begin{vmatrix} l_1, & l_2, & l_3 \\ 0, & m_2, & m_3 \\ 0, & 0, & n_3 \end{vmatrix}, \tag{57}\]
with all the coefficients, then, integers, and with
\FA{3-58}\[0 < l_1; \quad 0 \leq l_2 < m_2; \quad 0 \leq l_3 < n_3, \quad 0 \leq m_3 < n_3. \tag{58}\]

As in the case of a two-dimensional lattice, we will call the introduction of the special lattice coordinates $\xi, \eta, \zeta$ for the lattice \Pg{95}in $x, y, z$, with reference to the lattice in $X, Y, Z$ contained in it, the \emph{adaptation} of the former lattice with respect to the lattice contained in it.

And again, once we strip off its geometric clothing, the result of our reasoning can be stated in the following theorem, entirely analogous to Theorem \Go{\Here-th-t-XIX}{XIX}:

\AtKey{\Here-th-t-XIXp}XIX$'$. \emph{Every integral ternary linear substitution with nonzero determinant can be composed of two such substitutions, the first having determinant $\pm 1$ and the second having only positive coefficients on the principal diagonal, only zeros below it, and only nonnegative numbers above it, each of these last numbers being smaller than the number on the principal diagonal in the same column.}

\setcounter{footnote}{0}\PaperStart{41}{§ 15. Triple steps}
\SecTitle{§~15.}{Triple steps.}

As we return now to the problem of the densest lattice packing of given congruent convex bodies in space, we will first prove that the densest packing can occur only when each individual body, each \emph{step}, as we will call it again, touches not just one but \emph{three} distinct steps, in such a way that its center and the three centers of the steps it touches do not lie in one plane.

To show this, we imagine an $M$-body given in the lattice in $x, y, z$ with center at the origin $O$, with only one pair of lattice points, $A, A'$, on its boundary, and from the lattice points outside this body we pick any two, $B, C$, that do not lie in one plane with $OA$. We then adapt the given lattice with respect to the lattice contained in it that arises from $OABC$ as fundamental tetrahedron, and so get a fundamental tetrahedron $O\Alpha\Beta\Gamma$ for the given lattice (\Go{\Here-fig-60}{Fig. 60}), with $\Alpha$ evidently coinciding with $A$. Now we can transform the number lattice in $x$, $y$, \Pg{96}$z$ by a suitable unimodular substitution so that the new lattice has as its fundamental parallelepiped the parallelepiped with edges $O\Alpha$, $O\Beta$, $O\Gamma$. We then continuously reduce the volume of this last parallelepiped by moving $\Beta$ along $O\Beta$ and $\Gamma$ along $O\Gamma$ toward $O$ and changing the whole lattice continuously to match, so that it never ceases to be a parallelepipedal system of lattice points. We are to go on until new lattice points have entered the boundary of the $M$-body. By Theorem \Go{\Here-th-t-X}{X} (\Go{\Here-p-60}{p. 60}), this must happen at the latest when the volume of the fundamental parallelepiped has shrunk to one eighth of that of the $M$-body.
\Figs{\Fig{60}{A convex body with the center $O$, through which a dotted segment runs from the boundary point $A'$ on the left to the boundary point $A = \Alpha$ on the right. From $O$ three edges of a parallelepiped go to $\Alpha$, $\Beta$ and $\Gamma$; $\Beta$ and $\Gamma$ lie outside the body, on whose surface three arcs join the edges. Parallel to the face through $\Beta$ that does not contain $O$, a second parallelogram, partly dashed and partly dotted, is drawn somewhat nearer to $O$; hidden lines are dotted.}}

Now there are at least two lattice points on the boundary of the $M$-body that do not lie on a line with $O$. We will again call them $A, B$, and call the points symmetric to them about $O$ in that order $A', B'$. If there are no more than these four lattice points on the surface of the $M$-body, or if the only others there lie in the plane of these four, we add any lattice point outside the $M$-body and off the plane $OAB$, and once again, by the process of adaptation, get from the tetrahedron $OABC$ a fundamental tetrahedron $O\Alpha\Beta\Gamma$ for the given lattice (\Go{\Here-fig-61}{Fig. 61}), with the plane $O\Alpha\Beta$ evidently coinciding with the plane $OAB$. Then we gradually reduce the volume of $O\Alpha\Beta\Gamma$ by letting $\Gamma$ move along $O\Gamma$ toward $O$ while varying the lattice continuously to match, again until new lattice points fall on the boundary of the $M$-body. These newly arriving lattice points will certainly not lie in the plane $OAB$, for the two-dimensional lattice in this plane, fixed once the lattice points $O, A, B$ are fixed, has evidently not changed at all in this latest change to the whole three-dimensional lattice.
\Figs{\Fig{61}{A convex body with the center $O$ and the boundary points $\Alpha$ and $\Beta$, together with a parallelepiped with the edges going from $O$ to $\Alpha$, $\Beta$ and $\Gamma$. $\Gamma$ lies outside the body, on whose surface three arcs join the three edges. Parallel to the face through $\Gamma$ that does not contain $O$, a second parallelogram, partly dashed and partly dotted, is drawn somewhat nearer to $O$; hidden lines are dotted.}}

It is now clear that the given $M$-body, if it is to correspond to a \emph{densest} packing of the associated homologously arranged $M/2$-bodies, must contain at least three pairs of opposite lattice points that do not all lie in a single plane: otherwise we could simply change the lattice so as to reduce the volume of its fundamental parallelepiped. \Pg{97}Each of the $M/2$-bodies then touches at least three neighboring steps whose centers do not lie in one plane with its own center. We will call steps that behave in this way \emph{triple steps}; studying them is important not only for taking the problem of the densest packing of homologous bodies further, but also for certain applications to the theory of algebraic numbers.

\setcounter{footnote}{0}\PaperStart{42}{§ 16. Lattice octahedra}
\SecTitle{§~16.}{\Example{27}Lattice octahedra.}

Suppose now that on the boundary of an $M$-body given about $O$ as center there lie six lattice points, arranged in pairs symmetric about $O$, $A, A'$; $B, B'$; $C, C'$, and not all lying in one plane. These six lattice points are the vertices of an octahedron which, since we assume the $M$-body to be convex, will be contained in it entirely, and so, like the body itself, will contain no lattice point other than the origin in its interior. On its boundary, however, the octahedron may have further lattice points besides its vertices. If $D$ is such a point, and it lies, for example, on the face $ABC$ of the octahedron, say off the edge $AB$, then in $AA'BB'DD'$, where $D'$ is the point symmetric to $D$ about $O$, we have an octahedron whose vertices are likewise lattice points on the boundary of the $M$-body and whose volume is less than that of $AA'BB'CC'$ (\Go{\Here-fig-62}{Fig. 62}).
\Figs{\Fig{62}{An octahedron with the vertices $C$ at the top, $C'$ at the bottom, $A$ and $B$ in front, $A'$ and $B'$ at the back, and the center $O$, through which the diagonals $AA'$, $BB'$ and $CC'$ pass. The point $D$, just below $C$, is joined to $A$ and $B$ by dashed lines and to $A'$ and $B'$ by dotted ones, its opposite point $D'$ in the lower part to the same four vertices by dotted lines; the point $E$ below $AB$ is joined to $A$ and $B$ by solid lines. The visible edges are solid.}}

Now if, among all the octahedra that can be formed from three pairs of diametrically opposite lattice points on the boundary of the $M$-body, of which there are certainly only finitely many, we choose one of the smallest possible volume, it is clear from this that its boundary will certainly contain no further lattice points besides its vertices.

We will call an octahedron that has the origin as its center and lattice points as all its vertices, but contains no further lattice points, a \emph{lattice octahedron}. Thus there is always at least \emph{one} lattice octahedron whose vertices lie on the boundary of the $M$-body under consideration.

Let $AA'BB'CC'$ be any lattice octahedron in the lattice \Pg{98}in $x, y, z$. If we introduce coordinates $X, Y, Z$ with $OABC$ as fundamental tetrahedron, so that in $X, Y, Z$ we have
\FA{3-59}\[A = (1, 0, 0), \quad B = (0, 1, 0), \quad C = (0, 0, 1), \tag{59}\]
we can define the region of this lattice octahedron by the inequality
\FA{3-60}\[|X| + |Y| + |Z| \leq 1. \tag{60}\]
We will now see how, starting from this lattice octahedron, or from the lattice in $X, Y, Z$, we can construct the whole lattice in $x, y, z$. To do this we derive from the tetrahedron $OABC$, in the way described in \Go{\Here-40}{§ 14}, a fundamental tetrahedron $O\Alpha\Beta\Gamma$ for the lattice in $x, y, z$. We must take the points $\Alpha, \Beta$ to be simply $A, B$, in that order, for the parallelogram $OAEB$ formed from the latter points (\Go{\Here-fig-62}{Fig. 62}) cannot have any further lattice points besides its vertices, since the triangle $AEB$ is here homologous in the lattice to the triangle $B'OA'$. Let the coordinates $\xi, \eta, \zeta$ belong to the fundamental tetrahedron $O\Alpha\Beta\Gamma$, so that the lattice in $\xi, \eta, \zeta$ coincides with the lattice in $x, y, z$; further, let $l, m, n$ be the $\xi$, $\eta$, $\zeta$ coordinates of the point $C$, and hence, by \Go{\Here-40}{§ 14}, certain integers satisfying the inequalities
\FA{3-61}\[0 \leq l < n, \quad 0 \leq m < n. \tag{61}\]
Then the transformation equations linking the coordinate systems of $\xi$, $\eta$, $\zeta$ and of $X, Y, Z$ have the form
\FA{3-62}\[\begin{array}{lllr} \xi = & X & & + \; lZ, \\ \eta = & & Y & + \; mZ, \\ \zeta = & & & nZ \phantom{,},\end{array} \tag{62}\]
and so, by \FR{3-60}{(60)}, the octahedron $AA'BB'CC'$ in the $\xi$, $\eta$, $\zeta$ coordinates is given by the inequality
\FA{3-63}\[\left|\xi - \frac{l}{n}\zeta\right| + \left|\eta - \frac{m}{n}\zeta\right| + \left|\frac{\zeta}{n}\right| \leq 1. \tag{63}\]

The question now is what further conditions the coefficients $l, m, n$ must satisfy for $AA'BB'CC'$ to be a lattice octahedron, that is, for the inequality \FR{3-63}{(63)} to admit no further integral solutions besides
\FA{3-64}\[(\xi, \eta, \zeta) = (0, 0, 0), \; (\pm 1, 0, 0), \; (0, \pm 1, 0), \; (l, m, n), \; (-l, -m, -n). \tag{64}\]

We will have to distinguish several cases here.

If first $n = 1$, then by \FR{3-61}{(61)} we have $l = 0$, $m = 0$, and hence $\xi = X$, $\eta = Y$, $\zeta = Z$, and evidently $AA'BB'CC'$ is a lattice octahedron.

If $n > 1$ and is odd, say $= 2t + 1 \geq 3$, then by \FR{3-61}{(61)} we must \Pg{99}have
\[0 \leq l \leq 2t, \quad 0 \leq m \leq 2t.\]
In \FR{3-63}{(63)} we put the value $1$ for $\zeta$, and the value $0$ or $1$ for $\xi$ according as $l \leq t$ or $\geq t + 1$, and likewise the value $0$ or $1$ for $\eta$ according as $m \leq t$ or $\geq t + 1$. In each of these cases we will then have
\[\left|\xi - \frac{l}{2t+1}\zeta\right| \leq \frac{t}{2t+1}, \quad \left|\eta - \frac{m}{2t+1}\zeta\right| \leq \frac{t}{2t+1}, \quad \left|\frac{\zeta}{2t+1}\right| = \frac{1}{2t+1},\]
and consequently \FR{3-63}{(63)} will be satisfied. So this time we would have in our octahedron a lattice point with coordinates
\[\xi = 0 \text{ or } 1, \quad \eta = 0 \text{ or } 1, \quad \zeta = 1,\]
which does not coincide with any of the lattice points \FR{3-64}{(64)}, and therefore $AA'BB'CC'$ would not be a lattice octahedron.

Finally, if $n$ is even, $= 2t \geq 2$, then we must have
\[0 \leq l \leq 2t - 1, \quad 0 \leq m \leq 2t - 1.\]
In \FR{3-63}{(63)} we now put $\zeta = 1$, and take $\xi = 0$ or $= 1$ according as $l \leq t$ or $> t$, and $\eta = 0$ or $= 1$ according as $m \leq t$ or $> t$. Then in all these cases, except only when $l = m = t$, we have
\[\left|\xi - \frac{l}{2t}\zeta\right| + \left|\eta - \frac{m}{2t}\zeta\right| + \left|\frac{\zeta}{2t}\right|\Sic{12} \leq \frac{t-1}{2t} + \frac{t}{2t} + \frac{1}{2t} = 1,\]
so that in each case the corresponding one of the points
\[\xi = 0, 1, \quad \eta = 0, 1, \quad \zeta = 1\]
is a lattice point in the octahedron $AA'BB'CC'$ but is not identical with any of the points \FR{3-64}{(64)}. From this it would again follow that $AA'BB'CC'$ is not a lattice octahedron. In the exceptional case $l = m = t$, on the other hand, the inequality \FR{3-63}{(63)} takes the form
\[\left|\xi - \frac{1}{2}\zeta\right| + \left|\eta - \frac{1}{2}\zeta\right| + \left|\frac{\zeta}{2t}\right| \leq 1;\]
then $\xi = 1$, $\eta = 1$, $\zeta = 2$ is again an integral solution, distinct from the solutions \FR{3-64}{(64)} unless $t = 1$, so that $l = 1$, $m = 1$, $n = 2$, in which last case the solutions \FR{3-64}{(64)} are the only integral solutions of the inequality \FR{3-63}{(63)}.

We arrive, then, at the result that the connection between the lattice in $\xi, \eta, \zeta$ and the lattice in $X, Y, Z$ belonging to the lattice octahedron $AA'BB'CC'$ (that is, to the fundamental tetrahedron $OABC$) must be given either by the equations
\FA{3-65}\[\xi = X, \quad \eta = Y, \quad \zeta = Z \tag{65}\]
or by the equations
\Pg{100}\FA{3-66}\[\xi = X + Z, \quad \eta = Y + Z, \quad \zeta = 2Z. \tag{66}\]
In the former case we will call the lattice octahedron a \emph{lattice octahedron of the first kind}, and in the other a lattice octahedron \emph{of the second kind}.

We see that in the case of a lattice octahedron of the first kind the lattice in $X, Y, Z$ coincides exactly with the lattice in $\xi, \eta, \zeta$; the vertices $A, B, C$ of the octahedron together with the origin $O$ then give us the complete original lattice in the usual way. But in the case of a lattice octahedron of the second kind, the lattice points $(\xi, \eta, \zeta)$ occur not only at the lattice points $(X, Y, Z)$ but also, by
\[X = \xi - \frac{\zeta}{2}, \quad Y = \eta - \frac{\zeta}{2}, \quad Z = \frac{\zeta}{2},\]
at all the points whose $X$, $Y$, $Z$ coordinates are all odd multiples of $\frac{1}{2}$. In that case the lattice $(X, Y, Z)$ belonging to the lattice octahedron does not give us the whole original lattice. To get the original lattice, we must add to the lattice in $X, Y, Z$ the lattice that arises from it by a translation taking the origin to the point $(X, Y, Z) = (\frac{1}{2}, \frac{1}{2}, \frac{1}{2})$, that is, to the center of the fundamental parallelepiped in $X, Y, Z$.

Let $x_1, y_1, z_1$; $x_2, y_2, z_2$; $x_3, y_3, z_3$ be the coordinates of three vertices, not lying in one plane with the origin, of a lattice octahedron given about the origin of the $x$, $y$, $z$ lattice as center. The volume of the octahedron is evidently four thirds of the absolute value of the determinant
\[\begin{vmatrix} x_1, & x_2, & x_3 \\ y_1, & y_2, & y_3 \\ z_1, & z_2, & z_3 \end{vmatrix}.\]
From the derivation above of the $X$, $Y$, $Z$ lattice from the $\xi$, $\eta$, $\zeta$ and $x$\nobreakdash-, $y$\nobreakdash-, $z$-lattices (cf. \FR{3-65}{(65)} or \FR{3-66}{(66)}), this absolute value is $1$ for a lattice octahedron of the first kind, and
\[\begin{vmatrix} 1, & 0, & 1 \\ 0, & 1, & 1 \\ 0, & 0, & 2 \end{vmatrix} = 2\]
for a lattice octahedron of the second kind. Moreover, in the latter case the three sums
\[x_1 + x_2 + x_3, \quad y_1 + y_2 + y_3, \quad z_1 + z_2 + z_3\]
are all even integers. These facts will often serve us in what follows as a criterion for telling which kind of lattice octahedron we have.

\Pg{101}We will have to distinguish the two kinds of lattice octahedra in treating analytically the problem of the densest packing of homologous bodies in space. We are now in a position to formulate this problem analytically, and that is what we turn to next.

\setcounter{footnote}{0}\PaperStart{43}{§ 17. Analytic formulation of the conditions for a densest lattice packing of congruent bodies in space}
\SecTitle{§~17.}{Analytic formulation of the conditions for a densest lattice packing of congruent bodies in space.}

As at the beginning of \Go{\Here-42}{§ 16}, let $A$, $A'$, $B$, $B'$, $C$, $C'$ be the vertices of a lattice octahedron contained in a given $M$-body $K$. Taking $OABC$ as the fundamental tetrahedron, we introduce coordinates $X$, $Y$, $Z$, so that in these coordinates
\[A = (1, 0, 0), \quad B = (0, 1, 0), \quad C = (0, 0, 1),\]
and refer the given $M$-body to these coordinates. By the remark at the end of \Go{\Here-38}{§ 12}, the region it occupies will then be determined by an inequality
\FA{3-67}\[F(X, Y, Z) \leq 1, \tag{67}\]
where $F(X, Y, Z)$ is a function of $X$, $Y$, $Z$ satisfying the functional equations
\FA{3-68}\[F(0, 0, 0) = 0, \quad F(tX, tY, tZ) = tF(X, Y, Z) \quad \text{for} \quad t > 0 \tag{68}\]
and
\FA{3-69}\[F(-X, -Y, -Z) = F(X, Y, Z), \tag{69}\]
as well as the functional inequality
\FA{3-70}\[F(X_1, Y_1, Z_1) + F(X_2, Y_2, Z_2) \geq F(X_1 + X_2, Y_1 + Y_2, Z_1 + Z_2). \tag{70}\]
At the same time, since $A$, $B$, $C$ lie on the boundary of $K$, we have
\FA{3-71}\[F(1, 0, 0) = 1, \quad F(0, 1, 0) = 1, \quad F(0, 0, 1) = 1. \tag{71}\]
Now the requirement that the interior of $K$ contain no lattice point other than the origin puts further restrictions on the function $F$. If the lattice octahedron with which we began is of the first kind, the inequality
\FA{3-72}\[F(l, m, n) \geq 1 \tag{72}\]
must hold for every integral system of values $(l, m, n)$ other than $(0, 0, 0)$. For a lattice octahedron of the second kind, the inequalities \FR{3-72}{(72)} must again hold, and in addition the inequality
\FA{3-73}\[F(l + \frac{1}{2}, m + \frac{1}{2}, n + \frac{1}{2}) \geq 1 \tag{73}\]
\Pg{102}must hold for \emph{every} integral system of values $(l, m, n)$. The three equations \FR{3-71}{(71)} and the infinitely many inequalities \FR{3-72}{(72)}, or \FR{3-72}{(72)} and \FR{3-73}{(73)}, exhaust the requirement that the body \FR{3-67}{(67)} be an $M$-body.

\emph{Now, given the equations \FR{3-71}{(71)}, the infinitely many inequalities \FR{3-72}{(72)}, or \FR{3-72}{(72)} and \FR{3-73}{(73)}, can be reduced to a certain finite number of them.}

\emph{For a lattice octahedron of the first kind, to begin with, the inequalities \FR{3-72}{(72)} \Example{53}reduce to the following:}
\FA{3-74}\[F(\pm 1, \pm 1, 0) \geq 1, \quad F(\pm 1, 0, \pm 1) \geq 1, \quad F(0, \pm 1, \pm 1) \geq 1, \tag{74}\]
\FA{3-75}\[F(\pm 1, \pm 1, \pm 1) \geq 1, \tag{75}\]
\FA{3-76}\[F(\pm 1, \pm 1, \pm 2) \geq 1, \quad F(\pm 1, \pm 2, \pm 1) \geq 1, \quad F(\pm 2, \pm 1, \pm 1) \geq 1; \tag{76}\]
\emph{if these hold along with the equations \FR{3-71}{(71)}, then inequality \FR{3-72}{(72)} holds for every integral system of values $(l, m, n)$ other than $(0, 0, 0)$.}

Indeed, suppose that despite the equations \FR{3-71}{(71)} and the inequalities \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)}, there were some lattice point $D$, $(X = l, Y = m, Z = n)$, distinct from those named in \FR{3-71}{(71)}, \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} and from the origin $O$, for which
\FA{3-77}\[F(l, m, n) < 1. \tag{77}\]
We can assume without essential restriction that
\[0 \leq l \leq m \leq n,\]
and then certainly $n \geq 2$ and $(l, m, n)$ differs from $(1, 1, 2)$. We now consider the octahedron $AA'BB'DD'$, where $D'$ is the point symmetric to $D$ with respect to $O$; the region it occupies is given (cf. \Go{\Here-42}{§ 16}) by the inequality
\FA{3-78}\[\left| X - \frac{l}{n} Z \right| + \left| Y - \frac{m}{n} Z \right| + \left| \frac{Z}{n} \right| \leq 1. \tag{78}\]
The same reasoning we used above with \FR{3-63}{(63)} shows that under our present assumptions about $l$, $m$, $n$, inequality \FR{3-78}{(78)} is always satisfied by at least one of the systems of values
\[(X, Y, Z) = (0, 0, 1), \; (0, 1, 1), \; (1, 1, 1), \; (1, 1, 2).\]
The lattice point given by that system of values, say $E = (X_0, Y_0, Z_0)$, therefore lies in the octahedron $AA'BB'DD'$ and certainly outside the plane $AA'BB'$, for in that plane we always have $Z = 0$. But since $D$, $D'$ are supposed, by our assumption \FR{3-77}{(77)}, to lie in the interior of the body $K$, it would clearly follow that $E$ too lies in the interior of $K$, so that
\[F(X_0, Y_0, Z_0) < 1.\]
\Pg{103}This would contradict one of the equations or inequalities \FR{3-71}{(71)}, \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} that we have assumed to hold. Our assumption is therefore inadmissible, and the assertion made on \Go{\Here-p-102}{p. 102} is correct.

Things are if anything even simpler when $AA'BB'CC'$ is a lattice octahedron of the second kind. \emph{Here, given the equations \FR{3-71}{(71)}, all the inequalities \FR{3-72}{(72)}, \FR{3-73}{(73)} can be reduced to just the following inequalities:}
\FA{3-79}\[F(\pm \frac{1}{2}, \pm \frac{1}{2}, \pm \frac{1}{2}) \geq 1, \tag{79}\]
\emph{or, what comes to the same thing:}
\FA{3-80}\[F(\pm 1, \pm 1, \pm 1) \geq 2. \tag{80}\]

In fact, these last inequalities \FR{3-80}{(80)} first give us the inequalities \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)}. Inequality \FR{3-75}{(75)} follows at once; next, by the general rule \FR{3-70}{(70)} and taking \FR{3-80}{(80)} and \FR{3-71}{(71)} into account, we get
\[F(1, 1, 0) \geq F(1, 1, 1) - F(0, 0, 1) \geq 1\]
and similarly the other inequalities in \FR{3-74}{(74)}, and then
\[F(1, 1, 2) \geq F(1, 1, 1) - F(0, 0, -1) \geq 1\]
and similarly the rest of \FR{3-76}{(76)}. Consequently, by what we showed in the first case, \FR{3-79}{(79)} together with \FR{3-71}{(71)} gives all the inequalities \FR{3-72}{(72)}.

As for the inequalities \FR{3-73}{(73)}, suppose that for some system of three values that are halves of odd integers,
\[\frac{1}{2}(2l + 1), \quad \frac{1}{2}(2m + 1), \quad \frac{1}{2}(2n + 1),\]
we had, even though \FR{3-71}{(71)} and \FR{3-79}{(79)} hold,
\FA{3-81}\[F(l + \frac{1}{2}, m + \frac{1}{2}, n + \frac{1}{2}) < 1. \tag{81}\]
We may assume without essential restriction that
\[0 < l + \frac{1}{2} \leq m + \frac{1}{2} \leq n + \frac{1}{2},\]
and then certainly
\[n + \frac{1}{2} \geq \frac{3}{2}.\]
Now if $D$ is the lattice point with $X = l + \frac{1}{2}$, $Y = m + \frac{1}{2}$, $Z = n + \frac{1}{2}$, and $D'$ is the point symmetric to it with respect to $O$, the octahedron $AA'BB'DD'$ is defined by the inequality
\[\left| X - \frac{2l + 1}{2n + 1} Z \right| + \left| Y - \frac{2m + 1}{2n + 1} Z \right| + \left| \frac{2Z}{2n + 1} \right| \leq 1.\]
Since this inequality is satisfied in particular by the system of values $(X, Y, Z) = (\frac{1}{2}, \frac{1}{2}, \frac{1}{2})$, the lattice point $(\frac{1}{2}, \frac{1}{2}, \frac{1}{2}) = E$ would lie in that octahedron, and certainly \Pg{104}not in the plane $AA'BB'$. On the other hand, since $D$, $D'$ are supposed by our assumption \FR{3-81}{(81)} to be in the interior of the body $K$, $E$ too would have to lie in the interior of $K$. But this would contradict one of the inequalities \FR{3-79}{(79)}. It follows that all the inequalities \FR{3-73}{(73)} really do follow from \FR{3-71}{(71)} and \FR{3-79}{(79)} as well. ---

Thus the problem of the densest lattice packing of bodies congruent to the body $K$ and arranged homologously in space takes the following analytic form:

\emph{From the surface of the convex body $K$ with center at $O$, given in a coordinate system $\xi$, $\eta$, $\zeta$ with $O$ as origin by an inequality}
\[\varphi(\xi, \eta, \zeta) \leq 1,\]
\emph{we pick out three points,}
\[(\xi, \eta, \zeta) = (\lambda, \mu, \nu), \quad (\lambda', \mu', \nu'), \quad (\lambda'', \mu'', \nu''),\]
\emph{that do not lie in a plane with the origin. We imagine deriving from them and from $O$ a lattice in $X$, $Y$, $Z$, so that it is related to the system of $\xi$, $\eta$, $\zeta$ by the transformation equations}
\[\begin{aligned} \xi &= \lambda X + \lambda' Y + \lambda'' Z, \\ \eta &= \mu X + \mu' Y + \mu'' Z, \\ \zeta &= \nu X + \nu' Y + \nu'' Z\end{aligned}\]
\emph{and we set}
\[\varphi(\xi, \eta, \zeta) = F(X, Y, Z).\]
\emph{Now, assuming that either the inequalities \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} or the inequalities \FR{3-79}{(79)} hold, we are to take in the first case the absolute value of the determinant}
\FA{3-82}\[\begin{vmatrix} \lambda, & \lambda', & \lambda'' \\ \mu, & \mu', & \mu'' \\ \nu, & \nu', & \nu'' \end{vmatrix}, \tag{82}\]
\emph{and in the second case half this absolute value, and make this function of the lattice a minimum by a suitable choice of the quantities $\lambda$, $\mu$, $\cdots$, $\nu''$.}

This opens the way to solving our problem for any given body $K$. For brevity, however, we will go further with the problem here only in the special case of a sphere, the simplest case there is for this purpose.\footnote{For a further treatment of the general problem, and in particular of the densest packing of octahedra, cf. \emph{Minkowski}, Dichteste gitterförmige Lagerung kongruenter Körper, Göttinger Nachrichten, Math.-phys. Kl. 1904, p. 311.\par Of the theorems proved in that paper, we will cite only the following here.\par An arbitrary given octahedron
\[|\xi| + |\eta| + |\zeta| \leq \frac{1}{2}\]
can take part in a densest lattice packing of octahedra in eight ways. Each of these packings is obtained from the starting octahedron by setting
\[-\xi + \eta + \zeta, \quad \xi - \eta + \zeta, \quad \xi + \eta - \zeta, \quad -\xi - \eta - \zeta\]
equal, in any order, to
\[X - \frac{2}{3}Y, \quad Y - \frac{2}{3}Z, \quad -\frac{2}{3}X + Z, \quad -\frac{1}{3}X - \frac{1}{3}Y - \frac{1}{3}Z\]
and fixing the number lattice in $X, Y, Z$ as the locus of the centers of the homologous octahedra.\par \Go{\Here-fig-63}{Fig. 63} shows how the octahedra are arranged with respect to one another in such a densest packing. It shows half the net of the octahedron, 4 faces spread out side by side in a plane, and indicates the overlaps with a center that these faces share with 7 adjoining octahedra. In these extreme cases the volume of the space occupied by the octahedra is to the volume of the whole of infinite space as $18 : 19$, and so the ratio $\frac{18}{19}$ is the greatest value that $M^3J/8$ can take for octahedra as gauge bodies. Finding this extremum lets us lower the upper bound $\sqrt[3]{6|\Delta|}$ in Theorem \Go{\Here-th-t-XVII}{XVII} (\Go{\Here-p-79}{p. 79}) to $\sqrt[3]{6 \cdot \frac{18}{19}|\Delta|}$. But this last bound is actually attained in those extreme cases, so in the statement of the theorem we must also put the sign $\leq$ in place of $<$.}
\Figs{\Fig{63}{A large equilateral triangle, divided by solid lines into four smaller triangles (half the net of the octahedron), with dashed lines as the boundaries of the overlaps and seven centers marked by small circles with the labels $0, 0, \frac{1}{2}$; $0, \frac{1}{2}, \frac{1}{2}$; $\frac{1}{2}, 0, \frac{1}{2}$; $\frac{1}{2}, \frac{1}{2}, \frac{1}{2}$; $0, \frac{1}{2}, 0$; $\frac{1}{2}, 0, 0$; $\frac{1}{2}, \frac{1}{2}, 0$.}}

\setcounter{footnote}{0}\PaperStart{44}{§ 18. Densest packing of spheres}
\SecTitle{\Pg{105}§~18.}{Densest packing of spheres.}

On the surface of a sphere $K$ with center $O$ we pick out any three points $A, B, C$ that do not lie in a plane with $O$, and introduce coordinates $X, Y, Z$ with $OABC$ as the fundamental tetrahedron. In these coordinates the region occupied by $K$ will then be given by an inequality
\FA{3-83}\[F^2(X, Y, Z) = X^2 + Y^2 + Z^2 + 2a'YZ + 2b'ZX + 2c'XY \leq 1. \tag{83}\]

Now for a sphere we can rule out from the start the case in which the lattice octahedron formed by the points $A, B, C$ and the points symmetric to them with respect to $O$ is of the second kind, in other \Pg{106}words, the case in which inequalities \FR{3-79}{(79)} hold. For here they would say
\FA{3-84}\[\frac{3 \pm 2a' \pm 2b' \pm 2c'}{4} \geq 1, \tag{84}\]
where each time the three signs are to be chosen so that their product is $+1$. Now we can choose two of these signs arbitrarily, so we can arrange the three signs so that of the expressions $\pm 2a'$, $\pm 2b'$, $\pm 2c'$, when they are arranged in nonincreasing order of absolute value, the first two appear with negative signs. For this choice of signs the expression on the left in \FR{3-84}{(84)} is certainly $\leq \frac{3}{4}$, contrary to one of the inequalities \FR{3-84}{(84)}.

Thus the lattice octahedron in question is necessarily of the first kind, and our task is to choose the points $A, B, C$, or, what comes to the same thing, to determine the coefficients $a', b', c'$ in \FR{3-83}{(83)}, so that the volume of the tetrahedron $OABC$ is a minimum while all the inequalities \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} hold.

We see first that if this volume is a minimum, some of the inequalities \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} must hold \emph{with the equality sign}. Indeed, as long as the finitely many inequalities \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} hold, all the infinitely many inequalities \FR{3-72}{(72)} remain in force. If, then, as $a', b', c'$ vary continuously, the system of inequalities \FR{3-72}{(72)} ceases at some point to hold in full, at least one of the inequalities \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} must cease to hold at the same time. Suppose now that the sign $>$ holds at first in all these last inequalities. We can then keep the points $A, B$ fixed and move the point $C$ continuously along a curve on the surface of the sphere $K$ toward the plane $OAB$, varying the lattice in $X, Y, Z$ accordingly all the while, so that it never ceases to be a lattice. In this way we make the volume of $OABC$ decrease continuously, and we can keep this up, preserving all the inequalities \FR{3-72}{(72)}, until at some point the equality sign holds in one of the inequalities \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)}, that is, until the lattice point $P$ on the left-hand side of that inequality comes onto the boundary of $K$. The process must come to this end before the volume of $OABC$ has shrunk to one forty-eighth\Sic{13} of the volume of $K$. Now the lattice point $P$ cannot belong to any of the inequalities \FR{3-76}{(76)}, for suppose, for example, \Pg{107}that
\[F(1, 1, 2) = 1.\]
Then the points $(-1, 0, 0)$, $(0, -1, 0)$, $(1, 1, 2)$, together with the points symmetric to them with respect to $O$, would form a lattice octahedron of the second kind contained in $K$, which is ruled out. So here the equality sign must in any case occur in one of the inequalities \FR{3-74}{(74)} or \FR{3-75}{(75)}.

Let us first set aside the case in which any of the inequalities \FR{3-75}{(75)} holds with the equality sign, either now or during the further variations we are still to make in the lattice. We then have to look for the point $P$ --- which certainly cannot lie in the plane $Z = 0$ either, since the variation we have just made in the whole $X$\nobreakdash-, $Y$\nobreakdash-, $Z$-lattice did not affect the two-dimensional lattice in that plane --- only among the points $(0, \pm 1, \pm 1)$, $(\pm 1, 0, \pm 1)$. Since we can take, in place of $P$, the point symmetric to it with respect to $O$, interchange the labels $X$ and $Y$ if necessary, and also replace $Y$ by $-Y$, we may take $P$ to be the point $(0, -1, 1)$. Then we have
\[F^2(0, -1, 1) = 1;\]
on the other hand,
\[F^2(0, -1, 1) = 2 - 2a';\]
so
\[2a' = 1.\]
At the same time we get
\[F^2(0, 1, 1) = 2 + 2a' = 3,\]
which shows that when $(0, -1, 1)$ lies on the surface of $K$, the point $(0, 1, 1)$ remains outside it.

If no lattice points other than $P$ and $P' = (0, 1, -1)$ have come onto the surface of $K$, then, to reduce the volume of $OABC$ still further, we move the chord $PC$, which is parallel and equal in length to $OB$, parallel to itself, so that it draws steadily nearer to the plane $OAB$ while its two endpoints stay on the surface of the sphere $K$. At the same time we vary the whole lattice accordingly, and go on until further lattice points occurring in \FR{3-74}{(74)}, \FR{3-75}{(75)}, \FR{3-76}{(76)} come onto the surface of $K$ (\Go{\Here-fig-64}{Fig. 64}). Now the lattice points in \FR{3-76}{(76)}, as well as the point $(0, 1, 1)$, have already been disposed of, and those in \FR{3-75}{(75)} have been set aside for the time being, so only the points $(\pm 1, 0, \pm 1)$ come into consideration. By replacing $X$ with $-X$ if necessary, we can assume that the points $Q = (1, 0, -1)$ and $Q' = (-1, 0, 1)$ have now come onto the surface of the sphere. \Pg{108}Then
\[F^2(1, 0, -1) = 1,\]
and it follows that
\[2b' = 1.\]
At the same time we have
\[F^2(1, 0, 1) = 2 + 2b' = 3,\]
so the point $(1, 0, 1)$ must remain outside the sphere.

There are now five pairs of lattice points on the surface of $K$. If there are no more there, we can reduce the volume of $OABC$ still further. We keep the plane $OAC$, and the points $A, C, Q$ on it, fixed, and now let the chord $P'B$, which is parallel to $OC$, approach this plane, with $B$ and $P'$ remaining on the surface of $K$ and the whole lattice varying accordingly at the same time, until more lattice points from \FR{3-74}{(74)} come onto the surface of $K$. For these only the points $(\pm 1, \pm 1, 0)$ are still in question. But the lattice point $(1, 1, 0)$ is ruled out, because with the points $P = (0, -1, 1)$ and $Q' = (-1, 0, 1)$ it forms three vertices of a lattice octahedron \Pg{109}of the second kind. So it must now be the lattice points $(-1, 1, 0) = R$, $(1, -1, 0) = R'$ that come onto the surface of $K$, and we have
\[F^2(-1, 1, 0) = 1,\]
hence
\[2c' = 1.\]
\Figs{\Fig{64}{A cuboctahedron with heavy solid and dashed edges, surrounded by the thinly drawn edges of a circumscribed polyhedron. From the center $O$ $(0,0,0)$ dash-dotted lines go to $A$, $B$, $C$; the vertices are $A$ $(1,0,0)$, $A'$ $(-1,0,0)$, $B$ $(0,1,0)$, $B'$ $(0,-1,0)$, $C$ $(0,0,1)$, $C'$ $(0,0,-1)$, $P$ $(0,-1,1)$, $P'$ $(0,1,-1)$, $Q$ $(1,0,-1)$, $Q'$ $(-1,0,1)$, $R$ $(-1,1,0)$, $R'$ $(1,-1,0)$. A thin dashed ellipse passes through the six vertices $B'$, $R'$, $A$, $B$, $R$, $A'$ at middle height.}}

We see, then, that in the densest packing of spheres, in the case we considered first, where all the inequalities \FR{3-75}{(75)} hold with the inequality sign, the equality sign must hold in three pairs, and no more, of the inequalities \FR{3-74}{(74)}. As the six pairs of lattice points that then lie on the surface of the sphere about the origin $O$, we can take just the points $A = (1, 0, 0)$, $B = (0, 1, 0)$, $C = (0, 0, 1)$, $P = (0, -1, 1)$, $Q = (1, 0, -1)$, $R = (-1, 1, 0)$ together with the points symmetric to them with respect to $O$.

In passing, by a principle mentioned in \Go{\Here-38}{§ 12} we can picture the system of these six pairs of lattice points by a vector tetrahedron (\Go{\Here-fig-65}{Fig. 65}).
\Figs{\Fig{65}{A tetrahedron, drawn as a triangle with an interior point that is joined to the three vertices; beside the six edges there are arrows with the labels $1,0,0$ (left side, downward), $0,1,0$ (right side, downward), $-1,1,0$ (base, to the right), $0,0,1$ (from the apex to the interior point), $1,0,-1$ (from the interior point to the left vertex) and $0,-1,1$ (from the right vertex to the interior point).}}

We still have to consider the case in which any of the lattice points $(\pm 1, \pm 1, \pm 1)$ come onto the surface of the sphere $K$. We see first that only one pair of such points can lie on the boundary of $K$. Suppose, for instance, that the points $(1, 1, 1) = T$, $(-1, -1, -1) = T'$ lie there --- which is no restriction, since we can suitably interchange the coordinate axes and the directions along them --- so that
\FA{3-85}\[F^2(1, 1, 1) = F^2(-1, -1, -1) = 1. \tag{85}\]
The other lattice points $(\pm 1, \pm 1, \pm 1)$, reached by extending each of the segments $TA$, $TB$, $TC$, $T'A'$, $T'B'$, $T'C'$ past its endpoint by its own length, must then remain outside $K$, and so all the inequalities in \FR{3-75}{(75)} other than \FR{3-85}{(85)} hold with the inequality sign. Further, each of the points $P$, $Q$, $R$ (and $P'$, $Q'$, $R'$) must remain outside $K$, since each determines a lattice octahedron of the second kind with $T$ and, respectively, $A'$, $B'$, $C'$.

If there are now no further lattice points on the surface of $K$ apart from $A$, $B$, $C$, $T$ and the points symmetric to them with respect to $O$, we \Pg{110}can proceed exactly as before: we first bring $CT$ as close as possible to $OAB$, and then, if necessary, $AT$ to $OBC$ (or $BT$ to $OAC$), varying the lattice accordingly as we go, so as to bring two more pairs of lattice points from \FR{3-74}{(74)} onto the surface of $K$. Since a permutation of $X$, $Y$, $Z$ makes no difference here, we may take them to be the points $(0, 1, 1)$, $(0, -1, -1)$, $(1, 1, 0)$, $(-1, -1, 0)$.

So we again get six pairs of lattice points on the surface of the sphere, and we can again picture the system of these points with a vector tetrahedron (\Go{\Here-fig-66}{Fig. 66}). Comparing \Go{\Here-fig-66}{Fig. 66} with \Go{\Here-fig-65}{Fig. 65} shows at once that the case we treated before differs only in an inessential way from the one we have just treated. Indeed, the unimodular substitution
\[X = Z', \quad Y = Y' - Z', \quad Z = X' - Y'\]
takes the six lattice points
\[(X', Y', Z') = (1, 1, 1), \; (1, 1, 0), \; (1, 0, 0), \; (0, -1, 0), \; (0, 1, 1), \; (0, 0, -1)\]
of the second case to the six lattice points
\[(X, Y, Z) = (1, 0, 0), \; (0, 1, 0), \; (0, 0, 1), \; (0, -1, 1), \; (1, 0, -1), \; (-1, 1, 0)\]
of the first, in that order.
\Figs{\Fig{66}{A tetrahedron, drawn as a triangle with an interior point that is joined to the three vertices; beside the six edges there are arrows with the labels $1,1,1$ (left side, downward), $1,1,0$ (right side, downward), $0,0,1$ (base, to the left), $1,0,0$ (from the apex to the interior point), $0,1,1$ (from the interior point to the left vertex) and $0,1,0$ (from the interior point to the right vertex).}}

So when it comes to the \emph{densest} lattice packing of equal spheres in space, there is essentially only \emph{one} particular packing to consider. And since, as we saw, every other packing can be brought into this one while the volume of the fundamental parallelepiped decreases continuously, this one packing that remains must indeed be the densest.

It takes this form: \emph{each sphere, at the 12 vertices of a \Example{41}cuboctahedron}\footnote{A body that arises as a cube and a regular octahedron penetrate each other in the way shown in \Go{\Here-fig-64}{Fig. 64}.} (\Go{\Here-fig-64}{Fig. 64}), \emph{touches neighboring spheres.} The spheres arrange themselves in layers, and in each layer the lines joining the centers of any two touching spheres give a plane network of congruent equilateral triangles. The layers rest on one another so that the spheres in each layer sink as deep as possible into the gaps in the two neighboring layers, and so that, in addition, \Pg{111}each layer is carried into its two neighbors by two opposite translations (\Go{\Here-fig-67}{Fig. 67}).

\AtKey{\Here-th-t-XX}XX. This fact gives us at once the \emph{value of the ratio, by volume, of the space occupied by spheres packed as densely as possible in a lattice to the whole of space. This ratio works out} (cf. \Go{\Here-45}{§ 19} below) \emph{to $\frac{\pi\sqrt{2}}{6}$.}
\Figs{\Fig{67}{Six outlines of spheres in solid lines, arranged in a triangle (one at the top, two below it, three at the bottom), and behind them further outlines of spheres, dashed for the most part, with the centers drawn as dots and joined by dash-dotted lines to form a net of triangles and tetrahedra; without letters or numbers.}}

What we have worked out in this section applies not only to the densest lattice packing of spheres but, with corresponding quite inessential modifications, also to the \emph{densest lattice packing of arbitrary ellipsoids congruent to one another and homologously oriented.} We need only take, in place of the sphere $K$, a general ellipsoid as the gauge body for the radial distances $F$, and we readily see that the whole argument still holds almost word for word.

\AtKey{\Here-th-t-XXp}XX$'$. So it is also true that \emph{the space filled by homologous ellipsoids in a densest lattice packing is to the whole of space, by volume, as $\frac{\pi\sqrt{2}}{6} : 1$.}

The picture the ellipsoids present comes from that of the spheres packed as densely as possible (\Go{\Here-fig-67}{Fig. 67}) by just such an affine transformation of space as takes the sphere $K$ into the given ellipsoid.

\setcounter{footnote}{0}\PaperStart{45}{§ 19. Arithmetic consequences}
\SecTitle{§~19.}{Arithmetic consequences.}

Let us now put the result we have found in arithmetic terms.

Let a positive definite ternary quadratic form
\FA{3-86}\[f(x, y, z) = ax^2 + by^2 + cz^2 + 2a'yz + 2b'zx + 2c'xy \tag{86}\]
with determinant
\[D = \begin{vmatrix} a, & c', & b' \\ c', & b, & a' \\ b', & a', & c \end{vmatrix}\]
be given. Then $a$, $ab - c'^2$, and $D$ are necessarily $> 0$, and these \Pg{112}facts also fully characterize $f$ as a positive form. We can always bring such a form, without leaving the domain of real numbers, into the shape
\FA{3-87}\[\begin{aligned} f(x, y, z) = {} & \left(\sqrt{a}x + \frac{c'}{\sqrt{a}}y + \frac{b'}{\sqrt{a}}z\right)^2 \\ & + \left(\sqrt{\frac{ab - c'^2}{a}}y + \frac{aa' - b'c'}{\sqrt{a}\sqrt{ab - c'^2}}z\right)^2 + \left(\sqrt{\frac{D}{ab - c'^2}}z\right)^2.\end{aligned} \tag{87}\]
Setting
\FA{3-88}\[\begin{array}{rlll} \xi = & \sqrt{a}x & + \frac{c'}{\sqrt{a}}y & + \frac{b'}{\sqrt{a}}z, \\ \eta = & & \sqrt{\frac{ab - c'^2}{a}}y & + \frac{aa' - b'c'}{\sqrt{a}\sqrt{ab - c'^2}}z, \\ \zeta = & & & \sqrt{\frac{D}{ab - c'^2}}z,\end{array} \tag{88}\]
we write this simply as
\[f(x, y, z) = \xi^2 + \eta^2 + \zeta^2\]
and at the same time interpret $\xi$, $\eta$, $\zeta$ as ordinary rectangular coordinates. In these coordinates we now consider the sphere with center at the origin given by the inequality
\[\xi^2 + \eta^2 + \zeta^2 \leq 1.\]
The volume of this sphere is $4\pi/3$ in the $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-coordinates, and so, in the $x$\nobreakdash-, $y$\nobreakdash-, $z$-coordinates related to them by the system of equations \FR{3-88}{(88)}, it is
\[J = \int\int\int dx\,dy\,dz = \frac{d(x, y, z)}{d(\xi, \eta, \zeta)} \int\int\int d\xi\,d\eta\,d\zeta = \frac{4\pi}{3\sqrt{D}}.\]
The corresponding $M$-sphere with respect to the lattice in $x$, $y$, $z$, given by the inequality
\[\xi^2 + \eta^2 + \zeta^2 \leq M^2,\]
therefore has, in the $x$\nobreakdash-, $y$\nobreakdash-, $z$-coordinates, the volume $M^3J = \frac{4\pi M^3}{3\sqrt{D}}$. So if we apply formula \FR{3-3}{(3)} to it and note at the same time that in this case only the inequality sign can hold in that formula, it follows that
\[M < \sqrt[3]{\frac{6}{\pi}\sqrt{D}}.\]

Since $M^2$ is at the same time the least value that $f(x, y, z)$ can take for integral values of the arguments that are not all zero, we have thus found in $\sqrt[3]{\frac{36}{\pi^2}D}$ an upper bound for this “minimum” of the form $f$. But the bound is not sharp: as the coefficients $a, b, \cdots, c'$ \Pg{113}vary arbitrarily while the form $f$ remains positive, the value of $\frac{M^2}{\sqrt[3]{D}}$ has a maximum below $\sqrt[3]{\frac{36}{\pi^2}}$. The results of the investigation in \Go{\Here-44}{§ 18} now let us determine this maximum of $\frac{M^2}{\sqrt[3]{D}}$. For, as equations \FR{3-88}{(88)} show, $\sqrt{D}$ is just the volume of the fundamental parallelepiped for the $x$\nobreakdash-, $y$\nobreakdash-, $z$-lattice, measured in the $\xi$\nobreakdash-, $\eta$\nobreakdash-, $\zeta$-coordinates. And in the \Go{\Here-44}{preceding section}, assuming $M = 1$, we found that as the lattice in $x, y, z$ varies, this volume reaches its minimum in particular when the $M$-sphere is represented in the $x$\nobreakdash-, $y$\nobreakdash-, $z$-coordinates by the equation
\[x^2 + y^2 + z^2 + yz + zx + xy = 1.\]
So the minimum of $D$ here is
\[\begin{vmatrix} 1, & \frac{1}{2}, & \frac{1}{2} \\ \frac{1}{2}, & 1, & \frac{1}{2} \\ \frac{1}{2}, & \frac{1}{2}, & 1 \end{vmatrix} = \frac{1}{2},\]
and the maximum of $\frac{M^2}{\sqrt[3]{D}}$ is therefore $\sqrt[3]{2}$. Consequently we always have
\[M^2 \leq \sqrt[3]{2D}.\]
This gives us the following theorem:

\AtKey{\Here-th-t-XXI}XXI. \emph{For every positive definite ternary quadratic form of determinant $D (> 0)$ we can choose integral values of the variables, not all zero, that make the value of the form $\leq \sqrt[3]{2D}$. We can even dispense with the equality sign, except when the form is arithmetically equivalent to the form}
\[\sqrt[3]{2D}(x^2 + y^2 + z^2 + yz + zx + xy).\]

\setcounter{footnote}{0}\PaperStart{46}{§ 20. Applications to the theory of equivalence of ternary quadratic forms}
\SecTitle{§~20.}{Applications to the theory of equivalence of ternary quadratic forms.}

From the facts we found in the two preceding sections about the densest lattice packing of ellipsoids, we can derive in a few strokes the whole theory of the arithmetic equivalence of positive ternary quadratic forms. Its main theorems were first given by Gauss\footnote{Gauss, Gött. gel. Anz. 1831 (reprinted in vol. II of the collected works).} and Seeber\footnote{Seeber, Untersuchungen über die Eigenschaften der pos. tern. qu. Formen, Freiburg i. Br. 1831\Sic{14}.}, and afterward \Pg{114}the theory was presented more simply by geometric reasoning, notably by Dirichlet\footnote{Dirichlet, Crelles Journ., vol. 40, p. 209 (also Werke, vol. II, p. 27).}, though it has still always been developed by rather roundabout routes.

Here we will prove only the following theorem of Gauss from this theory:\footnote{For a treatment of the complete theory by the geometry of numbers, cf. Minkowski, Dichteste gitterförmige Lagerung kongruenter Körper, Gött. Nachr., Math.-phys. Kl. 1904, p. 330. There we also find references to the relevant literature. --- The problem of the densest lattice packings of spheres can be carried over to spaces of arbitrarily many dimensions and in general holds a central place in the arithmetic theory of positive quadratic forms. On this, cf. Minkowski, Diskontinuitätsbereich für arithmetische Äquivalenz, Journ. f. Math., vol. 129, p. 220.}

\AtKey{\Here-th-t-XXII}XXII. \emph{For an arbitrary given positive definite ternary quadratic form}
\[f(x, y, z) = ax^2 + by^2 + cz^2 + 2a'yz + 2b'zx + 2c'xy\]
\emph{with determinant $D (> 0)$ we can always give an arithmetically equivalent form}
\[g(X, Y, Z) = AX^2 + BY^2 + CZ^2 + 2A'YZ + 2B'ZX + 2C'XY\]
\emph{for which}
\[ABC \leq 2D.\]

To prove this theorem, we interpret the variables $x, y, z$ of the given form $f$ as parallel coordinates in space. Then the inequality
\FA{3-89}\[f(x, y, z) \leq t^2, \tag{89}\]
with $t$ a parameter $> 0$, represents the region of an ellipsoid with center at the origin $O$ of the coordinates. We imagine taking $t$ so small at first that the ellipsoid \FR{3-89}{(89)} contains no lattice point in $x, y, z$ except $O$, and then dilate the ellipsoid by increasing $t$ until, say at $t = M_1$, a lattice point, $P_1 = (l_1, m_1, n_1)$, first comes onto its boundary. Next we dilate the new ellipsoid up to a parameter value $t = M_2 \geq M_1$ at which a lattice point $P_2 = (l_2, m_2, n_2)$ outside the line drawn through $O$ and $P_1$ first comes onto the boundary of the ellipsoid. Finally we dilate the ellipsoid we have just found up to a parameter value $t = M_3 \geq M_2$ at which a lattice point $P_3 = (l_3, m_3, n_3)$ outside the plane $OP_1P_2$ first comes onto the boundary of the ellipsoid. Next we imagine deriving a lattice \Pg{115}in $X, Y, Z$ from $OP_1P_2P_3$ as the fundamental tetrahedron, so that it is related to the lattice in $x, y, z$ by the transformation equations
\[\begin{aligned} x &= l_1X + l_2Y + l_3Z, \\ y &= m_1X + m_2Y + m_3Z, \\ z &= n_1X + n_2Y + n_3Z\end{aligned}\]
with determinant
\[\begin{vmatrix} l_1, & l_2, & l_3 \\ m_1, & m_2, & m_3 \\ n_1, & n_2, & n_3 \end{vmatrix} = E.\]
At the same time these transformation equations take the form $f(x, y, z)$ into a form
\FA{3-90}\[g(X, Y, Z) = AX^2 + BY^2 + CZ^2 + 2A'YZ + 2B'ZX + 2C'XY \tag{90}\]
with determinant $D^* = E^2D$, where
\[\begin{aligned} A &= g(1, 0, 0) = f(l_1, m_1, n_1) = M_1^2, \\ B &= g(0, 1, 0) = f(l_2, m_2, n_2) = M_2^2, \\ C &= g(0, 0, 1) = f(l_3, m_3, n_3) = M_3^2,\end{aligned}\]
and \emph{this last form is one whose existence Theorem} \Go{\Here-th-t-XXII}{XXII} \emph{asserts.}

To show this, we first put $g(X, Y, Z)$ into the form, as in \FR{3-87}{(87)},
\FA{3-91}\[\begin{aligned} g(X, Y, Z) = {} & \left(\sqrt{A}\,X + \frac{C'}{\sqrt{A}}\,Y + \frac{B'}{\sqrt{A}}\,Z\right)^2 \\ & + \left(\sqrt{\frac{AB - C'^2}{A}}\,Y + \frac{AA' - B'C'}{\sqrt{A}\sqrt{AB - C'^2}}\,Z\right)^2 + \left(\sqrt{\frac{D^*}{AB - C'^2}}\,Z\right)^2,\end{aligned} \tag{91}\]
or, if we denote the expressions in parentheses here in order simply by $\Xi, \Eta, \Zeta$,
\[g(X, Y, Z) = \Xi^2 + \Eta^2 + \Zeta^2.\]
We now consider, in the coordinate system $x, y, z$, the region given by the following inequality:
\FA{3-92}\[h(X, Y, Z) = \frac{\Xi^2}{A} + \frac{\Eta^2}{B} + \frac{\Zeta^2}{C} \leq 1, \tag{92}\]
where we imagine $X, Y, Z$ expressed in terms of $x, y, z$. This region is an ellipsoid with center at $O$ and the point $P_1$ on its boundary. Apart from $O$ it contains no other lattice point in $x, y, z$ in its interior, for the following reasons. First, for every lattice point $(x, y, z)$ on \Pg{116}the line through $O$ and $P_1$ other than $O$, and thus with $X \gtrless 0$, $Y = 0$, $Z = 0$, we clearly have
\[h(X, Y, Z) \geq 1.\]
Next, for every lattice point $(x, y, z)$ off that line but in the plane $OP_1P_2$, and thus with $Y \gtrless 0$, $Z = 0$, we have
\[g(X, Y, Z) \geq B,\]
and since $B \geq A$, here too we have
\[h(X, Y, Z) \geq 1.\]
Finally, for every lattice point $(x, y, z)$ outside the plane $OP_1P_2$, and thus with $Z \gtrless 0$, we have
\[g(X, Y, Z) \geq C,\]
and since $C \geq B \geq A$, here again we have
\[h(X, Y, Z) \geq 1.\]
Consequently, by Theorem \Go{\Here-th-t-XXp}{XX$'$} on the densest packing of ellipsoids, the volume $J$ of the ellipsoid \FR{3-92}{(92)}, measured in the $x$\nobreakdash-, $y$\nobreakdash-, $z$-coordinates, must satisfy the inequality
\FA{3-93}\[\frac{J}{8} \leq \frac{\pi\sqrt{2}}{6}. \tag{93}\]
Now
\[J = \left|\frac{d(x, y, z)}{d(\Xi, \Eta, \Zeta)}\right| \iiint d\Xi\, d\Eta\, d\Zeta,\]
where the triple integral is to be taken over the region \FR{3-92}{(92)} and so comes to $\frac{4\pi}{3}\sqrt{ABC}$; on the other hand,
\[\begin{gathered} \frac{d(x, y, z)}{d(\Xi, \Eta, \Zeta)} = \frac{\frac{d(x, y, z)}{d(X, Y, Z)}}{\frac{d(\Xi, \Eta, \Zeta)}{d(X, Y, Z)}}, \\ \frac{d(x, y, z)}{d(X, Y, Z)} = E, \quad \frac{d(\Xi, \Eta, \Zeta)}{d(X, Y, Z)} = E\sqrt{D}.\end{gathered}\]
Hence
\[J = \frac{4\pi}{3}\sqrt{\frac{ABC}{D}},\]
which, when substituted in \FR{3-93}{(93)}, leads to the following inequality for the coefficients $A, B, C$:
\FA{3-94}\[ABC \leq 2D, \tag{94}\]
just as required in Theorem \Go{\Here-th-t-XXII}{XXII}. Moreover, comparing the coefficients of $Y^2$ and $Z^2$ in \FR{3-90}{(90)} and \FR{3-91}{(91)}, we see that we must in any \Pg{117}case have
\[B \geq \frac{AB - C'^2}{A}, \quad C \geq \frac{D^*}{AB - C'^2},\]
and so
\[ABC \geq D^* = E^2 D.\]
This is compatible with \FR{3-94}{(94)} only if the integer $E$ is $\pm 1$. But that is equivalent to saying that the form $g(X, Y, Z)$ is arithmetically equivalent to $f(x, y, z)$, so $g(X, Y, Z)$ has the second property required in Theorem \Go{\Here-th-t-XXII}{XXII} and the theorem is now fully proved.

We may take the variables $\xi, \eta, \zeta$ that go with the form $f(x, y, z)$ by transformation \FR{3-88}{(88)} in \Go{\Here-45}{§ 19} as ordinary rectangular coordinates in space. Because of the constants in that transformation, the fundamental parallelepiped in $x, y, z$ is a completely general parallelepiped. But then $\sqrt{D}$ is the volume of this parallelepiped, and $\sqrt{A}$, $\sqrt{B}$, $\sqrt{C}$ are the lengths of $OP_1$, $OP_2$, $OP_3$ in the ordinary sense, so we can give Theorem \Go{\Here-th-t-XXII}{XXII} the following geometric guise:

\AtKey{\Here-th-t-XXIIp}XXII$'$. \emph{An arbitrary parallelepipedal number lattice in space can always be arranged by means of a fundamental parallelepiped in which the product of the lengths of the three edges is no greater than $\sqrt{2}$ times the volume of the fundamental parallelepiped.}

\KOpening{C4}{1}{\Pg{118}Chapter Four.}{On the theory of algebraic numbers.}{Chapter Four. On the theory of algebraic numbers}

Though the investigations of the preceding chapters may claim interest in their own right, their value is certainly increased by the fact that the theorems we found there allow a series of applications to the theory of algebraic numbers, quadratic forms, and periodic functions. We have already seen some applications to the theory of quadratic forms in connection with the general investigations; in what follows we will set out the applications to the theory of algebraic numbers in particular. We will arrive at several theorems that so far have not been proved at all except by means of the geometry of numbers.

To make things easier to picture, we will mostly confine ourselves to \emph{cubic} number fields; but the arguments we will use and the theorems we will reach can all be carried over to number fields of arbitrarily high degree. But first we must introduce the very notion of an algebraic number field in \emph{general}. Besides the most elementary facts of algebra, we will assume only the fundamental theorem of algebra on the existence of $n$ roots of an algebraic equation of degree $n$ and the fundamental theorem on symmetric functions of $n$ quantities. We need the latter theorem in the form that every symmetric polynomial in $n$ quantities with integral coefficients throughout can be built from the $n$ elementary symmetric functions of these quantities by addition, subtraction, and multiplication.

\setcounter{footnote}{0}\PaperStart{47}{§ 1. The notion of an integer}
\SecTitle{§~1.}{The notion of an integer.}

Every number that is a root of an algebraic equation with rational coefficients is called an \emph{algebraic number}. We can always assume the coefficients of the equation \Pg{119}are integral. An algebraic number that satisfies some equation with integral coefficients and leading coefficient 1 is called an \emph{\Example{25}algebraic integer}.

\AtKey{\Here-th-t-XXIII}XXIII. \emph{A rational number that is algebraically integral is always a rational integer.} For if a number $r/s$, with $r, s$ coprime rational integers and $s$ positive, satisfies, when substituted for $x$, an equation
\[x^l + a_1 x^{l-1} + a_2 x^{l-2} + \cdots + a_l = 0\]
with rational integer coefficients $a_1, a_2, \ldots, a_l$, then
\[\frac{r^l}{s} = - a_1 r^{l-1} - a_2 r^{l-2} s - \cdots - a_l s^{l-1};\]
so $r^l/s$ is a rational integer. Now if $p, q$ are two rational integers satisfying the equation $ps - qr = 1$ (see \Go{\Here-5}{Chap. I, § 3}), then dividing $(ps - 1)^l = (qr)^l$ by $s$ shows that $1/s$ is an integer, so necessarily $s = 1$.

From now on we will also call algebraic integers simply \emph{integers}.

\AtKey{\Here-th-t-XXIV}XXIV. \emph{The sum, difference, and product of two integers are also integers.} For let $\alpha_1, \alpha_2, \ldots, \alpha_m$ and $\beta_1, \beta_2, \ldots, \beta_n$ be the complete lists of roots of two equations with integral coefficients and leading coefficient 1 satisfied by the two given integers $\alpha_1$, $\beta_1$, respectively. Then the coefficients in the equation expanded in powers of $y$,
\[\prod\limits_{h}^{1,m} \prod\limits_{k}^{1,n} [y - (\alpha_h + \beta_k)] = 0,\]
are symmetric in the $\alpha_h$ on the one hand and in the $\beta_k$ on the other. Consequently, as two applications of the fundamental theorem on symmetric functions show, they are rational integers. The equation has leading coefficient $= 1$, so every root of this equation, in particular $\alpha_1 + \beta_1$, is an integer. We prove the theorem for the difference and for the product of two integers in the same way.

\AtKey{\Here-th-t-XXV}XXV. \emph{Every algebraic number always has some multiple (in the ordinary sense) that is an algebraic integer.} For if the number $\alpha$, put in place of $x$, satisfies the equation
\[a_0 x^l + a_1 x^{l-1} + \cdots + a_l = 0\]
with rational integers $a_0, a_1, \ldots, a_l$, then $a_0 \alpha$ is a root $y$ of the equation
\[y^l + a_1 y^{l-1} + a_2 a_0 y^{l-2} + \cdots + a_l a_0^{l-1} = 0,\]
\Pg{120}which comes from the previous equation by multiplying it by $a_0^{l-1}$ and substituting $y$ for $a_0 x$. Consequently $a_0 \alpha$ is an algebraic integer.

Suppose a \Example{26}polynomial $F(x)$ has rational integers for all its coefficients, so that we call it simply an \emph{integral polynomial}, and suppose further that it has 1 as its leading coefficient and factors into two polynomials in $x$ with rational coefficients, or in short into two \emph{rational polynomial} factors:
\[F(x) = f(x) g(x),\]
where we may assume that the leading coefficients of $f(x)$ and $g(x)$ are both 1. Since all the zeros of $F(x)$ (that is, the roots of $F(x) = 0$) are integers, so are all the coefficients in $f(x)$ and $g(x)$, since each is built from certain zeros of $F(x)$ by addition and multiplication alone. Now since these same coefficients are also to be rational numbers, they are therefore, by \Go{\Here-th-t-XXIII}{XXIII}, rational integers.

\AtKey{\Here-th-t-XXVI}XXVI. \emph{Thus if an integral polynomial with leading coefficient 1 factors as a product of rational polynomials, then once their leading coefficients have been made $= 1$, their coefficients must also be rational integers throughout.}

By an \emph{\Example{37}irreducible polynomial} or \emph{irreducible equation} without qualification, we will mean here a polynomial $f(x)$ or an equation $f(x) = 0$ that is irreducible \emph{in the domain of rational numbers}, that is, one in which $f(x)$ has rational coefficients and cannot be factored into two rational polynomial factors of degrees $\geq 1$.

\AtKey{\Here-th-t-XXVII}XXVII. \emph{For every algebraic number $\alpha$ there is a unique irreducible equation with leading coefficient 1 that $\alpha$ satisfies.} For let $F(x) = 0$ be any equation with rational integer coefficients and leading coefficient 1 satisfied by the number $\alpha$, which we assume at first to be an \emph{integer}, and let $n$ be the degree of $F(x)$. To show first of all that there is an irreducible equation for $\alpha$, we start with the general factorization
\[F(x) = f(x) g(x),\]
where $f(x)$, $g(x)$ are to be polynomials of the same kind as $F(x)$, $\alpha$ is to be among the roots of $f(x) = 0$, and the possibility $f(x) = F(x)$, $g(x) = 1$ is expressly allowed. It is easy to infer from the coefficients of $F(x)$ an upper bound for the absolute values of all the zeros of $F(x)$. \Pg{121}And because the coefficients of $f(x)$ in the factorization just set up are elementary symmetric functions of certain of the zeros of $F(x)$, we get upper bounds for the absolute values of the coefficients of $f(x)$ as well. Now since these last coefficients are to be rational integers, we can specify in advance a finite number of integral polynomials of degrees $\leq n$ and leading coefficient 1, among which every $f(x)$ that comes into consideration here must occur. Among all these polynomials we now look for one of the lowest possible degree that divides $F(x)$ and has $\alpha$ as a zero. By the way it was chosen, this polynomial is necessarily irreducible. But there cannot be a different irreducible polynomial with leading coefficient 1 having $\alpha$ as a zero, for otherwise the two polynomials in question would have a greatest common divisor of at least degree one. It could be found by rational operations and so would have rational coefficients, and would therefore be a divisor of $F(x)$ having $\alpha$ as a zero and of still lower degree than is possible here.

The theorem, proved in this way for integers $\alpha$, can now be extended to arbitrary algebraic numbers by means of Theorem \Go{\Here-th-t-XXV}{XXV}.

\setcounter{footnote}{0}\PaperStart{48}{§ 2. The cubic field}
\SecTitle{§~2.}{The \Example{40}cubic field.}

Let the algebraic number $\theta$ be specified as a particular root of an irreducible cubic equation
\FA{4-1}\[f(t) = t^3 + at^2 + bt + c = 0. \tag{1}\]
The totality of the numbers that can be represented as rational functions of $\theta$ with rational coefficients forms the \emph{field} or \emph{\Example{52}domain of rationality of $\theta$}. We denote it by $K(\theta)$. Thus every number $\omega$ of this field has the form $g(\theta)/h(\theta)$, where $g(\theta)$, $h(\theta)$ are rational polynomials in the argument and $h(\theta) \neq 0$. Because $f(t)$ is assumed irreducible and $h(\theta) \neq 0$, the polynomials $f(t)$ and $h(t)$ can have no polynomial in $t$ of degree $\geq 1$ as a common divisor. So by a familiar theorem we can find two further rational polynomials $F(t)$, $H(t)$ for which, identically in $t$,
\[F(t)f(t) + H(t)h(t) = 1.\]
It then follows for $t = \theta$ \Pg{122}that
\[\frac{1}{h(\theta)} = H(\theta),\]
which, substituted in
\[\omega = \frac{g(\theta)}{h(\theta)},\]
gives
\[\omega = g(\theta)H(\theta).\]
Further, every polynomial in $\theta$ can be reduced by the equation
\[\theta^3 = -a\theta^2 - b\theta - c\]
to a polynomial of degree less than three. It follows that every number $\omega$ in $K(\theta)$ can be represented in the form
\FA{4-2}\[\omega = p + q\theta + r\theta^2, \tag{2}\]
where $p$, $q$, $r$ are rational numbers. \emph{This representation is unique;} for if at the same time
\[\omega = p^* + q^*\theta + r^*\theta^2,\]
with $p^*$, $q^*$, $r^*$ also rational, it would follow that
\[p - p^* + (q - q^*)\theta + (r - r^*)\theta^2 = 0,\]
and by the irreducibility of \FR{4-1}{(1)} this can hold only if $p^* = p$, $q^* = q$, $r^* = r$. Conversely, it is clear that every quantity \FR{4-2}{(2)} with rational $p$, $q$, $r$ belongs to the field $K(\theta)$. \emph{Thus the field $K(\theta)$ consists of all quantities of the form $p + q\theta + r\theta^2$, where $p$, $q$, $r$ are arbitrary rational numbers.} ---

If $\theta$, $\theta'$, $\theta''$ are the three roots of \FR{4-1}{(1)}, which are certainly distinct by the irreducibility of \FR{4-1}{(1)}, we call the three numbers
\[\omega = p + q\theta + r\theta^2, \quad \omega' = p + q\theta' + r\theta'^2, \quad \omega'' = p + q\theta'' + r\theta''^2\]
\emph{conjugate} to one another.

By the irreducibility of $f(t)$, every equation with rational coefficients that $\theta$ satisfies will also be satisfied by $\theta'$ and $\theta''$. Now if $\omega$ is represented as a rational function of $\theta$ in some way other than \FR{4-2}{(2)}, $\omega = p + q\theta + r\theta^2 = \frac{g(\theta)}{h(\theta)}$, this gives an equation with rational coefficients for $\theta$, and in it we may replace $\theta$ by $\theta'$ and by $\theta''$. It follows that we will then always have
\[\frac{g(\theta')}{h(\theta')} = \omega', \quad \frac{g(\theta'')}{h(\theta'')} = \omega''.\]
And if we come across an equation with rational coefficients for $\omega$, then $\omega'$ and $\omega''$ satisfy the same equation too. If $\omega$ itself \Pg{123}is rational, then by the uniqueness of the representation \FR{4-2}{(2)} we must have $\omega = p$, $q = 0$, $r = 0$, and in the particular case $\omega = 0$ we must also have $p = 0$. Thus three conjugate numbers are either all $= 0$ or all $\neq 0$, and more generally, if any one of them is rational, they are all equal to one another.

It follows at once from the definition of an algebraic integer that if a number $\omega$ is integral, its conjugates $\omega'$, $\omega''$ are integral as well.

The product of the three conjugate numbers $\omega$, $\omega'$, $\omega''$ is called the \emph{norm} of $\omega$, in symbols $\operatorname{Nm} \omega$. \emph{It is}, as a symmetric function of $\theta$, $\theta'$, $\theta''$, \emph{a rational number; if $\omega$ is an integer $\neq 0$, then $\operatorname{Nm} \omega$ must be a rational integer $\neq 0$, and in particular must have absolute value $\geq 1$.} ---

From any multiple of $\theta$, from $2\theta, 3\theta, \ldots$, we evidently get the same field as from $\theta$. Now since by \Go{\Here-th-t-XXV}{XXV} we can find such a multiple of $\theta$ that is an integer, we may assume without essential restriction that $\theta$ itself is an integer, so that $a$, $b$, $c$ in \FR{4-1}{(1)} are rational integers. It is clear that under this assumption \FR{4-2}{(2)}, with rational integers $p$, $q$, $r$, gives only \emph{integers} $\omega$ of the field. The only question is whether there are other integers in $K(\theta)$ that come from the form \FR{4-2}{(2)} with \emph{fractional} rational values of $p$, $q$, $r$.

To answer this question, we use a \emph{geometric picture for the numbers in $K(\theta)$}. We associate these numbers with points in space by taking a spatial system of parallel coordinates $X$, $Y$, $Z$ and assigning to each point $(X, Y, Z)$ the quantity $X + Y\theta + Z\theta^2$. Then to every point with rational coordinates $X$, $Y$, $Z$ there corresponds a number in $K(\theta)$, and conversely. It is clear that every \emph{lattice point} in $X$, $Y$, $Z$ then corresponds to an \emph{integer} in $K(\theta)$; but we cannot assert the converse, and in general it will not hold. In any case it is clear that if a point $(X, Y, Z)$ corresponds to an integer in $K(\theta)$, then every point homologous to $(X, Y, Z)$ with respect to our lattice, that is (cf. \Go{\Here-p-84}{p. 84}), every point whose coordinates differ from the corresponding $X$, $Y$, $Z$ by rational integers, will likewise represent an integer in $K(\theta)$. So for now we can confine ourselves to those integers in $K(\theta)$ whose corresponding points $(X, Y, Z)$ lie in the fundamental parallelepiped of our lattice defined by
\FA{4-3}\[0 \leq X < 1, \quad 0 \leq Y < 1, \quad 0 \leq Z < 1. \tag{3}\]
All the other integers in $K(\theta)$ then come from the points homologous to these, and only from these.

\Pg{124}To begin with, it is easy to see that there can be only finitely many points $(X, Y, Z)$ in the fundamental parallelepiped \FR{4-3}{(3)} that correspond to integers $\omega = X + Y\theta + Z\theta^2$. For if, for an integer $\omega$ represented in this way, we form the equation
\FA{4-4}\[\Phi(t) = (t - \omega)(t - \omega')(t - \omega'') = 0, \tag{4}\]
its coefficients are quantities that, as symmetric functions of $\theta$, $\theta'$, $\theta''$, are rational numbers. Furthermore, when $X$, $Y$, $Z$ belong to the region \FR{4-3}{(3)}, we can use \FR{4-3}{(3)} itself and an upper bound for the absolute values of $\theta$, $\theta'$, $\theta''$ to give quite definite upper bounds for the absolute values of the coefficients in $\Phi(t)$. Now since these coefficients, as rational numbers that are also algebraic integers, must be rational integers, there can be only finitely many such equations \FR{4-4}{(4)} corresponding to integers $\omega$ and at the same time to points $(X, Y, Z)$ in the region \FR{4-3}{(3)}. Conversely, it follows that there can be only finitely many such integers $\omega$ for which $X$, $Y$, $Z$ are all $\geq 0$ and $< 1$.

We can now adapt the system of all the points $(X, Y, Z)$ corresponding to the integers in $K(\theta)$ with respect to the lattice in $X$, $Y$, $Z$, exactly by the method set out in \Go{\Here-40}{Chap. III, § 14}. We find that \emph{the integers in $K(\theta)$ taken together again have as their geometric picture a system of points that can be arranged in a parallelepipedal pattern, and hence a number lattice, or, as we will say in such cases, they form a “module.”} Indeed, as is now clear, among all the points that correspond to integers in $K(\theta)$ we can first find on the positive $X$-axis a point $\Alpha$ nearest to the origin $O$; next, off the $X$-axis in the half-plane $Y > 0$ of the $XY$-plane, we can choose a point $\Beta$ as near as possible to the $X$-axis; and finally, outside the $XY$-plane in the half-space $Z > 0$, we can find a point $\Gamma$ as near as possible to the $XY$-plane. If we now derive coordinates $x$, $y$, $z$ from the tetrahedron $O\Alpha\Beta\Gamma$ in the usual way, by taking the vector relation for an arbitrary point $S$ of space to be
\[OS = x \cdot O\Alpha + y \cdot O\Beta + z \cdot O\Gamma,\]
and if on the other hand we denote by $\omega_1$, $\omega_2$, $\omega_3$ the integers in $K(\theta)$ corresponding in the prescribed sense to the points $\Alpha$, $\Beta$, $\Gamma$, respectively, then every lattice point in $x$, $y$, $z$ clearly represents an \emph{integer}, \Pg{125}namely
\FA{4-5}\[\omega = x\omega_1 + y\omega_2 + z\omega_3. \tag{5}\]
Conversely, too, \emph{every} integer in $K(\theta)$ then corresponds to a \emph{lattice point} in $x$, $y$, $z$. For if any such number corresponded to a point whose coordinates $x$, $y$, $z$ were not all integral, a suitable translation would carry it to a point in the fundamental parallelepiped $O\Alpha\Beta\Gamma$ of the $x$\nobreakdash-, $y$\nobreakdash-, $z$-lattice, so that $0 \leq x < 1$, $0 \leq y < 1$, $0 \leq z < 1$. That point would correspond to an integer and would not coincide with the point $O$, contrary to the way we chose the points $\Alpha$, $\Beta$, $\Gamma$.

\AtKey{\Here-th-t-XXVIII}XXVIII. We have thus established that \emph{in a cubic field we can always find three integers $\omega_1$, $\omega_2$, $\omega_3$ (and clearly in infinitely many ways) by means of which every integer of the field is uniquely represented in the form \FR{4-5}{(5)} with rational integers $x$, $y$, $z$.} Three numbers in a cubic field with this property are called a \emph{\Example{4}basis} in the field.

If $\omega_1'$, $\omega_1''$; $\omega_2'$, $\omega_2''$; $\omega_3'$, $\omega_3''$ are the conjugates of $\omega_1$, $\omega_2$, $\omega_3$, respectively, it is clear that $\omega_1'$, $\omega_2'$, $\omega_3'$ also form a basis in the field $K(\theta')$, and likewise $\omega_1''$, $\omega_2''$, $\omega_3''$ form a basis in the field $K(\theta'')$.

A consideration like the one above can be carried out for a field of arbitrarily high degree. In general, then, we find

\AtKey{\Here-th-t-XXVIIIp}XXVIII$'$. \emph{that in a field of degree $n$, that is, in a domain of rationality arising from a root of an irreducible equation of degree $n$, we can give a basis of $n$ integers such that every integer of the field can be written as a homogeneous linear combination of these $n$ numbers with rational integer coefficients, and in one and only one way.}

\setcounter{footnote}{0}\PaperStart{49}{§ 3. The discriminant of the field}
\SecTitle{§~3.}{The \Example{16}discriminant of the field.}

We now look for a simple criterion to tell when three arbitrary given nonzero integers $\omega_1$, $\omega_2$, $\omega_3$ of a cubic field $K(\theta)$ form a basis in it. For this to be so, first of all the three points in the coordinate system $X$, $Y$, $Z$ (cf. \Go{\Here-48}{§ 2}) that correspond respectively to the three numbers $\omega_1$, $\omega_2$, $\omega_3$, with coordinates, say, $p_1$, $q_1$, $r_1$; $p_2$, $q_2$, $r_2$; $p_3$, $q_3$, $r_3$, must not lie in a plane with the origin. So we must have
\FA{4-6}\[\begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix} \neq 0. \tag{6}\]
\Pg{126}Now if we pass from the numbers
\[\begin{aligned} \omega_1 &= p_1 + q_1\theta + r_1\theta^2, \\ \omega_2 &= p_2 + q_2\theta + r_2\theta^2, \\ \omega_3 &= p_3 + q_3\theta + r_3\theta^2\end{aligned}\]
to their respective conjugates, namely
\[\begin{aligned} \omega_1' &= p_1 + q_1\theta' + r_1\theta'^2, & \omega_1'' &= p_1 + q_1\theta'' + r_1\theta''^2, \\ \omega_2' &= p_2 + q_2\theta' + r_2\theta'^2, & \omega_2'' &= p_2 + q_2\theta'' + r_2\theta''^2, \\ \omega_3' &= p_3 + q_3\theta' + r_3\theta'^2, & \omega_3'' &= p_3 + q_3\theta'' + r_3\theta''^2,\end{aligned}\]
and form the determinant
\[\Delta(\omega_1, \omega_2, \omega_3) = \begin{vmatrix} \omega_1, & \omega_2, & \omega_3 \\ \omega_1', & \omega_2', & \omega_3' \\ \omega_1'', & \omega_2'', & \omega_3'' \end{vmatrix} = \begin{vmatrix} 1, & \theta, & \theta^2 \\ 1, & \theta', & \theta'^2 \\ 1, & \theta'', & \theta''^2 \end{vmatrix} \cdot \begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix},\]
then as soon as condition \FR{4-6}{(6)} holds,
\[\begin{vmatrix} 1, & \theta, & \theta^2 \\ 1, & \theta', & \theta'^2 \\ 1, & \theta'', & \theta''^2 \end{vmatrix} = -(\theta - \theta')(\theta - \theta'')(\theta' - \theta'') \neq 0\]
shows that
\FA{4-7}\[\Delta(\omega_1, \omega_2, \omega_3) \neq 0; \tag{7}\]
conversely, \FR{4-7}{(7)} necessarily implies inequality \FR{4-6}{(6)}. Instead of the determinant $\Delta$ we will now consider its square,
\[\Delta^2(\omega_1, \omega_2, \omega_3) = D(\omega_1, \omega_2, \omega_3),\]
which, as an algebraic integer and at the same time a symmetric function of $\theta$, $\theta'$, $\theta''$, is a \emph{rational integer}. This number is to be called the \emph{discriminant of the numbers} $\omega_1$, $\omega_2$, $\omega_3$. Thus we find that the first condition for $\omega_1$, $\omega_2$, $\omega_3$ to form a basis, equivalent to inequality \FR{4-6}{(6)}, is that the \emph{discriminant of these three numbers be $\neq 0$.}

Three numbers in $K(\theta)$ with this last property are called \emph{independent of one another}.

The discriminant of a \emph{basis} has one more essential property that sets it apart among the discriminants of all triples of independent integers. For suppose the integers $\omega_1$, $\omega_2$, $\omega_3$ form a basis in $K(\theta)$ and $\Omega_1$, $\Omega_2$, $\Omega_3$ are any three independent integers in $K(\theta)$. Then the latter can be expressed in terms of the former \Pg{127}in the form
\[\begin{aligned} \Omega_1 &= A_1\omega_1 + B_1\omega_2 + C_1\omega_3, \\ \Omega_2 &= A_2\omega_1 + B_2\omega_2 + C_2\omega_3, \\ \Omega_3 &= A_3\omega_1 + B_3\omega_2 + C_3\omega_3,\end{aligned}\]
where $A_1$, $B_1$, $\ldots$, $C_3$ are rational integers. At the same time these three linear relations carry over to the values $\omega_1'$, $\ldots$ $\Omega_3'$ and $\omega_1''$, $\ldots$ $\Omega_3''$ respectively conjugate to $\omega_1$, $\ldots$, $\Omega_3$. From the whole system of nine linear equations it then follows that
\[D(\Omega_1, \Omega_2, \Omega_3) = D(\omega_1, \omega_2, \omega_3) \cdot \begin{vmatrix} A_1, & A_2, & A_3 \\ B_1, & B_2, & B_3 \\ C_1, & C_2, & C_3 \end{vmatrix}^2.\]
The determinant at the end of this equation is a rational integer and is nonzero, since the left-hand side is to come out $\neq 0$. If this number is $= \pm 1$, then $\omega_1$, $\omega_2$, $\omega_3$, and hence all the integers in $K(\theta)$, can also be written as homogeneous linear combinations of $\Omega_1$, $\Omega_2$, $\Omega_3$ with coefficients that are rational integers, so $\Omega_1$, $\Omega_2$, $\Omega_3$ also form a basis in $K(\theta)$. But if the determinant in question is $> 1$ in absolute value, the coefficients of the linear representation of $\omega_1$, $\omega_2$, $\omega_3$ by $\Omega_1$, $\Omega_2$, $\Omega_3$ cannot all be integral, so in this case $\Omega_1$, $\Omega_2$, $\Omega_3$ do not form a basis.

\AtKey{\Here-th-t-XXIX}XXIX. It follows at once that \emph{all bases of a cubic field have one and the same discriminant, which has the least absolute value among all discriminants of triples of independent integers of the field and at the same time is a common divisor of all such discriminants.} It is called simply the \emph{discriminant of the field}.

An entirely analogous theorem can be proved for every algebraic number field, of arbitrarily high degree.

From now on, to represent numbers in a cubic field $K(\theta)$, we will use only the form
\[\omega = x\omega_1 + y\omega_2 + z\omega_3\]
given by a basis, and we will therefore call such a form a \emph{\Example{6}basis form for $K(\theta)$}.

\setcounter{footnote}{0}\PaperStart{50}{§ 4. A property of the discriminants of number fields}
\SecTitle{§~4.}{A property of the discriminants of number fields.}

The following important theorem holds:

\AtKey{\Here-th-t-XXX}XXX. \emph{The discriminant of an algebraic number field, except for the field of rational numbers, is always divisible by at least one prime.}

\Pg{128}To prove this theorem for a cubic field $K(\theta)$, we distinguish the case in which the three conjugate fields $K(\theta)$, $K(\theta')$, $K(\theta'')$ are all real from that in which two of them, say $K(\theta)$ and $K(\theta')$, are complex conjugates and the third, $K(\theta'')$, is real. In other words, we distinguish whether the discriminant $D$ of $K(\theta)$ is positive or negative.

In the first case we use the bases $\omega_1$, $\omega_2$, $\omega_3$; $\omega_1'$, $\omega_2'$, $\omega_3'$; $\omega_1''$, $\omega_2''$, $\omega_3''$ in the three conjugate fields $K(\theta)$, $K(\theta')$, $K(\theta'')$ to form the three linear forms
\FA{4-8}\[\begin{aligned} \xi &= x\omega_1 + y\omega_2 + z\omega_3, \\ \eta &= x\omega_1' + y\omega_2' + z\omega_3', \\ \zeta &= x\omega_1'' + y\omega_2'' + z\omega_3'',\end{aligned} \tag{8}\]
whose determinant is $\pm\sqrt{D}$, and apply Theorem \Go{\Here-th-t-IV}{IV} from the first chapter to them, with the sharpening we gave it in \Go{\Here-36}{§ 10} of that chapter. It gives rational integers $x$, $y$, $z$, not all zero, for which
\FA{4-9}\[|\xi| < \sqrt[6]{D}, \quad |\eta| < \sqrt[6]{D}, \quad |\zeta| \leq \sqrt[6]{D}. \tag{9}\]
At the same time none of these three absolute values is zero, for by the uniqueness of the representation, zero can be represented by a basis with rational coefficients $x$, $y$, $z$ only if all these coefficients are zero, which is ruled out here. So in $K(\theta)$ there is an integer $\xi$ with the property that
\FA{4-10}\[0 < |\operatorname{Nm} \xi| = |\xi\eta\zeta| < \sqrt{D}. \tag{10}\]
Now since the norm of a nonzero integer is a rational integer $\neq 0$ (cf. \Go{\Here-p-123}{p. 123}), we must have
\[|\xi\eta\zeta| \geq 1,\]
so it follows from \FR{4-10}{(10)} that
\[D > 1.\]
Thus $D$ must have at least one prime factor.

In the second case, $D < 0$, we split the forms $\xi$, $\eta$ into their real and imaginary parts, as follows:
\FA{4-11}\[\xi = \frac{\varphi + i\psi}{\sqrt{2}}, \quad \eta = \frac{\varphi - i\psi}{\sqrt{2}}. \tag{11}\]
The three real forms $\varphi$, $\psi$, $\zeta$ then have the same determinant in absolute value as the forms $\xi$, $\eta$, $\zeta$ (cf. \Go{\Here-34}{Chap. III, § 8}). Applying the same theorem as before, we see that there must be three rational integers $x$, $y$, $z$, not all zero, for \Pg{129}which
\FA{4-12}\[|\varphi| < \sqrt[6]{-D}, \quad |\psi| < \sqrt[6]{-D}, \quad |\zeta| \leq \sqrt[6]{-D}. \tag{12}\]
Now
\[|\xi\eta\zeta| = \frac{\varphi^2 + \psi^2}{2} |\zeta|,\]
and $\xi$, $\eta$, $\zeta$ must all be nonzero for these very values of $x$, $y$, $z$. So for these three values the inequality
\[0 < |\operatorname{Nm} \xi| = |\xi\eta\zeta| < \sqrt{-D}\]
holds, and since at the same time
\[1 \leq |\operatorname{Nm} \xi|,\]
it follows that
\[1 < -D,\]
as we wanted to show.

By using suitable theorems from among those we reached in \Go{\Here-35}{Chap. III, §§ 9}, \Go{\Here-36}{10} by considering the octahedron and the double cone, we can give lower bounds for the absolute values of the discriminants of cubic fields that are higher than the bound 1, which is never attained. In the first of the two cases ($D > 0$), we can apply Theorem \Go{\Here-th-t-XVIIp}{XVII$'$} to the forms $\xi$, $\eta$, $\zeta$. It gives rational integers $x$, $y$, $z$, not all zero, for which
\[1 \leq |\xi\eta\zeta| < \frac{2}{9} \sqrt{D}.\]
It follows that
\[D > \frac{81}{4},\]
so
\FA{4-13}\[D \geq 21. \tag{13}\]
In the second case ($D < 0$), Theorem \Go{\Here-th-t-XVIIIp}{XVIII$'$} gives rational integers $x$, $y$, $z$, not all zero, for which
\[1 \leq |\xi\eta\zeta| < \frac{8\sqrt{-D}}{9\pi}.\]
Thus in the second case
\[-D > \frac{81\pi^2}{64},\]
so
\FA{4-14}\[-D \geq 13.\footnotemark{} \tag{14}\postdisplaypenalty10000 \]\footnotetext{In fact, the positive and negative discriminants of a cubic field closest to zero are not 21 and $-13$, but 49 and $-23$, respectively.}

The argument we have given here can also be applied \Pg{130}to fields of arbitrarily high degree. In general, then, we find that

\AtKey{\Here-th-t-XXXI}XXXI. \emph{for a field of degree $n$ whose generating irreducible equation of degree $n$ has $2s$ imaginary roots and $n - 2s$ real roots, we have}
\FA{4-15}\[\begin{aligned} |D| &> \left[\left(\frac{\pi}{4}\right)^s \frac{n^n}{1 \cdot 2 \cdot 3 \cdots n}\right]^2 \\ &> \left(\frac{\pi}{4}\right)^{2s} \frac{e^{2n - \frac{1}{6n}}}{2\pi n}.\footnotemark{}\end{aligned} \tag{15}\postdisplaypenalty10000 \]\footnotetext{For the derivation of this theorem, cf. Minkowski, Geometrie der Zahlen, p. 134.} This lower bound for $|D|$ grows beyond every bound as $n$ grows, so that for every positive number $G$, however large, we can give a positive integer $n$ for which there certainly are no fields of degree higher than $n$ with discriminants $\leq G$ in absolute value.

\setcounter{footnote}{0}\PaperStart{51}{§ 5. Finiteness of the number of fields with a given discriminant}
\SecTitle{§~5.}{Finiteness of the number of fields with a given discriminant.}

\AtKey{\Here-th-t-XXXII}XXXII. \emph{There are only finitely many cubic fields having a given number $D$ as their discriminant.}

Before we prove this theorem, let us first settle the following question: if $\omega$ is any number in the cubic field $K(\theta)$, under what circumstances does the domain of rationality $K(\omega)$ arising from $\omega$ coincide with the field $K(\theta)$?

As we showed in connection with \FR{4-4}{(4)}, every number from $K(\theta)$ satisfies a cubic equation with rational coefficients, which may be irreducible or reducible, so the field $K(\omega)$ is of degree at most 3. Now if we are to have $K(\omega) = K(\theta)$, it must in particular be possible to express the numbers $1$, $\theta$, $\theta^2$ as homogeneous linear combinations of the numbers $1$, $\omega$, $\omega^2$ with rational coefficients. By bringing in the conjugates of the numbers in question, we readily see that the determinant $\Delta(1, \theta, \theta^2)$ (see \Go{\Here-p-126}{p. 126}) must then be the product of the determinant
\[\Delta(1, \omega, \omega^2) = \begin{vmatrix} 1, & \omega, & \omega^2 \\ 1, & \omega', & \omega'^2 \\ 1, & \omega'', & \omega''^2 \end{vmatrix} = -(\omega - \omega')(\omega - \omega'')(\omega' - \omega'')\]
and a rational number. Hence \Pg{131}the determinant $\Delta(1, \omega, \omega^2)$ must be $\neq 0$, so the numbers $\omega$, $\omega'$, $\omega''$ must be distinct from one another. Conversely, if this last condition holds, and therefore $\Delta(1, \omega, \omega^2) \neq 0$, then the stated linear representation of $1$, $\theta$, $\theta^2$ by $1$, $\omega$, $\omega^2$ is always possible, and so the domain of rationality $K(\omega)$ is identical with the field $K(\theta)$.

Now let a rational integer $D \neq 0$ be given. We ask whether there are cubic fields with discriminant $D$. Suppose $K(\theta)$ is such a field, $\omega_1$, $\omega_2$, $\omega_3$ a basis in it, and $\xi = x\omega_1 + y\omega_2 + z\omega_3$ the corresponding basis form. Let $\eta$, $\zeta$ also be, as in \FR{4-8}{(8)}, the basis forms corresponding to $\xi$ in the fields conjugate to $K(\theta)$.

If $D > 0$, so that $\xi$, $\eta$, $\zeta$ are all real forms, the theorem on \Go{\Here-p-19}{p. 19} gives rational integer values $x$, $y$, $z$, not all zero, for which
\FA{4-16}\[|\xi| < 1, \quad |\eta| < 1, \quad \frac{|\zeta|}{\sqrt{D}} \leq 1. \tag{16}\]
On the other hand, for these values of $x$, $y$, $z$ we must have
\FA{4-17}\[|\xi\eta\zeta| \geq 1. \tag{17}\]
So we must also have
\[|\zeta| > 1,\]
and $\zeta$ will certainly differ from $\xi$ and $\eta$. Thus\footnote{Of course, we cannot now have $\xi = \eta$ either. For the equation $(t - \xi)(t - \eta)(t - \zeta) = 0$ is either irreducible, in which case $\xi$, $\eta$, $\zeta$ are all distinct, or at least one of its roots is rational, in which case $\xi = \eta = \zeta$.}, by what we have just said, the integer $\xi$ we have found will generate the field $K(\theta)$ completely in its domain of rationality $K(\xi)$. Now the inequalities \FR{4-16}{(16)} give upper bounds for the absolute values of the rational integer coefficients in the equation
\[(t - \xi)(t - \eta)(t - \zeta) = 0,\]
with $\xi$, $\eta$, $\zeta$ standing here for the particular values we have just found. So for this equation, and hence also for the value of $\xi$ in it, a given $D$ allows only finitely many possibilities to begin with. There can therefore be only finitely many cubic fields with the positive discriminant $D$.

If $D < 0$, let $\xi = \frac{\varphi + i\psi}{\sqrt{2}}$, $\eta = \frac{\varphi - i\psi}{\sqrt{2}}$ be the two imaginary forms and $\zeta$ the real one of the three conjugate basis forms. \Pg{132}This time we apply the theorem cited from \Go{\Here-p-19}{p. 19} to the forms $\varphi$, $\frac{\psi}{\sqrt{-D}}$, $\zeta$, singling out the second form. It gives rational integer values $x$, $y$, $z$, not all zero, for which
\FA{4-18}\[|\varphi| < 1, \quad \frac{|\psi|}{\sqrt{-D}} \leq 1, \quad |\zeta| < 1. \tag{18}\]
On the other hand, for these values of $x$, $y$, $z$ we have
\[|\xi\eta\zeta| \geq 1,\]
and in this inequality we have
\[|\xi| = |\eta| = \sqrt{\frac{\varphi^2 + \psi^2}{2}}.\]
From this, taking the third of the inequalities \FR{4-18}{(18)} into account, it follows that
\[|\xi| = |\eta| > 1,\]
and then, by the first of the inequalities \FR{4-18}{(18)}, that
\[|\psi| > 1.\]
So $\xi$ and $\eta$ are distinct from one another, and both are distinct from $\zeta$, so that the number $\xi$ we have found will generate the field $K(\theta)$ completely in its domain of rationality. By the same reasoning as before, this proves the theorem.

For fields of degree higher than three, the proof of the theorem analogous to \Go{\Here-th-t-XXXII}{XXXII} will follow the same line of thought. But when we look for numbers of the field that can generate it, a particular circumstance comes into play more clearly than it did just now. Let us bring it out in the example of a field of degree four. Suppose it arises from a number $\theta$, and let $\theta'$, $\theta''$, $\theta'''$ be the other roots of the irreducible equation for $\theta$. Let $\omega = \chi(\theta)$ be a number in $K(\theta)$, with conjugates $\omega' = \chi(\theta')$, $\omega'' = \chi(\theta'')$, $\omega''' = \chi(\theta''')$. If any two of these four numbers are equal, the quartic equation with rational coefficients that they satisfy,
\[F(t) = (t - \omega)(t - \omega')(t - \omega'')(t - \omega''') = 0,\]
is reducible. Let $g(t)$ be an irreducible factor of the left-hand side, say one for which
\[g(\omega) = g[\chi(\theta)] = 0.\]
Then, because the equation with roots $\theta$, $\theta'$, $\theta''$, $\theta'''$ is irreducible, we also have
\[g[\chi(\theta')] = g(\omega') = 0, \quad g[\chi(\theta'')] = g(\omega'') = 0, \quad g[\chi(\theta''')] = g(\omega''') = 0,\]
\Pg{133}so that every irreducible factor of $F(t)$ must come down to $g(t)$, and $F(t)$ therefore appears \emph{as a power of} $g(t)$. So if any two of the values $\omega$, $\omega'$, $\omega''$, $\omega'''$ are equal, each value among them occurs equally often, and in particular $\omega$ itself must occur more than once. To make sure that $K(\omega)$ is identical with $K(\theta)$, it is enough, then, to establish that the \emph{one} number $\omega$ differs from \emph{each} of its conjugates.

The same consideration applies to fields of arbitrarily high degree. A field of degree $n$ is completely generated by any of its numbers that differs from all $n - 1$ of its conjugates with respect to the field.

Now to prove Theorem \Go{\Here-th-t-XXXII}{XXXII} for a field of arbitrary degree $n$, we can proceed much as we did for cubic fields. We use the theorem that for $n$ real linear forms with determinant $1$, there are rational integer values of the variables, not all zero, that make $n - 1$ of the forms $< 1$ in absolute value and the $n$th still $\leq 1$. Starting from the basis forms of the $n$ conjugate fields, we choose as the $n$th form, with a suitable factor, either the basis form of any one real field, as for cubic fields with positive discriminant, or the imaginary part of the basis form of a complex field, as for cubic fields with negative discriminant. This way we are sure to find a number of the given field that differs from all its conjugates.

\setcounter{footnote}{0}\PaperStart{52}{§ 6. Units}
\SecTitle{§~6.}{Units.}

By a \emph{unit} we mean an algebraic integer whose reciprocal is also an integer.

It is clear that a product of any number of units, and likewise a power of a unit with an arbitrary rational integer exponent, is always a unit.

If a number $\varepsilon$ satisfies an irreducible equation
\[a_0 \varepsilon^l + a_1 \varepsilon^{l-1} + \cdots + a_{l-1} \varepsilon + a_l = 0, \qquad (a_0 > 0)\]
with rational integer coefficients, then the equation for $1/\varepsilon$ that follows from it,
\[a_l \left(\frac{1}{\varepsilon}\right)^l + a_{l-1} \left(\frac{1}{\varepsilon}\right)^{l-1} + \cdots + a_1 \frac{1}{\varepsilon} + a_0 = 0\Sic{15},\]
is irreducible as well. Now if $\varepsilon$ is an integer, we have $a_0 = 1$, and if $1/\varepsilon$ is also an integer, we have at the same time $a_l = \pm 1$. Then along with $\varepsilon$, all the roots of the equation are units.

\setcounter{footnote}{0}\PaperStart{53}{§ 7. Roots of unity in a number field}
\SecTitle{\Pg{134}§~7.}{\Example{23}Roots of unity in a number field.}

Let $\varepsilon$ be a unit in a field $K(\theta)$, which this time we will take to be a quartic field. Let $\varepsilon'$, $\varepsilon''$, $\varepsilon'''$ be the numbers conjugate to $\varepsilon$ in the fields $K(\theta')$, $K(\theta'')$, $K(\theta''')$ conjugate to $K(\theta)$, respectively. Then $1/\varepsilon'$, $1/\varepsilon''$, $1/\varepsilon'''$ are conjugate to $1/\varepsilon$ and are therefore also integers, so $\varepsilon'$, $\varepsilon''$, $\varepsilon'''$ are units as well. Now $\varepsilon\varepsilon'\varepsilon''\varepsilon'''$ and $1/\varepsilon\varepsilon'\varepsilon''\varepsilon'''$ are both integral and rational, hence are rational integers. We must therefore have
\FA{4-19}\[\operatorname{Nm} \varepsilon = \varepsilon\varepsilon'\varepsilon''\varepsilon''' = \pm 1. \tag{19}\]
This last relation can hold either because each of the four conjugate units is $= 1$ in absolute value, or because some of them are $> 1$ in absolute value and others are $< 1$.

Let us first look at the special kind of unit for which all the conjugate values have absolute value $1$. If one of the conjugate units is real, it must be $+ 1$ or $- 1$, and then its conjugates are either all $= + 1$ or all $= - 1$, respectively. The two values $\pm 1$ evidently occur among the units of every field, and if the field is real, these are the only units in it of the special kind we are considering. In a complex field, on the other hand, there may be other, complex units of that special kind besides these two.

\AtKey{\Here-th-t-XXXIII}XXXIII. We will now prove \emph{that the total number of units in a field of the special kind that have absolute value $1$ along with all their conjugates is always finite, and further that these special units are all roots of unity, that is, numbers that give $1$ when raised to suitable integral exponents.}

For the proof we take $K(\theta)$, as above, to be a quartic field, and a complex one at that; the proof will carry over at once to fields of arbitrary degree. Imagine any two units $\varepsilon$, $\eta$ in $K(\theta)$ such that they and their conjugates satisfy
\FA{4-20}\[|\varepsilon| = 1, \; |\varepsilon'| = 1, \; |\varepsilon''| = 1, \; |\varepsilon'''| = 1 \tag{20}\]
and
\FA{4-21}\[|\eta| = 1, \; |\eta'| = 1, \; |\eta''| = 1, \; |\eta'''| = 1, \tag{21}\]
and suppose that $\eta$ differs not only from $\varepsilon$ but also from $- \varepsilon$. Then we will also have $\eta' \neq \pm \varepsilon'$, $\eta'' \neq \pm \varepsilon''$, $\eta''' \neq \pm \varepsilon'''$.\footnote{It is evident from this that if complex units of that special kind are to be possible at all in $K(\theta)$, then not only the field $K(\theta)$, which we have assumed to be complex, but all its conjugate fields must be complex too. For if, for example, $K(\theta''')$ were real, necessarily only the two units $+ 1$ and $- 1$ would occur there, so we could not have $\eta''' \neq \pm \varepsilon'''$.} Then
\Pg{135}\[0 < \frac{|\eta - \varepsilon|}{2} < \frac{|\eta| + |\varepsilon|}{2} = 1,\]
and likewise the quantities $\frac{|\eta' - \varepsilon'|}{2}$, $\frac{|\eta'' - \varepsilon''|}{2}$, $\frac{|\eta''' - \varepsilon'''|}{2}$ are all $> 0$ and $< 1$. Consequently we also have
\[0 < \left| \operatorname{Nm} \frac{\eta - \varepsilon}{2} \right| < 1,\]
so $\frac{1}{2}(\eta - \varepsilon)$ cannot be an integer. If, then, we represent $\varepsilon$, $\eta$ by a basis form of the field, say
\[\begin{aligned} \varepsilon &= p\omega_1 + q\omega_2 + r\omega_3 + s\omega_4, \\ \eta &= p^*\omega_1 + q^*\omega_2 + r^*\omega_3 + s^*\omega_4,\end{aligned}\]
where $p, q, \ldots, s^*$ are rational integers, the quantities $\frac{p^* - p}{2}$, $\frac{q^* - q}{2}$, $\frac{r^* - r}{2}$, $\frac{s^* - s}{2}$ cannot all be integers. If we now form the least nonnegative residues of $p$, $q$, $r$, $s$, and likewise those of $p^*$, $q^*$, $r^*$, $s^*$ modulo $2$, the two \Example{55}quadruples of residues we get must differ. Thus, in the way just described, a given quadruple of residues of four numbers $p$, $q$, $r$, $s$ modulo $2$ can correspond either to a single pair of units of the kind we are considering in $K(\theta)$, in which case they will be opposite units, or to no such unit in $K(\theta)$. Now there are $2^4$ such quadruples of residues in all; and the quadruple $(0, 0, 0, 0)$ is ruled out, since otherwise half the unit corresponding to it would be an integer, which is impossible, as the norm of half a unit is certainly $< 1$. Our first result, then, is that a quartic field certainly cannot contain more than $2(2^4 - 1)$ units $\varepsilon$ with property \FR{4-20}{(20)}, and so in any event contains only finitely many such units.

Now take such a unit $\varepsilon$ and form its powers $1, \varepsilon, \varepsilon^2, \varepsilon^3, \ldots$. Each is again a unit of the same kind, characterized by \FR{4-20}{(20)}, so among these infinitely many powers we must find some that are equal. Suppose then that
\[\varepsilon^h = \varepsilon^k, \quad 0 \leq h < k;\]
it follows that
\[\varepsilon^{k-h} = 1,\]
that is, $\varepsilon$ is a root of unity, as we had to prove.

\Pg{136}If we interpret geometrically the count we have just made of the units of kind \FR{4-20}{(20)} in a quartic field, it amounts in essence to the count of lattice points on an $M$-body in \Go{\Here-32}{Chap. III, § 6}.

\setcounter{footnote}{0}\PaperStart{54}{§ 8. Existence of units other than roots of unity in a field}
\SecTitle{§~8.}{Existence of units other than roots of unity in a field.}

We now turn to the units that are not roots of unity.

\emph{Except for imaginary quadratic fields (and, of course, the field of rational numbers), every field contains units that are not roots of unity, and indeed infinitely many of them. Yet these units can always be generated from a finite number of certain ones among them simply by taking powers and multiplying.}

Dirichlet was the first to give this fundamental theorem. The geometric means we have developed in the second and third chapters will make the proof of Dirichlet's theorem very clear.

Let us return to the example of a cubic field $K(\theta)$, with conjugate fields $K(\theta')$, $K(\theta'')$. At least one of the three fields is always real; let this be $K(\theta)$. Then $K(\theta)$ has no unit other than $+ 1$, $- 1$ that is a root of unity (cf. \Go{\Here-53}{§ 7}).

Let $K(\theta)$ first be a field with positive discriminant, so that $K(\theta')$ and $K(\theta'')$ are also real. We form conjugate basis forms in these three fields,
\FA{4-22}\[\begin{aligned} \xi &= x\omega_1 + y\omega_2 + z\omega_3, \\ \eta &= x\omega_1' + y\omega_2' + z\omega_3', \\ \zeta &= x\omega_1'' + y\omega_2'' + z\omega_3'',\end{aligned} \tag{22}\]
use them in the familiar way to relate the integers in these fields to the lattice in $x$, $y$, $z$ (cf. \Go{\Here-48}{§ 2}), and in this lattice consider the parallelepiped (\Go{\Here-fig-68}{Fig. 68}) bounded by the six planes
\FA{4-23}\[\xi = \pm 1, \quad \eta = \pm 1, \quad \zeta = \pm 1. \tag{23}\]
This parallelepiped cannot contain any lattice point in its interior other than its center; for three nonzero conjugate integers \FR{4-22}{(22)} cannot all be $< 1$ in absolute value, since otherwise the absolute value of their norm $|\xi\eta\zeta|$ would be $> 0$ and $< 1$, which is \Pg{137}impossible. On the boundary of our parallelepiped there will be lattice points at two opposite vertices, say $(x_0, y_0, z_0)$ and $(-x_0, -y_0, -z_0)$. These correspond to the only two roots of unity in $K(\theta)$,
\[\pm (x_0\omega_1 + y_0\omega_2 + z_0\omega_3) = \pm 1,\]
and to these same roots of unity in $K(\theta')$, $K(\theta'')$. Moreover, since every integer in a field can be represented in only one way by a basis form with rational arguments, no face of the parallelepiped can contain more than a single lattice point. Consequently those two vertices will be the only lattice points in the parallelepiped apart from $O$.

To reach a first unit in $K(\theta)$ that is not a root of unity, we move the two faces $\xi = \pm 1$ continuously away from the parallelepiped, keeping them parallel to their original positions and symmetric to one another with respect to $O$, and keeping them always in the interior of the parallelepipedal tube bounded by the planes $\eta = \pm 1$, $\zeta = \pm 1$ — until one of them, say the former face $\xi = 1$, strikes a new lattice point, $(x_1, y_1, z_1)$, inside the tube. By Theorem \Go{\Here-th-t-X}{X} (\Go{\Here-p-60}{p. 60}) this is bound to happen sooner or later. The lattice point $(x_1, y_1, z_1)$ gives a corresponding integer
\[\xi_1 = x_1\omega_1 + y_1\omega_2 + z_1\omega_3\]
and its conjugates $\eta_1$, $\zeta_1$. No other lattice point can fall in that face at the same time, for otherwise the same number $\xi_1$ would be represented in two different ways by the basis form $\xi$ with rational $x, y, z$. The lattice point $(x_1, y_1, z_1)$ must lie in the interior of the face $\xi = \xi_1$, that is, $|\eta_1| < 1$, $|\zeta_1| < 1$. For if it lay on the rim, so that one of the numbers $\eta_1$, $\zeta_1$ were equal to $1$ or $-1$, this would give a new representation of $1$ or $-1$ by one of the basis forms \FR{4-22}{(22)} with rational $x, y, z$. On the other hand, $(x_1, y_1, z_1)$ lies on neither midline of the face, that is, $\eta_1 \neq 0$, $\zeta_1 \neq 0$; for three conjugate numbers are either all $= 0$ or all $\neq 0$. At the same time we have moved the face $\xi = -1$ correspondingly away from the parallelepiped until it passes through the lattice point $(-x_1, -y_1, -z_1)$. If we now also draw the four faces $\eta = \pm 1$, $\zeta = \pm 1$ in toward the interior of the parallelepiped we have just made, keeping them parallel to their original positions, until each passes through the nearer of the two lattice points $(x_1, y_1, z_1)$, $(-x_1, -y_1, -z_1)$, then the planes
\FA{4-24}\[\xi = \pm \xi_1, \quad \eta = \pm \eta_1, \quad \zeta = \pm \zeta_1 \tag{24}\]
\Pg{138}again enclose a parallelepiped with those two lattice points as opposite vertices, but with no other lattice points apart from these and the center. Consequently the volume of this new parallelepiped, computed in the coordinates $x$, $y$, $z$, is $< 8$ by Theorem \Go{\Here-th-t-X}{X} (and XI) in the third chapter; but this volume is
\[\iiint dx\,dy\,dz = \frac{1}{\sqrt{D}} \iiint d\xi\,d\eta\,d\zeta = \frac{8\,|\xi_1\eta_1\zeta_1|}{\sqrt{D}},\]
so
\[|\xi_1\eta_1\zeta_1| < \sqrt{D}.\]

Now we move the faces $\xi = \pm \xi_1$ farther away from the parallelepiped \FR{4-24}{(24)}, much as before, until the first of them strikes a new lattice point $(x_2, y_2, z_2)$. Just the same thing happens as before, and from $(x_2, y_2, z_2)$ we get by \FR{4-22}{(22)} three conjugate integers $\xi_2$, $\eta_2$, $\zeta_2$ in our three fields such that
\[|\xi_1| < |\xi_2|, \quad |\eta_1| > |\eta_2|, \quad |\zeta_1| > |\zeta_2|, \quad |\xi_2\eta_2\zeta_2| < \sqrt{D}.\]
We can repeat this process as often as we like. Nothing can bring it to a halt, since at each lattice point we come to in turn we always have $\eta \neq 0$ and $\zeta \neq 0$.
\Figs{\Fig{68}{A parallelepiped around the center $O$ with the opposite vertices $(\xi_0, \eta_0, \zeta_0)$ and $(-\xi_0, -\eta_0, -\zeta_0)$, penetrated by a narrower parallelepiped that projects above and below, with the opposite vertices $(\xi_1, \eta_1, \zeta_1)$ and $(-\xi_1, -\eta_1, -\zeta_1)$, together with the three axes $\xi$, $\eta$, $\zeta$ through $O$, drawn partly dashed.}}

In this way we get an infinite sequence of triples of conjugate numbers $\xi_h$, $\eta_h$, $\zeta_h$ with the properties
\FA{4-25}\[\left.\begin{gathered} |\xi_h| < |\xi_{h+1}|, \\ |\eta_h| > |\eta_{h+1}|, \quad |\zeta_h| > |\zeta_{h+1}|\end{gathered}\right\} \tag{25}\]
and
\FA{4-26}\[\begin{gathered} |\xi_h\eta_h\zeta_h| < \sqrt{D} \\ (h = 0, 1, 2, 3, \ldots).\end{gathered} \tag{26}\]
By \FR{4-26}{(26)} there must be infinitely many of these triples with the same numerical value, say $N$, as their norm. In the representations by the basis form $\xi$ of all such numbers $\xi_h$ of norm $N$, we now look at the least nonnegative residues of the coefficients $x_h$, $y_h$, $z_h$ modulo $N$. Since the number of distinct triples of residues that come out of this is in any event finite $(\leq N^3)$, it is clear that among the $\xi_h$ in question we are bound to find \Pg{139}two numbers
\[\begin{gathered} \xi_k = x_k\omega_1 + y_k\omega_2 + z_k\omega_3, \\ \xi_l = x_l\omega_1 + y_l\omega_2 + z_l\omega_3 \\ (k < l)\end{gathered}\]
with exactly the same triples of residues. Thus the three quotients
\[\frac{x_l - x_k}{N}, \quad \frac{y_l - y_k}{N}, \quad \frac{z_l - z_k}{N}\]
are rational integers, and consequently the quantity
\[\omega = \frac{\xi_l - \xi_k}{N}\]
is an integer. Then we have
\[\frac{\xi_l}{\xi_k} = 1 + \frac{N}{\xi_k}\omega = 1 + \eta_k\zeta_k\omega,\]
so the number $\varepsilon = \xi_l/\xi_k$ is also an integer, and we have
\[\operatorname{Nm} \varepsilon = \frac{N}{N} = 1.\]
Consequently \emph{$\varepsilon$ is a unit in $K(\theta)$, and $\eta_l/\eta_k = \varepsilon'$, $\zeta_l/\zeta_k = \varepsilon''$ are the conjugate units in $K(\theta')$ and $K(\theta'')$, respectively.} Moreover, by \FR{4-25}{(25)},
\FA{4-27}\[|\varepsilon| > 1, \quad |\varepsilon'| < 1, \quad |\varepsilon''| < 1, \tag{27}\]
so this unit is certainly not a root of unity.

The role we gave to the faces $\xi = \pm 1$ of the parallelepiped \FR{4-23}{(23)} can also be given to the faces $\eta = \pm 1$ or to the faces $\zeta = \pm 1$. Instead of the unit $\varepsilon$ we got before, which satisfies \FR{4-27}{(27)}, the first of these two changes gives a unit $\varepsilon$ that satisfies the inequalities
\FA{4-28}\[|\varepsilon| < 1, \quad |\varepsilon'| > 1, \quad |\varepsilon''| < 1, \tag{28}\]
and the other gives a unit $\varepsilon$ that satisfies the inequalities
\FA{4-29}\[|\varepsilon| < 1, \quad |\varepsilon'| < 1, \quad |\varepsilon''| > 1. \tag{29}\]

This proves that \emph{every cubic field with positive discriminant has units that are not roots of unity, and in particular that it contains three such units that, together with their conjugates, satisfy the inequalities \FR{4-27}{(27)}, \FR{4-28}{(28)}, \FR{4-29}{(29)}, respectively.}

If $K(\theta)$ is now a real cubic field with negative discriminant $D$, then of the corresponding basis forms \FR{4-22}{(22)}, $\xi$ is real, while $\eta$ and $\zeta$ are complex conjugates, so that $|\eta| = |\zeta|$ always. The \Pg{140}equations
\[-1 \leq \xi \leq 1, \quad |\eta| \leq 1\]
then describe the region of an elliptic cylinder (cf. \Go{\Here-34}{Chap. III, § 8}), with the planes of its bases given by
\[\xi = \pm 1\]
and its lateral surface by
\[\eta\zeta = 1\]
(\Go{\Here-fig-69}{Fig. 69}). On the rims where the bases meet the lateral surface lie two lattice points, $(x_0, y_0, z_0)$, $(-x_0, -y_0, -z_0)$, so that
\[\pm (x_0\omega_1 + y_0\omega_2 + z_0\omega_3) = \pm 1\]
and the corresponding relations hold for the conjugate forms. Apart from these two lattice points, the bases of the cylinder can contain no further lattice points, since the number $1$ can be represented by the basis form $\xi$ in only one way with rational $x, y, z$. Nor can the cylinder contain any other lattice point apart from the origin, since at such a point we would have $|\xi\eta\zeta| < 1$, which would lead to the contradiction already mentioned.

We now move the two bases of the cylinder continuously away from the origin in opposite directions, keeping them parallel to their original positions and symmetric, so that they remain inside the cylindrical tube $\eta\zeta = 1$ — until they strike new lattice points $(x_1, y_1, z_1)$, $(-x_1, -y_1, -z_1)$, respectively, inside the tube, that is, in the region $|\eta| < 1$. If $\xi_1$, $\eta_1$, $\zeta_1$ and $-\xi_1$, $-\eta_1$, $-\zeta_1$ are the corresponding numbers, certainly all nonzero, in our three conjugate fields, we see that
\[1 < |\xi_1|, \quad 1 > |\eta_1| > 0.\]
The new cylinder is again an $M$-body. If we now contract its lateral surface to a homothetic surface, just far enough for the new surface to pass through the points $(x_1, y_1, z_1)$, $(-x_1, -y_1, -z_1)$, then the cylinder we end up with, given by the inequalities
\[-\xi_1 \leq \xi \leq \xi_1, \quad |\eta| \leq |\eta_1|,\]
is again an $M$-body. So considering the volume of this body leads in the familiar way to the inequality
\[|\xi_1\eta_1\zeta_1| < \frac{2}{\pi}\sqrt{|D|}\Sic{16}.\]

Repeating the process just described gives an unending sequence of nonzero \Pg{141}integers $\xi_h$, $\eta_h$, $\zeta_h$ in the three conjugate fields such that
\[\begin{gathered} |\xi_h| < |\xi_{h+1}|, \\ |\eta_h| > |\eta_{h+1}|, \\ (|\zeta_h| > |\zeta_{h+1}|,) \\ |\xi_h \eta_h \zeta_h| < \frac{2}{\pi} \sqrt{|D|}\Sic{17} \\ (h = 0, 1, 2, 3, \ldots),\end{gathered}\]
and from these numbers we can derive, just as in the case of a cubic field with positive discriminant, a triple of conjugate units $\varepsilon$, $\varepsilon'$, $\varepsilon''$ in the fields $K(\theta)$, $K(\theta')$, $K(\theta'')$ such that
\FA{4-30}\[|\varepsilon| > 1, \quad |\varepsilon'| < 1, \quad |\varepsilon''| < 1. \tag{30}\]
\Figs{\Fig{69}{Two cylinders, one pushed into the other, around the slanting $\xi$-axis with the center $O$, together with the axes $\xi$, $\eta$, $\zeta$; the wider, shorter cylinder has the points $(\xi_0, \eta_0, \zeta_0)$ and $(-\xi_0, -\eta_0, -\zeta_0)$ on its rims, the narrower, longer one the points $(\xi_1, \eta_1, \zeta_1)$ and $(-\xi_1, -\eta_1, -\zeta_1)$.}}

Now let us follow the process in the opposite direction. Starting with a cylinder that contains lattice points apart from $O$ only on the rims where the lateral surface meets the bases, we first expand the lateral surface homothetically until it strikes new lattice points between the bases, then draw the bases in toward the origin until once again lattice points remain only on the rims where the lateral surface meets the bases. If we then continue this process indefinitely in the same way, we arrive at a triple of such units $\varepsilon$, $\varepsilon'$, $\varepsilon''$ for which
\FA{4-31}\[|\varepsilon| < 1, \quad |\varepsilon'| > 1, \quad |\varepsilon''| > 1. \tag{31}\]

Thus we see that \emph{every cubic field with negative discriminant, besides roots of unity (which this time, too, are exhausted by $\pm 1$), contains other units that are not roots of unity, and in particular two such units that, together with their conjugates, satisfy the inequalities} \FR{4-30}{(30)}, \FR{4-31}{(31)} \emph{respectively.}

Let us also note that if such a unit $\varepsilon$ in a cubic field, together with its conjugates, satisfies any one of the systems of inequalities \FR{4-27}{(27)}, \FR{4-28}{(28)}, \FR{4-29}{(29)}, or \FR{4-30}{(30)}, \FR{4-31}{(31)}, then taking its 2nd, 3rd, $\ldots$ powers gives units that are all distinct and that, together with their conjugates, satisfy the very same system of inequalities as $\varepsilon$ and its conjugates. This is clear at once.

\Pg{142}The geometric considerations we have gone through carry over at once to spaces of arbitrarily many dimensions and lead to analogous results for number fields of arbitrary degree $n$. The general result is as follows:

\AtKey{\Here-th-t-XXXIV}XXXIV. \emph{In an algebraic number field of degree $n$ there are always, besides the finitely many roots of unity, other units that are not roots of unity. In particular, there is always a unit in the field whose own absolute value is $> 1$, while its conjugates in the conjugate fields — except in the complex conjugate field if the given field is complex — all have absolute values $< 1$. The only exceptions to this theorem are the quadratic fields with negative discriminant and the field of rational numbers; these fields have no units other than roots of unity.}

The consequences of this theorem for the relations among the units of one and the same field will emerge in the next section, where they will be stated more precisely.

\setcounter{footnote}{0}\PaperStart{55}{§ 9. Relations among the units of a field}
\SecTitle{§~9.}{Relations among the units of a field.}

We will now show that \emph{all the units of a field can be represented as products of powers of a fixed finite number of suitably chosen units among them, with integral exponents.} Here too the simplest way to see this is by a geometric consideration. But in this case it would be too much of a restriction to confine ourselves, as before, to cubic fields — much that is essential would be lost — so this time we will work it out for a quartic field.

We first take as our example a real quartic field $K(\theta)$ whose conjugate fields $K(\theta')$, $K(\theta'')$, $K(\theta''')$ are likewise all real. By the same means as in the case of a cubic field with positive discriminant, we can show that there are four units $\varepsilon_1$, $\varepsilon_2$, $\varepsilon_3$, $\varepsilon_4$ in $K(\theta)$ such that
\[\begin{array}{llll} |\varepsilon_1| > 1, & |\varepsilon_1'| < 1, & |\varepsilon_1''| < 1, & |\varepsilon_1'''| < 1, \\ |\varepsilon_2| < 1, & |\varepsilon_2'| > 1, & |\varepsilon_2''| < 1, & |\varepsilon_2'''| < 1, \\ |\varepsilon_3| < 1, & |\varepsilon_3'| < 1, & |\varepsilon_3''| > 1, & |\varepsilon_3'''| < 1, \\ |\varepsilon_4| < 1, & |\varepsilon_4'| < 1, & |\varepsilon_4''| < 1, & |\varepsilon_4'''| > 1\end{array}\]
\Pg{143}(see the general Theorem \Go{\Here-th-t-XXXIV}{XXXIV}). We will now show that \emph{any three of four such units lead at once to a representation of all the units in $K(\theta)$ in the way just described.}

To do this, we take any three of the four units, say $\varepsilon_1$, $\varepsilon_2$, $\varepsilon_3$, and form the natural logarithms of their absolute values, taking the logarithms to be real:
\FA{4-32}\[\begin{array}{llll} \log |\varepsilon_1| = \mathfrak{a}_1, & \log |\varepsilon_1'| = \mathfrak{b}_1, & \log |\varepsilon_1''| = \mathfrak{c}_1, & \log |\varepsilon_1'''| = \mathfrak{d}_1, \\ \log |\varepsilon_2| = \mathfrak{a}_2, & \log |\varepsilon_2'| = \mathfrak{b}_2, & \log |\varepsilon_2''| = \mathfrak{c}_2, & \log |\varepsilon_2'''| = \mathfrak{d}_2, \\ \log |\varepsilon_3| = \mathfrak{a}_3, & \log |\varepsilon_3'| = \mathfrak{b}_3, & \log |\varepsilon_3''| = \mathfrak{c}_3, & \log |\varepsilon_3'''| = \mathfrak{d}_3.\end{array} \tag{32}\]
Of these 12 values $\mathfrak{a}_1, \mathfrak{b}_1, \ldots \mathfrak{d}_3$, the three $\mathfrak{a}_1$, $\mathfrak{b}_2$, $\mathfrak{c}_3$ are all $> 0$, all the others are $< 0$, and we have
\FA{4-33}\[\begin{aligned} \mathfrak{a}_1 + \mathfrak{b}_1 + \mathfrak{c}_1 + \mathfrak{d}_1 &= 0, \\ \mathfrak{a}_2 + \mathfrak{b}_2 + \mathfrak{c}_2 + \mathfrak{d}_2 &= 0, \\ \mathfrak{a}_3 + \mathfrak{b}_3 + \mathfrak{c}_3 + \mathfrak{d}_3 &= 0.\end{aligned} \tag{33}\]
We will first see by a simple geometric argument that the determinant
\FA{4-34}\[\begin{vmatrix} \frac{\mathfrak{a}_1}{-\mathfrak{d}_1}, & \frac{\mathfrak{b}_1}{-\mathfrak{d}_1}, & \frac{\mathfrak{c}_1}{-\mathfrak{d}_1} \\ \frac{\mathfrak{a}_2}{-\mathfrak{d}_2}, & \frac{\mathfrak{b}_2}{-\mathfrak{d}_2}, & \frac{\mathfrak{c}_2}{-\mathfrak{d}_2} \\ \frac{\mathfrak{a}_3}{-\mathfrak{d}_3}, & \frac{\mathfrak{b}_3}{-\mathfrak{d}_3}, & \frac{\mathfrak{c}_3}{-\mathfrak{d}_3} \end{vmatrix} \tag{34}\]
is nonzero.

Indeed, all the entries on the principal diagonal of this determinant are positive, and all the other entries are negative, while by \FR{4-33}{(33)} the sum of the entries in each row is $= 1$. Now imagine an equilateral triangle of height 1 drawn in a plane, and take as coordinates of a point in the plane its distances from the three sides of the triangle. We count a distance as positive or negative according as, when we go around the triangle in the positive direction, we find the point to the left or to the right of the side in question (\Go{\Here-fig-70}{Fig. 70}). By a familiar theorem, the sum \Pg{144}of the three distances for an arbitrary point in the plane is then equal to the height of the triangle, and so is $= 1$. We can therefore take the three triples of values in the rows of \FR{4-34}{(34)} as the coordinates of three points in the sense just described. When extended, the three sides of the triangle divide the whole plane into 7 regions, each marked by its own triple of coordinate signs, as we see in \Go{\Here-fig-70}{Fig. 70}. We see then that the three points we get, as just explained, from the three rows of the determinant \FR{4-34}{(34)} fall one each in the three regions that touch the triangle only at a vertex. Consequently these three points clearly cannot lie on one line, and so the determinant \FR{4-34}{(34)} must be $\neq 0$.\footnote{I gave an arithmetical proof of the theorem proved here in Göttinger Nachrichten, Math.-phys. Kl. 1900, p. 90. The geometric way of looking at it set out here gives a whole series of theorems on determinants being nonzero under linear conditions on their coefficients.}
\Figs{\Fig{70}{An equilateral triangle with extended sides $1$ (bottom), $2$ (right), $3$ (left), each with an arrow showing the positive direction around the triangle, and the signs in the seven regions: inside $+++$, top $+--$, left $++-$, right $+-+$, lower left $-+-$, lower right $--+$, bottom $-++$.}}

We now see at once that the determinant
\[\begin{vmatrix} \mathfrak{a}_1, & \mathfrak{b}_1, & \mathfrak{c}_1 \\ \mathfrak{a}_2, & \mathfrak{b}_2, & \mathfrak{c}_2 \\ \mathfrak{a}_3, & \mathfrak{b}_3, & \mathfrak{c}_3 \end{vmatrix}\]
is $\neq 0$ too. If we mark the three points $(\mathfrak{a}_1, \mathfrak{b}_1, \mathfrak{c}_1) = \mathfrak{E}_1$, $(\mathfrak{a}_2, \mathfrak{b}_2, \mathfrak{c}_2) = \mathfrak{E}_2$, $(\mathfrak{a}_3, \mathfrak{b}_3, \mathfrak{c}_3) = \mathfrak{E}_3$ in a three-dimensional system of parallel coordinates $\mathfrak{x}$, $\mathfrak{y}$, $\mathfrak{z}$ with origin $\mathfrak{O}$, it follows that the four points $\mathfrak{O}$, $\mathfrak{E}_1$, $\mathfrak{E}_2$, $\mathfrak{E}_3$ do not lie in one plane. From these points, by the vector relation
\[\mathfrak{O}\mathfrak{S} = \mathfrak{X} \cdot \mathfrak{O}\mathfrak{E}_1 + \mathfrak{Y} \cdot \mathfrak{O}\mathfrak{E}_2 + \mathfrak{Z} \cdot \mathfrak{O}\mathfrak{E}_3,\]
we derive new coordinates $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ for a variable point $\mathfrak{S}$. These are related to the coordinates $\mathfrak{x}$, $\mathfrak{y}$, $\mathfrak{z}$ by the relations
\FA{4-35}\[\begin{aligned} \mathfrak{x} &= \mathfrak{a}_1 \mathfrak{X} + \mathfrak{a}_2 \mathfrak{Y} + \mathfrak{a}_3 \mathfrak{Z}, \\ \mathfrak{y} &= \mathfrak{b}_1 \mathfrak{X} + \mathfrak{b}_2 \mathfrak{Y} + \mathfrak{b}_3 \mathfrak{Z}, \\ \mathfrak{z} &= \mathfrak{c}_1 \mathfrak{X} + \mathfrak{c}_2 \mathfrak{Y} + \mathfrak{c}_3 \mathfrak{Z},\end{aligned} \tag{35}\]
and at the same time we get a three-dimensional lattice in $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ by letting $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ run through all rational integers. We now assign to each point $\mathfrak{S} = (\mathfrak{X}, \mathfrak{Y}, \mathfrak{Z})$ of this lattice a unit $\sigma$ in $K(\theta)$ by forming
\FA{4-36}\[\varepsilon_1^{\mathfrak{X}} \varepsilon_2^{\mathfrak{Y}} \varepsilon_3^{\mathfrak{Z}} = \sigma; \tag{36}\]
each such unit then satisfies
\[\log |\sigma| = \mathfrak{x}, \quad \log |\sigma'| = \mathfrak{y}, \quad \log |\sigma''| = \mathfrak{z}.\]

\Pg{145}The form \FR{4-36}{(36)}, however, will in general not yet exhaust all the units in $K(\theta)$. For if $\tau$ is an \emph{arbitrary} unit in $K(\theta)$, the point $(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$ assigned to $\tau$ in the coordinate system $\mathfrak{x}$, $\mathfrak{y}$, $\mathfrak{z}$ by
\FA{4-37}\[\log|\tau| = \mathfrak{x}, \quad \log|\tau'| = \mathfrak{y}, \quad \log|\tau''| = \mathfrak{z} \tag{37}\]
need not be a lattice point in $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$. But it is easy to see that the whole set of distinct points $(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$ that come from all the units $\tau$ in $K(\theta)$ in the way described here forms a lattice of its own.

Indeed, if $(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$, $(\mathfrak{x}^*, \mathfrak{y}^*, \mathfrak{z}^*)$ are two points of this set, corresponding, say, to the units $\tau$, $\tau^*$, respectively, then the point $(\mathfrak{x}^* - \mathfrak{x}, \mathfrak{y}^* - \mathfrak{y}, \mathfrak{z}^* - \mathfrak{z})$ belongs to the same set again, since the quotient $\tau^*/\tau$ is also a unit and gives precisely this point. Thus the set has the fundamental parallelogram property necessary for a lattice.\footnote{By this we mean that whenever a set of points contains three vertices of a parallelogram, it also contains the fourth.}

Furthermore, the fundamental parallelepiped in $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$, given by
\FA{4-38}\[0 \leq \mathfrak{X} < 1, \quad 0 \leq \mathfrak{Y} < 1, \quad 0 \leq \mathfrak{Z} < 1, \tag{38}\]
contains only a \emph{finite} number of points given by units $\tau$ according to \FR{4-37}{(37)}. For if the point $(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$ belonging to a unit $\tau$ lies in this fundamental parallelepiped, the equations \FR{4-35}{(35)}, \FR{4-37}{(37)}, the equation
\[|\tau\tau'\tau''\tau'''| = 1,\]
and the inequalities \FR{4-38}{(38)} give definite upper bounds for the absolute value of $\tau$ and those of its conjugates $\tau'$, $\tau''$, $\tau'''$. From these we in turn get upper bounds for the absolute values of the coefficients (which are rational integers) in any quartic equation that has as its roots a quadruple of units $\tau$, $\tau'$, $\tau''$, $\tau'''$ of the kind just described. It follows at once that there are only finitely many such quadruples, and so only finitely many points $(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$ corresponding to them.

Now that we have shown that the points $(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})$ corresponding by \FR{4-37}{(37)} to the units in $K(\theta)$ have these two properties, we can show that the whole set of these points is a lattice by the method we have used so often, adapting it to the lattice in $\mathfrak{X}$, $\mathfrak{Y}$, $\mathfrak{Z}$ contained \Pg{146}in it. We pick out three particular points, $\mathfrak{T}_1$, $\mathfrak{T}_2$, $\mathfrak{T}_3$: $\mathfrak{T}_1$ is the point on the line $\mathfrak{O}\mathfrak{E}_1$ nearest to $\mathfrak{O}$ but distinct from it, $\mathfrak{T}_2$ lies in the plane $\mathfrak{O}\mathfrak{E}_1\mathfrak{E}_2$ as near as possible to the line $\mathfrak{O}\mathfrak{E}_1$ but off it, and $\mathfrak{T}_3$ lies outside the plane $\mathfrak{O}\mathfrak{E}_1\mathfrak{E}_2$ but as near to it as possible. Then from the tetrahedron $\mathfrak{O}\mathfrak{T}_1\mathfrak{T}_2\mathfrak{T}_3$, by the vector relation
\[\mathfrak{O}\mathfrak{T} = \mathfrak{u} \cdot \mathfrak{O}\mathfrak{T}_1 + \mathfrak{v} \cdot \mathfrak{O}\mathfrak{T}_2 + \mathfrak{w} \cdot \mathfrak{O}\mathfrak{T}_3,\]
as $\mathfrak{u}$, $\mathfrak{v}$, $\mathfrak{w}$ run through all rational integral values, the points $\mathfrak{T}$ give us the whole system of points in question, evidently as a lattice.

Now let $\tau_1$, $\tau_2$, $\tau_3$ be three units in $K(\theta)$ whose absolute values and those of their respective conjugates give precisely the three points $\mathfrak{T}_1$, $\mathfrak{T}_2$, $\mathfrak{T}_3$ in this last lattice, in $\mathfrak{u}$, $\mathfrak{v}$, $\mathfrak{w}$. Then to each lattice point $(\mathfrak{u}, \mathfrak{v}, \mathfrak{w})$ in this lattice there corresponds a unit $\tau$ in $K(\theta)$ by
\[\tau_1^{\mathfrak{u}} \tau_2^{\mathfrak{v}} \tau_3^{\mathfrak{w}} = \tau.\]
Conversely, every unit $\tau$ in $K(\theta)$, however chosen, is assigned a unique lattice point $(\mathfrak{u}, \mathfrak{v}, \mathfrak{w})$ here in such a way that
\[|\tau| = |\tau_1^{\mathfrak{u}} \tau_2^{\mathfrak{v}} \tau_3^{\mathfrak{w}}|,\]
or
\[|\tau \tau_1^{-\mathfrak{u}} \tau_2^{-\mathfrak{v}} \tau_3^{-\mathfrak{w}}| = 1,\]
and the analogous equations also hold for the conjugate units $\tau'$, $\tau''$ and finally — because $|\tau\tau'\tau''\tau'''| = 1$ — for $\tau'''$ as well. Now $\tau \tau_1^{-\mathfrak{u}} \tau_2^{-\mathfrak{v}} \tau_3^{-\mathfrak{w}}$ is also a unit, and since, as we have just seen, it and each of its conjugates have absolute value $= 1$, this unit must be a root of unity, hence here (in a real field) $\pm 1$. We therefore have
\[\tau = \vartheta \tau_1^{\mathfrak{u}} \tau_2^{\mathfrak{v}} \tau_3^{\mathfrak{w}}, \quad \vartheta = \pm 1.\]
This proves the following theorem:

\AtKey{\Here-th-t-XXXV}XXXV. \emph{In a quartic field that is real and has only real conjugate fields, three units can always be specified so that each unit of the field can be represented in exactly one way as a product of a root of unity in the field and powers of those three units with arbitrary rational integers as exponents.} —

As a further example we now consider a quartic field $K(\theta)$ that is itself real and has among its conjugate fields one real field, $K(\theta''')$, and two complex conjugate \Pg{147}fields, $K(\theta')$, $K(\theta'')$. In this case, by Theorem \Go{\Here-th-t-XXXIV}{XXXIV}, we can specify three units $\varepsilon_1$, $\varepsilon_2$, $\varepsilon_3$ in $K(\theta)$ such that
\[\begin{aligned}{}&|\varepsilon_1| > 1, \quad |\varepsilon_1'| = |\varepsilon_1''| < 1, \quad |\varepsilon_1'''| < 1, \\ &|\varepsilon_2| < 1, \quad |\varepsilon_2'| = |\varepsilon_2''| > 1, \quad |\varepsilon_2'''| < 1, \\ &|\varepsilon_3| < 1, \quad |\varepsilon_3'| = |\varepsilon_3''| < 1, \quad |\varepsilon_3'''| > 1.\end{aligned}\]
Then all the units in $K(\theta)$ can be derived from any two of these units, for example $\varepsilon_1$, $\varepsilon_2$.

To see this, we take the natural logarithms
\FA{4-39}\[\begin{aligned}{}&\log|\varepsilon_1| = \mathfrak{a}_1, \quad \log|\varepsilon_1'| = \log|\varepsilon_1''| = \frac{1}{2}\mathfrak{b}_1, \quad \log|\varepsilon_1'''| = \mathfrak{c}_1, \\ &\log|\varepsilon_2| = \mathfrak{a}_2, \quad \log|\varepsilon_2'| = \log|\varepsilon_2''| = \frac{1}{2}\mathfrak{b}_2, \quad \log|\varepsilon_2'''| = \mathfrak{c}_2\end{aligned} \tag{39}\]
as real, and then have
\FA{4-40}\[\begin{aligned}{}&\mathfrak{a}_1 > 0, \quad \mathfrak{b}_1 < 0, \quad \mathfrak{c}_1 < 0, \\ &\mathfrak{a}_2 < 0, \quad \mathfrak{b}_2 > 0, \quad \mathfrak{c}_2 < 0\end{aligned} \tag{40}\]
and
\FA{4-41}\[\begin{aligned}{}&\mathfrak{a}_1 + \mathfrak{b}_1 + \mathfrak{c}_1 = 0, \\ &\mathfrak{a}_2 + \mathfrak{b}_2 + \mathfrak{c}_2 = 0.\end{aligned} \tag{41}\]

In a plane system of parallel coordinates $\mathfrak{x}$, $\mathfrak{y}$ we now assign to the units $\varepsilon_1$, $\varepsilon_2$ the points $\mathfrak{E}_1 = (\mathfrak{a}_1, \mathfrak{b}_1)$, $\mathfrak{E}_2 = (\mathfrak{a}_2, \mathfrak{b}_2)$, respectively. They do not lie on one line with the origin $\mathfrak{O}$, since by \FR{4-40}{(40)} and \FR{4-41}{(41)}\Sic{18}
\[\begin{vmatrix} \mathfrak{a}_1, & \mathfrak{b}_1 \\ \mathfrak{a}_2, & \mathfrak{b}_2 \end{vmatrix} \neq 0.\]
So from these two points we can derive a two-dimensional lattice in $\mathfrak{X}$, $\mathfrak{Y}$ by setting, for a variable point $\mathfrak{S}$,
\[\mathfrak{O}\mathfrak{S} = \mathfrak{X} \cdot \mathfrak{O}\mathfrak{E}_1 + \mathfrak{Y} \cdot \mathfrak{O}\mathfrak{E}_2.\]
Now if we assign to each unit $\tau$ in $K(\theta)$ a point $(\mathfrak{x}, \mathfrak{y})$ in the coordinate plane by the equations
\[\mathfrak{x} = \log|\tau|, \quad \mathfrak{y} = 2\log|\tau'|,\]
the set of points we get will in general not be wholly contained in the lattice in $\mathfrak{X}$, $\mathfrak{Y}$. But this set of points, which in any case contains that lattice, turns out as a whole to be a lattice again, and it can then be derived in the familiar way from two suitably chosen points $\mathfrak{T}_1$, $\mathfrak{T}_2$ together with $\mathfrak{O}$. If $\tau_1$, $\tau_2$ are then two units in $K(\theta)$ corresponding to $\mathfrak{T}_1$, $\mathfrak{T}_2$, respectively, it follows, as in the case we just considered,

\AtKey{\Here-th-t-XXXVp}\Pg{148}XXXV$'$. \emph{that every unit $\tau$ in $K(\theta)$ can be represented in the form}
\[\tau = \vartheta \tau_1^{\mathfrak{u}} \tau_2^{\mathfrak{v}},\]
\emph{where $\vartheta$ is a root of unity in $K(\theta)$, hence here again $\pm 1$, and $\mathfrak{u}$, $\mathfrak{v}$ are rational integers.} —

These considerations carry over to fields of arbitrarily high degree. We need only note that in fields that are complex along with all their conjugate fields, there may in some cases be roots of unity other than just $\pm 1$. The general result we then reach is as follows:

\AtKey{\Here-th-t-XXXVI}XXXVI. \emph{If $K(\theta)$ is a field of degree $n$ and among the $n$ conjugate fields, of which $K(\theta)$ is one, there are in all $r$ real fields and $s$ pairs of complex conjugate fields, then $r + s - 1$ units in $K(\theta)$ can be specified (in infinitely many ways) so that any unit in $K(\theta)$ can be represented as a product of powers of these $r + s - 1$ units, with uniquely determined rational integers as exponents in each case, and an additional factor consisting of a root of unity in the field.}

This theorem still holds for the field of rational numbers and for quadratic fields with negative discriminant, since for these fields $r + s - 1 = 0$.

We call $r + s - 1$ units in $K(\theta)$ of the kind just described a \emph{\Example{61}system of fundamental units of the field.}

\KOpening{C5}{1}{\Pg{149}Chapter Five.}{On the theory of ideals.}{Chapter Five. On the theory of ideals}

\setcounter{footnote}{0}\PaperStart{56}{§ 1. Divisibility of integers}
\SecTitle{§~1.}{Divisibility of integers.}

If for two integers $\alpha$, $\beta$ there is a third integer $\gamma$ such that $\alpha = \beta\gamma$, we say that $\alpha$ is \emph{divisible by $\beta$}, and we call $\beta$ a \emph{divisor} of $\alpha$.

\emph{Every integer is divisible by any unit.} For if $\varepsilon$ is a unit and $\alpha$ is an arbitrary integer, then $1/\varepsilon$ and $(1/\varepsilon) \cdot \alpha$ are integers too. By
\[\alpha = \varepsilon \cdot \left(\frac{1}{\varepsilon} \cdot \alpha\right),\]
$\alpha$ is therefore divisible by $\varepsilon$.

From now on we will always have in mind specifically the numbers in a given algebraic number field $K(\theta)$.

A relation
\[\alpha = \beta\gamma\]
in $K(\theta)$ gives the analogous relations
\[\alpha' = \beta'\gamma', \cdots\]
in the fields $K(\theta')$, $\ldots$ conjugate to $K(\theta)$, and multiplying gives in each case the corresponding relation between the norms of $\alpha$, $\beta$, $\gamma$, namely
\[\operatorname{Nm} \alpha = \operatorname{Nm} \beta \operatorname{Nm} \gamma.\]

The numbers in $K(\theta)$ that we get from a nonzero integer in $K(\theta)$ by multiplying it by each of the units of the field are called \emph{associated.} Associated numbers evidently always have the same divisors.

When in what follows we speak of \emph{\Example{19}proper decompositions} of a nonzero integer $\alpha$ into factors in the field $K(\theta)$, we mean decompositions $\alpha = \beta\gamma$ in which $\beta$, $\gamma$ belong to the field and are integers but \Pg{150}not units, so that both $|\operatorname{Nm} \beta| > 1$ and $|\operatorname{Nm} \gamma| > 1$. Any nonzero integer that has no proper decomposition in the field, and so cannot be decomposed into integral factors except into a number associated to it and a unit, we will call simply an \emph{\Example{45}indecomposable number} (that is, indecomposable in this field).

\AtKey{\Here-th-t-XXXVII}XXXVII. \emph{A nonzero integer of an algebraic number field can always be decomposed into a finite number of indecomposable integral factors belonging to that field.}

This theorem follows at once from the analogous fact for the field of rational numbers. Indeed, for a decomposition $\alpha = \beta\gamma$ of an integer $\alpha \neq 0$ in $K(\theta)$ to hold, we must first of all have, as we saw earlier,
\[\operatorname{Nm} \alpha = \operatorname{Nm} \beta \cdot \operatorname{Nm} \gamma, \quad |\operatorname{Nm} \alpha| = |\operatorname{Nm} \beta| \cdot |\operatorname{Nm} \gamma|.\]
Now as we continue to decompose $\alpha$ properly into integral factors in $K(\theta)$ and, correspondingly, $|\operatorname{Nm} \alpha|$ into positive rational integral factors, the latter keep decreasing but must never reach unity. So we must end up with $\alpha$ as a product of a finite number of factors that cannot be decomposed any further in $K(\theta)$.

We can still modify any given decomposition of an integer by multiplying its factors by units and rearranging the factors. We call decompositions that can be derived from one another in this way \emph{not essentially different.}

Now while every nonzero rational integer breaks up in essentially just one way into indecomposable rational integral factors, namely into its natural prime factors\footnote{The proof of this theorem, by the way, will also be included in the general treatment that follows.}, the direct counterpart of this fact does not hold in general in algebraic number fields: \emph{in an algebraic field a given nonzero number can in some circumstances be decomposed into indecomposable factors in several essentially different ways.} A simple example in a quadratic field will bring out this important fact.

Before giving this example, let us make a general remark about the integers in a quadratic field. Let a quadratic field $K(\theta)$ be given by the irreducible equation
\[\theta^2 + a\theta + b = 0\]
with rational integral coefficients $a$, $b$. Rather than generate this field from $\theta = -\frac{1}{2}a + \frac{1}{2}\sqrt{a^2 - 4b}$, we can generate it from $\sqrt{a^2 - 4b}$, \Pg{151}or from $\sqrt{d}$, where $d$ is the number we get from $a^2 - 4b$ by removing its greatest square factor. Hence every integer in $K(\theta)$ can be represented in the form $\frac{u + v\sqrt{d}}{w}$, with $u$, $v$, $w$ coprime rational integers. Conversely, for a number $\frac{u + v\sqrt{d}}{w}$ with coprime rational integers $u$, $v$, $w$ to be integral, it is necessary and sufficient that the coefficients of the equation
\FA{5-1}\[\left(z - \frac{u + v\sqrt{d}}{w}\right)\left(z - \frac{u - v\sqrt{d}}{w}\right) = z^2 - \frac{2u}{w} z + \frac{u^2 - v^2 d}{w^2} = 0 \tag{1}\]
be integers. First of all, then, $w$ must divide $2u$. But if $w$ and $u$ had a common divisor $t > 1$, then $v^2 d$ would also have to be divisible by $t^2$, and hence, since $d$ has no square divisor $\neq 1$, $v$ would have to be divisible by $t$. So $u$, $v$, $w$ would not be coprime; thus $w$ must be a divisor of 2.\footnote{The claims made here are easily seen with the help of the theorem in \Go{\Here-5}{Chap. I, § 3}.} For $w = 1$ the form $\frac{u + v\sqrt{d}}{w}$ of course represents integers. On the other hand, by equation \FR{5-1}{(1)}, $\frac{u + v\sqrt{d}}{2}$ is integral if and only if $\frac{u^2 - v^2 d}{4}$ is integral. Since $w$ and $u$ cannot have a common divisor $> 1$, in this case $u$ and then $v$ as well must be odd, and if we set $u = 2u^* + 1$, $v = 2v^* + 1$ with integral $u^*$, $v^*$, it turns out that finally
\[\frac{1 - d}{4}\]
must be an integer. We thus see that for $\frac{u + v\sqrt{d}}{2}$ to represent an integer, the complete conditions are that the following be integers:
\[\frac{d - 1}{4}, \quad \frac{u - 1}{2}, \quad \frac{v - 1}{2}.\]

In this way we find that if $\frac{1}{4}(d - 1)$ is not integral, all the integers of the quadratic field $K(\sqrt{d})$ can be represented in the form $u + v\sqrt{d}$ with rational integers $u$, $v$, and so in this case $1$, $\sqrt{d}$ form a basis in $K(\sqrt{d})$. But if $\frac{1}{4}(d - 1)$ is integral, then besides these numbers $u + v\sqrt{d}$, all the numbers $\frac{u + v\sqrt{d}}{2}$ \Pg{152}in which $u$, $v$ are both odd rational integers are integral too, and in that case the numbers $1$, $\frac{1 + \sqrt{d}}{2}$ form a basis in $K(\sqrt{d})$. —

Now take, for example, the field defined by the equation
\[\theta^2 + 6 = 0.\]
Here $d = -6$, so the first form $u + v\sqrt{-6}$ applies to all the integers of the field. In this field, then, the integer $\theta^2 = -6$ has two proper decompositions into integral factors, one as $\theta^2 = -2 \cdot 3$, the other as $\theta^2 = \theta \cdot \theta$, and in neither case can the factors be properly decomposed any further in this field. For if, say, $\theta = \sqrt{-6} = \beta\gamma$, it would follow that $6 = \operatorname{Nm} \beta \cdot \operatorname{Nm} \gamma$, and if the integers $\beta$, $\gamma$ are not to be units, this is possible only if $\operatorname{Nm} \beta$, $\operatorname{Nm} \gamma$ are equal to 2 and 3, respectively. But in this field there is no integer of norm 2 or 3, since neither the equation $u^2 + 6v^2 = 2$ nor the equation $u^2 + 6v^2 = 3$ has a solution in rational integers $u$, $v$. Consequently $\sqrt{-6}$ cannot be properly decomposed in our field. Similarly, neither 2 nor 3 can be properly decomposed in this field.

The number $4 - \theta^2 = 10$ too can be decomposed in two ways in $K(\sqrt{-6})$, namely as $10 = (2 + \sqrt{-6})(2 - \sqrt{-6})$ and $10 = 2 \cdot 5$, into factors that, as we see at once, cannot be properly decomposed any further. We can construct as many examples of this kind as we like.

\emph{In an algebraic field the theorem that integers decompose uniquely into indecomposable integral factors can thus fail.} But this only suggests the thought that in such a field \emph{numbers in the ordinary sense are not the simplest elements from which the theory of the laws of divisibility for the field has to be built.} And in fact numbers in a wider sense of the word, so-called \emph{\Example{34}ideal numbers}, have been introduced into this theory. They once again admit a \emph{unique} multiplicative decomposition into indecomposable elements, and only then can the theory in question be given a natural and simple form.\footnote{Kummer first created the concept and the name of ideal numbers in the theory of fields derived from roots of unity. (Cf. Journ. für Math. vol. 35 (1847), vol. 40 (1850); (Liouville) Journ. de Math. t. 16 (1851); Abh. der Berliner Akad. 1856.) Kronecker and Dedekind then developed this concept in general for arbitrary number fields. Dedekind set out his theory in the last supplement to the second and later editions of Dirichlet's Vorlesungen über Zahlentheorie; cf. also his papers in Bull. des sc. math. et astron. 1. sér. 11, 2. sér. 1 (1877); Abh. der Gött. Ges. d. Wiss. vol. 23 (1878), vol. 29 (1882). Kronecker first published his investigations in detail in the Festschrift for the fiftieth anniversary of Kummer's doctorate, Berlin 1882, reprinted in Journ. für Math. vol. 92.\par More detailed references on this subject can be found in Weber's Algebra, vol. II, p. 494 of the first edition, and also in Hilbert's Bericht über die Theorie der algebraischen Zahlkörper in Jahresber. der deutschen Math. Vereinig. vol. IV (1897). — Since this lecture was given, accounts of the theory of ideals have also appeared in the textbooks by P. Bachmann, Allgemeine Arithmetik der Zahlenkörper (Zahlentheorie, Teil V), B. G. Teubner, 1905, and by J. Sommer, Vorlesungen über Zahlentheorie, B. G. Teubner, 1907.}

\Pg{153}Let us first spell out more fully the reasons for introducing ideal numbers.

\setcounter{footnote}{0}\PaperStart{57}{§ 2. Ideals}
\SecTitle{§~2.}{Ideals.}

If two rational integers $a$, $b$, not both zero, have greatest common divisor $t$, then every number that comes from the linear form $ax + by$ by substituting arbitrary rational integral values for $x, y$ is divisible by $t$. Conversely, first $t$ itself and then every number divisible by $t$ can be represented in the form $ax + by$ with integral $x, y$. The set of all these $ax + by$ is thus identical with the set of all rational integers divisible by $t$ and can therefore serve in a sense as a picture of the divisor $t$. We denote this set of numbers by $(a, b)$, and at the same time this symbol is to stand for the greatest common divisor of $a$ and $b$. If in particular $a$, $b$ are coprime, then $(a, b)$ denotes the set of \emph{all} rational integers and, on the other hand, stands for unity.

In the same way we can characterize the greatest common divisor of arbitrarily many rational integers that are not all zero.

Suppose now that in a number field $K(\theta)$ we are given two integers $\alpha$, $\beta$ that are not both zero, and that $\tau$ is a common divisor of them. Then every number of the form $\alpha\lambda + \beta\mu$, with $\lambda$, $\mu$ standing here and in what follows for arbitrary integers in $K(\theta)$, is indeed divisible by $\tau$. But there need not always be a divisor $\tau$ of $\alpha$ and $\beta$ for which, conversely, this $\tau$ and with it all the numbers of the field divisible by $\tau$ can be represented in the form $\alpha\lambda + \beta\mu$.

Indeed, suppose, for example, that $\alpha, \beta$ are not both divisible by any integer in $K(\theta)$ apart from the units. Then only the units would come into consideration for $\tau$, and the question would be whether \Pg{154}every number in $K(\theta)$, and in particular the number $1$, can necessarily be represented in the form $\alpha\lambda + \beta\mu$. Now take, for example, the numbers $5$, $2 + \sqrt{-6}$ in the field $K(\sqrt{-6})$ we considered earlier. From
\FA{5-2}\[(2 + \sqrt{-6})\lambda + 5\mu = 1, \tag{2}\]
multiplying by $(2 - \sqrt{-6})/5$ would give
\[2\lambda + (2 - \sqrt{-6})\mu = \frac{2 - \sqrt{-6}}{5},\]
so the number $(2 - \sqrt{-6})/5$ with norm $\frac{2}{5}$ would have to be integral, which is impossible. Thus equation \FR{5-2}{(2)} has no solution in integers $\lambda$, $\mu$, even though $5$ and $2 + \sqrt{-6}$ have no common divisor other than units in this field. So here the set $(\alpha, \beta)$ of numbers of the form $\alpha\lambda + \beta\mu$, despite the apparently coprime $\alpha$, $\beta$, is not identical with the set of integers in $K(\theta)$.

Let us try to clear up why things in an algebraic field depart here from what they are in the field of rational numbers.

If a rational integer $g$ that is $\neq 0$ has two essentially different proper decompositions in the field of rational numbers,
\[g = aa^* = bb^*,\]
we conclude that each factor in one decomposition has a divisor other than $1$ in common with at least one factor in the other decomposition, so at least one of the inequalities
\[(a, b) \neq (1), \quad (a^*, b) \neq (1)\]
is sure to hold, where $(1)$ means the set of all rational integers. If, on the other hand, we are dealing with algebraic numbers ($\neq 0$), as in the example in $K(\sqrt{-6})$ given by
\[10 = (2 + \sqrt{-6})(2 - \sqrt{-6}) = 2 \cdot 5,\]
it would be wrong to conclude that $2 + \sqrt{-6}$, or at least $2 - \sqrt{-6}$\Sic{19}, has a divisor other than a unit in common with $5$ in $K(\sqrt{-6})$. Nevertheless, by what we have just seen, we have
\[(2 + \sqrt{-6}, 5) \neq (1) \text{ and likewise } (2 - \sqrt{-6}, 5) \neq (1);\]
here, in general, $(\gamma)$ is to mean the set of all numbers $\nu\gamma$ in the field with integral $\nu$, so that in particular $(1)$ means the set of all integers of the field.

This state of affairs leads us straight to consider in the field, alongside individual numbers such as $\alpha$, $\beta$ above, the sets $(\alpha, \beta)$ that we \Pg{155}get by collecting all the numbers of a form $\alpha\lambda + \beta\mu$. It then turns out that \emph{for such sets, once the appropriate definitions have been introduced, the laws of multiplicative number theory hold again in their original wording, the wording proper to the field of rational numbers.} It is sets of this kind that Dedekind introduced into number theory under the name \emph{ideals}.

If $\alpha_1$, $\alpha_2$, $\ldots$, $\alpha_h$ are arbitrary integers of a field $K(\theta)$, then by the \emph{ideal} they give rise to, written as the ideal
\[\mathfrak{a} = (\alpha_1, \alpha_2, \ldots, \alpha_h)\]
in $K(\theta)$, we mean the set of all numbers in $K(\theta)$ that can be represented in some way in the form
\[\mu_1\alpha_1 + \mu_2\alpha_2 + \cdots + \mu_h\alpha_h,\]
with $\mu_1$, $\mu_2$, $\ldots$, $\mu_h$ any integers in $K(\theta)$. In defining an ideal this way we will always assume without saying so that the numbers $\alpha_1$, $\alpha_2$, $\ldots$, $\alpha_h$ we start with are not all zero; thus every ideal is always to contain nonzero numbers as well.

We call two ideals
\[\mathfrak{a} = (\alpha_1, \alpha_2, \ldots, \alpha_h), \quad \mathfrak{b} = (\beta_1, \beta_2, \ldots, \beta_k)\]
equal when they consist of exactly the same set of numbers, that is, when every number of the one is contained in the other and conversely. For this, as we see at once, it is necessary and sufficient that each of the numbers $\beta_1$, $\beta_2$, $\ldots$, $\beta_k$ be in $\mathfrak{a}$ and that each of the numbers $\alpha_1$, $\alpha_2$, $\ldots$, $\alpha_h$ be in $\mathfrak{b}$.

The simplest case of an ideal is the set of all possible products $\mu\alpha$ of a single nonzero integer $\alpha$ of the field by arbitrary integers $\mu$ in the field:
\[\mathfrak{a} = (\alpha).\]
Such an ideal is called a \emph{\Example{32}principal ideal.}

The principal ideal $(1)$ is identical with the set of all integers of the field; we also denote it by $\mathfrak{o}$.

If two principal ideals $(\alpha)$, $(\beta)$ in the field are equal, then by what we have just said there must be two integers $\lambda$, $\mu$ in the field such that
\[\beta = \mu\alpha, \quad \alpha = \lambda\beta.\]
Then
\[\alpha = \lambda\mu\alpha\]
or
\[1 = \lambda\mu,\]
which can hold only if $\lambda$, $\mu$ are reciprocal units, \Pg{156}so that $\alpha$, $\beta$ are associated numbers. Equal principal ideals thus determine one and the same (nonzero) integer up to a unit factor.

An ideal formed from any number of given integers of the field can also be a principal ideal. In that case it defines the \emph{greatest common divisor} of the given numbers in just the same sense in which the concept occurs in the field of rational numbers. For if, say,
\[(\alpha_1, \alpha_2) = (\alpha),\]
there must be integers $\mu_1$, $\mu_2$, $\lambda_1$, $\lambda_2$ in the field such that
\[\alpha_1 = \mu_1\alpha, \quad \alpha_2 = \mu_2\alpha, \quad \alpha = \lambda_1\alpha_1 + \lambda_2\alpha_2.\]
Now from the first two of these equations it follows that $\alpha$ is a common divisor of $\alpha_1$, $\alpha_2$, and from the third that $\alpha$ is divisible by every common divisor of $\alpha_1$, $\alpha_2$. So together the three equations show that the ideal $(\alpha_1, \alpha_2)$ is exactly the set of all multiples of a certain so-called “greatest” common divisor of $\alpha_1$, $\alpha_2$.

\setcounter{footnote}{0}\PaperStart{58}{§ 3. Basis of an ideal}
\SecTitle{§~3.}{\Example{5}Basis of an ideal.}

For our further work on ideals we will take the example of a cubic field $K(\theta)$.

Starting from the geometric representation given in \Go{\Here-48}{Chap. IV, § 2} for the set of integers in $K(\theta)$, we can also get a geometric picture of an arbitrary ideal $\mathfrak{a} = (\alpha_1, \alpha_2, \ldots, \alpha_h)$ given in $K(\theta)$. Let
\[\omega = x\omega_1 + y\omega_2 + z\omega_3\]
be a basis form for the field $K(\theta)$. We interpret $x$, $y$, $z$ as parallel coordinates in space and denote by $\mathfrak{G}(\mathfrak{o})$ the lattice in $x$, $y$, $z$ that gives a geometric picture of \emph{all} the integers in $K(\theta)$. Then the set of all those points in $\mathfrak{G}(\mathfrak{o})$ that correspond specifically to the numbers of the ideal $\mathfrak{a}$ likewise forms a three-dimensional point lattice, $\mathfrak{G}(\mathfrak{a})$. Indeed, first, this set of points has the fundamental parallelogram property of a point lattice, since subtracting any two numbers of the ideal,
\[\begin{aligned} \alpha &= \mu_1\alpha_1 + \cdots + \mu_h\alpha_h = p\omega_1 + q\omega_2 + r\omega_3, \\ \alpha^* &= \mu_1^*\alpha_1 + \cdots + \mu_h^*\alpha_h = p^*\omega_1 + q^*\omega_2 + r^*\omega_3,\end{aligned}\]
gives a number
\[\alpha^* - \alpha = (p^* - p)\omega_1 + (q^* - q)\omega_2 + (r^* - r)\omega_3\]
that again belongs to the ideal in every case. And \Pg{157}second, the points of $\mathfrak{G}(\mathfrak{a})$ do not all lie in one plane. For if $\alpha$ denotes an arbitrary number $\neq 0$ in $\mathfrak{a}$, at any rate the three points of $\mathfrak{G}(\mathfrak{a})$ that correspond to the three numbers $\alpha\omega_1$, $\alpha\omega_2$, $\alpha\omega_3$, respectively (which are then evidently also in $\mathfrak{a}$), certainly do not lie in one plane with the origin, since the discriminant of those three numbers is given by
\[\Delta^2(\alpha\omega_1, \alpha\omega_2, \alpha\omega_3) = (\operatorname{Nm}\alpha)^2 \cdot \Delta^2(\omega_1, \omega_2, \omega_3),\]
and so is $\neq 0$.

So, in the way we have set out repeatedly, we can choose three points
\[C_1 = (p_1, q_1, r_1), \quad C_2 = (p_2, q_2, r_2), \quad C_3 = (p_3, q_3, r_3)\]
in $\mathfrak{G}(\mathfrak{a})$ in infinitely many ways so that from the tetrahedron $OC_1C_2C_3$ we can derive the whole lattice $\mathfrak{G}(\mathfrak{a})$ as the set of all points $S = (X, Y, Z)$ in $\mathfrak{G}(\mathfrak{o})$ for which the vector relation
\[OS = X \cdot OC_1 + Y \cdot OC_2 + Z \cdot OC_3\]
holds with rational integral $X$, $Y$, $Z$. Now let $\gamma_1$, $\gamma_2$, $\gamma_3$ be the integers in $K(\theta)$ corresponding respectively to the points $C_1$, $C_2$, $C_3$ in $\mathfrak{G}(\mathfrak{o})$, so that they belong to $\mathfrak{a}$ and are related to the basis elements $\omega_1$, $\omega_2$, $\omega_3$ of $K(\theta)$ by the equations
\FA{5-3}\[\begin{aligned} \gamma_1 &= p_1\omega_1 + q_1\omega_2 + r_1\omega_3, \\ \gamma_2 &= p_2\omega_1 + q_2\omega_2 + r_2\omega_3, \\ \gamma_3 &= p_3\omega_1 + q_3\omega_2 + r_3\omega_3.\end{aligned} \tag{3}\]
Then to every point $(X = P, Y = Q, Z = R)$ of the point lattice $\mathfrak{G}(\mathfrak{a})$ there corresponds a number in $\mathfrak{a}$, namely $P\gamma_1 + Q\gamma_2 + R\gamma_3$, and conversely each number of the ideal $\mathfrak{a}$ can be represented in the form
\[P\gamma_1 + Q\gamma_2 + R\gamma_3\]
with uniquely determined rational integral $P$, $Q$, $R$. This gives the theorem:

\AtKey{\Here-th-t-XXXVIII}XXXVIII. \emph{In an ideal of a cubic field three numbers can always be specified (in infinitely many ways) so that every number of the ideal can be represented as a homogeneous linear combination of them with rational integral coefficients, and in only one way.}

Three numbers in the ideal with the property just described are called a \emph{basis of the ideal.}

If the ideal is a principal ideal $(\alpha)$, the three products $\alpha\omega_1$, $\alpha\omega_2$, $\alpha\omega_3$ themselves form a basis of it. For since every integer $\mu$ of the field can be represented in the form
\[\mu = p\omega_1 + q\omega_2 + r\omega_3\]
\Pg{158}with rational integers $p$, $q$, $r$, we get for every number $\mu\alpha$ in $(\alpha)$ the representation
\[\mu\alpha = p \cdot \alpha\omega_1 + q \cdot \alpha\omega_2 + r \cdot \alpha\omega_3.\]

Let $\gamma_1$, $\gamma_2$, $\gamma_3$ be any three integers in $K(\theta)$ with nonzero discriminant. The set of all integers in $K(\theta)$ that can be represented in the form $P\gamma_1 + Q\gamma_2 + R\gamma_3$ with rational integral $P$, $Q$, $R$ — called the \emph{module} $[\gamma_1, \gamma_2, \gamma_3]$ — always gives a three-dimensional lattice contained in $\mathfrak{G}(\mathfrak{o})$. But such a set of numbers need not be an ideal. For if it is to be an ideal, then all the numbers $\mu_1\gamma_1 + \mu_2\gamma_2 + \mu_3\gamma_3$, where $\mu_1$, $\mu_2$, $\mu_3$ are \emph{arbitrary} integers in $K(\theta)$, not merely rational ones, must also belong to this ideal, and so must be representable in the form
\[P\gamma_1 + Q\gamma_2 + R\gamma_3\]
with rational integers $P$, $Q$, $R$. Thus, first of all, the numbers
\FA{5-4}\[\begin{array}{lll} \gamma_1\omega_1, & \gamma_2\omega_1, & \gamma_3\omega_1, \\ \gamma_1\omega_2, & \gamma_2\omega_2, & \gamma_3\omega_2, \\ \gamma_1\omega_3, & \gamma_2\omega_3, & \gamma_3\omega_3\end{array} \tag{4}\]
must also be representable in this form. But this last condition is sufficient as well for the module $[\gamma_1, \gamma_2, \gamma_3]$ to be an ideal. For once it holds, \emph{every} number
\[\mu_1\gamma_1 + \mu_2\gamma_2 + \mu_3\gamma_3\]
can be represented in the form in question, since it can be expressed as a homogeneous linear combination of the nine numbers \FR{5-4}{(4)} with rational integral coefficients.

\setcounter{footnote}{0}\PaperStart{59}{§ 4. Norm of an ideal}
\SecTitle{§~4.}{\Example{47}Norm of an ideal.}

If for a given ideal $\mathfrak{a}$ we form the discriminant of a basis $\gamma_1$, $\gamma_2$, $\gamma_3$ of the ideal, as represented in the expressions \FR{5-3}{(3)}, we get
\FA{5-5}\[\Delta^2(\gamma_1, \gamma_2, \gamma_3) = \begin{vmatrix} \gamma_1, & \gamma_2, & \gamma_3 \\ \gamma_1', & \gamma_2', & \gamma_3' \\ \gamma_1'', & \gamma_2'', & \gamma_3'' \end{vmatrix}^2 = \Delta^2(\omega_1, \omega_2, \omega_3) \cdot \begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix}^2. \tag{5}\]
Thus this discriminant is the product of the discriminant of the field and the square of the determinant
\Pg{159}\[\begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix}.\]
The absolute value of this last determinant, which, as we will see in a moment, does not depend on the choice of basis $\gamma_1$, $\gamma_2$, $\gamma_3$ in $\mathfrak{a}$, we call the \emph{norm of the ideal} $\mathfrak{a}$, written $\operatorname{Nm}\mathfrak{a}$.

If $\mathfrak{a}$ is a principal ideal, $= (\alpha)$, we can take (cf. \Go{\Here-58}{§ 3})
\FA{5-6}\[\gamma_1 = \alpha\omega_1, \quad \gamma_2 = \alpha\omega_2, \quad \gamma_3 = \alpha\omega_3 \tag{6}\]
as a basis for it, and then we have
\FA{5-7}\[\Delta^2(\gamma_1, \gamma_2, \gamma_3) = \Delta^2(\omega_1, \omega_2, \omega_3) \cdot (\alpha\alpha'\alpha'')^2 = \Delta^2(\omega_1, \omega_2, \omega_3) \cdot (\operatorname{Nm}\alpha)^2. \tag{7}\]
So the norm of a principal ideal $(\alpha)$ is equal, apart perhaps from the sign (since the norm of an ideal is always positive), to the norm of the number $\alpha$ that gives rise to the principal ideal. This justifies using the word “norm” here for ideals as well.

The norm of an ideal $\mathfrak{a}$ has a simple geometric meaning: \emph{it is equal to the volume of the fundamental parallelepiped in the lattice $\mathfrak{G}(\mathfrak{a})$ that represents the numbers of the ideal $\mathfrak{a}$,} — with the fundamental parallelepiped of the lattice $\mathfrak{G}(\mathfrak{o})$ that represents the set of all integers of the field taken as the unit of volume. Indeed, if, as in \Go{\Here-58}{§ 3}, we denote the coordinates underlying the lattice $\mathfrak{G}(\mathfrak{o})$ by $x$, $y$, $z$ and those for $\mathfrak{G}(\mathfrak{a})$ by $X$, $Y$, $Z$, then, with the other notation we used in \Go{\Here-58}{§ 3}, we have
\FA{5-8}\[\begin{aligned} x &= p_1X + p_2Y + p_3Z, \\ y &= q_1X + q_2Y + q_3Z, \\ z &= r_1X + r_2Y + r_3Z,\end{aligned} \tag{8}\]
and consequently the volume of the fundamental parallelepiped of $\mathfrak{G}(\mathfrak{a})$, computed in the coordinates $x$, $y$, $z$, is
\[\iiint dx\,dy\,dz = \left|\frac{d(x, y, z)}{d(X, Y, Z)}\right| \iiint dX\,dY\,dZ = abs \begin{vmatrix} p_1, & p_2, & p_3 \\ q_1, & q_2, & q_3 \\ r_1, & r_2, & r_3 \end{vmatrix} = \operatorname{Nm}\mathfrak{a}.\]
If we recall a pertinent remark in \Go{\Here-39}{Chap. III, § 13} (\Go{\Here-p-88}{p. 88}), we can also express this fact by saying that $\operatorname{Nm}\mathfrak{a}$ \emph{equals the number of lattice points in $\mathfrak{G}(\mathfrak{o})$ that belong to the region}
\[0 \leq X < 1, \quad 0 \leq Y < 1, \quad 0 \leq Z < 1\]
\emph{of the fundamental parallelepiped of $\mathfrak{G}(\mathfrak{a})$.} In view of this, we \Pg{160}can also call the \emph{reciprocal} of $\operatorname{Nm}\mathfrak{a}$ the \emph{density of the ideal} $\mathfrak{a}$ (scil. relative to the ideal $\mathfrak{o}$).

\setcounter{footnote}{0}\PaperStart{60}{§ 5. Equivalent ideals. Ideal classes}
\SecTitle{§~5.}{\Example{3}Equivalent ideals. \Example{35}Ideal classes.}

If for two ideals $\mathfrak{a}$, $\mathfrak{b}$ in the cubic field $K(\theta)$ under consideration we can specify basis elements $\alpha_1$, $\alpha_2$, $\alpha_3$ and $\beta_1$, $\beta_2$, $\beta_3$, respectively, that are proportional to one another, so that
\[\frac{\alpha_1}{\beta_1} = \frac{\alpha_2}{\beta_2} = \frac{\alpha_3}{\beta_3},\]
we call the ideals $\mathfrak{a}$, $\mathfrak{b}$ \emph{equivalent} and write this as
\[\mathfrak{a} \sim \mathfrak{b}.\]
Then for any basis $\alpha_1^*$, $\alpha_2^*$, $\alpha_3^*$ in $\mathfrak{a}$ we can specify a basis $\beta_1^*$, $\beta_2^*$, $\beta_3^*$ in $\mathfrak{b}$ such that the elements of the one are proportional to the elements of the other — and this is what makes the concept of equivalence independent of the choice of a particular pair of corresponding bases in the ideals. For the basis $\alpha_1^*$, $\alpha_2^*$, $\alpha_3^*$ must come from $\alpha_1$, $\alpha_2$, $\alpha_3$ by a homogeneous linear substitution with rational integral coefficients and determinant $\pm 1$. The same unimodular substitution, applied to $\beta_1$, $\beta_2$, $\beta_3$, gives three numbers $\beta_1^*$, $\beta_2^*$, $\beta_3^*$ that will again form a basis of $\mathfrak{b}$. Now if, as assumed, we have, say,
\FA{5-9}\[\beta_1 = \chi\alpha_1, \quad \beta_2 = \chi\alpha_2, \quad \beta_3 = \chi\alpha_3, \tag{9}\]
with $\chi$ denoting a number $(\neq 0)$ in $K(\theta)$, then in agreement with our claim it follows at once that
\[\beta_1^* = \chi\alpha_1^*, \quad \beta_2^* = \chi\alpha_2^*, \quad \beta_3^* = \chi\alpha_3^*.\]

Two principal ideals $(\alpha)$, $(\beta)$ in the field $K(\theta)$ are always equivalent. For from a basis $\omega_1$, $\omega_2$, $\omega_3$ of the field we get bases of the two principal ideals in the form $\alpha\omega_1$, $\alpha\omega_2$, $\alpha\omega_3$ and $\beta\omega_1$, $\beta\omega_2$, $\beta\omega_3$, from which the proportionality of these two bases, with quotient $\chi = (\beta/\alpha)$, is clear at once. Thus \emph{an arbitrary principal ideal in the field is equivalent to the principal ideal} $(1)$.

There is another way to define equivalence of ideals, one that sheds a clearer light on the concept.

The set of numbers in the ideal $\mathfrak{a}$ or $\mathfrak{b}$ is represented using a basis $\alpha_1$, $\alpha_2$, $\alpha_3$ in $\mathfrak{a}$ or a basis $\beta_1$, $\beta_2$, $\beta_3$ in $\mathfrak{b}$ in the form
\Pg{161}\FA{5-10}\[\left.\begin{aligned}{}& X\alpha_1 + Y\alpha_2 + Z\alpha_3 \\ \text{or}\qquad & \\ & X\beta_1 + Y\beta_2 + Z\beta_3 \end{aligned}\right\}, \tag{10}\]
where $X$, $Y$, $Z$ run independently through all rational integral values. If, then, the two ideals $\mathfrak{a}$, $\mathfrak{b}$ are equivalent, and accordingly certain of their bases, say $\alpha_1$, $\alpha_2$, $\alpha_3$ and $\beta_1$, $\beta_2$, $\beta_3$, are connected by the relations \FR{5-9}{(9)}, we see from \FR{5-10}{(10)} that for any number $\alpha$ in $\mathfrak{a}$ there is then a number $\beta$ in $\mathfrak{b}$ such that $\beta/\alpha$ is equal to the proportionality factor $\chi$ specified in \FR{5-9}{(9)}. Now imagine $\chi$, which may be any number in the field, represented as the quotient of two integers of the field, $= \mu/\nu$. Then we have
\[\nu\beta = \mu\alpha,\]
that is, \emph{the set of products of all the numbers of the ideal $\mathfrak{a}$ by the number $\mu$ is identical with the set of products of all the numbers of the ideal $\mathfrak{b}$ by the number $\nu$.}

By the \emph{product $\mu\mathfrak{a}$ of an ideal}
\[\mathfrak{a} = (\alpha_1, \alpha_2, \ldots, \alpha_h)\]
\emph{by a nonzero integer $\mu$ of the field} we now mean the set of all products of $\mu$ by the numbers of the ideal $\mathfrak{a}$. It is easy to see that this set is also an ideal in the field, namely the ideal that comes from the numbers $\mu\alpha_1$, $\mu\alpha_2$, $\ldots$, $\mu\alpha_h$.

Thus given two equivalent ideals $\mathfrak{a}$, $\mathfrak{b}$ we can always specify two nonzero integers $\mu$, $\nu$ such that
\FA{5-11}\[\nu\mathfrak{b} = \mu\mathfrak{a}. \tag{11}\]
Conversely, two ideals $\mathfrak{a}$, $\mathfrak{b}$ related in this way are always equivalent to one another; for any basis of $\mathfrak{a}$ then gives at once a basis of $\mathfrak{b}$ whose elements are proportional to the corresponding ones. \emph{Equivalence of ideals can thus be defined by this relation \FR{5-11}{(11)}.}

It is immediately clear that \emph{two ideals equivalent to the same third ideal are also equivalent to each other.} This suggests dividing all ideals of a field into sets of mutually equivalent ideals. Such a set is called a \emph{class of ideals.}

\emph{All the principal ideals of a field evidently form an ideal class of their own,} — the so-called \emph{principal class.}

\setcounter{footnote}{0}\PaperStart{61}{§ 6. Finiteness of the number of ideal classes}
\SecTitle{\Pg{162}§~6.}{Finiteness of the number of ideal classes.}

\AtKey{\Here-th-t-XXXIX}XXXIX. \emph{The number of all ideal classes in an algebraic number field is finite.}

We will prove this theorem using considerations from the geometry of numbers already worked out in \Go{\Here-C3}{Chap. III}, keeping before us, as before, the example of a cubic field $K(\theta)$.

Let $D$ be the discriminant, and $\omega_1$, $\omega_2$, $\omega_3$ a basis of $K(\theta)$. Consider an arbitrary ideal $\mathfrak{a}$ in $K(\theta)$, and let $\gamma_1$, $\gamma_2$, $\gamma_3$ be a basis of $\mathfrak{a}$. Then all the numbers in $\mathfrak{a}$ are given by the form
\FA{5-12}\[\Xi = \gamma_1 X + \gamma_2 Y + \gamma_3 Z \tag{12}\]
with rational integral $X$, $Y$, $Z$, and the numbers conjugate to them are represented by the respective forms
\FA{5-12p}\[\Eta = \gamma_1' X + \gamma_2' Y + \gamma_3' Z, \tag{12$'$}\]
\FA{5-12pp}\[\Zeta = \gamma_1'' X + \gamma_2'' Y + \gamma_3'' Z, \tag{12$''$}\]
in each case with the same values of the variables. To the three forms \FR{5-12}{(12)}, \FR{5-12p}{(12$'$)}, \FR{5-12pp}{(12$''$)}, whose determinant is
\[\Delta(\gamma_1, \gamma_2, \gamma_3) = \pm \sqrt{D} \cdot \operatorname{Nm} \mathfrak{a}\]
(see Eq. \FR{5-5}{(5)}), we apply Theorem \Go{\Here-th-t-XVIIp}{XVII$'$} (\Go{\Here-p-80}{p. 80}) or Theorem \Go{\Here-th-t-XVIIIp}{XVIII$'$} (\Go{\Here-p-82}{p. 82}) according as $D$ is positive or negative. We can then find a nonzero number
\[\gamma = \gamma_1 P + \gamma_2 Q + \gamma_3 R\]
in the ideal $\mathfrak{a}$ that, together with its conjugates $\gamma'$, $\gamma''$, satisfies the inequality
\FA{5-13}\[|\gamma\gamma'\gamma''| < \varpi \, |\sqrt{D}| \operatorname{Nm} \mathfrak{a}, \tag{13}\]
where the numerical factor $\varpi$ is to be taken as $2/9$ or $8/9\pi$ according as $D$ is positive or negative.

Beside the ideal $\mathfrak{a}$ we now set the principal ideal $(\gamma)$ that comes from the number $\gamma$, with basis $\gamma\omega_1$, $\gamma\omega_2$, $\gamma\omega_3$. All the numbers in $(\gamma)$ and their respective conjugates are then given by the respective forms
\FA{5-14}\[\bar{\xi} = \gamma(\omega_1 \bar{x} + \omega_2 \bar{y} + \omega_3 \bar{z}), \tag{14}\]
\FA{5-14p}\[\bar{\eta} = \gamma'(\omega_1' \bar{x} + \omega_2' \bar{y} + \omega_3' \bar{z}), \tag{14$'$}\]
\FA{5-14pp}\[\bar{\zeta} = \gamma''(\omega_1'' \bar{x} + \omega_2'' \bar{y} + \omega_3'' \bar{z}), \tag{14$''$}\]
with rational integral $\bar{x}$, $\bar{y}$, $\bar{z}$.

\Pg{163}In the point lattice $\mathfrak{G}(\mathfrak{o})$ we now pick out the two point lattices $\mathfrak{G}(\mathfrak{a})$, $\mathfrak{G}(\gamma)$ contained in it, which represent the ideals $\mathfrak{a}$, $(\gamma)$, respectively. The first is referred by the equations \FR{5-12}{(12)}, \FR{5-12p}{(12$'$)}, \FR{5-12pp}{(12$''$)} to a fundamental parallelepiped
\FA{5-15}\[0 \leq X < 1, \quad 0 \leq Y < 1, \quad 0 \leq Z < 1, \tag{15}\]
the second by the equations \FR{5-14}{(14)}, \FR{5-14p}{(14$'$)}, \FR{5-14pp}{(14$''$)} to a fundamental parallelepiped
\FA{5-16}\[0 \leq \bar{x} < 1, \quad 0 \leq \bar{y} < 1, \quad 0 \leq \bar{z} < 1. \tag{16}\]
Since all the numbers of the ideal $(\gamma)$ also belong to $\mathfrak{a}$, the lattice $\mathfrak{G}(\gamma)$ is contained in the lattice $\mathfrak{G}(\mathfrak{a})$. Now $\mathfrak{G}(\gamma)$ may coincide completely with $\mathfrak{G}(\mathfrak{a})$. If it does not, then by the method given in \Go{\Here-40}{Chap. III, § 14} we can \emph{adapt} the denser lattice $\mathfrak{G}(\mathfrak{a})$, with its greater number of points, to the lattice $\mathfrak{G}(\gamma)$ whose points are more sparsely scattered through space. That is, for the \emph{containing} lattice $\mathfrak{G}(\mathfrak{a})$ we can always replace $X$, $Y$, $Z$ by new variables $\bar{X}$, $\bar{Y}$, $\bar{Z}$ in a uniquely determined way, by a homogeneous linear substitution with rational integral coefficients and determinant $\pm 1$, so that they are related to $\bar{x}$, $\bar{y}$, $\bar{z}$ by equations
\FA{5-17}\[\begin{aligned} \bar{X} &= l_1 \bar{x} + {} & l_2 \bar{y} + {} & & l_3 \bar{z}, \\ \bar{Y} &= & m_2 \bar{y} + {} & & m_3 \bar{z}, \\ \bar{Z} &= & & & n_3 \bar{z}\phantom{,},\end{aligned} \tag{17}\]
where $l_1$, $l_2$, $m_2$, $l_3$, $m_3$, $n_3$ are rational integers and moreover the conditions
\FA{5-18}\[l_1 > 0, \quad m_2 > 0, \quad n_3 > 0 \tag{18}\]
and
\FA{5-19}\[0 \leq \frac{l_2}{m_2} < 1, \quad 0 \leq \frac{l_3}{n_3} < 1, \quad 0 \leq \frac{m_3}{n_3} < 1 \tag{19}\]
are satisfied.

Now let $\bar{\gamma}_1$, $\bar{\gamma}_2$, $\bar{\gamma}_3$ be the basis of $\mathfrak{a}$ that underlies the lattice coordinates $\bar{X}$, $\bar{Y}$, $\bar{Z}$ in the way we have described. Then for any two systems of rational values $(\bar{X}, \bar{Y}, \bar{Z})$, $(\bar{x}, \bar{y}, \bar{z})$ linked by equations \FR{5-17}{(17)}, the relation
\FA{5-20}\[\bar{\gamma}_1 \bar{X} + \bar{\gamma}_2 \bar{Y} + \bar{\gamma}_3 \bar{Z} = \gamma\omega_1 \bar{x} + \gamma\omega_2 \bar{y} + \gamma\omega_3 \bar{z} \tag{20}\]
holds, for the coefficients of $\bar{x}$, $\bar{y}$, $\bar{z}$ must agree on the two sides. From this equation and its two counterparts in the fields conjugate to $K(\theta)$, taking \FR{5-17}{(17)} into account, we get by the theorem on multiplication of determinants
\FA{5-21}\[\Delta(\bar{\gamma}_1, \bar{\gamma}_2, \bar{\gamma}_3) \cdot l_1 m_2 n_3 = \Delta(\gamma\omega_1, \gamma\omega_2, \gamma\omega_3). \tag{21}\]
\Pg{164}Now
\[\begin{gathered} \Delta(\bar{\gamma}_1, \bar{\gamma}_2, \bar{\gamma}_3) = \pm \Delta(\gamma_1, \gamma_2, \gamma_3) = \pm \sqrt{D} \cdot \operatorname{Nm} \mathfrak{a}, \\ \Delta(\gamma\omega_1, \gamma\omega_2, \gamma\omega_3) = \pm \gamma\gamma'\gamma'' \cdot \sqrt{D};\end{gathered}\]
so \FR{5-21}{(21)} gives
\[l_1 m_2 n_3 = \pm \frac{\gamma\gamma'\gamma''}{\operatorname{Nm} \mathfrak{a}},\]
and by \FR{5-13}{(13)} this gives
\[l_1 m_2 n_3 < \varpi \, |\sqrt{D}|.\]
This last inequality shows that \emph{for a given $D$ there can be only finitely many combinations of values, first for the positive rational integers $l_1$, $m_2$, $n_3$ in \FR{5-17}{(17)} and then, by \FR{5-19}{(19)}, for the remaining coefficients in equations \FR{5-17}{(17)} as well.} Thus for a given $D$ there are altogether only finitely many possibilities from the outset for the substitution \FR{5-17}{(17)}.

Now imagine forming the reciprocal substitution to \FR{5-17}{(17)}, which expresses the variables $\bar{x}$, $\bar{y}$, $\bar{z}$ in terms of $\bar{X}$, $\bar{Y}$, $\bar{Z}$, and then using this substitution in the relation \FR{5-20}{(20)} to express the quantities $\bar{\gamma}_1/\gamma$, $\bar{\gamma}_2/\gamma$, $\bar{\gamma}_3/\gamma$ in terms of $\omega_1$, $\omega_2$, $\omega_3$. The former are then expressed as homogeneous linear combinations of the latter, with coefficients that are definite rational expressions in the quantities $l_1$, $l_2$, $\ldots$, $n_3$. It follows that \emph{there are only finitely many possibilities here for the quantities $\bar{\gamma}_1/\gamma$, $\bar{\gamma}_2/\gamma$, $\bar{\gamma}_3/\gamma$ as well, and consequently for their ratios $\bar{\gamma}_1 : \bar{\gamma}_2 : \bar{\gamma}_3$ in the field $K(\theta)$.}

Thus we find that \emph{every ideal $\mathfrak{a}$ of a cubic field $K(\theta)$ has a basis form $\bar{\gamma}_1 \bar{X} + \bar{\gamma}_2 \bar{Y} + \bar{\gamma}_3 \bar{Z}$ for which the ratios $\bar{\gamma}_1 : \bar{\gamma}_2 : \bar{\gamma}_3$ have from the outset only a finite number of possibilities, determined by the field.} Now each conceivable system of values of these ratios corresponds to at most one ideal class in $K(\theta)$, if to any at all. It follows that \emph{the number of ideal classes in $K(\theta)$ is finite.}

\setcounter{footnote}{0}\PaperStart{62}{§ 7. Example}
\SecTitle{§~7.}{Example.}

The proof we have found here for Theorem \Go{\Here-th-t-XXXIX}{XXXIX} also gives us, in each particular case, the means we need \emph{to list all the ideal classes that actually exist in a given field.} We will illustrate this here with examples of \emph{quadratic fields}.

Reasoning along the same lines as in \Go{\Here-61}{§ 6} \Pg{165}for a cubic field, we can establish the following fact for a quadratic field. Let $D$ be the discriminant and let $\omega_1$, $\omega_2$ be a basis of the field. If $\mathfrak{a}$ is any ideal in the field, then there are always in $\mathfrak{a}$ a number $\gamma$ and a basis $\bar{\gamma}_1$, $\bar{\gamma}_2$ such that, identically in $\bar{x}$, $\bar{y}$,
\FA{5-22}\[\bar{\gamma}_1(l_1\bar{x} + l_2\bar{y}) + \bar{\gamma}_2 \cdot m_2\bar{y} = \gamma(\omega_1\bar{x} + \omega_2\bar{y}) \tag{22}\]
holds, while $l_1$, $l_2$, $m_2$ are rational integers satisfying the inequalities
\FA{5-23}\[l_1 > 0, \quad m_2 > 0, \tag{23}\]
\FA{5-24}\[0 \leq l_2 < m_2, \tag{24}\]
\FA{5-25}\[l_1 m_2 < \varpi \left| \sqrt{D} \right|, \tag{25}\]
with $\varpi = \frac{1}{2}$ or $= 2/\pi$, according as $D > 0$ or $< 0$. It then follows from \FR{5-22}{(22)} that
\FA{5-26}\[\frac{\bar{\gamma}_2}{\bar{\gamma}_1} = \frac{-l_2\omega_1 + l_1\omega_2}{m_2\omega_1}. \tag{26}\]

We should add that inequality \FR{5-25}{(25)} comes from theorems analogous to \Go{\Here-th-t-XVIIp}{XVII$'$} and XVIII$'$. They read as follows:

\AtKey{\Here-th-t-XL}XL. \emph{Given two linear forms $\xi$, $\eta$ in two variables, with real coefficients and nonzero determinant $\Delta$, we can always find rational integer values of the variables, not both zero, for which $|\xi\eta| < \frac{1}{2}|\Delta|$.}

\emph{Given two linear forms $\xi$, $\eta$ in two variables, with complex conjugate coefficients and nonzero determinant $\Delta$, we can always find rational integer values of the variables, not both zero, for which $|\xi\eta| < \frac{2}{\pi}|\Delta|$.}

(The first of these theorems was treated in \Go{\Here-18}{Chap. II § 6} and the following sections; the second follows as a special case of the general Theorem \Go{\Here-th-t-VII}{VII} in \Go{\Here-C2}{Chap. II}, with the ellipse $|\xi| = |\eta| \leq 1$ as the gauge figure.)

Let us now look in particular at the quadratic field $K(i)$ of the fourth roots of unity and the quadratic field $K(j)$ of the third roots of unity. They are defined, respectively, by a root of each of the equations
\[i^2 + 1 = 0, \quad j^2 + j + 1 = 0.\]
We apply the fact stated above to these fields.

For the field $K(i)$ the number denoted by $d$ in \Go{\Here-56}{§ 1} of this chapter is $= -1$, so $\frac{1}{4}(d - 1)$ is not integral. Hence $1$, $i = \sqrt{-1}$ form a basis of this field, and its discriminant \Pg{166}is therefore
\[D = \begin{vmatrix} 1, & i \\ 1, & -i \end{vmatrix}^2 = -4.\]
Consequently \FR{5-25}{(25)} gives here
\[l_1 m_2 < \frac{4}{\pi} < 2,\]
so that by \FR{5-23}{(23)}, \FR{5-24}{(24)} we have
\[l_1 = 1, \quad m_2 = 1, \quad l_2 = 0.\]
\emph{Every ideal in $K(i)$ therefore has a basis $\bar{\gamma}_1$, $\bar{\gamma}_2$ for which we have} (cf. 26)
\[\frac{\bar{\gamma}_2}{\bar{\gamma}_1} = \frac{\omega_2}{\omega_1} = i,\]
\emph{so this basis is proportional to the basis $\omega_1$, $\omega_2$ of the field; thus every ideal in $K(i)$ is a principal ideal.}

For the field $K(j)$ we find $d = -3$, and here $\frac{1}{4}(d - 1)$ is integral. So $1$, $\sqrt{-3}$ do not suffice for a basis in $K(j)$, but $1, j = \frac{-1 + \sqrt{-3}}{2}$ do. Consequently for $K(j)$ we have
\[D = \begin{vmatrix} 1, & j \\ 1, & j^2 \end{vmatrix}^2 = -3,\]
and so \FR{5-25}{(25)} becomes
\[l_1 m_2 < \frac{2\sqrt{3}}{\pi} < 2,\]
from which, using \FR{5-23}{(23)}, \FR{5-24}{(24)}, we again get
\[l_1 = 1, \quad m_2 = 1, \quad l_2 = 0.\]
\emph{Thus every ideal in $K(j)$ has a basis $\bar{\gamma}_1$, $\bar{\gamma}_2$ with the property that}
\[\frac{\bar{\gamma}_2}{\bar{\gamma}_1} = \frac{\omega_2}{\omega_1} = j\]
\emph{holds, and is therefore always a principal ideal.}

Thus the fields $K(i)$, $K(j)$ contain no ideals other than principal ideals. \emph{In each of these fields, then, the notion of the greatest common divisor arises in just the same way as in the field of rational numbers.} For if $\alpha_1$, $\alpha_2$ are any two integers, not both zero, in the field $K(i)$ or in the field $K(j)$, the ideal $(\alpha_1, \alpha_2)$ of the field in question is, by what we have said, always a principal ideal, say $= (\alpha)$. There must therefore be integers $\lambda_1$, $\lambda_2$, $\mu_1$, $\mu_2$ in the field such that
\[\alpha = \lambda_1\alpha_1 + \lambda_2\alpha_2, \quad \alpha_1 = \mu_1\alpha, \quad \alpha_2 = \mu_2\alpha.\]
\Pg{167}From these relations it follows that $\alpha$ is a common divisor of $\alpha_1$ and $\alpha_2$, and that every common divisor of $\alpha_1$, $\alpha_2$ is also a divisor of $\alpha$; thus $\alpha$ is the “greatest” common divisor of $\alpha_1$, $\alpha_2$. \emph{So in the field $K(i)$ as well as in the field $K(j)$ the integers obey laws of divisibility analogous to those for the rational integers, and consequently also the law that integers can be decomposed uniquely into products of indecomposable numbers.}

\setcounter{footnote}{0}\PaperStart{63}{§ 8. Multiplication of ideals}
\SecTitle{§~8.}{Multiplication of ideals.}

We now resume the general theory for an arbitrary field $K(\theta)$.

By the \emph{product $\mathfrak{a}\mathfrak{b}$ of the two ideals}
\FA{5-27}\[\mathfrak{a} = (\alpha_1, \alpha_2, \ldots, \alpha_h), \quad \mathfrak{b} = (\beta_1, \beta_2, \ldots, \beta_k) \tag{27}\]
in the field we mean the following ideal:
\[\begin{aligned}{}&\mathfrak{a}\mathfrak{b} = \\ &(\alpha_1\beta_1, \alpha_2\beta_1, \ldots, \alpha_h\beta_1, \alpha_1\beta_2, \alpha_2\beta_2, \ldots, \alpha_h\beta_2, \ldots, \alpha_1\beta_k, \alpha_2\beta_k, \ldots, \alpha_h\beta_k).\end{aligned}\]
It thus contains precisely the products of a number in $\mathfrak{a}$ and a number in $\mathfrak{b}$, and all sums of such products.

It is clear that the ideal $\mathfrak{a}\mathfrak{b}$ as defined here does not depend on the choice of the numbers in $\mathfrak{a}$ and $\mathfrak{b}$ that served to specify those ideals.

It is plain how to extend this definition to products of arbitrarily many ideals. It is also clear what we mean by the \emph{power of an ideal} with a positive integral exponent.

For ideal multiplication as just defined, \emph{the associative law} and \emph{the commutative law} hold, as we see at once:
\[\begin{gathered} (\mathfrak{a}\mathfrak{b}) \cdot \mathfrak{c} = \mathfrak{a} \cdot (\mathfrak{b}\mathfrak{c}), \\ \mathfrak{a}\mathfrak{b} = \mathfrak{b}\mathfrak{a}.\end{gathered}\]

Using \FR{5-27}{(27)}, we also define $(\mathfrak{a}, \mathfrak{b})$ to be the following ideal:
\[(\mathfrak{a}, \mathfrak{b}) = (\alpha_1, \alpha_2, \ldots, \alpha_h, \beta_1, \beta_2, \ldots, \beta_k).\]
The two laws just stated for multiplication of ideals are then joined by a \emph{distributive law}, since
\FA{5-28}\[(\mathfrak{a}, \mathfrak{b}) \cdot \mathfrak{c} = (\mathfrak{a}\mathfrak{c}, \mathfrak{b}\mathfrak{c}). \tag{28}\]

It evidently comes to the same thing whether we multiply \Pg{168}an ideal by an integer $\alpha$ $(\neq 0)$ or by the principal ideal $(\alpha)$ arising from that number (cf. \Go{\Here-60}{§ 5}).

\AtKey{\Here-th-t-XLI}XLI. \emph{Every ideal is unchanged when we multiply it by the principal ideal $(1)$.}

This theorem is clear from the outset; but its converse also holds, which is very important. It reads:

\AtKey{\Here-th-t-XLIp}XLI$'$. \emph{From an ideal relation}
\FA{5-29}\[\mathfrak{a}\mathfrak{b} = \mathfrak{a} \tag{29}\]
\emph{it necessarily follows that}
\[\mathfrak{b} = (1).\]
(Here, as always [cf. \Go{\Here-57}{§ 2}], we keep to the requirement that an ideal always contains numbers other than zero as well.)

For simplicity we again take the field before us to be cubic. We can further suppose that the ideals $\mathfrak{a}$ and $\mathfrak{b}$ are specified, in particular, by the bases $\alpha_1$, $\alpha_2$, $\alpha_3$ and $\beta_1$, $\beta_2$, $\beta_3$, respectively. Then \FR{5-29}{(29)} means that every number $\alpha$ in $\mathfrak{a}$ can be written as a linear combination of the nine numbers $\alpha_1\beta_1$, $\alpha_2\beta_1$, $\ldots$, $\alpha_3\beta_3$, with coefficients that are integers in the field. If we now collect in this expression the terms with $\alpha_1$, with $\alpha_2$, and with $\alpha_3$, we get $\alpha$ as a linear combination of the numbers $\alpha_1$, $\alpha_2$, $\alpha_3$ with coefficients that are numbers in $\mathfrak{b}$. Thus we have, in particular,
\[\begin{aligned} \alpha_1 &= \beta_{11}\alpha_1 + \beta_{12}\alpha_2 + \beta_{13}\alpha_3, \\ \alpha_2 &= \beta_{21}\alpha_1 + \beta_{22}\alpha_2 + \beta_{23}\alpha_3, \\ \alpha_3 &= \beta_{31}\alpha_1 + \beta_{32}\alpha_2 + \beta_{33}\alpha_3,\end{aligned}\]
where $\beta_{11}$, $\beta_{12}$, $\ldots$, $\beta_{33}$ denote certain numbers in $\mathfrak{b}$. The determinant of these equations, which are homogeneous in $\alpha_1$, $\alpha_2$, $\alpha_3$, must therefore vanish:
\[\begin{vmatrix} \beta_{11} - 1, & \beta_{12}, & \beta_{13} \\ \beta_{21}, & \beta_{22} - 1, & \beta_{23} \\ \beta_{31}, & \beta_{32}, & \beta_{33} - 1 \end{vmatrix} = 0.\]
Now imagine expanding this determinant and putting the term $1$ by itself on the right of the resulting equation. The equation then says that $1$ is a number in $\mathfrak{b}$. But then \emph{every} integer of the field, as the product of itself and $1$, is a number in $\mathfrak{b}$, so
\[\mathfrak{b} = (1).\]

Theorems \Go{\Here-th-t-XLI}{XLI} and \Go{\Here-th-t-XLIp}{XLI$'$} admit a further, substantial generalization, as follows:

\AtKey{\Here-th-t-XLII}\Pg{169}XLII. \emph{If}
\[\mathfrak{a} = \mathfrak{b}\]
\emph{and $\mathfrak{c}$ is an arbitrary ideal in the field, then also}
\[\mathfrak{a}\mathfrak{c} = \mathfrak{b}\mathfrak{c}.\]

This fact is clear at once. But we can also prove its converse:

\AtKey{\Here-th-t-XLIIp}XLII$'$. \emph{From}
\FA{5-30}\[\mathfrak{a}\mathfrak{c} = \mathfrak{b}\mathfrak{c} \tag{30}\]
\emph{it follows that}
\[\mathfrak{a} = \mathfrak{b}.\]
(The ideals $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$ here correspond in \FR{5-29}{(29)} to $\mathfrak{b}$, $(1)$, $\mathfrak{a}$, respectively.)

In proving this last theorem we will distinguish three cases:

1\textsuperscript{0}. \emph{Let $\mathfrak{c}$ be a principal ideal, $= (\gamma)$.} Then
\[\mathfrak{a}(\gamma) = \mathfrak{b}(\gamma)\]
means that for every number $\alpha$ in $\mathfrak{a}$ there is a number $\beta$ in $\mathfrak{b}$, and for every number $\beta$ in $\mathfrak{b}$ there is a number $\alpha$ in $\mathfrak{a}$, such that
\[\alpha\gamma = \beta\gamma,\]
and hence
\[\alpha = \beta.\]
But this means that
\[\mathfrak{a} = \mathfrak{b}.\]

2\textsuperscript{0}. \emph{Let $\mathfrak{c}$ be an arbitrary ideal, but let at least one of the ideals $\mathfrak{a}$, $\mathfrak{b}$ be a principal ideal, say $\mathfrak{b} = (\beta)$.} For simplicity we again take the field before us to be cubic, and let $\gamma_1$, $\gamma_2$, $\gamma_3$ be a basis of $\mathfrak{c}$. Then $\beta\gamma_1$, $\beta\gamma_2$, $\beta\gamma_3$ is evidently a basis of $(\beta)\mathfrak{c}$, so the assumption
\FA{5-31}\[\mathfrak{a}\mathfrak{c} = (\beta)\mathfrak{c} \tag{31}\]
says that every number in $\mathfrak{a}\mathfrak{c}$ can be written as a linear combination of the quantities $\beta\gamma_1$, $\beta\gamma_2$, $\beta\gamma_3$ with rational integer coefficients. In particular, if $\alpha$ is any number in $\mathfrak{a}$, there are always three equations
\[\begin{aligned} \alpha\gamma_1 &= p_1\beta\gamma_1 + q_1\beta\gamma_2 + r_1\beta\gamma_3, \\ \alpha\gamma_2 &= p_2\beta\gamma_1 + q_2\beta\gamma_2 + r_2\beta\gamma_3, \\ \alpha\gamma_3 &= p_3\beta\gamma_1 + q_3\beta\gamma_2 + r_3\beta\gamma_3\end{aligned}\]
with rational integers $p_1, q_1, \ldots, r_3$. It follows that the determinant of these three relations, homogeneous in $\gamma_1, \gamma_2, \gamma_3$, must \Pg{170}vanish:
\[\begin{vmatrix} p_1 - \frac{\alpha}{\beta}, & q_1, & r_1, \\ p_2, & q_2 - \frac{\alpha}{\beta}, & r_2, \\ p_3, & q_3, & r_3 - \frac{\alpha}{\beta} \end{vmatrix} = 0.\]
Now if we expand the determinant, this last equality says that the number $\alpha/\beta$ satisfies an algebraic equation with rational integer coefficients and leading coefficient 1; so $\alpha/\beta$ is an integer. Every number in $\mathfrak{a}$ is thus divisible by $\beta$, so there is an ideal $\mathfrak{e} = (\alpha_1/\beta, \alpha_2/\beta, \ldots, \alpha_h/\beta)$ for which we have the relation
\FA{5-32}\[\mathfrak{a} = \mathfrak{e}(\beta). \tag{32}\]
Using this in \FR{5-31}{(31)} now gives
\[\mathfrak{e}(\beta)\mathfrak{c} = (\beta)\mathfrak{c},\]
from which, by what we proved under 1\textsuperscript{0}, we get
\[\mathfrak{e}\mathfrak{c} = \mathfrak{c},\]
and hence by Theorem \Go{\Here-th-t-XLIp}{XLI$'$}
\[\mathfrak{e} = (1).\]
With this, \FR{5-32}{(32)} gives
\[\mathfrak{a} = (\beta),\]
as was to be proved.

3\textsuperscript{0}. \emph{Let $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$ be arbitrary ideals in the field.} In this most general case we base the proof of Theorem \Go{\Here-th-t-XLIIp}{XLII$'$} on two lemmas that are also of fundamental importance in ideal theory in their own right. The first of these lemmas reads:

\AtKey{\Here-th-t-XLIII}XLIII. \emph{For any ideal $\mathfrak{c}$ of the field there is a positive rational integer $g$ such that $\mathfrak{c}^g$ is a principal ideal.}

\emph{Proof}: If $\mathfrak{c}$ is itself a principal ideal, the theorem goes without saying, with the particular value $g = 1$. If $\mathfrak{c}$ is not a principal ideal, we take successive powers of $\mathfrak{c}$ to form the sequence of ideals $\mathfrak{c}, \mathfrak{c}^2, \mathfrak{c}^3, \ldots$. Each of these ideals represents one of the ideal classes of the field, namely the class to which it belongs. Now by Theorem \Go{\Here-th-t-XXXIX}{XXXIX} there are only finitely many different ideal classes in the field, so in this sequence we must also come across equivalent ideals. Let $\mathfrak{c}^{g_1}$ then be the first ideal we encounter that is equivalent to one that occurs earlier, say $\mathfrak{c}^{g_0}$. There are then some nonzero integers $\mu$, $\nu$ in the field \Pg{171}such that
\[(\nu)\mathfrak{c}^{g_1} = (\mu)\mathfrak{c}^{g_0}.\]
What we have already proved under 2\textsuperscript{0} then gives
\[(\nu)\mathfrak{c}^{g_1 - g_0} = (\mu).\]
Thus the integer $\mu$ is divisible by the integer $\nu$, say $= \gamma\nu$, where $\gamma$ is another integer $\neq 0$ in the field, and so we have
\[(\nu)\mathfrak{c}^{g_1 - g_0} = (\gamma)(\nu).\]
From this we finally get, by what we proved under 1\textsuperscript{0},
\[\mathfrak{c}^{g_1 - g_0} = (\gamma).\]
Our theorem therefore holds with the value $g = g_1 - g_0$. The number $g_1 - g_0$ we have found is also the \emph{smallest} positive exponent to which $\mathfrak{c}$\Sic{20} can be raised to give a principal ideal, for, as one easily sees, the contrary assumption would contradict the way the exponent $g_1$ was chosen.

The other lemma we need reads as follows:

\AtKey{\Here-th-t-XLIV}XLIV. \emph{For any ideal we can find another ideal in the field such that the product of the two is a principal ideal.}

\emph{Proof}: If $\mathfrak{c}$ is the given ideal and $g$ is a positive rational integer exponent such that $\mathfrak{c}^g$ is a principal ideal, $= (\gamma)$, we need only take $\mathfrak{c}^{g-1}$ for the other ideal spoken of in the theorem, and then we do indeed have
\[\mathfrak{c} \cdot \mathfrak{c}^{g-1} = (\gamma).\]
If $g = 1$, so that $\mathfrak{c}$ is itself a principal ideal, then $\mathfrak{c}^0$ is understood to mean the principal ideal $(1)$.

The proof of Theorem \Go{\Here-th-t-XLIIp}{XLII$'$} now becomes very simple in the general case 3\textsuperscript{0}. For the ideal $\mathfrak{c}$ that appears in formula \FR{5-30}{(30)}, we choose an ideal $\mathfrak{c}^*$ in the field such that $\mathfrak{c}\mathfrak{c}^*$ is a principal ideal, $= (\gamma)$. If we then multiply both sides of \FR{5-30}{(30)} by $\mathfrak{c}^*$, we get
\[\mathfrak{a}(\gamma) = \mathfrak{b}(\gamma),\]
and from this, by what we have already proved in case 1\textsuperscript{0}, it follows that
\[\mathfrak{a} = \mathfrak{b},\]
as was to be proved.

\setcounter{footnote}{0}\PaperStart{64}{§ 9. Reciprocal ideal classes}
\SecTitle{§~9.}{\Example{56}Reciprocal ideal classes.}

The elementary theorems in the \Go{\Here-63}{preceding section} on \emph{equalities between ideals} have exact analogues for \emph{equivalences between ideals}.

\Pg{172}Throughout we speak only of ideals and integers in a fixed field.

Thus it is clear at once from the definition of equivalence of ideals

\AtKey{\Here-th-t-XLV}XLV. \emph{that if $\mathfrak{a}$ is an arbitrary ideal and $(\beta)$ is an arbitrary principal ideal in the field, then}
\[\mathfrak{a}(\beta) \sim \mathfrak{a}\]
\emph{always holds.}

But the converse holds too, and reads as follows:

\AtKey{\Here-th-t-XLVp}XLV$'$. \emph{If}
\[\mathfrak{a}\mathfrak{b} \sim \mathfrak{a},\]
\emph{then $\mathfrak{b}$ is necessarily a principal ideal.} For there are then integers $\mu \neq 0$ and $\nu \neq 0$ in the field such that
\[\nu\mathfrak{a}\mathfrak{b} = \mu\mathfrak{a},\]
and from this it follows by Theorem \Go{\Here-th-t-XLIIp}{XLII$'$} that
\[\nu\mathfrak{b} = (\mu).\]
Thus $\mu$ is divisible by $\nu$, and $\mathfrak{b}$ is just the principal ideal $(\mu/\nu)$, so
\[\mathfrak{b} \sim (1).\]

\AtKey{\Here-th-t-XLVI}XLVI. \emph{If we multiply two equivalent ideals $\mathfrak{a}$, $\mathfrak{b}$ by one and the same ideal $\mathfrak{c}$, the resulting products are equivalent too.} In fact, by hypothesis there are two nonzero integers $\mu$, $\nu$ in the field such that
\[\nu\mathfrak{b} = \mu\mathfrak{a}.\]
From this it follows that
\[\nu\mathfrak{b}\mathfrak{c} = \mu\mathfrak{a}\mathfrak{c},\]
so
\[\mathfrak{b}\mathfrak{c} \sim \mathfrak{a}\mathfrak{c}.\]

The exact converse of this theorem also holds:

\AtKey{\Here-th-t-XLVIp}XLVI$'$. \emph{From}
\[\mathfrak{a}\mathfrak{c} \sim \mathfrak{b}\mathfrak{c}\]
\emph{it follows that}
\[\mathfrak{a} \sim \mathfrak{b}.\]
For by hypothesis there are nonzero integers $\mu$, $\nu$ in the field such that
\[\mu\mathfrak{a}\mathfrak{c} = \nu\mathfrak{b}\mathfrak{c}.\]
From this, by Theorem \Go{\Here-th-t-XLIIp}{XLII$'$}, \Pg{173}we then get
\[\mu\mathfrak{a} = \nu\mathfrak{b},\]
and so
\[\mathfrak{a} \sim \mathfrak{b}.\]

Theorems \Go{\Here-th-t-XLVI}{XLVI} and \Go{\Here-th-t-XLVIp}{XLVI$'$} give, respectively, the following facts:

\AtKey{\Here-th-t-XLVII}XLVII. \emph{If we have}
\[\mathfrak{a} \sim \mathfrak{a}^*, \quad \mathfrak{b} \sim \mathfrak{b}^*,\]
\emph{then}
\[\mathfrak{a}\mathfrak{b} \sim \mathfrak{a}^*\mathfrak{b} \sim \mathfrak{a}^*\mathfrak{b}^*.\]

\AtKey{\Here-th-t-XLVIIp}XLVII$'$. \emph{If we have}
\[\mathfrak{a}\mathfrak{b} \sim \mathfrak{a}^*\mathfrak{b}^*, \quad \mathfrak{a} \sim \mathfrak{a}^*,\]
\emph{then it follows first that}
\[\mathfrak{a}\mathfrak{b} \sim \mathfrak{a}^*\mathfrak{b} \sim \mathfrak{a}^*\mathfrak{b}^*,\]
\emph{and from this that}
\[\mathfrak{b} \sim \mathfrak{b}^*.\]

Given an ideal $\mathfrak{a}$, we can always, by Theorem \Go{\Here-th-t-XLIV}{XLIV}, find an ideal $\mathfrak{b}$ in the field such that
\[\mathfrak{a}\mathfrak{b} \sim (1).\]
By Theorem \Go{\Here-th-t-XLVII}{XLVII} the product of \emph{any} ideal in the class to which $\mathfrak{a}$ belongs and \emph{any} ideal in the class determined by $\mathfrak{b}$ will then also be $\sim (1)$.

Two ideal classes of the field so related that the product of any ideal of the first class and any ideal of the second always gives a principal ideal are called \emph{reciprocal to one another}.

\emph{Every ideal class in the field has a single reciprocal ideal class;} for if for ideals $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{b}^*$ of the field we have both
\[\mathfrak{a}\mathfrak{b} \sim (1), \quad \mathfrak{a}\mathfrak{b}^* \sim (1),\]
then by Theorem \Go{\Here-th-t-XLVIp}{XLVI$'$} this can hold only if
\[\mathfrak{b} \sim \mathfrak{b}^*,\]
so $\mathfrak{b}$ and $\mathfrak{b}^*$ belong to the same ideal class.

\emph{The class of principal ideals is reciprocal to itself}; for the product of two principal ideals is always a principal ideal again.

\setcounter{footnote}{0}\PaperStart{65}{§ 10. Divisibility of ideals}
\SecTitle{§~10.}{Divisibility of ideals.}

If for two ideals $\mathfrak{a}$, $\mathfrak{t}$ there is a third $\mathfrak{m}$ such that $\mathfrak{a} = \mathfrak{m}\mathfrak{t}$, we say that $\mathfrak{a}$ is \emph{divisible} \emph{by} $\mathfrak{t}$ or that $\mathfrak{t}$ is \emph{a divisor of} $\mathfrak{a}$.

\Pg{174}\emph{Every ideal is divisible by itself and by the principal ideal $(1)$.}

\emph{The fact that an ideal $\mathfrak{a}$ is divisible by a principal ideal $(\tau)$ evidently means just that every number in $\mathfrak{a}$ is divisible by $\tau$.}

We can also characterize in another way the relation of an ideal $\mathfrak{a}$ to a divisor $\mathfrak{t}$ of it. If $\mathfrak{a} = \mathfrak{m}\mathfrak{t}$, it follows that every number in $\mathfrak{a}$ can be built up linearly from numbers in $\mathfrak{t}$, with coefficients that are numbers in $\mathfrak{m}$. This shows, first of all, \emph{that every number in $\mathfrak{a}$ occurs among the numbers of the ideal $\mathfrak{t}$}, so that the point lattice $\mathfrak{G}(\mathfrak{a})$ is wholly contained in the point lattice $\mathfrak{G}(\mathfrak{t})$ --- or, as we will say to make our words fit the idea of $\mathfrak{t}$ as a part a little better, --- that the point lattice $\mathfrak{G}(\mathfrak{a})$ \emph{\Example{7}surrounds} the point lattice $\mathfrak{G}(\mathfrak{t})$.

Conversely, if we start by knowing that the point lattice $\mathfrak{G}(\mathfrak{a})$ surrounds the point lattice $\mathfrak{G}(\mathfrak{t})$, that is, that every number of $\mathfrak{a}$ occurs among those of $\mathfrak{t}$, it follows at once and of necessity \emph{that the ideal $\mathfrak{a}$ is divisible by the ideal $\mathfrak{t}$.} For if $\mathfrak{t}$ is a principal ideal, to begin with, the assertion goes without saying. If, on the other hand, $\mathfrak{t}$ is not a principal ideal, we can in any case find an ideal $\mathfrak{t}^*$ such that $\mathfrak{t}\mathfrak{t}^*$ is a principal ideal, $= (\tau)$. Then by our assumption, as we see at once, every number in $\mathfrak{a}\mathfrak{t}^*$ will also be a number in $\mathfrak{t}\mathfrak{t}^*$; that is, all the numbers of $\mathfrak{a}\mathfrak{t}^*$ occur among those of $\mathfrak{t}\mathfrak{t}^*$, and thus among all the multiples of $\tau$. By what we have just noted, $\mathfrak{a}\mathfrak{t}^*$ is therefore certainly divisible by $\mathfrak{t}\mathfrak{t}^*$, and hence now, by Theorem \Go{\Here-th-t-XLIIp}{XLII$'$}, $\mathfrak{a}$ is divisible by $\mathfrak{t}$.

These facts give us the following alternative characterization of the notion of a “divisor of an ideal”: \emph{An ideal $\mathfrak{t}$ is a divisor of the ideal $\mathfrak{a}$ if all numbers of $\mathfrak{a}$ also occur in $\mathfrak{t}$.}

We should note, then, that if one of two ideals is a divisor of the other, the divisor contains at least the same numbers as the other ideal, and so is the ideal richer in numbers if the two are not identical. Thus, for example, the ideal $(1)$, which is a divisor of every ideal in the field, takes in all the integers of the field.

An immediate consequence of this last characterization of a divisor of an ideal is the following theorem:

\AtKey{\Here-th-t-XLVIII}XLVIII. \emph{If $\alpha$ is any number in an ideal $\mathfrak{a}$, the principal ideal $(\alpha)$ is always divisible by $\mathfrak{a}$.} ---

If $\mathfrak{t}$ is a divisor of both ideals $\mathfrak{a}$, $\mathfrak{b}$ at once, we call it a \emph{common divisor} of the two ideals.

\Pg{175}\emph{The ideal $(\mathfrak{a}, \mathfrak{b})$ derived from two ideals $\mathfrak{a}$, $\mathfrak{b}$} (cf. \Go{\Here-63}{§ 8}) \emph{is a common divisor of $\mathfrak{a}$ and $\mathfrak{b}$}; for every number of $\mathfrak{a}$ and every number of $\mathfrak{b}$ is among the numbers of the ideal $(\mathfrak{a}, \mathfrak{b})$. \emph{At the same time, every common divisor of $\mathfrak{a}$ and $\mathfrak{b}$ is also a divisor of $(\mathfrak{a}, \mathfrak{b})$}; for from two equations
\[\mathfrak{a} = \mathfrak{t}\mathfrak{m}, \quad \mathfrak{b} = \mathfrak{t}\mathfrak{n}\]
for ideals $\mathfrak{t}$, $\mathfrak{m}$, $\mathfrak{n}$ we get (by \Go{\Here-63}{§ 8}, Eq. \FR{5-28}{(28)})
\[(\mathfrak{a}, \mathfrak{b}) = (\mathfrak{t}\mathfrak{m}, \mathfrak{t}\mathfrak{n}) = \mathfrak{t}(\mathfrak{m}, \mathfrak{n}).\]
It is for these two properties that we call the ideal $(\mathfrak{a}, \mathfrak{b})$ the \emph{greatest common divisor} of the ideals $\mathfrak{a}$, $\mathfrak{b}$.

If the greatest common divisor of two ideals is $= (1)$, we call these ideals \emph{coprime} or \emph{relatively prime}.

\AtKey{\Here-th-t-XLIX}XLIX. \emph{If the ideals $\mathfrak{a}$, $\mathfrak{b}$ are coprime, we can find two numbers $\alpha$, $\beta$ in them, respectively, such that}
\[\alpha + \beta = 1\]
\emph{holds.} For if
\[(\mathfrak{a}, \mathfrak{b}) = (1),\]
and if (in terms of the numbers from which the ideals arise)
\[\mathfrak{a} = (\alpha_1, \alpha_2, \ldots, \alpha_h), \quad \mathfrak{b} = (\beta_1, \beta_2, \ldots, \beta_k),\]
then the number $1$, since it is to occur in $(\mathfrak{a}, \mathfrak{b})$, must be expressible in the form
\FA{5-33}\[1 = \lambda_1\alpha_1 + \lambda_2\alpha_2 + \cdots + \lambda_h\alpha_h + \mu_1\beta_1 + \mu_2\beta_2 + \cdots + \mu_k\beta_k, \tag{33}\]
where
\[\lambda_1, \lambda_2, \ldots, \lambda_h, \quad \mu_1, \mu_2, \ldots, \mu_k\]
are some integers of the field. Now in \FR{5-33}{(33)},
\[\lambda_1\alpha_1 + \lambda_2\alpha_2 + \cdots + \lambda_h\alpha_h\]
is a number in $\mathfrak{a}$ and
\[\mu_1\beta_1 + \mu_2\beta_2 + \cdots + \mu_k\beta_k\]
is a number in $\mathfrak{b}$, and the assertion follows at once. ---

The notions of a common divisor and of the greatest common divisor of two ideals, and the theorems concerning them, can be extended in the natural way to common divisors of arbitrarily many ideals, just as is usually done with the analogous notions and theorems in the theory of rational numbers.

\setcounter{footnote}{0}\PaperStart{66}{§ 11. Decomposition of ideals into prime ideals}
\SecTitle{\Pg{176}§~11.}{Decomposition of ideals into \Example{49}prime ideals.}

In \Go{\Here-65}{§ 10} we could give a simple geometric interpretation of the relation between an ideal $\mathfrak{a}$ and a divisor of it, $\mathfrak{t}$: the point lattice $\mathfrak{G}(\mathfrak{a})$ \emph{surrounds} the point lattice $\mathfrak{G}(\mathfrak{t})$.

We can therefore find all the divisors $\mathfrak{t}$ of a given ideal $\mathfrak{a}$ as follows. We first look for all the lattices contained in any way in the full lattice $\mathfrak{G}(\mathfrak{o})$ of the field that are surrounded by the lattice $\mathfrak{G}(\mathfrak{a})$, and then keep only those among the lattices we find that correspond to ideals at all. What decides this is given at the end of \Go{\Here-58}{§ 3}.

Now to each divisor $\mathfrak{t}$ of $\mathfrak{a}$, or to its corresponding lattice $\mathfrak{G}(\mathfrak{t})$, there belongs, if the lattice $\mathfrak{G}(\mathfrak{a})$ is referred in any way to a fundamental parallelepiped
\[0 \leq X < 1, \quad 0 \leq Y < 1, \quad 0 \leq Z < 1,\]
a fundamental parallelepiped adapted to it (cf. \Go{\Here-40}{Chap. III § 14}) --- and hence a uniquely determined substitution
\FA{5-34}\[\begin{array}{rcrcrcr} \bar{x} & = & l_1 X & + & l_2 Y & + & l_3 Z, \\ \bar{y} & = & & & m_2 Y & + & m_3 Z, \\ \bar{z} & = & & & & & n_3 Z\end{array} \tag{34}\]
with rational integer coefficients satisfying the inequalities
\FA{5-35}\[\begin{gathered} l_1 > 0, \quad m_2 > 0, \quad n_3 > 0, \\ 0 \leq \frac{l_2}{m_2} < 1, \quad 0 \leq \frac{l_3}{n_3} < 1, \quad 0 \leq \frac{m_3}{n_3} < 1\end{gathered} \tag{35}\]
--- such that $\mathfrak{G}(\mathfrak{t})$ is represented exactly by the lattice in $\bar{x}$, $\bar{y}$, $\bar{z}$. The substitution also gives us the connection between the basis form of the ideal $\mathfrak{t}$ underlying the lattice in $\bar{x}$, $\bar{y}$, $\bar{z}$, say $\tau_1\bar{x} + \tau_2\bar{y} + \tau_3\bar{z}$, and the basis form of the ideal $\mathfrak{a}$ underlying the lattice in $X$, $Y$, $Z$, say $\alpha_1 X + \alpha_2 Y + \alpha_3 Z$, in the following relations:
\[\begin{aligned} \alpha_1 &= l_1\tau_1, \\ \alpha_2 &= l_2\tau_1 + m_2\tau_2, \\ \alpha_3 &= l_3\tau_1 + m_3\tau_2 + n_3\tau_3.\end{aligned}\]
If we also bring in the analogous relations for the conjugates of $\alpha_1, \ldots \tau_3$, namely $\alpha_1', \ldots \tau_3'$ and $\alpha_1'', \ldots \tau_3''$, we get from all nine relations, first of all, the following connection between the discriminant of $\alpha_1$, $\alpha_2$, $\alpha_3$ and that of $\tau_1$, $\tau_2$, $\tau_3$:
\FA{5-36}\[\Delta^2(\alpha_1, \alpha_2, \alpha_3) = l_1^2 m_2^2 n_3^2 \cdot \Delta^2(\tau_1, \tau_2, \tau_3). \tag{36}\]
\Pg{177}Now since (cf. \Go{\Here-59}{§ 4})
\[\begin{aligned} \Delta^2(\alpha_1, \alpha_2, \alpha_3) &= (\operatorname{Nm} \mathfrak{a})^2 \cdot \Delta^2(\omega_1, \omega_2, \omega_3), \\ \Delta^2(\tau_1, \tau_2, \tau_3) &= (\operatorname{Nm} \mathfrak{t})^2 \cdot \Delta^2(\omega_1, \omega_2, \omega_3),\end{aligned}\]
where $\omega_1$, $\omega_2$, $\omega_3$ are a basis of the field, it follows further from \FR{5-36}{(36)} that
\[\operatorname{Nm} \mathfrak{a} = l_1 m_2 n_3 \cdot \operatorname{Nm} \mathfrak{t}.\]
Thus $l_1 m_2 n_3$ is a divisor of $\operatorname{Nm} \mathfrak{a}$, and so if the ideal $\mathfrak{a}$, or even just $\operatorname{Nm} \mathfrak{a}$, is given, \emph{there are from the outset only finitely many admissible combinations of values, first for the positive integers $l_1$, $m_2$, $n_3$, and then, taking \FR{5-35}{(35)} into account as well, for all the coefficients in the substitution \FR{5-34}{(34)}.} In particular, we see that in each case either $l_1 m_2 n_3 > 1$ and then $\operatorname{Nm} \mathfrak{t} < \operatorname{Nm} \mathfrak{a}$, or else the only possibility is $\mathfrak{t} = \mathfrak{a}$; that is, \emph{every divisor of $\mathfrak{a}$, except $\mathfrak{a}$ itself, has a norm that is $< \operatorname{Nm} \mathfrak{a}$.} Moreover, since two different divisors of $\mathfrak{a}$ necessarily correspond to two different substitutions \FR{5-34}{(34)}, our reasoning gives the following theorem:

\AtKey{\Here-th-t-L}L. \emph{A given ideal can have only finitely many different divisors.}

An ideal other than $(1)$ that has no divisors besides itself and the principal ideal $(1)$, and thus cannot be decomposed into two ideal factors except as the product of itself and the principal ideal $(1)$, is to be called a \emph{prime ideal}.

The value $1$ for the norm belongs only to the ideal $(1)$. We call a decomposition $\mathfrak{a} = \mathfrak{m}\mathfrak{t}$ of an ideal $\mathfrak{a}$ other than $(1)$ a \emph{proper} decomposition if neither $\mathfrak{m} = (1)$, $\mathfrak{t} = \mathfrak{a}$, nor $\mathfrak{m} = \mathfrak{a}$, $\mathfrak{t} = (1)$ holds. By what we have seen above, in such a proper decomposition $\operatorname{Nm} \mathfrak{t}$ and likewise $\operatorname{Nm} \mathfrak{m}$ must each come out as a rational integer greater than $1$ and $< \operatorname{Nm} \mathfrak{a}$. From this fact we can conclude at once that \emph{an arbitrary given ideal other than $(1)$ either admits no proper decomposition or must, after successive proper decompositions into divisors, eventually be expressible as the product of finitely many ideals other than $(1)$ that admit no further proper decomposition.} This brings us to the following theorem:

\AtKey{\Here-th-t-LI}LI. \emph{A given ideal other than $(1)$ is either a prime ideal or can be written as the product of finitely many prime ideals.}

This reasoning also shows us the way to write an ideal as a product of prime ideals.

\setcounter{footnote}{0}\PaperStart{67}{§ 12. Uniqueness of the decomposition of ideals into prime ideals}
\SecTitle{\Pg{178}§~12.}{Uniqueness of the decomposition of ideals into prime ideals.}

We now ask whether, by taking different paths, we might arrive at different representations of the same ideal as a product of prime ideals. The answer is no:

\AtKey{\Here-th-t-LII}LII. \emph{The multiplicative decomposition of an ideal into prime ideals is always unique.}

To prove this fundamental theorem, we need the following lemma:

\AtKey{\Here-th-t-LIII}LIII. \emph{If the product of two ideals is divisible by a prime ideal, then at least one of the two factors must be divisible by this prime ideal.}

\emph{Proof}: Let the prime ideal $\mathfrak{p}$ be a divisor of the product of the ideals $\mathfrak{a}$, $\mathfrak{b}$. Suppose that $\mathfrak{a}$ is not divisible by $\mathfrak{p}$ and hence that $\mathfrak{a}$ is coprime to $\mathfrak{p}$. What we have to show is that $\mathfrak{p}$ must divide $\mathfrak{b}$. By Theorem \Go{\Here-th-t-XLIX}{XLIX} (\Go{\Here-p-175}{p. 175}) we choose a number $\alpha$ in $\mathfrak{a}$ and a number $\varphi$ in $\mathfrak{p}$ such that
\[\alpha + \varphi = 1.\]
Now if $\beta$ is any number in $\mathfrak{b}$, then $\alpha\beta$ is a number in $\mathfrak{a}\mathfrak{b}$, and hence also in the divisor $\mathfrak{p}$ of $\mathfrak{a}\mathfrak{b}$; furthermore $\beta\varphi$ is also a number in $\mathfrak{p}$. So the sum of the two numbers, $(\alpha + \varphi)\beta = \beta$, is among the numbers of $\mathfrak{p}$ as well. Thus every number in $\mathfrak{b}$ is also a number in $\mathfrak{p}$, so $\mathfrak{p}$ is a divisor of $\mathfrak{b}$, as was to be proved.

Lemma \Go{\Here-th-t-LIII}{LIII} extends at once, with the corresponding change in wording, to a product of arbitrarily many ideals.

Now to turn to the proof of Theorem \Go{\Here-th-t-LII}{LII}, suppose that for an ideal $\mathfrak{a} \neq (1)$ we have two different decompositions:
\[\begin{aligned} \mathfrak{a} &= \mathfrak{p}_1^{s_1} \mathfrak{p}_2^{s_2} \ldots \mathfrak{p}_f^{s_f} \\ &= \mathfrak{q}_1^{t_1} \mathfrak{q}_2^{t_2} \ldots \mathfrak{q}_g^{t_g},\end{aligned}\]
where $\mathfrak{p}_1, \mathfrak{p}_2, \ldots, \mathfrak{p}_f$ are pairwise distinct prime ideals, as are $\mathfrak{q}_1, \mathfrak{q}_2, \ldots, \mathfrak{q}_g$, and $s_1, s_2, \ldots, s_f, t_1, t_2, \ldots, t_g$ are all positive integers. From the lemma we have just proved, we conclude that each of the ideals $\mathfrak{p}_1, \mathfrak{p}_2, \ldots, \mathfrak{p}_f$ must be a divisor of at least one of the ideals $\mathfrak{q}_1, \mathfrak{q}_2, \ldots, \mathfrak{q}_g$, and conversely. But since all the ideals here are prime, this is evidently possible only if the individual $\mathfrak{p}$ are identical to the corresponding $\mathfrak{q}$, apart from the order. By arranging the $\mathfrak{q}$ accordingly, we would thus come to two representations of the following kind for $\mathfrak{a}$:
\Pg{179}\FA{5-37}\[\begin{aligned} \mathfrak{a} &= \mathfrak{p}_1^{s_1} \mathfrak{p}_2^{s_2} \ldots \mathfrak{p}_f^{s_f} \\ &= \mathfrak{p}_1^{t_1} \mathfrak{p}_2^{t_2} \ldots \mathfrak{p}_f^{t_f}.\end{aligned} \tag{37}\]
Now if, for example, $s_1 < t_1$, \FR{5-37}{(37)} would give
\[\mathfrak{p}_2^{s_2} \ldots \mathfrak{p}_f^{s_f} = \mathfrak{p}_1^{t_1 - s_1} \mathfrak{p}_2^{t_2} \ldots \mathfrak{p}_f^{t_f};\]
the right-hand side would then be divisible by $\mathfrak{p}_1$, but no factor on the left-hand side would be, contrary to the lemma in question. We must therefore have $s_1 = t_1$, and for analogous reasons also $s_2 = t_2, \ldots, s_f = t_f$; this proves Theorem \Go{\Here-th-t-LII}{LII}.\footnote{The idea of first establishing that the number of ideal classes is finite and then taking this fact as the basis for the proof of the theorem on unique decomposition of ideals into prime ideals comes from Hurwitz (Gött. Nachr. 1895, p. 324). Hurwitz carried out this idea in a way that can be seen as a generalization of the Euclidean division algorithm for finding the greatest common divisor of two numbers. What is new here is the use of the theorems on the adaptation of a number lattice with respect to a lattice contained in it (\Go{\Here-40}{Chap. III § 14}) and of general Diophantine approximations with respect to parallelepipeds or elliptic cylinders to reach the same goal.}

\setcounter{footnote}{0}\PaperStart{68}{§ 13. System of residues modulo an ideal}
\SecTitle{§~13.}{System of residues modulo an ideal.}

When a number $\alpha$ is contained in a given ideal $\mathfrak{a}$, we say that $\alpha$ \emph{is congruent to $0$ modulo} $\mathfrak{a}$ and write this as follows:
\[\alpha \equiv 0 \pmod{\mathfrak{a}}.\]
Thus this statement is equivalent to saying that the principal ideal $(\alpha)$ is divisible by $\mathfrak{a}$.

We call two integers of the field, $\omega^*$, $\omega$, \emph{congruent to each other modulo an ideal $\mathfrak{a}$ of the field}, in symbols
\[\omega^* \equiv \omega \pmod{\mathfrak{a}},\]
if
\[\omega^* - \omega \equiv 0 \pmod{\mathfrak{a}}.\]
If $\alpha_1$, $\alpha_2$, $\alpha_3$ form a basis of the ideal $\mathfrak{a}$ --- we are taking up the example of a cubic field again --- then the relation just mentioned between $\omega^*$ and $\omega$ comes down to an equation
\[\omega^* = \omega + P\alpha_1 + Q\alpha_2 + R\alpha_3\]
holding with rational integers $P$, $Q$, $R$.

\Pg{180}The following theorems are easy to prove. In them, integers and ideals always mean integers and ideals of the given field, and lowercase Greek letters are to denote only such integers, lowercase German letters only such ideals:

\AtKey{\Here-th-t-LIV}LIV. \emph{Every integer is congruent to itself modulo an arbitrary ideal.}

\AtKey{\Here-th-t-LIVp}LIV$'$. \emph{If two integers are congruent to the same third integer modulo an ideal $\mathfrak{a}$, then they are also congruent to each other modulo $\mathfrak{a}$.}

\AtKey{\Here-th-t-LV}LV. \emph{If}
\[\sigma^* \equiv \sigma, \quad \tau^* \equiv \tau \pmod{\mathfrak{a}},\]
\emph{then it follows that}
\[\begin{aligned} \sigma^* \pm \tau^* &\equiv \sigma \pm \tau \pmod{\mathfrak{a}}, \\ \sigma^* \tau^* &\equiv \sigma\tau \pmod{\mathfrak{a}}.\end{aligned}\]

\AtKey{\Here-th-t-LVp}LV$'$. \emph{If}
\[\sigma\omega^* \equiv \sigma\omega \pmod{\mathfrak{a}}\]
\emph{and the principal ideal $(\sigma)$ is coprime to $\mathfrak{a}$, then also}
\[\omega^* \equiv \omega \pmod{\mathfrak{a}}.\]

\AtKey{\Here-th-t-LVI}LVI. \emph{If}
\[\omega^* \equiv \omega \pmod{\mathfrak{a}}\]
\emph{and $\mathfrak{t}$ is a divisor of $\mathfrak{a}$, then also}
\[\omega^* \equiv \omega \pmod{\mathfrak{t}}.\]

\AtKey{\Here-th-t-LVIp}LVI$'$. \emph{If}
\[\begin{aligned} \omega^* &\equiv \omega \pmod{\mathfrak{a}}, \\ \omega^* &\equiv \omega \pmod{\mathfrak{b}}\end{aligned}\]
\emph{and $\mathfrak{a}$, $\mathfrak{b}$ are coprime, then also}
\[\omega^* \equiv \omega \pmod{\mathfrak{a}\mathfrak{b}}.\]

We imagine an ideal $\mathfrak{a}$ of norm $N(\mathfrak{a}) = N$ represented in the usual way by a lattice $\mathfrak{G}(\mathfrak{a})$, itself contained in the lattice $\mathfrak{G}(\mathfrak{o})$ of all the numbers of the field (which we again take to be cubic). Let $\mathfrak{G}(\mathfrak{a})$ be referred to a fundamental parallelepiped
\FA{5-38}\[0 \leq X < 1, \quad 0 \leq Y < 1, \quad 0 \leq Z < 1, \tag{38}\]
and let $\alpha_1 X + \alpha_2 Y + \alpha_3 Z$ be the basis form for $\mathfrak{a}$ corresponding to this lattice $\mathfrak{G}(\mathfrak{a})$. If
\FA{5-39}\[\sigma_1, \sigma_2, \ldots, \sigma_N \tag{39}\]
are those integers of the field, $N$ in number, whose \Pg{181}lattice points in $\mathfrak{G}(\mathfrak{o})$ belong to the region of the fundamental parallelepiped \FR{5-38}{(38)} (cf. \Go{\Here-59}{§ 4}), then for each integer $\omega$ of the field there is a uniquely determined number $\sigma_k$ among those in \FR{5-39}{(39)} such that
\FA{5-40}\[\omega \equiv \sigma_k \pmod{\mathfrak{a}}. \tag{40}\]
For this $\sigma_k$ is evidently just that uniquely determined number among \FR{5-39}{(39)} whose lattice point is homologous to the lattice point corresponding to the number $\omega$ with respect to the lattice $\mathfrak{G}(\mathfrak{a})$; that is, it arises from this last lattice point by a suitable translation of the lattice $\mathfrak{G}(\mathfrak{a})$ into itself. If $X = -P$, $Y = -Q$, $Z = -R$ are the (integral) data specifying the translation in question, then we have
\[\sigma_k = \omega - P\alpha_1 - Q\alpha_2 - R\alpha_3,\]
from which \FR{5-40}{(40)} follows. At the same time it is clear that among the numbers \FR{5-39}{(39)} themselves there can be no two congruent to each other $\mathrm{mod}\;\mathfrak{a}$. We thus arrive at the following theorem:

\AtKey{\Here-th-t-LVII}LVII. \emph{For an ideal $\mathfrak{a}$ of norm $N$ we can always give $N$ integers in the field such that every integer of the field is congruent to one and only one of these $N$ numbers $\mathrm{mod}\;\mathfrak{a}$.}

We call $N$ numbers of this kind in the field a \emph{complete system of residues modulo $\mathfrak{a}$.}

From a complete system of residues $\mathrm{mod}\;\mathfrak{a}$ we can derive arbitrarily many other such systems by varying the individual elements of the original one as we please, adding any numbers of the ideal $\mathfrak{a}$.

With this we have found a new meaning for the norm of an ideal: \emph{the norm of an ideal is exactly the number of elements in a complete system of residues modulo the ideal.}

\setcounter{footnote}{0}\PaperStart{69}{§ 14. Theorems on norms of ideals}
\SecTitle{§~14.}{Theorems on norms of ideals.}

The proof of the following theorem will rest essentially on the meaning of the norm of an ideal that we have just found:

\AtKey{\Here-th-t-LVIII}LVIII. \emph{The norm of the product of two ideals $\mathfrak{a}$, $\mathfrak{b}$ is equal to the product of the norms of the individual factors:}
\[\operatorname{Nm}(\mathfrak{a}\mathfrak{b}) = \operatorname{Nm}\mathfrak{a} \cdot \operatorname{Nm}\mathfrak{b}.\]

In the proof of this theorem we will consider four cases in turn; for simplicity we again take the field before us to be cubic.

\Pg{182}1\textsuperscript{0}. \emph{At least one of the factors is a principal ideal, say $\mathfrak{a} = (\alpha)$.} If $\beta_1$, $\beta_2$, $\beta_3$ form a basis for $\mathfrak{b}$, then $\alpha\beta_1$, $\alpha\beta_2$, $\alpha\beta_3$ form one for $(\alpha)\mathfrak{b}$, and by the original definition of the norm of an ideal (see \Go{\Here-59}{§ 4}, Eq. \FR{5-5}{(5)}) we then have
\[\begin{aligned}{}&\Delta^2(\beta_1, \beta_2, \beta_3) = (\operatorname{Nm}\mathfrak{b})^2 \cdot \Delta^2(\omega_1, \omega_2, \omega_3), \\ &\Delta^2(\alpha\beta_1, \alpha\beta_2, \alpha\beta_3) = (\operatorname{Nm}(\alpha\mathfrak{b}))^2 \cdot \Delta^2(\omega_1, \omega_2, \omega_3),\end{aligned}\]
where $\omega_1$, $\omega_2$, $\omega_3$ form a basis of the field. On the other hand, we find at once from $\operatorname{Nm}\alpha = \alpha\alpha'\alpha''$ that
\[\Delta^2(\alpha\beta_1, \alpha\beta_2, \alpha\beta_3) = (\operatorname{Nm}\alpha)^2 \cdot \Delta^2(\beta_1, \beta_2, \beta_3).\]
Combining these three relations, --- bearing in mind as well that the norm of an ideal was introduced as a quantity that is necessarily positive, --- we now get the relation
\[\operatorname{Nm}(\alpha\mathfrak{b}) = \operatorname{Nm}(\alpha) \cdot \operatorname{Nm}\mathfrak{b}.\]

2\textsuperscript{0}. \emph{The two factors $\mathfrak{a}$, $\mathfrak{b}$ are coprime but otherwise arbitrary ideals.} Then we can find a number $\alpha$ in $\mathfrak{a}$ and a number $\beta$ in $\mathfrak{b}$ such that
\[\alpha + \beta = 1,\]
and hence
\FA{5-41}\[\begin{aligned}{}&\alpha \equiv 0, \quad \beta \equiv 1 \pmod{\mathfrak{a}}, \\ &\alpha \equiv 1, \quad \beta \equiv 0 \pmod{\mathfrak{b}}.\end{aligned} \tag{41}\]
Now let $\sigma$ run through the $\operatorname{Nm}\mathfrak{a}$ numbers in a complete system of residues $\mathrm{mod}\;\mathfrak{a}$ and $\tau$ through the $\operatorname{Nm}\mathfrak{b}$ numbers in a complete system of residues $\mathrm{mod}\;\mathfrak{b}$. We show \emph{that the $\operatorname{Nm}\mathfrak{a} \cdot \operatorname{Nm}\mathfrak{b}$ combinations $(\sigma, \tau)$ give, in the values}
\FA{5-42}\[\beta\sigma + \alpha\tau, \tag{42}\]
\emph{precisely a complete system of residues $\mathrm{mod}\;\mathfrak{a}\mathfrak{b}$.}

Indeed, if $\omega$ is any integer in the field, then with a unique choice from among the numbers $\sigma$ and $\tau$ we have
\FA{5-43}\[\omega \equiv \sigma \pmod{\mathfrak{a}}, \quad \omega \equiv \tau \pmod{\mathfrak{b}}. \tag{43}\]
By \FR{5-41}{(41)}, using Theorem \Go{\Here-th-t-LV}{LV}, we then have
\[\omega \equiv \beta\sigma + \alpha\tau \pmod{\mathfrak{a}}, \quad \omega \equiv \beta\sigma + \alpha\tau \pmod{\mathfrak{b}},\]
so, since $\mathfrak{a}$, $\mathfrak{b}$ are coprime, Theorem \Go{\Here-th-t-LVIp}{LVI$'$} gives
\[\omega \equiv \beta\sigma + \alpha\tau \pmod{\mathfrak{a}\mathfrak{b}}.\]
On the other hand, among all the $\operatorname{Nm}\mathfrak{a} \cdot \operatorname{Nm}\mathfrak{b}$ numbers \FR{5-42}{(42)} thus formed, there are no two congruent to one another $\mathrm{mod}\;\mathfrak{a}\mathfrak{b}$. For if we assumed a congruence
\Pg{183}\[\beta\sigma^* + \alpha\tau^* \equiv \beta\sigma + \alpha\tau \pmod{\mathfrak{a}\mathfrak{b}}\]
for any two of those combinations, $(\sigma, \tau)$, $(\sigma^*, \tau^*)$, we would get first
\[\sigma^* \equiv \sigma \pmod{\mathfrak{a}}, \quad \tau^* \equiv \tau \pmod{\mathfrak{b}},\]
and at once from this
\[\sigma^* = \sigma, \quad \tau^* = \tau,\]
so that we would not be dealing with two different combinations at all.

Thus the $\operatorname{Nm}\mathfrak{a} \cdot \operatorname{Nm}\mathfrak{b}$ numbers \FR{5-42}{(42)} do in fact form a complete system of residues $\mathrm{mod}\;(\mathfrak{a}\mathfrak{b})$, and since such a system is to consist of exactly $\operatorname{Nm}(\mathfrak{a}\mathfrak{b})$ elements, it follows necessarily that
\[\operatorname{Nm}(\mathfrak{a}\mathfrak{b}) = \operatorname{Nm}\mathfrak{a} \cdot \operatorname{Nm}\mathfrak{b}, \quad \text{as was to be proved}.\]

3\textsuperscript{0}. \emph{$\mathfrak{a}$ is a prime ideal, $= \mathfrak{p}$, and $\mathfrak{b}$ is any power of it, $= \mathfrak{p}^t$.}

By Theorem \Go{\Here-th-t-XLIII}{XLIII} there is a rational integer exponent $g \geq 1$ for $\mathfrak{p}$ such that
\FA{5-44}\[\mathfrak{p}^g \sim (1). \tag{44}\]
Let $\psi$ now be a number in $\mathfrak{p}^{g-1}$ that is not contained in $\mathfrak{p}^g$. There must be such numbers in $\mathfrak{p}^{g-1}$, for if every number of $\mathfrak{p}^{g-1}$ were contained in $\mathfrak{p}^g$, then $\mathfrak{p}^{g-1}$ would be divisible by $\mathfrak{p}^g$, which Theorem \Go{\Here-th-t-LII}{LII} rules out here. For the principal ideal arising from $\psi$, we now have
\[(\psi) = \mathfrak{p}^{g-1}\mathfrak{c},\]
where $\mathfrak{c}$ is a certain ideal coprime to $\mathfrak{p}$, and at the same time we have
\FA{5-45}\[\mathfrak{p}^{g-1}\mathfrak{c} \sim (1). \tag{45}\]
From \FR{5-44}{(44)} and \FR{5-45}{(45)} it then follows by Theorem \Go{\Here-th-t-XLVIp}{XLVI$'$} (\Go{\Here-p-172}{p. 172}) that
\[\mathfrak{c} \sim \mathfrak{p},\]
and so there are nonzero integers $\mu$, $\nu$ in the field such that
\FA{5-46}\[\mu\mathfrak{c} = \nu\mathfrak{p}. \tag{46}\]
Multiplying by $\mathfrak{p}^t$ then gives
\[\mu\mathfrak{c}\mathfrak{p}^t = \nu\mathfrak{p}^{t+1}.\]
From this, by what we have already proved in cases 1\textsuperscript{0} and 2\textsuperscript{0}, we get in particular, since $\mathfrak{c}$ is relatively prime to $\mathfrak{p}$,
\FA{5-47}\[\operatorname{Nm}(\mu) \cdot \operatorname{Nm}\mathfrak{c} \cdot \operatorname{Nm}\mathfrak{p}^t = \operatorname{Nm}(\nu) \cdot \operatorname{Nm}\mathfrak{p}^{t+1}. \tag{47}\]
On the other hand, by \FR{5-46}{(46)} and case 1\textsuperscript{0}, \Pg{184}we have
\[\operatorname{Nm}(\mu) \cdot \operatorname{Nm}\mathfrak{c} = \operatorname{Nm}(\nu) \cdot \operatorname{Nm}\mathfrak{p}.\]
Using this in \FR{5-47}{(47)} finally gives
\[\operatorname{Nm}\mathfrak{p}^{t+1} = \operatorname{Nm}\mathfrak{p} \cdot \operatorname{Nm}\mathfrak{p}^t, \quad \text{as was to be proved}.\]

4\textsuperscript{0}. $\mathfrak{a}$, $\mathfrak{b}$ \emph{are arbitrary ideals.} Let us imagine $\mathfrak{a}$ decomposed into prime ideals,
\[\mathfrak{a} = \mathfrak{p}_1^{t_1}\mathfrak{p}_2^{t_2} \ldots \mathfrak{p}_g^{t_g}.\]
Then by applying what we proved in cases 2\textsuperscript{0} and 3\textsuperscript{0} step by step, we get
\[\operatorname{Nm}\mathfrak{a} = (\operatorname{Nm}\mathfrak{p}_1)^{t_1} \cdot (\operatorname{Nm}\mathfrak{p}_2)^{t_2} \ldots (\operatorname{Nm}\mathfrak{p}_g)^{t_g}.\]
If we also bring in the corresponding representation for $\operatorname{Nm}\mathfrak{b}$ and the one for $\operatorname{Nm}(\mathfrak{a}\mathfrak{b})$, it follows at once from the three representations together that
\[\operatorname{Nm}(\mathfrak{a}\mathfrak{b}) = \operatorname{Nm}\mathfrak{a} \cdot \operatorname{Nm}\mathfrak{b}.\]

Theorem \Go{\Here-th-t-LVIII}{LVIII} is now proved in full generality. With it to build on, we will now prove the following theorem:

\AtKey{\Here-th-t-LIX}LIX. \emph{In every ideal class of a cubic field of discriminant $D$ there is always at least one ideal whose norm is $< \varpi\left|\sqrt{D}\right|$, where $\varpi$ is the constant $2/9$ or $8/9\pi$, according as the discriminant is positive or negative.}

Let the ideal class we are to consider, which may be quite arbitrary, be represented by an ideal $\mathfrak{a}$ belonging to it. We then take an arbitrary ideal $\mathfrak{c}$ from the reciprocal ideal class and can find in $\mathfrak{c}$, as was worked out for the corresponding situation in \Go{\Here-61}{§ 6} (\Go{\Here-p-162}{p. 162}, Formula \FR{5-13}{(13)}), a number $\gamma$ such that the inequality
\FA{5-48}\[\left|\operatorname{Nm}\gamma\right| < \varpi \operatorname{Nm}\mathfrak{c} \cdot \left|\sqrt{D}\right| \tag{48}\]
holds. Now the principal ideal $(\gamma)$ is divisible by $\mathfrak{c}$ (see \Go{\Here-65}{§ 10}); accordingly we set
\FA{5-49}\[(\gamma) = \mathfrak{a}_0\mathfrak{c}, \tag{49}\]
and from this, applying Theorem \Go{\Here-th-t-LVIII}{LVIII}, we get
\[\left|\operatorname{Nm}\gamma\right| = \operatorname{Nm}(\gamma) = \operatorname{Nm}\mathfrak{a}_0 \cdot \operatorname{Nm}\mathfrak{c}.\]
Substituting this in \FR{5-48}{(48)} gives
\FA{5-50}\[\operatorname{Nm}\mathfrak{a}_0 < \varpi\left|\sqrt{D}\right|. \tag{50}\]
Now by \FR{5-49}{(49)} we have
\[\mathfrak{a}_0\mathfrak{c} \sim (1),\]
\Pg{185}and on the other hand $\mathfrak{c}$ was chosen so that
\[\mathfrak{a}\mathfrak{c} \sim (1).\]
Thus by Theorem \Go{\Here-th-t-XLVIp}{XLVI$'$} we have
\[\mathfrak{a}_0 \sim \mathfrak{a}.\]
So $\mathfrak{a}_0$ belongs to the given ideal class represented by the ideal $\mathfrak{a}$, and inequality \FR{5-50}{(50)} proves Theorem \Go{\Here-th-t-LIX}{LIX}. ---

All the methods and results of this chapter, where we have applied them only to cubic fields, carry over without difficulty to fields of arbitrary degree. In particular, the generalization of Theorem \Go{\Here-th-t-LIX}{LIX}, just proved, reads as follows:

\AtKey{\Here-th-t-LIXp}LIX$'$. \emph{If an algebraic number field of degree $n$ has discriminant $D$, and if among the $n$ roots of the irreducible equation of degree $n$ satisfied by a number that determines the field there are altogether $s$ pairs of complex conjugate roots, then in every ideal class of the field we can find at least one ideal whose norm is $< \left(\frac{4}{\pi}\right)^s \cdot \frac{n!}{n^n} \left|\sqrt{D}\right|$.}

The proof of this theorem follows that of Theorem \Go{\Here-th-t-LIX}{LIX} in every detail.\footnote{For the general Diophantine approximations to be used in the proof of Theorem \Go{\Here-th-t-LIXp}{LIX$'$}, cf. Geometrie der Zahlen § 40, § 42.}

\KOpening{C6}{1}{\Pg{186}Chapter Six.}{Approximation to complex quantities by numbers in the field of the third or the fourth roots of unity.}{Chapter Six. Approximation to complex quantities by numbers in the field of the third or the fourth roots of unity}

\setcounter{footnote}{0}\PaperStart{70}{§ 1. The number lattice in four dimensions and convex bodies in it}
\SecTitle{§~1.}{The number lattice in four dimensions and convex bodies in it.}

By extending the notions we formed for the plane and for space in the second and third chapters to manifolds in four real variables, we will in this chapter derive, in particular, theorems on the approximation to complex quantities 1\textsuperscript{0} by numbers in the domain of rationality of the third roots of unity, 2\textsuperscript{0} by numbers in the domain of rationality of the fourth roots of unity.

We call the totality of all integral systems of values of four real variables $x_1$, $x_2$, $y_1$, $y_2$ a \emph{number lattice in four dimensions}, and each individual system of values in it a \emph{lattice point} in the number lattice.

Let $f(x_1, x_2, y_1, y_2)$ be any single-valued function of the four arguments appearing in it that satisfies the conditions
\FA{6-1}\[f(0, 0, 0, 0) = 0 \tag{1}\]
and
\FA{6-2}\[f(x_1, x_2, y_1, y_2) > 0 \text{ for } (x_1, x_2, y_1, y_2) \neq (0, 0, 0, 0), \tag{2}\]
as well as, for every positive $t$, the functional equation
\FA{6-3}\[f(tx_1, tx_2, ty_1, ty_2) = tf(x_1, x_2, y_1, y_2) \tag{3}\]
and, for all values of the arguments, the functional inequality
\FA{6-4}\[\begin{aligned} f(x_1 + x_1^*, x_2 + x_2^*, y_1 + y_1^*, y_2 + y_2^*) \leq {} & f(x_1, x_2, y_1, y_2) \\ & + f(x_1^*, x_2^*, y_1^*, y_2^*).\end{aligned} \tag{4}\]
We can then call the region $K$ of all systems of values or \emph{points} $(x_1, x_2, y_1, y_2)$ satisfying the inequality
\FA{6-5}\[f(x_1, x_2, y_1, y_2) \leq 1 \tag{5}\]
\Pg{187}a \emph{convex body (in four dimensions)}, and specifically one that contains the origin in its interior.

If the function $f(x_1, x_2, y_1, y_2)$ has the further property that
\FA{6-6}\[f(-x_1, -x_2, -y_1, -y_2) = f(x_1, x_2, y_1, y_2), \tag{6}\]
then the body $K$ has a \emph{center} at the origin.

In what follows we will deal only with convex bodies with a center.

By the \emph{volume} of the body $K$ we mean the quadruple integral
\[J = \iiiint dx_1\, dx_2\, dy_1\, dy_2\]
taken over the region of the body.

The following theorem holds:

\AtKey{\Here-th-t-LX}LX. \emph{A convex four-dimensional body with its center at the origin, of volume $2^4 = 16$, always contains at least one other lattice point besides its center.}

This theorem can be proved exactly on the pattern of the analogous theorems for the two- and three-dimensional lattices (cf. \Go{\Here-17}{Chap. II § 5}, \Go{\Here-p-29}{p. 29}, \Go{\Here-28}{Chap. III § 2}, \Go{\Here-p-60}{p. 60}). Geometric intuition fails us here, to be sure, but all the notions and processes on which the geometric proof rested in the two cases mentioned can still be carried over to four-dimensional space, since they all had quite definite analytic definitions as well.

Let $M$ be the least value the function $f(x_1, x_2, y_1, y_2)$ can take for integral values of its arguments that are not all zero. We call the body \FR{6-5}{(5)} simply the \emph{gauge body}, and the body defined by
\[f(x_1, x_2, y_1, y_2) \leq M\]
the \emph{$M$-body} corresponding to the gauge body \FR{6-5}{(5)}. Thus this $M$-body contains lattice points on its bounding surface (and evidently always in pairs with the origin as their midpoint), but in its interior it contains no lattice point apart from the origin. Its volume must therefore, by the theorem just stated, be $\leq 16$; and since by relation \FR{6-3}{(3)} that volume works out to be $= M^4 J$, we get the following inequality for $M$:
\FA{6-7}\[M \leq \frac{2}{\sqrt[4]{J}}. \tag{7}\]

At the same time it is not hard to see that \emph{the volume of the $M$-body can be $= 16$, and thus the equality} \emph{sign \Pg{188}can hold in \FR{6-7}{(7)}, only when the body is a polyhedron bounded by finitely many planes.} For we easily see, just as we did in the corresponding places in the second and third chapters for the plane and for ordinary space, that \emph{the collection of bodies we construct homologous and congruent to the $M$-body\footnote{We are still avoiding the introduction of the notion of $M/2$-bodies and therefore speak in the statement above only of lattice points whose coordinates are all even.}, taking as their centers the individual lattice points whose $x_1$, $x_2$, $y_1$, $y_2$ are all even, fills four-dimensional space nowhere more than once, but can certainly fill it without gaps only if the surface of the gauge body is made up entirely of finitely many pieces of planes;} the assertion we have just made then follows easily.

\setcounter{footnote}{0}\PaperStart{71}{§ 2. Introducing imaginary quantities}
\SecTitle{§~2.}{Introducing imaginary quantities.}

In what follows we will consider functions $f(x_1, x_2, y_1, y_2)$, or their corresponding gauge bodies \FR{6-5}{(5)}, of a very special kind.

Let $\vartheta$ be an arbitrary complex quantity and set
\[x_1 + \vartheta x_2 = x, \quad y_1 + \vartheta y_2 = y.\]
This defines a one-to-one correspondence between the quadruple of real variables $x_1$, $x_2$, $y_1$, $y_2$ and the pair of complex variables $x$, $y$, so the function $f$ of the variables $x_1$, $x_2$, $y_1$, $y_2$ considered above can be viewed as a real-valued function $\varphi$ of the variables $x$, $y$:
\FA{6-8}\[f(x_1, x_2, y_1, y_2) = \varphi(x, y). \tag{8}\]
Along with \FR{6-1}{(1)}, \FR{6-2}{(2)}, \FR{6-3}{(3)}, \FR{6-4}{(4)}, \FR{6-6}{(6)}, as is easy to see, analogous relations then hold for the function $\varphi(x, y)$, namely:
\FA{6-9}\[\varphi(0, 0) = 0; \tag{9}\]
\FA{6-10}\[\varphi(x, y) > 0 \text{ for } (x, y) \neq (0, 0); \tag{10}\]
\FA{6-11}\[\varphi(tx, ty) = t\varphi(x, y) \text{ for (real) } t > 0; \tag{11}\]
\FA{6-12}\[\varphi(x + x^*, y + y^*) \leq \varphi(x, y) + \varphi(x^*, y^*); \tag{12}\]
\FA{6-13}\[\varphi(-x, -y) = \varphi(x, y). \tag{13}\]

Now instead of \FR{6-11}{(11)} and \FR{6-13}{(13)}, suppose further that the function $\varphi(x, y)$ has the more general property that, for any complex $\tau = \tau_1 + \vartheta\tau_2$, with $\tau_1$, $\tau_2$ taken to be \Pg{189}real,
\FA{6-14}\[\varphi(\tau x, \tau y) = |\tau| \cdot \varphi(x, y) \tag{14}\]
holds. For $f(x_1, x_2, y_1, y_2)$ this means a quite definite functional equation, easy to write down when $\vartheta$ is given. For $\vartheta = i$ it reads:
\[\begin{aligned} f(\tau_1 x_1 - \tau_2 x_2, \tau_2 x_1 + \tau_1 x_2, \tau_1 y_1 - \tau_2 y_2, \tau_2 y_1 + \tau_1 y_2) & \\ = \left|\sqrt{\tau_1^2 + \tau_2^2}\right| \cdot f(x_1, x_2, y_1, y_2); &;\end{aligned}\]
for $\vartheta = j = \frac{-1 + \sqrt{-3}}{2}$:
\[\begin{aligned} f(\tau_1 x_1 - \tau_2 x_2, \tau_2 x_1 + (\tau_1 - \tau_2) x_2, \tau_1 y_1 - \tau_2 y_2, \tau_2 y_1 + (\tau_1 - \tau_2) y_2) & \\ = \left|\sqrt{\tau_1^2 - \tau_1 \tau_2 + \tau_2^2}\right| \cdot f(x_1, x_2, y_1, y_2). &.\end{aligned}\]

We will now restrict ourselves to the two cases just given, $\vartheta = i$ and $\vartheta = j$, and so from now on we will always understand $\vartheta$ to be either of these two values. As soon as $x_1$, $x_2$, $y_1$, $y_2$ are taken to be rational integers, $x$, $y$ represent arbitrary integers in the field of $i$ or of $j$, as the case may be. With this understood, we will also speak of the lattice and of lattice points in $x$, $y$ instead of in $x_1$, $x_2$, $y_1$, $y_2$.

It will be important in what follows that the two number fields just named, $K(i)$ and $K(j)$, have units other than $\pm 1$. The first field has the four units $\pm 1$, $\pm i$ in all, and the second has the six units $\pm 1$, $\pm j$, $\pm j^2$ in all; these are all the fourth roots of unity and all the sixth roots of unity, respectively.

\setcounter{footnote}{0}\PaperStart{72}{§ 3. Lattice points on an M-body}
\SecTitle{§~3.}{Lattice points on an $M$-body.}

Let a convex $M$-body be given by an inequality
\FA{6-15}\[\varphi(x, y) \leq M, \tag{15}\]
where the function $\varphi(x, y)$ of the complex variables $x = x_1 + \vartheta x_2$, $y = y_1 + \vartheta y_2$ has the properties listed in \Go{\Here-71}{§ 2}, and let $(x = p, y = q)$ be a lattice point on the surface of this $M$-body, so that
\FA{6-16}\[\varphi(p, q) = M. \tag{16}\]
Then $p$, $q$ are necessarily coprime numbers in $K(\vartheta)$. For if they had a divisor $t$ (real or complex) in common that was not one of the units of the field, then $p/t$, $q/t$ would also be integers in $K(\vartheta)$, and so, by
\[\varphi\left(\frac{p}{t}, \frac{q}{t}\right)\Sic{21} = \frac{1}{|t|} M < M,\]
\Pg{190}the $M$-body would contain in its interior a lattice point different from $(0, 0)$, namely $(p/t, q/t)$. But this would contradict the meaning of such a body. Now let $\varepsilon$ be any of the four or six units in the number field $K(\vartheta)$ we are working with ($\vartheta = i$ or $= j$, respectively). Then, along with $(p, q)$, the other three or five lattice points $(\varepsilon p, \varepsilon q)$ will lie on the surface of the $M$-body \FR{6-15}{(15)}, by \FR{6-14}{(14)}. Apart from these, no further lattice point of the kind $(\tau p, \tau q)$ can lie on the $M$-body, for then, since $p$, $q$ are coprime, $\tau$ would have to be an integer; on the other hand, by \FR{6-14}{(14)} and \FR{6-16}{(16)} we would have to have $|\tau| = 1$. Together these conditions can hold only if $\tau$ is a root of unity (cf. \Go{\Here-53}{Chap. IV § 7}).

If the surface of the $M$-body \FR{6-15}{(15)} contains still other lattice points besides the four or six just indicated, we will call the $M$-body a \emph{fourfold} $M$-body (by analogy with the triple steps in \Go{\Here-41}{Chap. III § 15}). Let $(r, s)$ then be one of these further lattice points. Then \emph{with the help of Theorem} \Go{\Here-th-t-LX}{LX} \emph{we can find an upper bound at once for the absolute value of the determinant $ps - qr = E$}; this fact will serve us well in an investigation further on, in \Go{\Here-73}{§ 4} and § \Go{\Here-77}{8}.

First, then, we find two integers $p^*$, $q^*$ in $K(\vartheta)$ such that
\[pq^* - qp^* = 1,\]
and transform the manifold of $x$, $y$ by the equations
\FA{6-17}\[\begin{aligned} x &= pX + p^*Y, \\ y &= qX + q^*Y\end{aligned} \tag{17}\]
into a manifold of $X$, $Y$, where
\[X = X_1 + \vartheta X_2, \quad Y = Y_1 + \vartheta Y_2\]
and $X_1$, $X_2$, $Y_1$, $Y_2$ are real. This takes the number lattice of $x_1$, $x_2$, $y_1$, $y_2$ into the number lattice of $X_1$, $X_2$, $Y_1$, $Y_2$, and in particular takes the points $(x, y) = (p, q)$, $(r, s)$ into the points $(X, Y) = (1, 0)$, $(q^*r - p^*s = R, -qr + ps = S = E)$, respectively. At the same time the function $\varphi(x, y)$ becomes a function $\Phi(X, Y)$, which, as is easy to see, inherits in full the properties analogous to \FR{6-9}{(9)}, \FR{6-10}{(10)}, \FR{6-12}{(12)}, \FR{6-14}{(14)}.

We now consider the body defined by the inequality
\FA{6-18}\[\Psi(X, Y) = \left|X - \frac{R}{S} Y\right| + \left|\frac{Y}{S}\right| \leq 1, \tag{18}\]
which has the lattice points $(X, Y) = (1, 0)$, $(R, S)$ on its surface. This body, which is convex as well, is wholly \Pg{191}contained in the given $M$-body \FR{6-15}{(15)}. For if we introduce two new complex variables by
\[X - \frac{R}{S} Y = \Xi, \quad \frac{Y}{S} = \Eta,\]
condition \FR{6-18}{(18)} becomes
\FA{6-19}\[|\Xi| + |\Eta| \leq 1. \tag{19}\]
Now, by \FR{6-12}{(12)} and \FR{6-14}{(14)}, we always have
\[\begin{aligned} \Phi(X, Y) &= \Phi(\Xi + R\Eta, S\Eta) \leq \Phi(\Xi, 0) + \Phi(R\Eta, S\Eta) \\ &= |\Xi| \Phi(1, 0) + |\Eta| \Phi(R, S) = (|\Xi| + |\Eta|) M,\end{aligned}\]
so every point of \FR{6-18}{(18)} belongs to the $M$-body \FR{6-15}{(15)} as well. Thus the region \FR{6-18}{(18)} is evidently itself an $M$-body again. If we denote by $J_0$ the volume of this last $M$-body, then by Theorem \Go{\Here-th-t-LX}{LX} and the remark at the end of \Go{\Here-70}{§ 1} it necessarily satisfies the inequality
\[J_0 < 16.\]
For this $J_0$ we first get, on introducing new real variables $\Xi_1$, $\Xi_2$, $\Eta_1$, $\Eta_2$ by the equations
\[\begin{aligned} \Xi_1 + \vartheta \Xi_2 &= X - \frac{R}{S} Y = \Xi, \\ \Eta_1 + \vartheta \Eta_2 &= \qquad \frac{Y}{S} \quad = \Eta,\end{aligned}\]
the formula
\[J_0 = \left|\frac{d(x_1, x_2, y_1, y_2)}{d(\Xi_1, \Xi_2, \Eta_1, \Eta_2)}\right| \cdot \iiiint d\Xi_1 \, d\Xi_2 \, d\Eta_1 \, d\Eta_2,\]
where the quadruple integral extends over the region \FR{6-19}{(19)}. If in this integral, when $\vartheta = i$, we set
\[\begin{aligned} \Xi_1 &= t \cos \omega, & \Xi_2 &= t \sin \omega, \\ \Eta_1 &= t^* \cos \omega^*, & \Eta_2 &= t^* \sin \omega^*,\end{aligned}\]
we get
\[\iiiint d\Xi_1 \, d\Xi_2 \, d\Eta_1 \, d\Eta_2 = 4\pi^2 \iint\limits_{(t \geq 0,\, t^* \geq 0,\, t + t^* \leq 1)} t t^* \, dt \, dt^* = \frac{\pi^2}{6};\]
when $\vartheta = j$, on the other hand, if we set
\[\begin{aligned} \Xi_1 - \frac{1}{2} \Xi_2 &= t \cos \omega, & \frac{\sqrt{3}}{2} \Xi_2 &= t \sin \omega, \\ \Eta_1 - \frac{1}{2} \Eta_2 &= t^* \cos \omega^*, & \frac{\sqrt{3}}{2} \Eta_2 &= t^* \sin \omega^*,\end{aligned}\]
\Pg{192}we get
\[\iiiint d\Xi_1 \, d\Xi_2 \, d\Eta_1 \, d\Eta_2 = \frac{16\pi^2}{3} \iint\limits_{(t \geq 0,\, t^* \geq 0,\, t + t^* \leq 1)} t t^* \, dt \, dt^* = \frac{2\pi^2}{9}.\]
Furthermore, the Jacobian determinant $\frac{d(x_1, x_2, y_1, y_2)}{d(\Xi_1, \Xi_2, \Eta_1, \Eta_2)}$, as we can easily see by bringing in the complex conjugates of $x$, $y$, $\Xi$, $\Eta$, works out to be
\[\left|\frac{d(x, y)}{d(X, Y)}\right|^2 \cdot \left|\frac{d(X, Y)}{d(\Xi, \Eta)}\right|^2 = |S^2| = |E^2|.\]
So in the end we get
\[\begin{aligned} J_0 &= \frac{\pi^2}{6} |E|^2 \text{ when } \vartheta = i, \\ J_0 &= \frac{2\pi^2}{9} |E|^2 \text{ when } \vartheta = j.\end{aligned}\]

From this, using $J_0 < 16$, we now get the following \emph{bounds for} $|E|^2$:
\FA{6-20}\[|E|^2 < \frac{96}{\pi^2} < 10 \text{ when } \vartheta = i, \tag{20}\]
\FA{6-21}\[|E|^2 < \frac{72}{\pi^2} < 8 \text{ when } \vartheta = j. \tag{21}\]

\setcounter{footnote}{0}\PaperStart{73}{§ 4. Finding exactly which values of E are admissible for the number field K(i). Character of fourfold M-bodies}
\SecTitle{§~4.}{Finding exactly which values of $E$ are admissible for the number field $K(i)$. Character of fourfold $M$-bodies.}

We now want to determine the possible values of $E$ more precisely, considering each of the two cases $\vartheta = i, j$ separately.

When $\vartheta = i$, the norm of $E$ can take at most the values $1, 2, 3, \ldots, 9$ so far as \FR{6-20}{(20)} tells us. Of these, however, only $1, 2, 4, 5, 8, 9$ are actually norms of certain integers in $K(i)$\footnote{That is, they are of the form $S_1^2 + S_2^2$ with rational integers $S_1$, $S_2$.}, namely the norms, respectively, of the numbers $\varepsilon$, $\varepsilon(1 + i)$, $2\varepsilon$, $\varepsilon(2 \pm i)$, $2\varepsilon(1 + i)$, $3\varepsilon$, where $\varepsilon$ again denotes any one of the values $\pm 1$, $\pm i$. Now a convex body with center at $O$ set up to satisfy condition \FR{6-14}{(14)} always contains, along with a point $(R, S)$, all the points $(\varepsilon R, \varepsilon S)$; on the other hand, complex conjugate systems of numbers here give rise to entirely analogous conclusions. Thus we need only examine whether and under what circumstances $E = S$ can take the values $1$, $1 + i$, $2$, $2 + i$, $2 + 2i$, $3$.

We first pursue the assumption $E = 3$. Since $R$, $S = E$ \Pg{193}are in any case supposed to be coprime, $R$ would here have to be congruent to one of the numbers $\pm 1$, $\pm i$, $\pm 1 \pm i$ modulo 3. For these eight numbers together with 0 form a complete system of residues modulo 3 in $K(i)$, and they are all coprime to 3, which is a prime number in $K(i)$. So we could choose an integer $X$ such that
\[\left| X - \frac{R}{S} \right| \leq \left| \frac{1+i}{S} \right| = \frac{\sqrt{2}}{3}\]
and consequently
\[\Psi(X, 1) \leq \frac{\sqrt{2}+1}{3} < 1.\]
But then the lattice point $(X, 1)$ in question would lie in the interior of the $M$-body \FR{6-18}{(18)} and would at the same time be different from the origin, which is impossible. This rules out the case $E = 3$ here.

Next we take the cases $E = 2 + 2i$, $2 + i$ together. In the first case $R$ would necessarily be congruent to one of the numbers $\pm 1$, $\pm i$ modulo $(2 + 2i)$, and in the other to one of the same numbers modulo $(2 + i)$. This shows that in both cases we could find an integer $X$ such that
\[\left| X - \frac{R}{S} \right| = \frac{1}{|S|}.\]
Then for this $X$ we would have
\[\begin{aligned} \Psi(X, 1) = \frac{2}{|S|} &= \frac{1}{\sqrt{2}} \text{ when } S = 2 + 2i, \\ &= \frac{2}{\sqrt{5}} \text{ when } S = 2 + i,\end{aligned}\]
and so in both cases
\[\Psi(X, 1) < 1,\]
which would again lead to a contradiction. The cases $E = 2 + 2i$, $2 + i$ are thus ruled out here too.

We can now also set aside the case $E = 2$ for the later discussion by linking it to the case $E = 1$. Indeed, for $S = 2$ we must have $R \equiv 1$ or $\equiv i \pmod{2}$. So in this case we can find an integer $X$ such that
\[\left| X - \frac{R}{S} \right| = \frac{1}{2},\]
and thus
\[\Psi(X, 1) = 1.\]
The lattice point $(X, 1)$ in question then lies on the surface of the body \FR{6-18}{(18)}, so it also belongs to the $M$-body \FR{6-15}{(15)} \Pg{194}and eo ipso can likewise lie only on the surface of this last body, since as an $M$-body it contains the origin as the only lattice point in its interior. Now let $r^*$, $s^*$ be the $x, y$-coordinates of the lattice point $(X, 1)$ just mentioned, and let us look at the combination $(p, q)$ and $(r^*, s^*)$ in place of the lattice points $(p, q)$ and $(r, s)$. For these last two lattice points we then have
\FA{6-22}\[E^* = \begin{vmatrix} p, & r^* \\ q, & s^* \end{vmatrix} = \begin{vmatrix} 1, & X \\ 0, & 1 \end{vmatrix} = 1, \tag{22}\]
so in the case $E = ps - qr = 2$ we can always also find a lattice point $(r^*, s^*)$ on the surface of the $M$-body \FR{6-15}{(15)} such that the determinant analogous to $E$ is $E^* = ps^* - qr^* = 1$.

It is enough, therefore, to examine further only the cases $E = 1$, $1 + i$.

First let $E = ps - qr = 1$. We now transform the number lattice of $x$, $y$ by the substitution
\FA{6-23}\[\begin{aligned} x &= pX + rY, \\ y &= qX + sY\end{aligned} \tag{23}\]
into a number lattice of $X$, $Y$, with the points $(x, y) = (p, q)$, $(r, s)$ going over into the points $(X, Y) = (1, 0)$, $(0, 1)$, respectively. At the same time the function $\varphi(x, y)$ becomes a function of $X$, $Y$, which we will again denote by $\Phi(X, Y)$. For simplicity we will take the $M$-body \FR{6-15}{(15)} to be a gauge body, so that $M = 1$. This body is then defined in the lattice of $X$, $Y$ by the inequality
\FA{6-24}\[\Phi(X, Y) \leq 1. \tag{24}\]
At the same time we have, on the one hand,
\FA{6-25}\[\Phi(1, 0) = 1, \quad \Phi(0, 1) = 1, \tag{25}\]
and on the other hand, for every integral system of values $(G, H)$ different from $(0, 0)$, we always have
\FA{6-26}\[\Phi(G, H) \geq 1. \tag{26}\]

\emph{The infinitely many inequalities \FR{6-26}{(26)} can now}, as we will show, \emph{given that the two equations \FR{6-25}{(25)} hold, be replaced entirely by a finite selection from among them, namely these twelve:}
\FA{6-27}\[\begin{gathered} \Phi(\varepsilon, 1) \geq 1, \quad \Phi(\varepsilon, 1 + i) \geq 1, \quad \Phi(\varepsilon(1 + i), 1) \geq 1, \\ (\varepsilon = \pm 1, \ \pm i),\end{gathered} \tag{27}\]
\emph{so that all the inequalities \FR{6-26}{(26)} follow from \FR{6-25}{(25)} and \FR{6-27}{(27)} alone.}

\Pg{195}Indeed, \FR{6-25}{(25)} and \FR{6-27}{(27)} guarantee, first of all, every inequality \FR{6-26}{(26)} in which $G$, $H$ are both $< 2$ in absolute value. Now suppose we have two further integers $G$, $H$ $(\neq 0, 0)$ for which, contrary to \FR{6-26}{(26)},
\FA{6-28}\[\Phi(G, H) < 1. \tag{28}\]
We can take $G$, $H$ to be coprime and, without any essential restriction, assume, say, $|H| \geq |G|$; then in any case we have to assume $|H| \geq 2$. We set
\[\frac{G}{H} = T_1 + iT_2,\]
so that $T_1$, $T_2$ are real, and can then choose, for $T_1$, $T_2$, two rational integers $X_1$, $X_2$ such that
\[|X_1 - T_1| \leq \frac{1}{2}, \quad |X_2 - T_2| \leq \frac{1}{2},\]
so that for $X = X_1 + iX_2$ we certainly have
\FA{6-29}\[\left| X - \frac{G}{H} \right| = \left| \sqrt{(X_1 - T_1)^2 + (X_2 - T_2)^2} \right| \leq \frac{1}{\sqrt{2}}. \tag{29}\]
We then write down for the value $\Phi(X, 1)$ the inequality
\[\begin{aligned} \Phi(X, 1) &\leq \Phi\left( X - \frac{G}{H}, 0 \right) + \Phi\left( \frac{G}{H}, 1 \right) \\ &= \left| X - \frac{G}{H} \right| \Phi(1, 0) + \frac{1}{|H|} \Phi(G, H),\end{aligned}\]
from which \FR{6-25}{(25)} and \FR{6-28}{(28)} give us further
\FA{6-30}\[\Phi(X, 1) < \left| X - \frac{G}{H} \right| + \frac{1}{|H|}. \tag{30}\]

By \FR{6-29}{(29)} the right-hand side here is certain to be $< 1$ as soon as
\[\frac{1}{|H|} < 1 - \frac{1}{\sqrt{2}},\]
or, equivalently,
\[|H|^2 > \left( 2 + \sqrt{2} \right)^2,\]
so certainly if $|H|^2 \geq 12$. Under that last assumption it always follows for the value $X$ in question that
\[\Phi(X, 1) < 1.\]

If, on the other hand, we assume $|H|^2 \leq 11$, it is enough for us (since we can still replace $G$, $H$ by $\varepsilon G$, $\varepsilon H$ with a suitably chosen unit $\varepsilon$) to consider just the following values of $H$:
\Pg{196}\[1, \quad 1 + i, \quad 2, \quad 2 \pm i, \quad 2(1 + i), \quad 3, \quad (1 + i)(2 \pm i).\]
But $H = 1$ and $H = 1 + i$ are ruled out here by the assumption $|H| \geq 2$. For $H = 2$, $2 \pm i$, $2(1 + i)$, $3$, as we showed at the beginning of this section, we can always find an integer $X$ such that
\[\left| X - \frac{G}{H} \right| + \frac{1}{|H|} \leq 1\]
and consequently, by \FR{6-30}{(30)},
\[\Phi(X, 1) < 1.\]
The same holds, finally, in the case $H = (1 + i)(2 \pm i)$, as we see by reasoning exactly as we did in the cases $H = 2 \pm i$, $2(1 + i)$ (\Go{\Here-p-193}{p. 193}), since here $G$, being coprime to $H$, can be congruent only to one of the four numbers $\pm 1$, $\pm i$ modulo $H$.

Thus for each of the values of $H$ in question, \FR{6-28}{(28)} leads us to an inequality
\FA{6-31}\[\Phi(X, 1) < 1, \tag{31}\]
where $X$ in each case denotes a particular integer satisfying the inequality
\[\left| X - \frac{G}{H} \right| < 1\]
and consequently the inequality
\[|X| \leq \left| X - \frac{G}{H} \right| + \left| \frac{G}{H} \right| < 2,\]
so that it is certainly one of the numbers $0$, $\varepsilon$, $\varepsilon(1 + i)$. But eo ipso every such inequality \FR{6-31}{(31)} contradicts one of the relations \FR{6-25}{(25)}, \FR{6-27}{(27)} assumed to hold. The assumption \FR{6-28}{(28)} thus turns out to be inadmissible, and the assertion made on \Go{\Here-p-194}{p. 194} is correct. ---

Secondly, let $E = ps - qr = 1 + i$. We note first that for $p$, $q$, and likewise for $r$, $s$, as pairs of coprime numbers, the only systems of residues modulo $1 + i$ that can evidently come into question here are 1,0; 0,1; 1,1. And so, in view of
\[ps - qr \equiv 0 \pmod{1 + i},\]
we must have
\[p \equiv r, \quad q \equiv s \pmod{1 + i},\]
and consequently
\[p + r \equiv 0, \quad q + s \equiv 0 \pmod{1 + i}.\]

\Pg{197}In this case we again introduce new variables $X$, $Y$ according to the transformation equations \FR{6-23}{(23)}, so that the points $(x, y) = (p, q)$, $(r, s)$ go over into the points $(X, Y) = (1, 0)$, $(0, 1)$, respectively. To every lattice point in $X$, $Y$ there then corresponds a lattice point in $x$, $y$. But by
\[X = \frac{sx - ry}{1 + i}, \quad Y = \frac{-qx + py}{1 + i}\Sic{23}\]
the reverse does not always hold here: \emph{the lattice points in $x$, $y$ will this time correspond not only to lattice points in $X$, $Y$ but in part also to points $(X, Y)$ with fractional coordinates of the form $X = U/(1 + i)$, $Y = V/(1 + i)$, where $U$, $V$ are integers.} Here $U$, $V$ must both be $\equiv 1 \pmod{1 + i}$, for of the other possibilities, $U \equiv 0$, $V \equiv 0 \pmod{1 + i}$ is out of the question for fractional $X$, $Y$, and the possibilities $U \equiv 1$, $V \equiv 0 \pmod{1 + i}$ and $U \equiv 0$, $V \equiv 1 \pmod{1 + i}$ must also be ruled out. For in the first of these, \FR{6-23}{(23)} would give
\[x \equiv \frac{p}{1 + i}, \quad y \equiv \frac{q}{1 + i} \pmod{1},\]
and in the other
\[x \equiv \frac{r}{1 + i}, \quad y \equiv \frac{s}{1 + i} \pmod{1},\]
so that in the first case $p$, $q$, and in the second $r$, $s$, would have to have the common divisor $1 + i$, which is certainly not true in either case. Conversely, for every pair of values $X = U/(1 + i)$, $Y = V/(1 + i)$ in which $U$, $V$ are both integral and $\equiv 1 \pmod{1 + i}$, the equations
\[x = \frac{pU + rV}{1 + i}, \quad y = \frac{qU + sV}{1 + i}\]
give an integral pair of values $x$, $y$, since by what was said on the preceding page about $p$, $q$, $r$, $s$ we will always have
\[\begin{aligned} pU + rV &\equiv p + r \equiv 0 \pmod{1 + i}, \\ qU + sV &\equiv q + s \equiv 0 \pmod{1 + i}.\end{aligned}\]
So we see that to get the lattice in $x$, $y$, we have to add to the lattice in $X$, $Y$ all the points $\left(X + \frac{1}{1 + i}, \; Y + \frac{1}{1 + i}\right)$ with arbitrary integral $X$, $Y$.

Thus in the case $E = 1 + i$, if we again represent the $M$-body at hand as in \FR{6-24}{(24)}, we have on the one hand
\FA{6-32}\[\Phi(1, 0) = 1, \quad \Phi(0, 1) = 1, \tag{32}\]
and on the other, for every integral pair of values $(G, H)$ \Pg{198}different from $(0, 0)$,
\FA{6-33}\[\Phi(G, H) \geq 1, \tag{33}\]
and in addition, for any integral pair of values $(G, H)$,
\FA{6-34}\[\Phi\left(G + \frac{1}{1 + i}, \quad H + \frac{1}{1 + i}\right) \geq 1. \tag{34}\]

\emph{Given that the two equations \FR{6-32}{(32)} hold, the infinitely many inequalities \FR{6-33}{(33)}, \FR{6-34}{(34)} can now be replaced entirely by just the following four among them:}
\[\Phi\left(\frac{\varepsilon}{1 + i}, \quad \frac{1}{1 + i}\right) \geq 1, \qquad (\varepsilon = \pm 1, \; \pm i),\]
\emph{or, what is the same thing, by the four inequalities}
\FA{6-35}\[\Phi(\varepsilon, 1) \geq \sqrt{2}. \tag{35}\]

Indeed, from the inequalities \FR{6-35}{(35)} we first get, by rules \FR{6-12}{(12)} and \FR{6-14}{(14)},
\[\Phi(\varepsilon(1 + i), 1) + \Phi(0, i) \geq \Phi(\varepsilon(1 + i), 1 + i) = \sqrt{2}\, \Phi(\varepsilon, 1) \geq 2,\]
and thus, using \FR{6-32}{(32)},
\FA{6-36}\[\Phi(\varepsilon(1 + i), 1) \geq 1. \tag{36}\]
In just the same way we get
\FA{6-37}\[\Phi(\varepsilon, \; 1 + i) \geq 1; \tag{37}\]
but from the eight inequalities \FR{6-36}{(36)}, \FR{6-37}{(37)}, the four inequalities \FR{6-35}{(35)}, and the two equations \FR{6-32}{(32)}, we already get all the inequalities \FR{6-33}{(33)}, as we showed in examining the case $E = 1$.

As for the inequalities \FR{6-34}{(34)}, suppose next, contrary to our assertion, that while \FR{6-32}{(32)} and \FR{6-35}{(35)} hold, for some pair of integers $G$, $H$ we have
\FA{6-38}\[\Phi\left(G + \frac{1}{1 + i}, \; H + \frac{1}{1 + i}\right) < 1, \tag{38}\]
or, on setting
\FA{6-39}\[(1 + i)G + 1 = U, \quad (1 + i)H + 1 = V, \tag{39}\]
\FA{6-40}\[\Phi(U, V) < \sqrt{2}. \tag{40}\]
We may assume $|U| \leq |V|$ here without any essential restriction. Moreover, we may suppose that $U$ is neither identical to nor associated with $V$, since otherwise \FR{6-40}{(40)} would give an inequality
\[\Phi(\varepsilon, 1) < \frac{\sqrt{2}}{|V|}\]
\Pg{199}in contradiction to \FR{6-35}{(35)}. We must now assume $|V| \geq \sqrt{2}$. We now choose a unit $\varepsilon$ in $K(i)$ so that in
\[\frac{U}{\varepsilon V} = \left|\frac{U}{\varepsilon V}\right| e^{i\omega}\]
we have
\[-\frac{\pi}{4} \leq \omega < \frac{\pi}{4}.\]
Then, since $U \neq 0$, we certainly have
\FA{6-41}\[\left|1 - \frac{U}{\varepsilon V}\right| < 1 \tag{41}\]
(see \Go{\Here-fig-72}{Fig. 72}, \Go{\Here-p-206}{p. 206}). Next, for the value of the function $\Phi(\varepsilon, 1)$, we write down the inequality
\[\begin{aligned} \Phi(\varepsilon, 1) &\leq \Phi\left(\varepsilon - \frac{U}{V}, \; 0\right) + \Phi\left(\frac{U}{V}, \; 1\right) \\ &= \left|\varepsilon - \frac{U}{V}\right| \Phi(1, 0) + \left|\frac{1}{|V|}\right| \Phi(U, V),\end{aligned}\]
from which by \FR{6-32}{(32)} and \FR{6-40}{(40)} we then get
\[\Phi(\varepsilon, 1) < \sqrt{2}\left(\frac{\left|\varepsilon - \frac{U}{V}\right|}{\sqrt{2}} + \frac{1}{|V|}\right).\]

By \FR{6-41}{(41)} the expression in parentheses on the right is now certain to be $< 1$ when $|V|^2 \geq 12$ (cf. \FR{6-29}{(29)}, \FR{6-30}{(30)} above and the text that follows), and then we get
\[\Phi(\varepsilon, 1) < \sqrt{2},\]
in contradiction to \FR{6-35}{(35)}. If, on the other hand, $|V|^2 \leq 11$, then $V$, since by \FR{6-39}{(39)} it is not divisible by $1 + i$, can only be identical to or associated with one of the values $2 \pm i$, $3$. We need only discuss the cases $V = 2 \pm i$ and $V = 3$ themselves, since we can multiply $U$, $V$ by one and the same unit if needed.

Now in the case $V = 3$ we would have to have $U = \varepsilon$ or $= \varepsilon(2 \pm i)$; we would then have
\[\left|\varepsilon - \frac{U}{V}\right| = \left|1 - \frac{1}{3}\right| = \frac{2}{3}\]
or
\[\left|\varepsilon - \frac{U}{V}\right| = \left|1 - \frac{2 \pm i}{3}\right| = \frac{\sqrt{2}}{3},\]
\Pg{200}respectively, and consequently
\[\Phi(\varepsilon, 1) < \frac{2 + \sqrt{2}}{3} < \sqrt{2}.\]

In the cases $V = 2 \pm i$, on the other hand, $U$ would, because $|U| \leq |V|$, necessarily be either $= \varepsilon$ or $= \pm \varepsilon i(2 \mp i)$, where $\varepsilon$ denotes any unit in $K(i)$. On the first assumption we would have
\[\left|\varepsilon - \frac{U}{V}\right| = \left|1 - \frac{1}{2 \pm i}\right| = \sqrt{\frac{2}{5}},\]
and on the second
\[\left|\varepsilon - \frac{U}{V}\right| = \left|1 - \frac{1 \pm 2i}{2 \pm i}\right| = \sqrt{\frac{2}{5}},\]
so in either case we would get
\[\Phi(\varepsilon, 1) < \frac{2\sqrt{2}}{\sqrt{5}} < \sqrt{2}.\]

So in every case assumption \FR{6-40}{(40)} would lead to an inequality
\[\Phi(\varepsilon, 1) < \sqrt{2}.\]
But such an inequality contradicts inequality \FR{6-35}{(35)}, which shows that assumption \FR{6-40}{(40)} is inadmissible and that the assertion made on \Go{\Here-p-198}{p. 198} is correct.

\setcounter{footnote}{0}\PaperStart{74}{§ 5. A theorem on two binary linear forms in complex variables for the number field K(i)}
\SecTitle{§~5.}{A theorem on two binary linear forms in complex variables for the number field $K(i)$.}

We will now develop the most important application of what we have worked out here for the case $\vartheta = i$, and only then consider what is different in the case $\vartheta = j$.

Let
\[\begin{aligned} \xi &= \alpha x + \beta y, \\ \eta &= \gamma x + \delta y\Sic{24}\end{aligned}\]
be two linear forms in the \emph{complex} variables $x$, $y$, with arbitrary complex coefficients $\alpha$, $\beta$, $\gamma$, $\delta$ and nonzero determinant
\[\Delta = \alpha\delta - \beta\gamma.\]

Let the decomposition into real and imaginary \Pg{201}parts be
\[\begin{aligned} x &= x_1 + ix_2, & y &= y_1 + iy_2, \\ \xi &= \xi_1 + i\xi_2, & \eta &= \eta_1 + i\eta_2.\end{aligned}\]
We consider the region of all systems of values $(x, y)$ that satisfy both inequalities
\FA{6-42}\[|\xi| \leq 1, \quad |\eta| \leq 1 \tag{42}\]
at once. We can also combine these two conditions in the single condition
\FA{6-43}\[\varphi(x, y) = \max(|\xi|, |\eta|) \leq 1, \tag{43}\]
and it is easy to check that the function $\varphi(x, y)$ so introduced satisfies conditions \FR{6-9}{(9)}, \FR{6-10}{(10)}, \FR{6-12}{(12)}, \FR{6-14}{(14)}, so that \FR{6-43}{(43)}, that is, \FR{6-42}{(42)}, represents a convex body with its center at the origin. This body has volume
\[J = \left|\frac{d(x_1, x_2, y_1, y_2)}{d(\xi_1, \xi_2, \eta_1, \eta_2)}\right| \iiiint d\xi_1\, d\xi_2\, d\eta_1\, d\eta_2,\]
where the quadruple integral is to be taken over the region
\[\xi_1^2 + \xi_2^2 \leq 1, \quad \eta_1^2 + \eta_2^2 \leq 1\]
and so is equal to $\pi^2$. Further, if the complex conjugates of $x, y, \xi, \eta, \Delta$ are denoted by $x', y', \xi', \eta', \Delta'$, respectively, then we have
\[\frac{d(x_1, x_2, y_1, y_2)}{d(\xi_1, \xi_2, \eta_1, \eta_2)} = \frac{\frac{d(\xi, \eta, \xi', \eta')}{d(\xi_1, \xi_2, \eta_1, \eta_2)}}{\frac{d(x, y, x', y')}{d(x_1, x_2, y_1, y_2)}} \cdot \frac{1}{\frac{d(\xi, \eta, \xi', \eta')}{d(x, y, x', y')}}.\]
Now the first quotient on the right is evidently $= 1$, so from this we get at once
\[\frac{d(x_1, x_2, y_1, y_2)}{d(\xi_1, \xi_2, \eta_1, \eta_2)} = \frac{1}{\Delta\Delta'} = \frac{1}{|\Delta|^2},\]
and in this way we get
\[J = \frac{\pi^2}{|\Delta|^2}.\]
Now take the $M$-body that arises by dilating the body \FR{6-42}{(42)} suitably from the origin, and is given by the inequalities
\[|\xi| \leq M, \quad |\eta| \leq M.\]
Its volume is
\FA{6-44}\[M^4 J = \frac{M^4\pi^2}{|\Delta|^2}, \tag{44}\]
\Pg{202}and since by Theorem \Go{\Here-th-t-LX}{LX} and the remark made at \FR{6-7}{(7)} this volume must in the present case be $< 16$, we get
\[\frac{M^4\pi^2}{|\Delta|^2} < 16,\]
hence
\FA{6-45}\[M < \frac{2}{\sqrt{\pi}}\sqrt{|\Delta|}. \tag{45}\]
Bearing in mind what $M$ means, we have proved with \FR{6-45}{(45)} the following theorem:

\AtKey{\Here-th-t-LXI}LXI. \emph{Given two linear forms $\xi, \eta$ in two complex variables with arbitrary complex coefficients and nonzero determinant $\Delta$, we can always assign to the variables two integers of the field of $i$, not both zero, such that for these numbers}
\FA{6-46}\[|\xi| < \frac{2}{\sqrt{\pi}}\sqrt{|\Delta|}, \quad |\eta| < \frac{2}{\sqrt{\pi}}\sqrt{|\Delta|} \tag{46}\]
\emph{hold.}

\setcounter{footnote}{0}\PaperStart{75}{§ 6. Exact determination of the minimum of two binary linear forms in complex variables for K(i)}
\SecTitle{§~6.}{Exact determination of the minimum of two binary linear forms in complex variables for $K(i)$.}

The inequality signs in \FR{6-46}{(46)} prove that the least value taken by the function $\max(|\xi|, |\eta|)$ for integral $x, y$ in the field $K(i)$ other than the pair $0, 0$ is indeed always $< \frac{2}{\sqrt{\pi}}\sqrt{|\Delta|}$, but never reaches this upper bound. Our task now is to find the exact upper bound, depending only on $\Delta$, for this minimum $M$ of $\max(|\xi|, |\eta|)$, that is, to find the greatest possible value of $\frac{M}{\sqrt{|\Delta|}}$ as the coefficients $\alpha, \beta, \gamma, \delta$ vary arbitrarily, and of course to show at the same time that such a greatest value exists.

If we multiply all the coefficients in $\xi, \eta$ by an arbitrary positive constant $t$, so that at the same time $M$ becomes $M^* = tM$ and $\Delta$ becomes $\Delta^* = t^2\Delta$, then evidently $\frac{M^*}{\sqrt{|\Delta^*|}} = \frac{M}{\sqrt{|\Delta|}}$ remains unchanged. If we now take $t = 1/M$ and again write $\alpha, \beta, \gamma, \delta$ for $t\alpha, t\beta, t\gamma, t\delta$, respectively, and $\Delta$ for $\Delta^*$, we see that our task comes down to \emph{finding the maximum of $1/|\Delta|$ or the minimum of $|\Delta|$ as $\alpha, \beta, \gamma, \delta$ vary arbitrarily, subject to the stipulation that the body \FR{6-42}{(42)} contains no lattice point in its interior other than the origin, but \Pg{203}does} \emph{contain lattice points on its boundary.} If we also keep in mind relation \FR{6-44}{(44)}, we can put the same problem in another way: \emph{with the lattice in $x, y$ held fixed, maximize the volume of the gauge body \FR{6-42}{(42)} while keeping it an $M$-body.}

It is easy to see, first of all, that \emph{the boundary of such a maximal $M$-body \FR{6-42}{(42)} must contain both lattice points at which $|\xi| = 1$, $|\eta| < 1$ and lattice points at which $|\xi| < 1$, $|\eta| = 1$.} For if the boundary of such a body contained no lattice point for which $|\xi| < 1$, $|\eta| = 1$, so that all the lattice points on the boundary of the body lay on the particular surface $|\xi| = 1$, then the region
\FA{6-47}\[|\xi| \leq 1, \quad |\eta| \leq t \tag{47}\]
would still be an $M$-body for values of $t$ that are $> 1$, up to a certain bound; but as this $M$-body \FR{6-47}{(47)} changes continuously with $t$, its volume would keep increasing with $t$ relative to the volume of the $M$-body \FR{6-42}{(42)}, so the body \FR{6-42}{(42)} would not yet be a maximal $M$-body. In exactly the same way we show that a maximal $M$-body \FR{6-42}{(42)} must also have lattice points for which $|\xi| = 1$, $|\eta| < 1$. A maximal $M$-body of the kind we seek must therefore in any case be a fourfold $M$-body.

Suppose now that there are two lattice points $(x, y) = (p, q)$, $(r, s)$ on the surface of the $M$-body \FR{6-42}{(42)}, with
\FA{6-48}\[|\xi| = 1, \quad |\eta| < 1 \tag{48}\]
for the first and
\FA{6-49}\[|\xi| < 1, \quad |\eta| = 1 \tag{49}\]
for the second. Let the transformation
\FA{6-50}\[\begin{aligned} x &= pX + rY, \\ y &= qX + sY\end{aligned} \tag{50}\]
take the forms $\xi, \eta$ to the respective expressions
\FA{6-51}\[\begin{aligned} \Xi &= \lambda(X + \varrho Y), \\ \Eta &= \mu(\sigma X + Y).\end{aligned} \tag{51}\]
The body \FR{6-42}{(42)} is then defined in the coordinates $X, Y$ by the inequalities
\FA{6-52}\[|\Xi| \leq 1, \quad |\Eta| \leq 1, \tag{52}\]
while the two lattice points mentioned on its surface acquire the coordinates $X = 1$, $Y = 0$ and $X = 0$, $Y = 1$, \Pg{204}respectively. By \FR{6-48}{(48)}, \FR{6-49}{(49)}, we have for these two points the relations
\[|\Xi| = 1, \quad |\Eta| < 1\]
and
\[|\Xi| < 1, \quad |\Eta| = 1,\]
respectively, and from these relations the conditions on the coefficients in \FR{6-51}{(51)} follow at once:
\FA{6-53}\[|\lambda| = 1, \quad |\mu| = 1, \quad |\varrho| < 1, \quad |\sigma| < 1. \tag{53}\]

Now according to \Go{\Here-73}{§ 4}, the determinant $ps - qr$ for the two lattice points just mentioned could take only one of the values $\varepsilon$, $\varepsilon(1 + i)$, $2\varepsilon$, where $\varepsilon$ is one of the units $\pm 1$, $\pm i$. The values $2\varepsilon$, however, are ruled out here; for if $ps - qr = 2\varepsilon$, the argument in \Go{\Here-73}{§ 4} at Eq. \FR{6-22}{(22)} would give another lattice point $(x = r^*, y = s^*)$ on the surface $|X| + |Y| = 1$, which with the point $(p, q)$ gives a determinant $= \varepsilon$ and for which therefore $|Y| = \frac{1}{2}$, hence $|X| = \frac{1}{2}$, and thus $|\Xi| < 1$, $|\Eta| < 1$, contrary to \FR{6-52}{(52)} being an $M$-body. So here $ps - qr$ can equal only one of the values $\varepsilon$, $\varepsilon(1 + i)$, and by replacing $r, s$ by $r/\varepsilon$, $s/\varepsilon$, respectively, we can take $ps - qr = 1$ or $= 1 + i$ straightaway; we will now examine these two cases in turn.

First suppose $ps - qr = 1$. Taking the determinant of \FR{6-51}{(51)}, we get
\[\lambda\mu(1 - \varrho\sigma) = \Delta(ps - qr),\]
and so in this case, by \FR{6-53}{(53)},
\FA{6-54}\[|\Delta| = |1 - \varrho\sigma|. \tag{54}\]

We can now put our task this way: \emph{find the complex quantities $\varrho, \sigma$ with absolute values $< 1$ that make $|1 - \varrho\sigma|$ a minimum, while the body}
\FA{6-55}\[|X + \varrho Y| \leq 1, \quad |\sigma X + Y| \leq 1 \tag{55}\]
\emph{contains no lattice point in its interior other than the origin.}

By \Go{\Here-73}{§ 4} (\Go{\Here-p-194}{p. 194}), this last condition is fully characterized here by the requirement that the 12 inequalities
\FA{6-56}\[\max\left(|\varepsilon + \varrho|, \left|\sigma + \frac{1}{\varepsilon}\right|\right) \geq 1 \tag{56}\]
\FA{6-57}\[\max\left(|\varepsilon + \varrho(1 + i)|, \left|\sigma + \frac{1 + i}{\varepsilon}\right|\right) \geq 1 \tag{57}\]
\Pg{205}\FA{6-58}\[\begin{gathered}\max\left(|\varepsilon(1+i)+\varrho|,\ \left|\sigma(1+i)+\frac{1}{\varepsilon}\right|\right)\geq 1,\\ (\varepsilon=\pm 1,\ \pm i)\end{gathered}\tag{58}\]
hold. Here we can further assume from the outset, by replacing $Y$ if necessary, and $y$ along with it, by suitable associated quantities, that
\[\varrho=\varrho_1\pm i\varrho_2,\quad \varrho_1\geq\varrho_2\geq 0\]
(with $\varrho_1$, $\varrho_2$ real); and since interchanging $i$ and $-i$ would change neither the absolute value of $1-\varrho\sigma$ nor the full set of inequalities \FR{6-56}{(56)}, \FR{6-57}{(57)}, \FR{6-58}{(58)}, we can go on to assume
\[\varrho=\varrho_1-i\varrho_2,\quad \varrho_1\geq\varrho_2\geq 0.\]
Finally, let us leave aside for now the value $\varrho=0$, which plainly always satisfies \FR{6-56}{(56)}, \FR{6-57}{(57)}, \FR{6-58}{(58)} for arbitrary $\sigma$ and gives $|\Delta|=1$; the reason is that, as we may say in advance, the minimum of $|\Delta|$ we are after will turn out to be $<1$.

Our task now is to work the inequalities \FR{6-56}{(56)}, \FR{6-57}{(57)}, \FR{6-58}{(58)} into a form we can readily survey. This is by no means effortless, but it can be done quite satisfactorily by using the familiar geometric representation of complex quantities in the plane, where, with rectangular coordinates $a$, $b$, a point $(a, b)$ represents the complex number $a+bi$. To begin with, the condition $|\varrho|<1$ and our assumption about $\varrho$,
\FA{6-59}\[\varrho=\varrho_1-i\varrho_2\neq 0,\quad \varrho_1\geq\varrho_2\geq 0,\tag{59}\]
are then equivalent to saying that the point corresponding to the number $\varrho$, or, as we will call it for short, the point $\varrho$, can move only in the last octant $AOB$ (\Go{\Here-fig-71}{Fig. 71}) of the circle drawn about the origin $O$ with radius 1, with the arc $BA$ and the origin $O$ excluded.
\Figs{\Fig{71}{A circle around the origin $O$ with a horizontal and a vertical axis, the point $A$ (labeled $1$) on the right on the horizontal axis, the point $B$ at the lower right on the circle, and the heavily drawn radii $OA$ and $OB$.}}

Next we must settle where $\sigma$ is allowed to lie, depending on the position of $\varrho$, if the inequalities \FR{6-56}{(56)}, \FR{6-57}{(57)}, \FR{6-58}{(58)} are all \Pg{206}to hold. We can state these inequalities as follows: whenever for any one of the pairs of values
\[(X, Y)=(\varepsilon, 1),\ (\varepsilon, 1+i),\ (\varepsilon(1+i), 1)\]
we find $|X+\varrho Y|<1$, we must have $|\sigma X+Y|\geq 1$ at the same time for that very pair $(X, Y)$. The antecedent of this condition thus amounts in each case to one of the twelve inequalities
\FA{6-60}\[|\varepsilon+\varrho|<1\tag{60}\]
\FA{6-61}\[\left|\frac{\varepsilon}{1+i}+\varrho\right|<\frac{1}{\sqrt{2}}\tag{61}\]
\FA{6-62}\[|\varepsilon(1+i)+\varrho|<1\tag{62}\]
holding, and hence says that the point $\varrho$ is inside one of the circles with center $-\varepsilon$ and radius 1, with center $-\varepsilon/(1+i)$ and radius $1/\sqrt{2}$, or with center $-\varepsilon(1+i)$ and radius 1.

Of the four inequalities covered by \FR{6-60}{(60)}, the two
\[|1+\varrho|<1,\qquad |-i+\varrho|<1\]
are ruled out here from the outset, since they assign $\varrho$ to regions that have no point in common with the region $AOB$ in which $\varrho$ is supposed to lie by \FR{6-59}{(59)} (\Go{\Here-fig-72}{Fig. 72}). As for the inequality
\FA{6-63}\[|-1+\varrho|<1,\tag{63}\]
it plainly leaves the entire region $AOB$ available to $\varrho$ (apart from $O$); now by \FR{6-56}{(56)}, along with \FR{6-63}{(63)} we must have
\FA{6-64}\[|\sigma-1|\geq 1,\tag{64}\]
so $\sigma$ must lie outside or on the circumference of the circle of radius 1 about 1, and hence in the part $NON'PN$ of the region enclosed by the unit circle that does not lie inside this circle, excluding the arc $N'PN$ (\Go{\Here-fig-72}{Fig. 72}). Finally, the inequality
\[|i+\varrho|<1\]
holds when $\varrho$ belongs to the region $OBC$ that the circle of radius 1 about $-i$ has in common with the octant $AOB$, with the arcs $CO$, $BC$ still to be excluded; if $\varrho$ falls in this region, then at the same time
\FA{6-65}\[|\sigma-i|\geq 1\tag{65}\]
\Pg{207}confines $\sigma$ to the part $TOSRT$ of the region enclosed by the unit circle that does not lie inside the circle of radius 1 about $i$, excluding the arc $SRT$ (\Go{\Here-fig-72}{Fig. 72}).
\Figs{\Fig{72}{The unit circle around $O$ with the points $1$ ($A$) on the right, then counterclockwise $T$, $N'$, $i$, $S$, $-1$ ($P$), $-i$ ($R$), $N$, $B$ and $C$. The octant $AOB$ and the arc $OC$ in it are drawn heavily. Arcs of circles through $O$, partly solid, partly dotted, run to the rim: $NON'$ and $SO$ are solid, $OT$ and three further arcs dotted. The circle is hatched on the inside from $N'$ through $i$, $-1$, $-i$ to $N$ and from $B$ to $A$, and so is the arc $OC$ on its lower side; from $A$ through $T$ to $N'$ and from $N$ to $B$ the circle is dotted.}}

Of the four inequalities \FR{6-61}{(61)} (\Go{\Here-fig-73}{Fig. 73}), again two, namely
\[\left|\frac{1-i}{2}+\varrho\right|<\frac{1}{\sqrt{2}},\qquad \left|\frac{1+i}{2}+\varrho\right|<\frac{1}{\sqrt{2}},\]
cannot hold at all for the position already assumed for $\varrho$. On the other hand, the inequality
\[\left|\frac{-1+i}{2}+\varrho\right|<\frac{1}{\sqrt{2}}\]
holds throughout the region $AOB$ for $\varrho$ (apart from $O$ and $A$), so $\sigma$ must always satisfy the condition
\FA{6-66}\[|\sigma-(1+i)|\geq 1\tag{66}\]
at the same time and hence must lie in the part $AD'QPRBA$ of the region enclosed by the unit circle that does not lie inside the circle of radius 1 about $1+i$, excluding the arc $QPRBA$. Finally, if
\[\left|\frac{-1-i}{2}+\varrho\right|<\frac{1}{\sqrt{2}}\]
holds, then $\varrho$ is confined to the segment $ODAO$ common to the regions enclosed by the unit circle and by the circle with center $\frac{1+i}{2}$ and radius $\frac{1}{\sqrt{2}}$, excluding the arc $ODA$, and then by
\FA{6-67}\[|\sigma-(1-i)|\geq 1\tag{67}\]
$\sigma$ must lie in the part $RDAQPR$ of the region enclosed by the unit circle that does not lie inside the circle of radius 1 about $1-i$, excluding the arc $AQPR$.
\Figs{\Fig{73}{The unit circle around $O$ with the points $1$ ($A$) on the right, $i$ ($Q$) at the top, $-1$ ($P$) on the left, $-i$ ($R$) at the bottom and $B$ at the lower right; it is dotted from $A$ to $Q$ and otherwise hatched on the inside. The octant $AOB$ and in it the arc $ODA$ are drawn heavily, and the arc is hatched on its upper side. Two thin arcs go from $A$ through $D'$ to $Q$ and from $A$ through $D$ to $R$, together with dotted arcs of circles through $O$ to $A$, $Q$, $P$ and $R$. Small crosses mark the centers $\frac{1+i}{2}$, $\frac{-1+i}{2}$, $\frac{-1-i}{2}$, $\frac{1-i}{2}$, small circles outside mark the points $1+i$ and $1-i$.}%
\Fig{74}{The unit circle around $O$ with the points $1$ ($A$) on the right, $i$ ($Q$) at the top, $-1$ ($P$) on the left, $-i$ ($R$) at the bottom and $B$ at the lower right; it is dotted from $A$ to $Q$ and otherwise hatched on the inside. The octant $AOB$ and in it the arc $ADE$, which ends at $E$ on the side $OB$, are drawn heavily, and the arc is hatched on its lower side. A thin arc goes from $A$ through $D$ and $O$ to $Q$; dotted arcs of circles join $A$ to $Q$, $Q$ to $P$, $P$ to $R$ and $R$ to $E$. A small cross marks the center $\frac{1+i}{2}$, and outside lie the points $1+i$, $-1+i$, $-1-i$, $1-i$.}}

\Pg{208}Finally, of the four inequalities \FR{6-62}{(62)} (\Go{\Here-fig-74}{Fig. 74}), three, namely
\[|-1-i+\varrho|<1,\quad |1-i+\varrho|<1,\quad |1+i+\varrho|<1,\]
cannot hold at all for the position assumed for $\varrho$; the remaining inequality, however,
\[|-1+i+\varrho|<1,\]
restricts the region for $\varrho$ to the figure $ADEBA$ common to the octant $AOB$ and the circle of radius 1 about $1-i$, excluding the arcs $ADE$, $BA$, while at the same time
\FA{6-68}\[|(1+i)\sigma-i|\geq 1\ \text{ or }\ \left|\sigma-\frac{1+i}{2}\right|\geq\frac{1}{\sqrt{2}}\tag{68}\]
confines $\sigma$ to the part $ADOQPRBA$ of the region enclosed by the unit circle that does not lie inside the circle with center $\frac{1+i}{2}$ and radius $\frac{1}{\sqrt{2}}$, excluding the arc $QPRBA$.
\Figs{\Fig{75}{The unit circle around $O$ with the points $1$ ($A$) on the right, then counterclockwise $T$, $K$, $i$ ($Q$), $S$, $-1$ ($P$), $-i$ ($R$), $N$, $B$ and $C$. The heavily drawn octant $AOB$ is divided by arcs that intersect at $F$ and $G$ into the regions I, II, III, IV, V; near it are also the points $D$, $E$ and $\frac{1}{2}$. In the left part of the circle, bounded by thin arcs through $V$ and $W$, lie the regions (I II III) and (III) above, (I II III IV V) in the middle and (I IV) below. Outside on the right, dashed rays with arrows go from $K$ through $1+i$ to $K_\infty$, from $A$ through $H$ to $H_\infty$, from $T$ through $H$ and $J$ to $T_\infty$ and from $A$ to $A_\infty$; together with the circle and a dashed arc $AJ$ they bound the regions I*, II*, III*, IV*, V*. A vertical line, dotted for the most part, runs from $Y_\infty$ at the top through $W^*$, $\frac{1+i}{2}$ and $V^*$ to $Y'_\infty$ at the bottom, and a dotted arc goes from $C$ through $1-i$ and $V^*$ to $-2i$.}}

The octant $AOB$ is now cut into seven parts by the three circles under consideration for $\varrho$ that pass through it \Pg{209}(\Go{\Here-fig-75}{Fig. 75}); we will group them into five parts as follows:
\[\begin{aligned} \text{I: } & AGCA, \\ \text{II: } & AFGA, \\ \text{III: } & AOFA, \\ \text{IV: } & DOED \text{ and } DEBCGD, \\ \text{V: } & DFOD \text{ and } DGFD.\end{aligned}\]

As we can tell from the discussion just completed, from each of these 5 or 7 regions we must exclude the parts of the bounding arcs that are concave toward the region, as well as the origin $O$ if it happens to belong to the boundary; all the other parts of the boundary, on the other hand, are to be counted as part of the region in each case. Now imagine $\varrho$ moving in each of the five regions in turn. From what we have just said and the corresponding \Go{\Here-fig-72}{Figs. 72}, \Go{\Here-fig-73}{73}, \Go{\Here-fig-74}{74}, we can see exactly which region $\sigma$ is allowed to move in at the same time in each case. We find that $\sigma$ must \emph{always} lie beyond — here that means not on the concave side of — the arcs $NOV$ and $VQ$, and at the same time must also lie beyond the arc $OS$ in cases IV and V for $\varrho$, beyond the arc $RW$ in cases II, III, V for $\varrho$, and finally beyond the arc $OQ$ in cases I and II for $\varrho$ and for a certain special position of $\varrho$ in IV or V. One more thing to note here is that the last of the conditions listed for $\sigma$, so far as it concerns that special position of $\varrho$ in IV or V, is already taken care of by the second condition (namely that $\sigma$ lie beyond $OS$ in cases IV and V for $\varrho$), since the arc $OS$ in any case lies beyond the arc $OQ$. Thus the whole region $OVQSPRNWO$ in which $\sigma$ can move at all is divided into four parts, namely
\FA{6-69}\[OVQO, \quad OQSO, \quad OSPRWO, \quad WRNW, \tag{69}\]
and we see that a position of $\sigma$ in the first of these parts is compatible with region III for $\varrho$, in the second with regions I, II, III for $\varrho$, in the third with regions I, II, III, IV, V for $\varrho$, and in the fourth with regions I, IV for $\varrho$. These numbers referring to $\varrho$ are entered accordingly in \Go{\Here-fig-75}{Fig. 75} in the individual regions \FR{6-69}{(69)} for $\sigma$.

To find the combinations of values $\varrho$, $\sigma$ that make $|1 - \varrho\sigma|$ a minimum under these conditions, we now imagine fixing $\varrho$ at its value at an arbitrary point of one of the regions in question for this quantity. We then try to vary $\sigma$ so that for \Pg{210}the fixed $\varrho$ and the $\sigma$ we seek, the value of $|1 - \varrho\sigma|$, and thus also of $\left|\frac{1}{\varrho} - \sigma\right|$, is as small as possible. We note that this last quantity is the distance of the point $\sigma$ from the point $1/\varrho$, and with this in mind we now also find the regions for the quantity $1/\varrho$ corresponding to regions I, II, III, IV, V for $\varrho$. We can go from a point $\varrho$ to the corresponding point $1/\varrho$ by inversion in the unit circle followed by reflection across the real axis. The unit circle then goes into itself, the radius $AO$ into the positive part $AA_\infty$ of the real axis lying outside the unit circle, the radius $BO$ into the part $KK_\infty$ of the bisector of the positive quadrant that runs outside the unit circle in that quadrant, the arc $AGDO$ in the fourth quadrant of the circle through the points $i$, $1$, $0$ into the part $AH_\infty$ of the line through the points $-i$, $1$ that runs in the first quadrant, the arc $CGFO$, which touches the real axis at the origin and when extended backward passes through $-2i$, into the ray $TT_\infty$ which runs parallel to the real axis and comes from $\frac{1}{2}i$, and finally the arc $AF$, which touches the real axis at $1$ and when extended passes through $-i$, into an arc $AJ$, which likewise touches the real axis at $1$ and when extended passes through $i$, and so belongs to the circle with center $1 + i$ and radius $1$. In this way the five regions I, II, III, IV, V for $\varrho$, lying in the last octant of the unit circle, correspond respectively to the five regions $AHTA$, $AJHA$, $T_\infty JAA_\infty$, $K_\infty KTHH_\infty$, $H_\infty HJT_\infty$ for $1/\varrho$, lying outside the unit circle in the first octant of the \Example{29}plane of the complex quantities. Let us call them I*, II*, III*, IV*, V*, respectively.

Now let us fix the value of $1/\varrho$ anywhere in one of these last regions. Wherever we then choose the point $\sigma$ in the corresponding region compatible with it, we can always keep decreasing $\left|\frac{1}{\varrho} - \sigma\right|$ by shifting this point toward the point $1/\varrho$, until $\sigma$ reaches a boundary point of the region in question that lies inside the unit circle. This follows because the two tangents to the unit circle at $Q$ and $N$ enclose region I* between them, those at $Q$ and $R$ enclose regions II* and III*, those at $S$ and $N$ enclose region IV*, and finally the tangents at $S$ and $R$ enclose region V*. We may therefore let $\sigma$ move only on the boundary arcs of its region in each case, so that all we have left to do is look on these arcs each \Pg{211}time for points at a minimum distance from the point $1/\varrho$.

First choose $\sigma$ arbitrarily \emph{in the interior} of any of the arcs now in question,
\FA{6-70}\[OV, \; VQ, \; OQ, \; OS, \; WO, \; RW, \; NW, \tag{70}\]
and let the quantity $\sigma_0$ represent the center of the circle to which that arc belongs; then imagine a circle drawn about the point $1/\varrho$ as center through the point $\sigma$ we have chosen. The two circles, one about $\sigma_0$ with radius $|\sigma - \sigma_0|$ and the other about $1/\varrho$ with radius $\left|\sigma - \frac{1}{\varrho}\right|$, will either cross or touch at the point $\sigma$; as \Go{\Here-fig-75}{Fig. 75} shows at a glance, if they touch they can never do so externally. If they cross, then by moving $\sigma$ from its chosen position along the arc in a certain direction (\Go{\Here-fig-76}{Fig. 76}a), we can always decrease the distance $\left|\frac{1}{\varrho} - \sigma\right|$. If they touch, on the other hand, we first see that the circle about $\sigma_0$ with radius $|\sigma - \sigma_0|$ must then lie inside the circle about $1/\varrho$ with radius $\left|\sigma - \frac{1}{\varrho}\right|$, because the sectors belonging to the respective arcs \FR{6-70}{(70)} have no point in common with the whole region for $1/\varrho$ other than the point $\frac{1}{\varrho} = 1$, which is not in question at all for $1/\varrho$, and the point $\frac{1}{\varrho} = 1 + i$, which, however, lies outside III*; it follows that in this second case the distance $\left|\frac{1}{\varrho} - \sigma\right|$ is decreased by moving $\sigma$ along its arc in either direction (\Go{\Here-fig-76}{Fig. 76}b). Thus a minimum of $\left|\frac{1}{\varrho} - \sigma\right|$, and hence of $|1 - \varrho\sigma|$, cannot occur when $\sigma$ lies in the interior of any of the arcs \FR{6-70}{(70)}, and \emph{this minimum can therefore occur only when $\sigma$ lies at one of the endpoints $O$, $V$, $W$; a lower bound for the values of $|1 - \varrho\sigma|$ in question may also emerge when $\sigma$ reaches one of the points $Q$, $S$, $R$, $N$ on the unit circle.}
\Figs{\Fig{76}{Two partial figures: a. two intersecting circles around the centers $\sigma_0$ and $\frac{1}{\varrho}$, which pass through the point of intersection $\sigma$, with the segments from $\sigma$ to $\sigma_0$ and to $\frac{1}{\varrho}$ and an arrow at $\sigma$ pointing to the right; b. two circles around $\sigma_0$ (the smaller) and $\frac{1}{\varrho}$ (the larger) that touch internally at $\sigma$, with the segment from $\sigma$ through $\sigma_0$ to $\frac{1}{\varrho}$ and two arrows at $\sigma$ pointing upward and downward.}}

\Pg{212}As for these last points $Q$, $S$, $R$, $N$, \Go{\Here-fig-75}{Fig. 75} shows that wherever the point $1/\varrho$ lies in the regions allowed for it in each case, its distance from the point $O$ is in any case less than, or at most equal to, its distance from whichever of those four points we are considering. So to see how the minimum of $|1 - \varrho\sigma|$ comes about, we need only examine the values of $\sigma$ at the points $O$, $V$, $W$, which we will denote by $\sigma_O$, $\sigma_V$, $\sigma_W$.

First, $\sigma_O = 0$, so here $|1 - \varrho\sigma| = 1$. For $\sigma_V$, $\sigma_W$, we now use
\[|1 - \varrho\sigma| = |\sigma| \left|\frac{1}{\sigma} - \varrho\right|\]
to ask at which particular positions of $\varrho$ the distances $\left|\frac{1}{\sigma_V} - \varrho\right|$ and $\left|\frac{1}{\sigma_W} - \varrho\right|$ are smallest, respectively. For the values of $\sigma$ on the circle with center $1$ and radius $1$, which passes through the origin and is perpendicular to the real axis, the locus of the corresponding values $1/\sigma$ is the line $Y'_\infty NY_\infty$ (\Go{\Here-fig-75}{Fig. 75}), perpendicular to the real axis and passing through the points where that circle meets the unit circle. This line passes through the points $\ddot{A}$ ($\varrho = \frac{1}{2}$, marked only by $\frac{1}{2}$ in the figure) and $F$, and on it lie the points $V^*$, $W^*$ corresponding to the numbers $1/\sigma_V$, $1/\sigma_W$, respectively; these two points must lie symmetrically with respect to the real axis. For $\sigma = \sigma_V$, $\varrho$ is now confined to region III, and so, as we see from \Go{\Here-fig-75}{Fig. 75}, the distance $\left|\frac{1}{\sigma_V} - \varrho\right|$ is smallest when $\varrho$ lies at the point $F$; we then have
\[|1 - \varrho\sigma| = \frac{\left|\frac{1}{\sigma} - \varrho\right|}{\left|\frac{1}{\sigma}\right|} = \frac{V^*F}{OV^*}.\]
For $\sigma = \sigma_W$, by contrast, $\varrho$ can vary over the whole octant $AOB$, and so $\left|\frac{1}{\sigma_W} - \varrho\right|$ is smallest when $\varrho$ lies at the midpoint $\ddot{A}$ of the segment $OA$; then we have
\[|1 - \varrho\sigma| = \frac{\ddot{A}W^*}{OW^*}.\]
Now since
\[OW^* = OV^* > \ddot{A}W^* > V^*F,\]
it follows that
\[1 > \frac{\ddot{A}W^*}{OW^*} > \frac{V^*F}{OV^*},\]
\Pg{213}and so \emph{in the case we are considering, the least possible value of $|1-\varrho\sigma|$ is finally attained when $\varrho$ lies at $F$ and $\sigma$ at $V$.} We can easily calculate the corresponding values of $\varrho$, $\sigma$ to be
\[\begin{aligned} \varrho_F &= \frac{1}{2}-i+i\frac{\sqrt{3}}{2}=-i-j^2=\frac{\sqrt{3}-1}{\sqrt{2}}\,e^{-\frac{2\pi i}{24}}, \\ \sigma_V &= i\varrho_F=1-ij^2=\frac{\sqrt{3}-1}{\sqrt{2}}\,e^{5\frac{2\pi i}{24}},\end{aligned}\]
where $j$ denotes the third root of unity $e^{\frac{2\pi i}{3}}=\frac{-1+i\sqrt{3}}{2}$, and for these we get
\FA{6-71}\[1-\varrho_F\sigma_V=\frac{\sqrt{3}}{2}-i\left(\sqrt{3}-\frac{3}{2}\right)=\frac{3-\sqrt{3}}{\sqrt{2}}\,e^{-\frac{2\pi i}{24}}, \tag{71}\]
so that \emph{the minimum of $|1-\varrho\sigma|$ we were looking for has the value}
\[\frac{3-\sqrt{3}}{\sqrt{2}}=0.8965\ldots.\]

We now turn to the second of the two cases we had to distinguish above on \Go{\Here-p-204}{page 204}, and so assume
\[ps-qr=1+i.\]

We again use equations \FR{6-50}{(50)}, as on \Go{\Here-p-203}{p. 203}, to transform the forms $\xi$, $\eta$ into the respective expressions
\FA{6-72}\[\Xi=\lambda(X+\varrho Y),\quad \Eta=\mu(\sigma X+Y), \tag{72}\]
and we find that
\[|\lambda|=1,\quad |\mu|=1,\quad |\varrho|<1,\quad |\sigma|<1.\]
This time we have
\[|1-\varrho\sigma|=|\Delta|\,|ps-qr|=\sqrt{2}\,|\Delta|.\]

Our task now is to find the quantities $\varrho$, $\sigma$ that make $|1-\varrho\sigma|$ a minimum, while the region
\FA{6-73}\[|X+\varrho Y|\leq 1,\quad |\sigma X+Y|\leq 1 \tag{73}\]
contains in its interior, apart from the origin, neither any further point with integral $X$, $Y$ nor any point for which $(1+i)X$, $(1+i)Y$ are both integral and $\equiv 1 \pmod{1+i}$.

By \Go{\Here-73}{§ 4} (\Go{\Here-p-198}{p. 198}), the property we have just required of the region \FR{6-73}{(73)}\Sic{25} is fully expressed by the four inequalities
\FA{6-74}\[\max\left(|\varepsilon+\varrho|,\quad \left|\sigma+\frac{1}{\varepsilon}\right|\right)\geq\sqrt{2} \qquad (\varepsilon=\pm 1, \pm i). \tag{74}\]
To find the minimum of $|1-\varrho\sigma|$ \Pg{214}alone we can, for reasons like those given before, further restrict ourselves to the assumption
\[\varrho=\varrho_1-i\varrho_2,\quad \varrho_1\geq\varrho_2\geq 0;\]
this again confines $\varrho$ in the plane of the complex quantities to the last octant $AOB$ of the unit circle, excluding the arc $BA$ (\Go{\Here-fig-77}{Fig. 77}).
\Figs{\Fig{77}{The unit circle around $O$ with the points $1$ ($A$) on the right, $K$ at the upper right, $i$ ($Q$) at the top, $-1$ ($P$) on the left, $-i$ ($R$) at the bottom and $B$ at the lower right; two dotted arcs of circles pass through $P$ and $A$, and two through $Q$ and $R$. Drawn in heavy solid lines is the triangle $ALB$ with the arc $AL$, the straight side $LB$ and the arc $BA$ of the circle, hatched on the inside; in thin solid lines the circular triangle $RUP$, whose arc $PR$ is hatched on the inside. Outside lies the triangle $AMK$ in heavy dashed lines with the hatched arc $AK$; its side $KM$ lies on the ray from $O$ to $K_\infty$, which ends in an arrow. The point $Z$ at the upper left is joined to $P$ by a dotted arc and to $O$ by a dotted straight line, and another dotted straight line goes from $O$ through $A$ to the right.}}

The inequalities \FR{6-74}{(74)} now say that whenever, for some $\varrho$ and some $\varepsilon$, we have
\FA{6-75}\[|\varepsilon+\varrho|<\sqrt{2}, \tag{75}\]
$\sigma$ is to be such that at the same time
\[\left|\sigma+\frac{1}{\varepsilon}\right|\geq\sqrt{2}.\]
Of the four inequalities \FR{6-75}{(75)} in question, the following two, as \Go{\Here-fig-77}{Fig. 77} shows,
\FA{6-76}\[|-1+\varrho|<\sqrt{2},\quad |i+\varrho|<\sqrt{2}, \tag{76}\]
hold for every $\varrho$ in the region $AOB$ (apart from $A$), since the circles with centers $1$ and $-i$ and radius $\sqrt{2}$ enclose the whole region; accordingly we must have at the same time
\[|\sigma-1|\geq\sqrt{2},\quad |\sigma-i|\geq\sqrt{2},\]
so that $\sigma$ lies in the part of the region enclosed by the unit circle that nowhere enters the interior of either of the circles about $1$ and $i$, each of radius $\sqrt{2}$, that is, $\sigma$ must lie in the circular triangle $RUP$, from which the arc $PR$ must still be excluded because of the condition $|\sigma|<1$. On the other hand, this triangle $RUP$ lies entirely within the circle of radius $\sqrt{2}$ about $-i$, so that for every point $\sigma$ in the triangle — with the sole exception of the point $P$, which is not in question here — we have
\[|\sigma+i|<\sqrt{2};\]
consequently we can never at the same time have
\[|-i+\varrho|<\sqrt{2},\]
that is, we must always have
\[|-i+\varrho|\geq\sqrt{2}\]
\Pg{215}for $\varrho$ here. Thus $\varrho$ lies outside or on the circumference of the circle about $i$ with radius $\sqrt{2}$, that is, here it must fall in the circular triangle $ALB$, excluding the arc $BA$. In this circular triangle, as \Go{\Here-fig-77}{Fig. 77} shows, we also never have
\[|1+\varrho|<\sqrt{2};\]
so the two remaining inequalities \FR{6-75}{(75)} to be discussed besides \FR{6-76}{(76)} are ruled out here.

We must therefore look for the minimum of the values of $|1-\varrho\sigma|$ as $\varrho$ moves in $ALB$ and $\sigma$ in $RUP$, in each case excluding the values on the unit circle. For this purpose we first find, from the region for $\varrho$, the corresponding region for $1/\varrho$, the circular triangle $AMK$: the arc $AB$ of the unit circle in the last octant goes into the arc $AK$ of the same circle in the first octant; the circle that contains the arc $AL$, like every circle passing through $1$, $-1$, goes into itself, so that its arc $AL$ in the last octant goes into its arc $AM$ in the first; and finally the segment $BL$ on the bisector of the last quadrant goes into the segment $KM$ on the bisector of the first quadrant. Just as the arc $BA$ is excluded from the region $BAL$, so now the arc $KA$ must be excluded from the region $AMK$. If we fix the value of $1/\varrho$ for now at an arbitrary point in the region $AMK$, the question is then what the minimum of $\left|\sigma-\frac{1}{\varrho}\right|$ is for this $1/\varrho$. We see, first — since the tangents to the unit circle at $P$ and $R$ enclose the circular triangle $AMK$ between them — that the quantity in question can have a minimum here only if $\sigma$ lies on one of the arcs $RU$, $UP$, and further — since the sectors $QPU$, $AUR$ do not enter $AMK$ — only if $\sigma$ falls at one of the endpoints $R$, $U$, $P$ of these arcs. The points $P$ and $R$ do not come into consideration here, since the circular triangle $AMK$ stays on the same side of the line $PQ$ as the arc $PU$, and on the same side of the line $RA$ as the arc $RU$.

\emph{The minimum of $\left|\frac{1}{\varrho}-\sigma\right|$ must therefore occur when $\sigma$ lies at the point $U$.} For the corresponding value $\sigma=\sigma_U$, we now look for the minimum of $|1-\varrho\sigma_U|=|\sigma_U|\left|\frac{1}{\sigma_U}-\varrho\right|$; the quantity $1/\sigma_U$ is represented by the point $Z$ where the bisector of the fourth quadrant meets the circle of radius $\sqrt{2}$ about $i$, since in passing from the values $\sigma$ to the values $1/\sigma$ this last circle goes into itself and the bisector of the third quadrant becomes the bisector of the fourth. \Pg{216}Now of all the points $\varrho$ in the region $BAL$, the vertex $L$ plainly has the smallest distance from $Z$; so \emph{in this case the minimum of $|1-\varrho\sigma|$ is finally attained for}
\[\begin{aligned} \varrho=\varrho_L &= (1-i)\,\frac{\sqrt{3}-1}{2}=j^2-ij=\frac{\sqrt{3}-1}{\sqrt{2}}\,e^{-3\frac{2\pi i}{24}}, \\ \sigma=\sigma_U=-i\varrho_L &= (-1-i)\,\frac{\sqrt{3}-1}{2}=-j-ij^2=\frac{\sqrt{3}-1}{\sqrt{2}}\,e^{-9\frac{2\pi i}{24}}\end{aligned}\]
\emph{and has the value}
\[|1-\varrho_L\sigma_U|=3-\sqrt{3}.\]
\emph{Thus we get the same value $\frac{3-\sqrt{3}}{\sqrt{2}}$ for the minimum of $|\Delta|=\frac{1}{\sqrt{2}}|1-\varrho\sigma|$ here as in the first case we examined, $ps-qr=1$.}

\setcounter{footnote}{0}\PaperStart{76}{§ 7. Final formulation of the theorem on two binary linear forms for K(i)}
\SecTitle{§~7.}{Final formulation of the theorem on two binary linear forms for $K(i)$.}

Returning now to the original formulation, at the beginning of \Go{\Here-75}{§ 6}, of the problem we have just settled, we can state the results we have reached as follows:

Let $\xi$, $\eta$ be two binary linear forms in the complex variables $x=x_1+ix_2$, $y=y_1+iy_2$, with arbitrary complex coefficients and determinant $\Delta\neq 0$. If in the four-dimensional lattice of $x_1$, $x_2$, $y_1$, $y_2$ we consider the $M$-body homothetic to the gauge body
\[|\xi|\leq 1,\quad |\eta|\leq 1,\]
then its parameter $M$ always satisfies the inequality
\FA{6-77}\[M\leq\sqrt{\frac{\sqrt{2}}{3-\sqrt{3}}\,|\Delta|}\,. \tag{77}\]

Under certain circumstances equality holds in this inequality, namely if and only if the expression $|1-\varrho\sigma|$, to be formed from the coefficients of $\xi$, $\eta$ as described in the \Go{\Here-75}{preceding section}, attains for the given $\xi$, $\eta$ exactly the minimum we found for it there. For this we still have to consider separately the two cases distinguished in the \Go{\Here-75}{preceding section}.

In the first of these cases, under assumption \FR{6-59}{(59)} about $\varrho$, the minimum of $|1-\varrho\sigma|$ occurs for
\[\varrho=-i-j^2,\quad \sigma=1-ij^2\]
\Pg{217}(\Go{\Here-p-213}{p. 213}), hence in general when $\varrho$, $\sigma$ coincide with one of the 4 pairs of values
\[\varrho = \varepsilon(-i - j^2), \quad \sigma = \frac{1}{\varepsilon}(1 - ij^2) \qquad (\varepsilon = \pm 1, \pm i)\]
or one of the 4 complex conjugate pairs. If this is so, then by what $\varrho$, $\sigma$ stand for (\Go{\Here-p-203}{p. 203}), there is an integral substitution with determinant $\pm 1$ or $\pm i$ that takes the forms $\xi$, $\eta$ to the respective expressions
\FA{6-78}\[\begin{aligned} \Xi &= \lambda[X + (-i - j^2)Y], \\ \Eta &= \mu[(1 - ij^2)X + Y]\end{aligned} \tag{78}\]
or to their conjugates, with $\lambda$, $\mu$ certain quantities of absolute value 1. If we also note the remarkable property of the forms
\[X + (-i - j^2)Y, \quad (1 - ij^2)X + Y\]
that under the substitution
\[X = X^* + Y^*, \quad Y = -Y^*\]
with determinant $-1$ they go into the forms
\[X^* + (i - j)Y^*, \quad -ij^2[(1 + ij)X^* + Y^*],\]
the first of which is evidently the complex conjugate of the first in \FR{6-78}{(78)}, and the second, apart from the factor $-ij^2$ of absolute value 1, is the complex conjugate of the second in \FR{6-78}{(78)} — then we can already state the matter in full: the quantity $|1 - \varrho\sigma|$ attains its minimum in this case if and only if there is an integral substitution with determinant $\pm 1$ or $\pm i$ that takes the forms $\xi$, $\eta$ into expressions \FR{6-78}{(78)}.

Let us mention here one other remarkable property of the forms \FR{6-78}{(78)}: under the substitution
\FA{6-79}\[X = (-1 + i)X^* + iY^*, \quad Y = X^* - iY^* \tag{79}\]
with determinant 1 they go into the forms
\[j(X^* + (-i - j^2)Y^*), \quad j^2((1 - ij^2)X^* + Y^*),\]
so that they are simply multiplied by $j$ and $j^2$, respectively. Since $j^3 = 1$, applying the substitution \FR{6-79}{(79)} three times in succession must therefore give the identity substitution.

In the second of the cases distinguished above, the minimum of $|1 - \varrho\sigma|$ occurs when $\varrho$, $\sigma$ are one of the 4 pairs of values
\[\varrho = \varepsilon(j^2 - ij), \quad \sigma = \frac{1}{\varepsilon}(-j - ij^2) \qquad (\varepsilon = \pm 1, \pm i)\]
\Pg{218}or one of the 4 complex conjugate pairs, that is, when (cf. \Go{\Here-p-203}{p. 203}) there is an integral substitution \FR{6-50}{(50)} for $\xi$, $\eta$ with determinant $\pm 1 \pm i$ that transforms $\xi$, $\eta$ into the expressions
\FA{6-80}\[\begin{aligned} \Xi &= \lambda(X + (j^2 - ij)Y), \\ \Eta &= \mu((-j - ij^2)X + Y)\end{aligned} \tag{80}\]
or into their complex conjugates, with $\lambda$, $\mu$ certain quantities of absolute value 1. Now under the substitution
\FA{6-81}\[\begin{aligned} X &= X^* + \frac{1}{1 + i}Y^*, \\ Y &= \phantom{X^*} - \frac{1}{1 + i}Y^*\end{aligned} \tag{81}\]
with determinant $-\frac{1}{1 + i}$, expressions \FR{6-80}{(80)} go into
\[\begin{gathered} \lambda(X^* + (-i - j^2)Y^*), \\ -ij^2\mu((1 - ij^2)X^* + Y^*),\end{gathered}\]
that is, into expressions of the form \FR{6-78}{(78)}, and the corresponding statement holds for the complex conjugates of \FR{6-80}{(80)}. So by composing the substitution \FR{6-50}{(50)} in question with \FR{6-81}{(81)} (using the property $p \equiv r$, $q \equiv s \pmod{1 + i}$ that the coefficients $p$, $q$, $r$, $s$ of the substitution \FR{6-50}{(50)} must have here, cf. \Go{\Here-p-196}{p. 196}), we again find, in this case as in the preceding one, an integral substitution with determinant $\pm 1$ or $\pm i$ that takes the forms $\xi$, $\eta$ into expressions of the form \FR{6-78}{(78)}. \emph{Thus the limiting case in which \FR{6-77}{(77)} holds with equality is no different in the present circumstances from the limiting case we found in the circumstances considered before.}

Keeping in mind what $M$ means in inequality \FR{6-77}{(77)} and taking formula \FR{6-71}{(71)} into account as well, we can now give the results in their final form in the following theorem:

\AtKey{\Here-th-t-LXII}LXII. \emph{If}
\[\begin{aligned} \xi &= \alpha x + \beta y, \\ \eta &= \gamma x + \delta y\end{aligned}\]
\emph{are two linear forms in two complex variables $x, y$ with arbitrary complex coefficients and a nonzero determinant $\Delta$, there are always integers $x$, $y$ in the field of $i$, not both zero, for which}
\[|\xi| \leq \left|\sqrt{\frac{\sqrt{2}}{3 - \sqrt{3}}\Delta}\right|, \quad |\eta| \leq \left|\sqrt{\frac{\sqrt{2}}{3 - \sqrt{3}}\Delta}\right|.\]
\Pg{219}\emph{In general we can even choose the integers $x$, $y$ so that the relations here hold with strict inequality; the only exception is when $\xi$, $\eta$ are such that there is an integral substitution with determinant $\varepsilon = \pm 1$ or $= \pm i$ that takes these forms into the forms}
\[\begin{gathered} \sqrt{\frac{\sqrt{2}}{3 - \sqrt{3}}\Delta} \cdot e^{\frac{2\pi i}{48} + \omega i}(X + (-i - j^2)Y), \\ \varepsilon\sqrt{\frac{\sqrt{2}}{3 - \sqrt{3}}\Delta} \cdot e^{\frac{2\pi i}{48} - \omega i}((1 - ij^2)X + Y),\end{gathered}\]
\emph{where $j = \frac{-1 + i\sqrt{3}}{2}$ and $\omega$ denotes an arbitrary real quantity.}

\setcounter{footnote}{0}\PaperStart{77}{§ 8. Determining the admissible values of E for K(j). Character of fourfold M-bodies}
\SecTitle{§~8.}{Determining the admissible values of $E$ for $K(j)$. Character of fourfold $M$-bodies.}

We now want to carry out for the number field of the third root of unity $j = \frac{-1 + i\sqrt{3}}{2}$ investigations like those we made in \Go{\Here-73}{§§ 4}–\Go{\Here-76}{7} for the field of $i$.

We again use the notation chosen in \Go{\Here-71}{§§ 2}, \Go{\Here-72}{3} in the sense it had there, while taking lattice points now to mean points $(x, y)$ for which $x$ and $y$ are integers in the number field of $j$. We take up directly the following fact inferred in \Go{\Here-72}{§ 3}, formula \FR{6-21}{(21)}, for the case $\vartheta = j$: if
\FA{6-82}\[\varphi(x, y) \leq M \tag{82}\]
represents a fourfold $M$-body in the lattice of $x, y$, that is, if there are two lattice points $(p, q)$, $(r, s)$ on the surface of this $M$-body with $ps - qr = E \neq 0$, so that we do not simply have $p = \varepsilon r$, $q = \varepsilon s$, where $\varepsilon$ is one of the six units $\pm 1$, $\pm j$, $\pm j^2$, then we certainly have $|E|^2 < 8$. We will now find exactly which values of $E$ are actually possible here, so that we can then state in a simple way what characterizes the region \FR{6-82}{(82)} as an $M$-body.

The numbers $p$, $q$ are coprime; so we can certainly choose two integers in $K(j)$, say $p^*$, $q^*$, so that
\[pq^* - qp^* = 1.\]
Then by the substitution
\[\begin{aligned} x &= pX + p^*Y, \\ y &= qX + q^*Y\end{aligned}\]
we take the lattice of $x$, $y$ \Pg{220}to a lattice of $X$, $Y$; the $X$, $Y$ coordinates of the lattice point $(p, q)$ are then $1, 0$, and we call those of the lattice point $(r, s)$ $R$, $S$, with $S = E$. Finally, the function $\varphi(x, y)$ goes into a function $\Phi(X, Y)$, and the inequality \FR{6-82}{(82)} defining the region of the $M$-body goes into the following:
\FA{6-83}\[\Phi(X, Y) \leq M. \tag{83}\]

Instead of $(r, s)$, we can take any point $(\varepsilon r, \varepsilon s)$ as the basis for our discussion, where $\varepsilon$ is any of the six units listed above, $= e^{\frac{ki\pi}{3}}$ $(k = 0, 1, 2, 3, 4, 5)$; then $\varepsilon S$ takes the place of $S$, and we now choose $\varepsilon$ from its six possible values so that the complex quantity $\varepsilon S$ has an argument $\geq -\frac{\pi}{6}$ and $< \frac{\pi}{6}$. If we then write
\[\varepsilon S = S_1 + jS_2,\]
with $S_1$, $S_2$ real, we have
\FA{6-84}\[S_1 > 0, \quad -S_1 \leq S_2 < \frac{S_1}{2} \tag{84}\]
(cf. \Go{\Here-fig-82}{Fig. 82}, \Go{\Here-p-232}{p. 232}). Now let us again write $r$, $s$, $S$ for $\varepsilon r$, $\varepsilon s$, $\varepsilon S$, respectively; the conditions \FR{6-84}{(84)} now hold for $S = S_1 + jS_2 = E$. Taking these conditions and the relation
\FA{6-85}\[4|E|^2 = (2S_1 - S_2)^2 + 3S_2^2 = 3S_1^2 + (S_1 - 2S_2)^2 \tag{85}\]
into account, we get from the inequality
\[4|E|^2 < 32\]
the values
\[S_1 + jS_2 = 1, 1 - j, \quad 2, 2 - j, \quad 3 + j = 2 - j^2\]
for $E$, with respective norms
\[1, \quad 3, \qquad 4, \quad 7, \qquad\qquad 7,\]
as the only ones that can occur here, and we must now examine them one by one.

As in \Go{\Here-73}{§ 4}, we also consider the body defined by the inequality
\[\Psi(X, Y) = \left|X - \frac{R}{S}Y\right| + \left|\frac{Y}{S}\right| \leq 1;\]
as we saw in \Go{\Here-72}{§ 3}, it is contained entirely in the body \FR{6-83}{(83)}.

\Pg{221}In the cases $S = E = 2 - j$, $2 - j^2$, since $R$, $S$ are to be coprime, we could only have $R$ $\equiv \pm 1$, $\pm j$, $\pm j^2 \pmod{S}$, so we could always choose $X$ here as an integer so that
\[\left| X - \frac{R}{S} \right| = \frac{1}{|S|}\Sic{26}\]
and hence
\[\Psi(X, 1) = \frac{2}{|S|} = \frac{2}{\sqrt{7}},\]
and thus
\[\Psi(X, 1) < 1.\]
But then the lattice point $(X, 1)$ in question would lie in the interior of the body \FR{6-83}{(83)}, which is ruled out; so neither of the cases $E = 2 - j$, $2 - j^2$ can occur here.

In the case $S = E = 2$, we must have $R \equiv 1$ or $j$ or $j^2 \pmod{2}$, so here we can choose $X$ as an integer so that
\[\Psi(X, 1) = \frac{2}{|S|} = 1.\]
The corresponding lattice point $(X, 1)$ must then belong to the body \FR{6-83}{(83)} and hence must lie on its boundary. If the values corresponding to this lattice point are $x = r^*$, $y = s^*$, then for the points $(x, y) = (p, q)$, $(r^*, s^*)$ we have
\[E^* = ps^* - qr^* = 1,\]
and so we can always go from the case $E = 2$ back to the case $E = 1$.

So we need only pursue the two assumptions $E = 1$ and $E = 1 - j$.

First suppose $E = 1$. By the substitution
\FA{6-86}\[\begin{aligned} x &= pX + rY, \\ y &= qX + sY\end{aligned} \tag{86}\]
we transform the lattice in $x, y$ into a lattice in $X, Y$, with the points $(x, y) = (p, q)$, $(r, s)$ going into the points $(X, Y) = (1, 0)$, $(0, 1)$, respectively. At the same time we write
\[\varphi(x, y) = \Phi(X, Y),\]
assume for simplicity that $M = 1$, and so have
\FA{6-87}\[\Phi(1, 0) = 1, \quad \Phi(0, 1) = 1. \tag{87}\]

For the body
\FA{6-88}\[\Phi(X, Y) \leq 1 \tag{88}\]
to be an $M$-body, we must always have
\FA{6-89}\[\Phi(G, H) \geq 1 \tag{89}\]
for an arbitrary integral pair of values $(G, H)$ \Pg{222}other than $(0, 0)$.

\emph{Given equations \FR{6-87}{(87)}, however, these infinitely many inequalities \FR{6-89}{(89)} already follow from the following 18 particular inequalities among \FR{6-89}{(89)}:}
\FA{6-90}\[\Phi(\varepsilon, 1) \geq 1 \tag{90}\]
\FA{6-91}\[\Phi(\varepsilon(1 - j), 1) \geq 1, \quad \Phi(\varepsilon, 1 - j) \geq 1 \tag{91}\]
\[(\varepsilon = \pm 1, \pm j, \pm j^2).\]

To prove this, suppose equations \FR{6-87}{(87)} and all the inequalities \FR{6-90}{(90)}, \FR{6-91}{(91)} hold, but that there is nevertheless a pair of coprime integers $G$, $H$, other than $(0, 0)$, for which
\FA{6-92}\[\Phi(G, H) < 1. \tag{92}\]
Say we take $|G| \leq |H|$; since we are already assuming \FR{6-87}{(87)}, \FR{6-90}{(90)}, \FR{6-91}{(91)}, we must have $|H| > |1 - j| = \sqrt{3}$, hence $|H| \geq 2$. We now set up the following inequality for $\Phi(X, Y)$:
\[\begin{aligned} \Phi(X, Y) &\leq \Phi\left(X - \frac{G}{H} Y, 0\right) + \Phi\left(\frac{G}{H} Y, Y\right) \\ &= \left| X - \frac{G}{H} Y \right| \Phi(1, 0) + \left| \frac{Y}{H} \right| \Phi(G, H);\end{aligned}\]
by \FR{6-87}{(87)} and \FR{6-92}{(92)} it follows, provided $Y \neq 0$, that
\FA{6-93}\[\Phi(X, Y) < \left| X - \frac{G}{H} Y \right| + \left| \frac{Y}{H} \right|. \tag{93}\]

If $|H| = 2$, then $\frac{G}{H}$ would have to be either $= \frac{\varepsilon}{2}$ or $= \frac{\varepsilon(1 - j)}{2}$, where $\varepsilon$ denotes any one of the units in $K(j)$, and then \FR{6-93}{(93)} would give either
\[\Phi(0, 1) < \left| - \frac{\varepsilon}{2} \right| + \frac{1}{2} = 1\]
or
\[\Phi(\varepsilon, 1) < \left| \varepsilon - \frac{\varepsilon(1 - j)}{2} \right| + \frac{1}{2} = 1,\]
in either case contradicting one of the conditions \FR{6-87}{(87)}, \FR{6-90}{(90)}.

If, on the other hand, $|H| > 2$, and so also $\geq \sqrt{7}$ here, we choose a unit $\varepsilon$ so that the point $\frac{G}{\varepsilon H}$ in the plane of the complex quantities has an argument $\geq - \frac{\pi}{6}$ and $< \frac{\pi}{6}$; then the distance of this point from at least one of the two points $0$ and $1$ ($O$ and $A$) would be $\leq \frac{1}{\sqrt{3}}$ (see \Go{\Here-fig-81}{Fig. 81} on \Go{\Here-p-231}{p. 231}), that is, at least one of the inequalities
\Pg{223}\[\left| \varepsilon - \frac{G}{H} \right| \leq \frac{1}{\sqrt{3}}, \quad \left| \frac{G}{H} \right| \leq \frac{1}{\sqrt{3}}\]
would hold, and so by \FR{6-93}{(93)} the inequality
\[\Phi(X, Y) < \frac{1}{\sqrt{3}} + \frac{1}{\sqrt{7}} < 1\]
would hold for at least one of the systems of values $(X, Y) = (\varepsilon, 1)$, $(0, 1)$, again contradicting one of the relations \FR{6-87}{(87)}, \FR{6-90}{(90)}. Thus all the inequalities \FR{6-89}{(89)} really do follow from the equations \FR{6-87}{(87)} and inequalities \FR{6-90}{(90)}, \FR{6-91}{(91)}.

Suppose, second, that $E = ps - qr = 1 - j$. First we note that for $p, q$ and $r, s$ the only systems of residues to consider here modulo $1 - j$ are $\pm 1, 0$; $0, \pm 1$; $\pm 1, \pm 1$. We readily see from this that, since
\[ps \equiv qr \pmod{1 - j},\]
here we must have either
\[p \equiv r, \quad q \equiv s \pmod{1 - j}\]
or
\[p \equiv - r, \quad q \equiv - s \pmod{1 - j}.\]
Since, if necessary, we can replace $y$ by $- y$ and $Y$ by $- Y$ at the same time, and so replace $p$, $r$, $q$, $s$ by $p$, $- r$, $- q$, $s$, we may assume without any essential restriction that
\FA{6-94}\[p \equiv - r, \quad q \equiv - s \pmod{1 - j}. \tag{94}\]

The transformation
\FA{6-95}\[\begin{aligned} x &= pX + rY, \\ y &= qX + sY,\end{aligned} \tag{95}\]
which we now carry out, takes each lattice point in $X, Y$ to a lattice point in $x, y$; but this time we have not yet covered all the lattice points in $x, y$. For by
\[X = \frac{sx - ry}{1 - j}, \quad Y = \frac{- qx + py}{1 - j}\]
these points have $X, Y$ coordinates of the form
\FA{6-96}\[X = \frac{U}{1 - j}, \quad Y = \frac{V}{1 - j}, \tag{96}\]
where $U$, $V$ are integers which, because \FR{6-94}{(94)} gives
\[sx - ry \equiv - qx + py \pmod{1 - j},\]
are either both $\equiv 0$, both $\equiv 1$, or both $\equiv - 1 \pmod{1 - j}$. Conversely, every pair of values \FR{6-96}{(96)} of $X, Y$ as \Pg{224}described does in fact correspond to an integral pair of values of $x, y$, namely
\[x = \frac{pU + rV}{1 - j}, \quad y = \frac{qU + sV}{1 - j},\]
since by \FR{6-94}{(94)}
\[\begin{aligned} pU + rV &\equiv 0 \pmod{1 - j}, \\ qU + sV &\equiv 0 \pmod{1 - j}.\end{aligned}\]
So to get the complete lattice in $x, y$, we still have to add to the lattice in $X, Y$ just constructed all the points $(X, Y)$ at which
\[X = G + \frac{1}{1 - j}, \quad Y = H + \frac{1}{1 - j}\]
or
\[X = G - \frac{1}{1 - j}, \quad Y = H - \frac{1}{1 - j},\]
with $G$, $H$ arbitrary integers.

We again set
\[\varphi(x, y) = \Phi(X, Y),\]
take $M = 1$, and to begin with, since by \FR{6-95}{(95)} the points $(x, y) = (p, q)$, $(r, s)$ go into the points $(X, Y) = (1, 0)$, $(0, 1)$, respectively, we have
\FA{6-97}\[\Phi(1, 0) = 1, \quad \Phi(0, 1) = 1. \tag{97}\]
For
\[\Phi(X, Y) \leq 1\]
to be an $M$-body, in addition to \FR{6-97}{(97)} we must have
\FA{6-98}\[\Phi(G, H) \geq 1 \tag{98}\]
for every integral pair of values $(G, H)$ other than $(0, 0)$, and furthermore we must have
\FA{6-99}\[\Phi\left(G \pm \frac{1}{1 - j}, \quad H \pm \frac{1}{1 - j}\right) \geq 1 \tag{99}\]
for any integral pair of values $(G, H)$ at all, with the signs $\pm$ always taken alike in the two places.

\emph{Given the two equations \FR{6-97}{(97)}, the content of the infinitely many inequalities \FR{6-98}{(98)}, \FR{6-99}{(99)} is already exhausted by the following 12 particular inequalities among \FR{6-98}{(98)}, \FR{6-99}{(99)}:}
\FA{6-100}\[\Phi(- \theta, 1) \geq 1, \quad \Phi(\theta, 1) \geq \sqrt{3} \tag{100}\]
\FA{6-101}\[\Phi(- \theta, 2) \geq \sqrt{3}, \quad \Phi(- 2\theta, 1) \geq \sqrt{3}, \tag{101}\]
\emph{where $\theta$ is to take each of the three values $1$, $j$, $j^2$.}

\Pg{225}Indeed, to begin with, rules \FR{6-12}{(12)} and \FR{6-14}{(14)} give us
\[\begin{aligned}{}&\Phi(\theta(1-j), 1) + \Phi(0, -j) \geq \Phi(\theta(1-j), 1-j) = \sqrt{3}\,\Phi(\theta, 1), \\ &\Phi(-\theta(1-j), 1) + \Phi(0, -j^2) \geq \Phi(-\theta(1-j), -j^2(1-j)) = \sqrt{3}\,\Phi(\theta j, 1), \\ &\Phi(\theta, 1-j) + \Phi(-\theta j, 0) \geq \Phi(\theta(1-j), 1-j) = \sqrt{3}\,\Phi(\theta, 1), \\ &\Phi(-\theta, 1-j) + \Phi(\theta j^2, 0) \geq \Phi(\theta j^2(1-j), 1-j) = \sqrt{3}\,\Phi(\theta j^2, 1);\end{aligned}\]
by \FR{6-100}{(100)} the right-hand sides here are each $\geq 3$, so using \FR{6-97}{(97)} we find, for all six units $\varepsilon = \pm \theta$, that
\FA{6-102}\[\Phi(\varepsilon(1-j), 1) \geq 2, \quad \Phi(\varepsilon, 1-j) \geq 2. \tag{102}\]
Also, by \FR{6-100}{(100)} we always have
\FA{6-103}\[\Phi(\varepsilon, 1) \geq 1; \tag{103}\]
but by the argument in the case $E = 1$, all the inequalities \FR{6-98}{(98)} already follow from \FR{6-102}{(102)}, \FR{6-103}{(103)}.

As for inequalities \FR{6-99}{(99)}, which, on setting
\[(1-j)G \pm 1 = U, \quad (1-j)H \pm 1 = V,\]
we will write in the form
\[\Phi(U, V) \geq \sqrt{3},\]
with $U$, $V$ now denoting integers that are either both $\equiv 1$ or both $\equiv -1 \pmod{1-j}$ but are otherwise arbitrary, those among them in which $U$, $V$ are coprime and both $\leq 2$ in absolute value are themselves listed in \FR{6-100}{(100)}, \FR{6-101}{(101)}. So if we now suppose that despite all the inequalities \FR{6-100}{(100)}, \FR{6-101}{(101)} holding, there is a pair of integers $U$, $V$, which we may take to be coprime and, say, with $|U| \leq |V|$, such that
\[U \equiv V \equiv \pm 1 \pmod{1-j}\]
and at the same time
\FA{6-104}\[\Phi(U, V) < \sqrt{3}, \tag{104}\]
then we must in any case have $|V| \geq \sqrt{7}$. We now set up the inequality
\[\Phi(X, Y) \leq \left| X - \frac{U}{V} Y \right| \Phi(1, 0) + \left| \frac{Y}{V} \right| \Phi(U, V)\]
again, and for the values $U$, $V$ in question it would follow from this, by \FR{6-97}{(97)} and the assumption \FR{6-104}{(104)}, provided $Y \neq 0$, that
\FA{6-105}\[\Phi(X, Y) < \left| X - \frac{U}{V} Y \right| + \left| \frac{Y}{V} \right| \sqrt{3}. \tag{105}\]
\Pg{226}Now we can choose a unit $\theta = 1, j, j^2$ so that the complex quantity $\frac{U}{\theta V}$ has an argument $\geq -\frac{\pi}{3}$ and $< \frac{\pi}{3}$; then the corresponding point in the plane of the complex quantities is evidently at a distance $\leq 1$ from the point 1 (cf. \Go{\Here-fig-78}{Fig. 78} on \Go{\Here-p-228}{p. 228}). Thus for this $\theta$ we have
\[\left| 1 - \frac{U}{\theta V} \right| \leq 1,\]
and then from \FR{6-105}{(105)} we would further get the inequality
\[\Phi(\theta, 1) < 1 + \frac{\sqrt{3}}{\sqrt{7}} < \sqrt{3}.\]
But this contradicts one of the inequalities \FR{6-100}{(100)}, so the assumption \FR{6-104}{(104)} is untenable, and with this the assertion on \Go{\Here-p-224}{p. 224} is fully proved.

\setcounter{footnote}{0}\PaperStart{78}{§ 9. Theorem on two binary linear forms in complex variables for K(j)}
\SecTitle{§~9.}{Theorem on two binary linear forms in complex variables for $K(j)$.}

Let two linear forms in the complex variables $x$, $y$ be given,
\FA{6-106}\[\begin{aligned} \xi &= \alpha x + \beta y, \\ \eta &= \gamma x + \delta y,\end{aligned} \tag{106}\]
with arbitrary complex coefficients $\alpha$, $\beta$, $\gamma$, $\delta$ and nonzero determinant $\Delta = \alpha\delta - \beta\gamma$. We will again restrict the values of the variables $x$, $y$ to integers in the number field of $j$, and so we write
\[x = x_1 + jx_2, \quad y = y_1 + jy_2,\]
where $x_1$, $x_2$, $y_1$, $y_2$ are real quantities; at the same time we write, correspondingly,
\[\xi = \xi_1 + j\xi_2, \quad \eta = \eta_1 + j\eta_2,\]
where $\xi_1$, $\xi_2$, $\eta_1$, $\eta_2$ are real.

If we consider in the space of $x_1$, $x_2$, $y_1$, $y_2$ the body
\FA{6-107}\[|\xi| \leq 1, \quad |\eta| \leq 1, \tag{107}\]
its volume is
\[J = \left| \frac{d(x_1, x_2, y_1, y_2)}{d(\xi_1, \xi_2, \eta_1, \eta_2)} \right| \iiiint d\xi_1 d\xi_2 d\eta_1 d\eta_2,\]
where the quadruple integral is taken over the region
\[\left( \xi_1 - \frac{\xi_2}{2} \right)^2 + \frac{3\xi_2^2}{4} \leq 1, \quad \left( \eta_1 - \frac{\eta_2}{2} \right)^2 + \frac{3\eta_2^2}{4} \leq 1,\]
\Pg{227}and so is $= \frac{4}{3}\pi^2$. The Jacobian determinant $\frac{d(x_1, x_2, y_1, y_2)}{d(\xi_1, \xi_2, \eta_1, \eta_2)}$ is found, just as in the case of the number field of $i$ (\Go{\Here-p-201}{p. 201}), to be $\frac{1}{|\Delta|^2}$. Thus we have
\[J = \frac{4\pi^2}{3|\Delta|^2}.\]

With this in mind, if we also take account of the remark at the end of \Go{\Here-70}{§ 1}, formula \FR{6-7}{(7)} gives us the following inequality for the parameter $M$ of the $M$-body belonging to \FR{6-107}{(107)}:
\FA{6-108}\[M < \frac{\sqrt[4]{12}}{\sqrt{\pi}} \sqrt{|\Delta|}; \tag{108}\]
with this we have the following theorem:

\AtKey{\Here-th-t-LXIII}LXIII. \emph{For any two linear forms $\xi$, $\eta$ in two variables $x$, $y$ with arbitrary complex coefficients and nonzero determinant $\Delta$, we can always choose for $x$, $y$ integers in the field of $j = \frac{-1 + i\sqrt{3}}{2}$, not both zero, so that}
\[|\xi| < \frac{\sqrt[4]{12}}{\sqrt{\pi}} |\sqrt{\Delta}|, \quad |\eta| < \frac{\sqrt[4]{12}}{\sqrt{\pi}} |\sqrt{\Delta}|.\]

\setcounter{footnote}{0}\PaperStart{79}{§ 10. Exact determination of the minimum of two binary linear forms for K(j)}
\SecTitle{§~10.}{Exact determination of the minimum of two binary linear forms for $K(j)$.}

To find the exact upper bound for the quotient $\frac{M}{|\sqrt{\Delta}|}$ belonging to two forms \FR{6-106}{(106)}, that is, an upper bound that $\frac{M}{|\sqrt{\Delta}|}$ actually attains, if possible, for certain ratios $\alpha : \beta : \gamma : \delta$, we can, as in \Go{\Here-75}{§ 6}, take $M = 1$ — and accordingly direct our attention to the systems of coefficients $\alpha$, $\beta$, $\gamma$, $\delta$ for which the body
\FA{6-109}\[|\xi| \leq 1, \quad |\eta| \leq 1 \tag{109}\]
is an $M$-body — and then ask for the minimum of the absolute value of $\Delta = \alpha\delta - \beta\gamma$ over all systems of coefficients so restricted. As in the similar argument in \Go{\Here-75}{§ 6} (\Go{\Here-p-203}{p. 203}), this minimum can occur only when the $M$-body \FR{6-109}{(109)} contains both lattice points for which
\[|\xi| = 1, \quad |\eta| < 1\]
and lattice points for \Pg{228}which
\[|\xi| < 1, \quad |\eta| = 1.\]
So on the boundary of the body \FR{6-109}{(109)} let $(p, q)$ be a lattice point of the first kind and $(r, s)$ one of the second. We apply to $\xi$, $\eta$ the transformation
\FA{6-110}\[\begin{aligned} x &= pX + rY, \\ y &= qX + sY,\end{aligned} \tag{110}\]
and let the forms go into the respective expressions
\FA{6-111}\[\begin{aligned} \Xi &= \lambda(X + \varrho Y), \\ \Eta &= \mu(\sigma X + Y);\end{aligned} \tag{111}\]
then
\FA{6-112}\[|\lambda| = 1, \quad |\mu| = 1, \quad |\varrho| < 1, \quad |\sigma| < 1. \tag{112}\]
By the arguments in \Go{\Here-77}{§ 8}, we may take $ps - qr = 1$ or $= 1 - j$; a remark in \Go{\Here-75}{§ 6} that followed the inequalities \FR{6-53}{(53)}, which are identical to \FR{6-112}{(112)}, can be repeated exactly here, so it is ruled out from the outset that $ps - qr$ is associated with 2.

It now turns out further that \emph{the case $ps - qr = 1 - j$ does not enter into our present problem at all.} For if we assume $ps - qr = 1 - j$ and in addition suppose, which is no real restriction (cf. \Go{\Here-p-223}{p. 223}), that
\[p \equiv -r, \quad q \equiv -s \pmod{1-j},\]
then for \FR{6-109}{(109)}, or equivalently
\[\max(|X + \varrho Y|, \quad |\sigma X + Y|) \leq 1,\]
to be an $M$-body, the three inequalities
\FA{6-113}\[\max\left( |\theta + \varrho|, \quad \left| \sigma + \frac{1}{\theta} \right| \right) \geq \sqrt{3} \qquad (\theta = 1, j, j^2) \tag{113}\]
in particular must also hold, by \FR{6-100}{(100)}. Since we can if necessary replace $Y$ by $jY$ or $j^2Y$, and can also interchange $i$ and $-i$ in all the relations at hand (including in the value of $ps - qr$), without changing anything essential here, we may from the outset confine $\varrho$ in the plane of the complex quantities to the sector $AOC$ (the last sixth) of the unit circle (\Go{\Here-fig-78}{Fig. 78}), with the arc $CA$ excluded from the region for $\varrho$ by \FR{6-112}{(112)}. \Pg{229}Now we can state the inequalities \FR{6-113}{(113)} as follows: whenever, for $\theta = 1, j, j^2$, the inequality
\[|\theta + \varrho| < \sqrt{3}\]
holds, that is, $\varrho$ lies inside the circle with center $-\theta$ and radius $\sqrt{3}$, at the same time we must have
\[\left|\sigma + \frac{1}{\theta}\right| \geq \sqrt{3},\]
that is, $\sigma$ must lie outside or on the circumference of the circle with center $-\frac{1}{\theta}$ and radius $\sqrt{3}$. Now as long as $\varrho$ moves in the region $AOC$ assigned to it, it lies inside both the circle with center $-j$ and radius $\sqrt{3}$ and the circle with center $-j^2$ and radius $\sqrt{3}$. So in particular $\sigma$ could not lie inside either the circle with center $-j^2$ and radius $\sqrt{3}$ or the circle with center $-j$ and radius $\sqrt{3}$. But on the other hand \FR{6-112}{(112)} confines $\sigma$ to the interior of the unit circle, and the unit circle is completely covered by the two circles just mentioned, so there would be no admissible value of $\sigma$ at all in this case. Thus the relation $ps - qr = 1 - j$ cannot occur at all under the conditions we have imposed.
\Figs{\Fig{78}{A dotted unit circle around the point $O$ with the points $1$ (also $A$), $-j^2$, $j$, $-1$, $j^2$ and $-j$ (also $C$), drawn as small circles, the sector $AOC$ in heavy solid lines, whose arc $CA$ is hatched on the inside, the dotted segment from $-1$ to $O$, and two dotted arcs from $-1$ to $-j^2$ and from $-1$ to $-j$.}}

We can now assume $ps - qr = 1$. Using formulas \FR{6-90}{(90)}, \FR{6-91}{(91)} and the text that goes with them this time, we are now faced with the task of making $|\Delta| = |1 - \varrho\sigma|$ a minimum while the 18 inequalities
\FA{6-114}\[\max(|X + \varrho Y|, \quad |\sigma X + Y|) \geq 1 \tag{114}\]
hold at the same time for
\[X, Y = \varepsilon, 1;\ \varepsilon(1 - j), 1;\ \varepsilon, 1 - j \qquad (\varepsilon = \pm 1, \pm j, \pm j^2).\]
Since we can replace $\varrho$, $\sigma$ by any other of the pairs $\varepsilon\varrho$, $\frac{\sigma}{\varepsilon}$, and further interchange $i$ and $-i$, we can take $\varrho$ to have an argument $\geq -\frac{\pi}{6}$ and $\leq 0$, thus confining $\varrho$ to the sector $AOB$ (the last twelfth) of the unit circle, excluding the arc $BA$ (\Go{\Here-fig-79}{Fig. 79}).
\Figs{\Fig{79}{The unit circle around $O$ with the points $1$ ($A$) on the right, then counterclockwise $-j^2$, $j$ ($K$), $-1$ ($L$), $j^2$ ($M$), $-j$ ($N$) and $B$; it is hatched on the inside along $KLMN$ and $BA$ and otherwise dotted. The sector $AOB$, in heavy solid lines, is divided by an arc $OA$, hatched on its upper side, into the parts I (above) and II (below). Thin solid arcs $OK$, $OM$ and $ON$ bound the region (I II) on the left and the region (II) at the bottom; further arcs of circles through $O$ are dotted.}}

For now we can leave aside the value $\varrho = 0$, for which all the inequalities \FR{6-114}{(114)} hold and $1 - \varrho\sigma = 1$.

The conditions \FR{6-114}{(114)} now say this: whenever one of the inequalities
\Pg{230}\[|\varepsilon + \varrho| < 1, \quad |\varepsilon(1 - j) + \varrho| < 1, \quad |\varepsilon + \varrho(1 - j)| < 1\]
holds, the corresponding inequality
\[|\varepsilon\sigma + 1| \geq 1, \quad |\varepsilon(1 - j)\sigma + 1| \geq 1, \quad |\varepsilon\sigma + 1 - j| \geq 1\]
must hold at the same time with the same value of $\varepsilon$ — in other words, whenever $\varrho$ falls inside one of the circles with center $-\varepsilon$ and radius $1$, with center $-\varepsilon(1 - j)$ and radius $1$, or with center $-\frac{\varepsilon(1 - j^2)}{3}$ and radius $\frac{1}{\sqrt{3}}$, $\sigma$ must at the same time lie outside or on the circumference of the corresponding one of the circles with center $-\frac{1}{\varepsilon}$ and radius $1$, with center $-\frac{1 - j^2}{3\varepsilon}$ and radius $\frac{1}{\sqrt{3}}$, or with center $-\frac{1 - j}{\varepsilon}$ and radius $1$.

Take first the six circles with centers $-\varepsilon$ and radius $1$ (\Go{\Here-fig-79}{Fig. 79}). Those about $j$, $-1$, $j^2$ have no interior point in common at all with the region $OAB$ for the quantity $\varrho$, and so give no restriction on $\sigma$ here. The circles with centers $1$ and $-j$ and radius $1$ enclose the whole region for $\varrho$ (apart, of course, from $\varrho = 0$), so $\sigma$ cannot in any case lie inside either of the circles with centers $1$ and $-j^2$ and radius $1$ and is therefore confined to the part $OKLMNO$ of the region enclosed by the unit circle, excluding the arc $KLMN$. Finally, the circle with center $-j^2$ and radius $1$ divides the region for $\varrho$ into two parts; let us call the upper part $OAO$ I for short and the lower part $OBAO$ II, counting the arc $OA$ as part of II. If $\varrho$ lies in region I, then $\sigma$ cannot lie inside the circle with center $-j$ and radius $1$, and so is confined just to the circular triangle $MOK$, excluding the arc $KM$; if on the other hand $\varrho$ lies in region II, the full region $OKLMNO$ we found before remains available to $\sigma$.
\Figs{\Fig{80}{The unit circle around $O$ with the points $1$ ($A$) on the right, then counterclockwise $-j^2$, $j$ ($K$), $-1$ ($L$), $j^2$ ($M$), $-j$ ($N$) and $B$. A hatched arc of a circle cuts into the sector $AOB$, drawn in heavy solid lines, from $A$ to the side $OB$; the arc $AB$ is hatched on the inside as well. The region $OKLMNO$ is outlined in dash-dotted lines; dotted are arcs of circles between neighboring ones of the six points on the circle, and an arc from $-j^2$ through $O$ to $A$ around the point $\frac{1-j^2}{3}$, which is marked by a cross. Outside the circle lie the six points $j-j^2$ at the top, $1-j^2$ and $1-j$ on the right, $j^2-j$ at the bottom, $j^2-1$ and $j-1$ on the left.}}

\Pg{231}Of the next six circles for $\varrho$, that is, those with centers $-\varepsilon(1 - j)$ and radii $1$ (\Go{\Here-fig-80}{Fig. 80}), only one meets the sector $AOB$, the circle about $1 - j$. So for a certain position of $\varrho$, $\sigma$ could not lie inside the circle with center $\frac{1 - j^2}{3}$ and radius $\frac{1}{\sqrt{3}}$; but this is already ruled out as long as $\sigma$ stays in the region $OKLMNO$.

Finally, of the six circles with centers $\frac{-\varepsilon(1 - j^2)}{3}$ and radii $\frac{1}{\sqrt{3}}$ (\Go{\Here-fig-81}{Fig. 81}), only those for $\varepsilon = -j^2, j, -1$, that is, the circles about $\frac{j^2 - j}{3}$, $\frac{1 - j}{3}$, $\frac{1 - j^2}{3}$, have interior points in common with the sector $AOB$; but the region $OKLMNO$ for $\sigma$ itself nowhere enters the interior of the corresponding circles about $\frac{-(1 - j)}{\varepsilon}$, that is, the circles with centers $j - j^2$, $1 - j^2$, $1 - j$ and radii $1$, so no new condition on $\sigma$ arises here either.
\Figs{\Fig{81}{The unit circle around $O$ with the points $1$ ($A$) on the right, then counterclockwise $-j^2$, $j$ ($K$), $-1$ ($L$), $j^2$ ($M$), $-j$ ($N$) and $B$. In the sector $AOB$, drawn in heavy solid lines, two hatched arcs of circles go from $O$ and from $A$ to the point $\frac{1-j}{3}$ on the side $OB$; the arc $AB$ is hatched on the inside as well. The region $OKLMNO$ is outlined in dash-dotted lines; dotted are arcs of circles through $O$ around the six points $\frac{1-j^2}{3}$, $\frac{j-j^2}{3}$, $\frac{j-1}{3}$, $\frac{j^2-1}{3}$, $\frac{j^2-j}{3}$, $\frac{1-j}{3}$. Outside the circle lie the points $j-j^2$ at the top, $1-j^2$ at the upper right and $1-j$ at the lower right.}}

To find the lower bound of $|1 - \varrho\sigma|$, let us first fix the value of $\varrho$ at a point of the sector $AOB$, excluding the value $\varrho = 0$ for now, as we said, and then choose the position of $\sigma$ in the region allowed for it in each case so that the distance $\left|\frac{1}{\varrho} - \sigma\right|$ between the points $1/\varrho$ and $\sigma$ is as small as possible. From regions I, II for $\varrho$, inversion gives the corresponding regions for $1/\varrho$ (\Go{\Here-fig-82}{Fig. 82}): the radius $AO$ goes into its extension from $A$ to $\infty$, the ray $OB$ from $0$ to $e^{-\frac{i\pi}{6}}$ goes into the ray $B'_{\infty}B'$ from $\infty$ to $e^{\frac{i\pi}{6}}$, and the arc $AO$, which touches the radius $OB$ at $O$, becomes the ray $AH_{\infty}$ parallel to $B'B'_{\infty}$. Thus the regions I, II for $\varrho$ are transformed into the regions for $1/\varrho$ bounded by $H_{\infty}AA_{\infty}$, $B'_{\infty}B'AH_{\infty}$, respectively; let us call them I*, II*, in that order. The points of the arc $AB'$ must be excluded from these last regions, and the points on the ray $AH_{\infty}$ are \Pg{232}to be counted only in region II*.\footnote{In the figure, the hatching next to the ray $AH_{\infty}$ should be on the side toward I*.} By reasoning like that in \Go{\Here-75}{§ 6} for the number field of $i$, we now see from \Go{\Here-fig-82}{Fig. 82} that if $1/\varrho$ is fixed anywhere in I* or II*, then as $\sigma$ varies over the values allowed here, for a minimum or a lower bound of $|1 - \varrho\sigma| = |\varrho| \left|\frac{1}{\varrho} - \sigma\right|$ we need $\sigma$ first to move onto one of the arcs $OK$, $OM$, $ON$, and then to fall at $O$ or move toward one of the endpoints $K$, $M$, $N$ of the arcs. But the point $M$ is ruled out, because the radius $MN$ leaves the region for $1/\varrho$ on the same side as the arc $MO$; further, $K$ is always farther than $O$ from any point of I* or II*, and finally $N$ is never closer than $O$ to any point of II* (region I* for $1/\varrho$ does not enter into consideration when $\sigma$ approaches $N$). Thus $\left|\frac{1}{\varrho} - \sigma\right|$ is greater for all the $\sigma$ in question here than for $\sigma = 0$. So $|1 - \varrho\sigma|$ has the minimum value $1$, and this value occurs only when $\sigma = 0$, or rather, since $\varrho$ and $\sigma$ are on an equal footing here, when $\sigma = 0$ or $\varrho = 0$, so that the value of $\varrho$ we set aside before comes back into play.
\Figs{\Fig{82}{The unit circle around $O$ with the points $1$ ($A$) on the right, then counterclockwise $e^{\frac{i\pi}{6}}$ ($B'$), $-j^2$, $j$ ($K$), $-1$ ($L$), $j^2$ ($M$), $-j$ ($N$) and $e^{-\frac{i\pi}{6}}$ ($B$); it is hatched on the inside along $KLMN$ and $BA$. The sector $AOB$, in heavy solid lines, is divided by an arc $OA$ into the parts I (above) and II (below), and the thin arcs $OK$, $OM$, $ON$ bound the region (I II) on the left and the region (II) at the bottom. Outside on the right, dashed rays with arrows go from $A$ to $A_{\infty}$, from $A$ to $H_{\infty}$ and from $B'$ to $B'_{\infty}$; between the first two lies the region I*, between the last two the region II*, which is bounded at the circle by the dashed arc $AB'$. A dotted ray goes from $B$ to the lower right.}}

\setcounter{footnote}{0}\PaperStart{80}{§ 11. Final formulation of the theorem on two binary linear forms for K(j)}
\SecTitle{§~11.}{Final formulation of the theorem on two binary linear forms for $K(j)$.}

Returning now to the problem posed in \Go{\Here-79}{§ 10} in its original formulation, we see that if $\Delta$ again denotes the (nonzero) determinant of the forms $\xi, \eta$ in \FR{6-106}{(106)}, then for the parameter $M$ of the $M$-body belonging to the body
\[|\xi| \leq 1, \quad |\eta| \leq 1\]
\Pg{233}we always have
\[\frac{M}{|\sqrt{\Delta}|} = \frac{1}{|\sqrt{1 - \varrho\sigma}|}\Sic{28} \leq 1,\]
where equality on the right holds if and only if $\varrho = 0$ or $\sigma = 0$ or both, that is, in view of what $\varrho, \sigma$ mean (cf. \Go{\Here-p-228}{p. 228}), if there is an integral substitution \FR{6-110}{(110)} with determinant $1$ that takes $\xi$ into an expression $|\sqrt{\Delta}| e^{i\omega} X$ or $\eta$ into an expression $|\sqrt{\Delta}| e^{i\omega} Y$, with some real $\omega$. Recalling the meaning of $M$, we now get the following theorem, which goes substantially deeper than the result of \Go{\Here-78}{§ 9}:

\AtKey{\Here-th-t-LXIV}LXIV. \emph{If}
\[\begin{aligned} \xi &= \alpha x + \beta y, \\ \eta &= \gamma x + \delta y\end{aligned}\]
\emph{are two linear forms in two complex variables $x, y$ with arbitrary complex coefficients $\alpha, \beta, \gamma, \delta$ and nonzero determinant $\Delta = \alpha\delta - \beta\gamma$, there are always integers $x, y$ in the field of $j = \frac{-1 + \sqrt{-3}}{2}$, not both zero, for which}
\[|\xi| \leq |\sqrt{\Delta}|, \quad |\eta| \leq |\sqrt{\Delta}|.\]
\emph{In general one can even find integers $x, y$ in this field, not both zero, that give}
\[|\xi| < |\sqrt{\Delta}|, \quad |\eta| < |\sqrt{\Delta}|;\]
\emph{the only exceptions are the cases in which at least one of the forms $\xi, \eta$ is of the form $|\sqrt{\Delta}| e^{i\omega}(-qx + py)$, with $p, q$ coprime integers in the field of $j$ and $\omega$ an arbitrary real quantity.}

What is striking here is that this theorem and the limiting case stated in it differ essentially in character from the corresponding theorem and limiting case in the theory of the field of $i$, formulated in \Go{\Here-76}{§ 7}.

From Theorems \Go{\Here-th-t-LXII}{LXII} and \Go{\Here-th-t-LXIV}{LXIV}, by specializing to $\gamma = 0$, we learn about approximation to an arbitrary complex quantity $-\beta/\alpha$ by quotients $x/y$ of integers in the fields of $i$ and $j$, respectively; this gives us theorems to set beside Theorem \Go{\Here-th-t-I}{I} on approximation to a real quantity by rational numbers.

\Pg{234}With this we have reached the end of the lecture; let us take a brief look back at what we have accomplished.

In \Go{\Here-C1}{Chap. I} we took an elementary principle of ordering as our starting point; it already led us, though by a somewhat roundabout route, to see that certain general bounds can be set on the values of linear expressions in integral variables. The very length, by comparison, of the auxiliary considerations needed at first was thus well suited to showing the simplicity of the geometric methods we were to follow later in its proper light.

We then drew the geometric picture of the number lattice. One of our main tasks was to see more clearly how this lattice is distributed in space. For this we used the device of constructing bodies assigned to the individual lattice points that nowhere covered space more than once. Considerations of this kind, by the way, and I would not like to leave this unsaid, are also of value for the physical theories of the structure of crystals.

We varied the shape of the bodies in many ways and thus arrived at a wealth of particular theorems. We can say, in rough outline, that what they have in common is that they give approximate solutions of equations in which the constants may be arbitrary quantities but the unknowns are to be integral. I should therefore like to give the whole class of inequalities we have found the name \emph{\Example{14}Diophantine approximations}, just as it is customary to name equations after Diophantus when the values to be found for the unknowns are integers or rational numbers.

We went on to the general concept of an algebraic integer. We saw in the number lattice a picture of all the integers in an algebraic number field that made them immensely easier to grasp, and with this we entered the most important area of application of Diophantine approximations.

With certain approximations of this kind we found visual proofs of the existence of units and of the finiteness of the number of ideal classes in an algebraic number field. It was then an easy matter to reach the fundamental theorem that ideals can be decomposed uniquely into prime ideals.

All the theorems here had \emph{one} origin; we drew them from one common spring, a very clear one, which I should like to call the \emph{principle of centered convex bodies in the number lattice}.

\Pg{235}Now we have really come a stretch of the way into the realm of today's number theory. We can begin to think of acclimatizing ourselves on this soil. First we would have to look more deeply into how ideals are built up from prime ideals. The relationships among the units and the division of ideals into classes are the most valuable tools for this further work, in the course of which wonderful connections between number theory and the theory of functions reveal themselves.

\setcounter{footnote}{0}\PaperStart{81}{Corrections}
\FrontTitle{\Pg{236}Corrections.}

On \Go{\Here-p-19}{page 19}, line 20, before “systems of values” insert “distinct from $(0, 0, 0)$”.

On \Go{\Here-p-52}{page 52}, line 22, delete “as a center”.

On \Go{\Here-p-55}{page 55}, line 12 from the bottom, replace “holds \ldots{} only when” with “can \ldots{} still be dispensed with except”.

On \Go{\Here-p-58}{page 58}, move the remark “$(1 < p < 2)$” from line 4 up to line 3.

On \Go{\Here-p-89}{page 89}, line 2, read “contains as a vertex” instead of “has as its center”.

On \Go{\Here-p-154}{page 154}, line 10 from the bottom, read “$2 - \sqrt{-6}$” instead of “$-\sqrt{-6}$”.

On \Go{\Here-p-171}{page 171}, line 12, read “$\mathfrak{c}$” instead of “$\mathfrak{a}$”.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German--English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. Below the terms stand works that use the word. For the words that Minkowski made himself the guide was Laugel's French translation of his lecture of 1893. It was made with his permission and prints the German words beside the French. The \Go{sources}{list of these works} follows the notation guide.\par
\medskip
\TermHeading
\TermRow{1}{Adaption eines Zahlengitters in bezug auf ein enthaltenes Gitter}{adaptation of a number lattice with respect to a lattice contained in it}{our rendering; no established English word was found}
\TermRow{2}{Annäherung}{approximation}{in common use}
\TermRow{3}{äquivalente Ideale}{equivalent ideals}{\Go{ref-1}{Reid}}
\TermRow{4}{Basis}{basis}{\Go{ref-1}{Reid}}
\TermRow{5}{Basis eines Ideals}{basis of an ideal}{\Go{ref-1}{Reid}}
\TermRow{6}{Basisform}{basis form}{our rendering; no established English word was found}
\TermRow{7}{das Punktgitter $\mathfrak{G}(\mathfrak{a})$ umgibt das Punktgitter $\mathfrak{G}(\mathfrak{t})$}{the point lattice $\mathfrak{G}(\mathfrak{a})$ surrounds the point lattice $\mathfrak{G}(\mathfrak{t})$}{our rendering; no established English word was found; his picture for: the ideal $\mathfrak{a}$ is divisible by the ideal $\mathfrak{t}$}
\TermRow{8}{Deckung der Figur $\Phi$ in bezug auf den Punkt $E$}{overlap of the figure $\Phi$ with respect to the point $E$}{our rendering; no established English word was found; what the figure and its mirror image in $E$ have in common}
\TermRow{9}{Dichte}{density}{\Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{10}{dichteste gitterförmige Lagerung}{densest lattice packing}{\Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{11}{dichteste Lagerung}{densest packing}{\Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{12}{die nach rechts, nach links nächste ganze Zahl von $a$}{the next integer to the right, to the left of $a$}{in common use}
\TermRow{13}{die nächste ganze Zahl von $a$}{the nearest integer to $a$}{in common use}
\TermRow{14}{Diophantische Approximation}{Diophantine approximation}{\Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{15}{Diophantische Gleichung}{Diophantine equation}{\Go{ref-2}{Dickson}, \Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{16}{Diskriminante des Körpers}{discriminant of the field}{\Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{17}{Doppelkegel}{double cone}{in common use}
\TermRow{18}{dreifache, vierfache Stufe}{triple, fourfold step}{our rendering; no established English word was found}
\TermRow{19}{echte Zerlegung}{proper decomposition}{in common use}
\TermRow{20}{Eichkörper}{gauge body}{\Go{ref-6}{Laugel}, \Go{ref-7}{Siegel}; the word of 1896 was “Aichkörper”; Laugel has “corps étalon”; Siegel speaks of the gauge function of a convex body}
\TermRow{21}{einfach und lückenlos}{simply and without gaps}{\Go{ref-6}{Laugel}}
\TermRow{22}{Einheit}{unit}{\Go{ref-1}{Reid}, \Go{ref-5}{Mathews 1911}}
\TermRow{23}{Einheitswurzel}{root of unity}{\Go{ref-4}{Encyclopedia of Mathematics}, \Go{ref-5}{Mathews 1911}}
\TermRow{24}{Figur vom Parameter $t$}{figure of parameter $t$}{our rendering; no established English word was found}
\TermRow{25}{ganze algebraische Zahl}{algebraic integer}{\Go{ref-4}{Encyclopedia of Mathematics}, \Go{ref-5}{Mathews 1911}}
\TermRow{26}{ganze rationale Funktion}{polynomial}{\Go{ref-3}{Whittaker--Watson}; he says “entire function with integral, with rational coefficients”}
\TermRow{27}{Gitteroktaeder erster, zweiter Art}{lattice octahedron of the first, second kind}{our rendering; no established English word was found}
\TermRow{28}{Gitterpunkt}{lattice point}{\Go{ref-4}{Encyclopedia of Mathematics}, \Go{ref-1}{Reid}}
\TermRow{29}{Größenebene}{plane of the complex quantities}{our rendering; no established English word was found}
\TermRow{30}{Grundparallelepiped}{fundamental parallelepiped}{in common use}
\TermRow{31}{Grundparallelogramm}{fundamental parallelogram}{\Go{ref-3}{Whittaker--Watson}}
\TermRow{32}{Hauptideal}{principal ideal}{\Go{ref-4}{Encyclopedia of Mathematics}, \Go{ref-1}{Reid}}
\TermRow{33}{homolog}{homologous}{said of points or bodies that a translation of the lattice carries into one another}
\TermRow{34}{ideale Zahl}{ideal number}{\Go{ref-1}{Reid}, \Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{35}{Idealklasse}{ideal class}{\Go{ref-5}{Mathews 1911}, \Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{36}{Inhalt, Flächeninhalt}{area}{in common use}
\TermRow{37}{irreduzibel}{irreducible}{\Go{ref-1}{Reid}, \Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{38}{Kette der primitiven Lösungen}{chain of the primitive solutions}{our rendering; no established English word was found}
\TermRow{39}{konvexer Körper}{convex body}{\Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{40}{kubischer, quadratischer Körper}{cubic, quadratic field}{\Go{ref-1}{Reid}}
\TermRow{41}{Kubooktaeder}{cuboctahedron}{in common use}
\TermRow{42}{Maximalwert für das Minimum}{greatest value of the minimum}{in common use}
\TermRow{43}{Minimum eines Formensystems}{minimum of the system of forms}{in common use}
\TermRow{44}{$M$-Körper}{$M$-body}{our rendering; no established English word was found; also with $\frac{M}{2}$, $t$ and the like before “Körper”}
\TermRow{45}{nicht zerlegbare Zahl}{indecomposable number}{in common use}
\TermRow{46}{Norm}{norm}{\Go{ref-1}{Reid}, \Go{ref-5}{Mathews 1911}}
\TermRow{47}{Norm eines Ideals}{norm of an ideal}{\Go{ref-1}{Reid}}
\TermRow{48}{Nullpunktstufe}{step at the origin}{our rendering; no established English word was found}
\TermRow{49}{Primideal}{prime ideal}{\Go{ref-4}{Encyclopedia of Mathematics}, \Go{ref-1}{Reid}}
\TermRow{50}{primitive Lösung}{primitive solution}{in common use}
\TermRow{51}{quadratische Form}{quadratic form}{\Go{ref-4}{Encyclopedia of Mathematics}, \Go{ref-5}{Mathews 1911}}
\TermRow{52}{Rationalitätsbereich}{domain of rationality}{Kronecker's word; now: ground field}
\TermRow{53}{reduziert}{reduced}{\Go{ref-4}{Encyclopedia of Mathematics}, \Go{ref-5}{Mathews 1911}}
\TermRow{54}{relative Dichte zweier Gitter}{relative density of two lattices}{our rendering; no established English word was found; of a lattice in a lattice that contains it; now: index}
\TermRow{55}{Restequadrupel}{quadruple of residues}{our rendering; no established English word was found}
\TermRow{56}{reziproke Idealklasse}{reciprocal ideal class}{\Go{ref-1}{Reid}}
\TermRow{57}{Strahldistanz}{radial distance}{\Go{ref-6}{Laugel}; now a distance function or gauge function}
\TermRow{58}{Stufe im Zahlengitter}{step in the number lattice}{our rendering; no established English word was found; a body that, moved to all lattice points, overlaps with none of its copies in inner points}
\TermRow{59}{Stützebene}{supporting plane}{\Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{60}{Stützgerade}{supporting line}{\Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{61}{System von Fundamentaleinheiten}{system of fundamental units}{\Go{ref-1}{Reid}}
\TermRow{62}{Tangentenparallelogramm}{tangent parallelogram}{our rendering; no established English word was found}
\TermRow{63}{teilerfremd}{coprime}{\Go{ref-5}{Mathews 1911}, \Go{ref-4}{Encyclopedia of Mathematics}}
\TermRow{64}{$t$-Körper}{$t$-body}{our rendering; no established English word was found}
\TermRow{65}{Unterdeterminante}{minor}{\Go{ref-3}{Whittaker--Watson}}
\TermRow{66}{wesentlich verschieden}{essentially different}{in common use}
\TermRow{67}{Zahlkörper}{number field}{\Go{ref-4}{Encyclopedia of Mathematics}, \Go{ref-2}{Dickson}}
\TermRow{68}{zirkulare Anordnung}{circular arrangement}{our rendering; no established English word was found}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both texts keep Minkowski's notation. The entries below explain the signs that recur, and those that are now written in another way. The links on the right open the printed page on which a sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right, as in the print, and run through a chapter. A number in parentheses in the text, as in “from (23) it follows”, leads to the formula. References to sections, to the theorems with Roman numbers and to the figures are links too. The theorems are in italics, as in the print. A Roman number with a prime, such as XVII\('\), belongs to a variant or a consequence of the theorem with that number. The drawings are cut from the scan of the print; they stand behind the paragraph that needs them, and the text calls each by its number. A small circle marks a \Go{misprints}{misprint}. In the English it appears only where the misprint can be seen there.\par
\Subhead{Lattices and forms}
\Sym{2}{\(\overline{01}\)}{The interval, or line segment, from 0 to 1.}
\Sym{9}{\(\xi, \eta, \zeta\)}{Linear forms in \(x, y, z\), and at the same time new coordinates. \(\Delta\) is the determinant of the forms.}
\Sym{9}{\(|\xi|\)}{The absolute value. In the book of 1896 he wrote abs \(\xi\).}
\Sym{12}{\(\varphi\)}{The greatest of the absolute values of the forms at a lattice point; its smallest value, the origin left out, is the minimum of the system of forms.}
\Sym{21}{\(J\)}{The area, in space the volume, of the gauge figure or gauge body.}
\Sym{21}{\(M\)}{The parameter for which the figure, growing from the origin, first strikes another lattice point.}
\Sym{22}{\(M/2\)}{The figure of parameter \(M/2\). Moved to all lattice points, such figures never overlap; this is the idea on which the book rests.}
\Sym{33}{\((p, q),\ (r, s)\)}{Two lattice points, named so that \(ps - qr > 0\). In most cases it then turns out that \(ps - qr = 1\).}
\Sym{40}{\(A_\varkappa\)}{The members of the chain of primitive solutions.}
\Sym{71}{\(R - P\)}{The lattice point whose coordinates are the differences of those of \(R\) and \(P\).}
\Sym{116}{\(X \gtrless 0\)}{\(X\) is different from zero, now \(X \neq 0\).}
\Sym{90}{\(1/N\)}{The relative density of a lattice in a lattice that contains it. \(N\) is now called the index.}
\Subhead{Fields and ideals}
\Sym{121}{\(K(\theta)\)}{The field of all rational functions of the algebraic number \(\theta\).}
\Sym{122}{\(\omega, \omega', \omega''\)}{Conjugate numbers of a cubic field.}
\Sym{123}{\(\operatorname{Nm}\,\omega\)}{The norm.}
\Sym{155}{\((\alpha_1, \alpha_2, \ldots, \alpha_h)\)}{The ideal that comes from these numbers.}
\Sym{155}{\(\mathfrak{o}\)}{The ideal \((1)\): all integers of the field.}
\Sym{156}{\(\mathfrak{G}(\mathfrak{a})\)}{The point lattice that shows the numbers of the ideal \(\mathfrak{a}\).}
\Sym{159}{\(\operatorname{Nm}\,\mathfrak{a}\)}{The norm of the ideal \(\mathfrak{a}\).}
\Sym{160}{\(\mathfrak{a} \sim \mathfrak{b}\)}{The two ideals are equivalent.}
\Sym{165}{\(K(i),\ K(j)\)}{The fields of the fourth and of the third roots of unity, with \(i^2 + 1 = 0\) and \(j^2 + j + 1 = 0\).}
\Sym{179}{\(\omega^* \equiv \omega \pmod{\mathfrak{a}}\)}{The two numbers are congruent with respect to the ideal \(\mathfrak{a}\).}

\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Works cited in the glossary}
\noindent The numbers after each work lead back to the glossary entries that name it.\par\medskip
\GRef{1}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}. New York: Macmillan, 1910.}{\Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-22}{22}, \Go{g-28}{28}, \Go{g-32}{32}, \Go{g-34}{34}, \Go{g-37}{37}, \Go{g-40}{40}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-49}{49}, \Go{g-56}{56}, \Go{g-61}{61}}
\GRef{2}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, vol.~I. Washington: Carnegie Institution, 1919.}{\Go{g-15}{15}, \Go{g-67}{67}}
\GRef{3}{Edmund Taylor Whittaker and George Neville Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: University Press, 1920.}{\Go{g-26}{26}, \Go{g-31}{31}, \Go{g-65}{65}}
\GRef{4}{\emph{Encyclopedia of Mathematics}. Springer and European Mathematical Society; consulted in December 2026.\enspace\href{https://encyclopediaofmath.org}{\sffamily\footnotesize [Online]}}{\Go{g-9}{9}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-23}{23}, \Go{g-25}{25}, \Go{g-28}{28}, \Go{g-32}{32}, \Go{g-34}{34}, \Go{g-35}{35}, \Go{g-37}{37}, \Go{g-39}{39}, \Go{g-49}{49}, \Go{g-51}{51}, \Go{g-53}{53}, \Go{g-59}{59}, \Go{g-60}{60}, \Go{g-63}{63}, \Go{g-67}{67}}
\GRef{5}{George Ballard Mathews, “Number”, in \emph{The Encyclopædia Britannica}, eleventh edition, vol.~XIX. Cambridge: University Press, 1911.\enspace\href{https://en.wikisource.org/wiki/1911_Encyclop\%C3\%A6dia_Britannica/Number}{\sffamily\footnotesize [Online]}}{\Go{g-22}{22}, \Go{g-23}{23}, \Go{g-25}{25}, \Go{g-35}{35}, \Go{g-46}{46}, \Go{g-51}{51}, \Go{g-53}{53}, \Go{g-63}{63}}
\GRef{6}{Hermann Minkowski, \emph{Sur les propriétés des nombres entiers qui sont dérivées de l'intuition de l'espace}, translated into French by L.~Laugel. Nouvelles annales de mathématiques (3)~15 (1896), 393--403.\enspace\href{https://www.numdam.org/item/NAM_1896_3_15__393_0/}{\sffamily\footnotesize [Online]}}{\Go{g-20}{20}, \Go{g-21}{21}, \Go{g-57}{57}}
\GRef{7}{Carl Ludwig Siegel, \emph{Lectures on the Geometry of Numbers}, prepared for print by Komaravolu Chandrasekharan. Berlin: Springer, 1989.}{\Go{g-20}{20}}
\clearpage\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the print}
\noindent The German text follows the print, misprints included. A small circle in the text marks a misprint and leads to this list, which gives the page of the print, its reading and the reading that is meant. The English translation has the corrected reading.\par\par\medskip
\MisHead
\Mis{1}{1}{Die Zahl $x$}{Die Zahl $x_0$}{}
\Mis{2}{19}{vorhandenen Wertesystemen}{vorhandenen von $(0, 0, 0)$ verschiedenen Wertesystemen}{corrected by Minkowski himself on p.~236}
\Mis{3}{30}{§ 4}{§ 3}{}
\Mis{4}{41}{keinen Gitterpunkt}{keine primitive Lösung}{as in § 9}
\Mis{5}{48}{$(0 \pm 1)$}{$(0, \pm 1)$}{}
\Mis{6}{52}{als Mittelpunkt ein Netz}{ein Netz}{corrected by Minkowski himself on p.~236}
\Mis{7}{55}{hat das Gleichheitszeichen nur dann statt, wenn}{ist das Gleichheitszeichen noch entbehrlich außer, wenn}{corrected by Minkowski himself on p.~236}
\Mis{8}{58}{$(1 < p < 2)$ $(-1, 1)$}{$(-1, 1)$}{the remark $(1 < p < 2)$ belongs to the formula for $\Delta_0$ just before}
\Mis{9}{84}{neuenstandenen}{neuentstandenen}{}
\Mis{10}{86}{$ty$}{$t\eta$}{}
\Mis{11}{89}{zum Mittelpunkte hat}{als Eckpunkt enthält}{corrected by Minkowski himself on p.~236}
\Mis{12}{99}{$\left|\frac{\xi}{2t}\right|$}{$\left|\frac{\zeta}{2t}\right|$}{}
\Mis{13}{106}{zu einem Achtel}{zu einem Achtundvierzigstel}{one eighth holds for the parallelepiped, of which the tetrahedron $OABC$ is the sixth part}
\Mis{14}{113}{1891}{1831}{}
\Mis{15}{133}{$a_1 \varepsilon + a_0 = 0$}{$a_1 \frac{1}{\varepsilon} + a_0 = 0$}{}
\Mis{16}{140}{$\sqrt{D}$}{$\sqrt{|D|}$}{$D$ is negative here}
\Mis{17}{141}{$\sqrt{D}$}{$\sqrt{|D|}$}{$D$ is negative here}
\Mis{18}{147}{wegen (40)}{wegen (40) und (41)}{the signs alone do not suffice}
\Mis{19}{154}{$-\sqrt{-6}$}{$2 - \sqrt{-6}$}{corrected by Minkowski himself on p.~236}
\Mis{20}{171}{zu dem $\mathfrak{a}$ erhoben}{zu dem $\mathfrak{c}$ erhoben}{corrected by Minkowski himself on p.~236}
\Mis{21}{189}{$f\left(\frac{p}{t}, \frac{q}{t}\right)$}{$\varphi\left(\frac{p}{t}, \frac{q}{t}\right)$}{}
\Mis{22}{191}{erstreckt Setzen}{erstreckt. Setzen}{}
\Mis{23}{197}{$y = \frac{-qx + py}{1 + i}$}{$Y = \frac{-qx + py}{1 + i}$}{}
\Mis{24}{200}{$\beta x + \gamma y$}{$\gamma x + \delta y$}{}
\Mis{25}{213}{Bereiches (72)}{Bereiches (73)}{}
\Mis{26}{221}{$\frac{1}{S}$}{$\frac{1}{|S|}$}{}
\Mis{27}{221}{statthaben}{statthaben.}{}
\Mis{28}{233}{$\frac{1}{|1 - \varrho\sigma|}$}{$\frac{1}{|\sqrt{1 - \varrho\sigma}|}$}{since $|\Delta| = M^2\,|1 - \varrho\sigma|$}
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains the whole of Hermann Minkowski's \emph{Diophantische Approximationen}, published in Leipzig by B.~G.~Teubner in 1907 as the second volume of the \emph{Mathematische Vorlesungen an der Universität Göttingen}, with the dedication to Heinrich Weber, the foreword and the corrections on the last page. The table of contents is replaced by the \Go{list-1}{contents} of this reader.

\Subhead{Reading the text}
\noindent The contents give the page of each section in both languages. The letters at the head of a page open the same section in the other language. The numbers in the outer margin are the page numbers of the print. Each opens the corresponding page in the other language. References to formulas, sections, numbered theorems and figures are links.\par

\Subhead{The printed text}
\noindent The German text was transcribed from \href{https://archive.org/details/diophantischeapp00minkuoft}{the scan of the copy in the University of Toronto}. Every page was read twice, independently, by two models, and a program compared the two readings. The kinds of difference were looked at again on enlarged pictures of the print: every place of a rare kind, samples of a frequent one. A program also compared all signs of inequality with the pictures, and the doubtful ones were looked at. At the end 64 pages of the four books that were prepared together, the front matter and pages taken at random, were read a third time beside the print. That reading found all 64 changes that had been made on purpose and, in the text itself, no wrong word, letter or sign, only six stressed words that were not marked. A program then measured how every word is set, to find others. In this book there were none. Doubtful places were also looked at in \href{https://archive.org/details/diophantischeapp00mink}{the copy of the University of Illinois}. Misprints that were noticed are kept and \Go{misprints}{listed}, each after a look at a second copy of the book; there are certainly more. The spelling is that of the print. Names of persons, which the print sets in spaced letters, stand in ordinary type here.\par\smallskip
\noindent The English text is an AI translation of the whole book. The displayed formulas were carried over from the German by a program, which also compared the formulas inside the sentences with the original. All of the English was read beside the German.\par

\Subhead{The drawings}
\noindent The 82 drawings are cut from the same scan and cleaned of spots. The letters in them are those of the print. In Fig.~25 the ends of the two left arms of the curve are cut off in both copies that were seen; they are supplied from the right half. For readers who cannot see the drawings, the source and the PDF hold a description of each of them in both languages.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent In December 2026 Anthropic Claude Opus 5.6 at effort low made the first reading of the print and Claude Haiku 5.5 at effort high the second (Message Batches API). Claude Opus 5.6 at effort low judged the places where they differed, and at effort max looked at the open ones on the scan, typed the front matter and corrected the text. OpenAI GPT-6.2 Sol at reasoning effort max translated the book (Batch API), with a description of Minkowski's way of writing. Claude Opus 5.6 at effort high read the English beside the German and found 281 of 300 changes that had been made on purpose in the four books. The same model at the same setting read the pages for the third time and compared the descriptions with the drawings. Claude Opus 5.6 at effort max wrote the text on Minkowski's way of writing, judged the findings, corrected the translation, cut out and cleaned the drawings and made the glossary, the notation guide and the reader.\par\smallskip
\noindent Hermann Minkowski died in 1909, Alexander Axer in 1948. The book appeared in 1907. It is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, the translation, the corrections, the editing and the typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}